\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,mathrsfs,microtype,booktabs,xcolor,fancyhdr,tabularx,array,enumitem}
\definecolor{ink}{HTML}{173247}
\definecolor{sea}{HTML}{006564}
\usepackage[hypertexnames=false,colorlinks=true,allcolors=blue,pdftitle={Finite-time formation of a Stokes corner in two-dimensional gravity water waves}]{hyperref}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\newcommand{\RR}{\mathbb R}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\providecommand{\arraystretch}{1.12}
\providecommand{\eps}{\varepsilon}
\providecommand{\ii}{\mathrm i}
\providecommand{\dd}{\,\mathrm d}
\providecommand{\R}{\mathbb R}
\providecommand{\C}{\mathbb C}
\providecommand{\re}{\operatorname{Re}}
\providecommand{\im}{\operatorname{Im}}
\providecommand{\e}{\mathrm e}
\providecommand{\pv}{\operatorname{pv}}
\providecommand{\sgn}{\operatorname{sgn}}
\providecommand{\HH}{\mathcal H}
\providecommand{\K}{\mathcal K}
\providecommand{\om}{\omega}
\providecommand{\wh}{\widehat}
\providecommand{\ol}{\overline}
\providecommand{\wt}{\widetilde}
\providecommand{\br}[1]{\langle #1\rangle}
\providecommand{\RR}{\mathbb R}
\providecommand{\la}{\lambda}

\providecommand{\Zs}{\mathscr Z_*}
\providecommand{\Pp}{\mathsf P}
\providecommand{\Div}{\operatorname{div}}
\providecommand{\Nm}{\mathcal N}
\providecommand{\DD}{\mathcal D}
\providecommand{\pf}{\operatorname{fp}}
\providecommand{\Kk}{\mathcal K}
\providecommand{\grad}{\nabla}
\providecommand{\kk}{\kappa}
\providecommand{\pair}[2]{\langle #1,#2\rangle}
\providecommand{\Xsp}{\mathcal X}
\providecommand{\Ysp}{\mathcal Y}
\providecommand{\GG}{\mathcal G}
\providecommand{\DF}{\mathrm D\Phi}
\providecommand{\HF}{\mathrm D^2\Phi}
\providecommand{\Dn}{G_\eta}
\providecommand{\Sp}{\mathsf S_N^P}
\providecommand{\Sqn}{\mathsf S_N^{P+2}}
\providecommand{\LX}{L^\infty_x L^2_\ell}
\providecommand{\abs}[1]{\left|#1\right|}
\providecommand{\dbox}[1]{\boxed{\displaystyle #1}}
\providecommand{\ind}{\mathbf 1}
\providecommand{\spt}{\mathcal S'}

\providecommand{\Y}{\mathcal Y}
\providecommand{\csch}{\op{csch}}

\providecommand{\HZ}{\mathcal Z}
\providecommand{\dx}{\partial_x}
\providecommand{\difz}{\partial_{\ell'}}
\providecommand{\CC}{\mathbb C}
\providecommand{\A}{\mathcal A}
\providecommand{\N}{\mathcal N}
\providecommand{\Pz}{\mathcal P}
\providecommand{\Q}{\mathcal Q}
\providecommand{\FF}{\mathfrak L}
\providecommand{\etaG}{\eta_{\rm c}}
\providecommand{\ddx}{\partial_X}
\providecommand{\sig}{\partial_\sigma}
\providecommand{\Del}{\mathfrak d_n}
\providecommand{\obs}{\mathfrak o}
\providecommand{\nj}{\mathcal T}
\providecommand{\Wj}{W_e}
\providecommand{\ad}{\operatorname{ad}}
\providecommand{\Id}{\mathrm{Id}}
\providecommand{\slab}{I_*}
\providecommand{\Xstar}{X_{\rm low}}
\providecommand{\Tx}{\mathcal T}
\providecommand{\bH}{{\boldsymbol H}}

\hypersetup{bookmarksdepth=3}
\newcommand{\resultnav}[1]{%
  \ifnum\value{subsection}>0
    \addcontentsline{toc}{subsubsection}{#1}%
  \else
    \addcontentsline{toc}{subsection}{#1}%
  \fi}
\providecommand{\op}{\operatorname}
\makeatletter
\newcount\CSSSindex
\newcommand{\CSSSfield}[2]{%
  \expandafter\def\csname CSSS#1\the\CSSSindex\endcsname{#2}}
\newcommand{\CSSSbyline}{%
  \begingroup
  \def\CSSScolumn##1##2{\parbox[t]{##2\textwidth}{\centering
    {\large\csname CSSSname##1\endcsname\par}%
    \vspace{2pt}%
    {\footnotesize\csname CSSSlocation##1\endcsname\par}%
    {\footnotesize\ttfamily\csname CSSScontact##1\endcsname\par}}}%
  \CSSScolumn{1}{.36}\hspace{.025\textwidth}\CSSScolumn{2}{.57}%
  \endgroup}
\renewcommand{\author}[1]{%
  \advance\CSSSindex by 1\relax
  \CSSSfield{name}{#1}\def\@author{\CSSSbyline}}
\newcommand{\address}[2][]{\CSSSfield{location}{#2}}
\newcommand{\email}[1]{\CSSSfield{contact}{\href{mailto:#1}{#1}}}
\makeatother
\hypersetup{pdfauthor={Dennis Kriventsov and Georg S. Weiss},allcolors=blue}

\newtheorem*{csssmain}{Main theorem}
\newtheorem{result}{Theorem}[section]
\newtheorem{cssslem}[result]{Lemma}
\newtheorem{csssprop}[result]{Proposition}
\newtheorem{cssscor}[result]{Corollary}
\theoremstyle{definition}
\newtheorem{csssdefn}[result]{Definition}
\theoremstyle{remark}
\newtheorem{csssrem}[result]{Remark}
\theoremstyle{plain}
\makeatletter
\renewcommand{\maketitle}{%
  \par\begingroup\newpage\global\@topnum\z@
  \@maketitle\thispagestyle{plain}\@thanks
  \endgroup\setcounter{footnote}{0}}
\newcommand{\CSSSbegin}[1]{%
  \begingroup
  \CSSSindex=0\relax
  \setcounter{page}{1}\setcounter{section}{0}%
  \setcounter{subsection}{0}\setcounter{subsubsection}{0}%
  \setcounter{thm}{0}\setcounter{result}{0}\setcounter{equation}{0}%
  \setcounter{table}{0}\setcounter{figure}{0}\setcounter{footnote}{0}%
  \let\CSSSread\@starttoc
  \let\CSSSwrite\addtocontents
  \def\@starttoc##1{\CSSSread{##1#1}}%
  \long\def\addtocontents##1##2{\CSSSwrite{##1#1}{##2}}}
\newcommand{\CSSSend}{\par\clearpage\endgroup}
\makeatother
\begin{document}

\CSSSbegin{A}
\fancyhead[L]{\small\itshape Finite-time formation of a Stokes corner}
\pdfbookmark[0]{Finite-time formation of a Stokes corner in two-dimensional gravity water waves}{csss-existence}
\title{Finite-time formation of a Stokes corner in\\two-dimensional gravity water waves}
\author{Dennis Kriventsov}
\address[Dennis Kriventsov]{Rutgers University, Piscataway, NJ}
\email{dnk34@math.rutgers.edu}

\author{Georg S. Weiss}
\address[Georg S. Weiss]{Faculty of Mathematics,\\ University of Duisburg-Essen, Germany}
\email{georg.weiss@uni-due.de}
\date{}
\maketitle
\vspace{-3.5em}
\begin{abstract}
We construct a two-dimensional irrotational gravity wave of infinite depth whose free surface develops a $120^\circ$ corner at a strict backward time-space maximum.
The curvature is bounded on the entire free surface at each earlier time in the interval of construction. Our construction is inspired by the work of Krieger, Schlag
and Tataru~\cite{KST} and Donninger, Huang, Krieger and
Schlag~\cite{DH} on the focusing quintic wave equation.
The formation of the corner is {\em neither asymptotically self-similar
nor discretely self-similar on any power-law scale}. More precisely, as $t\uparrow 0$,
\[
 \eta(t,\xi)
 =L(t)\,\eta_*\!\left(\frac{\xi}{L(t)}\right)
 +o\bigl(L(t)\bigr),
\]
uniformly for $\xi/L(t)$ in compact sets. Here $\eta_*$ is the
surface height of the smooth stationary wave at unit gravity
asymptotic to the Stokes corner, with signed curvature $-1$ at the crest.
The length $L(t)$ satisfies
\[
 L(t)=|t|^4\exp\!\left(-\frac{c}{|t|}\right)
 \left(F\!\left(\frac{1}{|t|}\right)+o(1)\right),
\]
where $c>0$ and $F:\R\to(0,\infty)$ is a nonconstant real analytic {\em periodic} function.
An important difference is that, whereas the oscillatory
blow-up rate in~\cite{DH} is prescribed, in our construction
the oscillations are produced by the equations through the
matching of the flow near the crest with that in the
distant fluid.
The result and mechanism of the proof choose {\em oscillation and the
Stokes angle} of $120^\circ$, which are thus likely to play a decisive
role in general singularity formation at a strict backward time-space maximum
of the surface.

The proof is divided between two papers. In the present paper
we reduce the existence problem by purely analytical arguments
to a spectral question concerning the stationary wave $(\eta_*,f_*)$,
where $f_*$ is its velocity potential for rightward flow.
In a companion paper we prove that, at every nonzero real frequency,
the equations linearized about this stationary wave admit no
nontrivial outgoing solution in the absence of forcing.
The computer-assisted part of the proof is confined to a separate
supplement, where we use exact integer arithmetic to verify finitely
many scalar inequalities and the positive definiteness of $24$
symmetric $3811\times 3811$ matrices.\end{abstract}
\begingroup
\small\setlength{\parskip}{0pt}
\let\oldaddvspace\addvspace
\renewcommand{\addvspace}[1]{\oldaddvspace{.14em}}
\tableofcontents
\endgroup
\clearpage
\begingroup
\setlength{\parskip}{0pt}
\section{The problem and the result}
\begingroup\raggedright
\subsection{The water wave equations and some background \mbox{about singularity formation}}\label{fixedframe}
\endgroup
We consider the time-dependent two-dimensional free-surface water wave equations
without surface tension. At time $t$, let $\eta(t,\cdot):\R\to\R$ be the
surface height. The fluid domain and free surface are
\[
 \Omega(t)=\{(\xi,y)\in\R^2:y<\eta(t,\xi)\},\qquad \Gamma(t)=\partial\Omega(t).
\]
Let $\phi(t,\cdot),P(t,\cdot):\overline{\Omega(t)}\to\R$ be the velocity
potential and pressure. The flow is irrotational with velocity $\nabla\phi=(\phi_\xi,\phi_y)$.
For gravity $g>0$ and zero atmospheric pressure the equations are
\begin{equation}\label{euler}
\begin{aligned}
\Delta\phi&=0,\quad P=-\phi_t-\tfrac12|\nabla\phi|^2-gy
 &&\text{in }\Omega(t),\\
P&=0,\quad \eta_t=\phi_y-\eta_\xi\phi_\xi &&\text{at } y=\eta(t,\xi).
\end{aligned}
\end{equation}
Write $n=(-\eta_\xi,1)/\sqrt{1+\eta_\xi^2}$ for the outward unit normal and $\partial_n=n\cdot\nabla$.
Adding a smooth function $b(t)$ to $\phi$ leaves the velocity unchanged and replaces $P$ by $P-b'(t)$.
Thus $P=0$ on $\Gamma(t)$ leaves only an additive constant, determined by \eqref{eq:introends}.

In a frame moving with a steady wave, a stagnation point is a point where the fluid velocity vanishes. A (non-constant, with appropriate assumptions at infinity) wave with such a point on its free surface is called extreme. 
Consideration of extreme waves goes back to Stokes, who in
1880 made the famous conjecture that the free surface of an extreme
wave is not smooth at a stagnation point, but has symmetric lateral
tangents forming an angle of $120^\circ$. Stokes \cite{stokespaper}
gave at the time only a formal argument in support of his conjecture.

Placing the stagnation point at the origin and extending the two tangent rays to infinity gives the free surface $\eta_{\rm w}$ of the stationary Stokes corner solution. In the notation of \eqref{euler} this solution is
\begin{equation}\label{wedgephys}
 \eta_{\rm w}(\xi)=-|\xi|/\sqrt3,\qquad
 \phi_{\rm w}(\xi,y)=-\tfrac23\sqrt g\,\im\bigl((-y+\ii\xi)^{3/2}\bigr),
\end{equation}
where $y\le\eta_{\rm w}(\xi)$ and the power is positive on the positive real axis. The potential is harmonic in the fluid. On the two open rays $\partial_n\phi_{\rm w}=0$ and $|\nabla\phi_{\rm w}|^2=-2gy$, so \eqref{euler} holds away from the vertex. The difficulty in the conjecture is to deduce this asymptotic geometry from the equations for an extreme wave.
A rigorous proof has not
been given until 1982, when Amick, Fraenkel and Toland \cite{AFT}
and Plotnikov \cite{plotnikov} proved the conjecture independently.
Varvaruca and one of the authors \cite[Theorems~A and~B]{VW} gave a proof in physical variables, dispensing with several of the hypotheses in \cite{AFT,plotnikov} and analysing degenerate stagnation points as well. 

Our question here is whether a smooth surface can develop this corner at a strict backward time-space maximum of the surface. We use \eqref{wedgephys} both to prescribe the behavior at infinity and to describe the limit at the singular time. Convergence to $\eta_{\rm w}$ alone would also allow a corner present at every earlier time, even if the wave is not stationary. For instance, for any constant speed $u\in\R$ the pair
\[
 \eta_{\rm w}(\xi-ut),\qquad
 \phi_{\rm w}(\xi-ut,y)+u\xi-u^2t/2
\]
solves \eqref{euler} off its moving vertex, and $\|\eta_{\rm w}(\cdot-ut)-\eta_{\rm w}\|_\infty=|ut|/\sqrt3$. We require bounded curvature everywhere on the free surface at each earlier time.

The evolution of a corner already present in the initial surface is an interesting problem: C\'ordoba, Enciso and Grubic \cite{CEG23} established local well-posedness for symmetric interfaces with cusps and corners of variable angle in the absence of gravity. Their subsequent work \cite[Theorems~1.1, 1.2 and~5.1]{CEG26} allows gravity and removes the symmetry assumptions. For suitable initial data with a corner they obtain a finite-time alternative. Either the interface intersects itself away from the corner or a weighted Sobolev norm becomes unbounded. The alternative leaves open which singularity occurs.

There are also constructions in which a corner forms from a smooth surface. For capillary waves, Carballeira, Castro-L\'opez, Garc\'ia-Ju\'arez, G\'omez-Serrano and Pasquariello \cite[Theorem~1.1 and Corollary~1.2]{CCGGP} construct self-similar solutions with angles close to $\pi$ and length scale $(T-t)^{2/3}$, where $T$ is the singular time. Their Corollary~1.4 treats the reverse evolution from a corner at rest. Without surface tension, Shao, Wei and Zhang \cite[Theorem~1.1]{SWZ} construct two exactly self-similar solutions for zero gravity. Their fluid angles are approximately $46.88^\circ$ and $49.60^\circ$. For each admissible profile their Theorem~1.2(1) gives finite-energy solutions with analytic initial interface and velocity, allowing positive gravity. The approach to the profile in that theorem is asymptotically self-similar \cite[Remark~1.3]{SWZ}. 
However, their corner formation is not a singularity formation
at a point of greatest height, as in their self-similar solution the corner point
is {\em not} a backward time-space maximum of the surface. 

Near a point of greatest height,
an important indication that the dynamics may be
considerably more subtle than suggested by self-similar scaling
was given by Wilkening \cite[\mbox{Figures~4 and~5}]{Wilkening}.
In numerical computations of large-amplitude standing gravity
waves he observed oscillatory structures near the crest and a
breakdown of self-similarity. 

As to the angle, crests with angles around $120^\circ$ have been observed in experiments:
Miller \cite[Experimental procedure and Table~2]{Miller72} studied periodic progressive waves in the laboratory at an intermediate depth of $0.311$ wavelengths. For the highest unbroken waves he measured the apparent interior crest angle between the nearly straight flanks outside the rounded apex. At surface tensions of $74$, $53$ and $40\,\mathrm{mN/m}$ he reported angles of $129^\circ$, $123^\circ$ and $116^\circ$, respectively. Each value is the mean of the three smallest measurements. McAllister, Pizzo, Draycott and van den Bremer \cite[Figures~5(c) and~7]{McAllisterEtAl23} simulated unsteady focused wave groups in deep water. Their results suggest that, for the steepest non-breaking waves, the maximum magnitude of the local slope on the forward face approaches $1/\sqrt3$. 
These studies are not on singularity {\em formation} but they are still suggestive, since in nature,
any traveling crest must have been formed at some point in time.

In this paper we prove existence of a smooth gravity wave developing the $120^\circ$ Stokes corner with the limiting velocity field $\nabla\phi_{\rm w}$ of \eqref{wedgephys}. The point $(t,\xi)=(0,0)$ is a strict backward time-space maximum in the sense of \eqref{eq:strictmax}.
At the invariant gravity scale $g|t|^2$, the rescaled surface converges
uniformly to the stationary Stokes wedge. The rounding of the crest,
however, is {\em neither asymptotically self-similar nor discretely
self-similar on any power-law scale}. The length scale of the rounding
decays exponentially in $1/|t|$, with leading-order oscillations of
nonvanishing relative amplitude. More precisely, as $t\uparrow 0$,
\begin{equation}\label{eq:introheight}
 \eta(t,\xi)
 =L(t)\,\eta_*\!\left(\frac{\xi}{L(t)}\right)+o\bigl(L(t)\bigr)
\end{equation}
uniformly for $\xi/L(t)$ in compact sets. Here $(\eta_*,f_*)$ is the
normalized stationary wave of Theorem~\ref{steadyunique} at unit gravity.
The height $\eta_*:\R\to\R$ is even with $\eta_*''(0)=-1$.
For $\Omega_*=\{(X,Y):Y<\eta_*(X)\}$ the potential $f_*:\overline{\Omega_*}\to\R$
satisfies $\partial_X f_*>0$ throughout $\overline{\Omega_*}$.
The length $L(t)>0$ satisfies
\begin{equation}\label{eq:introrate}
 L(t)=|t|^4\exp\!\left(-\frac{c}{|t|}\right)
 \left(F\!\left(\frac{1}{|t|}\right)+o(1)\right),
\end{equation}
where $c>0$ and $F:\R\to(0,\infty)$ is a nonconstant real analytic {\em periodic} function.

For $t<0$ sufficiently close to zero, the maximum slope magnitude on each
side of the origin \emph{overshoots} the value $1/\sqrt3$ on the limiting
rays in \eqref{wedgephys}. Indeed, by \eqref{globalmain},
\[
 \sup_{\xi\in\R}
 \left|\partial_\xi\eta(t,\xi)-\eta_*'\!\left(\frac{\xi}{L(t)}\right)\right|
 = O\!\left(\e^{-c/(2|t|)}\right)\qquad(t\uparrow0).
\]
The spatial oscillations of $\eta_*(X)+X/\sqrt3$ for $X>0$ imply that
$-\eta_*'(X)>1/\sqrt3$ somewhere. As shown in \eqref{eq:wingderivatives}
of \S\ref{reconstruct}, both maxima tend to $\max_{X>0}(-\eta_*'(X))$.
The approximation in Section~S1 of the numerical supplement gives
about $0.586197$ for this limit, or $1.53\%$ above $1/\sqrt3$.

Let us stress that the result and mechanism of the proof naturally select out both {\em oscillation and the
Stokes angle} of $120^\circ$, and this suggests they may play an important role for further studies of singularity dynamics. We do not, however, assert any form of uniqueness for our construction in this work.

\subsection{Formation of the Stokes corner}\label{mainstatement}

At time $t<0$, for a length $d=d(t)>0$, define the rescaled height
$\eta^{[d]}:\R\to\R$ by $\eta^{[d]}(X)=\eta(t,dX)/d$.
For the graph oriented towards increasing $\xi$ put
\begin{equation}\label{eq:introcurv}
 \kappa(t,\xi)=\frac{\eta_{\xi\xi}(t,\xi)}{(1+\eta_\xi(t,\xi)^2)^{3/2}},
 \qquad K_{\max}(t)=\sup_{\xi\in\R}|\kappa(t,\xi)|.
\end{equation}

\filbreak
\begin{thm}\label{overview}
\resultnav{Theorem \thethm. Formation of the Stokes corner}
Fix $g>0$ and a time unit $\tau_0>0$. There exist $t_0<0$,
a solution $(\eta,\phi,P)$ of \eqref{euler} on $[t_0,0)$, a smooth
function $L:[t_0,0)\to(0,\infty)$ and a nonconstant real analytic function
$F:\R\to(0,\infty)$ of period $1/\tau_0$ such that \eqref{eq:introrate}
holds with $c=\pi\tau_0/\omega$, where $\omega$ is given by \eqref{eq:omega}.
The solution is smooth up to the free surface, with $\eta_\xi$ uniformly
bounded. At each fixed $t\in[t_0,0)$,
\begin{equation}\label{eq:introends}
 \eta(t,\xi)-\eta_{\rm w}(\xi)\to0,\qquad
 \phi(t,\xi,\eta(t,\xi))-\phi_{\rm w}(\xi,\eta_{\rm w}(\xi))\to0
 \quad (|\xi|\to\infty).
\end{equation}
As $t\uparrow0$, $\eta(t,\cdot)$ converges uniformly on $\R$ to
$\eta_{\rm w}$ and $\nabla\phi(t,\cdot)$ converges to $\nabla\phi_{\rm w}$
in $C^\infty$ on compact subsets of $\{y<\eta_{\rm w}(\xi)\}$.
Extending the height by $\eta(0,\xi)=\eta_{\rm w}(\xi)$, we have
\begin{equation}\label{eq:strictmax}
 \eta(t,\xi)<\eta(0,0)=0
 \qquad\bigl((t,\xi)\in[t_0,0]\times\R,\ (t,\xi)\ne(0,0)\bigr).
\end{equation}

The maximum $K_{\max}(t)$ is finite for every $t\in[t_0,0)$ and
increases strictly to infinity for $t$ sufficiently close to zero.
As $t\uparrow0$,
\begin{equation}\label{eq:introcrest}
 \eta^{[L]}\longrightarrow\eta_*\quad\text{in }C^2_{\rm loc}(\R),
 \qquad L(t)K_{\max}(t)\longrightarrow1 .
\end{equation}
On compact subsets of $\Omega_*$ we have
$(\nabla\phi)(t,LX,LY)/\sqrt{gL}\to-\nabla f_*(X,Y)$ in $C^\infty$.
For every $d=d(t)>0$ with $L(t)/d(t)\to0$, including $d=g|t|^2$,
\begin{equation}\label{eq:introwedge}
 \|\eta^{[d]}-\eta_{\rm w}\|_{L^\infty(\R)}\longrightarrow0,\qquad
 d(t)K_{\max}(t)\longrightarrow\infty .
\end{equation}
For every $\rho>0$ and every positive integer $N$, the surface intersects
each limiting ray at least $N$ times in $0<|\xi|<\rho$ for all $t$
sufficiently close to zero.
\end{thm}

\subsection{Structure of the proof}\label{sec:proofguide}
The \hyperref[pf:main]{proof} of Theorem~\ref{main} in \S\ref{reconstruct} rests on three results.
Theorem~\ref{th:clock} determines the length $L(t)$,
Theorem~\ref{Pflat} gives an approximate solution at this length, and
Theorem~\ref{newtontheorem} corrects it to an exact solution.
The main difficulty in the last step is to invert the linearized equations
uniformly as the crest sharpens. This is where we use Paper~II.

\smallskip\noindent\textbf{Determination of $L(t)$ by matching.}
Theorem~\ref{steadyunique} in \S\ref{sec:crest} gives the stationary wave
$(\eta_*,f_*)$ that describes the surface and the flow at distances of
order $L(t)$ from the origin. Far from its crest the stationary surface
approaches each limiting ray with the oscillations predicted by
Longuet-Higgins and Fox \cite[(4.9)--(4.14)]{LF}.
In \S\ref{nonvanish} we differentiate the family of dilates of this wave.
Proposition~\ref{dilationmode} shows that the coefficient $B_*$ in
\eqref{Bstarintro} is nonzero. Thus the leading oscillation of
$(\eta-\eta_{\rm w})/L$ in \eqref{spacelaw} has phase
$\omega\log r+\alpha_0$, where $r=|\xi|/(aL)$, $a=\sqrt3/2$,
$\omega>0$ solves \eqref{eq:omega} and $\alpha_0=\arg(-\ii\omega B_*)$
modulo $2\pi$.

At larger distances we linearize about the Stokes sector.
Let $R$ denote the distance to the vertex. Theorem~\ref{Zwedgeverdict}
in \S\ref{ch:sector} relates the coefficients of $R^{\pm\ii\omega}$
in the Laplace transform of the solution. Inverting the transform
expresses the complex coefficient $\mathcal B_0$ in \eqref{eq:Zcoefs}
in terms of a real function $M_0$ of time. In \S\ref{sec:clock}
we match the expansion at the vertex to that of the rescaled stationary
potential at infinity. In the units \eqref{eq:matchingunits} this gives
$\mathcal B_0=B_*L^{3/2-\ii\omega}$. The condition that the resulting
expression for $M_0$ in \eqref{history} be real gives an equation for $L$.
Theorem~\ref{th:clock} solves it and gives the expansion \eqref{eq:vseries}
with periodic coefficients in $x=\tau_0/|t|$, whence \eqref{eq:introrate}.

\smallskip\noindent\textbf{Approximation to arbitrary order.}
In constructing successive corrections to a rescaled stationary
solution we follow Krieger, Schlag and Tataru
\cite[Theorem~2.1 and its proof]{KST} and Donninger, Huang, Krieger and
Schlag \cite[Theorem~1.1 and Proposition~2.1]{DH}. In the latter work
the prescribed scale has a factor periodic in logarithmic time. For a
related matching argument for the quintic wave equation see Pillai
\cite[Theorem~1.1, Remark~3 and \S\S4.6--4.8]{Pillai}.

In \S\ref{ch:affine} we write the equations for the graph and the
boundary value of the potential. The estimates for harmonic extension
in \S\ref{ch:harmonic} control the change in these equations when the
graph varies. At each order in \S\ref{ch:trial} we use the stationary
inverse of Theorem~\ref{th:C} near the crest and the time-dependent
sector inverse of Theorem~\ref{Zwindows} farther out. The inhomogeneous
matching problem of \S\ref{sec:clock} now determines how to join the
corrections. Summing them gives a single approximate solution whose
residual tends to zero at every derivative order with arbitrarily large
time weights (Theorem~\ref{Pflat}).

\smallskip\noindent\textbf{The linear estimate.}
Theorem~\ref{inversetheorem} states the right inverse
estimate needed for Newton iteration. Its proof occupies
\S\S\ref{ch:linear}--\ref{ch:interior}.
In \S\ref{Dstatement} we obtain a weak solution by duality from the
adjoint estimate of Theorem~\ref{adjointthm}. To prove the latter
we first need the uniform estimates of Proposition~\ref{Rfreq} for the stationary equations at real frequencies.
In the contradiction argument in \S\ref{Rescape}, a fixed nonzero
limiting frequency would give a nonzero outgoing solution.
Proposition~\ref{steadydata} verifies the hypotheses of Paper~II after
rescaling to unit crest speed. The main theorem of Paper~II
\cite[Theorem~1.1]{NRpaper} excludes this solution in
Corollary~\ref{Rfixednonzero}.

When the frequency tends to zero, a sequence can concentrate on annuli
receding to infinity in the stationary coordinates. Rescaling these
annuli gives a sector problem. The dilation solution of \S\ref{nonvanish}
imposes a relation between the two coefficients at the vertex.
Corollary~\ref{sectorend} then excludes a nonzero outgoing limit.
There remains a time-dependent limit in \S\ref{ch:adjoint}. The sector
relation \eqref{Zresponse} and the phase imposed by the moving crest
reduce this limit to the scalar equation \eqref{Rscalar}. After regularization the
lower bound \eqref{Rlower} forces the limiting solution to vanish.
This proves Theorem~\ref{adjointthm}.

\smallskip\noindent\textbf{Paper~II and the numerical supplement.}
Paper~II reduces the uniqueness question by symmetry to real frequencies
$k>0$. For $k\ge1/2$ the estimates of \S\S6--7 give Theorem~2.6 of
that paper independently of the supplement. For $0<k<1/2$ the conserved
current of \S6 shows that the two outgoing coefficients at the right
end have equal modulus. If both vanish, the solution decays at both
ends and Theorem~8.1 of Paper~II gives uniqueness. Otherwise \S9
combines the solution with its reflected conjugate and applies the lower bound
for a real quadratic form in Theorem~5.8 of Paper~II.

The two arguments for $0<k<1/2$ use the four estimates stated in
\S5 of Paper~II. The numerical supplement proves them using only
stationary data, the estimates in \S\S3--4 of Paper~II and the definitions
in its \S5. Sections~S1 and~S2 give the scalar and integral kernel bounds
used in the case of decay at both ends. Section~S3 bounds the exterior
coefficients needed in the reflection argument.
Sections~\mbox{S4--S7} control the approximation errors in the quadratic
form and reduce the remaining lower bound to the verification of
positive definiteness for $24$ matrices.

\smallskip\noindent\textbf{Passage to the exact solution.}
In \S\ref{ch:interior} we first recover derivatives of the weak
solution of \S\ref{ch:linear} on intervals depending on the order of
differentiation. Propagating the estimates to a common interval gives
one smooth solution satisfying all the estimates of
Theorem~\ref{inversetheorem}. In \S\ref{ch:iteration} we start with
the approximation of Theorem~\ref{Pflat} and apply this inverse at
successive stages of a Newton iteration with smoothing.
Theorem~\ref{newtontheorem} gives convergence to a solution of the
boundary equations. Finally in \S\ref{reconstruct} we recover the
velocity potential and pressure, verify \eqref{euler} and derive
the estimates of Theorem~\ref{main}. The \hyperref[pf:overview]{deduction}
of Theorem~\ref{overview} is in \S\ref{fullstatement}.

\endgroup
\clearpage
\section{The stationary wave and its asymptotics}\label{sec:crest}
We set gravity equal to one. The profile at the crest is a stationary solution of a free boundary problem. We first describe it in physical coordinates, then use the velocity potential as a coordinate on the unknown surface.

\begin{defn}[Stationary wave]\label{steadyclass}
The unknowns are a surface height $\eta$ and a velocity potential $f$. Let $\eta:\R\to\R$ be smooth, even and strictly decreasing on $[0,\infty)$, with
\begin{equation}\label{eq:steadyends}
 \sup_{X\in\R}|\eta'(X)|<\infty,\qquad
 \lim_{|X|\to\infty}\left(\eta(X)+\frac{|X|}{\sqrt3}\right)=0 .
\end{equation}
Define the fluid domain $\Omega_\eta\subset\R^2$, its boundary $\Gamma_\eta$ and the outward unit normal at $(X,\eta(X))$ by
\begin{equation}\label{eq:steadygraph}
 \Omega_\eta=\{(X,Y):Y<\eta(X)\},\quad
 \Gamma_\eta=\partial\Omega_\eta,\quad
 n(X)=\frac{(-\eta'(X),1)}{\sqrt{1+\eta'(X)^2}} .
\end{equation}
For a function $u$ on $\overline{\Omega_\eta}$ write $\gamma_\eta u(X)=u(X,\eta(X))$ and, when $u$ is differentiable up to the boundary, $\partial_n u(X,\eta(X))=n(X)\cdot(\gamma_\eta\nabla u)(X)$.

Let $f:\overline{\Omega_\eta}\to\R$ be smooth up to $\Gamma_\eta$. We call $(\eta,f)$ a stationary wave if the pair solves
\begin{equation}\label{eq:steadyphys}
 \Delta f=0\quad\text{in }\Omega_\eta,\qquad
 \partial_n f=0,\quad \tfrac12|\gamma_\eta\nabla f|^2+\eta=0
       \quad\text{on }\Gamma_\eta
\end{equation}
and satisfies
\begin{equation}\label{eq:steadyorientation}
 f(-X,Y)=-f(X,Y),\qquad \partial_Xf(X,Y)>0
                    \quad ((X,Y)\in\overline{\Omega_\eta}).
\end{equation}
The sign of $\partial_X f$ selects rightward flow at the surface. We require it to be positive in the entire fluid as well. The pressure $\mathcal P:\overline{\Omega_\eta}\to\R$ is given by $\mathcal P(X,Y)=-Y-\tfrac12|\nabla f(X,Y)|^2$, so $\gamma_\eta\mathcal P=0$ by \eqref{eq:steadyphys}.

For the graph oriented towards increasing $X$, the signed curvature is
\begin{equation}\label{eq:steadycurv}
 \kappa_\eta(X)=\frac{\eta''(X)}{(1+\eta'(X)^2)^{3/2}} .
\end{equation}
We call a wave \emph{normalized} if $\kappa_\eta(0)=-1$. We denote such a pair by $(\eta_*,f_*)$ and write $\Omega_*=\Omega_{\eta_*}$, $\gamma_*=\gamma_{\eta_*}$ and $\kappa_*=\kappa_{\eta_*}$.
\end{defn}

\begin{lem}[Physical dilation]\label{physicaldilation}
For any stationary wave $(\eta,f)$ and any $\ell>0$, the pair
\begin{equation}\label{eq:dilatewave}
 \eta_\ell(X)=\ell\eta(X/\ell),\qquad
 f_\ell(X,Y)=\ell^{3/2}f(X/\ell,Y/\ell)
 \quad\big((X,Y)\in\ell\overline{\Omega_\eta}\big)
\end{equation}
is a stationary wave with $\kappa_{\eta_\ell}(X)=\ell^{-1}\kappa_\eta(X/\ell)$. If $\kappa_\eta(0)\ne0$, precisely $\ell=|\kappa_\eta(0)|$ gives the normalization in Definition~\ref{steadyclass}.
\end{lem}
\begin{proof}
For $z=(X,\eta(X))\in\Gamma_\eta$, the normal at $\ell z$ is the original normal at $z$. Since $\nabla f_\ell(\ell z)=\sqrt\ell\,\nabla f(z)$, the two terms in the Bernoulli equation both acquire the factor $\ell$. The other equations in \eqref{eq:steadyphys} and the conditions \eqref{eq:steadyends}, \eqref{eq:steadyorientation} are preserved. Differentiating $\eta_\ell$ gives the curvature formula. At the maximum $X=0$ the curvature is nonpositive.
\end{proof}

We identify $(X,Y)\in\R^2$ with $z=X+\ii Y$. For nonnegative quantities write $A\lesssim B$ if $A\le C B$ with a constant independent of the displayed variables, and $A\asymp B$ if $A\lesssim B$ and $B\lesssim A$.

\begin{lem}[Growth of the velocity]\label{physicalgrowth}
For every stationary wave of Definition~\ref{steadyclass},
\begin{equation}\label{eq:steadybranch}
 \partial_X f(z)\asymp|\nabla f(z)|\asymp(1+|z|)^{1/2}
       \qquad(z\in\overline{\Omega_\eta}) .
\end{equation}
The constants may depend on the wave.
\end{lem}
\begin{proof}
The holomorphic function $W=f_X-\ii f_Y$ has positive real part by \eqref{eq:steadyorientation}. On $\Gamma_\eta$ the velocity is tangent to the graph, so
\[
 \arg W=-\arctan\eta',\qquad |W|^2=-2\eta .
\]
Here $\arg W\in(-\pi/2,\pi/2)$. In particular $\eta(0)<0$, and $\Omega_\eta$ lies below $Y=0$.

A harmonic function on $\Omega_\eta$, continuous up to the boundary and bounded above, is bounded by its boundary supremum. Indeed subtract $\varepsilon\re(1+\ii z)^{1/2}$, using the principal square root. This positive barrier tends uniformly to infinity as $|z|\to\infty$ in the lower half-plane. Apply the maximum principle on bounded truncations and let $\varepsilon\downarrow0$. Applying this argument to $\pm\arg W$ gives $|\arg W|\le\arctan\|\eta'\|_\infty<\pi/2$, proving the first comparison in \eqref{eq:steadybranch}.

For the second, set $G=\log W-\tfrac12\log(1+\ii z)$ with the principal logarithms. Its imaginary part is bounded by a constant $B$. On $\Gamma_\eta$, \eqref{eq:steadyends} and $|W|^2=-2\eta$ give $|\re G|\le C$. For $\delta>0$ the two harmonic functions
\[
 \re(\pm G-\delta G^2)
   =\pm\re G-\delta(\re G)^2+\delta(\im G)^2
\]
are bounded above by $1/(4\delta)+\delta B^2$ in the fluid and by $C+\delta B^2$ on the boundary. The same maximum principle and then $\delta\downarrow0$ give $|\re G|\le C$ throughout. Exponentiation proves the claim.
\end{proof}

\begin{defn}[Complex potential]\label{boundarydata}
For a stationary wave $(\eta,f)$ a stream function is a smooth $\chi:\overline{\Omega_\eta}\to\R$ satisfying
\begin{equation}\label{eq:stream}
 \chi_X=-f_Y,\qquad \chi_Y=f_X,\qquad \chi|_{\Gamma_\eta}=0 .
\end{equation}
Its complex potential is $\Phi:\overline{\Omega_\eta}\to\C$, $\Phi(z)=f(X,Y)+\ii\chi(X,Y)$. Write $\zeta=p+\ii v$ with $p,v\in\R$ for a point of the potential plane. Thus $p=f(X,Y)$ and $v=\chi(X,Y)$ at $\zeta=\Phi(z)$. Set $\C_-=\{\zeta\in\C:\im\zeta<0\}$.
\end{defn}

\begin{lem}[The potential as a global coordinate]\label{globalpotential}
The stream function in \eqref{eq:stream} exists and is unique. The map $\Phi:\overline{\Omega_\eta}\to\overline{\C_-}$ is a smooth bijection with smooth inverse, conformal in the interior. It takes the crest to $0$.
\end{lem}
\begin{proof}
The graph domain is simply connected and $\Delta f=0$. Hence $\chi$ exists up to a constant. Its tangential derivative vanishes by \eqref{eq:steadyphys}, so the boundary condition fixes the constant. Oddness gives $f(0,\eta(0))=0$.
By \eqref{eq:stream} and Lemma~\ref{physicalgrowth}, $\chi_Y=f_X\ge c>0$. For each $X\in\R$ and $v\le0$ there is therefore exactly one $Y=Y_v(X)\le\eta(X)$ with $\chi(X,Y)=v$. Along this graph
\[
 \frac{\dd}{\dd X} f(X,Y_v(X))=\frac{|\nabla f|^2}{f_X}\ge c .
\]
Thus $p$ ranges bijectively over $\R$ on each level. Since $\Phi'=f_X-\ii f_Y$ never vanishes, the inverse is smooth up to the boundary.
\end{proof}

\begin{defn}[Velocity and angle in the potential plane]\label{potvelocity}
For a stationary wave $(\eta,f)$ with complex potential $\Phi$, let $Z$ be its inverse map. Define the complex velocity $U:\overline{\C_-}\to\{w\in\C:\re w>0\}$ by
\begin{equation}\label{eq:physicalvelocity}
 Z=\Phi^{-1}:\overline{\C_-}\to\overline{\Omega_\eta},\qquad
 U(\zeta)=\frac1{Z'(\zeta)}=(f_X-\ii f_Y)(Z(\zeta)).
\end{equation}
Here $Z'$ denotes complex differentiation in $\zeta$, with the boundary value taken from below. Write $X(p)=\re Z(p)$ for $p\in\R$, so $Z(p)=X(p)+\ii\eta(X(p))$. Define the speed and angle on the surface by
\begin{equation}\label{eq:angledef}
 q(p)=|U(p)|>0,\qquad
 \Theta(p)=\arg U(p)=-\arctan\eta'(X(p))\in(-\pi/2,\pi/2).
\end{equation}
The angle of the rightward tangent to $\Gamma_\eta$ at $Z(p)$, measured counterclockwise from the positive $X$ axis, is $-\Theta(p)$. The last equality in \eqref{eq:angledef} follows from $\partial_n f=0$ and $f_X>0$.
\end{defn}

On $\R$ we use the Fourier transform
$\widehat b(\xi)=(2\pi)^{-1/2}\int_\R \e^{-\ii p\xi}b(p)\dd p$,
initially for Schwartz functions $b:\R\to\C$. For $s\in\R$ the space $H^s(\R)$ consists of tempered distributions with $\|b\|_{H^s}=\|(1+\xi^2)^{s/2}\widehat b\|_{L^2_\xi}<\infty$. Write $|D_p|$, or simply $|D|$, for the Fourier multiplier $|\xi|$. For $b\in L^1(\R,(1+p^2)^{-1}\dd p)$ we use the distribution defined by the bilinear pairing
\[
 \langle |D_p|b,\varphi\rangle=\int_\R b(p)(|D_p|\varphi)(p)\dd p
 \qquad(\varphi\in C_c^\infty(\R)).
\]
Indeed $|D_p|\varphi=O_\varphi((1+|p|)^{-2})$ by two integrations by parts on each frequency half-line.

\begin{defn}[Hilbert transform]\label{fourierconv}
Let $b:\R\to\C$ be continuously differentiable. Assume either $b(p)=O(|p|^{-\delta})$ as $|p|\to\infty$ for some $\delta>0$, or $b(-p)=b(p)$ and $|b(p)|\lesssim\log(2+|p|)$. Define
\begin{equation}\label{eq:Hconv}
 \HH b(x)=\frac1\pi\lim_{R\to\infty}\lim_{\varepsilon\downarrow0}
    \int_{\substack{|y|<R\\|y-x|>\varepsilon}}\frac{b(y)}{x-y}\,\dd y .
\end{equation}
The outer limit pairs $y$ with $-y$. On $L^2(\R)$ we take $\widehat{\HH b}(\xi)=-\ii\sgn(\xi)\widehat b(\xi)$.
\end{defn}

For $b\in L^1(\R,(1+y^2)^{-1}\dd y)$ write $\operatorname{Pois}b$ for the lower half-plane Poisson integral
\[
 (\operatorname{Pois}b)(x+\ii v)=\frac1\pi\int_\R
          \frac{-v\,b(y)}{(x-y)^2+v^2}\dd y,\qquad v<0 .
\]
\begin{lem}[Conjugation in the lower half-plane]\label{pairedH}
For real $b$ as in Definition~\ref{fourierconv}, define
\begin{equation}\label{eq:analyticPoisson}
 \mathcal A b(\zeta)=\frac{\ii}{\pi}\lim_{R\to\infty}
      \int_{-R}^{R}\frac{b(y)}{y-\zeta}\,\dd y,\qquad \zeta\in\C_- .
\end{equation}
Then $\mathcal A b$ is holomorphic with $\re\mathcal A b=\operatorname{Pois}b$ and
\begin{equation}\label{eq:conjtrace}
 \lim_{v\uparrow0}\mathcal A b(x+\ii v)=b(x)-\ii\HH b(x).
\end{equation}
If $b$ is even then $\HH b(0)=0$ and for $x>0$
\begin{equation}\label{eq:pairedH}
 -\HH b(x)=\frac{2x}{\pi}\pv\int_0^\infty\frac{b(y)}{y^2-x^2}\dd y
 =\frac1\pi\int_0^\infty\log\left|\frac{x+y}{x-y}\right| b'(y)\dd y .
\end{equation}
The last integral is improper at infinity.
\end{lem}
\begin{proof}
For even $b$ the paired kernel in \eqref{eq:analyticPoisson} is $2\zeta/(y^2-\zeta^2)$, so the integral converges locally uniformly. For $b(p)=O(|p|^{-\delta})$ absolute convergence suffices. At $\zeta=x+\ii v$ the real and imaginary kernels are
\[
 \frac{-v}{\pi((x-y)^2+v^2)},\qquad
 \frac{y-x}{\pi((x-y)^2+v^2)} .
\]
The first is the Poisson kernel. For the second, subtract $b(x)$ on $|y-x|<1$ and pass to the limit by local differentiability and the same tail estimate. This gives \eqref{eq:conjtrace}. Pairing the two halves of \eqref{eq:Hconv} gives the first identity in \eqref{eq:pairedH}. For the second integrate by parts using
\[
 \partial_y\log|(x+y)/(x-y)|=1/(x+y)+1/(x-y).
\]
The endpoint contribution at infinity is $O_x(\log y/y)$, the one at zero vanishes, and the two terms at $x\pm h$ differ by $O_x(h|\log h|)$.
\end{proof}

\begin{defn}[Equation on the half-line]\label{halflinepair}
On the right of the crest we write $x=p>0$. For a wave define the real function $P$ and the constant $m$ by
\begin{equation}\label{eq:steadyP}
 P(p)=q(p)^3/3\quad(p\in\R),\qquad m=\sin(\pi/12)>\tfrac14 .
\end{equation}
The unknowns of the half-line problem are an even $P\in C^1(\R;(0,\infty))$ and an odd $\Theta\in C(\R;(-\pi/2,\pi/2))$. We recover $q=(3P)^{1/3}$ from $P$. The equations are
\begin{equation}\label{eq:nek}
 P'(x)=\sin\Theta(x),\qquad
 3\pi\Theta(x)=\int_0^\infty \log\left|\frac{x+y}{x-y}\right|
                        \frac{P'(y)}{P(y)}\dd y,\qquad x>0 .
\end{equation}
We specify $P(0)>0$ separately.
\end{defn}

\begin{lem}[Reduction of the free boundary equations]\label{reducesteady}
For a stationary wave, $P,\Theta$ in \eqref{eq:steadyP}, \eqref{eq:angledef} are smooth, respectively even and odd, and satisfy \eqref{eq:nek}. Moreover
\begin{equation}\label{eq:potcorrespondence}
 P(p)\asymp 1+|p|,\qquad \Theta=-\HH\log q,\qquad
 Z(0)=-\ii q(0)^2/2 .
\end{equation}
The functions $P,\Theta$ determine the wave uniquely.
\end{lem}
\begin{proof}
On the surface $p=\gamma_\eta f(X)$ and $\dd p=q\,\dd s$ for arclength $s$ increasing with $X$. Thus $p$ is odd in $X$, and symmetry gives the two parity assertions. By \eqref{eq:steadyends} and \eqref{eq:steadyphys},
$q^2=-2\eta(X)\asymp1+|X|$ and $\dd s/\dd X\asymp1$. Hence $|p|\asymp |X|(1+|X|)^{1/2}$ and $P(p)\asymp1+|p|$. The crest value follows from $X(0)=0$.

We claim that $\log U=\mathcal A(\log q)$ with the logarithm real at the crest. In the proof of Lemma~\ref{globalpotential}, $f(0,Y_v(0))=0$. The two lower derivative bounds there give $|X|\lesssim|p|$ and $0\le\eta(X)-Y\lesssim|v|$, so $|Z(\zeta)|\lesssim1+|\zeta|$. By \eqref{eq:steadybranch}, $\log|U|$ has at most logarithmic growth. The Poisson extension of $\log q$ has the same growth by scaling the Poisson kernel. Their difference vanishes on the line and is zero by odd reflection and sublinear growth. Both imaginary parts vanish at the crest. Lemma~\ref{pairedH} now gives $\Theta=-\HH\log q$ and the second equation in \eqref{eq:nek}.

Finally $\im Z(p)=-q(p)^2/2$ by Bernoulli, while $Z'=q^{-1}(\cos\Theta-\ii\sin\Theta)$ there. Differentiating gives $q^2q'=\sin\Theta$. The formula for $\log U$ recovers $Z$ by integration of $1/U$ from $Z(0)$, and $f=\re Z^{-1}$.
\end{proof}

Equation \eqref{eq:nek} is McLeod's boundary-layer equation. With $P(0)=1$ the denominator in its integral is $P(y)=1+\int_0^y\sin\Theta(t)\dd t$. See Byatt-Smith \cite[preprint, (1.1a) and the discussion before (1.6)]{BS} and, up to dilation, Li and Yang \cite[\S\S3.3--3.5]{LY}. For the older periodic equation of Nekrasov and its logarithmic kernel see Kuznetsov \cite[(15)--(16)]{NK}.

\begin{thm}[Existence in the potential coordinate]\label{th:crest}
\resultnav{Theorem \thethm. Existence in the potential coordinate}
There exists a smooth pair $(P,\Theta)$ as in Definition~\ref{halflinepair} solving \eqref{eq:nek} with $P(0)=1$, $0<\Theta(x)<\pi/2$ and $P(x)\ge\max(1,mx)$ for $x>0$, and $\Theta'(0)>0$. It determines a conformal map $Z$ from $\C_-$ onto a graph domain and a solution $f=\re Z^{-1}$ of \eqref{eq:steadyphys} with \eqref{eq:steadyorientation}. For $U=1/Z'$ and $A_n(p)=-\partial_n\mathcal P(Z(p))$, one has on $\R$
\begin{equation}\label{eq:pressure}
 V(p):=\frac{\cos\Theta(p)}{3P(p)}-\Theta'(p)>0,\quad
 (\re U)'=V\im U,\quad A_n=3P V .
\end{equation}
\end{thm}

The \hyperref[pf:th:crest]{proof} of Theorem~\ref{th:crest} constructs a solution with $q(0)=1$, hence $P(0)=1/3$. We record how to pass between that scale, $P(0)=1$ and $\kappa_\eta(0)=-1$.
\begin{lem}[Dilation in the potential coordinate]\label{crestscale}
For each $c>0$ and solution of \eqref{eq:nek}, the pair
\begin{equation}\label{eq:Pscale}
 P^{[c]}(x)=cP(x/c),\qquad \Theta^{[c]}(x)=\Theta(x/c)
\end{equation}
solves the same system. For a physical wave this is \eqref{eq:dilatewave} with $\ell=c^{2/3}$.
Let $\Theta_1$ denote the angle function of a wave scaled to $P(0)=1$, and suppose $\Theta_1'(0)>0$. If $K_c$ denotes the absolute curvature at the crest after rescaling to $q(0)=1$, and $q_*(0)$ denotes the crest speed after normalization to $\kappa_*(0)=-1$, then
\begin{equation}\label{eq:Kc}
 K_c=3\Theta_1'(0),\qquad q_*(0)^2=K_c .
\end{equation}
\end{lem}
\begin{proof}
Changing $y$ to $cy$ in the integral gives \eqref{eq:nek} for the new pair. By Lemma~\ref{physicaldilation}, \eqref{eq:dilatewave} multiplies potential by $\ell^{3/2}$ and speed by $\sqrt\ell$, giving \eqref{eq:Pscale}. Since $\dd p=q\,\dd s$ and the tangent angle is $-\Theta$, the signed curvature is $-q\Theta'$. Taking $c=1/3$ gives unit speed and $(\Theta_1^{[1/3]})'(0)=3\Theta_1'(0)$. The next length factor is $K_c$ by Lemma~\ref{physicaldilation}, which proves the speed formula.
\end{proof}

\begin{defn}[A family of boundary moduli]\label{probdata}
Fix $\epsilon\in[0,1]$. Let $F$ be a Borel probability measure on $[0,\infty]$, identified with $[0,1]$ by $r\mapsto r/(1+r)$ and $\infty\mapsto1$. We use weak convergence of measures on this compact interval. Define $S_F:[0,\infty)\to[1,\infty)$ by
\begin{equation}\label{eq:SF}
 S_F(x)=1+\epsilon x+\int r\log(1+x^2/r^2)\dd F(r).
\end{equation}
The integrand is zero at both endpoints by continuity. We suppress $\epsilon$ in the notation. Define $Q_F:(0,\infty)\to(0,\infty)$ by prescribing its real logarithm,
\begin{equation}\label{eq:outer}
 \log Q_F(z)=\frac1\pi\int_0^\infty
                  \frac{z\log S_F(x)}{z^2+x^2}\dd x,\qquad z>0 .
\end{equation}
\end{defn}

\begin{lem}[Positive factors]\label{factorization}
For every $F,\epsilon$ in Definition~\ref{probdata}, \eqref{eq:outer} defines an analytic logarithm on $\re z>0$. Writing $Q_F$ for its exponential, there are positive Borel measures $\widetilde F$ on $[0,\infty]$ and $\nu_F$ on $(0,\infty)$ such that for $\re z>0$ and at the indicated boundary values,
\begin{align}
 1/Q_F(z)&=\int_{[0,\infty]}\frac r{z+r}\dd\widetilde F(r),
       \qquad \widetilde F\text{ a probability},\label{eq:prob}\\
 Q_F(z)&=1+\int_{(0,\infty)}\frac z{z+b}\dd\nu_F(b),\qquad
       \int\frac{\dd\nu_F(b)}{1+b}<\infty,\label{eq:positivefactor}\\
 |Q_F(\ii x)|^2&=S_F(x)\qquad (x>0).\label{eq:factor}
\end{align}
At $r=\infty$ the kernel in \eqref{eq:prob} is one. The probability $\widetilde F$ is unique, gives no mass to zero and depends jointly continuously on $(F,\epsilon)$ for the weak topology.
\end{lem}
\begin{proof}
For $0<r<\infty$ the derivative of the integrand in \eqref{eq:SF} is $2rx/(r^2+x^2)\in[0,1]$. Thus $1\le S_F(x)\le1+2x$, which also proves local uniform convergence in \eqref{eq:outer} on the right half-plane.
For $v=x^2$ the two identities
\[
 \sqrt v=\frac1\pi\int_0^\infty\frac v{v+s}\frac{\dd s}{\sqrt s},
 \qquad r\log(1+v/r^2)=\int_{r^2}^\infty\frac v{v+s}\frac r s\dd s
\]
give $S_F(\sqrt v)=1+\int_0^\infty v/(v+s)\,\dd\mu(s)$, where the positive measure $\mu$ on $(0,\infty)$ has density
\[
 \frac{\dd\mu}{\dd s}(s)=\frac{\epsilon}{\pi\sqrt s}+
            \frac1s\int_{(0,\sqrt s]}r\,\dd F(r).
\]
Evaluation at $v=1$ gives $\int (1+s)^{-1}\dd\mu(s)<\infty$. Approximate from below by truncating to compact intervals inside $(0,\infty)$ and placing the mass of each subinterval at its right endpoint. The intervals can increase to $(0,\infty)$ with mesh tending to zero. This gives pointwise convergence, by domination, of
\[
 S_N(x)=1+\sum_{j=1}^N A_j\frac{x^2}{x^2+b_j^2}\le S_F(x),
 \qquad A_j>0,\quad 0<b_1<\cdots<b_N .
\]
For the empty sum take $Q_N=1$. Otherwise $v\mapsto S_N(\sqrt v)$, continued as a rational function, is strictly increasing between successive negative poles, with the corresponding infinite one-sided limits. It has zeros $-r_j^2$ with
$0<r_1<b_1<r_2<b_2<\cdots<r_N<b_N$.
The rational function
\[
 Q_N(z)=\prod_j\frac{1+z/r_j}{1+z/b_j}
\]
has $Q_N(0)=1$ and $|Q_N(\ii x)|^2=S_N(x)$. It satisfies \eqref{eq:outer} with $S_N$ by the Poisson formula for its bounded real logarithmic modulus on the right half-plane, taking the real logarithm for $z>0$. The residues of $Q_N$ at $-b_j$ are strictly negative and those of $1/Q_N$ at $-r_j$ strictly positive, by interlacing. Partial fractions therefore give \eqref{eq:positivefactor} for $Q_N$ with positive finite masses, and \eqref{eq:prob} with positive masses and a nonnegative constant at infinity. Evaluation at zero normalizes the latter masses to total one.

For $z>0$, dominated convergence in \eqref{eq:outer} gives $Q_N(z)\to Q_F(z)$. Write $\nu_N$ for the measure in \eqref{eq:positivefactor} for $Q_N$. On $[0,\infty]$ take a common weakly convergent subsequence of the probabilities and the measures $\dd\nu_N(b)/(1+b)$, the latter of mass $Q_N(1)-1$. For the latter the kernel $z(1+b)/(z+b)$ is continuous at both compactified endpoints, where it equals $1$ and $z$. This gives the two representations, provisionally allowing a nonnegative extra constant and a linear term in $Q_F$. The substitution $x=zy$ in \eqref{eq:outer} and $S_F(x)\le1+2x$ give
\[
 Q_F(0+)=1,\qquad Q_F(z)\le C(1+z)^{1/2}\quad(z>0).
\]
Indeed $\log(1+2zy)\le\log(1+2z)+\log(1+y)$, and the half-line Poisson mass here is $1/2$. These bounds exclude the extra constant and linear term, respectively. They also show that $\widetilde F$ has no mass at zero. For $z=\ii x$, $x\ne0$, both compactified kernels remain continuous in the measure variable and depend locally uniformly on $z$ off the negative real axis. Passing to the same limit gives \eqref{eq:factor} and the boundary versions of \eqref{eq:prob}--\eqref{eq:positivefactor} there.

The probability in \eqref{eq:prob} is unique. In the coordinate $u=r/(1+r)$ expand at $z=1$ to recover the integrals of $u(1-u)^j$ for all $j\ge0$. With the total mass these determine every polynomial moment and thus the measure. Weak convergence of $F$ and convergence of $\epsilon$ give pointwise convergence of $S_F$ and of \eqref{eq:outer}. Compactness and uniqueness now give joint weak continuity of the probability map $F\mapsto\widetilde F$.
\end{proof}

\begin{lem}[A minimum of $P(x)/x$]\label{minimumratio}
Let $P:(0,\infty)\to(0,\infty)$ be nondecreasing and $C^1$, with at most polynomial growth at infinity. Suppose $\Theta:(0,\infty)\to[0,\pi/2]$ satisfies the integral identity in \eqref{eq:nek}. If $P(x)/x$ attains its minimum at $x_0>0$ and $P'(x_0)\ge\sin\Theta(x_0)$, then
\[
 \Theta(x_0)\ge\pi/12,\qquad m_0:=P(x_0)/x_0\ge m .
\]
\end{lem}
\begin{proof}
We adapt the one-sided estimate of \cite[Lemma 3.4]{LY}. On $y>x_0$ use
\[
 \frac{P'}{P}=\frac1y+\frac{d}{dy}\log\frac{P(y)}{m_0y}.
\]
The logarithm is nonnegative, is $O(y-x_0)$ as $y\downarrow x_0$ by local differentiability, and is $O(\log y)$ at infinity. Integration by parts against the decreasing kernel on this side gives a nonnegative contribution from its derivative term. The omitted integral for $y<x_0$ was nonnegative. Hence
\[
 3\pi\Theta(x_0)\ \ge\ \int_1^\infty\log\frac{u+1}{u-1}\frac{\dd u}{u}
     =2\sum_{j\ge0}(2j+1)^{-2}=\frac{\pi^2}4 .
\]
Since $m_0=P'(x_0)$, the asserted lower bound follows from \eqref{eq:steadyP}.
\end{proof}

\begin{lem}[A nonconstant fixed point]\label{positiveconstruction}
At $\epsilon=0$ the map $F\mapsto\widetilde F$ of Lemma~\ref{factorization} has a fixed Borel probability $F$ on $[0,\infty]$ with the following property. For $\zeta\in\overline{\C_-}$ and $x\in\R$, the functions
\begin{equation}\label{eq:unitfixed}
 U(\zeta)=Q_F(\ii\zeta),\qquad q(x)=\sqrt{S_F(|x|)},\qquad
 \Theta(x)=\arg U(x),\qquad P=q^3/3
\end{equation}
satisfy \eqref{eq:nek} with $P(0)=1/3$. Here $Q_F(0)=1$ by continuity and $\Theta(0)=0$ fixes the continuous argument. For $x>0$ we have $0<\Theta(x)<\pi/2$ and $\max(1/3,mx)\le P(x)\le1/3+x$.
\end{lem}
\begin{proof}
The set of Borel probabilities on $[0,\infty]$ is compact and convex in the weak topology. For $\epsilon>0$, by Lemma~\ref{factorization}, we obtain a fixed probability $F=\widetilde F$ as follows. Take for each $n$ a finite cover of the probability space by weak neighborhoods in which the first $n$ moments in $r/(1+r)$ vary by less than $1/n$. This is a compact metric space in the metric given by the sum of absolute moment differences with weights $2^{-j}$. Form a continuous partition by normalizing the distances to the complements. Replacing the image measure by the associated convex combination of the centers gives a continuous self-map of their finite convex hull. Brouwer's theorem gives a fixed point on that hull. At this point each of the first $n$ moments differs from its true image moment by at most $1/n$. Any weak limit as $n\to\infty$ works by continuity and polynomial density. Use \eqref{eq:unitfixed} for this value of $\epsilon$. Formula \eqref{eq:positivefactor} puts $0\le\Theta(x)<\pi/2$ on the right. From \eqref{eq:prob} and the fixed point equation,
\[
 S_F'(x)=\epsilon-2\im(1/Q_F(\ii x)),\qquad
 P'(x)=\sin\Theta(x)+\tfrac12\epsilon q(x),\qquad P=q^3/3 .
\]
The conjugate relation in \eqref{eq:nek} holds without change. Indeed \eqref{eq:outer} is the analytic Poisson formula with real boundary datum $\log q$. Taking $z\to\ii x$ from the right, the imaginary part is the paired principal value $2x\int_0^\infty\log q(y)/(y^2-x^2)\dd y/\pi$. Integration by parts gives \eqref{eq:nek}. Smoothness on $x>0$ follows from the factor representation, and the logarithmic growth suffices at infinity. The branch is fixed by positivity on the real $z$ axis and the quadrant of the boundary values.

Since $S_F(x)\ge 1+\epsilon x$ and $\epsilon>0$, $P(x)/x$ tends to infinity at both ends of the positive axis. The bound $S_F(x)\le 1+2x$ gives polynomial growth. At a minimum, $P'\ge\sin\Theta$, so Lemma~\ref{minimumratio} gives $P(x)\ge mx$. Choose a sequence $\epsilon\downarrow0$ and take a weak limit of the fixed probabilities. Joint continuity gives a fixed point at zero, with $P(x)\ge mx$ at every $x>0$. In particular $\nu_F$ is nonzero on $(0,\infty)$.

For this fixed point, \eqref{eq:prob} gives continuity of $U$ at zero by dominated convergence and absence of an atom at zero. Thus $\Theta(0)=0$, and $P'=\sin\Theta$ extends continuously with value zero there. Formula~\eqref{eq:positivefactor} gives $\Theta(x)>0$ for $x>0$. We have obtained \eqref{eq:nek} with $1/3\le P\le 1/3+x$.
\end{proof}

\begin{lem}[Angle and regularity]\label{anglebound}
Let $(P,\Theta)$ solve \eqref{eq:nek} as in Definition~\ref{halflinepair}, with $P(x)\ge mx$ and $0\le\Theta(x)<\pi/2$ for $x>0$. Then
\begin{equation}\label{eq:thetabound}
 \Theta(x)\le\pi/6+2/\pi\quad(x>0),\qquad
 \Theta'(0)=\frac{2}{3\pi}\int_0^\infty\frac{P'(y)}{yP(y)}\dd y>0 .
\end{equation}
For $t=\log x\in\R$ set $w(t)=xP'(x)/P(x)$, and let $B(s)=\log\coth(|s|/2)$ for $s\in\R\setminus\{0\}$. With convolution on $\R$ and $l>0$,
\begin{equation}\label{eq:layer}
\begin{aligned}
 3\pi\Theta(x)&=(B*w)(t)=\int_0^\infty\frac{\Delta(l)}{\sinh l}\dd l,\\
 \Delta(l)&=\log P(x\e^l)-\log P(x\e^{-l}).
\end{aligned}
\end{equation}
Both $P$ and $\Theta$ are smooth on $\R$. For every integer $j\ge0$,
\[
 \sup_{x\ge1}\big|(x\partial_x)^j(P(x)/x,\Theta(x))\big|<\infty .
\]
\end{lem}
\begin{proof}
Since $B(s)=\int_{|s|}^\infty(\sinh l)^{-1}\dd l$, the change of variables $y=x\e^s$ in \eqref{eq:nek} and Tonelli's theorem give \eqref{eq:layer}.
The Lipschitz bound and $m>1/4$ give
\[
 \Delta(l)\le\log(1+4(\e^{2l}-1))\le 2l+3(1-\e^{-2l}).
\]
Here $\int_0^\infty 2l/\sinh l\dd l=\pi^2/2$ by the geometric series and $(1-\e^{-2l})/\sinh l=2\e^{-l}$. Thus $\Theta\le\pi/6+2/\pi<\pi/2$.
Reflect $P$ evenly. The density $P'/P$ is odd upon reflection, with value zero at zero. The density is bounded by $\min(1/P(0),1/(m|x|))$ in absolute value. On compact intervals the $L^1$ modulus of the translated logarithm is $O(h(1+|\log h|))$ for $0<h<1/2$, by cutting at distance $2h$ from the singularity and integrating the derivative elsewhere. The distant part of the paired integral has locally bounded derivatives. This modulus for $\Theta$, together with $P'=\sin\Theta$, gives local $C^\alpha$ regularity for any $0<\alpha<1$. After localization the derivative of the logarithmic potential is a Hilbert transform of this density, with a smooth distant term. Local Hölder bounds for the Hilbert transform and the first equation bootstrap both functions to all orders, also across zero.
This also gives the identity at the origin in \eqref{eq:thetabound} by differentiation.
For $x\ge1$ we need bounds uniform in $t=\log x$ after each $\partial_t^j$. Indeed $w$ is bounded, $B$ has the local logarithmic modulus in $L^1$ and exponentially decreasing tails, and $(\log(P/x))_t=w-1$. On $t\ge0$ use $w=(x/P)\sin\Theta$, with $x/P$ bounded, to iterate the local estimates. At the left use smoothness in $x$.
\end{proof}

\begin{lem}[Conformal realization and normal pressure]\label{steadypressure}
Under the hypotheses of Lemma~\ref{anglebound} put $q=(3P)^{1/3}$ and $U:\C_-\to\C$, $U=\exp\mathcal A(\log q)$ as in \eqref{eq:analyticPoisson}. Then $U(p)=q(p)\e^{\ii\Theta(p)}$ on $\R$ and
\begin{equation}\label{eq:growthU}
 |U(\zeta)|\asymp (1+|\zeta|)^{1/3},\qquad
 |\arg U|\le \pi/6+2/\pi<\pi/2 .
\end{equation}
The primitive $Z$ of $1/U$ with $Z(0)=-\ii q(0)^2/2$ maps $\C_-$ conformally onto a graph domain $\Omega_\eta$. The pair $(\eta,\re Z^{-1})$ satisfies \eqref{eq:steadyphys}, \eqref{eq:steadyorientation} and \eqref{eq:pressure}. For \eqref{eq:unitfixed} it uses exactly the velocity given there.
\end{lem}
\begin{proof}
Take $b=\log q$. By \eqref{eq:nek}, \eqref{eq:conjtrace} and \eqref{eq:pairedH}, the analytic logarithm with real part the Poisson extension of $b$ has imaginary boundary value $\Theta$ when the additive constant is fixed by symmetry. For detail, subtract $\frac13\log(1+\ii\zeta)$ first. The remaining real datum is bounded, even and has derivative $O((1+|p|)^{-1})$. Its conjugate Poisson integral is uniformly bounded. For $p>0$ split the paired integral at $p/2,2p$. For $y>2p$ its kernel is $O(p/y^2)$ by the mean value theorem. Below $p/2$ it is $O(1/p)$. On the middle interval subtract the value at $p$ in the singular term and integrate the constant explicitly. The same proof covers the limit $v\uparrow0$. Thus the imaginary part is the bounded Poisson extension of $\Theta$.
Exponentiating gives a zero-free analytic velocity with \eqref{eq:growthU} by the bounds on $P$ and Lemma~\ref{anglebound}. In the case of \eqref{eq:unitfixed} it recovers $Q_F(\ii\zeta)$, since the logarithms agree on the negative imaginary axis by \eqref{eq:outer}.
The constants are independent of direction. Integrate $Z'=1/U$, $Z(0)=-\ii q(0)^2/2$. The positive real part of $Z'$ proves injectivity by integration on a segment. The chord from zero has length at least $c|\zeta|(1+|\zeta|)^{-1/3}$ by the same argument. The real part along the boundary is strictly increasing onto $\R$, and the map is proper on the closed half-plane. Its image is therefore the fluid below that graph. On the line, $\im Z'=-\sin\Theta/q=-qq'$ by \eqref{eq:nek}, so $\im Z=-q^2/2$ by the crest value. Since $\im Z^{-1}=0$ there, $f=\re Z^{-1}$ has zero normal derivative. The evenness of $\log q$ gives $U(-\bar\zeta)=\overline{U(\zeta)}$, hence $Z(-\bar\zeta)=-\overline{Z(\zeta)}$. This gives the oddness in \eqref{eq:steadyorientation}, and $f_X=\re U\circ Z^{-1}>0$ by \eqref{eq:growthU}.
For historical context, Kinsey and Wu \cite[opening of \S3.3.1 and discussion following (48)]{KI} trace this sign calculation for infinite depth to S. Wu's 1997 work on two-dimensional waves. For comparison see the acceleration identity of Kinsey and Wu \cite[\S3.3.1, (48)--(50)]{KI} and its periodic use in Li and Yang \cite[(2.9)]{LY}. Here we can use a direct variance identity. The functions $U,Z$ are $O((1+|\zeta|)^{1/3})$, $O((1+|\zeta|)^{2/3})$, respectively. Both are Poisson extensions of their traces, by odd reflection of any zero-boundary difference and sublinear growth. Write $U_\partial(p)=U(p)$ for the trace and $\widetilde{\mathcal P}(\zeta)=\mathcal P(Z(\zeta))$ for the pressure in potential coordinates. Since $\im Z(p)=-|U_\partial(p)|^2/2$ on the line,
\[
 \widetilde{\mathcal P}=-\im Z-\tfrac12|U|^2
  =\tfrac12\big\{\operatorname{Pois}(|U_\partial|^2)
                              -|\operatorname{Pois}(U_\partial)|^2\big\}>0
\]
inside, by strict variance for the nonconstant velocity. This pressure is superharmonic and vanishes on the line. Hopf's lemma and differentiation give
$0<-\partial_v\widetilde{\mathcal P}=\cos\Theta/q-q^2\Theta'=q^2 V$ there. Since $\partial_v Z=\ii Z'=n/q$ on the line, $A_n=-q\,\partial_v\widetilde{\mathcal P}=q^3 V$. Differentiating $q\cos\Theta$ and using $q'/q=\sin\Theta/(3P)$ proves the other identity in \eqref{eq:pressure}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:crest}]
\leavevmode\MakeLinkTarget*{proof.th:crest}\label{pf:th:crest}%
\resultnav{Proof of Theorem \getrefnumber{th:crest}}
Apply Lemmas~\ref{anglebound} and~\ref{steadypressure} to the fixed point in Lemma~\ref{positiveconstruction}. The dilation \eqref{eq:Pscale} with $c=3$ gives $P(0)=1$, preserves $P\ge mx$ and \eqref{eq:pressure}, and keeps $\Theta'(0)>0$.
\end{proof}

\begin{defn}[Comparison class]\label{cmpclass}
The comparison class consists of the smooth pairs $(P,\Theta)$ in Definition~\ref{halflinepair} solving \eqref{eq:nek} with $P(0)>0$, $0\le\Theta<\pi/2$ for $x>0$ and $P(x)\asymp 1+x$ there.
\end{defn}

\begin{lem}\label{cmpbound}
Every pair in Definition~\ref{cmpclass} satisfies $P(x)\ge mx$ on the right, \eqref{eq:thetabound} and \eqref{eq:pressure}.
\end{lem}
\begin{proof}
In fact $w=xP'/P$ is bounded by the two-sided growth hypothesis. If a minimizing sequence $x_n$ escapes to infinity, take translates of $g(t)=\log(P(\e^t)/\e^t)$ by $\log x_n$. They are locally bounded, and $g_t=w-1=\e^{-g}\sin\Theta-1$. The convolution $3\pi\Theta=B*w$ gives a uniform modulus of continuity of $\Theta$ in $t$, hence local $C^1$ compactness of the translates of $g$. Pass to a subsequence and use the integrable kernel and bounded $w$ to pass the angle equation as well. The resulting profile $\widetilde P(x)=x\exp(g_\infty(\log x))$ has $\widetilde P/x$ minimized at one, with minimum the original infimum. It is increasing and comparable to $x$. Lemma~\ref{minimumratio} gives the bound at one for $\widetilde P$. If the original minimum is attained, the lemma applies to $P$ directly. Lemmas~\ref{anglebound} and~\ref{steadypressure} now apply throughout the comparison class.
\end{proof}

\begin{lem}[Conjugation in the logarithmic coordinate]\label{skewop}
Let $b:\R\to\R$ be smooth, $|b(t)|+|b'(t)|\lesssim 1+|t|$, and set $u(p)=b(\log|p|)$ for $p\ne0$. For $x=\e^t>0$ define $\K b(t)=-\HH u(x)$ by the limit \eqref{eq:Hconv}. Then
\begin{equation}\label{eq:K}
 \K b(t)=\frac1\pi\pv\int_\R\frac{b(t+s)}{\sinh s}\dd s
         =\frac1\pi(B*b_t)(t),\qquad
 \K(\e^{zt})=\tan(\pi z/2)\e^{zt},\quad |\re z|<1 .
\end{equation}
The exponential identity uses the same integral on complex exponentials with $|\re z|<1$. The operator $\K$ is skew-adjoint on $L^2(\R)$ and bounded on every $H^s(\R)$.
\end{lem}
\begin{proof}
The possible singularity of $u$ at $p=0$ is at most logarithmic. For $x>0$ the pairing of $y$ and $-y$ in \eqref{eq:Hconv} therefore still gives the first integral in \eqref{eq:pairedH}. Setting $y=x\e^s$ gives the kernel $1/\sinh s$. The transformed deletion about $s=0$ has endpoint distances with ratio tending to one, so it gives the same principal value as a symmetric deletion. At both ends $B(s)$ decays exponentially, so integration by parts gives $B*b_t$ with no endpoint term. For the exponential $b(t)=\e^{zt}$ the paired integral, divided by $\pi\e^{zt}$, gives $(4z/\pi)\sum_{j\ge0}((2j+1)^2-z^2)^{-1}$, the negative logarithmic derivative of $\cos(\pi z/2)$ from the product \cite[(4.22.2)]{DLMF}, divided by $\pi/2$. On the imaginary axis the symbol is $\ii\tanh(\pi\xi/2)$. Thus $\K$ is skew-adjoint on $L^2(\R)$ and bounded on all fixed Sobolev orders. The integral also applies to the linear growth used below. In particular $\K t=\pi/2$.
\end{proof}

The scale-invariant limiting equation is the type of half-line equation in Amick, Fraenkel and Toland \cite[(2.2) and \S3]{AFT}. The positive value of $P(0)$ in \eqref{eq:nek} changes the denominator. For the comparison of limits on the periodic branch see \cite[Lemma~3.4 and Proposition~3.6]{LY}. The next comparison treats a pair of regular profiles as well as comparison with $P_2(x)=x/2$ directly.
\begin{thm}[Limits at infinity and uniqueness up to dilation]\label{th:uni}
\resultnav{Theorem \thethm. Limits at infinity and uniqueness up to dilation}
For each pair $(P,\Theta)$ of Definition~\ref{cmpclass}, one has $\log(2P(\e^t)/\e^t)\in L^2(0,\infty;\dd t)$ and
\[
 \lim_{x\to\infty}(x\partial_x)^j\big(P(x)/x-1/2,\Theta(x)-\pi/6\big)=0
 \qquad(j=0,1,\ldots).
\] Two such profiles with the same $P(0)$ agree. Pairs with different values of $P(0)>0$ are related by \eqref{eq:Pscale}.
\end{thm}
\begin{proof}
By Lemma~\ref{cmpbound}, the bounds $P\ge mx$, \eqref{eq:thetabound} and \eqref{eq:pressure} hold throughout the comparison class. Take two pairs $(P_i,\Theta_i)$ in the class, or replace the second one on $x>0$ by $P_2=x/2$, $\Theta_2=\pi/6$. As functions of $t=\log x$ define
\[
 h=\log(P_1/P_2),\quad L=\int_0^1P_1^aP_2^{1-a}\dd a,\quad
 D=\int_0^1\cos(a\Theta_1+(1-a)\Theta_2)\dd a .
\]
Here $Lh=P_1-P_2$ and $\Theta_1-\Theta_2=\K h/3$. Hence
\begin{equation}\label{eq:skew}
 (Lh)_t=xD\K h/3,\qquad
 (\log(xDL))_t>1/41
\end{equation}
on the intervals specified below. To prove the inequality, first compare two rounded profiles with $P_i(0)=c$. The ratio of the larger $P_i$ to the smaller is at most
\[
 \frac{c+x}{\max(c,mx)}\le 1+1/m<5 .
\]
For comparison with the wedge take $c=P_1(0)$ and restrict to $x\ge c$. The ratio is then at most four. In either case, with $w_i=xP_i'/P_i$,
\[
 L\le(P_1+P_2)/2\le3\min_i P_i,\qquad
 L_t\ge(\min_i P_i)(w_1+w_2)/2 .
\]
These follow by the weighted arithmetic--geometric mean inequality and differentiation of the integral for $L$.

At the point in question number the larger angle first, $M=\Theta_1$. Put $c_i=\cos\Theta_i$, $z_i=x/P_i$, so $c_1\le c_2$. By concavity $D\ge(c_1+c_2)/2$. The pressure bound $(\Theta_i)_t\le z_i c_i/3$ holds also for the wedge. Differentiating $D$ under the integral and using the upper bound $\sin M$ for the sine of the interpolated angle gives
\[
 -D_t/D\le\frac{\sin M}{3}\frac{z_1 c_1+z_2 c_2}{c_1+c_2}
       \le\frac{w_1}{6}+\frac{\tan(M/2)}{3m}.
\]
Indeed $z_1\sin M=w_1$ and $c_2/(c_1+c_2)\le1/(1+\cos M)$. Only pointwise numbering was used. Since $M/2\le\pi/12+1/\pi<3/5$, its tangent is at most $(3/5)/(1-9/50)=30/41$. Adding $1+L_t/L\ge1+(w_1+w_2)/6$ to $D_t/D$ proves \eqref{eq:skew}.

Multiply the first equality by $h/(xD)$ and integrate over $I=[a_1,a_2]$ in $t$. This gives the comparison identity
\begin{equation}\label{eq:energy}
 \left[\frac{Lh^2}{2xD}\right]_{a_1}^{a_2}
 +\frac12\int_I\frac{Lh^2}{xD}(\log(xDL))_t\dd t
       =\frac13\int_I h\K h\dd t .
\end{equation}
For comparison with the wedge, $h$ is bounded on $[\log c,\infty)$ and grows at most linearly on the left. Take $I=[\log c,T]$. The part of the double integral internal to $I$ vanishes by skew symmetry. The two cross terms are bounded independently of $T$, since an offset of length $s>0$ crosses either endpoint on a set of length at most $s$, and $\int_0^\infty s(1+s)/\sinh s\dd s<\infty$. This also justifies the sharp cuts by principal value truncation. As $L/x$ is bounded above and below on $I$, \eqref{eq:energy} gives $h\in L^2(\log c,\infty)$.

Bounded first derivative gives $h\to0$, and higher uniform derivative bounds give convergence of all derivatives by interpolation. Split \eqref{eq:K} into a local paired integral and an exponentially small tail to obtain the same for $\K h$. This proves the wedge limits. In particular $h$ and $\K h$ for two rounded profiles are square integrable on the right (for $\K$, localize $h$ first). At equal crest value, $h=O(x^2)$ at zero and $L/(xD)=O(1/x)$ there. Both boundary terms vanish on passage to the whole line. The right side vanishes by skew-adjointness, so $h=0$. Finally $P(x)\mapsto bP(x/b)$, $b>0$, preserves \eqref{eq:nek} with the angle evaluated at $x/b$. The corresponding physical length factor is $b^{2/3}$.
\end{proof}

\begin{cor}\label{physuniq}
There is at most one normalized stationary wave in Definition~\ref{steadyclass}.
\end{cor}
\begin{proof}
By Lemma~\ref{reducesteady} each such pair gives a solution in Definition~\ref{cmpclass}. By Theorem~\ref{th:uni} the two solutions of \eqref{eq:nek} agree after the dilation \eqref{eq:Pscale}. Lemmas~\ref{crestscale} and~\ref{reducesteady} show that the physical waves are related by \eqref{eq:dilatewave}. Their signed curvatures at zero are both $-1$, so the length factor is one.
\end{proof}

\begin{rem}[Relation with periodic waves]\label{sec:comp}
Li and Yang \cite[Proposition~3.6]{LY} prove convergence and uniqueness of the rescaled crest along the periodic deep-water branch. We construct the profile directly on the line. The estimate in Lemma~\ref{minimumratio} and the comparison in Theorem~\ref{th:uni} adapt the arguments in \cite[Lemma~3.4 and proof of Proposition~3.6]{LY}. In their notation $F=q_{\rm per}^3/(3c_{\rm per})$, $\delta_{\rm per}=F(0)$ and the magnitude of the potential increment is $c_{\rm per}\dd u$. With $u=\delta_{\rm per}x$ divide potential by $c_{\rm per}\delta_{\rm per}$, lengths by $(c_{\rm per}\delta_{\rm per})^{2/3}$ and speed by $(c_{\rm per}\delta_{\rm per})^{1/3}$. Then $q^3/3=F(\delta_{\rm per}x)/\delta_{\rm per}$, with value one at zero. Their limiting equations (3.5)--(3.6) become \eqref{eq:nek} and the pressure inequality in our convention. By Theorem~\ref{th:uni}, any limit with the properties in their Proposition 3.6 agrees with this normalized crest.
\end{rem}

\begin{thm}[Positive representation and curvature]\label{th:positive}
\resultnav{Theorem \thethm. Positive representation and curvature}
For the pair $(P,\Theta)$ of Lemma~\ref{positiveconstruction} with $P(0)=1/3$, set $Q=Q_F$ on the right half-plane. There is a nonzero positive Borel measure $\nu$ on $(0,\infty)$ such that for $\zeta\in\C_-$ and $\re z>0$,
\begin{equation}\label{eq:stieltjes}
 U(\zeta)=Q(\ii\zeta),\qquad Q(z)=1+\int_{(0,\infty)}\frac{z}{z+b}\dd\nu(b),
 \qquad 0<\int\frac{\dd\nu(b)}{b}<\infty .
\end{equation}
On the graph of Lemma~\ref{steadypressure}, $|\kappa_\eta|$ has a unique maximum at $X=0$. Its second derivative there is strictly negative both in $X$ and in the surface coordinate $p$.
\end{thm}
\begin{proof}
Smoothness and symmetry give $\log S_F(x)=O(x^2)$ at zero. From \eqref{eq:outer}, integration by parts and \eqref{eq:thetabound},
\[
 \lim_{z\downarrow0}\frac{Q_F(z)-1}{z}
   =\frac1\pi\int_0^\infty\frac{\log S_F(x)}{x^2}\dd x
   =\Theta'(0)>0 .
\]
Monotone convergence in \eqref{eq:positivefactor} proves \eqref{eq:stieltjes}. In these units write the signed curvature as $\kappa=-q\Theta'$ since arc length has derivative $1/q$.

Put $I_j=\int b^{-j}\dd\nu(b)$, so $I_1=K_c=\Theta'(0)$ at unit speed. For $p>0$ the two identities
\[
 \frac{\re U(p)-1}{p^2}=\int\frac{\dd\nu(b)}{b^2+p^2},\qquad
 \frac{I_1-\im U(p)/p}{p^2}=\int\frac{\dd\nu(b)}{b(b^2+p^2)}
\]
have finite limits by smoothness and parity. Monotone convergence gives $I_2,I_3<\infty$ and identifies the Taylor coefficients. Thus
\[
 U(p)=1+\ii I_1p+I_2p^2-\ii I_3p^3+O(p^4),\qquad
 q(p)=1+(I_2+I_1^2/2)p^2+O(p^4).
\]
Since $\Theta=\im\log U$, its cubic coefficient is $-I_3-I_1I_2-I_1^3/3$. Consequently for $k=-\kappa=q\Theta'$ one has
\[
 k''(0)=-6I_3-4I_1I_2-I_1^3 .
\]
This is also the second horizontal derivative at unit speed since $X_p(0)=1$ and $k'(0)=0$. Under the length dilation $K_c=3\Theta_1'(0)$ in \eqref{eq:Kc} the second horizontal derivative is divided by $K_c^3$. In particular it is strictly less than $-1$ after normalizing the curvature.

For the global bound differentiate \eqref{eq:stieltjes}. Since $|U'|^2=(q')^2+q^2(\Theta')^2$ we have
\begin{equation}\label{eq:gap}
 |\kappa(p)|\le |U'(p)|
 \le\int_{(0,\infty)}\frac b{b^2+p^2}\dd\nu(b)
 =K_c-p^2\int_{(0,\infty)}\frac{\dd\nu(b)}{b(b^2+p^2)} .
\end{equation}
The subtraction is defined even at zero since $I_3<\infty$. Equality holds at zero, and the subtracted term is positive elsewhere. On $|p|\ge p_0>0$ the gap is uniform by the decreasing upper bound, which tends to zero by dominated convergence.
\end{proof}

\begin{cor}\label{crestangle}
At unit speed let $J_0(x)=\im Q(\ii x)=q(x)\sin\Theta(x)$ for $x>0$. For $w,B$ of Lemma~\ref{anglebound},
\begin{equation}\label{eq:sharpslope}
  w(\log x)=\frac{3xJ_0(x)}{q^4}<\frac32,\qquad
  \Theta(x)=\frac{(B*w)(\log x)}{3\pi}\le\frac\pi4 .
\end{equation}
Both bounds are invariant under dilation.
\end{cor}
\begin{proof}
By \eqref{eq:stieltjes}, $J_0(x)/x=\int b/(b^2+x^2)\dd\nu(b)$ is decreasing on the right. Since $(q^4)'=4J_0$,
\[
 q^4=1+4\int_0^x J_0(y)\dd y\ge1+2xJ_0(x).
\]
By \eqref{eq:layer}, $B$ has integral $2\int_0^\infty l/\sinh l\,\dd l=\pi^2/2$, as follows by expanding $1/\sinh l$ in exponentials.
Since $w=xP'/P=3xJ_0/q^4$, this proves both assertions in \eqref{eq:sharpslope}. The invariance follows from \eqref{eq:Pscale}.
\end{proof}

\begin{defn}[Exponents at infinity]\label{wavefreq}
Let $a,\alpha$ be the positive real constants below and $\omega$ the unique positive root of the last equation,
\begin{equation}\label{eq:omega}
 a=\sqrt3/2,\qquad \alpha=\pi/3,\qquad
 \om\tanh(\alpha\om)=a,\quad \om>0,
\end{equation}
\begin{equation}\label{eq:exponents}
 \sigma=2\om/3,\qquad z_0=-1+\ii\sigma,\qquad w_0=\ii\om .
\end{equation}
Thus $\sigma$ is real and $z_0,w_0$ are complex. For a pair $(P,\Theta)$ of Definition~\ref{cmpclass} let $h,k:\R\to\R$ be given by
\begin{equation}\label{eq:tailfunctions}
 t=\log x,\qquad h(t)=\log(2P(x)/x),\qquad k=\K h,\qquad c=1/\sqrt3 .
\end{equation}
\end{defn}

Longuet-Higgins and Fox \cite[(4.9)--(4.14)]{LF} predicted the damped oscillation of the inner surface and used it in the matching analysis \cite{LF78}. In their notation $\mu=\sigma$ and $K=\pi\sigma/2$, with $\sigma$ as in \eqref{eq:exponents}. Byatt-Smith \cite[preprint, (1.6)--(1.7)]{BS} discusses McLeod's expansion in the potential coordinate. The relation $|p|\sim(2/3)r^{3/2}$ converts the frequency $\sigma$ in $\log|p|$ into $\omega$ in $\log r$. Thus $\sigma\tanh(\pi\sigma/2)=1/\sqrt3$ is precisely \eqref{eq:omega}. The coefficient depends on the normalization of the potential. Neko2333OWO \cite[Theorem~A]{McL26} reports a nonzero leading coefficient for the inclination under either of two sets of assumptions. We derive the differentiated expansion for the potential independently, allowing its oscillatory coefficient to vanish at this stage.

\begin{thm}[Expansion at infinity]\label{th:tail}
\resultnav{Theorem \thethm. Expansion at infinity}
Fix a dilation \eqref{eq:Pscale} of the pair in Theorem~\ref{th:crest}. There exists $H\in\C$, depending on this choice, such that as $t=\log x\to\infty$ the functions in \eqref{eq:tailfunctions} satisfy
\begin{equation}\label{eq:unexpanded}
 h=\re(Hx^{z_0})+O(x^{-2}),\qquad
 k=\re\big(\tan(\pi z_0/2)H x^{z_0}\big)+O(x^{-2}).
\end{equation}
Each error in \eqref{eq:unexpanded} remains $O_j(x^{-2})$ after $\partial_t^j$, $j=0,1,\ldots$. Use principal powers of $\ii\zeta$ on $\C_-$ and set
\[
 D_{z_0}=-\frac{\ii H}{6\sinh(\pi\sigma/2)},\qquad
 D_{\bar z_0}=\ol{D_{z_0}},\qquad
 Z_0=-\ii(3\ii\zeta/2)^{2/3}.
\]
For $\zeta\in\overline{\C_-}$ as $|\zeta|\to\infty$,
\begin{gather}
 \log\frac{U(\zeta)}{(3\ii\zeta/2)^{1/3}}=
 \sum_{z=z_0,\bar z_0}D_z(\ii\zeta)^z+O(|\zeta|^{-2}),\label{eq:logU}\\
 Z=Z_0\left(1-\sum_{z=z_0,\bar z_0}
       \frac{2/3}{2/3+z}D_z(\ii\zeta)^z+O(|\zeta|^{-2})\right).\label{eq:Z}
\end{gather}
The $O(|\zeta|^{-2})$ terms in \eqref{eq:logU}--\eqref{eq:Z} have partial derivatives of order $d$ in $(p,v)$ bounded by $C_d|\zeta|^{-2-d}$ for each $d\ge0$. On either boundary ray put $r=|Z(p)|$, $j=\sgn p\in\{-1,1\}$. Then for a complex constant $B_*$ determined by $H$, as $r\to\infty$,
\begin{gather}
 p=j\big\{\tfrac23r^{3/2}+\re(B_*r^{w_0})+O(r^{-3/2})\big\},
 \qquad 3(w_0-1/2)B_*=(3/2)^{-z_0}H,\label{eq:pot}\\
 q=\sqrt r\big\{1+\re(w_0B_*r^{-3/2+w_0})+O(r^{-3})\big\}.\label{eq:q}
\end{gather}
For $d=0,1,\ldots$, applying $(r\partial_r)^d$ to the remainders in \eqref{eq:pot} and \eqref{eq:q} preserves the indicated orders. At this point $H=0$ is allowed.
\end{thm}
The \hyperref[pf:th:tail]{proof} of Theorem~\ref{th:tail} converts the expansion in $\log x$ to the radius $r$. We first locate the poles that give \eqref{eq:unexpanded}.

\begin{lem}[Decay below the first pole]\label{firstdecay}
The functions in \eqref{eq:tailfunctions} satisfy
\begin{align}
 (\partial_t+1-c\K)h&=N(h,k),\label{eq:logeq}\\
 N(h,k)&=2\e^{-h}\sin(\pi/6+k/3)-1+h-ck .\notag
\end{align}
For $0\le\gamma<1$ and every $j\ge0$,
\[
 \partial_t^j(h,k)=O_{j,\gamma}(\e^{-\gamma t})\qquad(t\to+\infty).
\]
The symbol
\begin{equation}\label{eq:Msym}
 M(z)=z+1-c\tan(\pi z/2)
\end{equation} has just two zeros in $-9/4\le\re z\le0$, the simple zeros $z_0,\bar z_0$.
\end{lem}
\begin{proof}
By \eqref{eq:K}, $\K t=\pi/2$, hence \eqref{eq:tailfunctions} and \eqref{eq:nek} give $\Theta=\pi/6+k/3$. Substituting this in $P'=\sin\Theta$ gives \eqref{eq:logeq}.
On the right $N$ is quadratic at zero. On the left $h=-t+O(1)$ and $k$ is bounded, so $N$ and its fixed derivatives have at most linear growth. The symbol of the left side on $\e^{zt}$ is \eqref{eq:Msym}. Its zeros with $\lambda=z+1$ obey $-\lambda\tan(\pi\lambda/2)=c$ when the tangent is finite. Points with $\cos(\pi\lambda/2)=0$ are not zeros and $\lambda=0$ gives a pole. The equation is the Neumann--Robin eigenvalue equation for $-\partial_\theta^2$ on $[0,\pi/2]$, with $g'(\pi/2)=cg(\pi/2)$. Consequently $\lambda^2$ is real. There is one negative eigenvalue $-\sigma^2$, and the least positive frequency exceeds $3/2$. Indeed on $(1,3/2]$ the negative tangent has magnitude at least one, and on $(0,1)$ the sign is wrong.
The imaginary pair of frequencies is simple by strict monotonicity of $\sigma\tanh(\pi\sigma/2)$.
Write $H^j_\gamma=\{f:\e^{\gamma t}f\in H^j(\R)\}$. On $\re z=-\gamma$, $0\le\gamma<1$, the multiplier $M^{-1}$ gains one derivative, since it has no pole there and $M(z)=z+O(1)$ at large imaginary part. The inverses on the lines $0,-\gamma$ agree on the intersection of the data spaces by contour movement for compact smooth data followed by density. The same holds for $\K$ by its exponential kernel away from the origin.

Choose a smooth cutoff $\chi$ equal to one on a right half-line and zero to its left outside a bounded transition. Then $u=\chi h\in L^2$ by Theorem~\ref{th:uni}. We have
\[
 (\partial_t+1-c\K)u=A(t)u+D(t)\K u+F .
\]
Indeed factor $N=Ah+Dk$ by the integrated gradient on the right, and cut these coefficients off to zero just to the left of the support of $\chi$. Their suprema are arbitrarily small for a late cutoff. The remainder contains $\chi'h$ and multiples of $[\K,\chi]h$. It belongs to every $H^j_\gamma$, $0\le\gamma<1$. Near the transition use the smooth difference quotient. On the right the commutator only sees left data with at most linear growth against an exponential tail, and on the left it only sees bounded right data. These arguments apply after differentiation.

For each fixed $\gamma<1$ take the cutoff sufficiently late for the inverse of $M$ followed by this small-coefficient iteration to contract on both $L^2$ and $H^0_\gamma$. The successive terms agree as distributions. Thus $u$ belongs to both spaces. The equation and smooth bounded derivatives of the coefficients then give $u\in H^j_\gamma$ for every $j$. For $k$ localize in the same way, using the commutator once more. Sobolev embedding gives decay $O(\e^{-\gamma t})$ at $+\infty$ for both functions and every fixed derivative. This argument uses a separate cutoff for each exponent and takes no limit of the inverse norms at $\gamma=1$.
\end{proof}

\begin{lem}[The coefficient in potential coordinates]\label{residue}
Formula \eqref{eq:unexpanded} holds with
\begin{equation}\label{eq:Hresidue}
 H=2\wh N(z_0)/M'(z_0).
\end{equation}
Here $\wh h(z)=\int_\R\e^{-zt}h(t)\dd t$ and the same convention applies to $N$ in \eqref{eq:logeq}.
\end{lem}
\begin{proof}
By Lemma~\ref{firstdecay}, on $-1<\re z<0$ we have
\begin{equation}\label{eq:transform}
 \wh h=\wh N/M,\qquad \wh k=(\tan(\pi z/2)/M)\wh N .
\end{equation}
The differentiated quadratic bound extends $\wh N$ to $-2<\re z<0$, rapidly decreasing on closed vertical substrips by integration by parts. The pole of the tangent at $-1$ is removable in both right sides. Move the inverse line to $-7/4$. The only residues are at $z_0,\bar z_0$, simple by strict monotonicity of $\sigma\tanh(\pi\sigma/2)$. Hence \eqref{eq:unexpanded} holds with remainder $O(x^{-7/4})$ and coefficient \eqref{eq:Hresidue}.
For the exact remainder, subtract from $N$ the quadratic Taylor form applied to the two leading waves, multiplied by a smooth right cutoff. The difference is $O(\e^{-11t/4})$ at the right with all fixed derivatives. The cut terms have simple transform poles at $-2$ and $-2\pm2\ii\sigma$ only. To see the vertical decay after continuation, apply $\partial_t-\lambda$ to a cut exponential $\e^{\lambda t}$ first. None of these poles is a zero of $M$. Shifting to $-9/4$ gives \eqref{eq:unexpanded}. The right sides of \eqref{eq:transform} provide the continuation. Applying the unmodified integral for $\K$ outside its strip would be unjustified.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tail}]
\leavevmode\MakeLinkTarget*{proof.th:tail}\label{pf:th:tail}%
\resultnav{Proof of Theorem \getrefnumber{th:tail}}
By Lemma~\ref{residue} the boundary expansion \eqref{eq:unexpanded} holds. On the right boundary the left side of \eqref{eq:logU} equals $(h+\ii k)/3$ and $\tan(\pi z_0/2)=\ii\coth(\pi\sigma/2)$. Substituting the expansion gives \eqref{eq:logU} there. The other ray follows by reflection. For the interior bound multiply the difference by $\zeta^2$ and damp by $\exp[-\eps(\ii\zeta)^{1/2}]$. The undamped expression has polynomial growth by \eqref{eq:growthU}. Apply the maximum principle outside a unit half-disk and let $\eps\downarrow0$. On $R<|\zeta|<2R$ apply local harmonic estimates in $(p/R,v/R)$, using the differentiated boundary expansion on the two rays. This gives $O_d(R^{-2-d})$ for every partial derivative of order $d$ in $(p,v)$ up to the rays.

Integrating the reciprocal velocity gives the expansion of $Z$ in \eqref{eq:Z}, initially with an undetermined additive constant $Z_c$.
The derivative of the omitted position term is $O(|\zeta|^{-7/3})$, so the integration constant is common to all directions, by integrating on semicircles. Symmetry gives $\re Z_c=0$ and Bernoulli gives $\im Z_c=0$, since the displayed corrections to the leading height and to $q^2$ tend to zero. This step rules out a spurious translation in the end chart.

For $p=\pm x$, $x>0$, taking the modulus in \eqref{eq:Z} gives
\[
 r=(3x/2)^{2/3}\Big(1-\re\sum_{z=z_0,\bar z_0}
        \frac{2/3}{2/3+z}D_z(\ii p)^z+O(x^{-2})\Big).
\] The leading derivative stays nonzero. Inversion gives the first part of \eqref{eq:pot} for some $B_*$. The physical angle $\phi=\arg(\ii Z)$ differs from $j\alpha$ by $O(r^{-3/2})$ after any fixed $(r\partial_r)^d$. Thus $|dZ/dr|=1+O(r^{-3})$, and the identity $q=|dp/dr|/|dZ/dr|$ gives \eqref{eq:q}.
Substitution into $h=\log(2q^3/(3x))$ gives the coefficient identity in \eqref{eq:pot}.
\end{proof}

\begin{cor}[Expansion in the closed fluid]\label{sectorpot}
For a physical point $Z=X+\ii Y$ in the closed fluid of Theorem~\ref{th:tail}, put $r=|Z|$, $\phi=\arg(\ii Z)$ and $\zeta_0=-\tfrac{2\ii}3(\ii Z)^{3/2}$. The real potential $f(X,Y)=\re\zeta$ satisfies
\begin{equation}\label{eq:sectorpot}
 \re\zeta=\re\zeta_0+
 \frac{\sinh(\om\phi)}{\sinh(\om\alpha)}\re(B_*r^{w_0})+O(r^{-3/2})
\end{equation}
as $r\to\infty$. The derivatives of the error of order $d$ in $(X,Y)$ are $O_d(r^{-3/2-d})$ for each integer $d\ge0$.
\end{cor}
\begin{proof}
We invert \eqref{eq:Z} directly. The leading potential is $\zeta_0=-\tfrac{2\ii}3(\ii Z)^{3/2}$. The first correction is a linear combination of powers $(\ii Z)^{\pm\ii\om}$, with remainder $O(r^{-3/2})$. For a boundary interpretation one may substitute the actual $Z(\zeta)$ in those powers and expand there, so no extension through a moving ray is assumed. The real part is odd about the axis and on the right limiting ray equals $\re(B_*r^{w_0})$, since evaluating $\re\zeta_0$ at the displaced angle costs only $O(r^{-3/2})$. The angular profile of the correction to the real part is therefore $\sinh(\om\phi)/\sinh(\om\alpha)$. This also follows by separating the two harmonic powers. The conjugate is fixed by the same complex expansion.
\end{proof}

\begin{thm}[The normalized stationary wave]\label{steadyunique}
\resultnav{Theorem \thethm. The normalized stationary wave}
There exists exactly one normalized stationary wave $(\eta_*,f_*)$ in Definition~\ref{steadyclass}. Its curvature has a strict, nondegenerate maximum in absolute value at zero. Equations \eqref{eq:pot}, \eqref{eq:q} and \eqref{eq:sectorpot} hold with the coefficient $B_*$ in this normalization.
\end{thm}
\begin{proof}
Dilate the solution of Theorem~\ref{th:crest} by Lemma~\ref{crestscale}. Lemma~\ref{steadypressure} gives a graph domain and a solution of \eqref{eq:steadyphys}. The symmetry of $U$ and $\re U>0$ give \eqref{eq:steadyorientation} and evenness of the graph. The tangent angle and \eqref{eq:thetabound} give strict decrease on the right and a bounded derivative. By \eqref{eq:steadyphys}, $\eta_*(0)=-|\nabla f_*(0,\eta_*(0))|^2/2<0$. In \eqref{eq:Z} the leading term $Z_0$ traces $Y=-|X|/\sqrt3$ on the boundary, and $Z-Z_0=O(|p|^{-1/3})$. This gives the limit in \eqref{eq:steadyends}. Uniqueness follows from Corollary~\ref{physuniq}, the curvature assertion from Theorem~\ref{th:positive}, and the expansions from Theorem~\ref{th:tail} and Corollary~\ref{sectorpot} applied at the chosen scale.
\end{proof}

\begin{defn}[Oriented boundary and normal perturbations]\label{physicalNR}
Let $(\eta_*,f_*)$ be the normalized wave of Theorem~\ref{steadyunique}. Let $Z_*:\R\to\partial\Omega_*$ be its parametrization by signed arclength $s$, increasing to the right from $Z_*(0)=(0,\eta_*(0))$. For any function of $X$ on the graph, an argument $s$ below means evaluation at the horizontal coordinate of $Z_*(s)$. In particular $\kappa_*(s)$ is the signed curvature in \eqref{eq:steadycurv}. The unit tangent $\mathbf t=(\mathbf t_X,\mathbf t_Y)$, outward unit normal $n$ and speed $q_*:\R\to(0,\infty)$ are
\[
 \mathbf t(s)=Z_*'(s),\qquad n(s)=(-\mathbf t_Y,\mathbf t_X),\qquad
 q_*(s)=\partial_s(f_*\circ Z_*)(s).
\]
Thus $\mathbf t'=\kappa_*n$. Define the pressure in the fluid and its negative normal derivative on the boundary by
\begin{equation}\label{eq:steadypress}
 P_*(X,Y)=-Y-\tfrac12|\nabla f_*(X,Y)|^2,\qquad
 A_*(s)=-\partial_nP_*(Z_*(s)) .
\end{equation}
Use $\theta\in\R$ for time when linearizing \eqref{euler} at this stationary solution. Let $b:\R\times\R\to\R$ and $\psi:\R\times\overline{\Omega_*}\to\R$ be smooth. They denote the normal displacement and the variation of the potential for a real parameter $\varepsilon$ near zero,
\begin{equation}\label{eq:normalpert}
 Z_\varepsilon(\theta,s)=Z_*(s)+\varepsilon b(\theta,s)n(s),\qquad
 f_\varepsilon(\theta,z)=f_*(z)+\varepsilon\psi(\theta,z)+o(\varepsilon).
\end{equation}
The expansions are local. We differentiate at fixed spatial position in $\Omega_*$ and take the trace $\psi_b(\theta,s)=\psi(\theta,Z_*(s))$ from inside. In differentiating values on the moving surface we also differentiate the evaluation point $Z_\varepsilon$. We use the positive flow. Reflection $X\mapsto-X$ takes $f_*$ into $-f_*$ and $s$ into $-s$.
\end{defn}

\begin{prop}[Linearization at the stationary graph]\label{stationarylin}
\resultnav{Proposition \thethm. Linearization at the stationary graph}
In Definition~\ref{physicalNR}, with $e_Y=(0,1)$,
\begin{equation}\label{eq:Astar}
 A_*=n\cdot e_Y+q_*^2\kappa_*>0 .
\end{equation}
The linearization of \eqref{euler} in \eqref{eq:normalpert} is
\begin{equation}\label{physicalLin}
 \Delta\psi=0\text{ in }\Omega_*,\quad
 \begin{cases}
 (\partial_\theta+q_*\partial_s)\psi_b=-A_* b,\\
 \partial_\theta b+\partial_s(q_*b)=\partial_n\psi(\theta,Z_*(s)).
 \end{cases}
\end{equation}
Let $k\in\R\setminus\{0\}$ and let $\varphi:\overline{\Omega_*}\to\C$ and $\rho:\R\to\C$ be smooth. For $(\psi,b)=\re(\e^{-\ii k\theta}(\varphi,\rho))$ write $F=\varphi\circ Z_*$ and $u=q_*\rho$. Then \eqref{physicalLin} is equivalent to harmonicity of $\varphi$ in $\Omega_*$ and
\begin{equation}\label{spectral}
 (q_*\partial_s-\ii k)F=-A_*u/q_*,\qquad
 (q_*\partial_s-\ii k)u=q_*\partial_n\varphi(Z_*(s)).
\end{equation}
Equivalently, with $D_k=\partial_s-\ii k/q_*$ and $a_s^0=q_*^2/A_*$,
\begin{equation}\label{eq:elimNR}
 \partial_n\varphi(Z_*(s))+D_k(a_s^0D_kF)=0,\qquad
 u=-a_s^0 D_kF,\qquad \rho=u/q_* .
\end{equation}
\end{prop}
\begin{proof}
Differentiating $\nabla f_*(Z_*)=q_*\mathbf t$ gives
\[
 D^2 f_*[\mathbf t,n]=q_*\kappa_*,\quad
 D^2 f_*[\mathbf t,\mathbf t]=q_*',\quad
 D^2 f_*[n,n]=-q_*'.
\]
The last equality uses the vanishing trace of the Hessian. Differentiating \eqref{eq:steadypress} in the normal direction and using Lemma~\ref{steadypressure} gives \eqref{eq:Astar}.
For a smooth family of scalar fields $w_\varepsilon$ write $w_*=w_0$ and $\dot w=\partial_\varepsilon w_\varepsilon|_{\varepsilon=0}$ at fixed position. Evaluation at $Z_\varepsilon$ has derivative
$\dot w(Z_*)+b\partial_n w_*(Z_*)$. For $w_*=f_*$ the second term is zero. Since
$\partial_sZ_\varepsilon=(1-\varepsilon b\kappa_*)\mathbf t+\varepsilon b_s n$,
normalization gives $\dot n=-b_s\mathbf t$. The variation of the fluid's normal speed is therefore
\[
 \partial_n\psi+b D^2f_*[n,n]-b_s q_*=\partial_n\psi-\partial_s(q_*b).
\]
The normal speed of the perturbed curve has variation $b_\theta$. The pressure at the moving point has variation
$-\psi_\theta-\nabla f_*\cdot\nabla\psi+b\partial_nP_*$. Consequently
the linearized pressure and kinematic conditions give the first and second rows of \eqref{physicalLin}, respectively. The interior equation is differentiated at fixed position. Substitution of $\e^{-\ii k\theta}(\varphi,\rho)$ gives \eqref{spectral}, whose first row determines $u$. After substitution the second row gives \eqref{eq:elimNR}.
The second term on the left of \eqref{eq:elimNR} is
$(a_s^0 F')'-\ii k[(a_s^0 F/q_*)'+a_s^0F'/q_*]-k^2a_s^0 F/q_*^2$.
Conversely the displayed reconstruction gives both equations \eqref{spectral}.
\end{proof}

Compare the graph version for periodic waves in Li and Yang \cite[following (2.1a)]{LY} and the shape derivative in Lannes \cite[Theorem~3.20 and Remark~3.21]{Lan} and Berti, Franzoi and Maspero \cite[(7.10)]{BF}.

\begin{defn}[Radiation condition]\label{outgoingI}
For $s\in\R$ let $Y_{\rm tr}(s)=\int_0^s q_*^{-1}(\sigma)\dd\sigma$ be the signed travel time. For $F,u\in H^1_{\rm loc}(\R;\C)$ in arclength and $R\in\R$ with $|R|\ge2$, define the interval $I_R$ and its weighted energy $E_R$ by
\begin{align}
 I_R&=\{s\in\R:R<Y_{\rm tr}(s)<R+1\},\label{eq:travwindows}\\
 E_R&=\int_{I_R}\left\{|R|^{1/2}(|F|^2+|q_*F'|^2)
      +|R|^{-1/2}(|u|^2+|q_*u'|^2)\right\}\frac{\dd s}{q_*}.\label{eq:travenergy}
\end{align}
The radiation condition for flow to the right is
\begin{equation}\label{radtest}
 \sup_{|R|\ge2}E_R<\infty,\qquad E_R\longrightarrow0\quad(R\to-\infty).
\end{equation}
For each $k\in\R\setminus\{0\}$ a solution of \eqref{spectral} in this class satisfying \eqref{radtest} is called outgoing. Here $\varphi$ is the bounded harmonic extension of $F$, and the boundary equations hold in distributions. For $\chi\in C_c^\infty(\R;\C)$ use the weak normal derivative in arclength given by
\[
 \langle \partial_n\varphi,\chi\rangle
     =\int_{\Omega_*}\nabla\varphi\cdot\nabla w\dd X\dd Y,\qquad
 w\in C_c^\infty(\overline{\Omega_*};\C),\quad w\circ Z_*=\chi .
\]
This is a bilinear pairing. For transport to the left we impose the reflected condition with vanishing at $+\infty$.
\end{defn}

\begin{lem}[Change to potential and travel time]\label{nrtrans}
The change of variables $s\mapsto y=Y_{\rm tr}(s)\mapsto p=p(y)=f_*(Z_*(s))$ consists of increasing diffeomorphisms of $\R$, and $p'=\dd p/\dd y=q_*^2$. Regard $F,u,q_*,A_*$ as functions of $y$ by this substitution. For $F,u$ as in Definition~\ref{outgoingI} satisfying \eqref{radtest}, the bounded harmonic extension of $F$ is unique and \eqref{spectral} is equivalent to
\begin{equation}\label{eq:travsystem}
 \begin{pmatrix}\partial_y&c\\-G&\partial_y\end{pmatrix}
          \binom F u=\ii k\binom F u .
 \qquad c=A_*/q_*,\qquad G=p'(y)|D_p| .
\end{equation}
Here $(GF)(y)=p'(y)\,[|D_p|(F\circ p^{-1})](p(y))$, with $|D_p|$ acting by duality on bounded traces. Such solutions are smooth. In travel time $G-|D_y|$ has the smooth kernel
\begin{equation}\label{eq:travkernel}
 -\frac1\pi\left(\frac{p'(y)p'(z)}{(p(y)-p(z))^2}-\frac1{(y-z)^2}\right)
   =-\frac1\pi\partial_z
        \left(\frac{p'(y)}{p(y)-p(z)}-\frac1{y-z}\right),
\end{equation}
with zero integral in $z$. For $\ell_0>0$, pullback from a profile dilated in length by $\ell_0$ to the undilated one takes the problem at $k$ bijectively to the problem at $\sqrt{\ell_0}\,k$, preserving \eqref{radtest}.
\end{lem}
\begin{proof}
The coefficients $q_*,A_*$ are even. Reflection thus converts the reversed flow to the positive one with the scalar normal displacement unchanged under reflection. On the boundary $dp=q_*\,ds$, $dY_{\rm tr}=ds/q_*=dp/q_*^2$, where $Y_{\rm tr}$ denotes signed travel time measured from the crest. It ranges over the line since $q_*^2\asymp(1+|p|)^{2/3}$. Now $q_*\partial_s=\partial_{Y_{\rm tr}}$. One-dimensional Sobolev embedding on each unit interval gives
\[
 \sup_{I_R}|F|\le C |R|^{-1/4} E_R^{1/2},\qquad
 \sup_{I_R}|u|\le C |R|^{1/4} E_R^{1/2}.
\]
Thus $F$ has a bounded Poisson extension in the potential half-plane. The difference of any two bounded extensions vanishes by reflection and Liouville's theorem. The Dirichlet integral pairing is conformally invariant on compact test functions. With $|D_p|$ denoting the multiplier $|\xi|$ in the $p$ variable, this gives
\begin{equation}\label{eq:travnormal}
\begin{aligned}
 \partial_n\varphi&=q_*|D_p|F,\\
 (\partial_{Y_{\rm tr}}-\ii k)F&=-(A_*/q_*)u,\qquad
 (\partial_{Y_{\rm tr}}-\ii k)u=(dp/dY_{\rm tr})|D_p|F .
\end{aligned}
\end{equation}
The formula follows first by differentiating the Poisson integral of compact data. The remaining distant term is an absolutely convergent integral with kernel $-1/(\pi(p-p')^2)$ and can be differentiated on compact subintervals. If both entries are locally in $H^m$, the first equation gives $F$ locally in $H^{m+1}$. Cutting off on a larger compact interval and using the same distant bound in the second gives $u$ locally in $H^{m+1}$. This proves smoothness. The two norms in \eqref{radtest} are precisely the squared unit-interval $H^1$ norms with the indicated constant powers. Putting the powers of absolute travel time inside differentiation gives equivalent norms by the product rule for $|R|>2$. There is no global energy restriction here.
For the kernel in \eqref{eq:travkernel} the primitive in parentheses extends smoothly across $z=y$ by Taylor's formula and vanishes at both infinities. Thus the difference has zero integral in $z$. To check the diagonal directly apply $|D_p|$ to the trace by the principal value formula with numerator $F(y)-F(z)$. A symmetric deletion in $p$ has two half-lengths $\epsilon/p'(y)+O_y(\epsilon^2)$ in $z$. The remaining simple pole contributes a logarithm of their ratio, which tends to zero. Subtract the formula for $|D_y|$ and use the zero integral. This proves the kernel identity without a term multiplying the trace. Equation \eqref{eq:travnormal} yields \eqref{eq:travsystem}.
For a length dilation by $\ell_0>0$ the new arclength, speed, normal pressure coefficient and travel time are the old ones multiplied by $\ell_0,\sqrt{\ell_0},1,\sqrt{\ell_0}$, respectively. Pull back $F,u$ by composition without changing their magnitudes. Both rows acquire the common factor $\ell_0^{-1/2}$ with $k$ replaced by $\sqrt{\ell_0}k$. A fixed length interval can be covered by finitely many unit intervals in either system. This proves that the two boundary equations with the radiation condition transform bijectively under dilation. At $k=0$ the same division by $q_*^2$ gives the static system considered in the next section.
\end{proof}

\begin{prop}[The stationary hypotheses of Paper II]\label{steadydata}
\resultnav{Proposition \thethm. The stationary hypotheses of Paper II}
In units of gravity one and crest speed one, the wave of Theorem~\ref{steadyunique} rescaled by \eqref{eq:Pscale} satisfies all the profile hypotheses of \cite[\S2.1]{NRpaper}. For the wave of Definition~\ref{physicalNR} the two boundary equations and the radiation condition at frequency $k$ correspond to the same problem at unit crest speed and frequency $\sqrt{K_c}\,k$, where $K_c=3\Theta_1'(0)$.
\end{prop}
\begin{proof}
First dilate the solution with $P(0)=1$ in length by $3^{-2/3}$. Its potential coordinate is thereby divided by three and its speed by $3^{1/3}$. Write $p$ for the resulting coordinate, $q$ for the speed and $\Theta$ for minus the tangent angle. By Theorem~\ref{th:crest} and the Poisson formula in Lemma~\ref{steadypressure}, $q$ is smooth, positive and even, $\Theta$ is smooth and odd, $0<\Theta<\pi/2$ for $p>0$, and
\[
 q(0)=1,\qquad q^2q'=\sin\Theta,\qquad
 \Theta=-\HH\log q,\qquad A_n=\cos\Theta-q^3\Theta'>0 .
\]
The conformal parametrization has $Z(0)=-\ii/2$ and $1/Z'(\zeta)=Q(\ii\zeta)$ by Theorem~\ref{th:positive}. That theorem supplies the positive measure and inverse moment in \eqref{eq:stieltjes}. At the fixed probability $F$ for $\epsilon=0$ in Lemma~\ref{positiveconstruction}, we have $\widetilde F=F$ by the fixed point property, $Q_F=Q$ by construction and $S_F=q^2$ by the boundary modulus identity in \eqref{eq:outer}--\eqref{eq:factor}. In particular
\[
 \frac1{Q(t)}=\int_{(0,\infty)}\frac{r}{r+t}\dd F(r),\qquad
 \log Q(t)=\frac1\pi\int_0^\infty\frac{t\log q(p)^2}{t^2+p^2}\dd p,\quad t>0 .
\]
Indeed $Q(0+)=1$ and $Q(+\infty)=\infty$ exclude mass at $0,\infty$, respectively, by dominated convergence in \eqref{eq:prob}. The latter limit follows from \eqref{eq:outer}, substituting $p=tu$ and using $q(p)^3\ge 3mp$ for $p>0$.

With $P_1(0)=1$ in the original scale, $q(p)^3= P_1(3p)$ and $\Theta(p)=\Theta_1(3p)$. Thus $q(p)^3/p=(3/2)\exp h(\log(3p))$ and $\Theta(p)=\pi/6+k_{\rm ang}(\log(3p))/3$, where $k_{\rm ang}$ denotes the angular correction $k$ of \eqref{eq:unexpanded} in the original scale. Consequently for every fixed $j\ge0$,
\[
 (p\partial_p)^j\big(q(p)^3/p-3/2,\ \Theta(p)-\pi/6\big)
           =O_j(p^{-1})\qquad(p\to+\infty).
\]
This uses no information about nonvanishing of the oscillation coefficient.

Finally dilate this unit-speed profile by $K_c$ in length. Its curvature magnitude at the crest becomes one. With $s$ the unit-speed arclength, $s_*=K_c s$ and $q_*(s_*)=\sqrt{K_c}\,q(s)$. Pulling back $F,u$ as in Lemma~\ref{nrtrans} gives the stated frequency and preserves both window conditions. Equivalently, if $f=F$, $v=\ii u$, $D_p=-\ii\partial_p$, $m=q^{-2}$ and $V=A_n/q^3$ in the unit-speed coordinates, then
\[
 (D_p-\sqrt{K_c}\,k m)f=Vv,\qquad
 (D_p-\sqrt{K_c}\,k m)v=|D_p|f .
\]
All steps are reversible. This verifies the identification of the two problems.
\end{proof}

\section{The static inverse and the nonvanishing of \texorpdfstring{$B_*$}{B*}}\label{nonvanish}
\begin{defn}[Static equations]\label{sec:static}
Fix the wave of Theorem~\ref{steadyunique} or any of its dilates. Take $Z,U,q,\Theta$ from \eqref{eq:physicalvelocity}--\eqref{eq:angledef} and $V:\R\to(0,\infty)$ from \eqref{eq:pressure} at this scale. For smooth functions $f,u:\R\to\C$ of the boundary potential $p$ with $\int_\R|f(p)|/(1+p^2)\dd p<\infty$, the static system is
\begin{equation}\label{eq:static}
 f'=-Vu,\qquad u'=|D_p|f=\HH f'.
\end{equation}
Here $'=\partial_p$. We interpret $\HH f'$ distributionally as $|D_p|f$ using the test pairing preceding Definition~\ref{fourierconv}. For the decaying pairs below this agrees with \eqref{eq:Hconv} by integration by parts. In the notation of \eqref{physicalLin} at zero frequency, $f$ denotes the boundary trace of the potential variation and $u$ the normal displacement multiplied by $q$, both pulled back by $Z$. We call a pair \emph{decaying} if there is an $\epsilon>0$ such that
\begin{equation}\label{eq:staticdecay}
 (p\partial_p)^d(f,u)=O_d(|p|^{-\epsilon})
 \quad (|p|\to\infty),\qquad d=0,1,\ldots .
\end{equation}
For a single function we use the same condition.
\end{defn}

\begin{lem}[Scalar reduction]\label{staticparity}
For a decaying solution of \eqref{eq:static}, $u=\HH f$ and
\begin{equation}\label{eq:robin}
 |D_p|u=Vu.
\end{equation}
The equations split into the two parity classes $(f\text{ even},u\text{ odd})$ and $(f\text{ odd},u\text{ even})$.
\end{lem}
\begin{proof}
Since $f',u'\in L^2(\dd p)$, application of $\HH$ gives
\eqref{eq:robin} by $\HH^2=-1$ on $L^2$.
The traces themselves need not be square integrable in $\dd p$. For a decaying smooth $f$, its Hilbert transform exists and tends to zero at both ends. For example, split the integral at $|y|=|p|/2,2|p|$ and subtract the local value in the principal value portion, using the derivative bound. Thus $(u-\HH f)'=0$ and both terms tend to zero, so $u=\HH f$. Since $V$ is even and $\HH$ interchanges the two parities, the stated splitting follows.
\end{proof}

\begin{lem}\label{oddRobin}
Every smooth odd solution of \eqref{eq:robin} decaying as in Definition~\ref{sec:static} vanishes.
\end{lem}
\begin{proof}
The choice of comparison function is motivated by Li and Yang \cite[proof of Lemma~4.3]{LY}, who use the translation mode, positive on the half-period, in a quadratic ground state representation. For the general nonlocal identity see Frank and Seiringer \cite[preprint, Proposition~2.3, (2.5) with $p=2$]{FS}. Our argument uses pointwise contact, including at the endpoint. The function $b=\im U=q\sin\Theta$ is positive on the right, odd, with $b'(0)>0$, and grows as a positive constant times $p^{1/3}$. Its harmonic extension is the imaginary part of $U$, so Cauchy--Riemann and \eqref{eq:pressure} give
\begin{equation}\label{eq:translation}
 |D_p|b=(\re U)'=Vb .
\end{equation}
This is the horizontal translation field. The derivative formula for the Poisson extension applies to its sublinear growth.

Since $V$ is real it suffices to consider real solutions. If such an odd $u$ is nonzero, change its sign if necessary so the maximum $C$ of $u/b$ on $[0,\infty)$ is positive. The quotient extends to zero by the derivatives and tends to zero at infinity. Put $v=Cb-u$. It is odd, nonnegative on the right and nonzero. A contact at $p>0$ would give
\[
 |D_p|v(p)=-\frac1\pi\int_0^\infty
 \left(\frac1{(p-y)^2}-\frac1{(p+y)^2}\right)v(y)\dd y<0 ,
\]
contradicting $Vv(p)=0$. At an endpoint contact $v'(0)=0$ and $v(p)=O(p^3)$. Commuting the derivative with the Poisson derivative and integrating by parts,
\[
 (|D_p|v)'(0)=-\frac2\pi\int_0^\infty\frac{v'(y)}{y^2}\dd y
             =-\frac4\pi\int_0^\infty\frac{v(y)}{y^3}\dd y<0 ,
\]
which contradicts $(Vv)'(0)=0$. All boundary terms vanish by the two growth bounds. This excludes the odd case.
\end{proof}

\begin{lem}[Improved decay]\label{sec:boost}
For a decaying solution of \eqref{eq:static} with $u$ even, the estimate \eqref{eq:staticdecay} holds with
\begin{equation}\label{eq:beta}
 \epsilon=\beta_0:=15/16 .
\end{equation}
\end{lem}
\begin{proof}
For $t\in\R$ put $v(t)=u(\e^t)$ and $W(t)=\e^t V(\e^t)$. By Theorem~\ref{th:tail},
\begin{equation}\label{eq:Wdec}
 W=c+O(\e^{-t}),\qquad c=1/\sqrt3,\qquad t\to+\infty ,
\end{equation}
with $\partial_t^d(W-c)=O_d(\e^{-t})$ for each $d\ge0$. Write $\zeta=-\ii\e^{t+\ii\theta}$ in the right lower quadrant, $0<\theta<\pi/2$. Let $\mathcal S$ take a trace at $\theta=\pi/2$ to $\partial_\theta$ of its harmonic extension there, with zero Neumann data at $\theta=0$ by evenness. Separation in this strip gives, for $z\in\C$ with $|\re z|<1$,
\[
 \mathcal S v=Wv,\qquad
 \mathcal S(\e^{zt})=-z\tan(\pi z/2)\e^{zt}.
\]
Indeed the angular solution is $\cos(z\theta)/\cos(\pi z/2)$ from the symmetry axis to the top. Equivalently $\mathcal S=-\K\partial_t$ on the real line. These identities apply to a bounded trace tending to a constant at the left by localization, or by uniqueness of the bounded extension after reflection.

Cut $v$ off by $\chi$ as in Lemma~\ref{firstdecay}. Then
\[
 (\mathcal S-c)\chi v=\chi(W-c)v+[\mathcal S,\chi]v .
\]
The right side and all derivatives are in $H^0_\gamma$ for every $0<\gamma<1$. In fact, off the transition the commutator is an exponentially decreasing kernel applied to bounded data on the other side, by \eqref{eq:K} and differentiation. Near the transition use the smooth trace. Start with an inverse line $\re z=-\gamma_0$ where $0<\gamma_0<\min(1,\epsilon)$. Between that line and any $-\gamma$, $\gamma_0<\gamma<1$, the angular eigenvalue calculation of Lemma~\ref{firstdecay} excludes every zero. The roots $\pm\ii\sigma$ lie on the zero line, which is never crossed. The inverse gains one order. The contour and density argument therefore gives $\chi v\in H^j_\gamma$ for all $j$. Integration of the first row from infinity gives the same pointwise rate for $f$. In particular, we can and do take
the exponent in \eqref{eq:beta}.
\end{proof}

\begin{lem}[A conjugate pair with zero integral]\label{staticvariation}
For a decaying real solution of \eqref{eq:static} with $f$ odd and $u$ even, let $F:\C_-\to\C$ be the bounded holomorphic function with trace $-f+\ii u$. The real and imaginary traces $h_1,k_1$ defined by
\begin{equation}\label{eq:variation}
 h_1+\ii k_1=-U(F/U)'
\end{equation}
are respectively even and odd, smooth at zero and $O(|p|^{-1-\beta_0})$ at infinity. With $d=q'/q$ they satisfy
\begin{align}
 3P h_1&=-\cos\Theta\,u-\sin\Theta\, f ,\label{eq:h1}\\
 k_1&=-u'+du-\Theta'f,\qquad
                 (P h_1)'=\tfrac13\cos\Theta\, k_1 .\label{eq:k1}
\end{align}
\begin{equation}\label{eq:zero}
 k_1=-\HH h_1,\qquad \int_\R h_1(p)\dd p=0 .
\end{equation}
\end{lem}
\begin{proof}
The function $F$ exists by Lemma~\ref{staticparity}. Substitution of $d=\sin\Theta/(3P)$ and the first row of \eqref{eq:static} in \eqref{eq:variation} gives \eqref{eq:h1} and the formula for $k_1$.
For the last equality differentiate the first expression. The two coefficients of $u$ combine as $\sin\Theta(\Theta'+V)=d\cos\Theta$. This cancellation fixes the sign in the estimate below.
Here $h_1$ is even and $k_1$ odd. Both are smooth at zero and $O(|p|^{-1-\beta_0})$ at infinity. To justify conjugacy with no polynomial ambiguity, the Poisson extension of $F$ is $O(|\zeta|^{-\beta_0})$ at infinity. Rescale half-annuli and majorize the boundary near the origin by $|p|^{-\beta_0}$, locally integrable since $\beta_0<1$. Local harmonic derivative bounds up to either ray, using \eqref{eq:beta}, give $F'=O(|\zeta|^{-1-\beta_0})$. The bounds on $U'/U$ follow from \eqref{eq:logU}. Thus \eqref{eq:variation} is a bounded analytic function tending to zero, with integrable traces. It satisfies
conjugacy by the Poisson formula.
For instance the Fourier transforms of both traces are continuous at zero by $L^1$ integrability, and away from zero they differ by the multiplier $\ii\sgn\xi$. Its jump forces the vanishing. Equivalently integrate \eqref{eq:variation} around a lower half-disk and use the decay on its semicircle.
\end{proof}

\begin{lem}[Positivity at the shifted exponent]\label{shiftedH}
For $h_1,k_1$ in Lemma~\ref{staticvariation} and $x=p>0$ define $H_1,K_1:\R\to\R$ by
\begin{equation}\label{eq:gamstat}
 \gamma=15/8,\qquad t=\log x,\qquad H_1(t)=x^\gamma h_1(x),\qquad K_1(t)=x^\gamma k_1(x).
\end{equation}
Then $H_1,K_1\in L^2(\dd t)$ and
\begin{equation}\label{eq:statpos}
 \int H_1 K_1\dd t\ge0,\qquad \|K_1\|_2\le\|H_1\|_2 .
\end{equation}
\end{lem}
\begin{proof}
For $x=p>0$, even pairing and \eqref{eq:zero} give
\begin{equation}\label{eq:subtracted}
 k_1(x)=\frac{2x}{\pi}\pv\int_0^\infty\frac{h_1(y)}{y^2-x^2}\dd y
       =\frac{2}{\pi x}\pv\int_0^\infty\frac{y^2h_1(y)}{y^2-x^2}\dd y .
\end{equation}
The two functions are square integrable since $\gamma<1+\beta_0$. The cancellation in \eqref{eq:zero} introduces the factor $(y/x)^2$ in \eqref{eq:subtracted}. Thus $y=x\e^s$ gives
\begin{equation}\label{eq:shift}
 K_1(t)=\frac1\pi\pv\int_\R
       \frac{\e^{(2-\gamma)s}}{\sinh s}H_1(t+s)\dd s,\qquad
 m_\gamma(\xi)=\tan\left(\tfrac\pi2(2-\gamma+\ii\xi)\right).
\end{equation}
The integral now lies in the actual strip of \eqref{eq:K}. No analytic continuation of an unbounded weighted operator is being used. For $r=2-\gamma=1/8$,
\[
 \re m_\gamma=\frac{\sin(\pi r)}{\cos(\pi r)+\cosh(\pi\xi)}\ge0,\quad
 |m_\gamma|^2=\frac{\cosh(\pi\xi)-\cos(\pi r)}
                   {\cosh(\pi\xi)+\cos(\pi r)}\le1 .
\]
Thus $\int H_1 K_1\dd t\ge0$ and $\|K_1\|_2\le\|H_1\|_2$.
\end{proof}

\begin{thm}[Vanishing of the decaying kernel]\label{th:kernel}
\resultnav{Theorem \thethm. Vanishing of the decaying kernel}
Every decaying solution of \eqref{eq:static} in Definition~\ref{sec:static} vanishes.
\end{thm}
\begin{proof}
By Lemmas~\ref{staticparity} and~\ref{oddRobin} only the real pair with $f$ odd and $u$ even remains. We use Lemmas~\ref{sec:boost}--\ref{shiftedH}.
Test \eqref{eq:k1} by $x^{2\gamma-1}h_1$ in $\dd x$. The boundary term $x^{2\gamma-1}P h_1^2$ vanishes at zero and at infinity. The resulting exact identity is
\begin{equation}\label{eq:main}
 \frac12\int_\R\left(P'-(2\gamma-1)\frac P x\right)H_1^2\dd t
    =\frac13\int_\R\cos\Theta\,H_1K_1\dd t .
\end{equation}
Using \eqref{eq:sharpslope} and $P/x\ge m$ we bound the left side above by $-(5m/8)\|H_1\|_2^2$. Split $\cos\Theta=3/4+(\cos\Theta-3/4)$. As $\cos\Theta\in[1/2,1]$, the multiplier inequalities bound the right side below by $-\|H_1\|_2^2/12$. But
\[
                 5m/8>5/32>1/12 .
\]
Consequently $H_1=K_1=0$. By \eqref{eq:variation}, $F/U$ is constant, and it tends to zero. Thus $F=0$.
\end{proof}

\begin{defn}[Coordinates at unit absolute curvature]\label{sec:dil}
From now on we use $(\eta_*,f_*)$ with $\kappa_*(0)=-1$ and $q(0)^2=K_c$ as in \eqref{eq:Kc}. Parametrize the boundary by $\ell\in\R$ using the increasing bijection $\ell\mapsto p(\ell)$ below. Define positive coefficients $M_0,a_*,b:\R\to(0,\infty)$ and operators on boundary functions by
\begin{equation}\label{eq:ell}
 p=\tfrac23\sinh(3\ell/2),\quad M_0=p_\ell,\quad
 a_*=M_0 V,\quad b=M_0/q^2,\quad D=\partial_\ell,\quad N=M_0|D_p| .
\end{equation}
Thus, for a test function $h\in C_c^\infty(\R)$, $(Nh)(\ell)=M_0(\ell)[|D_p|(h\circ p^{-1})](p(\ell))$. In \eqref{eq:ell}, $V$ and $q$ are evaluated at $p(\ell)$ and $b$ is a fixed coefficient. On each half-line set
\begin{equation}\label{eq:logend}
 j=\sgn p=\sgn\ell,\qquad s=|\ell|-\tfrac23\log 2,\qquad r=|Z(p(\ell))|.
\end{equation}
Hereafter we use $s_{\rm arc}$ for signed arclength when it occurs together with $s$.
\end{defn}

\begin{lem}[Limiting coefficients]\label{staticends}
Under length dilation by $c>0$, the speed, $p$, $P(0)$ and $B_*$ are multiplied by $c^{1/2},c^{3/2},c^{3/2},c^{3/2-\ii\omega}$, respectively. For the normalized wave in \eqref{eq:ell}, as $s\to\infty$ on either end,
\begin{equation}\label{eq:coeff}
 \log r=s+O(\e^{-3s/2}),\quad b\e^{-s/2}=1+O(\e^{-3s/2}),\quad
 a_*=a+O(\e^{-3s/2}),\quad \inf_\R a_*>0.
\end{equation}
Moreover $A_n=a+O(\e^{-3s/2})$ and $\inf_\R A_n>0$. Each remainder remains $O_d(\e^{-3s/2})$ after $\partial_s^d$, for every $d\ge0$.
\end{lem}
\begin{proof}
The dilation takes $f(Z)$ to $c^{3/2}f(Z/c)$, giving the factors by \eqref{eq:pot}. From \eqref{eq:ell}, $p=j(2/3)\e^{3s/2}(1+O(\e^{-3s}))$. Substituting \eqref{eq:unexpanded}, \eqref{eq:pot} and \eqref{eq:q} into \eqref{eq:pressure} and \eqref{eq:ell} gives the expansions. Strict positivity on the compact middle follows from \eqref{eq:pressure}.
\end{proof}

\begin{prop}[The dilation solution]\label{dilationmode}
\resultnav{Proposition \thethm. The dilation solution}
Let $G:\overline{\C_-}\to\C$ and $f_D,u_D:\R\to\R$ be given by
\begin{equation}\label{eq:dilation}
 G(\zeta)=Z(\zeta)U(\zeta)-\tfrac32\zeta,\qquad
 f_D(p)=-\re G(p),\qquad u_D(p)=\im G(p).
\end{equation}
Then $(f_D,u_D)$ is a bounded solution of \eqref{eq:static}. In \eqref{eq:logend}, as $s\to\infty$,
\begin{equation}\label{eq:Dstar}
 f_D=j\re(D_*\e^{\ii\om s})+O(\e^{-3s/2}),\quad
 u_D=-Df_D/a_*,\quad D_*=(3/2-\ii\om)B_*\ne0 .
\end{equation}
The error has the same order after every $\partial_s^d$, $d=0,1,\ldots$. In particular, on the right boundary as $r\to\infty$,
\begin{equation}\label{Bstarintro}
 f_*(Z)=\tfrac23 r^{3/2}+\re(B_*r^{w_0})+O(r^{-3/2}),\qquad B_*\ne0 .
\end{equation}
\end{prop}
\begin{proof}
The function $G$ is analytic and bounded by \eqref{eq:logU}--\eqref{eq:Z}. The second row of \eqref{eq:static} follows by lower conjugacy for $G=-f_D+\ii u_D$. For the first row write $d=q'/q$. Then
\[
 f_D'=\tfrac12-d\re(ZU)+\Theta' u_D,\qquad
 d\re(ZU)-\frac{\cos\Theta}{q^3}\im(ZU)=-\frac{\im Z}{q^2}=\tfrac12.
\]
Thus $f_D'=-Vu_D$. To read the asymptotics along a wing, the radial derivative at fixed angle differs from differentiation along the free boundary by the angular derivative times $\phi_r$. In $r\partial_r$ this costs $O(r^{-3/2})$ in the potential, since the angular derivative of its leading term at the displaced ray is $O(1)$ and the correction has bounded angular derivative. Therefore $(3/2-r\partial_r)$ acting on the positive potential in \eqref{eq:pot} gives exactly the expansion \eqref{eq:Dstar}. This also follows by multiplying \eqref{eq:Z} by $U$.

If $B_*=0$, \eqref{eq:Dstar} and \eqref{eq:coeff} give \eqref{eq:staticdecay} for $f_D,u_D$. Theorem~\ref{th:kernel} would force $u_D(0)=0$, whereas $u_D(0)=-q(0)^3/2$. Hence $B_*\ne0$, and $H\ne0$ by \eqref{eq:pot}. Thus
the conclusion follows from \eqref{eq:pot}.
\end{proof}

\begin{defn}[Weighted operators]\label{staticspaces}
For $d,\mu\in\R$ put $\br{\ell}=(1+\ell^2)^{1/2}$. Define the space of complex distributions
\begin{equation}\label{eq:weightedstatic}
 \mathcal H^d_\mu=\{h\in\mathcal D'(\R):\e^{\mu\br{\ell}}h\in H^d(\R)\},
 \qquad \|h\|_{\mathcal H^d_\mu}=\|\e^{\mu\br{\ell}}h\|_{H^d}.
\end{equation}
For pairs we use the sum of the two norms. With $a$ from \eqref{eq:omega} and $D,N,a_*$ from \eqref{eq:ell}, define a system $L_0$ and a scalar operator $\mathcal P$, initially on smooth compactly supported data, by
\begin{align}
 L_0(f,u)&=(Df+a_*u,Du-Nf)=(E_1,E_2),\label{eq:Lzero}\\
 \mathcal P f&=D(B_s Df)+aNf,\qquad B_s=a/a_* .\label{eq:Pstatic}
\end{align}
Here $E_1,E_2$ denote the components of the prescribed right side when we solve for $(f,u)$. The subscript in $B_s$ is a label. In the static problem fix $0<\lambda<1/2$. We use $\mu=\lambda$ for decay and $\mu=-\lambda$ for growth.
\end{defn}

\begin{lem}[Strip symbols]\label{staticstrip}
Equation \eqref{eq:Lzero} is equivalent to
\begin{equation}\label{eq:scalstatic}
 \mathcal P f=D(B_s E_1)-aE_2,\qquad u=(E_1-Df)/a_* .
\end{equation}
In the Fourier variable $\xi\in\R$ dual to $\ell$, the even and odd restrictions of $N$ have symbols $\xi\tanh(\alpha\xi)$ and $\xi\coth(\alpha\xi)$, respectively. Replacing $B_s$ by $1$ in \eqref{eq:Pstatic} and substituting $\xi=-\ii\rho$ gives the meromorphic functions of $\rho\in\C$
\begin{equation}\label{eq:roots}
 T_e(\rho)=\rho^2-a\rho\tan(\alpha\rho),\qquad
 T_o(\rho)=\rho^2+a\rho\cot(\alpha\rho).
\end{equation}
In $|\re\rho|<1/2$ the only zeros are a double zero of $T_e$ at zero and simple zeros of $T_o$ at $\pm\ii\om$. The first positive zero of $T_e$ is $1/2$, and $T_o$ has none through $3/2$.
\end{lem}
\begin{proof}
Eliminating $u$ gives \eqref{eq:scalstatic}.
The conformal map $\zeta=\tfrac23\sinh(3(\ell+\ii v)/2)$ on $-\alpha<v<0$ sends the bottom twice onto the slit below $-2\ii/3$. Even symmetry identifies the bottom values with Neumann condition, and odd symmetry gives Dirichlet condition. Conversely reflection gives the physical harmonic extension across the slit, the tip being removable for locally bounded fields. Separation gives the symbols $\xi\tanh(\alpha\xi)$ and $\xi\coth(\alpha\xi)$ respectively. These identities first hold on smooth data of compact support by uniqueness, then by the separated kernels. In each parity the corresponding symbols for the limiting scalar equation on a positive end are
\eqref{eq:roots}, since $B_s\to1$.
For a nonzero root the angular derivative of the separated potential solves $-v''=\rho^2 v$ with the opposite midpoint symmetry and $v'(\alpha)=a v(\alpha)$. Self-adjointness gives $\rho^2$ real. Since $a\alpha<1$, $T_e$ has a double zero at zero and no further imaginary root. Its first positive real zero is $1/2$ by monotonicity of $\tan x/x$. The odd symbol is nonzero at zero and has simple zeros $\pm\ii\om$, with no positive real root through $3/2$. There are four roots with multiplicity in $|\re\rho|<1/2$.
\end{proof}

\begin{lem}[Fredholm realization]\label{staticfred}
For $d\in\R$ and $\mu\in\{\lambda,-\lambda\}$, the operator $\mathcal P$ extends to a Fredholm map $\mathcal H^{d+2}_\mu\to\mathcal H^d_\mu$. Its kernel lies in $\bigcap_{h\in\R}\mathcal H^h_\mu$. In the distribution pairing extending $L^2(\dd\ell)$, the annihilator of its range is the kernel for $-\mu$.
\end{lem}
\begin{proof}
By Lemma~\ref{staticstrip} both vertical lines of inversion are free of zeros. Divide by $B_s$ and use a smooth partition into a compact middle and two ends, with the two end pieces related by parity. On the extended right half use the full-line inverses of \eqref{eq:roots} on $\re\rho=-\mu$, which gain two derivatives by the large-height symbols. Reflect for the other end. Use $D^2-1$ on the middle. Insert a second cutoff equal to one on the support of each first cutoff. The constant-coefficient normal kernels and their fixed derivatives away from the diagonal have exponential decay with every exponent below $3/2$. This follows by shifting the Fourier line within the pole-free strip, first integrating by parts sufficiently many times in frequency. The lost opposite-end interaction therefore decays in the sum of the two radii.
Locally $[D^2,\chi]$ has order one and $[N,\chi]$ has order zero for each spatial cutoff $\chi$, by the multiplier symbol or the first difference in the kernel. Outside the transition the nonlocal commutator has exponentially separated tails. The remaining variable errors have order at most one, with coefficients tending to zero. Composing on either side with an inverse gaining two derivatives leaves a compact error by truncation and local Rellich compactness. The local estimates at negative orders follow by duality, and the separated kernels obey the same bounds with derivatives on either factor.

For regularity, a distributional null vector satisfies
\[
 (D^2-1)u=-u-(D\log B_s)Du-(a/B_s)Nu .
\]
The inverse on the left has kernel $-\e^{-|\ell|}/2$. It gains two orders in either weight since $\lambda<1$, by the local Fourier multiplier estimate and exponential decay on separated intervals. The right side loses at most one since the normal kernel acts from $\mathcal H^d_{\pm\lambda}$ to $\mathcal H^{d-1}_{\pm\lambda}$. Iteration gives every fixed order. In particular an annihilator of the range solves this equation in the opposite weight by formal symmetry in $\dd\ell$ and gains the two missing orders.
\end{proof}

\begin{lem}[Change of weight]\label{statictraces}
Let $d\in\R$, $f\in\mathcal H^{d+2}_{-\lambda}$ and $\mathcal P f\in\mathcal H^d_\lambda$. Fix a smooth even cutoff $\chi_\infty$ vanishing near $\ell=0$ and equal to one for $|\ell|$ large. There are unique $C,J,B_+,B_-\in\C$ such that, with $s,j$ from \eqref{eq:logend}, $f$ equals, modulo $\mathcal H^{d+2}_\lambda$,
\begin{equation}\label{eq:traces}
 \chi_\infty(\ell)\big(C+Js+j\{B_+\e^{\ii\om s}+B_-\e^{-\ii\om s}\}\big).
\end{equation}
Consequently the Fredholm index for growth exceeds that for decay by four.
\end{lem}
\begin{proof}
For a growth-domain solution with decaying data cut to a single positive end in each parity and move the inverse line from $+\lambda$ to $-\lambda$. The coefficient error gains $3/2>2\lambda$ and the separated errors gain any exponent smaller than $3/2$. Hence the transformed data have both weights. Moving the line first for compact smooth data gives precisely
\eqref{eq:traces}
modulo a function in the decaying domain. Interior transform evaluations, including the derivative at zero, are continuous in the two data norms by exponential slack, so approximation gives the general statement. In \eqref{eq:traces} $j=\sgn p$.
Adjoin these four traces, cut off to the ends, to the decaying domain. They are independent modulo that domain. This holds even at negative orders. A decaying distribution tends to zero on translated compact tests. Translate a combination of the four traces through integer multiples of $2\pi/\om$ on the positive end. Boundedness forces $J=0$ and the remaining periodic distribution must vanish. Averaging against $1,\e^{\pm\ii\om s}$ over a period removes the other three coefficients. The images of the added traces lie in the decaying target. By the expansion, the enlarged operator has the growing kernel and its range equals the intersection of the growing range with the decaying target. This target maps onto the finite-dimensional growing quotient by density. Thus, writing $i_-$ for growth and $i_+$ for decay, we have
$i_-=i_++4$.
\end{proof}

\begin{thm}[The stationary inverse]\label{th:C}
\resultnav{Theorem \thethm. The stationary inverse}
For every $d\in\R$ and $0<\lambda<1/2$, $\mathcal P$ of Lemma~\ref{staticfred} has indices $-2,2$ in decay and growth, respectively. The kernel of $L_0$ in $(\mathcal H^d_\lambda)^2$ is zero. Its kernels in $(\mathcal H^d_{-\lambda})^2$ and $L^\infty(\R;\C^2)$ both equal
$\operatorname{span}\{(1,0),(f_D,u_D)\}$ with \eqref{eq:Dstar}. The growing scalar realization is onto. In decay its range consists exactly of the data orthogonal to $1$ and $f_D$ in $\dd\ell$.
\end{thm}
\begin{proof}
By Lemmas~\ref{staticfred} and~\ref{statictraces},
\[
 i_-=i_++4,\qquad i_-=-i_+,\qquad i_- =2,\quad i_+=-2.
\]
The second equality uses the opposite-weight identification just proved. By \eqref{eq:scalstatic} each scalar null vector $f$ gives a pair $(f,-Df/a_*)$ and conversely. Theorem~\ref{th:kernel} therefore makes the decaying kernel zero. Duality gives surjectivity in growth, so the growing kernel has dimension two. The constant pair $(1,0)$ and the solution $(f_D,u_D)$ of Proposition~\ref{dilationmode} are bounded and belong to this kernel. They are independent by \eqref{eq:Dstar}. Every bounded solution belongs to the growing space by regularity. The description of the decaying range follows by Lemma~\ref{staticfred}.
\end{proof}

\begin{cor}[Inverses at fixed orders]\label{staticorders}
Let $d\in\R$. For $\mu=\lambda$ the inverse of $\mathcal P$ on its range in $\mathcal H^d_\mu$ is bounded into $\mathcal H^{d+2}_\mu$. For $\mu=-\lambda$ there is a bounded right inverse between these spaces specified at every order by
\begin{equation}\label{eq:statchi}
 \int\chi f\dd\ell=0,\qquad \int\chi f_D f\dd\ell=0,
\end{equation}
where $\chi\in C_c^\infty(\R)$ is fixed, even, nonnegative and positive on an interval where $f_D\ne0$. We interpret both integrals by duality at negative orders.
For $m_1\in\{4,6\}$ let $Z=(f,u)\in(\mathcal H^{1-m_1}_\mu)^2$ and $E=L_0Z$. If $\mu=-\lambda$ require \eqref{eq:statchi}. For either sign one has
\begin{equation}\label{eq:staticnegative}
 \|Z\|_{\mathcal H^{1-m_1}_\mu}\lesssim
      \|E\|_{\mathcal H^{-m_1}_\mu}.
\end{equation}
\end{cor}
\begin{proof}
Parity and $\int\chi f_D^2\dd\ell>0$ give independence on the kernel. Closed range gives a bounded inverse on the range in decay. In growth we have a bounded right inverse with these two normalizations, fixed independently of the order.
Indeed the scalar right side $D(B_s E_1)-aE_2$ has order $-1-m_1$ in this weight. The estimate gives order $1-m_1$ for $f$, then $u=(E_1-Df)/a_*$ and $Du=E_2+Nf$ both have order $-m_1$. Differentiating $\e^{\mu\br{\ell}}u$ recovers $1-m_1$ for $u$.
\end{proof}

\begin{prop}[Solvability of the first correction]\label{sec:compat}
\resultnav{Proposition \thethm. Solvability of the first correction}
Use the parametrization $Z_*(s_{\rm arc})$ of Definition~\ref{physicalNR}. Write $z=(X,Y)$ for a fluid point and $r=|z|$. Let $\nu:\R\to(0,\infty)$ be the horizontal velocity on the surface. Extend $f_D$ of \eqref{eq:dilation} into the fluid by the following formula, and express $u_D$ in arclength,
\begin{equation}\label{eq:nuphys}
 \nu=q_*\mathbf t_X,\qquad f_D(z)=(3/2-z\cdot\nabla)f_*(z),
 \qquad u_D=q_* Z_*\cdot n.
\end{equation}
There is a unique pair of smooth functions $f_1:\overline{\Omega_*}\to\R$ and $u_1:\R\to\R$, with $f_1$ harmonic in $\Omega_*$ and even in $X$, and $u_1$ odd in $s_{\rm arc}$, satisfying
\begin{equation}\label{physicalone}
\begin{aligned}
 q_*\partial_{s_{\rm arc}}(f_1\circ Z_*)+(A_*/q_*)u_1&=-f_D\circ Z_*,\\
 q_*\partial_{s_{\rm arc}}u_1-q_*\partial_n f_1(Z_*)&=-u_D
\end{aligned}
\end{equation}
and the following conditions at infinity. With $p_c=3/2-w_0$, $D_*=p_c B_*$ and
\begin{equation}\label{eq:Cone}
 C_1=-\frac{(2w_0+1/2)D_*}{T_e(1/2+w_0)},
\end{equation}
one has $f_1=O((1+r)^{1/2})$ in the fluid and
\begin{equation}\label{eq:correctiontrace}
 \gamma_*f_1=\re(C_1r^{1/2+w_0})+O(r^{-2/5}),\qquad u_1/\nu=O(1)
\end{equation}
on either end as $r\to\infty$. Here $\gamma_* f_1$ and $u_1/\nu$ are evaluated at the same boundary point of radius $r$, and both error bounds persist after $(r\partial_r)^d$ for every $d\ge0$. In the coordinate $\ell$, writing $f_1$ also for its trace, \eqref{physicalone} is equivalent to
\begin{equation}\label{eq:f1rows}
 Df_1+a_*u_1=-b f_D,\qquad Du_1-Nf_1=-b u_D .
\end{equation}
\end{prop}
\begin{proof}
On the surface, $\re(ZU)=Z_*\cdot\nabla f_*$ and $\im(ZU)=q_* Z_*\cdot n$. This identifies \eqref{eq:nuphys} with \eqref{eq:dilation}. Composing \eqref{physicalone} with the surface coordinate and multiplying by $b$ gives \eqref{eq:f1rows}, since $bq_*\partial_{s_{\rm arc}}=D$, $bA_*/q_*=a_*$ and $bq_*\partial_n=N$ on harmonic extensions.
The scalar source $ab u_D-D(B_s b f_D)$ is even. By $u_D=-Df_D/a_*$ and \eqref{eq:coeff}, its coefficient at $\e^{(1/2+w_0)s}$ in the real-part convention is $-(2w_0+1/2)D_*$. The angular test gives $T_e(1/2+w_0)\ne0$. Subtracting $\mathcal P l_1$, where $l_1(\ell)=\chi_\infty(\ell)\re(C_1\e^{(1/2+w_0)s})$ with $\chi_\infty$ as in Lemma~\ref{statictraces}, leaves a residual whose $\partial_s^d$ derivatives are $O_d(\e^{-s})$ for $d\ge0$. Hence the test against $f_D$ vanishes by parity. The test against one must exclude a possible constant from the middle.

For $R>0$ large let $\Omega_R=\Omega_*\cap\{|z|<R\}$ and $C_R=\partial\Omega_R\cap\{|z|=R\}$. Use $n$ for the outward unit normal of $\Omega_R$, so $n=z/R$ on $C_R$. Integrate the residual from $-\ell$ to $\ell$, where $\ell>0$ and $R$ is the radius of the endpoint labelled by $\ell$. The result is exactly
\begin{equation}\label{eq:compatflux}
 a(2|\Omega_R|-R|C_R|)
 -\big[B_s b f_D+(B_s-aT)D l_1\big]_{-\ell}^{\ell}.
\end{equation}
Here $T$ is the Fourier multiplier in $\ell$ with symbol $\tanh(\alpha\xi)/\xi$ and acts on $Dl_1$. Indeed in the even problem $N=-DTD$, and $bu_D\dd\ell=Z_*\cdot n\dd s_{\rm arc}$. The divergence of position gives the area term. To evaluate it using only data on the outer arc, integrate the vertical momentum equation for the stationary velocity $\mathbf v=\nabla f_*$ and pressure $P_*$ from \eqref{eq:steadypress},
\[
 |\Omega_R|=-\int_{C_R}\big[v_Y(\mathbf v\cdot n)+P_* n_Y\big]\dd s_{\rm arc}.
\]
The free edge has zero convective flux and zero pressure. Here $v_Y$ denotes the vertical velocity component.

The leading sector has area $\alpha R^2$ and arc length $2\alpha R$, which cancel in the difference. By \eqref{eq:sectorpot} the velocity has powers $1/2,-1\pm w_0$ with remainder $O(R^{-5/2})$, and the angular corrections to the endpoints have powers $-3/2\pm w_0$ with remainder $O(R^{-3})$. Thus the first cross terms in the flux and the first endpoint variations contribute only $R^{1/2\pm w_0}$. The square of the correction, the product with the remainder and the second-order endpoint terms all cost $O(R^{-1})$. Replacing $R$ by $\e^s$ in the two remaining powers has the same cost. The bracket of endpoint values has these powers up to $o(1)$ as well, since $T$ has exponentially separated tails with every rate below $3/2$. The whole integral is therefore $\re(c_1\e^{(1/2+w_0)s})+o(1)$ for some $c_1\in\C$. Integrability gives a finite limit, which forces $c_1=0$ by taking sequences of fixed phase. The limit is zero. Thus both conditions of Theorem~\ref{th:C} hold. Inverting at decay $2/5$ and restoring the lift gives even $f_1$ and odd $u_1$.

Here $f_1$ in the boundary system denotes the trace of the harmonic potential of \eqref{physicalone}. Its extension is uniquely specified by growth $O((1+|\zeta|)^{1/3})$ in the potential plane, by Poisson extension and odd reflection of the difference. By $\log r=s+O(\e^{-3s/2})$ in \eqref{eq:coeff}, $r^{1/2+w_0}$ and $\e^{(1/2+w_0)s}$ differ by $O(\e^{-s})$. This verifies the physical normalization. The formula for $u_1$ gives $(r\partial_r)^d(u_1/\nu)=O_d(1)$ for every $d\ge0$.
For two such pairs, the trace difference is in the decaying domain of \eqref{eq:Pstatic} at any exponent below $2/5$. Theorem~\ref{th:C} and \eqref{eq:scalstatic} give uniqueness on the boundary, and the preceding reflection argument gives it in the fluid.
\end{proof}
\section{The linear problem in the sector}\label{ch:sector}
The sector problem has two distinct uses. For real data in backward time $\tau$, we match a coefficient of the solution with $B_*$ in \eqref{Bstarintro}. Its uniqueness at purely imaginary parameters eliminates a possible limit in the proof of the linear estimate. At the vertex we allow a constant and two bounded oscillations, and first exclude only a logarithm. At large radius the condition distinguishes the two rays. In particular no condition of vanishing at the vertex is imposed.
\begin{defn}[Time and length scales]\label{Pwgoal}
Let $g,\tau_0>0$ denote gravity and the time unit. Fix $X_0\ge2$ and take $-\tau_0/X_0\le t<0$. With $A=\pi/\omega$ from \eqref{eq:omega}, choose for now a constant $\varepsilon_0>0$ and a smooth bounded function $v:[X_0,\infty)\to\R$. Put
\begin{equation}\label{scales}
\begin{gathered}
 \tau=-t,\quad x=\tau_0/\tau,\quad h=\tau/x,\quad
 \delta=\varepsilon_0\exp(-Ax+v(x)),\quad S=\sqrt\delta,\\
 L=g h^2\delta,\qquad m=A-v'(x)+4/x=-\partial_x\log L .
\end{gathered}
\end{equation}
Thus $x\ge X_0$ and $h,\delta,S,L$ are positive functions of $x$. We specify $\varepsilon_0,v$ by matching later. The length $L$ is prescribed before computing the curvature.
\end{defn}

We measure time, length and potential in units of $\tau_0$, $g\tau_0^2$ and $g^2\tau_0^3$ respectively. Thus $g=\tau_0=1$ in the sector, $x=1/\tau$ and $h=x^{-2}$.

\begin{defn}[Boundary variables in the sector]\label{sectorboundary}
With $a=\sqrt3/2$ and $\alpha=\pi/3$ write
\begin{equation}\label{eq:wedgerays}
 (\xi,y)=(R\sin\vartheta,-R\cos\vartheta),\quad R>0,\quad
 |\vartheta|<\alpha,\qquad D_R=R\partial_R .
\end{equation}
On the boundary $\vartheta=j\alpha$, $j=\pm1$, the position and outward unit normal are $(jaR,-R/2)$ and $n_j=(j/2,a)$. For a pair of traces $F=(F_j)_{j=\pm1}$ write $\mathcal E_{\rm w}F$ for their harmonic extension to the sector. Initially take each $F_j\in C_c^\infty(0,\infty)$ and the bounded extension. Define
\begin{equation}\label{eq:wedgeN}
 (G_{\rm w}F)_j=\tfrac1a\partial_{n_j}\mathcal E_{\rm w}F,\qquad
 \Nm F=aR G_{\rm w}F .
\end{equation}

In backward time the potential is $-\phi(-\tau,\xi,y)$. At the wave $-\phi_{\rm w}$ in \S\ref{fixedframe}, let $F_j$ be the trace of its first variation at fixed position, and let $U_j$ be $\sqrt R$ times the outward normal displacement. We allow complex values by linearity. For each ray the unknown $(F_j,U_j)$ and source $H_j=(H_{1j},H_{2j})$ are functions of $(\tau,R)$ with values in $\C^2$. Define $V_j,G_j$ as functions of $(x,z)$ by
\begin{equation}\label{eq:midscale}
 \rho=R/h^2,\qquad z=\log\rho,\qquad V_j=h^{-3}(F_j,U_j),\qquad G_j=h^{-3}H_j .
\end{equation}
We omit $j$ in formulas valid on either ray.
\end{defn}

\begin{lem}[Equations on the rays]\label{sectorrows}
In the variables of Definition~\ref{sectorboundary} the linearization of \eqref{euler} on the rays, with forcing $H$ added, is
\begin{equation}\label{Plabforce}
 (jD_R+\sqrt R\partial_\tau)F+a U=H_1,\qquad
 (jD_R+\sqrt R\partial_\tau)U-\Nm F=H_2 .
\end{equation}
In $\ell=\log R$ the operator $\Nm$ acts on $(F_++F_-)/2$ and $(F_+-F_-)/2$ by the respective Fourier multipliers $\sigma\tanh(\alpha\sigma)$ and $\sigma\coth(\alpha\sigma)$, where $\sigma$ is dual to $\ell$. The diagonal term after \eqref{eq:midscale} is
\begin{equation}\label{Pmid}
 j\partial_z-\sqrt\rho\,\big[\dx+(4/x)(\partial_z-3/2)\big] .
\end{equation}
\end{lem}
\begin{proof}
Write $b_j(\tau,R)$ for the vertical displacement at fixed $\xi=jaR$. Then $a b_j=U_j/\sqrt R$ by projection onto $n_j$. The pressure is $P_{\rm w}=-y-R/2$, so $-\partial_y P_{\rm w}=a^2$ at the boundary. The variations of the pressure and kinematic conditions are, suppressing $j$ on the traces,
\[
 -\partial_\tau F-j\sqrt R\partial_R F-a^2 b,\qquad
 -\partial_\tau b-\partial_\xi(a\sqrt R\, b)+G_{\rm w} F .
\]
Multiplication by $-\sqrt R$ and $-aR$, respectively, gives the left sides of \eqref{Plabforce} since $\partial_\xi=(j/a)\partial_R$ along the ray.
The symbol formulas follow by solving $\widehat F_{\vartheta\vartheta}=\sigma^2\widehat F$ on $-\alpha<\vartheta<\alpha$. The extensions for the half-sum and half-difference are obtained by multiplying by $\cosh(\sigma\vartheta)/\cosh(\sigma\alpha)$ and $\sinh(\sigma\vartheta)/\sinh(\sigma\alpha)$, respectively. Apply the outward derivative $j\partial_\vartheta$ on $\vartheta=j\alpha$. The kernels on separated intervals decay as $\e^{-3|\ell-\ell'|/2}$ by the same strip symbols as in Lemma~\ref{staticstrip}.
Finally $\partial_\tau x=-1/h$ and $(\log h)'=-2/x$. In fact at fixed $R$, $\partial_x z=4/x$ and $\partial_x(h^3)/h^3=-6/x$.
\end{proof}

\begin{thm}[Solution for a time-dependent source]\label{Zwindows}
\resultnav{Theorem \thethm. Solution for a time-dependent source}
Fix $X_0\ge2$, $d>0$ and $0<\eta<1/2$. Let $G_j:[X_0,\infty)\times\R\to\C^2$ be smooth for $j=\pm1$. Assume that on both rays, for all integers $l,m\ge0$,
\begin{equation}\label{eq:sectorinput}
 |\dx^l\partial_z^m G_j(x,z)|\le C_{lm}\e^{-dx}\min(\rho^\eta,\rho^{-7/8}),
 \qquad \rho=\e^z.
\end{equation}
There is a complex linear map $G\mapsto V$ giving a smooth solution $V_j=(V_{1j},V_{2j})$ of \eqref{Plabforce} in the variables \eqref{eq:midscale}. Its value at $x$ uses only $G(x',\cdot)$ for $x'\ge x$. There are smooth $C,B_-:[X_0,\infty)\to\C$ such that for $0<\eta'<\eta$ and $l,m\ge0$,
\begin{equation}\label{eq:sectoroutput}
\begin{aligned}
 P_j(x,z)&=C(x)+jB_-(x)\e^{-\ii\omega z},
 &|\dx^l(C,B_-)|&\lesssim_l\e^{-dx},\\
 |\dx^l\partial_z^m(V_j-(P_j,-j\partial_z P_j/a))|
 &\lesssim_{lm}\e^{-dx}\rho^{\eta'}
 &&(0<\rho\le1),\\
 |\dx^l\partial_z^m V_j|&\lesssim_{lm}\e^{-dx}\rho^{-11/8}
 &&(\rho\ge1).
\end{aligned}
\end{equation}
At each order the constants use finitely many $C_{lm}$ and may depend on $d,\eta,\eta'$. The same solution works for all admissible exponents of the same source.
\end{thm}

The absence of $\log\rho$ and $j\e^{\ii\omega z}$ in \eqref{eq:sectoroutput} is imposed before taking the real part. We first solve a problem with parameter $\lambda$. Its homogeneous solutions determine the coefficient needed for matching. In \S\ref{Ztime} we return to the time variable to complete the \hyperref[pf:Zwindows]{proof} of Theorem~\ref{Zwindows}.

\subsection{The transformed equations and their index}\label{Zfredholm}
\begin{defn}[Laplace and travel coordinates]\label{Zwedge}
For each ray put $\ell=\log R$. Transform in $\tau$ with kernel $\e^{-\lambda\tau}$, initially on compactly supported distributions with support in $[0,\infty)$. For the resulting boundary problem fix $\lambda\in\C\setminus\{0\}$ with $\re\lambda\ge0$. We retain the letters $F_j,U_j,H_j$ for the transformed functions of $\ell$ and write $'=\partial_\ell$ in the vertex expansion. For constants $C,J_0,B_\pm\in\C$ we allow a leading pair $(P_j,-jP_j'/a)$ as $\ell\to-\infty$, with
\begin{equation}\label{Zfour}
 P_j=C+J_0\ell+j(B_+\e^{\ii\om \ell}+B_-\e^{-\ii\om \ell}),\quad
 \om\tanh(\alpha\om)=a,\quad\om>0 ,
\end{equation}
and a remainder decaying as a positive power of $R$. On the two rays introduce the signed travel time $Y$ and the corresponding boundary potential $p$ by
\begin{equation}\label{eq:Ztravelcoord}
\begin{gathered}
 Y=2j\sqrt R,\qquad u=|Y|,\qquad p=Y^3/12,\qquad G=p'(Y)|D_p|,\\
 L=\partial_Y+\lambda,\qquad c=2a/u,\qquad g=H/\sqrt R .
\end{gathered}
\end{equation}
A pair $(F,U)$ on $\R\setminus\{0\}$ is obtained by setting $(F,U)(Y)=(F_j,U_j)(\log(Y^2/4))$ for $j=\sgn Y$, and likewise for $H$. In the transformed problem $L$ and $G$ are spatial operators, $c>0$ is a coefficient and $g=(g_1,g_2)$ is the source. In particular
\[
 (GF)(Y)=p'(Y)[|D_p|(F\circ p^{-1})](p(Y)).
\]
We require local $H^1$ regularity away from $Y=0$ and the following condition at infinity,
\begin{equation}\label{eq:Zoutgoing}
 X=(u^{1/4}F,u^{-1/4}U)^\top,\qquad
 \sup_{|v|\ge2}\|X\|_{H^1(v,v+1)}<\infty,\qquad
 \lim_{v\to-\infty}\|X\|_{H^1(v,v+1)}=0 .
\end{equation}
\end{defn}

\begin{lem}\label{Zcoord}
The transformed equations are
\begin{equation}\label{Zrays}
 \begin{split}
 (j\partial_\ell+\lambda\sqrt R)F_j+aU_j&=H_{1j},\\
 (j\partial_\ell+\lambda\sqrt R)U_j-(\Nm F)_j&=H_{2j}.
 \end{split}
\end{equation}
After division by $\sqrt R$ they take the form
\begin{equation}\label{Ztravel}
       LF=-cU+g_1,\qquad LU=GF+g_2 .
\end{equation}
For $Y\ne0$ the difference $G-|D_Y|$ has integral kernel in the variable $V\in\R$
\begin{equation}\label{Zkernel}
 K(Y,V)=\frac{Y^2+4YV+V^2}{\pi(Y^2+YV+V^2)^2}.
\end{equation}
\end{lem}
\begin{proof}
Distributional differentiation of fields supported in $\tau\ge0$ gives the factor $\lambda$, including a possible atom in the derivative at zero. This gives \eqref{Zrays} first for $\re\lambda>0$. At the imaginary axis we use the same operator by continuity of its coefficients.
For the sign and density of the nonlocal term, $p=(2/3)jR^{3/2}$ is the value of $-\phi_{\rm w}$ on the rays. The analytic function $-(2\ii/3)(-y+\ii\xi)^{3/2}$ has this real part and maps the sector onto the lower half-plane. Its derivative has modulus $\sqrt R$. Consequently the log normal derivative $R\partial_n$ becomes $R^{3/2}|D_p|$. We next divide both equations by $\sqrt R$.
Now $j\partial_\ell=\sqrt R\,\partial_Y$ and $p'(Y)=R$. Off the diagonal the kernel of $G$ is $-9Y^2 V^2/(\pi(Y^3-V^3)^2)$.
Indeed, for $Y\ne0$ the difference is
$-\partial_Y\partial_V\log(Y^2+YV+V^2)/\pi$, by subtracting the logarithmic kernels before differentiation. The primitive has identical limits at both infinities. There is no diagonal distribution left. Thus $|K|\lesssim (u+|V|)^{-2}$. For $|V|<u/2$ or $|V|>2u$ the full off-diagonal kernel of $G$ is bounded by $C\min(u,|V|)^2/\max(u,|V|)^4$.
\end{proof}

\begin{defn}[Local auxiliary equation]\label{Zpatch}
Fix $\lambda_0\in\C$ with $\lambda_0\ne0$, $\re\lambda_0\ge0$. Work in a sufficiently small relative neighborhood of $\lambda_0$ in $\{\re\lambda\ge0\}$ avoiding zero, and choose $A_0>2$ uniformly there. Set $\epsilon=1$ if $\im\lambda_0\le0$ and $\epsilon=-1$ otherwise. On $\{Y: u=|Y|>A_0\}$ use $'=\partial_Y$ and let
\begin{equation}\label{eq:Zspace}
 \HZ=L^2(\{|Y|>A_0\},u\dd Y;\C).
\end{equation}
Given $h\in\HZ$ and the source $g$ in \eqref{eq:Ztravelcoord}, replace $GF$ by $-\epsilon\ii F'+h$ in \eqref{Ztravel}. The resulting system for $X$ of \eqref{eq:Zoutgoing} is
\begin{equation}\label{eq:Zmatrix}
\begin{aligned}
 X'&=M_\lambda X+
   \binom{u^{1/4}g_1}{u^{-1/4}(h+g_2-\epsilon\ii g_1)},\\
 M_\lambda(Y)&=-\la I+u^{-1/2}\begin{pmatrix}0&-2a\\\epsilon\ii\la&0\end{pmatrix}
     +u^{-1}\operatorname{diag}(j/4,2\epsilon\ii a-j/4).
\end{aligned}
\end{equation}
For $Y,V$ on the same component let $\mathcal U_\lambda(Y,V)\in\C^{2\times2}$ solve $\partial_Y\mathcal U_\lambda=M_\lambda(Y)\mathcal U_\lambda$, $\mathcal U_\lambda(V,V)=I$. On these intervals the supremum in \eqref{eq:Zoutgoing} is taken over $|v|\ge A_0+1$.
\end{defn}

\begin{lem}[Propagation on the two unbounded intervals]\label{Zode}
In each of the parameter neighborhoods of Definition~\ref{Zpatch}, for $A_0$ sufficiently large and $b_0=\re\lambda$,
\begin{equation}\label{Zprop}
 \|\mathcal U_\lambda(Y,V)\|\le C\e^{-b_0(Y-V)/2}\quad(Y\ge V)
\end{equation}
on each connected interval. Let $h\in\HZ$ and let $g_1,g_2$ be measurable on $u>A_0$ with $u^{11/4}g_i\in L^\infty$. Each prescribed $X(A_0)\in\C^2$ and \eqref{eq:Zoutgoing} determine a unique locally $H^1$ solution of \eqref{eq:Zmatrix} on the two intervals. The unit-interval $H^1$ norms of $X$ are uniformly bounded by a constant times $|X(A_0)|+\|h\|_{\HZ}+\sum_i\|u^{11/4}g_i\|_\infty$. The contribution of $h$ is controlled by
\begin{equation}\label{Zhin}
 \int_{u>B}u^{-1/4}|h|\dd Y\le 2 B^{-1/4}\|h\|_{\HZ},\qquad B\ge A_0 .
\end{equation}
\end{lem}
\begin{proof}
We give the calculation for $\epsilon=1$. Complex conjugation of the system with the parameter and data conjugated gives $\epsilon=-1$ at the reflected center. Near a purely imaginary center the coefficient of $u^{-1/2}$ in $M_\lambda$ has eigenvalues $\pm\sqrt{-2a\ii\la}$ with gap bounded below. Their real parts are $O(b_0)$ since the roots are imaginary on this boundary interval. In this eigenbasis the matrix $B$ of the $u^{-1}$ coefficient has both diagonal entries $\ii a$, the half trace. Write $D_0=\operatorname{diag}(d_1,d_2)$ for the eigenvalue matrix. The substitution by $I+u^{-1/2}S_0$, with zero diagonal and
$(S_0)_{ij}=-B_{ij}/(d_i-d_j)$ for $i\ne j$, leaves
\[
 -\la I+u^{-1/2}D_0+u^{-1}\ii a I+O(u^{-3/2}).
\]
Indeed the added order $u^{-1}$ term is $[D_0,S_0]$, and differentiating the substitution costs $O(u^{-3/2})$. Take $A_0$ so large that $C b_0/\sqrt{A_0}\le b_0/2$. Integrating the differential inequality for the squared norm gives
\eqref{Zprop}.
For $b_0=0$ the reversed evolution is bounded by the same argument. Away from the imaginary axis take $C/\sqrt{A_0}\le\inf b_0/2$ in the original matrix.
Integrate from $-\infty$ on the negative end and from the positive cut on the other. Cauchy--Schwarz with \eqref{eq:Zspace} gives \eqref{Zhin}, since $\int_{|Y|>B}|Y|^{-3/2}\dd Y=4B^{-1/2}$.
The contributions of $g_i$ are absolutely integrable as well. This gives a uniform bound on $X$ and, by the differential equations, a uniform $H^1$ bound on each unit interval. Both bounds tend to zero on the negative end as $Y\to-\infty$. Conversely a solution with the prescribed bounds and vanishing at the negative end is recovered by these integrals whenever $h\in\HZ$, by \eqref{Zprop} and passage to the limit in the initial value. For $b_0>0$ boundedness there suffices.
\end{proof}

\begin{defn}[Equation for the auxiliary source]\label{Zaux}
Fix a smooth cutoff $\chi:[0,\infty)\to[0,1]$, zero for $u\le A_0/2$ and one for $u\ge3A_0/4$. Write $\chi$ also for $\chi(|Y|)$, with $'=\partial_Y$. Let $K$ denote the integral operator with kernel \eqref{Zkernel}. For $\epsilon$ from Definition~\ref{Zpatch} let $T_\lambda$ be the Fourier multiplier on $L^2(\R_Y)$ with symbol
\begin{equation}\label{eq:Zmult}
 t_\lambda(\xi)=
 \begin{cases}
 (|\xi|-\epsilon\xi)/(\ii\xi+\la)^2,&\epsilon\xi<0,\\
 0,&\epsilon\xi\ge0 .
 \end{cases}
\end{equation}
For a pair $F,U$ defined on both rays the equation for $h$ on $u>A_0$ is
\begin{align}
 h&=KF+(|D_Y|+\epsilon\ii\partial_Y)((1-\chi)F)+T_\la W,\label{Zextra}\\
 W&=\chi(-c'U-cGF+Lg_1-cg_2)+2\chi'(-cU+g_1)+\chi'' F.\nonumber
\end{align}
Here $W:\R\to\C$ is set to zero on $u\le A_0/2$.
\end{defn}

\begin{lem}[Equivalence after matching]\label{Zdefect}
Let $g_1,g_2:\R\setminus\{0\}\to\C$ be smooth with $|g_i|+|Yg_i'|=O(u^{-11/4})$ as $u\to\infty$, and $h\in\HZ$. Suppose $(F,U)\in H^1_{\rm loc}(\R\setminus\{0\};\C^2)$ solves \eqref{Zrays} for $0<u<A_0$ and \eqref{eq:Zmatrix} in the variables $X$ for $u>A_0$. Assume $F$ is integrable near $Y=0$ and \eqref{eq:Zoutgoing} holds. The local $H^1$ assumption includes equality of the two traces at each cut $Y=\pm A_0$. For $A_0$ sufficiently large, \eqref{Zextra} is then equivalent to \eqref{Ztravel} on the tails.
\end{lem}
\begin{proof}
Again take $\epsilon=1$. On $\xi<0$ we have $|\ii\xi+\la|\ge c_0(1+|\xi|)$ uniformly on a small neighborhood. Thus $T_\lambda:L^2\to H^1$ is norm holomorphic there, even across the boundary segment, by the geometric series. Its convolution kernel $k_\lambda$ satisfies
\[
 |k_\lambda(q)|\le C\begin{cases}
 1+|\log|q||,&0<|q|\le1,\\
 |q|^{-2},&|q|>1.
 \end{cases}
\]
For the first bound integrate the symbol up to $1/|q|$ and integrate by parts once on the rest. For the second integrate by parts twice, including the jump of its first derivative at zero. Minkowski's inequality now bounds convolution on $L^2_{\rm uloc}$, the space with norm $\sup_v\|\,\cdot\,\|_{L^2(v,v+1)}$.

Suppose the interior equations hold and both traces match. The first equation gives continuity of $F'$ across the cuts for smooth given data. Put $d=LU-GF-g_2$ on the tails and zero inside. The auxiliary row gives $d=h-\ii F'-GF$ there in the sign convention of \eqref{Zextra}. Thus $d\in L^2_{\rm uloc}$ by the scaled bounds on $F$, the local order-one estimate and the separated kernel bound for $G$, together with $h\in\HZ$. This uses no uniform bound on $U$ itself. In distributions on the line,
\[
 (\partial_Y+\lambda)^2(\chi F)=W-\chi c d.
\]
There are no point masses at the cuts. The right side belongs to $L^2$ by the bounds below. To apply the multiplier identity multiply $\chi F$ by a cutoff equal to one for $u<B$ and zero for $u>2B$. The new terms have $L^2$ norms at most
$C B^{1/2}(B^{-1}B^{-3/4}+B^{-2}B^{-1/4})$, by the first row and the bounds on $X$. The left side after applying $T_\lambda$ converges locally to $(|D_Y|+\ii\partial_Y)(\chi F)$ by the separated kernel of $|D_Y|$. Thus \eqref{Zextra} implies $d=T_\lambda(\chi c d)$ on the tails. Hence
\[
 \|d\|_{L^2_{\rm uloc}}\le (2a/A_0)\|k_\lambda\|_1\|d\|_{L^2_{\rm uloc}} .
\]
Enlarge $A_0$ once so this factor is less than one uniformly. Conversely a solution of the original equations in the stated class has $d=0$ and hence satisfies \eqref{Zextra} with $h=GF+\ii F'$.
\end{proof}

\begin{lem}[The indicial roots]\label{Zroots}
Let $r\in[0,1]$ be a real parameter multiplying $a$ in \eqref{eq:roots}. With $p\in\C$ now denoting the exponent of $R$, the functions $p^2-rap\tan(\alpha p)$ and $p^2+rap\cot(\alpha p)$ have no zeros for $0<|\re p|<1/2$. At $r=1$ their only zeros in $0\le\re p<3/2$ are the double zero at zero and simple zero $1/2$ in the even case and the simple pair $\pm\ii\om$ in the odd case.
\end{lem}
\begin{proof}
At $r=1$ the parity factors are $T_e,T_o$ of \eqref{eq:roots}.
For the deformation replace $a$ by $ra$. For a nonzero root in the strip $|\re p|<3/2$, take $w(\vartheta)=\cos(p\vartheta)$ or $\sin(p\vartheta)$ on $[0,\alpha]$, according to parity. Then $w''=-p^2 w$ and $p^2 w(\alpha)+ra w'(\alpha)=0$. Thus $v=w'$ solves $-v''=p^2v$, $v'(\alpha)=ra v(\alpha)$, with $v(0)=0$ or $v'(0)=0$. Integration against $\ol v$ shows $p^2$ is real. For $0<p<1/2$ one has $ra\tan(\alpha p)/p<1$ by strict monotonicity and equality at $r=1,p=1/2$. The odd factor is positive there. Evenness gives the other half. At full coupling the double even zero and simple odd pair $\pm\ii\om$ are all the roots on the axis since $a\alpha<1$ and $y\tanh(\alpha y)$ is strictly increasing for $y>0$. The only positive root below $3/2$ is the simple even $1/2$. The limits at zero are taken after removing the cotangent singularity.
\end{proof}

\begin{defn}[The operator at the cuts]\label{Zindex}
Fix $\lambda,A_0$ as in Definition~\ref{Zpatch}, with $A_0$ large enough for Lemmas~\ref{Zode} and~\ref{Zdefect}. The cuts $Y=\pm A_0$ correspond to $\ell_{A_0}=2\log(A_0/2)$. For $0<\eta'<1/2$ use the spaces
\begin{equation}\label{eq:Zinside}
 \mathcal I^m=\{v:\e^{\eta'\ell}v\in H^m((-\infty,\ell_{A_0});\C^4)\},\qquad m=0,1 ,
\end{equation}
with the norms of the indicated products. Write $v=(v_+,v_-)$, $v_j=(v_{j,1},v_{j,2})^\top$, in the order $(F_j,U_j)$. For $v\in\mathcal I^1$, $v_j(\ell_{A_0})\in\C^2$ denotes its trace.
For $(v,h)\in\mathcal I^1\oplus\HZ$ let the pairs on $u>A_0$ be the solutions of Lemma~\ref{Zode} with $g=0$ and $(F,U)^\top(A_0+)=v_+(\ell_{A_0})$. Define the remaining discrepancy $d_-\in\C^2$ by
\begin{equation}\label{eq:Zmismatch}
 d_-=(F,U)^\top(-A_0-)-v_-(\ell_{A_0}).
\end{equation}
For a smooth cutoff $\chi_0(\ell)$ supported near $\ell_{A_0}$ and equal to one there, let $(F,U)$ be the pair on the whole line obtained by using the exterior solutions on the tails and $v_j+\mathbf1_{j=-1}\chi_0d_-$ inside. Write $\mathcal B_\lambda(F,U)$ for the right side of \eqref{Zextra}. Define $\mathcal A_\lambda^0:\mathcal I^1\oplus\HZ\to\mathcal I^0\oplus\HZ\oplus\C^2$ by
\begin{equation}\label{eq:cutmap}
\begin{aligned}
 \mathcal A_\lambda^0(v,h)&=
 \big((\mathcal R_{\lambda,j})_{j=\pm1},\,h-\mathcal B_\lambda(F,U),\,d_-\big),\\
 \mathcal R_{\lambda,j}&=
  (j\partial_\ell+\lambda\e^{\ell/2})v_j+
       \big(a v_{j,2},-(\Nm F)_j\big)^\top .
\end{aligned}
\end{equation}
Only the nonlocal terms and \eqref{Zextra} use the added $\chi_0d_-$. For smooth $H$ with $(H_j)_j\in\mathcal I^0$ on the interior and $g=H/\sqrt R$ as in Lemma~\ref{Zdefect}, define the affine version by using $g$ in the exterior integrals and in $W$, including the transition of $\chi$. The right side for \eqref{eq:cutmap} is then $((H_j)_j,0,0)$ minus the value of that affine version at $(0,0)$.
\end{defn}

\begin{lem}[Realization at the two cuts]\label{cutindex}
In each parameter neighborhood the operator \eqref{eq:cutmap} before the two scalar tests at the vertex is a Fredholm operator of index two
\[
 \mathcal I^1\oplus\HZ\longrightarrow\mathcal I^0\oplus\HZ\oplus\C^2 .
\]
It is continuous in operator norm up to the imaginary axis and holomorphic on the open side. Its kernel is in one-to-one correspondence with the solutions of \eqref{Zrays} with zero data, $(F_j,U_j)_{j=\pm1}\in\mathcal I^1$ on the interior, and the condition \eqref{eq:Zoutgoing}.
\end{lem}
\begin{proof}
The added term in Definition~\ref{Zindex} makes $F$ continuous across both cuts, so the order-one operator never acts on a jump. Only the given smooth data are differentiated in forming $W$. At a solution $d_-=0$ and the added term vanishes. Normalize the domain norm to be at most one. Near zero, Sobolev embedding gives $|F(Y)|\lesssim u^{-2\eta'}$, integrable in $\dd Y$. On a unit interval about $Y$ far from the cuts,
\[
 \|F\|_{H^1}\lesssim u^{-1/4},\qquad
 \|U\|_{H^1}\lesssim u^{1/4},\qquad
 \|GF\|_{2}\lesssim u^{-1/4}.
\]
For the third bound localize $|D_Y|$ to an interval longer by four. On the rest of the comparable scales sum the inverse-square kernel. On the separated scales use \eqref{Zkernel} and the kernel of $|D_Y|$. In particular
\[
 |KF(Y)|\lesssim u^{-2}\left(1+\int_1^u v^{-1/4}\dd v\right)
                 +\int_u^\infty v^{-9/4}\dd v
 \lesssim u^{-5/4}.
\]
The compactly supported input $(1-\chi)F$ gives $O_{A_0}(u^{-2})$ at infinity. On the transition and up to each cut the lifted potential is locally $H^1$ away from zero, so $GF$ is locally $L^2$ there. Thus $W$ has bounded $L^1$ and $L^2$ norms, with unit $L^2$ norms $O(u^{-5/4})$ at infinity. The same unit bound holds for $T_\lambda W$. Indeed the input between $u/2$ and $2u$ in absolute value uses $\|k_\lambda\|_1$ and the other inputs cost $C u^{-2}\|W\|_1$. Consequently, abbreviating $\mathcal B_\lambda(F,U)$ by $\mathcal B_\lambda$,
\begin{equation}\label{Zhout}
 \|\ind_{\{u>B\}}\mathcal B_\lambda\|_{\HZ}^2
       \le C\sum_{n\ge B-1}(1+n)^{-3/2}\le C'B^{-1/2},\qquad B>2A_0 .
\end{equation}
The same calculations apply to a physical solution using only its scaled unit bounds, its tip norm and the stated data. For such a solution $d=0$ in the multiplier identity of the proof of Lemma~\ref{Zdefect}. Thus $GF+\epsilon\ii F'=\mathcal B_\lambda(F,U)$ on the tails, and \eqref{Zhout} gives the required membership in $\HZ$.
On every bounded tail interval including its cut, $U$ is bounded in $H^1$ and $F$ in $H^2$ by $F'=-\lambda F-cU$. The maps into these spaces are norm continuous to the edge and holomorphic inside. Indeed, first omit the negative initial integral below $-B$. For output in a fixed bounded interval the error solves the unforced differential system there and is $O(B^{-1/4})$ in these norms by \eqref{Zhin} and the equations. On a finite interval the iterated integral series for the propagator converges locally uniformly, including its action on $L^2$ data by Cauchy--Schwarz. This proves the assertions also for $d_-$. One cannot use norm continuity of the entire reconstructed $X$ in the supremum norm here. Even the scalar propagator $\e^{-\lambda(Y-A_0)}$ lacks this continuity at a purely imaginary parameter.

For fixed bounded output $A_0<u<B$ the two direct terms of $\mathcal B_\lambda$ are compact. Their kernels are smooth there, with positive separation for the second. For $K$ the contribution beyond $|V|>M>2B$ is $O(M^{-5/4})$, and the tip estimate gives bounded integrals against the smooth kernels. On bounded intervals where $\chi$ is active the map to $GF$ is norm continuous and holomorphic inside as a map into $L^2$. To see this use a fixed local cutoff, the bounded map $|D_Y|:H^1\to L^2$, and the separated kernel for the rest, with the same truncation of remote inputs. These arguments also give the parameter assertions for both direct terms. Truncating $W$ at $M$ costs $O(M^{-3/4})$ in $L^2$. The truncated map followed by $T_\lambda$ is bounded into $H^1$ and hence compact into $L^2$ on bounded intervals. Now \eqref{Zhout} proves compactness and both parameter assertions for $\mathcal B_\lambda$ into $\HZ$ by operator-norm limits.

For the first output extend each interior potential past $\ell_{A_0}$ by a fixed smooth compactly supported function times its trace. Call this extension $E$. Subtract $E v_1$ from the full lifted potential, where $v_1$ denotes both first components. Subtract also the lift of $d_-$ in the potential, continued past the cut with matching trace and compact support. The latter is a finite-rank term. What remains is supported in $\ell\ge \ell_{A_0}$ and has zero trace there. On a bounded exterior interval it is compact into $H^1$ by the $H^2$ estimate. With a cutoff at the far end it extends by zero across $\ell_{A_0}$ in $H^1$. Applying $\Nm$ and restricting to $\ell<\ell_{A_0}$ is bounded into $\mathcal I^0$. Removing the cutoff creates a norm-small error since for $s>M>\ell_{A_0}+1$ the input is $O(\e^{-s/8})$ and the separated kernel is $O(\e^{-3(s-\ell)/2})$. In particular
\[
 \left\|\e^{\eta'\ell}\int_M^\infty \e^{-3(s-\ell)/2}\e^{-s/8}\dd s
             \right\|_{L^2(\ell<\ell_{A_0})}\le C_{A_0}\e^{-13 M/8}.
\]
This proves compactness and parameter dependence of the difference from the fixed-extension interior operator. The interior mass $\lambda\e^{\ell/2}$ is compact from $\mathcal I^1$ to $\mathcal I^0$ by truncation at the tip and compactness on bounded intervals.
Let $J=\operatorname{diag}(1,-1)$ act on the two rays. Group the two potential traces into $F$ and the two momenta into $U$. For $0\le r\le1$ let
\[
 P_r(F,U)=(J\partial_\ell F+a U,\ J\partial_\ell U-r\Nm E F)
       \quad(\ell<\ell_{A_0}),
\]
where the normal term is restricted back to the interior. This family is norm continuous. On the full line use the same expression without $E$ and denote it by $P_r^\infty$. On the line $p=-\eta'+\ii\xi$ its matrix on potential of parity $i$ and momentum of the opposite parity is
\[
 \begin{pmatrix}p&a\\-r n_i(p)&p\end{pmatrix},
 \qquad n_e(p)=-p\tan(\alpha p),\quad n_o(p)=p\cot(\alpha p).
\]
The exponentially weighted symbols follow by conjugating the strip kernels, whose separated decay rate is $3/2$. By Lemma~\ref{Zroots}, the determinants $p^2+ar n_i(p)$ do not vanish on this line for any $r$. Their moduli are bounded below by $c(1+|\xi|^2)$, by compactness at bounded height and $n_i=O(1+|\xi|)$ at infinity. Plancherel therefore gives a full-line inverse $Q_r$ from weighted $L^2$ to weighted $H^1$.

We prove the two inverse identities at the cut by restricting this one full-line inverse. Let $\rho_{A_0}$ be restriction to $\ell<\ell_{A_0}$, $e_{A_0}$ zero extension of \emph{data}, and $E$ the continuous extension by endpoint values described above, applied to all four components. Then
\[
 P_r=\rho_{A_0} P_r^\infty E,\qquad Q=\rho_{A_0} Q_r e_{A_0} .
\]
Their defects are
\begin{align}
 I-P_rQ&=\rho_{A_0} P_r^\infty(I-E\rho_{A_0})Q_r e_{A_0},\label{Zright}\\
 I-QP_r&=\rho_{A_0} Q_r(I-e_{A_0}\rho_{A_0})P_r^\infty E .\label{Zleft}
\end{align}
The distinction between $E$ and $e_{A_0}$ matters because extension by zero would differentiate an unmatched endpoint value in \eqref{Zright}.

For \eqref{Zright} write $(F,U)=Q_r e_{A_0} g$ with $\|g\|_{\mathcal I^0}\le1$. On $\ell>\ell_{A_0}$ one has $JF'=-aU$, so $F$ is bounded in weighted $H^2$ there. The function $(I-E\rho_{A_0})F$ is supported on that side and has zero trace. On every bounded interval on that side it is relatively compact in $H^1$, and its extension by zero across the cut belongs to $H^1$. Only the normal term can contribute on the interior. After a smooth truncation in $\ell$ this contribution is compact by the order-one bound for $\Nm$. The discarded input is bounded by $C_{A_0}\e^{-\eta'\ell}$ for $\ell>\ell_{A_0}+1$ by weighted Sobolev embedding. The separated kernel estimate used above gives a bound $C_{A_0}\e^{-(3/2+\eta')M}$ in $\mathcal I^0$ for the contribution from $\ell>M$. Thus the right defect is compact.

For \eqref{Zleft} the first component of $(I-e_{A_0}\rho_{A_0})P_r^\infty E$ has finite rank since on the exterior the local expression uses only the four traces. The remaining input to $Q_r$ has the form $(0,h)$ with $h$ supported on $\ell\ge \ell_{A_0}$ and bounded in weighted $L^2$. If $(F,U)=Q_r(0,h)$, then $JF'=-aU$ on the whole line, so $F$ is bounded in weighted $H^2$. On $\ell<\ell_{A_0}$ one has $JU'=r\Nm F$, which is bounded in weighted $H^1$ since $n_i$ grows at most linearly. This gives local compactness of the pair in $H^1$ up to the cut from the left. To make it global, use the inverse on $\re p=-\eta'/2$ for the same input. The two whole-line inverses agree on this input because there is no intervening zero of the determinant. Indeed shift the contour for compact smooth $h$ first, then approximate $h$ in both weights, possible by its support. We obtain
\[
 \|\e^{\eta'\ell}(F,U)\|_{H^1(\ell<-M)}
 \lesssim \e^{-\eta'M/2}\|\e^{\eta'\ell/2}(F,U)\|_{H^1(\R)}
 \lesssim_{A_0} \e^{-\eta'M/2}\|\e^{\eta'\ell}h\|_2 .
\]
Thus the left defect is compact as well.

The left identity implies that the unit ball of the kernel is compact and hence the kernel is finite dimensional. If the range were not closed, there would exist unit vectors perpendicular to the kernel with images tending to zero. The same identity gives a convergent subsequence, whose limit would be a unit vector both in the kernel and perpendicular to it. The right identity gives finite cokernel by applying the kernel argument to the adjoint. The index is locally constant by splitting off the kernel and a complement of the range, since the isomorphism on the remaining block persists under small changes. This argument also gives invariance along the segment adding a compact map, for the two identities persist modulo compact maps. At $r=0$ solve for $U$ first and then $F$. In each row a right inverse of $J\partial_\ell$ is $v\mapsto J\int_{\ell_{A_0}}^\ell v(s)\dd s$, bounded because the weighted kernel is dominated by $\ind_{\{s\ge \ell\}}\e^{-\eta'(s-\ell)}$. The two integration constants in each row are free. The constants in $U$ induce at most linear growth in $F$, allowed here. Hence $\operatorname{ind}P_1=4$.

The operator \eqref{eq:cutmap} differs by a compact map from
$(v,h)\mapsto(P_1v,h,0)$. Its index is $4+0-2=2$. In particular the positive initial values have already been supplied by $v_+(\ell_{A_0})$. Counting two more equations there without adding two unknowns would change the index. The kernel statement follows from Lemma~\ref{Zdefect} and the vanishing of the lift at a match.
\end{proof}

\begin{prop}[Prescribing the coefficients at the vertex]\label{Zsymbols}
\resultnav{Proposition \thethm. Prescribing the coefficients at the vertex}
For $m\in\{0,1\}$ let $\mathcal D^m$ denote the space \eqref{eq:Zinside} with $\e^{-\eta'\ell}$ replacing $\e^{\eta'\ell}$. Restrict the target of \eqref{eq:cutmap} to $\mathcal D^0\oplus\HZ\oplus\C^2$. Its full preimage is obtained by replacing $\mathcal I^1$ by
\begin{equation}\label{Zdomain}
 \mathcal D^1\ \oplus\
 \left\{\zeta(\ell)(P_j,-jP_j'/a)_{j=\pm1}: P_j\text{ as in \eqref{Zfour}}\right\},
\end{equation}
where $\zeta:\R\to[0,1]$ is smooth, one for $\ell$ sufficiently negative and zero near $\ell_{A_0}$. The domain of $h$ is still $\HZ$.
The restricted operator still has index two and the parameter dependence of Lemma~\ref{cutindex}. Adding the output $J_0$ gives index one, and adding both $J_0,B_+$ gives index zero. In particular let $K_\lambda$ be the complex vector space of solutions of \eqref{Zrays} with $H=0$, interior restriction in \eqref{Zdomain}, \eqref{eq:Zoutgoing} and $J_0=0$. Then $\dim K_\lambda\ge1$.
\end{prop}
\begin{proof}
Indeed localize a preimage near the tip by $\zeta$. In the massless full-line equation the commutator is supported in bounded windows up to tails of order $\e^{-3|\ell|/2}$. This follows by separation on either side of the transition. The exterior terms from the cuts satisfy the same tip bound. The mass times the original field gains $1/2$ in the weight exponent. Hence the right side is square integrable with weights $\e^{\eta'\ell}$ and $\e^{-\gamma \ell}$ for
$0<\gamma<\min(\eta',1/2-\eta')$. Shift the matrix inverse from $-\eta'$ to $\gamma$. For compact smooth right sides the residue theorem gives the difference. For general data approximate in both weighted norms. Each transform evaluation, including its first derivative at zero, is continuous between the lines by Cauchy--Schwarz with exponential slack. The inverse bounds on the two lines give convergence in their weighted $H^1$ norms. The four residues give exactly the possible terms in \eqref{Zdomain}, with momentum determined by the first row. The mass times these modes lies in $\mathcal D^0$, as does the mass times the improved remainder since $\gamma+1/2>\eta'$. A second shift from $\gamma$ to $\eta'$ crosses no roots. Conversely, substitution shows that every element of \eqref{Zdomain} maps into the smaller target, with a bounded operator for the sum norm including the four scalar moduli.

Write $B$ for the original reduced map and $Y_1$ for the smaller target. The restricted range is $Y_1\cap\operatorname{ran} B$, closed in $Y_1$ by continuous inclusion. The image of $Y_1$ in the original finite-dimensional quotient is dense, hence all of it. Thus the cokernel dimension and the kernel are unchanged. Norm continuity and holomorphy persist in these new spaces. For the first output the only variable parts are the mass and the exterior correction, whose tip estimate above still holds with $\e^{-\eta'\ell}$ since $\eta'<1/2$. The other outputs use continuous inclusion into the old domain.

Adjoin $J_0$ to the output, giving index one. Its kernel $K_\la$ therefore has dimension at least one. Adjoining $B_+$ as well gives index zero. These subtractions follow by adjoining zero scalar outputs and then adding finite-rank maps. No independence of the tests on the kernel is presumed.
\end{proof}

\begin{lem}[Improved decay for positive real part]\label{Zbootstrap}
Let $v\in\R$ and $I_v=(v,v+1)$ in travel time. If $\re\lambda>0$, any solution of \eqref{Zrays} with $H=0$, \eqref{Zdomain} and \eqref{eq:Zoutgoing} obeys $\|(F,U)\|_{H^1(I_v)}=O_p(|v|^{-p})$ as $|v|\to\infty$ for every real $p<3$. More generally for $-3<p<3$ and $f\in L^1_{\rm loc}(\R)$,
\[
 \|f\|_{H^1(I_v)}=O(|v|^{-p})
  \ \Longrightarrow\ \|Gf\|_{L^2(I_v)}=O(|v|^{-p})\quad(|v|\to\infty).
\]
\end{lem}
\begin{proof}
Fix $b=\re\lambda>0$. Call the exponent $p$ of $u^{-p}$ the power of a unit travel $H^1$ bound, using $L^2$ for sources. Forward integration of a scalar row with kernel $\e^{-\lambda(Y-V)}$ preserves each fixed power. For $0\le p\le11/4$ and $b\le1$ it costs at most
\[
 C\sum_{n\ge0}(1+n)^{11/4}\e^{-bn}\le C' b^{-4}
\]
including a starting value on the positive tail. The equation bounds the derivative. For $G$ use local order one, the summable inverse-square kernel on comparable scales and
\[
 u^{-4}\int_1^{u/2}v^{2-p}\dd v
    +u^2\int_{2u}^\infty v^{-4-p}\dd v + O(u^{-4})
\]
on separated scales. Indeed the absolute value of the separated kernel is bounded by $C\min(u,v)^2/\max(u,v)^4$ by the cubic map in \eqref{Ztravel}. This preserves $-3<p<3$. The last term uses the integrable tip. For a homogeneous solution with the scaled bounds, $F$ starts at power $1/4$. The second row puts $U$ at the same power, and the factor $c$ in the first gives $F$ one further power. Iterating, stopping short of three, gives both fields at any fixed power below three. Only the two equations and the initial bounds enter this argument.
\end{proof}

\subsection{Uniqueness and the two oscillatory coefficients}\label{Zmellin}
\begin{defn}[Mellin transforms]\label{Ztransforms}
For $(F,U)\in K_\lambda$ put $F_e=(F_++F_-)/2$ and $F_o=(F_+-F_-)/2$, functions of $\ell\in\R$. With complex Mellin variable $p$, write
\begin{equation}\label{eq:ZMellin}
  \widehat F_i(p)=\int_{\RR}\e^{-p\ell}F_i(\ell)\dd \ell,\qquad
                   -1/8<\re p<0,\qquad i=e,o .
\end{equation}
When comparing parameters we add a subscript $\lambda$, as in $\widehat F_{\lambda,i}$. We take $\arg\lambda\in[-\pi/2,\pi/2]$ in $\lambda^{2p}=\exp(2p\log\lambda)$.
\end{defn}

\begin{lem}[Dependence on the parameter]\label{Ztransport}
The dimension $m$ of $K_\lambda$ is independent of $\lambda\ne0$ in the closed right half-plane. Each member at $\lambda=1$ determines a unique member at every such $\lambda$ by
\begin{equation}\label{eq:Ztransport}
 \widehat F_{\lambda,i}(p)=\lambda^{2p}\widehat F_{1,i}(p),\qquad -1/8<\re p<0 .
\end{equation}
These isomorphisms are continuous up to the imaginary axis and holomorphic in the interior in the local spaces of Proposition~\ref{Zsymbols}.
\end{lem}
\begin{proof}
By Lemma~\ref{cutindex} and Proposition~\ref{Zsymbols}, $K_\lambda$ has the intrinsic characterization by \eqref{Zrays}, \eqref{Zdomain}, $J_0=0$ and \eqref{eq:Zoutgoing}. At imaginary parameters its tail conditions are the scaled bounds and vanishing at negative infinity. For $\re\la>0$ the preceding improvement applies. Positive dilation $R\mapsto c^2R$ preserves these conditions, since changing the unit interval by a fixed factor preserves boundedness and vanishing. It therefore takes $K_\la$ isomorphically to $K_{c\la}$, independently of the cuts and the sign in the local construction.

Here is the finite-dimensional argument at an arbitrary center $\lambda_0$. Write $\mathcal A_\lambda$ for \eqref{eq:cutmap} with the $J_0$ test of \eqref{Zfour} adjoined. In the fixed spaces of Proposition~\ref{Zsymbols} choose closed complements $X_1,Y_0$ so as to decompose the domain as $K_{\lambda_0}\oplus X_1$ and the target as $\operatorname{ran}\mathcal A_{\lambda_0}\oplus Y_0$. With $\Pi$ the projection onto the first target summand,
$D_\lambda=\Pi\mathcal A_\lambda|_{X_1}$ is invertible on a small patch by its Neumann series. A kernel vector must be
\[
 V_\lambda k=k-D_\lambda^{-1}\Pi\mathcal A_\lambda k,\qquad
 k\in K_{\lambda_0},\qquad
 M_\lambda k=(I-\Pi)\mathcal A_\lambda V_\lambda k=0 .
\]
The matrix $M_\lambda:K_{\lambda_0}\to Y_0$ is continuous up to the boundary and holomorphic inside. Dilation gives
$\dim\ker M_{c\lambda_0}=\dim K_{\lambda_0}$ for positive $c$ close to one. Thus \emph{every entry} vanishes on that segment. At an interior center the identity theorem applies directly. At an imaginary center the zero boundary values allow Schwarz reflection across the imaginary segment, followed by the identity theorem. Consequently $M_\lambda=0$ on the patch. The maps $V_\lambda$ give local bases with the asserted parameter dependence. Connectedness gives a common dimension $m\ge1$ throughout the punctured closed right half-plane.
The integrals in \eqref{eq:ZMellin} are holomorphic in $\lambda$ on the open side and continuous up to the edge for each such $p$ on the local bases. Indeed at the tip use \eqref{Zdomain} with $J_0=0$ and at infinity use $|F_j|\lesssim\e^{-\ell/8}$. Both discarded tails of the integral tend to zero uniformly on compact substrips. On a bounded interval use the local parameter result of Lemma~\ref{cutindex}. They separate fields by Fourier uniqueness and the first equation. Choose $m$ independent evaluations of $\la^{-2p}\wh F_i(p)$ as local coordinates, using the log real on the positive axis. In fact the integral of $F_i(\ell+2\log c)$ is $c^{2p}\widehat F_i(p)$ with the indicated weight. Every other normalized evaluation is a linear combination of the chosen ones. Its coefficients are obtained by inverting the $m$ by $m$ evaluation matrix of the basis, hence are holomorphic inside and continuous up to the boundary. Since the normalized arrays are invariant under positive dilations, the coefficients are constant on the corresponding radial segments. Holomorphy makes the coefficients locally constant inside, and continuity gives the same values at the edge. The normalized array subspace is thus globally constant. Each column at one has a corresponding column with
$\wh F_{\la,i}(p)=\la^{2p}\wh F_{1,i}(p)$.
\end{proof}

\begin{lem}[Meromorphic continuation]\label{Zstrip}
For $(F,U)\in K_1$ abbreviate its Mellin transforms by $F_i(p)=\widehat F_{1,i}(p)$, $i=e,o$. With $p=x+\ii y$, $x,y\in\R$, one has
\begin{equation}\label{eq:Zexp}
 \e^{\pi |y|}F_i(x+\ii y)\in L^\infty_y\cap L^2_y
                   \quad(-1/8<x<0).
\end{equation}
Both transforms extend meromorphically to $-3/2<\re p<1$ with a bound $C(1+|\im p|)^N\e^{-\pi|\im p|}$ at large heights on compact real subintervals. They are regular for $-3/2<\re p<0$ and obey
\begin{equation}\label{Zrec}
 T_i(p)F_i(p)=-2(p-1/4)F_{\bar i}(p-1/2)-F_i(p-1)
\end{equation}
where $\bar i$ denotes the opposite parity and $T_e,T_o$ are given by \eqref{eq:roots}. We use \eqref{Zrec} wherever all three arguments lie in the continuation strip.
\end{lem}
\begin{proof}
For $p=x+\ii y$ use the corresponding solution of Lemma~\ref{Ztransport} at $\lambda=-\ii$ for $y>0$ and at $\lambda=\ii$ for $y<0$. Equation \eqref{eq:Ztransport} yields \eqref{eq:Zexp}.
The boundedness follows by absolute integration. The square integrability uses Plancherel on the weighted traces at the two endpoints. It is important that only two fixed columns are used for each input column.

At the tip subtract the three leading terms with $J_0=0$ and use $\eta'=9/20$. To continue the endpoint transforms at infinity, write $F,U$ for the traces in travel time at $\lambda=\pm\ii$, and $'=\partial_Y$. Differentiating the first row of \eqref{Ztravel} and substituting the second gives
\[
 \la^2 F=-2\la F'-F''-c'U-cGF .
\]
The travel integration density on each ray, with increasing $u$, is $2^{1+2p}u^{-1-2p}\dd u$. Move derivatives to this density with a cutoff at the beginning of each tail, first on the original strip. Every such derivative gains one power at cost $O(1+|p|)$. The last two terms have at least power $5/4$. Thus the exponential bound with a polynomial loss holds on compact substrips of $-5/8<x<9/20$ away from poles. The width is $43/40$. For example, after one integration by parts the worst absolute sum is bounded by
\[
 C(1+|p|)^2\sum_{n>A_0} n^{-1-2x-5/4},
\]
which converges for $x>-5/8$. The estimates here are first for the two endpoint transforms without an exponential factor. The identity of the transported transforms continues meromorphically and gives the factor $\e^{-\pi|y|}$ for the column at one.
Elimination in \eqref{Zrays} and integration at $\la=1$ give
\eqref{Zrec}.
First integrate at $-1/2<x<0$, using exterior powers arbitrarily close to $3/2$ in $R$. For the normal multiplier use the log kernel on this line. Continue by identity. For a direct check of the coefficient of the half shift, integration of $\e^{\ell/2}(2\partial_\ell+1/2)F_{\bar i}$ gives $(2p-1/2)F_{\bar i}(p-1/2)$. From a strip $(l,r)$ of width greater than one the recurrence extends the estimates to $(l-1/2,r)$ by solving for $F_i(p-1)$, and to $(l,r+1/2)$ by dividing by $T_i(p)$. In each step there is an overlap on which the formula is already valid. At large height $T_i(p)=p^2+O(|p|)$ uniformly on bounded real intervals. Two steps in each direction suffice on $-3/2<x<1$, retaining a polynomial loss. At $\lambda=1$ the original transform itself is regular for $-3/2<x<0$ by the unforced end decay.
\end{proof}

\begin{lem}[A determinant identity]\label{Zwinding}
For any two solutions in $K_1$, let $\Delta(p)$ be the determinant with the two corresponding columns $(F_e(p),F_o(p-1/2))^\top$ of Mellin transforms in Lemma~\ref{Zstrip}. Then $\Delta$ vanishes identically on $-1<\re p<1$.
\end{lem}
\begin{proof}
One unit shift first computes the new second entry with divisor $T_o(p+1/2)$ and coefficient $-1$ on the old second entry in the numerator. The new first uses $T_e(p+1)$ and coefficient $-1$ on the old first. Thus
\[
 \Delta(p+1)=\mathcal R(p)\Delta(p),\qquad
 \mathcal R(p)=\{T_e(p+1)T_o(p+1/2)\}^{-1}.
\]
Suppose $\Delta$ is nonzero meromorphically. Choose $d\in(-1/16,0)$ so that neither line $\re p=d,d+1$ contains a zero or pole of $\Delta$. This is possible since these sets are discrete. There are at most four simple poles between them. The pole at zero is at most simple by the log test. At $1/2$ the odd entry at zero is regular. At $1/2\pm\ii\om$ the first entry has a possible pole from the second. Subtract the same multiple $-2(p-1/4)/T_e(p)$ of the second from both first entries to rule out double poles.

On $\re p=d$ the two arguments of the denominator run on lines to the right of the imaginary axis. To determine the total change of argument of a factor, first use the imaginary axis with right semicircular indentations at zeros, oriented upwards. On straight pieces the value is real and nonzero. A zero of multiplicity $m$ on the axis gives $m\pi$ on its small semicircle. Moving the path to the right adds $2\pi$ per interior zero and subtracts $2\pi$ per interior pole, by the argument principle with the right edge traversed upwards. The two short horizontal connections at large heights contribute $o(1)$ by \eqref{eq:roots}. For $T_e$ there is the double zero at zero and the simple root $1/2$ strictly inside. There are no other zeros or poles before the line $1+d$, by Lemma~\ref{Zroots}. For $T_o$ there are the two simple axis roots and no other zero or pole before $1/2+d$. Thus the changes are $4\pi$ and $2\pi$. The reciprocal winds $-3$ times.

For $L(y)=\int_d^{d+1}\log|\Delta(x+\ii y)|\dd x$, $y\in\R$, the distributional Laplacian gives, with $z$ ranging over the zeros and poles in $d<\re z<d+1$,
\[
 L''=2\pi\sum_z\operatorname{ord}_z(\Delta)\,\delta_{\im z}
                -\partial_y\arg\mathcal R(d+\ii y).
\]
Indeed the horizontal derivative of $\log|\Delta|$ on either line is the vertical derivative of its argument. Each zero or pole contributes its signed order times $2\pi$ by the local factorization of a meromorphic function. The integral defining $L$ is continuous even at those heights, by local integrability of the logarithm in $x$. For $H>0$ test with $(H-|y|)_+$, or first with a smooth approximation. The four possible poles cost at most $8\pi H$. The argument derivative of $\mathcal R$ is $O(|y|^{-2})$ by the two explicit factors, and its integral is $-6\pi$. Thus
\[
 L(H)+L(-H)-2L(0)\ge -2\pi H-O(\log(2+H)).
\]
On the other hand each product in the determinant is bounded by $C(1+H)^N\e^{-2\pi H}$ on both horizontal segments, by Lemma~\ref{Zstrip}. Hence the same second difference is at most $-4\pi H+O(\log(2+H))$, a contradiction for large $H$. This proves $\Delta\equiv0$.
\end{proof}

\begin{lem}[Removal of two poles]\label{Zmissing}
Suppose a solution in $K_1$ has $B_+=0$, $B_-\ne0$ in \eqref{Zfour}. Put $p_0=\ii\om$ and
\begin{equation}\label{eq:Zsplit}
 m_e(p)=\frac{1}{\exp(2\pi\ii(p-1/2-p_0))-1},\qquad
 m_o(p)=m_e(p+1/2).
\end{equation}
Then $F_e(p_0-1/2)=F_o(p_0-1)=0$. The columns $(m_e F_e,m_o F_o)^\top$ and $((1+m_e)F_e,(1+m_o)F_o)^\top$ both satisfy \eqref{Zrec}. In $-3/2<\re p<9/20$ their only possible poles are simple poles at $0,\pm p_0$, with equal residues for the two products at $p_0$.
\end{lem}
\begin{proof}
At $\lambda=1$ complex conjugation preserves the physical solution space. At $p_0=\ii\om$ the odd recurrence tests the vector
\[
 v=(F_e(p_0-1/2),F_o(p_0-1))^\top
 \quad\text{by}\quad (-2(p_0-1/4),-1).
\]
The result is zero because $F_o$ is regular there. For the conjugate column at one the result is nonzero, a simple residue times $T_o'(p_0)$. The two vectors are collinear by Lemma~\ref{Zwinding} at $p_0-1/2$. Thus $v=0$. This particular implication avoids assuming that meromorphic collinearity forces proportionality by a constant.
Since $m_i(p)=m_{\bar i}(p-1/2)=m_i(p-1)$, both $m_i F_i$ and $(1+m_i)F_i$ satisfy \eqref{Zrec}. In $-3/2<\re p<9/20$ the only additional poles off the tip line would be $p_0-1/2$ for the even entry and $p_0-1$ for the odd. These disappear by $v=0$. At $p_0$ both products can have the same new simple pole. At $-p_0$ their multipliers are respectively
\[
 m_-=(\e^{4\pi\om}-1)^{-1}>0,\qquad 1+m_-.
\]
\end{proof}

\begin{defn}[Division by the gamma factor]\label{ZgammaInv}
Let $P=(P_e,P_o)^\top$ be one of the two product columns in Lemma~\ref{Zmissing}, or $(F_e,F_o)^\top$ from Lemma~\ref{Zstrip} for a solution with $B_+=B_-=0$. For $\ell\in\R$ and $|\theta|\le\alpha$ define
\begin{equation}\label{eq:Zangular}
\begin{aligned}
 A_e(p,\theta)&=\frac{\cos(p\theta)}{\cos(p\alpha)},\qquad
 A_o(p,\theta)=\frac{\sin(p\theta)}{\sin(p\alpha)},\\
 V(\ell,\theta)&=\frac1{2\pi\ii}\int_{\re p=-1/16}
   \frac{\e^{p\ell}}{\Gamma(1-2p)}
   \sum_{i=e,o} P_i(p) A_i(p,\theta)\dd p .
\end{aligned}
\end{equation}
The line is oriented upwards. At the edges we interpret the integral by Fourier inversion after extracting $\e^{-\ell/16}$. Write $V_j(\ell)=V(\ell,j\alpha)$ and $g_j(\ell)=1-2j\e^{\ell/2}$ for $j=\pm1$. These $g_j$ are real coefficients of the equation below.
\end{defn}

\begin{lem}[An auxiliary stationary equation]\label{Zgamma}
The function $V$ in Definition~\ref{ZgammaInv} satisfies $V_{\ell\ell}+V_{\theta\theta}=0$ for $|\theta|<\alpha$, belongs to $H^1((-M,M)\times(-\alpha,\alpha))$ for every $M>0$ and satisfies $\e^{\ell/16}V_j\in H^{5/8}(\R)$. In distributions,
\begin{equation}\label{Zstation}
  a j V_\theta(\ell,j\alpha)+g_j\partial_\ell(g_j\partial_\ell V_j)=0 .
\end{equation}
The only zero of either $g_j$ occurs for $j=1$ at $\ell_m=-\log4$.
\end{lem}
\begin{proof}
Harmonicity follows from \eqref{eq:Zangular}. At $p=-1/16+\ii y$ use Askey and Roy \cite[(5.11.9)]{DLMF} with real part $9/8$ and imaginary part $-2y$. The gamma factor has modulus comparable for large $|y|$ to $|y|^{5/8}\e^{-\pi|y|}$. The factors $m_i$ and $1+m_i$ are bounded on this vertical line. Thus by Lemma~\ref{Zstrip},
\[
 \|\e^{\ell/16}V_j\|_{H^{5/8}}^2
 \lesssim\sum_{i=e,o}\int_\R \e^{2\pi|y|}|F_i(-1/16+\ii y)|^2\dd y<\infty .
\] In the interior the angular factors are bounded by $C\e^{-|y|(\alpha-|\theta|)}$. Integrating the square in angle saves one power in the squared norm, giving finite local strip energy.

Divide \eqref{Zrec} by the gamma factor. The ratios for the two shifts are $1-2p$ and $(1-2p)(2-2p)$. Hence the two shifted coefficients are
\[
 4(p-1/4)(p-1/2),\qquad -4(p-1/2)(p-1).
\]
There are no poles between the three negative lines used for inversion. For the unmultiplied column test against a compact smooth function first to justify shifts with polynomial growth. The resulting equation is
\eqref{Zstation}.
Indeed the coefficients of $\partial_\ell^2$ and $\partial_\ell$ in the second term are $1-4j\e^{\ell/2}+4\e^\ell$ and $-j\e^{\ell/2}+2\e^\ell$. Only the positive edge degenerates, at $\ell_m=-\log4$. This equation is for the gamma-divided field. It differs from the time-dependent wedge problem.
\end{proof}

\begin{lem}[A common strip of holomorphy]\label{Zcomplex}
Let $V,W$ be the inverse integrals of Definition~\ref{ZgammaInv} for the two columns $m_iF_i,(1+m_i)F_i$ in \eqref{eq:Zsplit}, respectively. Replace $\ell$ by $z=\ell+\ii b$, $\ell,b\in\R$, in \eqref{eq:Zangular} for $V$ and by $\ol z$ for $W$, and put $W^\sharp(z,\theta)=\ol{W(\ol z,\theta)}$. If $0<b<2\pi$, the integrals for $V(z,\theta)$ and $W^\sharp(z,\theta)$ converge absolutely up to the angular edges, with all fixed derivatives. Both functions are holomorphic in $z$ and solve $V_{zz}+V_{\theta\theta}=0$ and \eqref{Zstation} with $\partial_\ell$ replaced by $\partial_z$, and likewise for $W^\sharp$.
\end{lem}
\begin{proof}
To see this directly, the gamma-divided unmultiplied integrand apart from $\e^{pz}$ grows at most polynomially in $y=\im p$ on the shifted lines of Lemma~\ref{Zstrip}. The factor $m_i$ is $O(\e^{2\pi y})$ as $y\to-\infty$ and bounded at positive infinity. The factor $\e^{pz}$ adds $\e^{-by}$. For $1+m_i$ the gain is $O(\e^{-2\pi y})$ at positive infinity. Conjugate and substitute $p\mapsto\ol p$ to put this field on the same side as the first. All estimates are uniform on closed interior substrips in $b$. These bounds apply to horizontal contour pieces as well, away from bounded heights.

The angular equations and \eqref{Zstation} hold pointwise on this open strip. For the boundary equation one can invert the recurrence on the three negative lines directly there. The coefficients $g_j(z)$ have real analytic continuation and the same expression for the reflected conjugate. No product of singular boundary derivatives has been taken.
\end{proof}

For the products \eqref{eq:Zsplit}, Lemma~\ref{Zcomplex} permits the bilinear pairing on a common displaced line. When $B_+=B_-=0$ we instead test the weak equation on the real line.

\begin{lem}[A bilinear identity]\label{Zcurrent}
For $V,W$ in Lemma~\ref{Zcomplex} denote by $P^V,P^W$ the input columns in \eqref{eq:Zangular}. Define complex numbers
\[
 v_\pm=-\operatorname{Res}_{p=\pm\ii\om}\frac{P_o^V(p)}{\Gamma(1-2p)},\qquad
 w_\pm=-\operatorname{Res}_{p=\pm\ii\om}\frac{P_o^W(p)}{\Gamma(1-2p)} .
\]
These are the coefficients of $j\e^{\pm\ii\om\ell}$ on the edges before reflection. For any fixed $0<b<2\pi$ let $z=\ell+\ii b$, $Q=W^\sharp$ and $Q_j(z)=Q(z,j\alpha)$, with $'=\partial_z$. Then
\begin{equation}\label{eq:Zcurrent}
 I_b(\ell)=\frac12\int_{-\alpha}^\alpha
       (V_\theta Q_\theta-V_z Q_z)\dd\theta
       +\frac1{2a}\sum_j g_j(z)^2 V_j'Q_j'
\end{equation}
vanishes identically. In particular
\begin{equation}\label{Zflux}
 0=\lim_{\ell\to-\infty}I_b(\ell)=
 \om^2(1/a+\alpha\csch^2(\om\alpha))
                  (v_+\ol{w_+}+v_-\ol{w_-}).
\end{equation}
\end{lem}
\begin{proof}
Differentiation of \eqref{eq:Zcurrent} gives zero.
Harmonicity reduces the bulk derivative to the endpoint sum of $j(V_\theta Q_z+Q_\theta V_z)/2$. Substituting \eqref{Zstation} cancels the edge derivative, including the terms with $g_j'$.

For large positive $\ell$ shift to $\re p=-5/4$. The removed multiplier poles in Lemma~\ref{Zmissing} are essential here. The angular denominators have no zeros in the shift. Both fields and first derivatives are $O_b(\e^{-5\ell/4})$, while $g_j^2=O_b(\e^\ell)$. Thus $I_b=0$. Toward the tip shift to $\re p=1/4$. The remainders cost $O_b(\e^{\ell/4})$ and only the constant and the two waves remain. The sign of a rightward residue is common to both products.

Put $\psi(\theta)=\sinh(\om\theta)/\sinh(\om\alpha)$. Then
\[
 \psi'(\alpha)=\om^2/a,\qquad
 \int_{-\alpha}^{\alpha}\psi^2=1/a-\alpha\csch^2(\om\alpha).
\]
Integrating $\psi''=\om^2\psi$ once gives the squared derivative integral. In fact $\int (\psi')^2=2\om^2/a-\om^2\int\psi^2$. For exponents of equal sign the bulk factor is
$\tfrac12\int((\psi')^2+\om^2\psi^2)=\om^2/a$, and the edge factor is $-\om^2/a$. For opposite exponents the factors $\e^{\pm\om b}$ cancel and the sum of the two contributions is $\om^2(1/a+\alpha\csch^2(\om\alpha))$. This gives \eqref{Zflux} in the coefficients before reflection.
No passage to a singular real boundary value of the current is needed.
\end{proof}

\begin{cor}\label{Zonewave}
On $K_1$, $B_+=0$ implies $B_-=0$.
\end{cor}
\begin{proof}
Suppose $B_-\ne0$ and apply Lemmas~\ref{Zmissing} and~\ref{Zcurrent}.
Let $b_-$ be the coefficient of $j\e^{-\ii\om\ell}$ after division by $\Gamma(1-2p)$ and $b'$ the possible new coefficient of $j\e^{\ii\om\ell}$. Then $b_-\ne0$ and the pairs $(v_+,v_-)$, $(w_+,w_-)$ in \eqref{Zflux} are
\[
 (b',m_-b_-),\qquad (b',(1+m_-)b_-),\qquad
 m_-=(\e^{4\pi\om}-1)^{-1}.
\]
The inner product equals $|b'|^2+m_-(1+m_-)|b_-|^2>0$. This contradicts $I_b=0$ on the displaced line. The proof does not need a lower bound for $b'$ or a value of the unknown normalization. The small coefficient multiplying $|b_-|^2$ has a definite sign.
\end{proof}

\begin{lem}[The case \texorpdfstring{$B_+=B_-=0$}{of two zero coefficients}]\label{Zendbound}
Let $V$ be the function from Definition~\ref{ZgammaInv} for a member of $K_1$ with $B_+=B_-=0$. Off $\ell=\ell_m$ the field is smooth, with $V=O(\e^{-5\ell/4})$ at $+\infty$ and $V=C_0+O(\e^{\ell/4})$ at $-\infty$ for some $C_0\in\C$. Each bound holds uniformly for $|\theta|\le\alpha$ after applying $\partial_\ell^d\partial_\theta^k$ to the remainder, for every $d,k\ge0$. The quantities
\begin{equation}\label{eq:Znorms}
 X=\|V_\theta\|_2,\quad T=\|V_\ell\|_2,\quad
 Z=\|\e^{\ell/2} V_j\|_2,\quad G_0=\|g_j V_j'\|_2 ,
\end{equation}
are finite. Here the first two norms are on $\R\times(-\alpha,\alpha)$ and the last two are on $L^2(\R;\C^2)$ with entries indexed by $j$. One has
\begin{equation}\label{Zself}
                     a T^2=aX^2+G_0^2 .
\end{equation}
\end{lem}
\begin{proof}
There is a possible constant at the tip. On the real line shift the inverse integral to $\re p=-5/4$ at infinity and to $\re p=1/4$ at the tip. Initially these conclusions hold at a fixed negative Sobolev order on translated compact windows. Indeed the transformed functions have polynomial growth on the shifted lines. An adequately negative Bessel power gives square integrability, and testing justifies the shifts. Only the constant is crossed toward the tip.

Away from $\ell_m$ solve \eqref{Zstation} for the second derivative of the trace. On either end the coefficients $g_j'/g_j,1/g_j^2$ have uniformly bounded derivatives. The strip normal costs one derivative locally and has separated exponent $3/2$, strictly larger than both shifts. At the tip subtract the constant with a fixed cutoff. Its separated error also decays at exponent $3/2$. Here is the iteration for a boundary remainder $v$. Let $I_n=(n,n+1)$, $I_n^*=(n-2,n+3)$ and take fixed slightly enlarged windows in defining local Sobolev norms.
Fix $N$ large enough for the initial bounds in $H^{-N}$. For output windows sufficiently far from $\ell_m$ use
\[
\begin{aligned}
 \|v\|_{H^{s+1}(I_n)}
 &\le C_s\bigg(\|v\|_{H^s(I_n^*)}+\e^{-3|n|/2}\\
 &\hspace{19mm}+\sum_{|k-n|\ge 2}\e^{-3|k-n|/2}
                               \|v\|_{H^{-N}(I_k^*)}\bigg).
\end{aligned}
\]
Indeed localize with a cutoff equal to one on $I_n$, use
$\|w\|_{H^{s+1}}\lesssim\|w''\|_{H^{s-1}}+\|w\|_{H^s}$,
and split the normal term with a second cutoff. Its local part maps $H^s$ to $H^{s-1}$ by the symbols. For all separated inputs, including those meeting $\ell_m$, take the derivatives on the kernel, using a partition supported in small enlargements of $I_k$. This explains the fixed negative order in the sum. The subtraction at the tip contributes $\e^{-3|n|/2}$. Both weights are preserved since $5/4,1/4<3/2$. Start at $s=-N$ and at each step enlarge the compact exclusion so that $I_n^*$ lies in the preceding good region. On compact subsets disjoint from $\ell_m$, nested cutoffs give smoothness by the same argument. The angular factors or local harmonic estimates give the analogous conclusion in the strip. At $\ell_m$ itself we use only the local energy and the $H^{5/8}$ trace of Lemma~\ref{Zgamma}.
On the intervals on either side of $\ell_m$, equation \eqref{eq:Zcurrent} with $b=0$ and $Q=\ol V$ is constant by the differentiation in Lemma~\ref{Zcurrent}. Its end value is zero on each side separately. The first three norms in \eqref{eq:Znorms} are finite by Lemma~\ref{Zgamma} and the end estimates. Integrating the identity gives finiteness of the fourth and \eqref{Zself}.
Here $V_j'$ was first taken off the exceptional point. To identify $g_jV_j'$ distributionally integrate by parts away from $(\ell_m-\epsilon,\ell_m+\epsilon)$. The two endpoint contributions cancel in the limit because $V_j$ is continuous, and $g_+$ also vanishes there. The integral over the omitted interval tends to zero by the $L^2$ bound.
\end{proof}

\begin{lem}\label{Zenergy}
If $B_+=B_-=0$ for a member of $K_1$, it is zero.
\end{lem}
\begin{proof}
We use \eqref{eq:Znorms} and \eqref{Zself} from Lemma~\ref{Zendbound}.
Localize in $\ell$ and mollify the trace by $J_\epsilon$. Then $J_\epsilon V_j\to V_j$ in local $H^{1/2}$ and
\[
           g_j \partial_\ell J_\epsilon V_j\longrightarrow g_j V_j'
                       \quad\text{in local } L^2.
\]
Indeed the error relative to $J_\epsilon(g_j V_j')$ has kernel
\[
 (g_j(\ell)-g_j(s))\varrho_\epsilon'(\ell-s)+
                       g_j'(s)\varrho_\epsilon(\ell-s)
\]
for a compact mollifier $\varrho_\epsilon$. Its two integral bounds are uniform on the localized interval by Lipschitz continuity. It tends to zero on smooth inputs, hence on $L^2$ by density. This also justifies integrating the real part of $g_j'g_j V_j'\ol V_j$ as a derivative of the squared modulus, by approximating both factors.

The normal trace pairs continuously with $H^{1/2}$ by the local Dirichlet integral. Test \eqref{Zstation} with the mollified traces and a large log-radius cutoff. Pass to the limit just proved, then remove the cutoff by the end estimates. At the tip the constant times the derivative of a decaying remainder tends to zero. At infinity even the factor $g_j^2$ costs only $O(\e^\ell)$. Green's identity gives
\[
 a(X^2+T^2)=G_0^2-\tfrac12\sum_j\int(g_jg_j')'|V_j|^2\dd \ell .
\]
Since $(g_jg_j')'=-j\e^{\ell/2}/2+2\e^\ell$, subtract \eqref{Zself} to obtain
\[
 2aX^2+Z^2=\tfrac14\int\e^{\ell/2}(|V_+|^2-|V_-|^2)\dd \ell
                   \le(\sqrt\alpha/2)XZ .
\]
Use the angular fundamental theorem and Cauchy--Schwarz on the sum of the two moduli. The determinant of the quadratic form after moving the right side to the left is $2a-\alpha/16>0$. Thus $X=Z=0$, so $V=0$ and the original column vanishes by inversion.
\end{proof}

\begin{thm}[The sector inverse]\label{Zwedgeverdict}
\resultnav{Theorem \thethm. The sector inverse}
For each $\lambda\ne0$ in the closed right half-plane the operator of Proposition~\ref{Zsymbols} with $J_0,B_+$ prescribed is invertible. Its inverse is continuous up to the imaginary axis and holomorphic on the open side in the local spaces of that proposition. The space $K_\lambda$ has dimension one. A nonzero real generator at $\lambda=1$ has odd term $j\re(B_\#R^{\ii\om})$, $B_\#\ne0$, in \eqref{Zfour}. Its image under \eqref{eq:Ztransport} has coefficients
\begin{equation}\label{Zresponse}
 B_+=\tfrac12 B_\#\la^{2\ii\om},\qquad
 B_-=\tfrac12\ol{B_\#}\la^{-2\ii\om}.
\end{equation}
\end{thm}
\begin{proof}
Corollary~\ref{Zonewave} and Lemma~\ref{Zenergy} show that $B_+$ is injective on $K_1$. Hence $1\le m\le1$ by the index and Lemma~\ref{Ztransport}. At $\lambda=1$ the physical problem is real. Take the real or imaginary part of a nonzero member to obtain a nonzero real solution. Write its odd oscillation as $j\re(B_\# R^{\ii\om})$. It has $B_\#\ne0$. The residues at $p=\pm\ii\om$ are the negatives of the corresponding wave coefficients, by integrating $\e^{(\pm\ii\om-p)\ell}$ toward the tip. Thus transport gives
\eqref{Zresponse}.
Both are nonzero. The operator with both tests is injective with index zero and hence invertible on every local patch. These are assertions about the augmented system with the prescribed tail condition.
Local continuity and holomorphy follow by inversion of the bounded operators of Proposition~\ref{Zsymbols}.
\end{proof}

\begin{cor}[The condition used at the two imaginary endpoints]\label{sectorend}
Suppose $\lambda=\pm\ii$ and the solution of \eqref{Zrays} with zero right side is bounded in the norms \eqref{eq:Zoutgoing} on both ends and tends to zero in those norms at negative infinity. Suppose it has the tip expansion \eqref{Zdomain} for some $0<\eta'<1/2$, with $J_0=0$ and $|B_+|=|B_-|$. Then it vanishes.
\end{cor}
\begin{proof}
For either parameter the ratio from \eqref{Zresponse} has modulus $\exp(-4\omega\arg\lambda)\ne1$. The hypothesis forces the common scalar multiplier of the two wave coefficients to vanish. By Theorem~\ref{Zwedgeverdict} this kills the entire solution, including $C$ in \eqref{Zfour}.
\end{proof}

\subsection{Estimates and inversion in time}\label{Ztime}
\begin{prop}[Estimates on the closed semicircle]\label{Zloss}
\resultnav{Proposition \thethm. Estimates on the closed semicircle}
Fix $\lambda\in\C$ with $|\lambda|=1$ and $b=\re\lambda\ge0$. Prescribe $J_0,B_+\in\C$ in \eqref{Zfour}. Let $H_j:\R\to\C^2$ be smooth in $\ell$ for both rays and suppose for every integer $m\ge0$ that
\[
 |\partial_\ell^m H|\le C_m\min(R^\eta,R^{-7/8}),\qquad 0<\eta<1/2.
\]
For each $0<\eta'<\eta$ the solution with given $J_0,B_+$ is uniformly bounded in the norms of \eqref{Zdomain} and \eqref{eq:Zoutgoing}, including all four coefficients in \eqref{Zfour}. For every integer $k\ge0$ the bounds on compact $\ell$ intervals and the $\mathcal D^1$ bound on the remainder in \eqref{Zdomain} also hold after applying $\partial_\ell^k$. For $b>0$,
\begin{equation}\label{eq:Zloss}
 |\partial_\ell^k(F,U)|\le C'_k b^{-28-8k} R^{-11/8}\qquad(R\ge1),
\end{equation}
where the constants depend on finitely many $C_m$ and bounds on the prescribed coefficients.
\end{prop}
\begin{proof}
The interior source belongs to the target of Proposition~\ref{Zsymbols} and $(Y\partial_Y)^m g=O_m(u^{-11/4})$ outside. In \eqref{Zextra} keep $Lg_1-cg_2$ and $2\chi'g_1$. They cost at most one extra derivative. The ODE source is integrable. The reduced data and, by Theorem~\ref{Zwedgeverdict}, the inverse norms are bounded on a finite cover of the closed semicircle. This bounds the interior and $X$ on unit exterior windows.
For $b>0$ first take $k=0$ in the estimate for $\partial_\ell^k(F,U)$.
Use the scalar estimates of Lemma~\ref{Zbootstrap} and now retain the forcing. Starting with the bound on $F$ of power $1/4$, the successive estimates are as follows. A subscript $p$ denotes the bound $O(|v|^{-p})$ in $H^1(v,v+1)$,
\[
 U_{1/4},\ F_{5/4},\ U_{5/4},\ F_{9/4},\ U_{9/4},
                    \ F_{11/4},\ U_{11/4}.
\]
Seven integrations cost at most $C b^{-28}$, giving power $11/8$ in $R$.
Let $Z=(F,U)^\top$, $A_\lambda Z=(LF+cU,LU-GF)^\top$ as in \eqref{Ztravel}, and $E=Y\partial_Y$. Then
\[
 A_\la E Z=(E+1)A_\la Z-\la Z .
\]
This follows from the degree $-1$ of $G,c$ and the derivative. Begin a log derivative on $U$ at the previous power minus one in $L^2$. Multiplication by $c$ recovers this loss in the first equation. More explicitly, with $p=11/4$ and $j\ge1$, the commutation formula gives
\[
 A_\lambda E^j Z=(E+1)^j g-\lambda\big((E+1)^j-E^j\big) Z .
\]
All terms on the right have power $p$ by induction. Both components on the left before applying $A_\lambda$ have at least power $p-1$ in local $L^2$ by the preceding $H^1$ estimate. The first scalar integral now gives $E^jF$ at power $p$ in $H^1$, since $cE^j U$ has power $p$. Then $G$ preserves this recovered power in the second equation. There is no initial contribution at $-\infty$ because a solution with the preliminary power cannot contain a growing exponential. The commutations hold in distributions by differentiating the dilation identity. Near the tip, $\partial_\ell^k F=O_k(1+|\ell|)$ for every $k\ge0$ by the tip recovery below. Thus the separated integrals at zero are absolutely convergent at each step. Two scalar integrations per additional derivative suffice, so the loss $C_j b^{-28-8j}$ works on the tails. For these local cut values use the already matched equations on both sides of each cut. From a local $H^m$ bound on the pair, the first row gains one order for $F$ and the second then gains one for $U$, using the localized normal of order one. Distant input uses only the original scaled bounds because differentiation falls on the separated kernel. At the tip subtract the modes, localize, and use the same matrix inverse on $\re p=\eta'$ at each derivative level. In the commutator the Fourier difference of a normal symbol at $\xi,\xi'$ is bounded by $C|\xi-\xi'|$. The resulting convolution with the transform of the derivative of the cutoff has moments of every order. Thus the commutator has order zero, and the smooth mass costs no derivatives. The constants for these local and tip estimates are bounded on the closed semicircle at each fixed order.
\end{proof}

\begin{cor}[Support in backward time]\label{Zcausal}
Let $H_j:\R^2\to\C^2$ in $(\tau,\ell)$ and $J_0,B_+:\R\to\C$ in $\tau$ be smooth, supported in $\tau\in[\tau_a,\tau_b]$ with $0\le\tau_a<\tau_b<\infty$. Suppose $H$ and every $\partial_\tau^m H$ satisfy the radial bounds of Proposition~\ref{Zloss} uniformly in $\tau$. Apply Theorem~\ref{Zwedgeverdict} to their Laplace transforms. Inversion on $\re\lambda=B>0$ commutes with differentiation in $\tau,\ell$ and is causal in $\tau$. In particular the solution vanishes for $\tau<\tau_a$.
\end{cor}
\begin{proof}
Dilation by $|\la|$ in travel costs only powers of $|\la|+|\la|^{-1}$ and translates $\ell$ by $2\log|\la|$. It is used in estimates alone. In fixed units the local inverses are holomorphic by the reduced constructions, and give the same physical pair by uniqueness in the decaying class. This yields polynomial bounds on each $\re\la\ge b_0>0$ with all required derivatives.

For smooth input supported in a compact interval $[\tau_a,\tau_b]$, the Laplace transform on $\re\la=B>0$ costs $C_N|\la|^{-N}\e^{-B\tau_a}$ by integration by parts. Take $N$ larger than the polynomial loss plus two. On shifting between finite positive lines the horizontal integrals vanish first. For output at $\tau<\tau_a$, move the line to the right and let $B\to\infty$. The factor $\e^{B(\tau-\tau_a)}$ forces zero. This proves causality for increasing backward time $\tau$. The same proof applies to prescribed tip coefficients. Real data may use the real part of a complex particular solution only after its two tests have been applied.
\end{proof}

\begin{lem}[Simultaneous extension in time]\label{Zextension}
Let $\mathcal B$ be a Banach space, $X_0\in\R$, and $f:[X_0,\infty)\to\mathcal B$ a smooth bounded map with every derivative bounded. Put $Ef=f$ there and, for $t>0$,
\begin{equation}\label{eq:Nextension}
 (Ef)(X_0-t)=\sum_{j\ge0}\alpha_j f(X_0+2^jt),
 \qquad
 \alpha_j=\prod_{k\ge0,\ k\ne j}\frac{1+2^k}{2^k-2^j}.
\end{equation}
Then $Ef$ is smooth on the whole line and $\|\partial_x^m Ef\|_\infty\le C_m\|\partial_x^m f\|_\infty$ for every integer $m\ge0$. The same formula applies through any finite order of bounded continuous derivatives.
\end{lem}
\begin{proof}
We use the reflection method of Seeley \cite[Lemma and extension formula]{See} with the nodes $-2^j$. For the moment conditions and their role in the extension see Hanusch \cite[discussion after (4.2), (4.3) and (4.12)]{Han}. Here the global bounds permit omission of the cutoff in the reflected terms.
For $k<j$ extract $-2^{k-j}$ and for $k>j$ factor out $2^k$ above and below. For both infinite products and finite truncations this gives
\[
 |\alpha_j|\le C 2^{-j(j+1)/2},\qquad
 C=\prod_{k\ge0}(1+2^{-k})\prod_{d\ge1}(1-2^{-d})^{-2}<\infty .
\]
The truncated weights with $0\le j\le n$ interpolate at $1$ from the nodes $-2^j$. For $m\le n$ the finite sum against $(-2^j)^m$ is $1$. Extend each coefficient list by zero. Dominated convergence at each fixed $m$ gives the same identity for the infinite list.
The series for the derivative of order $m$ converges uniformly by $\sum_j|\alpha_j|2^{jm}<\infty$. Its value at $t=0$ agrees with the derivative on the right by the moment identities. The estimate follows by the triangle inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Zwindows}]
\leavevmode\MakeLinkTarget*{proof.Zwindows}\label{pf:Zwindows}%
\resultnav{Proof of Theorem \getrefnumber{Zwindows}}
We take $J_0=B_+=0$ in Theorem~\ref{Zwedgeverdict} and use Proposition~\ref{Zloss} and Corollary~\ref{Zcausal}.
In units $g=\tau_0=1$, put $x=1/\tau$, $h=\tau/x=x^{-2}$, $\rho=R/h^2$, $z=\log\rho$. Divide the pair and source by $h^3$. Fix $x_*\ge X_0$ and put $h_*=h(x_*)$. For $|x-x_*|\le1/2$ use fixed time and length units $h_*$ and $h_*^2$. Take $\chi\in C_c^\infty(-1,1)$ with $\sum_{n\in\mathbb Z}\chi(s-n)=1$ on $\R$. Partition the input by $\chi(x-x_*-n)$. Only $n\ge-1$ contribute by causality. For the center of each contributing window,
\[
 \frac{h_*}{h(x_*+n)}=(1+n/x_*)^2,\qquad
 \frac{\tau(x_*)-\tau(x_*+n)}{h_*}=\frac{n}{1+n/x_*}.
\]
Thus time separation costs $C(1+|n|)$ and conversion of fixed derivatives and weights costs only a polynomial. Apply Corollary~\ref{Zcausal} on a line $0<b_0<d/(2C)$ to data bounded after scaling by
$\e^{-d x}\min(\rho^\eta,\rho^{-7/8})$.
The sum for an output of fixed order is bounded by
\[
 C_j\e^{-d x_*}\sum_{n\ge-O(1)}
 (1+|n|)^{m_j}\exp\{-dn+b_0 C(1+|n|)\}.
\]
This converges with every required derivative. For adjacent windows at $X_0$ extend $\e^{dx}G$ in $x$ at fixed $z$ by Lemma~\ref{Zextension}, with a cutoff one near $X_0$ and zero one unit earlier, and restore $\e^{-dx}$. Only the moment identity and the summability of the reflection coefficients are needed. Neither depends on a water-wave inverse. The extensions have the same finite-order bounds with fixed factors and cannot affect the output for $x>X_0$ by causality. Limits give the value and derivatives at $X_0$. Multiplying a time partition in $x$ by a different one and using uniqueness for each finite piece shows that the summed solution is independent of the partition. Indeed the doubly indexed sum has bounded overlap at each input window and the same absolutely summable estimate. On the fixed output window $\partial_x$ is a bounded linear combination of derivatives in the scaled time and log radius, with bounded differentiated coefficients. The coefficient of a wave picks up a phase of modulus one in the change of spatial units. This proves the asserted estimates, including the derivatives of the coefficients.

A particular complex field has $J_0=B_+=0$. Differences of two choices on different tip lines improve by the two shifts in Proposition~\ref{Zsymbols} because their data cancel. Thus if the data satisfy \eqref{eq:sectorinput} for both $\eta=.04$ and $\eta=.44$, the same solution on each time interval, and hence the same sum, can be estimated with either value. The former controls $C,B_-$ and the latter permits $\eta'=.40$ in \eqref{eq:sectoroutput}. Taking the real part introduces a term in $j\e^{\ii\omega z}$ from the conjugate of $B_-$, which enters the real matching equation. The physical field is smooth at every positive radius, including the radius corresponding to the auxiliary singularity.
\end{proof}

\begin{defn}[Fractional integrals]\label{Zpowers}
For $\zeta\in\C$ and a distribution $u$ supported in $[0,\infty)$ define $I^\zeta u=k_\zeta*u$ in the variable $\tau$, where for any integer $n\ge0$ with $\re\zeta+n>0$,
\begin{equation}\label{eq:sectorfrac}
 k_\zeta=\partial_\tau^n
 \left(\frac{\ind_{\{\tau>0\}}\tau^{\zeta+n-1}}{\Gamma(\zeta+n)}\right).
\end{equation}
For data given only up to a positive time we restrict the convolution to that interval. Fix a real generator in Theorem~\ref{Zwedgeverdict} at $\lambda=1$ with constant coefficient $C_\#$ and coefficient $B_\#$ as in \eqref{Zresponse}. Use $w_0=\ii\om$ from \eqref{eq:exponents} and put $\beta=2\om$.
\end{defn}

\begin{lem}[Composition of fractional integrals]\label{Zcomposition}
On distributions in $\tau$ supported in $[0,\infty)$, the operators of Definition~\ref{Zpowers} satisfy
\begin{equation}\label{eq:Zcomposition}
 I^z I^w=I^{z+w},\qquad I^0=\mathrm{Id}\qquad(z,w\in\C).
\end{equation}
For $\re\lambda>0$ the Laplace transform of the kernel of $I^\zeta$ is $\lambda^{-\zeta}$ with the logarithm real on the positive axis.
\end{lem}
\begin{proof}
For $\re\zeta>0$ the gamma integral gives the transform by the substitution $s=\lambda t$ first at $\lambda>0$ and then by analyticity. For any other $\zeta$ define the kernel by taking $n$ distributional derivatives of the kernel at $\zeta+n$ with positive real part. Integration by parts in the defining range makes this independent of $n$. Convolution is associative on these distributions since addition on $[0,\infty)^j$ is proper for each finite $j$. The beta integral in the positive range and differentiation give $I^zI^w=I^{z+w}$. Differentiating $t_+^0=\mathbf 1_{t>0}$ once gives the point mass at zero, so $I^0$ is the identity.
\end{proof}

\begin{prop}[Expansion through order \texorpdfstring{$R^{1/2}$}{one half}]\label{Zhalf}
\resultnav{Proposition \thethm. Expansion through order one half}
Write $F_{1,j}(R)$ for the potential trace on ray $j$ of the fixed generator at $\lambda=1$ in Definition~\ref{Zpowers}. Then
\[
 F_{1,j}=C_\#+j\re(B_\# R^{w_0})+O(\sqrt R)\qquad(R\downarrow0).
\]
Let $M_0:(0,1/X_0]\to\R$ be smooth, extended by zero to $\tau\le0$. Suppose for some $d>0$ and every integer $k\ge0$ that
\[
 |\partial_x^k(h^{-3}M_0(1/x))|\le C_k\e^{-dx}\qquad(x\ge X_0).
\]
In Laplace variables multiply the transported generator \eqref{eq:Ztransport} by the transform of a smooth compactly supported continuation of $M_0$. Inversion gives a real, causal solution of \eqref{Plabforce} with $H=0$ on $0<\tau\le 1/X_0$, independent there of the continuation. For a real constant $D_\#$ depending only on the chosen generator, set
\begin{equation}\label{eq:Zcoefs}
 C=C_\#M_0,\qquad \mathcal B_0=B_\# I^{-\ii\beta}M_0 .
\end{equation}
Then $F_j=C+j\re(\mathcal B_0 R^{w_0})$ plus
\begin{equation}\label{eq:Zhalfpowers}
 \sqrt R\left[D_\#\partial_\tau M_0-\frac j2\partial_\tau C
      -\re\left(\frac{(2w_0+1/2)\partial_\tau\mathcal B_0}
                          {T_e(1/2+w_0)}R^{w_0}\right)\right]
\end{equation}
and a remainder $O(h^3\e^{-dx}\rho)$ for $0<\rho\le1$. The first row of \eqref{Plabforce} determines $U_j$. The remainder is $O_{k,l}(h^3\e^{-dx}\rho)$ after each $\partial_x^k\partial_z^l$ in \eqref{eq:midscale}, $k,l\ge0$, and the exterior estimate of \eqref{eq:sectoroutput} holds.
\end{prop}
\begin{proof}
We normalize the family in Theorem~\ref{Zwedgeverdict} by prescribing $B_+$ in \eqref{Zfour} according to \eqref{Zresponse}. On the positive real axis dilation preserves the real generator, in the sense that it gives a real solution at every positive parameter. Analytic continuation yields the conjugation symmetry for Laplace inversion. The residue at zero is unchanged under \eqref{eq:Ztransport}, so \eqref{Zresponse} and Lemma~\ref{Zcomposition} give \eqref{eq:Zcoefs}. The proof of Theorem~\ref{Zwindows} applies with the prescribed coefficient in place of the distributed source. The factors $\lambda^{\pm2\ii\om}$ are bounded on the right half-plane and changes of units supply only phases. This gives causality and the exterior estimate.
Elimination of momentum gives
\begin{equation}\label{eq:Zeliminate}
 (D_R^2+a\Nm)F=-j\sqrt R(2D_R+1/2)\partial_\tau F
                  -R\partial_\tau^2 F,\qquad D_R=R\partial_R .
\end{equation}
Equating the terms of real order $1/2$ gives \eqref{eq:Zhalfpowers}.
The term $C$ forces the odd channel with $T_o(1/2)=1$. No forcing meets the even zero at $1/2$. Its free coefficient scales by $\la$ by real dilation and continuation. There are no other roots in $0<\re p<3/2$ by Lemma~\ref{Zroots}.

To verify the signs, a leading term $C$ contributes $-j\partial_\tau C/2$ at order $1/2$, while $jR^{w_0}$ contributes in the even equation with coefficient $-(2w_0+1/2)$ before division by $T_e(1/2+w_0)$. The conjugate equation supplies the exponent $-w_0$. The coefficient of the free even term is recovered by the residue at $1/2$ after cutting off at the tip. It depends holomorphically on the field and the forcing in the open half-plane, since the transform evaluation has positive weight slack. Positive scaling gives $D_\#\lambda$ and the identity theorem extends that formula. Starting with $\eta'=.44$ in \eqref{Zdomain}, the factor $\sqrt R$ improves the exponent of the forcing to $.94$ after subtracting the displayed sources. Shifting the Mellin line to $\re p=.90$ extracts the free term. At $\lambda=1$ all the terms just extracted are $O(\sqrt R)$, giving the assertion for the generator. Subtract the forced powers $1,1\pm w_0$ and shift to $\re p=1.1$. The first row recovers momentum. After scaling and summation this leaves $O(\e^{-d x}\rho)$ after subtracting \eqref{eq:Zhalfpowers} and expressing the result in the units of \eqref{eq:midscale}. The strip gap $3/2$ also covers the angular extension.
\end{proof}
\section{The length scale and its periodic expansion}\label{sec:clock}
We now match the two oscillatory terms in \eqref{eq:pot} and \eqref{eq:Zcoefs}. For this purpose we use the notation of \eqref{scales} in the units
\begin{equation}\label{eq:matchingunits}
 g=\tau_0=1,\quad x=1/\tau,\quad h=x^{-2},\quad
 w_0=\ii\omega,\quad \beta=2\omega,\quad p_c=3/2-w_0 .
\end{equation}
Thus $L=h^2\delta$ and the coefficient $\mathcal B_0$ in \eqref{eq:Zcoefs} depends on the real function $M_0$ in Proposition~\ref{Zhalf}.
\begin{lem}[Normalization of the real solution]\label{sectorunit}
Consider real solutions of \eqref{Plabforce} with $H=0$ of the form $(F_j,U_j)=\e^\tau(F_j^\#,U_j^\#)$, where $F_j^\#,U_j^\#:(0,\infty)\to\R$ are smooth for $j=\pm1$. Require both traces to be bounded as $R\downarrow0$, the harmonic extension of $F^\#$ to be bounded in the sector, and
\[
 D_R^k(F_j^\#,U_j^\#)=O(R^{-1})\qquad(R\to\infty,\ k=0,1).
\]
These solutions form a one-dimensional real space. For each nonzero member there are $C_\#\in\R$ and $B_\#\in\C$ such that
\begin{equation}\label{eq:Fsharp}
 F_j^\#=C_\#+j\re(B_\#R^{\ii\omega})+O(\sqrt R),
 \qquad B_\#\ne0 .
\end{equation}
\end{lem}
\begin{proof}
Indeed at $\lambda=1$ the solution in \eqref{Zresponse} is in the stated radial class by Proposition~\ref{Zloss}. Conversely such an exterior bound gives the scaled travel bounds by differentiation, and the bounded tip without a logarithm belongs to the growing class after the local recovery of the two rows. Indeed in log coordinates the first row puts $F$ in uniformly local $H^1$, then the second does the same for $U$. The tip shift of Proposition~\ref{Zsymbols} now applies. Thus Theorem~\ref{Zwedgeverdict} gives the real line of solutions with $B_\#\ne0$ for every generator. Proposition~\ref{Zhalf} gives the remainder in \eqref{eq:Fsharp}.
\end{proof}

\begin{prop}[Matching the coefficients of \texorpdfstring{$R^{\pm\ii\omega}$}{the two powers}]\label{realmatch}
\resultnav{Proposition \thethm. Matching the two oscillatory coefficients}
Fix a nonzero solution of Lemma~\ref{sectorunit} as generator in Definition~\ref{Zpowers}. Let $L$ be as in \eqref{scales} with $v$ and all its derivatives bounded. For a real function $M_0$ as in Proposition~\ref{Zhalf}, the oscillatory term of \eqref{eq:Zcoefs} agrees with the rescaled stationary term in \eqref{Bstarintro} if and only if
\begin{equation}\label{history}
 \mathcal B_0=B_*L^{p_c},\quad
 M_0=I^{\ii\beta}\!\left[(B_*/B_\#)h^{3-\ii\beta}\delta^{p_c}\right],
 \qquad \im M_0=0 .
\end{equation}
The coefficients of $1$ and $\sqrt R$ in the nonoscillatory half-sum of the traces then equal
\begin{equation}\label{eq:CDtime}
 C(\tau)=C_\# M_0(\tau),\qquad D(\tau)=D_\#\partial_\tau M_0(\tau).
\end{equation}
The remaining terms of real order $1/2$ are
\begin{equation}\label{eq:halfmatching}
 \sqrt R\big[-jC'(\tau)/2+\re((C_1/D_*)\partial_\tau(B_*L^{p_c})R^{w_0})\big].
\end{equation}
\end{prop}
\begin{proof}
By Lemma~\ref{staticends}, returning to the original length multiplies $B_*$ by $L^{p_c}$. Since $L=h^2\delta$, \eqref{eq:Zcoefs} and \eqref{eq:Zcomposition} give \eqref{history}. Equation \eqref{eq:Zhalfpowers} and the formula \eqref{eq:Cone} give \eqref{eq:CDtime} and \eqref{eq:halfmatching}. The solution at $\tau$ uses only $M_0|_{[0,\tau]}$, decays at large $R$ and vanishes to all orders at $\tau=0$ on fixed positive radial intervals.
A real rescaling of the solution at $\lambda=1$ divides $M_0$ by the same factor. By the beta integral and differentiation,
$I^{-\ii\beta}\tau^3=C_\beta\tau^{3-\ii\beta}$ with $C_\beta=6/\Gamma(4-\ii\beta)$.
\end{proof}

\begin{defn}[Scalar multipliers]\label{phaseconst}
Set $d=3A/2>0$ and $C_\beta=6/\Gamma(4-\ii\beta)\in\C\setminus\{0\}$. In powers of complex numbers with positive real part use the principal logarithm. Define $c:[0,\infty)\to\C$ by
\begin{equation}\label{eq:c}
 c(\xi)=\frac{\ol{C_\beta}}{C_\beta}(d+\ii\xi)^{2\ii\beta},\qquad
 |c(\xi)|=\exp\{-4\om\arctan(\xi/d)\},\quad \xi\ge0 .
\end{equation}
\end{defn}

\begin{lem}\label{sec:wedge}
The root in \eqref{eq:omega} and the multiplier in \eqref{eq:c} satisfy
\begin{equation}\label{eq:coarse}
 1.06<\om<1.08,\qquad .066<|c(\pi)|<.075,\qquad
 |c(\xi)|<.009\quad(\xi\ge3\pi).
\end{equation}
\end{lem}
\begin{proof}
All terminating decimals in estimates in this paper denote exact rationals. For a short check, $3.141<\pi<22/7$ follows for example from $16\arctan(1/5)-4\arctan(1/239)$ and the alternating series through powers seven and nine. For $r\ge0$ put $S_n(r)=\sum_{j=0}^n r^j/j!$. Use
\[
 S_6(r)\le\e^r\le S_6(r)+\frac{r^7}{7!(1-r/8)}\qquad(0\le r\le 7/5).
\]
In particular $\e^{1.12}<3.07$, $\e^{1.13}>3.09$. Thus at the lower endpoint for $\om$, $\e^{2\alpha\om}<9.5$ and at the upper endpoint it exceeds $9.5$. Comparison with $1.06(8.5/10.5)<a<1.08(8.5/10.5)$ proves the first assertion.

For $u=2\om/3$ use $\arctan u=\pi/4-\arctan((1-u)/(1+u))$. The small argument lies between $7/43$ and $11/64$. Bounding its arctangent between the cubic partial sum and the linear term gives
\[
 2.60<4\om\arctan u<2.71 .
\]
Also $\arctan(2\om)\ge\pi/2-\arctan(25/53)>1.12$ by the degree-five upper sum. Hence $4\om\arctan(2\om)>4.72$. The same exponential bounds give $\e^{1.30}>3.66$, $\e^{1.355}<3.88$, $\e^{1.18}>3.25$. Squaring the first two bounds and taking the fourth power of the third proves \eqref{eq:coarse}. No value of the argument of a gamma function is required.
\end{proof}

\begin{lem}[Choice of scale]\label{phasechoice}
For $B_*,B_\#$ in \eqref{Bstarintro} and \eqref{eq:Fsharp}, respectively, there is a unique real $\varepsilon_0$ satisfying
\begin{equation}\label{eq:epsrep}
  1\le\varepsilon_0<\e^A,\qquad
  B_*\varepsilon_0^{p_c}/(C_\beta B_\#)\in\R .
\end{equation}
It is independent of the real normalization in \eqref{eq:Fsharp}. With
\begin{equation}\label{eq:Tx}
 T=Ax-v(x)-\log\varepsilon_0,\qquad \delta=\e^{-T}=S^2 ,
\end{equation}
the reality condition in \eqref{history} becomes
\begin{equation}\label{eq:real}
 \im\{\e^{\ii\pi x}\mathcal T(\e^{p_c v})(x)\}=0,\qquad x\ge X_0 .
\end{equation}
Here for a bounded $E\in C^1([X_0,\infty);\C)$ put $b_*=d-\ii\pi$ and
\begin{equation}\label{eq:realoperator}
\begin{aligned}
 (\mathcal T E)(x)
   &= C_\beta b_*^{-\ii\beta}E(x)\\
   &\quad+\frac{C_\beta}{\Gamma(\ii\beta)}
    \int_0^\infty t^{\ii\beta-1}\e^{-b_*t}
     \big[(1+t/x)^{-7+\ii\beta}E(x+t)-E(x)\big]\dd t .
\end{aligned}
\end{equation}
\end{lem}
\begin{proof}
We have $B_*B_\#\ne0$ by Proposition~\ref{dilationmode} and Theorem~\ref{Zwedgeverdict}, and the argument of $\varepsilon_0^{p_c}$ decreases by $\pi$ as $\log\varepsilon_0$ increases by $A$. The choice is unchanged by a real rescaling of the auxiliary solution. In \eqref{eq:realoperator}, $t\ge0$ is the increment in reciprocal time. The power is fixed by $\tau'=1/(x+t)$, $\tau-\tau'=x^{-2}t/(1+t/x)$, and $|\dd\tau'|=x^{-2}(1+t/x)^{-2}\dd t$. With $h(\tau')=(x+t)^{-2}$, its factor $h(\tau')^{3-\ii\beta}$ leaves the displayed exponent after the Jacobian and fractional power.
To apply \eqref{eq:sectorfrac} at $\zeta=\ii\beta$ subtract the value $E(x)$ inside the exponential weight. The bracket in \eqref{eq:realoperator} is $O_x(t)$ at zero and the subtracted constant gives $b_*^{-\ii\beta}E(x)$ by the Laplace formula of Lemma~\ref{Zcomposition}. This identity follows first for positive real part of the order and then by continuity of the subtracted integral. Thus $M_0$ is the product of the expression inside the imaginary part and the nonzero real factor $h^3\e^{-dx} B_*\varepsilon_0^{p_c}/(C_\beta B_\#)$.
\end{proof}

\begin{thm}[Time modulation]\label{th:clock}
\resultnav{Theorem \thethm. Time modulation}
For sufficiently large $X_0$, there is a smooth solution $v:[X_0,\infty)\to\R$ of \eqref{eq:real} and a sequence of smooth one-periodic functions $v_j:\R\to\R$, $j=0,1,\ldots$, of mean zero such that for all integers $m,N\ge0$ as $x\to\infty$,
\begin{equation}\label{eq:vseries}
 \partial_x^m\Big(v(x)-\sum_{j=0}^N x^{-j}v_j(x)\Big)=O_{m,N}(x^{-N-1}).
\end{equation}
The leading term $v_0$ is real analytic, $A-v_0'>2$, and each of $v_0',v_0''$ has exactly two simple zeros per period. The first harmonic of $v_1$ is nonzero, and $-v_1'(b)/v_0''(b)>0$ whenever $v_0'(b)=0$.
\end{thm}

We first solve the limiting periodic equation and its linearization. This determines the coefficients recursively. In the \hyperref[pf:th:clock]{proof} of Theorem~\ref{th:clock} we sum the expansion with cutoffs and remove the resulting rapidly decreasing error.
\begin{defn}[Periodic variables]\label{Fourierperiodic}
The limiting operator $\mathcal T_\infty$ on the line is given by \eqref{eq:realoperator} with $(1+t/x)^{-7+\ii\beta}$ replaced by $1$. For $r\ge1$ let $\mathcal W_r$ be the Banach algebra of complex one-periodic Fourier series $F(x)=\sum_{k\in\mathbb Z} F_k\e^{2\pi\ii kx}$ of finite norm $\|F\|_r$ in \eqref{eq:RE}. Write $\theta=2\pi x$, $e_n=\e^{-\ii n\theta}$ for $n\ge1$, and $P_- F=\sum_{n\ge1}F_{-n}e_n$. For real $v_0\in\mathcal W_r$ of mean zero let $y=P_-(p_c v_0)$, $\rho=p_c/\bar p_c$ and
\begin{equation}\label{eq:periodicvars}
 p_c v_0=y+\rho\bar y,\qquad y=\sum_{n\ge1} y_n e_n,\qquad
 E=\e^{p_c v_0}=\sum_{k\in\mathbb Z}E_k\e^{\ii k\theta}.
\end{equation}
Here $y_n$ is indexed by $n>0$ for the frequency $-n$. The conjugate-linear operator $\mathcal R:\mathcal W_r\to P_-\mathcal W_r$ and the norm are
\begin{equation}\label{eq:RE}
 c_n=c((2n-1)\pi),\qquad
 \mathcal R F=\sum_{n\ge1}c_n\ol{F_{n-1}}e_n,\qquad
 \|F\|_r=\sum_{k\in\mathbb Z}r^{|k|}|F_k|.
\end{equation}
\end{defn}

\begin{lem}[The periodic equation and its derivative]\label{periodiclinear}
For $v_0\in\mathcal W_3$ real of mean zero, the limiting equation $\im(\e^{\ii\pi x}\mathcal T_\infty E)=0$ is equivalent to
\begin{equation}\label{eq:Fourierperiodic}
 P_-E=\mathcal R E,\qquad E_{-n}=c_n\ol{E_{n-1}}\quad(n\ge1).
\end{equation}
It has a solution with $\|\,\e^y-1\,\|_3\le .24$. At this solution the derivative of $v_0\mapsto P_-E-\mathcal R E$ is a real isomorphism from mean-zero real series onto strictly negative series in each of the norms $\|\cdot\|_r$, $r=1,2,3$.
\end{lem}
\begin{proof}
On a mode $\e^{\ii\eta x}$ the subtracted integral in the limiting equation has multiplier $C_\beta[d-\ii(\pi+\eta)]^{-\ii\beta}$.
After multiplication by $\e^{\ii\pi x}$ the frequencies are odd multiples of $\pi$. Equating the negative coefficient to the conjugate of the positive one gives
\eqref{eq:Fourierperiodic}.
For $g_-=\sum_{n\ge1}g_n^-e_n\in P_-\mathcal W_r$ with $\|g_-\|_r<1$ use the power series at $g_-=0$ to set
\begin{equation}\label{eq:periodicmap}
 y=\log(1+g_-),\quad W=(1+\ol{g_-})^\rho,\quad E=(1+g_-)W,
 \qquad \mathcal F(g_-)=P_-(W^{-1}\mathcal R E).
\end{equation}
Indeed $g_- -\mathcal F(g_-)=P_-[W^{-1}(P_-E-\mathcal R E)]$. On the negative subspace the projected multiplier $P_-W^{-1}$ has inverse $P_-W$, since both symbols have only nonnegative frequencies. Thus solving $g_-=\mathcal F(g_-)$ gives exactly the required equation with $v_0=2\re(y/p_c)$.

By \eqref{eq:coarse} take $a_c=.075$ for $|c_1|$ and $b_c=.009$ for the remaining moduli. For $\|g_-\|_r\le t<1$, a scalar power series majorizing $\mathcal F$ term by term is
\begin{equation}\label{eq:majorant}
 V=\frac1{1-t/r^2},\qquad
 f_r(t)=a_c r\big(1+t(V-1)\big)+b_c r(2V-1)\frac{t}{1-t}.
\end{equation}
To see this, $|\binom{\pm\rho}{m}|\le1$ by $|\rho|=1$. The two binomial series for $W^{\pm1}$ at weight $1/r$ cost at most $V$ since the series for $g_-$ starts at index one. In $E_0-1$ the matching indices cost $t(V-1)$. The reflection of $E_0$ survives multiplication and projection unchanged. For positive output indices of $E$, each index from $g_-$ reduces the positive index of $W$. Thus the strictly positive part costs at most $(1+t/r^2)t/(1-t)$ at weight $r$. Reflection costs $b_c r$ and the last projected multiplication costs $V$, giving the formula since $V(1+t/r^2)=2V-1$. All these bounds apply by degree in $g_-,\ol{g_-}$. Replacing each factor in turn by a variation bounds the real derivative by $f_r'(t)$.

At $t=.08r$ direct substitution gives
\[
 \begin{array}{c|ccc}
 r&1&2&3\\ \hline
 f_r(t)/r\text{ below}&.0765&.0774&.0785\\
 f_r'(t)\text{ below}&.028&.043&.064
 \end{array}
\]
Use the contraction at $r=3$. Its fixed point also lies in the two smaller balls since it has no constant coefficient. This proves analyticity. The linearized equation for $P_-E-\mathcal R E$ is invertible as a real operator from mean-zero real variations to negative series in each of these norms. Indeed at a solution the variation of the prefactor $P_-W^{-1}$ multiplies zero, the change between $g_-$ and $y$ has invertible derivative, and $I-\mathcal F'$ has a Neumann inverse.
\end{proof}

\begin{lem}[Critical phases]\label{phasecrit}
The solution of Lemma~\ref{periodiclinear} has least period one. Both $v_0'$ and $v_0''$ have exactly two simple zeros in each period. For integers $j\ge0$ write $M_j=\sum_{n\ge1}n^j|y_n|$ and $M_j^>=\sum_{n\ge2}n^j|y_n|$. Then
\begin{equation}\label{eq:first}
 .064<|y_1|<.077,\qquad M_1^><.010,\quad M_2^><.020,\quad M_3^><.045 .
\end{equation}
\begin{equation}\label{eq:rotation}
 \|v_0'\|_\infty\le 4\pi M_1/|p_c|<.61,\qquad A-\|v_0'\|_\infty>2 .
\end{equation}
\end{lem}
\begin{proof}
Since $y_1=g_1^-$, removal of the constant term of the majorant at $r=1$ gives $|y_1-c_1|\le f_1(.08)-a_c<.0015$. At $r=3$ the other terms of the fixed point and of the logarithm give
\[
 \|y-y_1e_1\|_3\le f_3(.24)-3a_c-\log(.76)-.24<.045 .
\]
For the last inequality sum $-\log(1-t)$ through degree eight and bound the tail by $t^9/(9(1-t))$. The maxima of $n^j/3^n$ for $n\ge2$ are $2/9,4/9,1$ for $j=1,2,3$. Hence
\eqref{eq:first}.
In the variable $\theta=2\pi x$, $v_0=2\re(y/p_c)$. In units of $2|y_1|/|p_c|$, the errors for derivatives one and two are each less than $1/2$, and for derivative three less than $\sqrt3/2$, by \eqref{eq:first}. For the first or second derivative take arcs of half-width $\pi/6$ about the two zeros of its fundamental. On their complement the fundamental controls the sign. Inside each arc its derivative controls monotonicity and the endpoint signs are opposite. This proves the claimed simple zeros and in particular the true period is one. Furthermore
\eqref{eq:rotation} follows by summation of the differentiated series.
\end{proof}

\begin{lem}[Recurrence for the periodic coefficients]\label{phaserec}
Fix $v_0$ from Lemma~\ref{periodiclinear}. There is a unique sequence of real, mean-zero $v_j\in\mathcal W_3$, $j\ge1$, such that substitution of $\sum_{j=0}^N x^{-j}v_j(x)$ in \eqref{eq:real} leaves a residual whose $m$th $x$ derivative is $O_{m,N}(x^{-N-1})$ as $x\to\infty$ for every $m,N\ge0$. In particular
\begin{equation}\label{eq:vone}
 v_1=7\partial_d v_0
\end{equation}
where $\partial_d v_0$ refers to the local family in Lemma~\ref{periodiclinear} obtained by varying $d$ in \eqref{eq:c} alone.
\end{lem}
\begin{proof}
Expand powers of $1+t/x$ in \eqref{eq:realoperator} but keep periodic factors at $x+t$. Insertion of $t^m$ on mode $\e^{2\pi\ii kx}$, $k\in\mathbb Z$, gives the multiplier ratio
\[
 (\ii\beta)_m[d-\ii(2k+1)\pi]^{-m},\qquad
 (\ii\beta)_m=\prod_{l=0}^{m-1}(\ii\beta+l).
\]
For each fixed $m$ these are bounded. The Taylor remainders for $t/x\ge0$ have polynomial growth in $t$, and the subtracted difference at zero costs $O(t)$ by one more derivative. Thus the recurrence at each order uses the isomorphism of Lemma~\ref{periodiclinear} on the weighted periodic algebra, for the new mean-zero real coefficient. All frequencies are of the form $(2k+1)\pi$, so there is no missing frequency at zero.

At first order let $n\ge1$, $d_n=d+\ii(2n-1)\pi$ and $G=E p_c v_1$ with $E=\e^{p_c v_0}$. On the negative frequency the direct insertion has numerator $(-7+\ii\beta)\ii\beta$ over $d_n$, and the conjugate reflected insertion has numerator $(-7-\ii\beta)(-\ii\beta)$. Subtraction gives
\begin{equation}\label{eq:firstcorr}
 G_{-n}-c_n\ol{G_{n-1}}=R_n,\qquad
 R_n=\frac{14\ii\beta}{d_n}E_{-n}.
\end{equation}
Differentiating the equations for $E_{-n}$ in $d$ gives the same right side after multiplication by seven. Thus $v_1=7\partial_d v_0$ with $p_c,\beta,C_\beta$ and the phase $\pi x$ held fixed. This differentiation is local in $d$. The multiplier and its derivatives are bounded there and the contraction is strict.
\end{proof}

\begin{lem}[Displacement of the extrema]\label{sec:shiftphase}
The first harmonic of $v_1$ is nonzero. At either zero $b_j$ of $v_0'$ modulo one,
\begin{equation}\label{eq:positivephase}
                    -v_1'(b_j)/v_0''(b_j)>0 .
\end{equation}
\end{lem}
\begin{proof}
Use a dot for $7\partial_d$ in the sense of \eqref{eq:vone} and write $z=\dot y$, so $p_c v_1=z+\rho\bar z$. Set
\[
 \lambda\e^{\ii\phi}=14\ii\beta/(d+\ii\pi),\qquad \lambda>0,\quad 0<\phi<\pi/2 .
\]
Then $\dot c_1=\lambda\e^{\ii\phi}c_1$, $|\dot c_n|\le\lambda|c_n|$, and \eqref{eq:coarse} gives $\sin\phi>4/5$, $0<\cos\phi<3/5$. Use $r=2$, $t=.16$, $f=f_2(t)$ and $D=f'_2(t)$. Each term of $\mathcal F$ contains exactly one $c_n$, hence
\[
 \|\dot g_-\|_2\le\lambda f/(1-D).
\]
Removing the first term $\dot c_1 e_1$ of the partial derivative at fixed $g_-$ leaves cost at most $\lambda(f-2a_c)$. Replacing $c_1$ by $y_1$ costs at most the same by the majorant at $r=2$. Use $z=\dot g_-/(1+g_-)$ and $n/2^n\le1/2$. With $\|F\|_{(1)}=\sum |k||F_k|$ this gives
\begin{equation}\label{eq:timingbound}
 \lambda^{-1}\|z-\lambda\e^{\ii\phi}y_1e_1\|_{(1)}
 \le\tfrac12\left[2(f-2a_c)+\left(D+\frac{t}{1-t}\right)\frac{f}{1-D}\right]<.024 .
\end{equation}
In particular $z$ has nonzero first harmonic, and so does $v_1$.
At a critical phase of $v_0$ set $a_1=|p_c|y_1\e^{-\ii\theta}/p_c$. Then $|\im a_1|<.010$ and $|\re a_1|>.063$ by \eqref{eq:first}. The sign of $\partial_\theta^2 v_0$ is opposite to $\re a_1$ by the second derivative tail estimate. The imaginary part of $\e^{\ii\phi}a_1$ has the sign of $\re a_1$ and magnitude greater than $(4/5).063-(3/5).010>.024$. By \eqref{eq:timingbound}, $\partial_\theta v_1$ therefore has the sign of $\re a_1$. In the original periodic coordinate, for either critical phase $b_j$,
\eqref{eq:positivephase} follows.
\end{proof}

\begin{defn}[Operators on the line]\label{phaseoperators}
Let $\varphi:\R\to\R$ be smooth with $\inf\varphi'>0$ and bounded derivatives of every positive order. For $b\ge b_{\min}>0$ let $T_b$ be the complex Fourier multiplier with symbol $m_b$. Define a real linear operator $B$ on $H^{-1/2}(\R;\R)$ by
\begin{equation}\label{eq:Tphase}
 m_b(\xi)=C_\beta(b-\ii\xi)^{-\ii\beta},\qquad
 \wh{T_b f}(\xi)=m_b(\xi)\wh f(\xi),\qquad Bz=\im T_b(\e^{\ii\varphi} z).
\end{equation}
Fix $R\ge1$ and a smooth $Q:\R\to[0,\infty)$ such that $Q(u)=0$ for $u\le1/2$ and $Q(u)=1/u$ for $u\ge1$. To restore the power in \eqref{eq:realoperator} for $x\ge R$ define $\wt T_b$ on test functions $f:\R\to\C$ by
\begin{equation}\label{eq:pertphase}
 (\wt T_b-T_b)f(x)=
 \frac{C_\beta}{\Gamma(\ii\beta)}\int_0^\infty t^{\ii\beta-1}\e^{-bt}
 \left[(1+tQ(x/R)/R)^{-7+\ii\beta}-1\right] f(x+t)\dd t .
\end{equation}
Put $\wt B z=\im\wt T_b(\e^{\ii\varphi} z)$. We use the continuous extension to $H^{-1/2}$ justified below.
\end{defn}

\begin{lem}[Estimate for the transpose]\label{phaseadjoint}
For $B$ in \eqref{eq:Tphase} let $B^{\rm t}$ be its transpose under $H^{-1/2}$--$H^{1/2}$ duality. For every $h_2\in H^{1/2}(\R;\R)$, uniformly in $b\ge b_{\min}$,
\begin{equation}\label{eq:phaseadjoint}
 \|h_2\|_{H^{1/2}}\lesssim\sqrt{1+b}\,\|B^{\rm t} h_2\|_{H^{1/2}}.
\end{equation}
The operator $\wt B$ extends boundedly to $H^{-1/2}(\R;\R)$ and satisfies the same estimate for $R$ sufficiently large independently of $b$.
\end{lem}
\begin{proof}
Let $k=T_b^*h_2$, where $T_b^*$ has symbol $\ol{m_b}$. Define $u,v_2\in H^{1/2}(\R;\R)$ by $u+\ii v_2=\e^{-\ii\varphi} k$. The transpose is $-v_2$. With $D_x=-\ii\partial_x$ and unitary Fourier transform,
\[
 -\langle k,D_xk\rangle
 =\int |\xi|\tanh(2\beta\arctan(|\xi|/b))|\wh k|^2\dd\xi,
 \qquad
 \langle k,D_xk\rangle=\int\varphi'|k|^2+2\int u\,v_2' .
\]
For the first identity pair opposite frequencies of the real test $h_2$. The modulus
\[
 |m_b(\xi)|=|C_\beta|\exp(-\beta\arctan(\xi/b))
\]
is bounded above and below independently of $b$. The ratio of the two squared moduli at $-\xi,\xi$ for $\xi>0$ is $\exp(4\beta\arctan(\xi/b))$. Their difference divided by their sum gives the hyperbolic tangent. If $|\xi|\ge\sqrt{1+b}$ then
\[
 \tanh(2\beta\arctan(|\xi|/b))
       \gtrsim\min(1,|\xi|/b)\gtrsim(1+b)^{-1/2}.
\]
For $|\xi|\le\sqrt{1+b}$ use only $\inf\varphi'>0$. Consequently
\[
 (1+b)^{-1/2}\|h_2\|_{H^{1/2}}^2
      \lesssim -2\int u\,v_2'
      \le 2\|u\|_{H^{1/2}}\|v_2\|_{H^{1/2}},
 \qquad \|u\|_{H^{1/2}}\lesssim\|h_2\|_{H^{1/2}} .
\]
The product with a derivative is interpreted by duality. One can first use smooth tests and then pass by density. The transpose here is for the integral pairing between orders $-1/2$ and $1/2$.
The bracket in \eqref{eq:pertphase} has $W^{1,\infty}$ norm at most $C_1 t/R$. Interpolation and duality give the same multiplier bound at both half orders. Integration costs $O(1/(bR))$. This is absorbable in the dual bound with one $R$ for all $b\ge b_{\min}>0$, since $\sqrt{1+b}/b$ is bounded there.
\end{proof}

\begin{prop}[A real right inverse]\label{realinverse}
\resultnav{Proposition \thethm. A real right inverse}
For $R$ as in Lemma~\ref{phaseadjoint}, let $\wt B^\dagger$ be the adjoint for the real $H^{-1/2}$ inner product. Then $\wt B$ has a bounded real linear right inverse
\begin{equation}\label{eq:phaseJ}
 J=\wt B^\dagger(\wt B\wt B^\dagger)^{-1}
                    \quad\text{on real }H^{-1/2}.
\end{equation}
For fixed $b$ this choice is bounded on every $H^{n-1/2}$, $n\ge0$, and on $H^2$. If $k$ is a nonnegative integer and $x^j f\in H^2(\R;\R)$ for $0\le j\le k$, then $x^k Jf\in H^2$.
\end{prop}
\begin{proof}
By Lemma~\ref{phaseadjoint} and the Riesz isometry the Hilbert adjoint $\wt B^\dagger$ is bounded below.
Thus $\wt B\wt B^\dagger$ is bounded below as a quadratic form and onto. This gives \eqref{eq:phaseJ}. Conjugation by translations is smooth in operator norm for fixed $b$, by differentiation of the phase and the bracket above. At each fixed order the differentiated bracket is bounded in $W^{1,\infty}$ by $C_j(t/R)(1+t)^j$. Translations are unitary, so the same smoothness holds for the adjoint and, by differentiating the inverse, for $J$. Differentiating the identity for translates of $Jf$ gives boundedness of this same selection on every $H^{n-1/2}$, $n\ge0$, and by interpolation on $H^2$.

We also need preservation of polynomial moments. Write $\mathcal C f=\bar f$ and $\mathcal A f=\wt T_b(\e^{\ii\varphi} f)$. The complexification of the real operator is
\[
 \wt B_{\C}=(\mathcal A-\mathcal C\mathcal A\mathcal C)/(2\ii).
\]
Conjugating by $\e^{\ii\sigma x}$, with its inverse on the left, translates \emph{both} unperturbed symbols $m_b(\xi)$ and $\ol{m_b(-\xi)}$ by $\xi\mapsto\xi+\sigma$. In the integral difference it inserts $\e^{\ii\sigma t}$ in both terms. Every derivative in $\sigma$ is therefore bounded locally in operator norm, also after any fixed translation derivatives. For the adjoint use the ordinary transpose on the real spaces and the two Riesz multipliers $\br{D_x}^{\pm1}$. Their shifts are smooth between the corresponding orders. Products and bounded inverses retain this property. Taking translation derivatives and interpolating as above thus gives smooth modulation conjugates of $J$ on $H^2$. Differentiating at zero shows that $x^k Jf\in H^2$ whenever $x^j f\in H^2$ for $0\le j\le k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:clock}]
\leavevmode\MakeLinkTarget*{proof.th:clock}\label{pf:th:clock}%
\resultnav{Proof of Theorem \getrefnumber{th:clock}}
Take the coefficients of Lemmas~\ref{periodiclinear} and~\ref{phaserec}. Their qualitative properties follow from Lemmas~\ref{phasecrit} and~\ref{sec:shiftphase}.
Fix a smooth nondecreasing $\chi:\R\to[0,1]$, zero up to $1$ and one from $2$ onwards. With $R$ as in Definition~\ref{phaseoperators}, choose $R_j\ge2R$ increasing to infinity and put on $\R$
\[
 \bar v(x)=v_0(x)+\sum_{j\ge1}\chi(x/R_j)x^{-j}v_j(x),
 \qquad
 F(v)=\im\wt T_d\big(\e^{\ii\pi x+p_c v(x)}\big).
\]
Each summand is extended by zero below $R_j$. On smooth bounded inputs with bounded derivatives we use the subtracted integral \eqref{eq:realoperator} with $1/x$ replaced by $Q(x/R)/R$ to evaluate $F$. Hence $F(v)=0$ is exactly \eqref{eq:real} for $x\ge R$. Take $R_j$ large enough that the $j$th summand and its first $j$ derivatives are bounded by $2^{-j}x^{-j/2}$ on their support, and the sum of the $H^2$ and $C^6$ norms is arbitrarily small. Then $\bar v$ retains the expansion by separating finitely many terms at each order, and $A-\bar v'>2$. The residual $F(\bar v)$ is Schwartz. At $+\infty$ use the recurrence with differentiated remainders. At $-\infty$ the nonperiodic input is exponentially distant in the integral. The defect is small in $H^2$ since on the periodic input the power error is $O(R^{-1/2})$ by rescaled $L^2$ bounds for $Q$ and its first two derivatives, and the cut terms are small there.

For real $z\in H^2(\R)$ the derivative is $F'(\bar v)z=\wt B(|p_c|\e^{3\bar v/2}z)$ with $b=d$ and $\varphi(x)=\pi x-\om\bar v(x)+\arg p_c$. Since $\varphi'=\om(A-\bar v')>2\om$, Proposition~\ref{realinverse} gives the right inverse $J_0 f=|p_c|^{-1}\e^{-3\bar v/2}Jf$. Its low bounds on $H^2$ are uniform by the bounded low derivatives. With $N(z)=F(\bar v+z)-F(\bar v)-F^\prime(\bar v)z$, the equation $z=-J_0(F(\bar v)+N(z))$ contracts in a small real $H^2$ ball by the algebra estimate for the quadratic remainder. For regularity, translate this fixed point equation by a real parameter. The conjugates of $J_0$ are smooth on $H^2$, the translated defect is smooth there, and the translated coefficients of the nonlinear remainder are smooth in the multiplier norm. The derivative in the unknown of the fixed point map has norm less than one. The implicit function theorem therefore makes the translates of $z$ smooth in $H^2$, giving all unweighted orders. Freeze $N(z)=H_z z$ by replacing its exponential remainder by the smooth quotient $(\e^{p_cz}-1-p_cz)/z$ inside the operator. Then $\|H_z\|_{H^2\to H^2}=O(\|z\|_{H^2})$ and its modulation conjugates are smooth. Thus $z=-(I+J_0H_z)^{-1}J_0F(\bar v)$ has every polynomial moment in $H^2$. Local interpolation with arbitrarily high bounded orders gives Schwartz decay of all fixed derivatives. 
For detail on the two decay estimates, at $+\infty$, for fixed $N$ and fixed derivative order, separate all terms with $j/2<N+1$ or $j$ less than that derivative order. On the other terms the geometric estimate gives $O(x^{-N-1})$. The corresponding $H^2$ norms can be made small even for $j=1$ because $\int_R^\infty x^{-2}\dd x=R^{-1}$. For any fixed $a,k$ the bounds $\langle x\rangle^{2a} z\in H^2$ and $z\in H^{2k+4}$ give
\[
 \|z\|_{C^k([n,n+1])}
  \le C_k\|z\|_{L^2([n-1,n+2])}^{1/2}
                \|z\|_{H^{2k+4}([n-1,n+2])}^{1/2}
  \lesssim_{k,a}\langle n\rangle^{-a}
\]
by a translated cutoff and interpolation. Thus $v=(\bar v+z)|_{[X_0,\infty)}$ for $X_0\ge R$ solves \eqref{eq:real} with all the claimed periodic coefficients.
\end{proof}

\begin{defn}[Data for the inhomogeneous matching problem]\label{Protation}
Use $\delta$ of \eqref{eq:Tx} for the solution $v$ in Theorem~\ref{th:clock}. Given smooth $J_o:[X_0,\infty)\to\R$ and $B_{\rm given}:[X_0,\infty)\to\C$, seek smooth real functions $C_o,a_{\rm dil}$ of $x$ and a real solution in \eqref{eq:midscale} whose first entry has leading term $P_j$ as $z\to-\infty$, where
\begin{equation}\label{eq:matchline}
 \begin{aligned}
 P_j(x,z)&=C_o(x)+J_o(x)z+j\re(B_o(x)\e^{\ii\omega z}),\\
 B_o(x)&=B_{\rm given}(x)+D_*\delta(x)^{p_c}a_{\rm dil}(x),\qquad D_*=p_c B_* .
 \end{aligned}
\end{equation}
The second entry has leading term $-j\partial_z P_j/a$ as in \eqref{eq:sectoroutput}. Here $D_*$ is the nonzero constant in \eqref{eq:Dstar}.
\end{defn}

\begin{prop}[Matching with a prescribed logarithm]\label{Padd}
\resultnav{Proposition \thethm. Matching with a prescribed logarithm}
Assume that the real source $G$ satisfies \eqref{eq:sectorinput} and that $\partial_x^k(J_o,B_{\rm given})=O_k(\e^{-dx})$ for every integer $k\ge0$. Here $d>0$ is the decay rate of the data and may be chosen independently of Definition~\ref{phaseconst}. For $0<d'<d$ there is $X_1\ge X_0$ such that \eqref{Plabforce} has a real solution for $x\ge X_1$ with \eqref{eq:matchline} and
\[
 \partial_x^k(C_o,J_o,B_o,\delta^{3/2}a_{\rm dil})=O_k(\e^{-d'x})
 \qquad(k=0,1,\ldots).
\]
The choice of solution and coefficients is real linear in the data and independent of the derivative order. For $0<\rho\le1$ the difference $V_j-(P_j,-j\partial_z P_j/a)$ obeys the second estimate in \eqref{eq:sectoroutput} with $d'$ in place of $d$. For $\rho\ge1$ the last estimate holds with the same replacement. The contribution with zero forcing constructed to adjust $B_o$ admits every exponent $\eta'<1/2$ with $\eta'>0$ at the vertex.
\end{prop}
\begin{proof}
Take a smooth $\chi:\R\to[0,1]$ equal to one for $z\le-1$ and zero for $z\ge0$. First use the pair $J_o(x)\chi(z)(z,-j/a)$ on each ray. The linear potential has zero leading even normal derivative by the double zero at the origin. Hence the new forcing is $O(\sqrt\rho(1+|z|))$ at the tip and $O(\rho^{-3/2})$ at infinity, with the additional factor $\e^{-dx}$ for every fixed $x$ derivative. Apply Theorem~\ref{Zwindows} to the residual and take the real part. Let $B_{\rm part}(x)\in\C$ be the resulting coefficient in $j\re(B_{\rm part}\e^{\ii\omega z})$.

For $0<d'<d$ set $H(x)=\e^{d'x}(B_{\rm given}-B_{\rm part})/(C_\beta B_\#)$. Then $\partial_x^k H=O_k(\e^{-(d-d')x})$ for every $k\ge0$. The missing coefficient has the form
\begin{equation}\label{eq:addphase}
\begin{gathered}
 B_o-B_{\rm part}=\e^{-d'x}C_\beta B_\#(H+\e^{\ii\varphi}w),\\
 \varphi=\omega T+\arg(D_*/(C_\beta B_\#)),\qquad
 w=\e^{d'x}|D_*/(C_\beta B_\#)|\delta^{3/2} a_{\rm dil}.
\end{gathered}
\end{equation}
The remaining unknown $w$ is real. In \eqref{eq:Zcoefs} this corresponds to adding $h^{3-\ii\beta}(B_o-B_{\rm part})$ to $\mathcal B_0$. By Proposition~\ref{Zhalf} the requirement is
\begin{equation}\label{Padditive}
 \im\wt T_{d'}(H+\e^{\ii\varphi}w)=0,
\end{equation}
where on the late interval $\wt T_{d'}$ of Definition~\ref{phaseoperators} is given by \eqref{eq:realoperator} with $b_*$ replaced everywhere by $d'$. Extend $H$ smoothly in all Sobolev orders to the line using the exponential slack. For example, take the extension in Lemma~\ref{Zextension} on $H$ itself, with a cutoff one near the initial endpoint and zero a unit earlier. All derivatives on this unit are bounded by the summable moment estimates there. This is a linear choice independent of the order. Extend $\varphi$ with $\varphi'\ge c>0$ using its periodic modulation at the left and a unit transition late enough for the difference and its derivative to be small.
Apply Proposition~\ref{realinverse} at $b=d'$ with the same extension of $1/x$. The right side $-\im\wt T_b H$ belongs to every fixed Sobolev order by the exponential slack and the translated operator bounds there. The single choice $w=-J\im\wt T_b H$ is smooth and solves \eqref{Padditive} on the late interval. For a family of $b$ bounded away from zero, the same start works for absorption, although constants in high-order bounds may depend on $b$.

Apply Proposition~\ref{Zhalf} to the real function $M_0(\tau)=h^3\e^{-b x}\wt T_b(H+\e^{\ii\varphi}w)(x)$ with $x=1/\tau$. Its solution with zero forcing completes \eqref{eq:matchline}. The four quantities in the statement, including $\delta^{3/2}a_{\rm dil}$, are $O(\e^{-b x})$. The remainder for this solution with zero forcing allows any tip exponent below $1/2$ by Proposition~\ref{Zhalf}. At infinity it obeys the last estimate in \eqref{eq:sectoroutput} with $b$ in place of $d$. The result holds with every fixed number of derivatives at a cost of finitely many more. When the particular solution obeys two estimates, only the better coefficient bound is needed here. There is no uniform bound on the derivative cost as the order grows.
\end{proof}
\section{The main theorem and approximation to arbitrary order}\label{ch:affine}
\subsection{The quantitative result and the boundary equations}\label{fullstatement}
\begin{defn}[First-order coefficients]\label{coefphys}
Fix $v$ from Theorem~\ref{th:clock} and $\varepsilon_0$ from \eqref{eq:epsrep}. Use $C,D$ from \eqref{eq:CDtime} for the real function $M_0$ in \eqref{history}. For the scales $L,S,m$ in \eqref{scales} with $g=\tau_0=1$ define three real functions of $x\ge X_0$ by
\begin{equation}\label{eq:motion}
 c_0=C/L^{3/2},\qquad T_v=C'/(LS),\qquad T_h=-D/(aLS) .
\end{equation}
Here $C,D$ are evaluated at $\tau=1/x$ and $C'=\partial_\tau C$. Let $f_1,u_1,\nu$ be as in Proposition~\ref{sec:compat}, with $u_1,\nu$ evaluated at the point $(X,\eta_*(X))$. Define $H_1,\Psi_1:[X_0,\infty)\times\R\to\R$ by
\begin{equation}\label{corrections}
\begin{aligned}
 H_1&=m\,u_1/\nu-T_h\eta_*'-T_v,\\
 \Psi_1&=m\gamma_*f_1-T_h\gamma_*(\partial_X f_*)
                       +(T_v+H_1)\gamma_*(\partial_Y f_*).
\end{aligned}
\end{equation}
\end{defn}

\begin{lem}\label{motionid}
For the coefficients of Definition~\ref{coefphys}, one has $T_v=\tfrac32m c_0-\partial_x c_0$ and $H_1+T_v$ is odd in $X$.
\end{lem}
\begin{proof}
The first assertion follows by differentiating \eqref{eq:motion}, since $\partial_\tau=-h^{-1}\partial_x$, $\sqrt L=hS$ and $\partial_x\log L=-m$. The second follows from \eqref{corrections} and the parities of $u_1,\nu,\eta_*'$ in Proposition~\ref{sec:compat}.
\end{proof}

We return to arbitrary gravity $g$ and time unit $\tau_0$ in \eqref{scales}. The profile $(\eta_*,f_*)$ is the normalized wave of Theorem~\ref{steadyunique}. Use $a,\omega,w_0$ from \eqref{eq:omega}--\eqref{eq:exponents} and $B_*$ from \eqref{Bstarintro}.

\begin{defn}[Rescaling and identification of the two domains]\label{recoends}
For a solution $(\eta,\phi,P)$ of \eqref{euler} fix a time $t$ and a length $d=d(t)>0$. With $Z=(X,Y)=(\xi/d,y/d)$ define $\eta^{[d]}:\R\to\R$ and $V^{[d]}:d^{-1}\overline{\Omega(t)}\to\R^2$ by
\begin{equation}\label{eq:mainrescale}
 \eta^{[d]}(X)=\eta(t,dX)/d,\qquad
 V^{[d]}(Z)=\nabla\phi(t,dZ)/\sqrt{gd}.
\end{equation}
Let $H:\R\to\R$ be a continuous height. For $Y\le-|X|/\sqrt3$, $(X,Y)\ne(0,0)$, define $\mathcal I_H(X,Y)$ to equal $(X,Y)$ at $X=0$, and otherwise put
\begin{equation}\label{eq:collarid}
 \mathcal I_H(X,Y)=
 \left(X,Y+\big(H(X)+|X|/\sqrt3\big)\chi\left(\frac{Y+|X|/\sqrt3}{|X|}\right)\right).
\end{equation}
Here $\chi:\R\to[0,1]$ is smooth, equal to one near zero and zero below $-1/4$. Thus the map takes the two rays onto the graph away from $X=0$ and is the identity near the downward axis. We use it on annuli where $H=\eta^{[d]}$ is close to the sector height in \eqref{wedgephys}.
\end{defn}
\filbreak
\begin{thm}[Finite-time formation of a Stokes corner]\label{main}
\resultnav{Theorem \thethm. Finite-time formation of a Stokes corner}
Let $g,\tau_0>0$. There are $X_0\ge2$, a smooth bounded function $v:[X_0,\infty)\to\R$ as in Theorem~\ref{th:clock} and a solution of \eqref{euler} on $[t_0,0)$, $t_0=-\tau_0/X_0$, with the following properties. The height $\eta:[t_0,0)\times\R\to\R$ and the real potential and pressure $\phi,P$ on $\{(t,\xi,y):t_0\le t<0,\ y\le\eta(t,\xi)\}$ are smooth up to the free boundary. The derivative $\eta_\xi$ is uniformly bounded and $-\partial_n P\ge c g$ on $\Gamma(t)$ for a fixed $c>0$, with $n$ the outward unit normal.

Take $\varepsilon_0$ from \eqref{eq:epsrep} and $A=\pi/\omega$. In the notation of \eqref{scales},
\[
 \tau=-t,\quad x=\tau_0/\tau,\quad h=\tau/x,\quad
 \delta=\varepsilon_0\e^{-Ax+v(x)},\quad S=\sqrt\delta,\quad L=gh^2\delta .
\]
Use $m=A-v'(x)+4/x$ and the functions of $x$ in Definition~\ref{coefphys}. Time limits are taken as $t\uparrow0$.
\normalfont
\begin{enumerate}[label=\textup{(\roman*)}]
\item The function $v$ has an asymptotic expansion $v(x)\sim\sum_{n\ge0}x^{-n}v_n(x)$ with smooth one-periodic coefficients $v_n:\R\to\R$. The leading coefficient $v_0$ is real analytic and nonconstant, and $\int_0^1v_1(s)\e^{-2\pi\ii s}\dd s\ne0$. In particular
\begin{equation}\label{eq:vlaw}
 v(x)=v_0(x)+x^{-1}v_1(x)+O(x^{-2}).
\end{equation}
Truncation after $n=N$ has error $O(x^{-N-1})$ after any fixed number of $x$ derivatives. Eventually $m>2$, $L$ decreases strictly and $L/(g\tau^2)=\delta/x^2\to0$.
\item For $X=\xi/L$, $|X|\le M$ and every fixed $M>0$, the surface and potential trace satisfy
\begin{align}
 \eta(t,\xi)&=L\eta_*(X)+LS H_1(x,X)+O_M(L\delta^{11/20}),\label{heightmain}\\
 \phi(t,\xi,\eta(t,\xi))&=-\sqrt g\,L^{3/2}
 \left[\gamma_*f_*(X)+c_0(x)+S\Psi_1(x,X)+O_M(\delta^{11/20})\right].
 \label{potentialmain}
\end{align}
After division by the dimensional prefactors these errors have the same order under every fixed $\partial_x^i\partial_X^j$, differentiating at fixed $X$ for $\partial_x$. On the whole line,
\begin{equation}\label{globalmain}
 \sup_X (1+|X|)^j
 \left|\partial_x^i\partial_X^j\left(\eta(t,LX)/L-\eta_*(X)\right)\right|
 \le C_{ij}S\quad (i,j\ge0).
\end{equation}
For each $E\Subset\Omega_*$ the interior expansion is
\begin{align}
 \frac{-\phi(t,LX,LY)}{\sqrt g\,L^{3/2}}
 &= f_*(X,Y)+c_0(x)+S\big(m f_1-T_h\partial_X f_*+T_v\partial_Y f_*\big)(X,Y)
 \nonumber\\[-2pt]&\hspace{12mm}
 +O_E(\delta^{11/20}).
 \label{intpotential}
\end{align}
The bound holds after each fixed $\partial_x^i\partial_X^j\partial_Y^k$, with the other scaled variables held fixed. In particular $\nabla\phi(t,LX,LY)/\sqrt{gL}\to-\nabla f_*(X,Y)$ in every fixed spatial $C^j(E)$ norm.
\item For $\kappa=\eta_{\xi\xi}/(1+\eta_\xi^2)^{3/2}$ and $K_{\max}=\sup_\xi|\kappa(t,\xi)|$ one has
\begin{equation}\label{eq:curvlaw}
 \sup_X(1+|X|)^2|L\kappa(t,LX)-\kappa_*(X)|\le C S,\qquad
 L K_{\max}=1+O(\delta^{11/20}).
\end{equation}
In particular $K_{\max}$ is finite on every slice and tends strictly increasingly to infinity for $t$ sufficiently close to zero. The height maximum and the absolute curvature maximum are each unique and each lies within $O(LS)$ of $\xi=0$. For some $c_1>0$ independent of $t$ and of the continuous function $G:\R\to\R$ affine on either side of one point,
\begin{equation}\label{eq:tworays}
 \sup_{|\xi|\le L/5}|\eta(t,\xi)-G(\xi)|\ge c_1 L.
\end{equation}
\item The temporal and spatial oscillations satisfy
\begin{align}
 gh^2\varepsilon_0\e^{-Ax}K_{\max}(t)&=\e^{-v_0(x)}+o(1),\label{timelaw}\\
 \frac{\eta(t,\xi)+|\xi|/\sqrt3}{L}
 &=B r^{-1/2}\cos(\omega\log r+\alpha_0)+O(r^{-2}+S),
 \qquad r=\frac{|\xi|}{aL}.\label{spacelaw}
\end{align}
Here $B=|w_0B_*|/a^2>0$ and $\alpha_0=\arg(-w_0B_*)$ modulo $2\pi$. The first error tends to zero with every fixed $x$ derivative. For each fixed $b\in\R$ with $v_0'(b)\ne0$ there is an $n_0(b)$ such that for every integer $n\ge n_0(b)$ the left side of \eqref{timelaw} has exactly one local maximum and one local minimum in the interior of $[n+b,n+1+b]$. Thus the monotone quantity $K_{\max}$ has periodic modulation after removal of its growth factor. The second bound is uniform for $r\ge 2$ with every fixed number of $r\partial_r$ derivatives on either side. In particular the error is $o(r^{-1/2})$ when $r\to\infty$ and $\delta r\to0$. For fixed sufficiently large $r_1$ and sufficiently small $d_1>0$, there are $x+O(1)$ intersections with $\eta_{\rm w}$ on each side in $r_1\le r\le d_1/\delta$.
\item At each fixed time the two ends satisfy
\begin{equation}\label{eq:mainends}
 \eta-\eta_{\rm w}=O_t(|\xi|^{-3/4}),\quad
 \phi(t,\xi,\eta(t,\xi))-\phi_{\rm w}(\xi,\eta_{\rm w}(\xi))
   =O_t(|\xi|^{-1/4})
\end{equation}
as $|\xi|\to\infty$. The same bounds hold after applying $(\xi\partial_\xi)^k$ to the differences for any integer $k\ge0$. On the sector outside a sufficiently large disk, the function $\phi(t,\cdot)\circ\mathcal I_{\eta(t,\cdot)}-\phi_{\rm w}$ has finite Dirichlet integral. The surface and velocity converge on annuli to those of \eqref{wedgephys} for every length $d=d(t)>0$ with $L/d\to0$, including a fixed positive length and $d=g\tau^2$.
For every $0<c<C<\infty$ and integer $j\ge0$, $\eta^{[d]}$ converges in $C^j(c\le|X|\le C)$ to $-|X|/\sqrt3$. On $c\le|Z|\le C$ in the closed sector $V^{[d]}$ converges in $C^j$ to $\nabla\phi_{\rm w}(Z)/\sqrt g$ after composition with $\mathcal I_{\eta^{[d]}}$ in \eqref{eq:collarid}. Moreover $\|\eta^{[d]}-\eta_{\rm w}\|_\infty=O(L/d)$ across the whole line and $dK_{\max}\to\infty$.
\end{enumerate}
\end{thm}

The assertions concern a single interval ending at zero. The curvature divergence rules out smooth continuation through zero. We make no assertion about stability or weak continuation. The Dirichlet bound in part~\textup{(v)} concerns a difference of potentials. The background velocity grows like the square root of radius, so the flow has infinite total kinetic energy. The \hyperref[pf:main]{proof} of Theorem~\ref{main} at the end of \S\ref{reconstruct} uses the approximation proved here, the linear inverse of Theorem~\ref{inversetheorem} and the nonlinear existence result of Theorem~\ref{newtontheorem}.
\begin{proof}[Deduction of Theorem~\ref{overview}]
\leavevmode\MakeLinkTarget*{proof.overview}\label{pf:overview}%
\resultnav{Deduction of Theorem \getrefnumber{overview}}
Since $h=|t|^2/\tau_0$, \eqref{scales} and Theorem~\ref{main}\textup{(i)} give \eqref{eq:introrate} with
\[
 c=A\tau_0,\qquad F(z)=\frac{g\varepsilon_0}{\tau_0^2}\exp(v_0(\tau_0 z))
 \quad(z\in\R).
\]
The maximum of $\eta_*$ is at zero, so \eqref{globalmain}, \eqref{eq:steadyphys} and \eqref{eq:steadyorientation} give
\[
 L^{-1}\sup_{\xi\in\R}\eta(t,\xi)=\eta_*(0)+O(S)
 \longrightarrow -\tfrac12|\nabla f_*(0,\eta_*(0))|^2<0 .
\]
Thus \eqref{eq:strictmax} holds after increasing $t_0$ if necessary, including $t=0$ by \eqref{wedgephys}.
Parts~\textup{(ii)} and~\textup{(iii)} give \eqref{eq:introheight}, \eqref{eq:introcrest}, the velocity limit at scale $L$ and the claims about $K_{\max}$.
In part~\textup{(iv)} the $x+O(1)$ intersections on each side satisfy $0<|\xi|\le a d_1 g h^2\to0$ as $x\to\infty$.
Part~\textup{(v)} gives \eqref{eq:introends}, \eqref{eq:introwedge} and both unscaled limits ($d=1$), since $\mathcal I_{\eta(t,\cdot)}\to\Id$ smoothly on interior compact sets.
\end{proof}

\begin{defn}[Dimensionless variables]\label{Pchart}
Take $g=\tau_0=1$ until the return to physical units. For the scales \eqref{scales} with $T=-\log\delta$ fix $x_b$ in the interval of Theorem~\ref{th:clock}. Define the increasing time coordinate $\sigma:[x_b,\infty)\to[1,\infty)$ by $\sigma(x)=1+\int_{x_b}^x S(s)^{-1}\dd s$. Thus with $'=\partial_x$,
\begin{equation}\label{eq:clockunits}
 \frac{\dd\sigma}{\dd t}=L^{-1/2},\qquad \sig=S\dx,\qquad
 m=T'+4/x,\quad \mu=mS,\qquad \partial_\sigma\log L=-\mu .
\end{equation}
Take $x\ge X_0\ge x_b$, $Z=(X,Y)=(\xi/L,y/L)$ and $\etaG(x,X)=\eta(t,LX)/L$. Put $\Omega_x=\{(X,Y):Y<\etaG(x,X)\}$. For $Z\in\overline{\Omega_x}$ write $\phi(t,LX,LY)=-L^{3/2}f(x,Z)$. The derivative $\partial_x$ holds the indicated spatial labels fixed. For a field $w$ on $\overline{\Omega_x}$ put $w|_{\etaG}(x,X)=w(x,X,\etaG(x,X))$. Define $P_{\rm fl}$ on $\overline{\Omega_x}$ and the functions $V,B,K$ on the graph by
\begin{align}
 P_{\rm fl}&= f_\sigma+\mu(Z\cdot\nabla-3/2)f
                   -|\nabla f|^2/2-Y,\label{Pbern}\\
 K&=\etaG{}_\sigma+B-(V-\mu X)\ddx\etaG-\mu\etaG,\quad
 (V,B)=(f_X,f_Y)|_{\etaG} .\label{eq:kinematic}
\end{align}
Here the time derivative of $f$ precedes restriction. $K$ uses vertical graph height. Physical pressure is $gL P_{\rm fl}$ after restoring units.
\end{defn}

\begin{defn}[The common graph parameter]\label{graphlabel}
Use the fixed diffeomorphism $X:\R\to\R$, $X(\ell)=\re Z(p(\ell))$, with $Z$ here the inverse complex potential of the normalized wave and $p(\ell)$ given by \eqref{eq:ell}. On every graph the point with label $\ell$ has horizontal coordinate $X(\ell)$. For boundary functions we compose with $X$ when using $\ell$. Set
\begin{equation}\label{eq:chart}
 D=\partial_\ell,\quad M=p_\ell,\quad b=M/q^2,\quad
 a_*=M A_n/q^3,\quad \nu=X_\ell/b,\quad h_{\rm b}=X/X_\ell .
\end{equation}
Here $M=M_0$ from \eqref{eq:ell}, $A_n$ is given by \eqref{eq:pressure}, and $A_n,q$ are evaluated at $p(\ell)$. For a vertical displacement $H(x,X)$ set $u(x,\ell)=\nu(\ell)H(x,X(\ell))$. We write $N=M|D_p|$ for the stationary operator of \eqref{eq:ell}.
\end{defn}

\begin{lem}\label{chartbounds}
In Definitions~\ref{Pchart} and~\ref{graphlabel}, $\sigma\asymp S^{-1}$ at late times and $\nu=q\cos\Theta$, so $u$ is $q$ times the normal component of the displacement. With $r$ the radius on the stationary boundary,
\begin{equation}\label{eq:chartend}
 b,\nu\asymp\sqrt r,\qquad X_\ell\asymp r,\qquad a_*\ge c>0 .
\end{equation}
On the ends, $X\sim j a\e^s$, $h_{\rm b}\sim j$, $b\sim\e^{s/2}$ and $a_*\sim a$, as $s\to\infty$ in \eqref{eq:logend}. Each relative error and every $\partial_s^k$ derivative of it are $O_k(\e^{-3s/2})$.
\end{lem}
\begin{proof}
Theorem~\ref{th:clock} gives $T'>2$ at late times and $S\asymp\e^{-Ax/2}$. Integrating $\partial_x\sigma=S^{-1}$ proves the first estimate. Since $X_p=\cos\Theta/q$, \eqref{eq:chart} gives $\nu=q\cos\Theta$. The remaining assertions follow from \eqref{eq:Z}, \eqref{eq:q} and \eqref{eq:coeff}, with $s,j$ as in Definition~\ref{sec:dil}. In particular each $X$ derivative costs $r^{-1}$ relative to $D$ on the ends.
\end{proof}

\begin{defn}[Affine variables and residual]\label{Prows}
Fix a smooth graph $\eta_a:[X_0,\infty)\times\R\to\R$ and, for each $x$, a smooth real potential $f_a(x,\cdot)$ harmonic below it and smooth up to it. Put $\psi_a=f_a|_{\eta_a}$ and $B_a=(\partial_Y f_a)|_{\eta_a}$. For a pair of smooth real functions $F_a,u$ of $(x,\ell)$ let
\begin{equation}\label{eq:affine}
 U=(F_a,u),\qquad H=u/\nu,\qquad
 \etaG=\eta_a+H,\quad \psi=f|_{\etaG}=\psi_a+F_a+B_aH .
\end{equation}
Take $f(x,\cdot)$ harmonic in $\Omega_x$ with trace $\psi$. For now the choice of extension is part of the data. We specify the condition at infinity in \S\ref{ch:harmonic}. The residual $\Phi_a(U)$ is the pair of boundary functions
\begin{equation}\label{Psource}
 \Phi_a(U)=\big(P_{\rm fl}|_{\etaG}+(B-B_a)K,\ \nu K\big).
\end{equation}
\end{defn}

\begin{lem}[Cancellation of time derivatives]\label{affinerows}
The first component of \eqref{Psource} satisfies
\begin{align}
 P_{\rm fl}|_{\etaG}+(B-B_a)K
   &=\psi_\sigma-B_a\etaG{}_\sigma+
        \mu\big[X\psi_X-\tfrac32\psi+B_a(\etaG-X\etaG{}_X)\big]\nonumber\\
   &\quad-\tfrac12(V^2+B^2)-\etaG+(B-B_a)(B-V\etaG{}_X).
   \label{Pspaceonly}
\end{align}
In either component all terms containing $\partial_x$ or $\mu$ are affine in the graph and trace.
\end{lem}
\begin{proof}
Substitution of $\psi_\sigma=f_\sigma|_{\etaG}+B\etaG{}_\sigma$ and $\psi_X=V+B\etaG{}_X$ into \eqref{Pbern} and \eqref{eq:kinematic} gives \eqref{Pspaceonly}. In the second component the assertion follows from $\nu$ being fixed.
\end{proof}

For the Eulerian variation of a potential evaluated on a perturbed surface compare Lannes \cite[Theorem 3.20, Remark 3.21]{Lan}, Berti, Franzoi and Maspero \cite[(7.10)]{BF} and the reduction in Li and Yang \cite[(2.1a) and the discussion that follows]{LY}. For the identity metric, $Z,v$ of Lannes are $B,V$ here. His depth and Sobolev hypotheses are different, so we derive the differential in these coordinates and justify the variations by energy estimates for differences. The subtraction of the vertical velocity times the height variation is the water-wave instance of Alinhac's change of unknown, as described in \cite[\S7.2, after (7.26)]{BF}. Here the background may have $K\ne0$, so we must also change the first equation.
\begin{prop}[The differential at a general graph]\label{affinediff}
\resultnav{Proposition \thethm. The differential at a general graph}
At fixed background $(\eta_a,f_a)$ let $U_\varepsilon$ be a differentiable family in \eqref{eq:affine} through $U$ with differentiable smooth harmonic extensions $f_\varepsilon$. Write $(F_a',u')=\partial_\varepsilon U_\varepsilon|_0$, $H'=u'/\nu$ and $F=F_a'+(B_a-B)H'$. A dot denotes $\partial_\varepsilon|_0$, taken at fixed $(x,Z)$ for $f$ and fixed $(x,\ell)$ for traces. For the graph $\eta=\etaG$ define the normal derivative with graph density by
\begin{equation}\label{eq:graphnormal}
 G_\eta w=(\partial_Y w^{\rm harm}-\eta_X\partial_X w^{\rm harm})|_\eta
    =\sqrt{1+\eta_X^2}\,\partial_n w^{\rm harm} .
\end{equation}
Here $w^{\rm harm}$ is the harmonic extension of $w$ in the chosen class. We require $\dot f$ to belong to that class. Put
\begin{equation}\label{eq:changefields}
 N_x=X_\ell G_\eta,\qquad A_v=-\partial_Y P_{\rm fl}|_{\etaG},\qquad
 c_a=(B-B_a)/\nu .
\end{equation}
Then $F=\dot f|_{\etaG}$. For a prescribed pair $g=(g_1,g_2)^\top$ of real functions of $(x,\ell)$ define $g^\natural$ by the same matrix that changes the unknown,
\begin{equation}\label{eq:triangular}
 \binom F{u'}=\begin{pmatrix}1&-c_a\\0&1\end{pmatrix}
       \binom{F_a'}{u'},\qquad
 g^\natural=\begin{pmatrix}1&-c_a\\0&1\end{pmatrix}g,
\end{equation}
Then $\DF_a(U)(F_a',u')=g$ if and only if $-b g^\natural$ equals the pair
\begin{align}
 \big(cD-Sb\dx+\tfrac32\mu b\big)F+a_0 u',\qquad
 D(c u')-Sb\dx u'+2\mu b u'-N_x F,\label{Plinear}\\
 c=V/\nu-\mu b h_{\rm b},\qquad a_0=b(A_v-K f_{YY}|_{\etaG})/\nu .\nonumber
\end{align}
\end{prop}
\begin{proof}
The derivative of $\psi=f|_{\etaG}$ at the moving surface is $\dot f|_{\etaG}+BH'$. Differentiating \eqref{eq:affine} therefore gives $F=\dot f|_{\etaG}$. Writing $\dot P$ for the variation of the pressure trace $P_{\rm fl}|_{\etaG}$, the boundary variations satisfy
\begin{align}
 \dot P&= F_\sigma-(V-\mu X)F_X-\tfrac32\mu F
           -A_v H'-K(\dot f)_Y ,\label{eq:pressdiff}\\
 \dot K&= H'_\sigma-\ddx((V-\mu X)H')-2\mu H'+G_\eta F .\label{eq:kindiff}
\end{align}
For the first identity write $W=\dot f$ at a fixed spatial point, so $W|_{\etaG}=F$. At the boundary the terms containing the derivatives of $W$ are
\[
 \begin{split}
 W_\sigma+(\mu X-V)W_X+(\mu\etaG-B)W_Y
 &=F_\sigma+(\mu X-V)F_X\\
 &\quad+\{\mu\etaG-B-\etaG{}_\sigma-(\mu X-V)\etaG{}_X\}W_Y.
 \end{split}
\]
The braces equal $-K$. Differentiation of the evaluation point contributes $-A_vH'$. For the second identity, the coefficient of $H'$ in the variation of $B-V\etaG{}_X$ is $f_{YY}-f_{XY}\etaG{}_X=-\partial_X V$. Together with $-VH'_X$ this is $-\partial_X(VH')$. The dilation terms satisfy $\mu XH'_X-\mu H'=\partial_X(\mu XH')-2\mu H'$.
Equivalently $\dot V=(\dot f)_X+f_{XY}H'$ and
$\dot B=(\dot f)_Y+f_{YY}H'$, where harmonicity gives $f_{YY}=-f_{XX}$.
Thus $g_1=\dot P+(B-B_a)\dot K+K((\dot f)_Y+f_{YY}H')$ and $g_2=\nu\dot K$. Subtraction gives
\[
 g_1-(B-B_a)g_2/\nu=F_\sigma-(V-\mu X)F_X
       -\tfrac32\mu F-(A_v-K f_{YY})H' .
\]
Use $X_\ell=b\nu$ and $(V-\mu X)/\nu=c$ to obtain \eqref{Plinear} in both rows. Thus the large common factor $b$ is outside the source norm, and the unbounded factor $\nu$ is inside it. At the reference graph the trace and input changes are the identity.
Thus for prescribed $g$ one first applies the source change, solves \eqref{Plinear} with right side $-b g^\natural$, and recovers $F_a'=F+c_a u'$. At a point different from the reference these two operations use the current graph and the same fixed $B_a$. Their differentiated bounds are needed when converting the inverse estimates.
\end{proof}
\subsection{Harmonic extension on varying domains}\label{ch:harmonic}
We first estimate the normal derivative as a function of its two boundary arguments. We then estimate the first and second variations of the harmonic field. The former calculation uses only the graph, so the construction of the approximate potential in \S\ref{ch:trial} can use its conclusions.

\begin{defn}[The singular part of the normal derivative]\label{kerneldata}
In this subsection $\eta=\etaG$ is the rescaled height of \eqref{eq:kinematic}. On $\partial\Omega_x$ use the coordinate $\ell$ from Definition~\ref{graphlabel}. For $f\in C_c^\infty(\R)$ let $G_\eta f$ be given by \eqref{eq:graphnormal} using the harmonic extension of finite Dirichlet integral with boundary value $f(\ell)$ at $(X(\ell),\eta(x,X(\ell)))$. Define the operator $N_x$ and the distribution kernel $N_{\rm loc}$ by
\begin{equation}\label{eq:Kloc}
 N_x=X_\ell G_\eta,\qquad
 N_{\rm loc}=\chi(\ell-\ell')\left(-\frac1\pi\pf\frac1{(\ell-\ell')^2}\right).
\end{equation}
Here $\chi\in C_c^\infty(\R)$ is fixed, even and equal to one near zero. The finite part is the distribution $-\partial_z\operatorname{pv}(1/z)$ at $z=\ell-\ell'$. For $\psi\in C_c^\infty(\R)$ its action before multiplication by $-1/\pi$ is
\[
 \lim_{\epsilon\downarrow0}\bigg(
 \int_{|z|>\epsilon}\frac{\psi(z)}{z^2}\dd z-\frac{2\psi(0)}{\epsilon}
 \bigg).
\]
Regard $N_{\rm loc}$ also as the operator with this kernel in $\dd\ell'$. Write $\Kk_x(\ell,\ell')$ for the distribution kernel of $N_x-N_{\rm loc}$ and $\Kk_*$ for its counterpart at $\eta_*$. Fix $C_{\rm w}\ge1$. For $n,m\in\mathbb Z$ restrict $\ell,\ell'$ to $|\ell-n|\le C_{\rm w}$ and $|\ell'-m|\le C_{\rm w}$, respectively, and put
\begin{equation}\label{eq:Kwindows}
 \Delta=\big||n|-|m|\big|,\qquad d=\min(|n|,|m|),\qquad \kk=3/2 .
\end{equation}
\end{defn}

\begin{defn}[Reference graph and field]\label{Kinputs}
For $x\ge X_0$ let $\eta_a(x,X)$ be the smooth real background of \eqref{eq:affine}. We write $R=1+|Z|$ for a spatial point $Z=(X,Y)$. On the steady boundary $R\asymp 1+|X|\asymp\e^{|\ell|}$ by Lemma~\ref{chartbounds}. The kernel estimates require only the graph bound
\begin{equation}\label{Kheight}
 |\partial_x^i\partial_\ell^j(\eta_a(x,X(\ell))-\eta_*(X(\ell)))|\le C_{ij} S(x)
                   \qquad (i,j\ge0).
\end{equation}
For $U=(F_a,u)$ in \eqref{eq:affine} the new height is $\eta=\eta_a+u/\nu$.

For the velocity estimates let $f_a(x,\cdot)$ be smooth up to the graph and harmonic below it. To compare its gradient with $\nabla f_*$, use a fixed $c_{\rm sh}>0$ and label points below either graph $H$ by
\[
 Z_H(\ell,s)=(X(\ell),H(X(\ell))+s\br{X(\ell)}),\qquad
 -c_{\rm sh}\le s\le0,\qquad \br X=\sqrt{1+X^2}.
\]
We suppress the time in $H=\eta_a(x,\cdot)$. Require, for all integers $i,j,k\ge0$,
\begin{equation}\label{eq:gradientcollar}
 \big|\partial_x^i\partial_\ell^j\partial_s^k
       [\nabla f_a(x,Z_{\eta_a}(\ell,s))-\nabla f_*(Z_{\eta_*}(\ell,s))]\big|
         \le C_{ijk}S(x)\br{X(\ell)}^{-1/2}.
\end{equation}
In both gradients the differentiation in $Z$ precedes evaluation.
\end{defn}

\begin{defn}[Norms and size of the perturbation]\label{Kgrades}
For $P\in\R$ and an integer $j\ge0$ define the following norm of a smooth scalar function $v$ on $[X_0,\infty)\times\R$ in $(x,\ell)$. For a pair take the sum of the component norms. Fix $P_0>4$, to be chosen sufficiently large for the linear inverse, and let $U:[X_0,\infty)\times\R\to\R^2$ be a smooth pair as in \eqref{eq:affine}. For $i=0,1,\ldots$ put
\begin{equation}\label{eq:Kgrades}
 \mathfrak E^P_j(v)=\sum_{a+c\le j}\sup_{x\ge X_0}
        \|\sigma^P\sqrt b\,\partial_x^a\partial_\ell^c v\|_{L^2_\ell},
 \qquad H_i=1+\mathfrak E^{P_0}_{i+100}(U).
\end{equation}
Assume $\mathfrak E^{P_0}_j(U)<\infty$ for every $j$. Require only $\mathfrak E_{140}^{P_0}(U)$ to be sufficiently small. We choose $X_0$ using the fixed background and these low order bounds. For integers $h,j\ge0$ set
\begin{equation}\label{eq:weightT}
   T^h_j=H_i^{\max(j-h,0)/i},\qquad 0\le j\le i+h,\quad i>0 .
\end{equation}
For $i=0$ use $T^h_j=1$ through $j=h$. At a fixed $i$ we suppress its index. The superscript $h$ describes the number of derivatives controlled at low order in this accounting.
\end{defn}

\begin{lem}[Interpolation on a half-line]\label{Kinterp}
Let $h,i,j$ be integers with $h\ge0$, $i>0$, $0\le j\le i$ and $N=h+i$. For fixed $P\in\R$ and $v$ with $\mathfrak E_N^P(v)<\infty$,
\begin{equation}\label{Kinter}
       \mathfrak E_{h+j}^P(v)\lesssim_N
       \mathfrak E_h^P(v)^{1-j/i}\mathfrak E_{h+i}^P(v)^{j/i}.
\end{equation}
The factors in \eqref{eq:weightT} satisfy
\begin{equation}\label{eq:Tproduct}
 \prod_\alpha T^h_{j_\alpha}\le T^h_{\sum j_\alpha},\qquad
 T^h_{j+k}=T^{h-k}_j,\quad 0\le k\le h,
\end{equation}
when the indices are in range. Each $\partial_x^a\partial_\ell^c U$ of total order $j=a+c\le i+99$ is bounded pointwise by
\begin{equation}\label{eq:pointU}
        C_i\,\sigma^{-P_0}R^{-1/4} T^{99}_j .
\end{equation}
\end{lem}
\begin{proof}
Put $w=\sigma^P\sqrt b\,v$. Since $\partial_x^k\log\sigma$ and $\partial_\ell^k\log b$ are bounded for every $k\ge1$, the unweighted mixed $L^\infty_x L^2_\ell$ derivative norm of $w$ through order $N$ is equivalent to $\mathfrak E_N^P(v)$. At fixed $\ell$ extend $w$ across $X_0$ through order $N\ge1$ by
\[
  \widetilde w(X_0-t)=\sum_{j=1}^N (-1)^{j-1}j\binom{N+1}{j+1}w(X_0+jt),
             \qquad t>0 .
\]
The coefficients evaluate polynomials at one from the nodes $-1,\ldots,-N$, by the Lagrange formula. The first $N$ traces through order $N-1$ match, hence there is no measure in the $N$th derivative. The extension is bounded at all integer levels through $N$ with constants depending on $N$. It is used here solely to prove an inequality.

On the full plane in $(x,\ell)$ choose a smooth frequency cutoff at scale $L\ge1$. For a low order $h$, $0<j<i$ and $N=h+i$, low frequencies in the $(h+j)$th derivative cost $C L^j\mathfrak E_h^P(v)$ by the convolution $L^1$ bound. On a dyadic annulus of radius $M\ge L$ split into two pieces on which the larger coordinate frequency is bounded below by $cM$. Transfer $N$ derivatives to this coordinate of the input. The remaining scaled multiplier has kernel $L^1$ norm at most $C_N M^{j-i}$ by smoothness and rescaling. This is bounded on the mixed norm by translation and the integral triangle inequality. Sum geometrically and balance the two estimates to get
\eqref{Kinter}.
The zero case and endpoints are immediate. For pointwise control take an additional spatial derivative by the one-dimensional Sobolev inequality.
The first inequality of \eqref{eq:Tproduct} follows by subtracting $h$ at least once when there is any positive excess. It applies within the indicated range of the sum.
For \eqref{eq:pointU} interpolate from order $100$ to order $i+100$ and use the extra spatial derivative for embedding.
Consequently the vertical perturbation is $O(\sigma^{-P_0} R^{-3/4}T^{99}_j)$ with those derivatives. Since $\sigma^{-P_0}\lesssim S$, the height relative to steady is $O(S T^{99}_j)$.
\end{proof}

The finite extension in the proof of Lemma~\ref{Kinterp} is only used to establish \eqref{Kinter}. The iteration uses a single extension at every order.

\begin{prop}[Dependence on the two boundary points]\label{kernelprop}
\resultnav{Proposition \thethm. Dependence on the two boundary points}
For any fixed enlargement of the windows in \eqref{eq:Kwindows}, under Definitions~\ref{Kinputs} and~\ref{Kgrades}, the kernels $\Kk_x,\Kk_*$ are smooth jointly in $(x,\ell,\ell')$. Let $i,a,b,c$ be nonnegative integers and put
\[
       \DD=\partial_x^a\partial_\ell^b\difz^c,\qquad a+b+c\le i+32 .
\]
Here $\ell$ is the observation point and $\ell'$ the source label. The derivative $\partial_x$ holds both horizontal abscissae fixed. On the two windows
\begin{equation}\label{Kbounds}
 \begin{aligned}
 |\DD\Kk_x| &\le C_i H_i\,\e^{-\kk\Delta},\\
 |\DD(\Kk_x-\Kk_*)|&\le C_i H_i\, S\,\e^{-d-\kk\Delta}.
 \end{aligned}
\end{equation}
For $a>0$ in this range the second estimate also bounds $|\DD\Kk_x|$ since $\Kk_*$ is independent of $x$. The constants use prescribed functions, fixed low bounds and $i$. They are independent of later starting times and uncontrolled high norms except for the factor $H_i$ in \eqref{eq:Kgrades}.
\end{prop}
The kernel estimate uses only \eqref{Kheight} and the graph perturbation. The gradient hypothesis of Definition~\ref{Kinputs} enters later in the coefficient estimates. In \S\ref{ch:trial}, Propositions~\ref{Pbasebounds} and~\ref{Pborel} verify the two hypotheses for successive choices of $(\eta_a,f_a)$.

The \hyperref[pf:kernelprop]{proof} of Proposition~\ref{kernelprop} combines the conformal coordinate in Lemma~\ref{Kglobal} with the estimates near and away from the diagonal in Lemmas~\ref{Kdiagonal} and~\ref{Kseparated}.

\begin{defn}[Half-annuli]\label{Kshells}
Write $\mathbb H=\{w=\xi+\ii y:y<0\}$ for the potential half-plane. Here $\xi,y$ are its coordinates. Denote the inverse complex potential in \eqref{eq:physicalvelocity} for $(\eta_*,f_*)$ by $\Zs:\mathbb H\to\Omega_*$. Its boundary parameter is $\xi=p(\ell)$.
With $\kk=3/2$ define $E_j\subset\mathbb H$ by
\begin{equation}\label{eq:Eshell}
  \e^{\kk j}\le 1+|w|<\e^{\kk(j+1)},\qquad j=0,1,\ldots
\end{equation}
using a half-disc for the first one. Write
\begin{equation}\label{eq:RQ}
       R_j=\e^j,\qquad Q_j=\e^{\kk j}.
\end{equation}
An enlargement of $E_j$ is its union with a fixed number of neighboring shells. On $E_j$ spatial derivatives in $w/Q_j$ are $Q_j\nabla_w$. In a physical region where $1+|Z|\asymp R_j$, scaled spatial derivatives of order $k$ are $R_j^k\partial_Z^\beta$, $|\beta|=k$, with $R_j$ fixed.
\end{defn}

\begin{lem}\label{Ksteady}
The stationary conformal map satisfies
\begin{equation}\label{eq:steadyannulus}
\begin{aligned}
 1+|\Zs(w)|&\asymp(1+|w|)^{2/3},\\
 |\Zs'(w)|&\asymp(1+|w|)^{-1/3},\\
 |\Zs^{(j)}(w)|&\le C_j(1+|w|)^{2/3-j},\qquad j\ge1 .
\end{aligned}
\end{equation}
On $E_j$ the rescaled changes of variables between $w/Q_j$ and $\Zs(w)/R_j$ have uniformly bounded derivatives in both directions.
\end{lem}
\begin{proof}
By \eqref{eq:Z} and \eqref{eq:growthU}, at infinity the leading map is $-\ii(3\ii w/2)^{2/3}$ with differentiated relative error $O(|w|^{-1})$. The bounded part uses smoothness and nonvanishing of the derivative up to the boundary.
Thus $1+|\Zs|\asymp R_j$ on $E_j$, and an enlarged shell has area $O(Q_j^2)$ in $w$ coordinates. We enlarge by a fixed number of neighbors for local estimates. At the boundary, $\ell$ within a fixed distance of $n$ corresponds to $j=|n|+O(1)$. Both signs belong to this range.

On such shells the change of scale from $w/Q_j$ to physical variables divided by $R_j$ and its inverse have uniformly bounded derivatives. In particular a gradient in physical space costs $R_j^{-1}$ relative to a normalized derivative. A two-dimensional Dirichlet integral is unchanged by the conformal map and the uniform scalings.
\end{proof}

\begin{lem}[A common change of coordinates]\label{Kshear}
Let $\delta\eta(x,X)=\eta(x,X)-\eta_*(X)$ and $\lambda(X)=\br X$. Fix $\chi_{\rm sh}\in C_c^\infty((-c_{\rm sh},c_{\rm sh}))$ real, equal to one near zero. Define $\mathcal T_x$ on $\overline{\Omega_*}$ by
\begin{equation}\label{eq:Kshear}
 \mathcal T_x(X,Y)=
   \left(X,Y+\chi_{\rm sh}\left(\frac{Y-\eta_*(X)}{\lambda(X)}\right)
                                             \delta\eta(x,X)\right).
\end{equation}
For a sufficiently late start $\mathcal T_x$ is a diffeomorphism from $\Omega_*$ onto $\Omega_x$. With $\mathcal F_x=\mathcal T_x\circ\Zs:\mathbb H\to\Omega_x$ and $\mathsf M=D_w\mathcal F_x$ its real $2\times2$ derivative matrix, the Dirichlet form pulls back to the matrix
\begin{equation}\label{Kmetric}
     A=(\det \mathsf M)\mathsf M^{-1}\mathsf M^{-t}=I+\mathsf B,\qquad A=A^t>0,\quad\det A=1 .
\end{equation}
For a nonnegative integer $a$ and a two-dimensional multi-index $\beta$ with $k=a+|\beta|\le i+90$,
\begin{equation}\label{KB}
 \sup_{E_j}|\partial_x^a(Q_j\nabla_w)^\beta \mathsf B|
       \le C_i S R_j^{-1} T^{90}_k ,
\end{equation}
also on a fixed enlargement of $E_j$. The coordinate $\ell$ on the boundary keeps the horizontal abscissa fixed as $x$ varies.
\end{lem}
\begin{proof}
On the support of the displacement $R_j\asymp\lambda(X)$. For $a+|\beta|=k$ as in \eqref{KB}, applying $\partial_x^a(R_j\nabla_Z)^\beta$ to $(\mathcal T_x(Z)-Z)/R_j$ gives $O_i(S R_j^{-1} T^{99}_k)$. Indeed $\lambda\partial_X=(\lambda/X_\ell)\partial_\ell$ on functions of the horizontal boundary variable, and $\partial_\ell^d(\lambda/X_\ell)$ is bounded for each $d\ge0$. Normalized differentiation of the cutoff uses the fixed graph alone. The extra term $u/\nu$ is estimated in \eqref{eq:pointU}.

The vertical derivative of the second component is $1+O(S/R_j)$, hence stays positive at a late start. On each vertical line the map sends the old endpoint to the new one and is the identity sufficiently far down. This proves global invertibility directly.
The change of variables formula gives \eqref{Kmetric} and the shear preserves $X$.
Writing $\mathsf M=\mathcal T_x' \Zs'$ in real matrices, the scale of $\Zs'$ cancels in \eqref{Kmetric}. The remainder is conjugation by its orthogonal part. For a vertical shear with derivative matrix
\[
     H=\begin{pmatrix}1&0\\s&t\end{pmatrix},\qquad t>0,
\]
the middle matrix is exactly
\[
       (\det H)H^{-1}H^{-t}
               =\begin{pmatrix}t&-s\\-s&(1+s^2)/t\end{pmatrix}.
\]
Every term in its difference from $I$ has a factor $s$ or $t-1$. The inverse denominator is bounded at low order. Differentiated quotients split the total number of derivatives among these factors. Thus \eqref{eq:Tproduct} and \eqref{eq:pointU} give
\eqref{KB}.
The same bound holds on a fixed enlargement. A factor receiving $l$ derivatives uses at most $T^{99}_{l+1}=T^{98}_l$. We may replace this by $T^{90}_l$ \emph{before} multiplying the factors. The prescribed rotation has bounded normalized derivatives. No power of $Q_j$ from a change of measure enters this pointwise bound. For instance, if $e$ is a constant vector, then $\|\mathsf B e\|_{L^2(E_j)}\lesssim S R_j^{1/2}|e|$ since $Q_j/R_j=R_j^{1/2}$.
\end{proof}

The construction of the conformal coordinate must allow this growth. In the physical variation the change of graph introduces an extra factor, estimated in Lemma~\ref{Klift}, which makes the energy sum finite.

\begin{lem}[The zero-trace projection]\label{Kfree}
Let $\dot H_0^1(\mathbb H)$ be the completion of $C_c^\infty(\mathbb H;\R)$ in the norm $\|\nabla u\|_2$. For $g\in L^2(\mathbb H;\R^2)$ define $\Pp g=\nabla u$ by the unique $u\in\dot H_0^1(\mathbb H)$ satisfying
\begin{equation}\label{eq:proj}
           \int_{\mathbb H}\nabla u\cdot\nabla\phi
                  =\int_{\mathbb H} g\cdot\nabla\phi
\end{equation}
for all $\phi\in\dot H_0^1(\mathbb H)$. Then $\Pp$ is an orthogonal projection on $L^2(\mathbb H;\R^2)$ and for all $j,k\ge0$,
\begin{equation}\label{Kgreen}
      \|\mathbf1_{E_j}\Pp\mathbf1_{E_k}\|_{2\to2}
                                \le C\e^{-\kk|j-k|}.
\end{equation}
\end{lem}
\begin{proof}
This is the orthogonal projection onto the closure of gradients of smooth compactly supported interior tests. On bounded half-discs Poincaré with zero flat trace produces a unique potential in $H^1_{\rm loc}$ up to the boundary. The norm on $L^2$ is at most one.
For $|j-k|\le 2$ use the global bound. Otherwise use the Dirichlet Green function of $-\Delta$,
\[
 G(w,v)=\frac{1}{2\pi}\log\frac{|w-\bar v|}{|w-v|}.
\]
It vanishes on the line and has the fundamental logarithmic singularity. For a smooth compact interior source, integration by parts gives $u(w)=\int\grad_v G(w,v)\cdot g(v)\dd v$. This is the energy solution by the trace, its decay at infinity and uniqueness. Approximate $L^2$ sources by interior ones.

Both mixed gradients of the two logarithms are bounded by $C\max(Q_j,Q_k)^{-2}$ on the separated product. Cauchy--Schwarz on the source and output costs $C Q_jQ_k$. This proves \eqref{Kgreen} with the stated exponent, uniformly in the angle, including two patches on opposite sides.
\end{proof}

\begin{lem}[Two norms for the inverse]\label{Kgreeninv}
For $\alpha\in(-\kk,\kk)$, $\Pp$ extends by summation over the shells to a bounded map on the space of measurable $v:\mathbb H\to\R^2$ of finite norm
\begin{equation}\label{eq:Kalpha}
 \|v\|_\alpha=\sup_j\e^{-\alpha j}\|v\|_{L^2(E_j)} .
\end{equation}
For a sufficiently late start the equation
\begin{equation}\label{Kinverse}
        (I+\Pp \mathsf B)V=\Pp g
\end{equation}
has a unique solution $V$ depending boundedly and linearly on $g$ in the space \eqref{eq:Kalpha} with $\alpha=1/2$, and also in $L^2(\mathbb H;\R^2)$. These operators agree for $g\in L^2$.
\end{lem}
\begin{proof}
By \eqref{Kgreen}, $\Pp$ is bounded on this space whenever $|\alpha|<\kk$. The majorant for its norm is
\[
                 C\sum_{d\in\mathbb Z}\e^{-\kk|d|+\alpha d}<\infty .
\]
The series defining the gradient converges on every half-disc. The potentials converge there by the flat-trace Poincaré inequality and agree on overlaps. They retain the distributional equation. On global $L^2$ this construction agrees with the energy projection.
At $\alpha=1/2$ and on $L^2$, \eqref{KB} gives $\|\Pp \mathsf B\|<1/2$ by a choice depending only on low norms. The geometric series on the two spaces agree on the intersection.
\end{proof}

\begin{lem}[Scaled derivatives and boundary values]\label{Klocal}
Let $E_j^+$ be an enlargement of $E_j$ and let $A$ be as in \eqref{Kmetric}. For $x\ge X_0$ let $u(x,\cdot)\in H^1(E_j^+;\R)$ solve $\Div(A\nabla u)=\Div g$ weakly there, with zero trace on the flat edge, where $g(x,\cdot)\in L^2(E_j^+;\R^2)$. Put $V=\nabla_w u$. For fixed $i\ge0$ suppose there are positive $L_j$, comparable on neighboring shells, such that for $a+|\beta|\le i+90$,
\[
 \|\partial_x^a V\|_{L^2(E_j^+)}\le C_i L_j T^{90}_a,\qquad
 \|\partial_x^a(Q_j\nabla_w)^\beta g\|_{L^2(E_j^+)}
       \le C_i L_j T^{90}_{a+|\beta|}.
\]
Then
\begin{equation}\label{Klocalreg}
 \|\partial_x^a(Q_j\grad_w)^\beta V\|_{L^2(E_j)}
           \le C_i L_j T^{90}_{a+|\beta|},\qquad a+|\beta|\le i+90 .
\end{equation}
For $a+|\beta|\le i+88$ one also has
\begin{equation}\label{Ksup}
 \sup_{E_j}|\partial_x^a(Q_j\grad_w)^\beta V|
       \le C_i Q_j^{-1} L_j T^{88}_{a+|\beta|},
        \qquad a+|\beta|\le i+88 .
\end{equation}
\end{lem}
\begin{proof}
Fix a time derivative and apply tangential derivatives. For $r\ge1$ tangential derivatives the principal matrix stays on the left. Testing the differentiated equation with a squared cutoff times the differentiated potential bounds its gradient by the differentiated source, the local $L^2$ norm of the differentiated potential, and products
\[
      \|D^p A\|_\infty\|D^{k-p}V\|_2,\qquad 1\le p\le k ,
\]
where $D^p$ here distributes normalized tangential and time derivatives. The potential term costs a gradient with one fewer tangential derivative. The products have the required bound by the multiplication rule \eqref{eq:Tproduct}. At a given total order begin with time derivatives alone, already controlled. No highest gradient is put in the supremum norm.

For weak fields this estimate follows first with tangential difference quotients. The test is admissible since the trace vanishes and one works on a slightly larger patch. Moving a difference onto a coefficient costs its derivative supremum by integration on the segment. Weak compactness identifies the derivative.
Use indices $1,2$ for the horizontal and vertical derivatives on a flat patch. The differentiated equation can be read from
\begin{equation}\label{Knormalid}
 A_{22}\partial_{22}u
  =\Div g-(\partial_i A_{ij})\partial_j u
       - A_{11}\partial_{11}u-2A_{12}\partial_{12}u .
\end{equation}
Here repeated indices in the derivative of $A$ are summed. All derivatives are in the same scale. Apply the remaining spatial derivatives and $x$ derivatives with $A_{22}$ undifferentiated on the left. Terms with differentiated matrix have a lower total gradient order. At the same total order all remaining derivatives on the right involve fewer normal differentiations of $u$. This proves \eqref{Klocalreg} by induction on total order and then normal count. Interior patches can use the same choice of axes. At fixed order a finite number of enlarged patches suffices.

On the unit half-patch two further derivatives imply the supremum bound up to the boundary. For example extend the function to the other side by $3v(-y)-2v(-2y)$ on a smaller patch. This matches the value and first derivative. The Fourier $L^1$ estimate by Cauchy--Schwarz uses $\int_{\RR^2}(1+|\xi|^2)^{-2}\dd\xi<\infty$. Rescaling gives
\eqref{Ksup}.
The loss of two in this statement is applied once at the end. Equations \eqref{Klocalreg} and \eqref{Ksup} also apply when the time estimates and spatial data already contain products of fixed parameters, by including those in $L_j$.

In the interior of a physical shell all these statements can equivalently be made in scaled physical variables using Lemma~\ref{Ksteady} and the shear. Each derivative of the transformed coefficient uses the ordinary product rule. No estimate on the total energy of a nondecaying background enters.
\end{proof}

\begin{lem}[A harmonic coordinate]\label{Kharmonic}
For $A=I+\mathsf B$ in \eqref{Kmetric}, the equation
\begin{equation}\label{Kstream}
             (I+\Pp \mathsf B)V=-\Pp(\mathsf B e_2)
\end{equation}
has a unique solution in \eqref{eq:Kalpha} at $\alpha=1/2$. Here $e_2=(0,1)^t$. For each $x$ the solution $V:\mathbb H\to\R^2$ is $\nabla_w u$ for a real function $u$ with zero trace. In this construction write $\Theta(w)=y+u(w)$ for the new harmonic coordinate, with the dependence on $x$ suppressed. Then $\Div(A\grad_w\Theta)=0$, and on $E_j$ for $a+|\beta|\le i+88$,
\begin{equation}\label{KTheta}
  |\partial_x^a(Q_j\grad_w)^\beta V|
       \le C_i S R_j^{-1}T^{88}_{a+|\beta|}.
\end{equation}
\end{lem}
\begin{proof}
By \eqref{KB} the right-hand source before projection has $L^2(E_j)$ norm at most $C S R_j^{1/2}$. Lemma~\ref{Kgreeninv} with $\alpha=1/2$ gives a gradient with the same bound. Its potential is obtained by the half-disc limits in Lemma~\ref{Kgreeninv}. This specifies the normalization at infinity. We use no uniqueness assertion for harmonic functions of unrestricted growth.

For pure time derivatives of order $a\ge1$ the left operator stays unchanged. Its right side is
\[
 -\Pp\left((\partial_x^a \mathsf B)e_2+
       \sum_{p=1}^a\binom ap(\partial_x^p \mathsf B)\partial_x^{a-p}V\right).
\]
The first term has shell size at most $C_i S R_j^{1/2}T^{90}_a$. The others have an additional factor $S R_j^{-1}$ by the preceding orders. The series inversion is at low order throughout. For justification, take difference quotients in the space of Lemma~\ref{Kgreeninv}. One more $x$ derivative in \eqref{KB} bounds the difference of two coefficient values by a constant times the increment in $x$ in the multiplier norm and, on $e_2$, in the source norm. Thus the derivatives are continuous there at every fixed order. With $L(x)=I+\Pp \mathsf B(x)$ use
\[
 L(x+h)^{-1}-L(x)^{-1}
   =-L(x+h)^{-1}\Pp(\mathsf B(x+h)-\mathsf B(x))L(x)^{-1}.
\]
This gives the differentiated equation, also from the right at $X_0$. Its estimate uses only the derivatives displayed in the equation.

The source of the local equation for $u$ is $-\mathsf B e_2$, with all corresponding normalized derivative bounds. Apply \eqref{Ksup} with $L_j=S R_j^{1/2}$. This proves
\eqref{KTheta}.
\end{proof}

\begin{lem}[Global conformal coordinates]\label{Kglobal}
For $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ and each $x\ge X_0$ there is a unique smooth function $\Xi:\overline{\mathbb H}\to\R$ satisfying
\begin{equation}\label{eq:Kconj}
      \grad_w\Xi=JA\grad_w\Theta,\qquad \Xi(0,0)=0 .
\end{equation}
The map
\begin{equation}\label{Kmap}
      \mathcal C_x=(\Xi+\ii\Theta)\circ\mathcal F_x^{-1}
           \colon\Omega_x\longrightarrow\mathbb H
\end{equation}
is a conformal bijection.
\end{lem}
\begin{proof}
The curl is minus the divergence of $A\grad_w\Theta$, hence zero. Integration is path independent on the half-plane, with smooth limits at the boundary. Since $\mathsf M^t J \mathsf M^{-t}=JA$ by \eqref{Kmetric}, the pair $\Xi,\Theta$ after composition with $\mathcal F_x^{-1}$ satisfies the ordinary Cauchy--Riemann equations in physical coordinates. For the unperturbed graph it is the steady complex potential.

To verify global invertibility first work in $w$. Set
\[
        L_x(w)=(\Xi(w),\Theta(w)),\qquad h=L_x-I .
\]
By \eqref{KB} and \eqref{KTheta}, on the original lower half-plane the derivative matrix of $h$ has norm less than $1/2$ after increasing the fixed low threshold. The closed half-plane is convex, so this is a Lipschitz bound as well. On $y=0$ the second component of $h$ vanishes. Extend it oddly and the first component evenly across the line. Reflection preserves the Lipschitz bound on either side. A segment crossing the line gives the same bound globally.

For each point $v$ of the plane the contraction $w\mapsto v-h(w)$ gives exactly one preimage. Moreover $\partial_y\Theta>0$ in the lower half-plane, and the extension preserves the upper side. Thus $L_x$ maps the lower half-plane onto itself. On the original lower half-plane its derivative is nonsingular, also for the one-sided derivatives on the boundary. Across the line we used only Lipschitz continuity of the extension. It follows that
\eqref{Kmap} is a global conformal bijection.
\end{proof}

The functions $\Xi,\Theta$ furnish a coordinate for the given graph, independently of its physical velocity.
\begin{lem}[The induced boundary parameter]\label{Kspeed}
For $x\ge X_0$ define $z_x,\delta z,\gamma:\R\to\R$ by the boundary value of $\Xi$ in \eqref{eq:Kconj}, with primes denoting $\ell$ derivatives,
\begin{equation}\label{eq:zetaK}
       z_x(\ell)=\Xi(p(\ell),0),\qquad
       \delta z=z_x-p,\qquad \gamma=\frac{z_x'}{M}-1 .
\end{equation}
Then $z_x$ is an increasing diffeomorphism of $\R$, $z_x(0)=0$, $z_x'\ge M/2$ and, for $a+b\le i+88$ and $r(\ell)=\e^{|\ell|}$,
\begin{align}
  |\partial_x^a\partial_\ell^b\gamma(\ell)|
      &\le C_i S r(\ell)^{-1}T^{88}_{a+b},\label{Kgamma}\\
  |\partial_x^a\partial_\ell^b\delta z(\ell)|
      &\le C_i S r(\ell)^{1/2}T^{88}_{a+b} .\label{Kdeltaz}
\end{align}
\end{lem}
\begin{proof}
By \eqref{eq:Kconj},
\[
  \gamma(\ell)=(A(e_2+V))_2(p(\ell),0)-1 .
\]
On a window in shell $j$, the ratio $M/Q_j$ and its fixed $\ell$ derivatives are bounded. Hence \eqref{KB} and \eqref{KTheta} imply, with $r(\ell)=\exp|\ell|$ used only as a weight,
\eqref{Kgamma} and the lower bound on $z_x'$ for a late start. The origin is fixed by \eqref{eq:Kconj}.
For $b\ge1$ the second inequality follows by differentiating $M\gamma$. For $b=0$ integrate the first estimate from zero, bounding the resulting integral by $C\int_0^{|\ell|}\e^{t/2}\dd t$. This also works for pure $x$ derivatives since the origin is fixed.
\end{proof}

\begin{lem}[Normal derivative in the coordinate \texorpdfstring{$z_x$}{z}]\label{Kdensity}
For $f\in C_c^\infty(\R)$ in the coordinate $\ell$, put $\widetilde f=f\circ z_x^{-1}$. The unique harmonic extension of finite Dirichlet integral has flux
\begin{align}
  N_x f(\ell)&=z_x'(\ell)(|D|\widetilde f)(z_x(\ell))\notag\\
   &=\frac{z_x'(\ell)}{\pi}\,\operatorname{pv}\!
          \int \frac{f'(\ell')}{z_x(\ell)-z_x(\ell')}\dd\ell'.\label{Kflux}
\end{align}
The corresponding distribution kernel is exactly
\begin{equation}\label{Kprimitive}
       -\frac1\pi\,\partial_\ell\difz\log |z_x(\ell)-z_x(\ell')| .
\end{equation}
\end{lem}
\begin{proof}
Take compactly supported smooth boundary tests $f,g$ in the label $\ell$. By conformal invariance of the Dirichlet integral and the change of boundary coordinate, the harmonic extension with trace $f$ is the Poisson extension of $\widetilde f=f\circ z_x^{-1}$ composed with $\mathcal C_x$. It has finite gradient energy by the Fourier multiplier $\exp(y|\xi|)$ on $y<0$. A harmonic difference of zero trace and finite energy in the half-plane is zero. Indeed its odd reflection is weakly harmonic on the plane, and its two $L^2$ derivatives are harmonic, hence zero by the mean value bound. The trace removes the constant.

The outward unit normal times arclength is $(-\eta_X,1) X_\ell\dd\ell$. Pairing the normal derivative against $g$ in the energy identity therefore gives
\eqref{Kflux}.
The sign follows from the positive derivative of $\exp(y|\xi|)$ at the boundary. Equivalently differentiate the Poisson kernel $(-y)/(\pi(t^2+y^2))$ and integrate by parts in $t$. The principal value cut symmetrically in $z$ has the same limit as the symmetric one in $\ell$, since the two excluded lengths have ratio tending to one.
One can obtain it directly by pairing the locally integrable logarithm against the two differentiated tests. With $z_x=\ell$ this is the straight finite part in \eqref{eq:Kloc} before cutoff. Formula \eqref{Kprimitive} fixes its normalization and any distribution on the diagonal. The expression is symmetric in the two variables.
Adding a real constant to $z_x$ leaves the operator unchanged. Multiplication by a positive constant also cancels from the kernel. Our choice fixes a common asymptotic speed on both ends and is useful for estimating differences. All time derivatives in \eqref{Kgamma}--\eqref{Kdeltaz} refer to this choice.
\end{proof}

\begin{lem}[The diagonal]\label{Kdiagonal}
For $|\ell-\ell'|\le C_0$, with fixed $C_0$, \eqref{Kbounds} holds with $T^{86}_{a+b+c}$ in place of $H_i$ for $a+b+c\le i+86$. Where $\chi=1$ near the diagonal, with $z=z_x$,
\begin{equation}\label{Kdiagformula}
 \Kk_x=-\frac1\pi\partial_\ell\difz\log P_z,\qquad
 P_z=\int_0^1 z'(\ell'+t(\ell-\ell'))\dd t .
\end{equation}
\end{lem}
\begin{proof}
By \eqref{Kprimitive} subtracting the straight primitive gives \eqref{Kdiagformula}.
This holds as a distribution, because the two logarithms differ by the smooth function $\log P_z$ even across the diagonal. Thus there is no undetermined multiplication operator. Setting $\ell'=\ell$ after taking the two derivatives gives
\[
  \Kk_x(\ell,\ell)=-\frac{1}{6\pi}
     \left(\frac{z'''}{z'}-\frac32\Big(\frac{z''}{z'}\Big)^2\right).
\]
Indeed the two first derivatives of $P_z$ there are $z''/2$ and the mixed derivative is $z'''/6$. The expression in parentheses is the Schwarzian derivative.

Here are the uniform bounds before restriction to the diagonal. Fix $|\ell-\ell'|\le C_0$, take $Q=\exp(\kk|n|)$ constant and write $l_t=\ell'+t(\ell-\ell')$. Along the entire segment $M(l_t)\asymp Q$ and $r(l_t)\asymp\e^{d}$. For $\mathcal D$ of order $k=a+b+c$ we have exactly
\begin{equation}\label{Kboth}
 \DD\,\frac{P_z-P_p}{Q}
 =\int_0^1 t^b(1-t)^c
   \frac{\partial_x^a\partial_\ell^{b+c}(M\gamma)(l_t)}{Q}\dd t .
\end{equation}
Thus the modulus is at most $C_i S\e^{-d}T^{88}_k$ for $k\le i+88$. The steady quotient $P_p/Q$ has bounded derivatives and
\[
 Q^{-1}\big(P_p+\theta(P_z-P_p)\big)\ge c_0>0
                    \qquad(0\le\theta\le1).
\]
To take the difference of the logarithms use
\[
 \log P_z-\log P_p
     =\int_0^1\frac{(P_z-P_p)/Q}{P_p/Q+\theta(P_z-P_p)/Q}\dd\theta .
\]
Every differentiated term still has a factor from \eqref{Kboth}. The mixed derivative in \eqref{Kdiagformula} spends two more derivatives \emph{in total}. The indices on all variable factors sum to at most $k+2$, so their product costs at most $T^{88}_{k+2}=T^{86}_k$. This proves \eqref{Kbounds} here with $T^{86}_k$ in place of $H_i$, since $\Delta$ is bounded. For the absolute estimate use also $\log(P_p/Q)$. Where $\chi\ne1$ on this band the fixed correction is $-(1-\chi)/(\pi(\ell-\ell')^2)$, smooth and independent of time.
\end{proof}

\begin{lem}[Separated arguments]\label{Kseparated}
For fixed $c_0>0$ and $|\ell-\ell'|\ge c_0$ the estimates \eqref{Kbounds} hold with $T^{86}_{a+b+c}$ in place of $H_i$ for $a+b+c\le i+86$, including points on opposite arms.
\end{lem}
\begin{proof}
Write $z=z_x$. By \eqref{Kprimitive},
for $|\ell-\ell'|\ge c_0$ the kernel before cutoff subtraction is
\begin{equation}\label{Kfar}
       -\frac{z'(\ell)z'(\ell')}{\pi(z(\ell)-z(\ell'))^2}.
\end{equation}
Set $R_+=\max(r(\ell),r(\ell'))$, $R_-=\min(r(\ell),r(\ell'))$, $Q_\pm=R_\pm^\kk$. Then
\[
 |z(\ell)-z(\ell')|\asymp |p(\ell)-p(\ell')|\asymp Q_+ .
\]
For the lower bound integrate $z'\ge M/2$ over a subinterval of length $\min(c/2,1)$ at the endpoint of greater absolute value. The upper bound follows by integration of $C M$ on the whole interval. This proof includes opposite signs even when the radii agree.

Use constants comparable to the indicated shell scales in each pair of windows, so no derivatives of maxima are taken. Normalize the two numerator factors by their own $Q$ scales and the denominator difference by $Q_+$. Taking out the scales leaves the factor
\[
            \frac{Q_-}{Q_+}\asymp \e^{-\kk\Delta}.
\]
By \eqref{Kgamma}, a change in a normalized numerator factor costs at most $C_i S R_-^{-1}$ times its derivative factor $T^{88}_k$. By \eqref{Kdeltaz}, the change of normalized denominator difference costs at most
\[
           C_i S\,\frac{R_+^{1/2}+R_-^{1/2}}{Q_+}T^{88}_k
                      \le C_i' S R_+^{-1} T^{88}_k .
\]
For clarity choose $Q_1=\e^{\kk|n|}$, $Q_2=\e^{\kk|m|}$ and $Q_0=\max(Q_1,Q_2)$. With $z_\theta=p+\theta\delta z$ set
\[
 U_1=z_\theta'(\ell)/Q_1,\quad U_2=z_\theta'(\ell')/Q_2,\quad
 W=(z_\theta(\ell)-z_\theta(\ell'))/Q_0 .
\]
The lower bound $|W|\ge c_1>0$ holds for the whole interpolation. Apart from $-Q_1 Q_2/(\pi Q_0^2)$ the difference in \eqref{Kfar} is the integral from zero to one of
\[
   \frac{\dot U_1 U_2+U_1\dot U_2}{W^2}
                   -2\frac{U_1U_2\dot W}{W^3},
 \qquad \dot U_j=\partial_\theta U_j,\quad \dot W=\partial_\theta W .
\]
Each derivative falls on one factor. At order $k$ a typical term is bounded by
\[
  C_i\,\e^{-\kk\Delta}\, S R_-^{-1}
      \prod_{\alpha}T^{88}_{k_\alpha},
       \qquad\sum_\alpha k_\alpha=k .
\]
Indeed the dotted factor gives the gain even if no derivative hits it. This argument also bounds the undifferenced expression without $S R_-^{-1}$. The cutoff term cancels in the difference. For the first bound the cutoff contribution is supported where $\Delta$ is bounded.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{kernelprop}]
\leavevmode\MakeLinkTarget*{proof.kernelprop}\label{pf:kernelprop}%
\resultnav{Proof of Proposition \getrefnumber{kernelprop}}
Lemmas~\ref{Kdiagonal} and~\ref{Kseparated} cover all pairs of arguments. Since $T^{86}_k\le H_i$ for $k\le i+32$, they give both inequalities in \eqref{Kbounds}. The second controls every positive $x$ derivative of $\Kk_x$ because $\Kk_*$ is independent of $x$.
\end{proof}

\begin{cor}[Sharpness and cancellation]\label{Ksharp}
For every fixed $x\ge X_0$ and $\ell_0\in\R$ one has
\begin{align}
  \lim_{L\to\infty}\e^{\kk L}\Kk_x(L,\ell_0)
    &=-\frac{2\kk^2}{\pi}z_x'(\ell_0),\label{Kanchor}\\
  \lim_{L\to\infty}\Kk_x(L,-L)
    &=-\frac{\kk^2}{4\pi} .\label{Kopposite}
\end{align}
The exponent $\kk$ in \eqref{Kbounds} is sharp, and
\begin{equation}\label{Kmass}
             \int_\RR(\Kk_x-\Kk_*)(\ell,\ell')\dd\ell'=0,
\end{equation}
with absolute convergence also after differentiation in $x$.
\end{cor}
\begin{proof}
Indeed $z_x(L)\sim\e^{\kk L}/(2\kk)$, $z_x(-L)\sim-\e^{\kk L}/(2\kk)$ and $z_x'(\pm L)\sim\e^{\kk L}/2$. The cutoff has disappeared. The first limit is nonzero even on the steady graph. The second holds without symmetry of the moving graph. More generally the opposite-arm limit at $L+v,-L$ equals
\[
        -\frac{\kk^2}{4\pi}\operatorname{sech}^2(\kk v/2)
\]
for fixed $v$. The ordinary kernel has one sign there, so positive test functions on small windows also witness the nonvanishing interaction.
For \eqref{Kmass} use absolute convergence by \eqref{Kbounds}.
The integrand is $-1/\pi$ times the $\ell'$ derivative of
\[
    \frac{z'(\ell)}{z(\ell)-z(\ell')}
            -\frac{M(\ell)}{p(\ell)-p(\ell')}.
\]
The difference extends smoothly across $\ell'=\ell$ by the divided logarithm and tends to zero at both infinities. The same argument applies after time differentiation. A cut straight finite part by itself need not have zero row integral. Its normalization is the same on both domains in \eqref{Kmass}.
\end{proof}

\begin{cor}[Localized operator bounds]\label{Kops}
Let $\chi_n,\chi_m$ be smooth cutoffs supported in the windows of \eqref{eq:Kwindows} with derivatives bounded independently of $n,m$. For $K=\Kk_x$ or $\Kk_x-\Kk_*$ the respective right side of \eqref{Kbounds} bounds $\|\chi_n(\partial_x^a K)\chi_m\|_{H^{-r}\to H^s}$ for nonnegative integers $a,r,s$ with $a+r+s\le i+32$. Conjugating by $\sqrt b$ leaves summable bounds in both window indices separately.
More generally let $K$ act on test functions by a smooth kernel $K(x,\ell,\ell')$ and let $Y=\partial_x+\upsilon(x,\ell)\partial_\ell$ for a smooth scalar $\upsilon$. Then the commutator has kernel
\begin{equation}\label{Ktransport}
 [Y,K](\ell,\ell')=\partial_x K+\upsilon(x,\ell)\partial_\ell K
                           +\difz\big(\upsilon(x,\ell')K\big).
\end{equation}
\end{cor}
\begin{proof}
At each output point pair with the input in $H^{-r}$ using the $H^r$ norm in $\ell'$ of the kernel differentiated up to $s$ times in $\ell$. Integrate on the fixed output window. This proves the localized version of \eqref{Kbounds}.

On conjugation by $\sqrt b$, the ratio costs at most $C\e^{\Delta/4}$, also after the fixed log derivatives. Summing absolute row and column bounds leaves exponent $5/4$ before summation. There are at most two signs per radial index. More generally a cost $\e^{\lambda\Delta}$ works for each $\lambda<3/2$. This supplies the weaker exponents needed for regularity. More explicitly, if $K$ is a smooth kernel and $Y=\partial_x+\upsilon(x,\ell)\partial_\ell$, integration by parts on compact tests gives
\eqref{Ktransport}.
The derivative in the last term includes the derivative of the input coefficient. Each iteration spends just one further derivative across all factors. For $[\partial_\ell,K]$ the rule is $\partial_\ell+\difz$.
\end{proof}

\begin{lem}[The angular Dirichlet inequality]\label{Kangular}
Let $2\pi/3<\theta_0<\pi$ and take $\Omega=\Omega_*$ or $\Omega_x$ under Definitions~\ref{Kinputs} and~\ref{Kgrades}. There is a common $R_c>0$ such that for $r>R_c$ the intersection $\{|Z|=r\}\cap\Omega$ is an arc of angular length at most $\theta_0$. Write $\mathrm{core}=\Omega\cap\{|Z|\le R_c\}$ and $\mathrm{ext}=\Omega\setminus\mathrm{core}$. For $\lambda\ge0$ let $W:[0,\infty)\to(0,\infty)$ be locally Lipschitz, constant up to $R_c$, with $|rW'(r)|\le\lambda W(r)$ almost everywhere outside. With $W=W(|Z|)$, for each $u\in C_c^\infty(\Omega;\R)$,
\begin{equation}\label{eq:Kpoincare}
 \int_{\rm ext}\frac{|Wu|^2}{|Z|^2}
       \le(\theta_0/\pi)^2\int_{\rm ext}|\grad(Wu)|^2 .
\end{equation}
\begin{align}
  \int\grad u\cdot\grad(W^2u)
   &=\int|\grad(Wu)|^2-\int|u\grad W|^2\notag\\
   &\ge\big(1-(\lambda\theta_0/\pi)^2\big)\|\grad(Wu)\|_2^2.\label{Kangularbound}
\end{align}
The estimate $\|Wu\|_{L^2({\rm core})}\le C\|\grad(Wu)\|_2$ holds on the disk.
\end{lem}
\begin{proof}
On the steady ends the surface has height $-|X|/\sqrt3+o(|X|)$ with differentiated smaller relative errors. The displacements in Definitions~\ref{Kinputs}--\ref{Kgrades} preserve those bounds uniformly. Thus $\partial_{|X|}(X^2+\eta^2)$ is positive and comparable to $|X|$ on either end. Every large circle has two intersections and its fluid arc has length in angle tending uniformly to $2\pi/3$. Fix $\theta_0$ strictly between $2\pi/3$ and $\pi$ and a common core outside of which this angular length is at most $\theta_0$.
Equation \eqref{eq:Kpoincare} follows by the first sine mode on each angular interval. The core satisfies $\|Wu\|_{L^2({\rm core})}\le C\|\grad(Wu)\|_2$. For instance integrate vertically from the graph on a fixed enlarged compact region containing all the segments. Their lengths are bounded and $Wu$ has zero trace.
The product rule now gives \eqref{Kangularbound}.
The case $\lambda=1$ has a uniform strict gap. The angular argument can be used at any fixed $\lambda<3/2$ by enlarging the core and taking the metric change sufficiently small. There is a genuine endpoint obstruction for the square integral. In the steady half-plane take $u(w)=\omega_1(|w|)\im(1/w)$ with a smooth cutoff zero below one and one above two. The trace is zero and the Laplacian is compactly supported. The unweighted solution has gradient norm comparable to $Q_j^{-1}$ on every large shell. Pull it to the steady physical graph by conformal invariance. The weight $R^{3/2}\asymp Q_j$ makes the squared energies diverge on summation, even though each shell obeys the sharp pointwise-in-index bound.
\end{proof}

\begin{lem}[Weighted energy for the unweighted solution]\label{Kcentered}
Let $0\le\lambda<\pi/\theta_0$, and let $W$ be as in Lemma~\ref{Kangular}. On $\Omega_*$ let $\widetilde A$ be a bounded measurable real $2\times2$ matrix field with $\|\widetilde A-I\|_\infty$ sufficiently small. For $Rf\in L^2(\Omega_*;\R)$ and $V_1\in L^2(\Omega_*;\R^2)$ let $u\in\dot H^1_0(\Omega_*)$ be the weak solution of $\Div(\widetilde A\grad u)=f+\Div V_1$. Here $R=1+|Z|$ and we use the gradient completion of Lemma~\ref{Kfree} on $\Omega_*$. Then
\begin{equation}\label{Kweighted}
   \|W\grad u\|_2+\|Wu/R\|_2
                 \le C\big(\|WRf\|_2+\|WV_1\|_2\big)
\end{equation}
whenever the right side is finite. The constant is uniform in $m\in\R$ for
\begin{equation}\label{eq:Wcenter}
 W_m=\exp\big(\lambda|\log(\max(|Z|,R_c))-m|\big),\qquad \lambda=1 ,
\end{equation}
where $R_c$ is the core radius. This also holds with the identity metric on the actual graph. A finite-energy solution with zero trace is unique.
\end{lem}
\begin{proof}
For a metric $\widetilde A$ on the steady physical domain sufficiently near $I$ in supremum norm, the two gradient factors in the error to \eqref{Kangularbound} are bounded by
\[
     \|W\grad u\|_2+\|W^{-1}\grad(W^2u)\|_2
                      \le C\|\grad(Wu)\|_2 .
\]
Thus the coercive bound persists. For the zero-trace repair
$\Div(\widetilde A\grad u)=f+\Div V_1$ this gives
\eqref{Kweighted}
by the dual pairing with $W^2u$. One can equivalently work with the identity metric on the actual graph.
The weight in \eqref{eq:Wcenter} is comparable to $\e^{|j-m|}$ on a shell indexed by $j$, with fixed constants independent of $m$. No second derivative of the weight appears.

First solve the unweighted problem in the zero-trace gradient completion, using the core and exterior Poincaré bounds for the scalar source. For each fixed cap $L\ge1$ put $W=\min(W_m,L)$. The product $W^2u$ belongs to the test completion by approximation and the bound on $u/R$. Indeed the error from cutting off at radius $L_1$ is bounded in gradient norm by a constant depending on $L$ times the $L^2$ tails of $\grad u$ and $u/R$ beyond $L_1$. The cut function is approximated by zero-trace tests on a bounded patch. The estimate is independent of the cap and the center. Monotone convergence on the left gives \eqref{Kweighted} for $W_m$ on exactly this solution. Thus the centered estimates all concern the same solution.

The same cap argument works for $W\asymp R$ used for the second variation. For general weights approaching zero, the weighted conclusion for an existing unweighted solution follows by the same upper caps since only boundedness above and the differential inequality enter the test. An unweighted solution must first be available in that argument.

A zero-trace function with finite gradient norm belongs to this completion. The angular inequality controls $u/R$ outside the core, so the gradient error on cutting off between $L_1$ and $2L_1$ tends to zero. Bounded-domain approximation then applies. In particular a finite-energy harmonic difference with zero trace vanishes by testing with itself.
\end{proof}

\begin{defn}[Perturbations at a fixed background]\label{Kfixed}
Keep $(\eta_a,f_a)$ from Definition~\ref{Kinputs} fixed and use \eqref{eq:affine}. For each $x$ let $\mathcal F_{a,x}$ and $\mathcal F_x$ denote the maps of Lemma~\ref{Kshear} for $\eta_a$ and $\eta$, with matrices $A_a,A$ as in \eqref{Kmetric}. The two functions on $\mathbb H$ to be compared are
\[
 \widehat f_a=f_a(x,\cdot)\circ\mathcal F_{a,x},\qquad
 \widehat f=f(x,\cdot)\circ\mathcal F_x .
\]
A direction $v=(v_F,v_u)$ is a smooth real pair in $(x,\ell)$. In the family $U+t v+s w$ for real $t,s$ near zero, $\dot A[v]$ and $\ddot A[v,w]$ mean $\partial_t A|_{t=s=0}$ and $\partial_t\partial_s A|_{t=s=0}$. For $\widehat f$ these derivatives are called material variations. The Eulerian variations differentiate $f$ at fixed physical point.

For an integer $m\ge0$ and fixed $x$ use
\begin{equation}\label{eq:KZm}
 Z_m(v)=\sum_{a+b\le m}\|\partial_x^a\partial_\ell^b v(x,\cdot)\|_{L^2_\ell}.
\end{equation}
Let $v_j$ be the same sum with $L^2$ taken over $\{\,\ell:\big||\ell|-j\big|\le C_{\rm w}\,\}$, with $C_{\rm w}$ large enough to include the enlarged shell $E_j$ on the boundary. Use the same convention for $w_j,U_j$. We require the displayed norms to be finite. The fixed-order estimates below also allow a perturbation $U$ controlled only in the norms $Z_m$, sufficiently small at low orders, on the interval under consideration.
\end{defn}

\begin{lem}[Trace and metric variations]\label{Klift}
For a direction $v$ of Definition~\ref{Kfixed} the trace increment $v_F+B_a v_u/\nu$ in \eqref{eq:affine}, expressed in $\xi=p(\ell)$, has a linear extension to $\mathbb H$ with gradient of $L^2(E_j)$ norm $O(v_j)$. For directions $v,w$ the metric satisfies
\begin{align}
  |\dot A[v]|&\lesssim R_j^{-3/2}v_j,\qquad
  |\ddot A[v,w]|\lesssim R_j^{-3}v_j w_j .\label{Kmetricvar}
\end{align}
For each $k\ge0$ they hold also after $\partial_x^a(Q_j\nabla_w)^\beta$ for $a+|\beta|\le k$ and $m$ sufficiently large depending on $k$.
\end{lem}
\begin{proof}
The bounded overlap gives $\|(v_j)\|_{\ell^2}\le C Z_m(v)$. 
Use one extra derivative for the spatial supremum on each window. The trace variation is $O(v_j)$ since $B_a/\nu=O(1)$. The dimensionless shear variation is $O(R_j^{-3/2}v_j)$ because $\nu\asymp\sqrt R$. The first and second derivatives of the rational matrix in Lemma~\ref{Kshear} give \eqref{Kmetricvar}, since the denominator is bounded away from zero.
Lift a trace increment in the half-plane by keeping its boundary value constant in the vertical direction and multiplying by a smooth cutoff of $y/\br{\xi}$, with $\br{\xi}=(1+\xi^2)^{1/2}$. Its gradient has $L^2(E_j)$ size $O(v_j)$ and corresponding normalized estimates. This is a linear lift. Its norm uses only a fixed number of further derivatives at either endpoint of the energy argument.
\end{proof}

\begin{prop}[Choice of harmonic potential and first variation]\label{Kfirst}
\resultnav{Proposition \thethm. Choice of harmonic potential and first variation}
Under Definition~\ref{Kfixed}, for each $x$ there is a unique harmonic $f(x,\cdot):\Omega_x\to\R$ with trace \eqref{eq:affine} for which $h=\widehat f-\widehat f_a$ satisfies $\nabla_w h\in L^2(\mathbb H;\R^2)$. The potential $f$ is independent of the cutoff in \eqref{eq:Kshear}. In the coordinates of \eqref{Kmetric} the difference satisfies
\begin{equation}\label{eq:Kdiff}
      \Div(A\grad h)=-\Div((A-A_a)\grad\widehat f_a).
\end{equation}
In direction $v$ the Eulerian variation is the finite-energy harmonic extension of $F=v_F+(B_a-B)v_u/\nu$ from Proposition~\ref{affinediff}. The variations of $(V,B)=(f_X,f_Y)|_\eta$ satisfy, on the boundary of shell $j$,
\begin{equation}\label{Kfirstvar}
          |\dot V|+|\dot B|\le C R_j^{-1} Z_m(v),
\end{equation}
also after applying $\partial_x^a\partial_\ell^b$ for $a+b\le k$, for every fixed $k\ge0$ and $m$ sufficiently large depending on $k$.
\end{prop}
\begin{proof}
By \eqref{Kmetric}, $h$ has the trace in Lemma~\ref{Klift} and satisfies \eqref{eq:Kdiff} by subtraction.
Subtract the lift from $h$ before solving. On each shell the product on the right has $L^2$ norm $O(U_j)$ by cancellation of the powers $R_j^{-3/2}R_j^{3/2}$. It vanishes where the metric has no change. Both this term and the gradient of the lift are square summable. We select the field by requiring that $h$ minus the lift belong to the zero-trace gradient completion. Coercivity then gives $\|\grad h\|_2\le C Z_m(U)$ at low order. Local estimates give a bounded normalized gradient change. Thus the current field retains the old $O(R_j^{3/2})$ scaled gradient on the shear support.

This prescription is independent of the collar cutoff for a fixed reference field. Indeed, two shears identifying the reference with the varied graph agree on the boundary. For the difference $\Delta Z$ of the two identifications, $|\Delta Z|/R_j+|\nabla_Z\Delta Z|=O(R_j^{-3/2} U_j)$ on the collar, where $Z$ is the point in the reference domain. To see the factor $U_j$, on each vertical line write the identification as the current shear composed with the inverse reference shear. Its vertical displacement is the cutoff at that reference preimage times $u/\nu$. Subtract the two identifications and differentiate. For their pullbacks of the same field, integrate the vertical derivative on the joining segments. The scaled gradient and Hessian there are $O(R_j^{3/2})$, by the local estimates just proved with two further fixed derivatives. Thus the resulting difference has scaled first derivatives $O(U_j)$ and zero trace. Its gradient is square integrable, so uniqueness applies.

The material variation $h_v=\partial_t\widehat f(U+t v)|_{t=0}$ satisfies
\begin{equation}\label{eq:Kmaterial}
       \Div(A\grad h_v)=-\Div(\dot A[v]\grad\widehat f)
\end{equation}
with precisely the trace increment of Lemma~\ref{Klift}. The same energy proof applies at every background on a small low segment. To justify differentiation, subtract the lifted equations at two nearby parameters. The inverse for the zero-trace form is bounded in gradient norm and the matrix difference tends to zero in supremum norm. The change hitting the old gradient converges in $L^2$ after division by the parameter by \eqref{Kmetricvar} and the square-summable window bound. The difference quotients therefore converge to this solution.

In physical coordinates the velocity pulled back is $\mathsf M^{-t}\grad_w\widehat f$. In normalized variables this is $R_j^{-1}$ times a uniformly invertible matrix times the scaled gradient. The derivative of that matrix costs $O(R_j^{-3/2} v_j)$, so multiplication by the old gradient costs $O(v_j)$. By Lemma~\ref{Klocal} on enlarged patches this proves, for velocities evaluated on the changing boundary,
\eqref{Kfirstvar}.
Physical differentiation of the harmonic velocity before restriction costs one additional $R_j^{-1}$. Derivatives in $x$ use the differentiated equations, with the mixed orders in $Z_m$. Here and below $(V,B)$ is the velocity pair $(f_X,f_Y)|_\eta$. The Eulerian variation is obtained by subtracting $\grad f\cdot\dot{\mathcal F}_x$ in pulled-back coordinates. This product and its derivatives $Q_j\nabla_w$ are $O(R_j^{3/2}R_j^{-3/2}v_j)=O(v_j)$ on the collar. Thus the Eulerian variation is harmonic with finite energy. Its trace is $F$ in \eqref{eq:triangular}, so its flux is $N_xF$ with the density in \eqref{eq:Kloc}.
\end{proof}

\begin{prop}[Second variation]\label{Ksecond}
\resultnav{Proposition \thethm. Second variation}
Under the hypotheses of Proposition~\ref{Kfirst}, let $v,w$ be directions in Definition~\ref{Kfixed}. The material second variation $h_{vw}$ of $\widehat f$ has zero trace and
\[
 \sum_{j\ge0}R_j^2\|\nabla h_{vw}\|_{L^2(E_j)}^2
   \lesssim Z_m(v)^2 Z_m(w)^2 .
\]
On the boundary of shell $j$ the velocities satisfy
\begin{equation}\label{Ksecondvar}
          |\ddot V|+|\ddot B|\lesssim
                R_j^{-2} Z_m(v)Z_m(w),
\end{equation}
including $\partial_x^a\partial_\ell^b$ for $a+b\le k$ and $m$ sufficiently large depending on the fixed $k$.
\end{prop}
\begin{proof}
The material second variation $h_{vw}$ has zero trace. Affinity of the trace in the same fixed coordinates is essential. The right side in its equation is minus the divergence of
\[
         \ddot A[v,w]\grad\widehat f+
          \dot A[v]\grad h_w+\dot A[w]\grad h_v .
\]
The three terms on shell $j$ have combined $L^2$ norm bounded by
\[
 C R_j^{-3/2}\big(v_j w_j+v_j Z_m(w)+w_j Z_m(v)\big).
\]
The new factor $R_j^{-3/2}$ is available before taking a weighted energy. Multiplication by $R_j$ leaves a square-summable sequence, with norm bounded by $C Z_m(v)Z_m(w)$.

One may apply Lemma~\ref{Kcentered} in steady physical coordinates, or use \eqref{Kgreen} directly. In the latter method, conjugation by the shell weight $R_j$ leaves a summable kernel $C\e^{-|j-k|/2}$. Thus $\Pp$ is bounded on the weighted $\ell^2$ sum of shell energies. The inverse absorbs the small coefficient there. This space embeds in unweighted energy, so one obtains the original solution with the weighted bound. The difference quotient justification uses the same identities with the first variations of Proposition~\ref{Kfirst}.

The normalized gradient of $h_{vw}$ costs $C R_j^{-1} Z_m(v) Z_m(w)$ pointwise after local estimation. On undoing the shear there are also second changes of the scaled inverse matrix against the old gradient and first changes against first gradients. They have the same or better powers since $R_j^{-3}R_j^{3/2}=R_j^{-3/2}$. Converting the gradient back to physical units yields
\eqref{Ksecondvar}.
\end{proof}

\begin{defn}[Norms of the directions]\label{Kdirdatum}
For $i\ge0$ and a list of zero, one or two nonzero directions of Definition~\ref{Kfixed} with $\mathfrak E^{P_0}_{i+100}$ finite, set
\begin{equation}\label{eq:KhatH}
  \widehat H_i=H_i+
     \sum_{v\ {\rm used}}\frac{\mathfrak E^{P_0}_{i+100}(v)}{\mathfrak E^{P_0}_{100}(v)} ,
\end{equation}
and let $\widehat T^h_k$ be given by \eqref{eq:weightT} with $\widehat H_i$ in place of $H_i$. Define functions of $x$ by $c_v=\sigma^{-P_0}\mathfrak E^{P_0}_{100}(v)$ and $c_U=\sigma^{-P_0}$.
\end{defn}

\begin{lem}[Dependence on the high norms]\label{Ktame}
For integers $a,b\ge0$ and $k=a+b\le i+88$, the derivative $\partial_x^a\partial_\ell^b$ of the difference $(V,B)(U)-(V,B)(0)$ is bounded on shell $j$ by $C_i c_U R_j^{-1}\widehat T^{88}_k$ with no directions in \eqref{eq:KhatH}. With one or two directions the corresponding derivatives of the first and second variations are bounded respectively by
\begin{equation}\label{eq:Kvarcount}
 C_i c_v R_j^{-1}\widehat T^{88}_k,\qquad
 C_i c_v c_w R_j^{-2}\widehat T^{88}_k .
\end{equation}
\end{lem}
\begin{proof}
A zero direction gives a zero variation. For other directions, \eqref{Kinter} and spatial embedding give $C_i c_v R_j^{-1/4}\widehat T^{99}_k$ pointwise. The geometric sequence $R_j^{-1/4}$ suffices for the energy sums.
More precisely the $k$ normalized or time derivatives of a metric difference or a differentiated metric factor in \eqref{Kmetricvar} use at most $k+2$ derivatives of their variable inputs for the shear and pointwise control. For the trial difference retain $c_U R_j^{-1/4}$ in place of $U_j$. Each direction contributes its own $c_v R_j^{-1/4}$ and a relative shear factor $R_j^{-3/2}$. The trace lift has one initial gradient, and costs at most $k+2$ derivatives as well. Hence all these estimates can use $\widehat T^{90}_k$.

First differentiate the global energy equations in time. Keep $A$ on the left. A time derivative falling on that matrix reduces the order on the gradient by the number spent. In the first and second variation equations a differentiated gradient of equal time order belongs to a lower variation already controlled. Use the same weights as in Propositions~\ref{Kfirst}--\ref{Ksecond}. Apply the product rule for $\widehat T^{90}_k$ before the shell sum. This proves the claimed time bounds by induction, first on the number of variations and then on the order.

Apply Lemma~\ref{Klocal} to each equation after its lift. Products use $L^\infty$ for all metric factors and $L^2$ for the remaining gradient. There is no need to embed each lower gradient. Lemma~\ref{Klocal} gives $\widehat T^{88}_k$ for the final normalized pointwise gradients. This proves the count without repeated consumption of the two embedding derivatives.
Converting to physical gradients as in \eqref{Kfirstvar} and \eqref{Ksecondvar} supplies the displayed powers of $R_j$. For the difference at zero the identical count starts from \eqref{eq:Kdiff} with $c_U$.
\end{proof}

\begin{prop}[Taylor sign at a nonzero residual]\label{Ktaylor}
\resultnav{Proposition \thethm. Taylor sign at a nonzero residual}
For the field in Proposition~\ref{Kfirst}, with $a_0$ from \eqref{Plinear} and $(V,B)$ from \eqref{eq:kinematic}, one has
\begin{equation}\label{KboundaryA}
 \frac{\nu}{b}a_0
    =1-S\partial_x B+\frac{V-\mu X}{X_\ell}\partial_\ell B
                       +\frac{\mu}{2}B .
\end{equation}
Let $v_{\rm b}=V/\nu$. On the low ball of Definition~\ref{Kgrades} and for a sufficiently late start,
\begin{equation}\label{Kv0a0}
   v_{\rm b}-1=O(S),\qquad a_0-\frac{M A_n}{q^3}=O(S),
             \qquad a_0\ge c_*>0 .
\end{equation}
The two difference bounds hold through mixed order $k\le i+32$ with factor $C_i T^{80}_k$. Only low norms enter the lower bound.
\end{prop}
\begin{proof}
Use $A_v$ from \eqref{eq:changefields}. With $b_f=f_Y$ in the interior, differentiating \eqref{Pbern} at fixed physical position gives
\begin{equation}\label{Kpressureid}
       A_v=1-\partial_\sigma b_f
              -\mu(Z\cdot\grad-\tfrac12)b_f+\grad f\cdot\grad b_f .
\end{equation}
The derivative in the first varying term is Eulerian. In boundary coordinates it is
\begin{equation}\label{eq:boundaryderiv}
           (\partial_\sigma b_f)|_\eta
             = S\,\partial_x B-(\partial_\sigma\eta) f_{YY}|_\eta .
\end{equation}
Adding a function of $x$ alone to $f$ leaves these derivatives unchanged. By \eqref{Plinear},
\[
 K=\eta_\sigma+B-(V-\mu X)\eta_X-\mu\eta,\qquad
 v_{\rm b}=V/\nu,\qquad a_0=\frac b\nu(A_v-K f_{YY}) .
\]
The term $K f_{YY}$ is required by the pressure row change at a nonzero residual. There is a direct check using only the two boundary velocities. Substitute \eqref{eq:boundaryderiv} in \eqref{Kpressureid} and subtract $K f_{YY}$. The coefficients of $f_{XY}$ and $f_{YY}$ are respectively $V-\mu X$ and
\[
  \eta_\sigma-\mu\eta+B-K=(V-\mu X)\eta_X .
\]
Since $\partial_X B=f_{XY}|_\eta+\eta_X f_{YY}|_\eta$ differentiates the boundary trace, we obtain the identity
\eqref{KboundaryA}.
This holds at any residual. Let $B_{\rm st}=\gamma_*(\partial_Y f_*)$ and $\Theta_*$ be the angle in \eqref{eq:angledef} of the normalized wave, both expressed in $\ell$. For the steady field with the drift switched off the expression is $1+\nu\partial_X B_{\rm st}=A_n\cos\Theta_*$. At the ends
\[
  |\partial_X B_{\rm st}|\lesssim R^{-1/2},\qquad
  |(X\partial_X-\tfrac12)B_{\rm st}|\lesssim R^{-1}.
\]
Indeed the leading trace is a constant on each side times $|X|^{1/2}$ and the differentiated remainder is $O(R^{-1})$ by \eqref{eq:sectorpot} and \eqref{eq:Z}. Retaining the two drift terms together in \eqref{KboundaryA} thus avoids any growing factor.

Write $D_V=V-\nu$ and $D_B=B-B_{\rm st}$ for the differences from the steady boundary velocities. On the trial both are $O(S R^{-1/2})$ by Definition~\ref{Kinputs}. In the low neighborhood, \eqref{Kfirstvar} along the segment from the trial gives a further $O(\sigma^{-P_0}R^{-1})$, with the mixed derivative count of Lemma~\ref{Ktame}. Thus the same bounds hold there. Subtracting the steady equation from \eqref{KboundaryA} gives
\begin{align*}
 \frac{\nu}{b}a_0-A_n\cos\Theta_*
   ={}&-S\partial_x D_B+D_V\partial_X B_{\rm st}+V\partial_X D_B\\
      &-\mu(X\partial_X-\tfrac12)(B_{\rm st}+D_B).
\end{align*}
Both $D_V,D_B$ are $O(S R^{-1/2})$ with scaled spatial derivatives and $x$ derivatives. Thus the first line is $O(S^2 R^{-1/2}+S R^{-1})$ and the second is $O(S R^{-1}+S^2 R^{-1/2})$, taking $R\asymp1$ on the core. With $V_*=\nu=q\cos\Theta_*$ and $b=M/q^2$ we obtain
\eqref{Kv0a0}.
Here $c_U\lesssim S$ and the steady positive margin is an input. Only low constants are used to choose the late start. At mixed order $k\le i+32$ each difference estimate above holds with the extra factor $C_i T^{80}_k$. For instance, on $V\partial_X D_B$ a split $k=p+q$ costs $T^{88}_pT^{88}_{q+1}\le T^{87}_k$. The factor $R^{-1}$ in $\partial_X=X_\ell^{-1}\partial_\ell$ is retained. The allowance $80$ covers the $x$ and spatial derivatives in these products.
\end{proof}

\begin{prop}[Second differential of the residual]\label{Kquadratic}
\resultnav{Proposition \thethm. Second differential of the residual}
For a fixed background of Definition~\ref{Kinputs}, a perturbation $U$ and directions $v,w$ as in Definition~\ref{Kfixed}, and sufficiently large $m$,
\begin{equation}\label{Kquad}
   |b\,{\rm D}^2\Phi_a(U)[v,w]|
          \lesssim R^{-1} Z_m(v)Z_m(w).
\end{equation}
If $U$ satisfies Definition~\ref{Kgrades} and $v,w$ satisfy Definition~\ref{Kdirdatum} at index $s\ge0$, then the derivatives $\partial_x^\alpha\partial_\ell^\beta\mathrm D^2\Phi_a(U)[v,w]$ with $\alpha+\beta\le s+12$, multiplied by $\sigma^{P_0+2}\sqrt b$, are bounded pointwise by
\begin{equation}\label{eq:Kquadweighted}
 C_s R^{-5/4}\sigma^{2-P_0}\widehat H_s\,
       \mathfrak E^{P_0}_{100}(v)\mathfrak E^{P_0}_{100}(w).
\end{equation}
\end{prop}
\begin{proof}
Keep $B_a$ fixed. In \eqref{Pspaceonly} and $\nu K$ the terms containing $\partial_\sigma$ or $\mu$ are affine. The surviving products in the first row cost at most $\sqrt R$ times a second velocity variation or a product of first variations, allowing also the smaller terms with a variation of $\eta_X$ $O(R^{-3/2}v_j)$. In the second row $\nu\asymp\sqrt R$ multiplies the second velocity or a first velocity times a variation of $\eta_X$. Thus
Propositions~\ref{Kfirst} and~\ref{Ksecond} give \eqref{Kquad}. Removing $b$ and inserting $\sqrt b$ gives the square-summable power $R^{-5/4}$.
For \eqref{eq:Kquadweighted}, apply Lemma~\ref{Ktame} with $i=s$ through $k=s+12$ mixed derivatives. The direction factors $c_v,c_w$ are retained. Each differentiated velocity costs at most $\widehat T^{88}_k$ at its spatial power. The factor $\eta_X$ costs one more derivative of the graph, within the same allowance. Products have total allocated order at most $s+12$, so at most one factor $\widehat H_s$ is needed. At $s=0$ the prescribed low bounds suffice. After applying the source weight the pointwise upper bound is
\eqref{eq:Kquadweighted}.
The shell squares sum uniformly. Expanding $\widehat H_s$ cancels the low denominators and puts the high norm on one direction or the background. This is the estimate for the second derivative.
\end{proof}

\begin{cor}[Combined derivative bounds]\label{Kcoefflevel}
For each integer $i\ge0$ let $M_i$ be the maximum of $1$ and the supremum of the absolute values of the derivatives through combined order $i+32$ of the coefficients in \eqref{Kv0a0} and the remainders in \eqref{Kbounds}, after division of each derivative by its indicated weight, including $S$ for the differences. One may take $M_i\le K_i$ with
\begin{equation}\label{eq:Ki}
 K_i=C_i(1+\mathfrak E^{P_0}_{i+100}(U)),\qquad
 K_j\lesssim_i K_i^{j/i}\quad(0\le j\le i,\ i>0)
\end{equation}
and $K_0$ bounded at low order.
\end{cor}
\begin{proof}
Choose the constants nondecreasing. By \eqref{Kinter} with $h=100$, $K_j\lesssim_i K_i^{j/i}$ for $0\le j\le i$, $i>0$. $K_0$ is bounded at low order. The estimates in Propositions~\ref{kernelprop} and~\ref{Ktaylor} give $M_i\le K_i$, including the terms divided by $S$. The fixed weights depend only on \eqref{scales}, \eqref{eq:clockunits} and the stationary profile.

The following table records the derivatives used in these estimates. An entry $h$ means that the estimate of order $k\le i+h$ contains $T^h_k$ in \eqref{eq:weightT}.
\begin{center}\small
\renewcommand{\arraystretch}{1.32}
\begin{tabularx}{\linewidth}{@{}Xrl@{}}\toprule
Quantity & Allowance $h$ & Origin\\\midrule
Pointwise pair with weight removed &99& One derivative for embedding\\
Metric derivatives &90& Shear, $\eta_X$ and products\\
Scaled gradient in $L^2$ &90& Energy and normal recovery\\
Gradient at the boundary &88& Final two derivatives\\
Smooth kernel after subtraction &86& Two on $z_x'/M$\\
Pressure and row coefficients &80& Including physical derivatives\\
Required total above $i$ &32& \eqref{Kbounds} and \eqref{Kv0a0}\\\bottomrule
\end{tabularx}
\end{center}
For example, after $j$ commutations of the form \eqref{Ktransport}, a localized $H^{-6}\to H^6$ bound costs at most $j+12$ kernel derivatives. For $H^{-2}\to H^2$ the corresponding count is $j+4$. Each application uses one combined order on the kernel by Corollary~\ref{Kops}.
\end{proof}
\subsection{Approximate solutions with rapidly decreasing residual}\label{ch:trial}
We successively correct a time-dependent approximation. Compare Krieger, Schlag and Tataru \cite[preprint, Theorem~2.1]{KST} and Donninger, Huang, Krieger and Schlag \cite[preprint, Theorem~1.1 and Proposition~2.1]{DH}. Each correction here has two components, and changing the height requires solving the Dirichlet problem again. We first keep the reference fixed for all finite sums. Only after estimating their infinite sum do we change to the new reference for the nonlinear iteration.
Use \eqref{eq:matchingunits} and the coefficients in Definition~\ref{coefphys}. A point $Z=(X,Y)$ in units of length $L$ has radius $r=|Z|$ and physical radius $R=Lr$. The potential in backward time on the sector is $f_{\rm w}(X,Y)=-\phi_{\rm w}(X,Y)$ at $g=1$. On either ray $Y=\eta_{\rm w}(X)$ its gradient is $\sqrt r\,(a,-j/2)$ for $j=\sgn X$.

\begin{lem}[Agreement of the first corrections]\label{Pmotion}
After division of the potentials by $L^{3/2}$, the terms in \eqref{eq:CDtime} and \eqref{eq:halfmatching} of real order $1/2$ sum to
\begin{equation}\label{eq:outerhalf}
 S\sqrt r\,(-aT_h-jT_v/2)+\mu\re(C_1r^{1/2+w_0}).
\end{equation}
The vertical term $-ST_v$ in the surface translation $S(T_h,-T_v)$ contributes $ST_v$ to the pressure trace at first order, cancelling the contribution of $c_0$ in \eqref{Pbern}. The second entries determined by \eqref{Plabforce} and \eqref{physicalone} agree to order $S\sqrt r$ on the ends.
\end{lem}
\begin{proof}
By Proposition~\ref{sec:compat}, $f_1$ on either ray equals $\re(C_1r^{1/2+w_0})$ up to a remainder whose $(r\partial_r)^k$ derivatives are $O_k(r^{-.4})$ for every $k\ge0$. Its interior extension uses the Poisson formula in steady potential coordinates since the growth at infinity is $O(|\zeta|^{1/3})$. On end strips the expansion follows by subtracting the harmonic half power and using the separated kernels. In particular $u_1/\nu=O(1)$.
The formulas for $c_0,T_v,T_h$ in Definition~\ref{coefphys} with $C=C_\# M_0$ and $D=D_\#\partial_\tau M_0$ require no division by $C_\#$. Indeed $\partial_\tau L=mL/h$ and $\sqrt L=hS$. In crest units the pressure change from the spatial constant $c_0(x)$ is $-S T_v$. A downward displacement $S T_v$ of the steady solution contributes $+S T_v$. This fixes the vertical sign.

The translation by $S(T_h,-T_v)$ has Eulerian potential change $S(-T_h\partial_X+T_v\partial_Y)f_*$. On the wedge its trace equals $S\sqrt r(-a T_h-jT_v/2)$ because $\nabla f_{\rm w}=\sqrt r(a,-j/2)$ there. These are precisely the nonoscillatory terms of \eqref{eq:Zhalfpowers} after putting $R=Lr$ and dividing by $L^{3/2}$. The oscillatory half power gives $\mu$ times $\re(C_1r^{1/2+w_0})$, since
\[
 L^{w_0-1}\partial_\tau(B_*L^{p_c})= S m D_* .
\]
The two momentum terms match as well. In the first row of \eqref{Plabforce} the time derivative of the leading coefficients gives the same $S T_v$ and $\mu f_D$ contributions as in the steady pressure calculation. That row determines momentum uniquely since $a>0$. This comparison includes $\partial_\sigma c_0$. Omitting it would change even the leading height at the next order.
For example put $r=|X|/a$, $D_r=r\partial_r$. The leading outer potential in crest units is $c_0+j\re(B_*r^{w_0})$. Acting on this function with
$S\sqrt r\,[m(3/2-D_r)-\partial_x]$
at fixed $r$ gives $S\sqrt r\,[T_v+mj\re(D_*r^{w_0})]$. For the translation part of the momentum one has
\[
 jD_r\big[S\sqrt r(-aT_h-jT_v/2)\big]
     +a^2 S\sqrt r\,\big(jT_h/(2a)-T_v\big)
       =-S\sqrt r\,T_v .
\]
The remaining oscillatory coefficient of momentum is obtained by dividing
\[
 -jD_r\big[\mu\re(C_1r^{1/2+w_0})\big]
           -j\mu\sqrt r\,\re(D_*r^{w_0})
\]
by $a$. This is precisely the leading end term from the first row of \eqref{eq:f1rows}. Replacing the steady coefficients by their end values here costs $O(Sr^{-1})$ in addition to the stated $O(Sr^{-.4})$ remainder.
\end{proof}

For estimates on the entire fluid we smooth $r$ only in a fixed disk, so $r\asymp1+|Z|$ there. In this subsection the bound $|A|\lesssim W$ on a shell for a smooth field means
\begin{equation}\label{eq:trialshell}
 |\partial_x^i\partial_Z^\beta A|\le C_{i,\beta}\,r^{-|\beta|}W
 \qquad(i\ge0,\ \beta\in\mathbb N_0^2)
\end{equation}
when asserted with scaled derivatives. For boundary quantities the corresponding derivatives are $\partial_x^i\partial_\ell^k$ at the label of Definition~\ref{graphlabel}, or $\partial_x^i(r\partial_r)^k$ on the sector rays. In \eqref{eq:trialshell} spatial derivatives are taken in the fixed coordinates of the displayed field or its indicated pullback.

\begin{defn}[Data near the crest and on the sector]\label{Pafftrial}
Let $x\ge X_0$ and take $f_1,u_1,\nu$ from Proposition~\ref{sec:compat}. For $X\in\R$ and $Z\in\overline{\Omega_*}$ define a change of height $H_{\rm in}(x,X)$ and a harmonic function $F_{\rm in}(x,Z)$ by
\begin{equation}\label{eq:coredata}
 H_{\rm in}=\mu u_1/\nu-S(T_h\eta_*'+T_v),\qquad
 F_{\rm in}=\mu f_1+S(-T_h\partial_X+T_v\partial_Y) f_* .
\end{equation}
The proposed graph has height $\eta_*+H_{\rm in}$ and potential trace $\gamma_* f_*+c_0+\gamma_* F_{\rm in}+(\gamma_*\partial_Y f_*)H_{\rm in}$.

For $X\ne0$ put $j=\sgn X$, $r_0=|X|/a$ and $\rho=\delta r_0$. Let $(F_j,U_j)$ be the solution of Proposition~\ref{Zhalf} with $M_0$ from \eqref{history}. On the two rays define
\begin{equation}\label{eq:outerdata}
\begin{aligned}
 (\widetilde F_o,\widetilde U_o)(x,X)&=L^{-3/2}(F_j,U_j)(1/x,Lr_0),\\
 B_{\rm w}(X)&=\partial_Y f_{\rm w}(X,\eta_{\rm w}(X))=-j\sqrt{r_0}/2,\qquad
 H_o(x,X)=\frac{\widetilde U_o(x,X)}{a\sqrt{r_0}} .
\end{aligned}
\end{equation}
Here the proposed height is $\eta_{\rm w}+H_o$ and the trace is $f_{\rm w}|_{\eta_{\rm w}}+\widetilde F_o+B_{\rm w}H_o$. Denote the harmonic sector extension of $\widetilde F_o$ by $F_{\rm out}$, using the strip formula of Lemma~\ref{sectorrows}. In the sector interior use $\rho=\delta r$ and put $W_o=(1+\rho)^{-11/8}$ both there and on the rays.
\end{defn}

\begin{defn}[Fields on the two perturbed domains]\label{trialfields}
Use the following two choices of old graph, old potential and increments,
\[
 (\eta_{\rm old},f_{\rm old},H,F,c)=
 \begin{cases}
  (\eta_*,f_*,H_{\rm in},F_{\rm in},c_0),&\text{near the crest},\\
  (\eta_{\rm w},f_{\rm w},H_o,F_{\rm out},0),&\text{on the exterior}.
 \end{cases}
\]
For a smooth $\chi:\R\to[0,1]$ equal to one near zero and zero below $-1/4$ set
\begin{equation}\label{eq:trialshear}
 W(x,Z)=\left(0,H(x,X)\chi\left(\frac{Y-\eta_{\rm old}(X)}{\lambda(X)}\right)\right),
 \qquad
 \lambda(X)=
 \begin{cases}
  \br X&\text{near the crest},\\
  |X|&\text{on the exterior}.
 \end{cases}
\end{equation}
The exterior formula is used only at large radius, with $W=0$ on the downward axis. For the two choices denote the new field by $f_i$ and $f_o$, respectively. Define each by pullback under $Z\mapsto Z+W(x,Z)$,
\begin{equation}\label{Plifted}
 f_{\rm new}(x,Z+W)=f_{\rm old}(Z)+c(x)+F(x,Z)+\nabla f_{\rm old}(Z)\cdot W(x,Z) .
\end{equation}
To compare the two fields at large radius use the maps $\mathcal T_i,\mathcal T_o$ of \eqref{eq:collarid} with heights $\eta_*+H_{\rm in},\eta_{\rm w}+H_o$, respectively.
\end{defn}

\begin{lem}[Comparison in the common region]\label{Pmatch}
For the data of Definition~\ref{Pafftrial}, $H_{\rm in}=O(S)$ and $F_{\rm in}=O(S\sqrt r)$. On the exterior,
\begin{equation}\label{eq:exteriordata}
 |\widetilde F_o|+|\widetilde U_o|\lesssim W_o,\qquad
 |H_o|\lesssim r_0^{-1/2}W_o .
\end{equation}
For $r$ sufficiently large and $\delta r$ sufficiently small, the following three quantities are bounded by \eqref{Pmatchbd}. They are the difference of the two heights multiplied by $\sqrt r$, the difference of the two traces at common $X$, and $f_i\circ\mathcal T_i-f_o\circ\mathcal T_o$ at common $Z$ in the sector. All the bounds in this lemma include scaled derivatives as in \eqref{eq:trialshell}. The common bound is
\begin{equation}\label{Pmatchbd}
 C\big(r^{-3/2}+\delta r+S r^{-.4}\big) .
\end{equation}
\end{lem}
\begin{proof}
The core estimates follow from \eqref{eq:correctiontrace} and \eqref{eq:q}. The two translation terms differentiate an exact spatial translation, with the pressure variation in Lemma~\ref{Pmotion} and zero static kinematic variation. On the exterior \eqref{eq:exteriordata} follows from Proposition~\ref{Zhalf} and \eqref{eq:sectoroutput}. For zero distributed forcing, the argument of Lemma~\ref{Zbootstrap} permits exponents strictly between $11/8$ and $3/2$ in $R$, with a finite polynomial cost in the Laplace estimate for each such exponent. The interior potential obeys the corresponding bound by strip extension. The time derivative at fixed position is exact under \eqref{eq:midscale}, so the linear exterior residual cancels, including $4/x$ in \eqref{Pmid}.
To see this, compare both in a ray chart at fixed horizontal coordinate. The steady end error after the oscillation is $O(r^{-3/2})$ in potential. For height use the steady pressure row, or expand the steady streamline through the angular error $O(r^{-3})$. Products of two relative displacements cost $r^{3/2}(r^{-3/2})^2$. The steady oscillation agrees by Proposition~\ref{realmatch}. The constant $c_0$ and all terms of order $S\sqrt r$ agree by Lemma~\ref{Pmotion}. The remainder in Proposition~\ref{Zhalf} costs $\rho$, and the core particular remainder costs $S r^{-.4}$. The switch from $s$ to $\log r_0$ changes the powers by relative $O(r^{-3/2})$. Trace evaluation terms agree to first order since the vertical shift is multiplied by the same wedge derivative.
For $1\ll r\ll\delta^{-1}$ take a common chart from the limiting sector by a vertical shear. Its dimensionless change is $O(r^{-3/2})$. In either pullback the term linear in the final chart displacement is the wedge gradient dotted with that displacement. The remaining linear terms are the harmonic angular extensions of the matched powers. They agree by uniqueness in the strip below the Dirichlet gap $3/2$. Taylor errors have the product bound above. This proves \eqref{Pmatchbd} in the bulk as well, including up to the boundary.

To see the effect of the unbounded ends in this comparison use logarithmic radius $l$ in a strip of width $2\alpha$. Outside a unit separation the Dirichlet Poisson kernel and its derivatives have bound $C_j\e^{-3|l-l'|/2}$ by the square root of the first transverse Dirichlet eigenvalue. For the steady particular field the two traces after removing the leading half power are $O(\e^{-.4l})$ at $+\infty$ in the steady strip. Its bounded middle and the reflected ray therefore contribute at most this order, with the same bound on derivatives by local regularity. At the outer tip the remainder $O(\rho)$ is preserved for the same reason, since $1<3/2$. In the steady chart the change to physical log radius and angle differs from its leading values by $O(r^{-3/2})$ by \eqref{eq:Z}. Applied to a half power and multiplied by $S$ this costs $O(Sr^{-1})$. All these estimates are uniform on the overlap after rescaling, with the ordinary near-diagonal bounds obtained from smooth data on fixed larger intervals.
\end{proof}

\begin{defn}[Interpolation at \texorpdfstring{$r_m=\delta^{-2/5}$}{the matching radius}]\label{Pjoin}
Fix a smooth $\chi_0:[0,\infty)\to[0,1]$ equal to one up to $1/2$ and zero from $2$ onwards. For $r_m=\delta(x)^{-2/5}$ and $\chi_m=\chi_0(r/r_m)$ define a map $\mathcal T_m$ on the sector band $r_m/2\le r\le2r_m$ and a field $f_b$ on its image by
\begin{equation}\label{eq:Pblend}
\begin{aligned}
 r_m&=\delta^{-2/5},\qquad \mathcal T_m=\chi_m\mathcal T_i+(1-\chi_m)\mathcal T_o,\\
 f_b\circ\mathcal T_m&=\chi_m(f_i\circ\mathcal T_i)+(1-\chi_m)(f_o\circ\mathcal T_o).
\end{aligned}
\end{equation}
The maps are the identity near the downward axis. On the two sides of the band retain $f_i$ and $f_o$, respectively, on their own domains.
Write $\eta_a,f_b$ for the resulting graph and field and $P_b,K_b$ for \eqref{Pbern} and \eqref{eq:kinematic} computed on their boundary.
\end{defn}

\begin{lem}[Interior and boundary errors]\label{Presidual}
For sufficiently large $x$, \eqref{eq:Pblend} defines a smooth graph and a smooth field up to the boundary. The graph satisfies \eqref{Kheight}. The following entries bound the errors of its field with all scaled derivatives.
\begin{equation}\label{eq:Perrors}
\begin{array}{c|c|c}
 \text{region}&r^2|\Delta f_b|& b(|P_b|+\nu|K_b|)\\ \hline
 r<r_m/2&C\delta r^{-1/2}& C\delta r\\
 r_m/2\le r\le 2r_m& C\delta^{.60}&C\delta^{.60}\\
 r>2r_m& C r^{-3/2}W_o^2 & C r^{-3/2}W_o^2
\end{array}
\end{equation}
\end{lem}
\begin{proof}
The maps in \eqref{eq:Pblend} preserve the horizontal coordinate. Their vertical derivatives are $1+O(r_m^{-3/2})$ by the height bounds in Lemma~\ref{Pmatch} and the scaled cutoffs, so they are invertible for $x$ large. Both pullbacks only use the fields in their own closed domains. At $r_m$ the three powers of $\delta$ in \eqref{Pmatchbd} are $.60,.60,.66$. To check \eqref{Kheight} use the first line of \eqref{eq:coredata} inside. On the exterior where $\rho\le1$ the leading stationary oscillation agrees with the one in \eqref{history}. The terms in \eqref{eq:outerhalf} and the differentiated remainder give
\[
 |\eta_a-\eta_*|\lesssim r^{-1/2}(\sqrt\rho+r^{-3/2})\lesssim S
\]
since $r\gtrsim\delta^{-2/5}$. For $\rho\ge1$, \eqref{eq:exteriordata} and \eqref{eq:Z} give $O(r^{-1/2})=O(S)$ by comparison with the sector. Lemma~\ref{Pmatch} covers the interpolation region, including derivatives of the cutoff.
To verify the bulk column, on scaled collars the dimensionless shear is of size $\epsilon=S/r$ inside, $r^{-3/2}W_o$ outside. The scaled potential is $O(r^{3/2})$ apart from the constant. The derivative of the transformed Laplace equation vanishes because \eqref{Plifted} is its exact material derivative added to the old field. This also follows by differentiating the coordinate pullback of a harmonic function on interior compact sets and using the boundary jets. The twice varied remainder costs $C r^{3/2}\epsilon^2$. Off the collars the fields are harmonic. On the support of $\partial_r\chi_m$ each scaled cutoff derivative costs the mismatch, also for the metric times the background gradient.
Identity~\eqref{Pspaceonly} holds for the joined field before harmonic repair. Its time and drift terms are affine, as are those in $K$. Use the old graph's $B_a$ in each patch separately to estimate the residual.

The scaled first variation in either patch is $O(\epsilon)$ relative to the background, apart from $c_0$. Thus the spatial quadratic cost in the multiplied equations is $O(r^{3/2}\epsilon^2)$ including the second-order pullback error in the gradient. In the core \eqref{physicalone} cancels the order $\mu$ defect. The contribution of $\partial_\sigma c_0$ cancels by Lemma~\ref{Pmotion}. Remaining time and drift terms on a potential of size $S\sqrt r$ or a vertical change of size $S$ cost at most $C\delta r$ after multiplying the respective rows by $b$ and $b\nu$. In the exterior \eqref{Plabforce} cancels the full linear part. The identity \eqref{Pspaceonly} avoids a spurious growing factor $S\sqrt r$ in the quadratic estimate. Recover $P_b$ itself using $|B-B_a|/\nu\lesssim\epsilon$.

For $r_m/2\le r\le2r_m$, relative graph and scaled field differences are $O(\delta^{.60}r_m^{-3/2})$ by Lemma~\ref{Pmatch}. The spatial boundary cost is $O(\delta^{.60})$ and the time and drift cost has at most the additional factor $S\sqrt{r_m}=\delta^{.30}$. In fact $\partial_x\log r_m=2T'/5$ is bounded by \eqref{eq:Tx} and Theorem~\ref{th:clock}. This proves the last column of \eqref{eq:Perrors}. The worst core value $\delta r_m$ and the first exterior value $r_m^{-3/2}$ both equal $\delta^{.60}$.
\end{proof}

\begin{lem}[Harmonic correction]\label{Prepair}
Let $\Omega_{a,x}=\{(X,Y):Y<\eta_a(x,X)\}$. For every sufficiently large $x$ there is a unique $u(x,\cdot)\in\dot H^1_0(\Omega_{a,x})$ with $\Delta u=-\Delta f_b$. For $k\ge1$ take the region $k\le\log r<k+1$ in this domain, and use $\log r<1$ for $k=0$. Write
\[
 \|v\|_{C^m_{\rm scaled}(k)}
   =\sum_{|\beta|\le m}\ \sup_{\text{region }k}r^{|\beta|}|\partial_Z^\beta v| .
\]
For each integer $m\ge0$ there is an integer $M=M(m)$ such that, with $E_i=\|r^2\Delta f_b\|_{C^M_{\rm scaled}(i)}$,
\begin{equation}\label{Pshellrepair}
 \|u\|_{C^m_{\rm scaled}(k)}
       \lesssim_m \sum_{i\ge0}\e^{-|k-i|} E_i .
\end{equation}
The estimate holds for $\partial_x^n u$ in the fixed coordinates of \eqref{eq:Kshear} if $E_i$ includes the corresponding derivatives through order $n$ and $M$ is taken sufficiently large depending on $m,n$. In particular
\begin{equation}\label{eq:Ptrialfield}
 f_a=f_b+u,\qquad W=(1+\delta r)^{-7/8},\qquad
 |\nabla u|\lesssim\delta^{.60} W/r .
\end{equation}
The function $f_a$ is harmonic with the same boundary value as $f_b$.
\end{lem}
\begin{proof}
Take $r\asymp1+|Z|$ in the fluid. By Lemmas~\ref{Presidual} and~\ref{Kangular} the exterior angular length is at most $\theta_0<\pi$ uniformly. The hypotheses of Lemma~\ref{Kcentered} hold by summability of the second column in \eqref{eq:Perrors}, so we have existence and uniqueness in energy before introducing the weights.
Split the right side into smooth logarithmic windows $i\ge0$. If $r^2|\Delta f_b|$ on a window is at most $E_i$, its contribution to the right of \eqref{Kweighted} with centered weight costs $O(E_i)$. A two-dimensional annulus has area $O(r^2)$. In particular the energy is measured in units of potential. The bounds $E_i$ in \eqref{eq:Perrors} have a summable tail.
On an output window $k$ use a fixed enlargement, rescale to size one, and apply local elliptic estimates through the smooth boundary. With corresponding higher derivatives of the data this gives, for fixed $m$,
\eqref{Pshellrepair}.
At each $x$ one may shear from the steady domain in collars of depth comparable to $r$. The actual graph displacement with all scaled derivatives is $O(S)$, by Lemma~\ref{Presidual}. Thus the metric is a small perturbation of the identity. Differentiating the pulled-back equation in $x$ gives divergence sources consisting of differentiated metric times previous gradients. Apply \eqref{Kweighted} with the same centered weight by induction before the local estimates. This proves \eqref{Pshellrepair} with all fixed $x$ derivatives. It also fixes a smooth choice of the extension in $x$.
Putting $W_i=(1+\delta\e^i)^{-7/8}$, the second column of \eqref{eq:Perrors} gives $E_i\lesssim\delta^{.60}W_i$, and the convolution preserves this bound since $7/8<1$.
\end{proof}

\begin{prop}[First harmonic approximation]\label{Pbasebounds}
\resultnav{Proposition \thethm. First harmonic approximation}
The pair $\eta_a,f_a$ satisfies Definition~\ref{Kinputs}. With this pair as reference in \eqref{Psource} and $W$ as in Lemma~\ref{Prepair},
\begin{align}
 |b\Phi_a(0)|&\lesssim \delta^{.60} W,\qquad
 |V/\nu-1|+|a_0-a_*|\lesssim S,\qquad a_0\ge c>0 .\label{Ptrialbounds}
\end{align}
The estimates hold after any fixed number of scaled spatial and $x$ derivatives, with the lower bound imposed at order zero.
\end{prop}
\begin{proof}
By Lemma~\ref{Prepair} the change in $b\nu K$ is $O(\delta^{.60}W)$. Since $u$ vanishes on the graph, the pressure change equals
\[
 -K_b u_Y-\tfrac12|\nabla u|^2
\]
on the graph by the two differentiated zero-trace identities. This removes any growth from the drift at very large $r$. The multiplied pressure has the required bound too.
Together with \eqref{eq:Perrors} this gives the residual estimate.
In the core \eqref{eq:coredata} gives the collar bound, and \eqref{Kheight} is already proved. In the exterior with $\rho\le1$ the constant missing from a potential comparison has zero velocity. By \eqref{history} and \eqref{eq:outerhalf}, graph and scaled gradient differences satisfy
\begin{align*}
 |\eta_a-\eta_*|&\lesssim r^{-1/2}(\sqrt\rho+r^{-3/2})\lesssim S,\\
 |\nabla f_a-\nabla f_*|&\lesssim r^{-1}(\sqrt\rho+r^{-3/2})
                              +\delta^{.60}W/r\lesssim S/\sqrt r .
\end{align*}
In the second bound use $Z_{\eta_a}(\ell,s)$ and $Z_{\eta_*}(\ell,s)$ at common $(\ell,s)$ as in \eqref{eq:gradientcollar}. Here $r\gtrsim\delta^{-2/5}$. For $\rho\ge1$ compare both fields with the wedge, gaining $r^{-1/2}\lesssim S$ on the height and $r^{-1}\lesssim S/\sqrt r$ on velocity. For $r\asymp r_m$ the same estimates follow from Lemma~\ref{Pmatch}. All fixed derivatives in $x$ and on scaled shells obey these bounds.

These are the height and collar bounds of Definition~\ref{Kinputs}. Apply \eqref{KboundaryA} to the first repaired field. The cancellation in $(X\partial_X-1/2)B_{\rm st}$ and the bounds above give the coefficient estimate of \eqref{Kv0a0}.
\end{proof}

\begin{defn}[The weighted residual]\label{Pspaces}
Fix the reference $(\eta_a,f_a)$ of Proposition~\ref{Pbasebounds}. For $U=(F_a,u)$ as in Definition~\ref{Kfixed}, set
\begin{equation}\label{eq:trialres}
 \mathfrak R(U)=b\Phi_a(U),\qquad \FF=-\mathrm D\mathfrak R(0),
\end{equation}
using the harmonic potential of Proposition~\ref{Kfirst}. Thus $\FF$ acts by \eqref{Plinear} at $U=0$ with the input and output changes equal to the identity. Let $p\in\R$. Write $\Y_p$ for the space of smooth $G:[X_0,\infty)\times\R\to\R^2$ satisfying, for all integers $j,k\ge0$,
\begin{equation}\label{eq:Yp}
 |\dx^jD^k G|\le C_{jk}\delta^p(1+\rho)^{-7/8},
 \qquad \rho=\e^{s-T},
\end{equation}
where $D=\partial_\ell$, $T$ is defined in \eqref{eq:Tx} and $s=|\ell|-\tfrac23\log2$ as in \eqref{eq:logend}, smoothed on $|\ell|<1$ when used as a weight. The constants are independent of $x,\ell$. Replacing pointwise bounds by $L^2$ bounds on unit $\ell$ intervals gives the same space by one-dimensional Sobolev embedding. The estimates below are for fixed $p$ and each output order may spend a different finite number of input derivatives.
\end{defn}

\begin{lem}[Quadratic bound before summation]\label{Pvar}
For $U$ and directions $v,w$ as in Definition~\ref{Kfixed}, with $U$ sufficiently small at low orders in \eqref{eq:KZm},
\begin{equation}\label{Pquadratic}
 |bD^2\Phi_a(U)[v,w]|\lesssim r^{-1} Z_m(v) Z_m(w),
\end{equation}
with any fixed number of derivatives, increasing $m$ and the number of fixed background bounds as needed.
\end{lem}
\begin{proof}
By Proposition~\ref{Pbasebounds}, the fixed-order hypotheses in Propositions~\ref{Kfirst}, \ref{Ksecond} and~\ref{Kquadratic} hold throughout a sufficiently small low-order segment. In particular \eqref{Kfirstvar} and \eqref{Ksecondvar} use square-summable direction norms, and \eqref{Kquad} gives \eqref{Pquadratic}.
\end{proof}

\begin{prop}[Improvement of one linear error]\label{trialprop}
\resultnav{Proposition \thethm. Improvement of one linear error}
For every $p\ge .60$ one can take $X_0$ sufficiently large so that there is a real linear operator $\mathcal G_p:\Y_p\to\Y_{p-.05}$ satisfying
\begin{equation}\label{eq:trialraise}
 G\in\Y_p\quad\Longrightarrow\quad
 \mathcal G_pG\in\Y_{p-.05},\qquad \FF\mathcal G_pG-G\in\Y_{p+.04}.
\end{equation}
\end{prop}
The \hyperref[pf:trialprop]{proof} of Proposition~\ref{trialprop} combines two approximate inverses, one for each summand in the following decomposition.
\begin{defn}[The two parts of the source]\label{Psources}
Let $G\in\Y_p$ and fix $\theta\in C^\infty(\R;[0,1])$ equal to one on $(-\infty,-1]$ and zero on $[1,\infty)$. On both ends define
\begin{equation}\label{eq:splitG}
 G^i=\theta(s-T/2)G,\qquad G^o=(1-\theta(s-T/2))G,
\end{equation}
with $G^i=G$ in the bounded middle. The superscripts $i,o$ label the two summands. For the subsequent joining of solutions let $s_*=3T/4$ for $G^i$ and $s_*=T/4$ for $G^o$. Both centers differ from the splitting point $T/2$ in \eqref{eq:splitG}.
\end{defn}

\begin{lem}[Comparison of the linear operators]\label{Pmodels}
For $q\in\R$, replacing $V/\nu,a_0,N_x$ by $1,a_*,N$ in $\FF$ of \eqref{eq:trialres} changes its action on $\Y_q$ by a map into $\Y_{q+.5}$. On $s\le3T/4+O(1)$, removing the time and dilation terms then incurs a local error $O(\delta^{1/8})$ times the local norm one order higher and leaves
\begin{equation}\label{eq:Pinnerop}
 \FF_0(f,u)=(Df+a_*u,\ Du-Nf).
\end{equation}
Here the local norm of order $k$ is the supremum of all $\partial_x^\alpha D^\beta$ derivatives with $\alpha+\beta\le k$ on a unit interval about the point. On $s\ge T/4-O(1)$, replacing $b,h_{\rm b},a_*$ by $\e^{s/2},j,a$ incurs a local error $O(\delta^{3/8})$ in the same sense. After continuation to both complete rays the resulting sector operator on $\delta^{-3/2}V(x,s-T)$ is $\delta^{-3/2}$ times the operator with diagonal \eqref{Pmid}. For the nonlocal comparison let $s_0=-\tfrac23\log2$ and let $v_j(s)$ be the extended first entry on ray $j$ at fixed $x$, equal to the given one on $s\ge s_0$. If $|v_j(s)|\le M_1(1+|s|)$ on $\R$, the additional error in replacing $N$ by the sector normal operator at $s\ge T/4-O(1)$ is $O(M_1\e^{-3s/2})$.
\end{lem}
\begin{proof}
The first estimate follows from \eqref{Ptrialbounds} and \eqref{Kbounds} on unit windows since $7/8<1$.
On $s\le3T/4+O(1)$ omission of the time and dilation terms now costs $O(\delta^{1/8})$ times the local size in one higher order since $Sb\lesssim\e^{(s-T)/2}$.

On $s\ge T/4-O(1)$ Lemma~\ref{chartbounds} bounds the local error by the norm of the pair through one additional derivative times
\[
 C(1+\e^{(s-T)/2})\e^{-3s/2}\lesssim \delta^{3/8}
\]
even arbitrarily far out. In the momentum row $D(-\mu b h_{\rm b})=-\mu b/2$ in the model. Both diagonals therefore become
\[
 j\partial_s+Sb\big(m(3/2-\partial_s)-\dx\big) .
\]
On $(f,u)=\delta^{-3/2} V(x,s-T)$ with $\partial_x$ at fixed $\ell$, this is exactly $\delta^{-3/2}$ times \eqref{Pmid}. Indeed the two terms containing $T'$ cancel, leaving $m-T'=4/x$. Replace $N$ here by $\Nm$ acting on both whole rays in $s$.

For that replacement, decompose the actual trace into even and odd parts in $\ell$. The steady strip symbols are exactly the symbols in Lemma~\ref{sectorrows} on the even and odd extensions. On a single wing this means reflecting through $s=-\frac23\log2$ with the other wing's values. Where both outward arguments lie in the domain, the primary kernels agree. The reflected terms and the missing continued tip below this endpoint are separated. At output $s\ge T/4-O(1)$ the separated kernels are bounded by $C\e^{-3(s+|s'-s_0|)/2}$, and $\int_\R\e^{-3|s'-s_0|/2}|v_j(s')|\dd s'\lesssim M_1$. This gives $O(M_1\e^{-3s/2})$ and the same estimate after differentiation when $M_1$ also bounds the corresponding input derivatives.
\end{proof}

\begin{lem}[The part \texorpdfstring{$G^i$}{near the crest}]\label{Pinside}
Let $p\ge.60$, $G\in\Y_p$ and take $G^i$ from \eqref{eq:splitG}. For each $x$ the equation $\FF_0(f_i,u_i)=G^i$ with \eqref{eq:statchi} has a solution linear in $G^i$. There are smooth real $C_i,J_i$ and complex $B_i$, all functions of $x$, such that on either end
\begin{equation}\label{eq:Pinnerrem}
 f_i=C_i+J_i s+j\re(B_i\e^{\ii\omega s})
       +O(\delta^p \e^{-.4(s-T/2)})\qquad(s\ge T/2+2).
\end{equation}
For every integer $k\ge0$ the norm of the pair in $(\mathcal H^k_{-.02})^2$ is $O_k(\delta^p)$, and $|C_i|+|J_i|+|B_i|=O(\delta^{p-.01})$.
There are smooth real functions $C_o,a_{\rm dil}$ of $x$ and a solution of \eqref{Plabforce} with zero source, chosen linearly in $G^i$, whose leading potential in crest units is
\begin{equation}\label{eq:matchinner}
 \delta^{-3/2} C_o+J_i(s-T)
       +j\re\big((B_i+D_* a_{\rm dil})\e^{\ii\omega s}\big).
\end{equation}
Adding $(\delta^{-3/2}C_o-C_i-TJ_i,0)+a_{\rm dil}(f_D,u_D)$ to the stationary solution makes the four real coefficients in \eqref{eq:Pinnerrem} agree with those in \eqref{eq:matchinner}. Both added coefficients are $O((1+T)\delta^{p-.03})$. For $s\ge 5T/8$ the sector solution in crest units is $O((1+T)\delta^{p-.03}(1+\rho)^{-7/8})$. These estimates include every fixed $\partial_x^n$ and, for the pointwise estimates in $s$, every $\partial_s^k$.
\end{lem}
\begin{proof}
For $G^i$ supported at $s\le T/2+O(1)$ solve $\FF_0(f_i,u_i)=G^i$ with two fixed compact normalizations. Eliminating $u_i$ gives
\[
 \Pz f_i=D(B_s G_1^i)-aG_2^i .
\]
In the growth weight $.02$ the norm is $O(\delta^p)$, since the source has bounded windows and the weight is summable. The two compact functionals in Corollary~\ref{staticorders} fixing the coefficients of $(1,0)$ and $(f_D,u_D)$ give a bounded linear choice. Differentiation commutes with this static choice.

To obtain the four real coefficients $C_i,J_i,\re B_i,\im B_i$, with $B_i\in\C$, in the convention of \eqref{eq:matchline} with $s$ in place of $z$, shift the end inverse to decay $.02$. The weighted right side costs $O(\delta^{p-.01})$ since $s\le T/2+O(1)$ on the source. The differentiated coefficient errors cost $O(\delta^p)$ by their $3/2$ decay and the growth bound. The shift crosses a double pole at zero. Evaluation of the transformed derivative there is continuous with this fixed weight slack. Thus the coefficients are $O(\delta^{p-.01})$. Shifting instead to $.4$ bounds the remainder after the four terms by
\eqref{eq:Pinnerrem}.
The momentum there follows by the first row.

For the wedge set the distributed source to zero and prescribe
\[
 J_o=\delta^{3/2}J_i,\qquad
 B_{\rm given}=\delta^{3/2}\e^{\ii\omega T}B_i .
\]
Use the output exponent $d'=A(p+3/2-.03)$ of Proposition~\ref{Padd}. In core units add $a_{\rm dil}(f_D,u_D)$ and $(\delta^{-3/2}C_o-C_i-TJ_i,0)$. The term $-TJ_i$ accounts for $z=s-T$. This matches all four real coefficients.
Indeed \eqref{eq:matchline} becomes \eqref{eq:matchinner} because $\delta^{p_c}=\delta^{3/2}\e^{\ii\omega T}$. Subtracting the expansion of $(f_i,u_i)$ leaves $\delta^{-3/2}C_o-C_i-TJ_i$ and the leading term of $a_{\rm dil}f_D$ in \eqref{eq:Dstar}. On a source-free portion, the first row recovers the momentum expansion with the same matching, up to coefficients of size $O(\e^{-3s/2})$ and time and drift terms of size $O(\sqrt\rho)$ acting on the profiles. The bounds in Proposition~\ref{Padd} give the stated estimates on the added coefficients and the sector solution after conversion to crest units.
\end{proof}

\begin{lem}[The part \texorpdfstring{$G^o$}{away from the crest}]\label{Poutside}
For $G\in\Y_p$, $p\ge.60$, let $G^o$ be as in \eqref{eq:splitG}. There are linear choices of a solution of $\FF_0(f_i,u_i)=0$ in \eqref{eq:Pinnerop} and a solution of \eqref{Plabforce} with source $\delta^{3/2}G^o(x,z+T)$ in the variables \eqref{eq:midscale}. Their leading potentials agree as in \eqref{eq:matchinner} with $J_i=B_i=0$. In crest units the sector pair is $O(\delta^{p-.03}(1+\rho)^{-7/8})$ for $s\ge T/8$, with remainder $O(\delta^{p-.22}\rho^{.4})$ at the vertex after subtraction of the leading terms.
\end{lem}
\begin{proof}
For $G^o$ supported at $s\ge T/2-O(1)$, use intermediate right side $\delta^{3/2}G^o(x,z+T)$ on each ray. Since $\rho\gtrsim\delta^{1/2}$ on the support, division by $\rho^\eta$ costs at most a factor $C\delta^{-\eta/2}$. Apply Theorem~\ref{Zwindows} twice to the same particular inverse.
\begin{itemize}
 \item Use $\eta=.04$ to bound the actual oscillations, constant and entire pair by the exponent $p+3/2-.02$. Use zero imposed logarithm and $B_{\rm given}=0$. Proposition~\ref{Padd} permits the exponent $p+3/2-.03$.
 \item Use $\eta=.44$ for the particular remainder with bound $O(\rho^{.4}\delta^{p+3/2-.22})$. Add the solution with zero distributed forcing only once, using the better coefficient bound. Its remainder has the required power $.4$.
\end{itemize}
For the core take $a_{\rm dil}(f_D,u_D)$ and $(\delta^{-3/2}C_o,0)$. These have the required end traces. The separate use of the two weights keeps the pair after conversion to crest units $O(\delta^{p-.03})$ on the outer side. Applying the worse remainder bound throughout the source region would waste this property.

More precisely, if the real part of the particular field has coefficient $B_{\rm part}$, the coefficient to be supplied in \eqref{eq:matchline} before adding the term with $a_{\rm dil}$ is $-B_{\rm part}$. Indeed $B_{\rm given}=0$ here specifies the desired total before dilation. The part added with zero distributed forcing has to cancel the known oscillation first. Likewise $C_o$ denotes the resulting total constant. The particular field at the two weights is identical by Theorem~\ref{Zwindows}.
\end{proof}

\begin{lem}[Errors at the two matching radii]\label{Pmismatches}
For each summand of \eqref{eq:splitG}, subtract the sector pair from the corresponding stationary pair in Lemmas~\ref{Pinside} and~\ref{Poutside} after matching and conversion to crest units. For $|s-s_*|\le T/8$ the absolute values of these differences and of each fixed $\partial_x^n\partial_s^k$ derivative are bounded by $C_{nk}(1+T)$ times the respective expressions
\begin{equation}\label{eq:Pmismatches}
\begin{aligned}
 s_*=3T/4:\quad&
 \delta^p\e^{-.4(s-T/2)}
     +\delta^{p-.03}\e^{.4(s-T)}
     +\delta^{p-.03}\e^{-3s/2},\\
 s_*=T/4:\quad&
 \delta^{p-.22}\e^{.4(s-T)}
     +\delta^{p-.03}\e^{-3s/2}.
\end{aligned}
\end{equation}
At the two centers the gains over $p$ are at least $.07$ and $.08$ respectively.
\end{lem}
\begin{proof}
In the first band subtract \eqref{eq:matchinner} from both solutions. The three terms come from \eqref{eq:Pinnerrem}, the sector remainder of order $\rho^{.4}$ in Proposition~\ref{Padd} and the remainder in \eqref{eq:Dstar}. In the second band use the last estimate of Lemma~\ref{Poutside} and \eqref{eq:Dstar}. In either band the first equation gives the same bounds for momentum, since the additional factor $\sqrt\rho$ is bounded by $\rho^{.4}$ there. Inserting the two central values of $s$ proves the last assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{trialprop}]
\leavevmode\MakeLinkTarget*{proof.trialprop}\label{pf:trialprop}%
\resultnav{Proof of Proposition \getrefnumber{trialprop}}
Apply Lemmas~\ref{Pinside} and~\ref{Poutside} to \eqref{eq:splitG}. At each of the two matching radii blend the two solutions by the same cutoff on both arms and sum the resulting pairs to define $\mathcal G_pG$. The distance to the respective supports gives the gains in \eqref{eq:Pmismatches}. The estimates in these lemmas and the growth estimate at weight $.02$ in Lemma~\ref{Pinside} give $\mathcal G_pG\in\Y_{p-.05}$ after absorption of the polynomial in $T$.
The differential commutator with a smooth cutoff of width two costs at most this mismatch times $C(1+Sb)$, uniformly bounded as a multiplier at the joins. The slowest local operator replacement has gain $1/8-.03=.095$. All these estimates apply after any fixed differentiation.
To regard the exterior pair as data on the full $\ell$ line, first substitute $s=|\ell|-\frac23\log2$ on each wing and multiply by a fixed smooth even function zero for $|\ell|\le1$ and one for $|\ell|\ge2$. This continues the two traces smoothly across the middle. The modification is separated from both joins and contributes only to the distant estimates below. Keep the uncut pair for the sector equation itself.

For each summand let $\chi=1-\theta(s-s_*)$ with $\theta$ from Definition~\ref{Psources}. Denote the stationary and extended sector pairs in crest units by $W_i,W_o$. Use $W_i+\chi(W_o-W_i)$ and let $\mathcal G_pG$ be the sum of these two interpolated pairs. Write $V$ for the first entry of $W_o-W_i$ and $K(\ell,\ell')$ for the kernel of $N$. The new term is a commutator with integrand
\[
       K(\ell,\ell')\big(\chi(\ell')-\chi(\ell)\big)V(\ell') .
\]
Near the diagonal subtract the linear part of $\chi(\ell')-\chi(\ell)$ and use the bounded truncated Hilbert transform on an enlarged window. A fixed number of additional derivatives suffices for pointwise and differentiated bounds. Both wings use the same cutoff.

Away from the diagonal the kernels have exponential rate $3/2$. When the cutoff values differ, the radial distance is at least the sum of input and output distances to $s_*$ up to an additive constant. This also bounds the reflected terms. For inputs $|s'-s_*|\le T/8$ the terms with exponent $.4$ in \eqref{eq:Pmismatches} grow away from $s_*$ by at most $\e^{.4|s'-s_*|}$. Summing preserves the gain $.07$. The dilation remainder has a larger exponent but is bounded on the whole band by
\[
 C(1+T)\delta^{p-.03+3/16}
\]
since $s'\ge T/8$. For inputs outside the band the input distance alone gains $\delta^{3/16}$. The continued wedge trace at small radius and the uncut static trace at large radius grow at most linearly in the log coordinate with coefficients $O((1+T)\delta^{p-.03})$. The forced part inside has the smaller growth bound of Lemma~\ref{Pinside}. For outputs past $T$ use the output distance to pay $\e^{(7/8)(s-T)}$. This leaves a summable kernel.

For instance take $d=|s-s_*|$, $d'=|s'-s_*|$ where the cutoff difference is nonzero and the points are separated by at least a fixed amount in log radius. Up to constants the kernel is bounded by $\exp[-3(d+d')/2]$. Multiplying by $(1+\rho)^{7/8}$ costs at most $\e^{7d/8}$. The near-band sum against the first two mismatch profiles is therefore bounded, after removal of $(1+T)\delta^{p+.07}$, by
\[
 C\e^{-5d/8}\sum_{l\ge0}\e^{-(3/2-.4)l}.
\]
The omitted inputs with $d'>T/8$ instead cost at most
$C(1+T)^2\delta^{p-.03+3/16}\e^{-5d/8}$,
by summing $(1+T+d')\e^{-3d'/2}$. These are estimates for separated input windows. On the reflected branch of the kernel the sum of the two radii gives at least the separation used here.

The local derivatives of the cutoff in $x$ cost bounded constants. The differentiated commutator has the same bounds by localization or differentiation of the separated kernels. Polynomial factors in $T$ use strictly less than the available slack after the start is increased. Together with Lemma~\ref{Pmodels} this proves the residual bound in \eqref{eq:trialraise}. The two data pieces add to the original source, with no projected or omitted component.
\end{proof}

\begin{prop}[Finite approximations]\label{Psequence}
\resultnav{Proposition \thethm. Finite approximations}
Keep the fixed reference of \eqref{eq:trialres}. For each $j\ge0$ choose $\mathcal G_{p_j}$ from Proposition~\ref{trialprop} and define real pairs $U_j,V_j$ recursively by
\begin{equation}\label{eq:Psequence}
 U_0=0,\qquad p_j=.60+.04j,\qquad
 V_j=\mathcal G_{p_j}\mathfrak R(U_j),\qquad U_{j+1}=U_j+V_j .
\end{equation}
For each $j$ the terms are defined on a sufficiently late half-line, compatible under restriction, and
\begin{equation}\label{eq:Pfinite}
 \mathfrak R(U_j)\in\Y_{p_j},\qquad V_j\in\Y_{p_j-.05},\qquad
 U_j\in\Y_{.55}.
\end{equation}
\end{prop}
\begin{proof}
Keep the \emph{original} affine reference throughout this step. Write
\[
 \mathfrak R(U)=\mathfrak R(0)-\FF U+\Q(U),\qquad \Q(0)=D\Q(0)=0 .
\]
For $U\in\Y_{.55}$, $\Delta U\in\Y_{p-.05}$, $p\ge.60$, the bound on the second variation in \eqref{Pquadratic} gives
\[
 \Q(U+\Delta U)-\Q(U)\in\Y_{p+.45}.
\]
Indeed $Z_m$ of a field in $\Y_q$ costs at most $C_m(1+T)^{1/2}\delta^q$. There are $O(1+T)$ windows before $\rho=1$ and the remaining sum is geometric. Integrate \eqref{Pquadratic} with directions $\Delta U$ and $U+t\Delta U$ using the fundamental theorem of calculus twice. The slower product is $(1+T)\delta^{p+.50}r^{-1}$. Since $r^{-1}\lesssim W$, the exponent slack $.05$ suffices. Differentiated bounds hold with the same powers. The constants for each finite sum need not be uniform in the number of terms.
Using the exact harmonic field at each step gives
\[
 \mathfrak R(U_{j+1})=(I-\FF\mathcal G_{p_j})\mathfrak R(U_j)+\Q(U_{j+1})-\Q(U_j).
\]
Thus \eqref{Ptrialbounds} and Proposition~\ref{trialprop} give \eqref{eq:Pfinite} by induction.
Fixed choices at earlier steps are restricted to the common tail for each new step. Smallness and ellipticity can be achieved there since the sum is finite. This gives a compatible sequence of smooth functions defined sufficiently late for each index. There is no convergence assumption for the infinite uncut sequence.
\end{proof}

\begin{prop}[One approximate solution at all orders]\label{Pborel}
\resultnav{Proposition \thethm. One approximate solution at all orders}
For the sequence \eqref{eq:Psequence} there are real $X_j\uparrow\infty$ and a smooth cutoff $\vartheta:\R\to[0,1]$, zero on $(-\infty,0]$ and one on $[1,\infty)$, for which
\begin{equation}\label{eq:Psum}
 U_\infty=V_0+\sum_{j\ge1}\vartheta(x-X_j)V_j
\end{equation}
with each summand set to zero below $X_j$, belongs to $\Y_{.55}$ on a fixed half-line and satisfies, for every fixed $J\ge1$,
\begin{equation}\label{Ptail}
 U_\infty-U_J\in\Y_{p_J-.06}
\end{equation}
on a sufficiently late half-line. The graph and harmonic field associated with $U_\infty$ satisfy Definition~\ref{Kinputs} and the coefficient bounds of \eqref{Kv0a0}.
\end{prop}
\begin{proof}
For $j\ge1$ choose increasing $X_j$ with gaps at least two, beyond the start for $V_j$. With $\vartheta$ smooth, zero for negative arguments and one above one, choose the starts so that
\[
 |\dx^aD^b(\vartheta(x-X_j)V_j)|\le 2^{-j}\delta^{p_j-.06}W,
 \qquad a+b\le j .
\]
This is possible since $\delta^{.01}\to0$ and the derivative list is finite at step $j$. Outside the domain of $V_j$ take the cut term to be zero.
The sum in \eqref{eq:Psum} is locally finite. It lies in $\Y_{.55}$ since $p_1-.06=.58$ and higher exponents increase. For \eqref{Ptail} restrict to a half-line where all indices less than $J$ have cutoff one. For each derivative order, separate the finite number of exceptional indices and sum the geometric bound.
Solve the harmonic equation on this graph with its summed trace. Locality in $x$ of the elliptic prescription is important. For sufficiently large $x$, the finite graphs and the summed graph are in a common low neighborhood by the global window summation. The first variation bound in \eqref{Kfirstvar} gives for the velocity change from the original joined graph
\[
 O\big((1+T)^{1/2}\delta^{.55}/r\big).
\]
The height change is $O(\delta^{.55}/\sqrt r)$. Since $(1+T)^{1/2}\e^{-.05T}$ is bounded, the summed graph retains the geometric estimates of Proposition~\ref{Pbasebounds}, including \eqref{Kheight} for the new reference. Thus Propositions~\ref{kernelprop} and~\ref{Ktaylor} apply with this new background and give the $O(S)$ coefficient changes. These conclusions hold on one fixed half-line, since finite initial segments contribute only finite constants at each higher order.
\end{proof}

\begin{thm}[Residual at the new reference]\label{Pflat}
\resultnav{Theorem \thethm. Residual at the new reference}
Let $\bar a$ denote the graph and potential of Proposition~\ref{Pborel}, now taken as affine reference in \eqref{Psource}. Then
\begin{equation}\label{Pflatall}
 \mathfrak E_m^N(\Phi_{\bar a}(0))<\infty\qquad (m,N\ge0),
 \qquad \mathfrak E_m^N(\Phi_{\bar a}(0))\longrightarrow0\quad (X_0\to\infty).
\end{equation}
\end{thm}
\begin{proof}
For $V\in\Y_q$ with $q\ge.54$ the unmultiplied linear expression $b^{-1}\FF V$ has $\sqrt b$-weighted spatial $L^2(\dd \ell)$ norm $O(\delta^q)$ at any fixed mixed order. The static terms use summability of $b^{-1/2}$ in squared windows and preservation of $W$ by \eqref{Kbounds}. The time and drift terms cost at most
\[
 S\left(\sum_{i\ge0}\e^{i/2}
                (1+\e^{i-T})^{-7/4}\right)^{1/2}
             \lesssim S\delta^{-1/4}=\delta^{1/4}.
\]
This calculation uses the unmultiplied equation. The factor $Sb$ on its own grows like $\sqrt\rho$ at infinity and does not preserve the weight in \eqref{eq:Yp}.

Apply this estimate to \eqref{Ptail}, add the finite residual $b^{-1}\mathfrak R(U_J)$ and integrate the second variation as in Proposition~\ref{Psequence}. The result is $O(\delta^{p_J-.06})$ with the weight $\sqrt b$ and all fixed derivatives. Taking $J$ arbitrarily large proves the decay at every order in \eqref{Pflatall} since $\sigma\asymp S^{-1}$. On an earlier bounded interval of $x$ the same weighted spatial norms are finite by the estimates for the finite sum and its cutoffs.
In particular, for $q=p_J-.06$ a sufficient late bound at fixed differentiated order for the weighted spatial norm of the residual before the last change of row is
\[
 C_J\big(\delta^{p_J}+\delta^q(1+\delta^{1/4})
                  +(1+T)\delta^{q+.55}\big).
\]
The three terms come from the finite residual, the linear tail and the integrated second variation, respectively. In the last term the spatial factor after removing $b$ and inserting $\sqrt b$ is $O(r^{-1}b^{-1/2})$, square summable. Given a prescribed time power $N$ choose $J$ with $2q>N$. The last bound multiplied by $\sigma^N$ tends to zero, also uniformly on later restrictions. The choice of $J$ concerns the estimate alone. It leaves the summed trace and graph unchanged.
The change of reference is exactly
\begin{equation}\label{eq:Pchanged}
 \Phi_{\bar a}(0)=\big(\Phi_{a,1}(U_\infty)
              -(\bar B-B_a)\Phi_{a,2}(U_\infty)/\nu,\quad
                            \Phi_{a,2}(U_\infty)\big).
\end{equation}
The multiplier $(\bar B-B_a)/\nu$ and its derivatives are bounded by Proposition~\ref{Pborel}. This proves \eqref{Pflatall}, taking one additional weight for the limit.
\end{proof}
\section{The linear inverse and the adjoint estimate}\label{ch:linear}
\subsection{The two signs and the weak solution}\label{Dstatement}
\begin{defn}[Solution and source norms]\label{linspaces}
In units $\tau_0=g=1$ use \eqref{scales}, \eqref{eq:clockunits} and \eqref{eq:chart}. All derivatives refer to the fixed coordinates $(x,\ell)$ unless otherwise indicated. Fix $P_0>4$. For an integer $s\ge0$ and a smooth real pair $f:[X_0,\infty)\times\R\to\R^2$ define solution and source norms, respectively, using \eqref{eq:Kgrades},
\begin{equation}\label{eq:Dnorms}
 |f|_s=\mathfrak E^{P_0}_{s+12}(f),\quad [f]_s=\mathfrak E^{P_0+2}_{s+12}(f).
\end{equation}
We write $D=\partial_\ell$ and $D\Phi$ for the differential of $\Phi$. In \eqref{eq:Dnorms} the source is the pair in \eqref{Psource} before multiplication by $-b$.
\end{defn}

\begin{thm}[Linear right inverse]\label{inversetheorem}
\resultnav{Theorem \thethm. Linear right inverse}
Let $\bar a$ be the reference of Theorem~\ref{Pflat}, $\Phi=\Phi_{\bar a}$ as in \eqref{Psource} and $r_*=128$. There exist $P_0>4$, $X_{\rm low}$ and $c_{\rm low}>0$ with the following property. For $X_0\ge X_{\rm low}+1$ let $u_0,g:[X_0,\infty)\times\R\to\R^2$ be smooth. Here $u_0$ is the full pair of affine variables of \eqref{eq:affine} at the point of linearization and $g$ is prescribed. Assume
\begin{equation}\label{eq:Dinputs}
 |u_0|_{r_*}\le c_{\rm low},\qquad
 |u_0|_s+[g]_s<\infty\quad\text{for every integer }s\ge0 .
\end{equation}
Then there is a smooth $z:[X_0,\infty)\times\R\to\R^2$, depending real linearly on $g$ at fixed $u_0$, such that simultaneously for all integers $s\ge0$,
\begin{equation}\label{Dtarget}
 D\Phi(u_0)z=g,\qquad
 |z|_s\le C_s\{[g]_{s+r_*}+(1+|u_0|_{s+r_*})[g]_{r_*}\}.
\end{equation}
More precisely, the same choice satisfies
\begin{equation}\label{Ksharpinverse}
 |z|_s\le C_s\big([g]_{s+3}+(1+|u_0|_{s+103})\mathfrak E^{P_0+2}_0(g)\big).
\end{equation}
The constants may depend on $s$ and the fixed reference. The starting threshold and the smallness requirement are independent of $s$ and of higher norms.
\end{thm}
We complete the \hyperref[pf:inversetheorem]{proof} of Theorem~\ref{inversetheorem} at the end of \S\ref{ch:propagation}. The choice in \eqref{Dtarget} need only be linear in $g$ for a fixed $u_0$.
The inverse imposes no initial trace. It solves in the class with the indicated decay as $x\to\infty$ and at both spatial ends. Its harmonic part uses the finite Dirichlet integral for differences. In the proof we extend the datum and perturbation to $[X_0-1,X_0]$ and then restrict the solution to $x\ge X_0$.

\begin{defn}[Conjugation in time]\label{Dsigns}
Use \eqref{eq:triangular} at $U=u_0$ to change the increment $z=(F_a',u')$ to $(F,u')$ and the source $g$ to $g^\natural$. In this section write $u=u'$ and reserve $U$ for the new weighted pair below. Fix $d>0$ and define $r(x,\ell)=S(x)b(\ell)>0$. With $f_{YY}$ evaluated on the current boundary let
\begin{equation}\label{eq:Dconj}
\begin{aligned}
 v_{\rm b}&=V/\nu,\quad a_0=b(A_v-Kf_{YY})/\nu,\quad
 c=v_{\rm b}-mrh_{\rm b},\quad N_x=X_\ell G_\eta,\\
 \Omega&=\e^{dx}S^3,\qquad U=\Omega(F,u),\qquad G=-\Omega b g^\natural .
\end{aligned}
\end{equation}
On two-component fields let $J(F,u)=(u,-F)$ and put $P=L_+$, $Q=L_-$, where
\begin{equation}\label{eq:Dmatrix}
 L_\epsilon=\begin{pmatrix}
 cD-r\dx+(\epsilon d+e_\epsilon)r & a_0\\
 -N_x &D(c\,\cdot)-r\dx+(\epsilon d+e_\epsilon+m/2)r
 \end{pmatrix},\qquad \epsilon=+1,-1.
\end{equation}
Here $e_+(x)=6/x$ and $e_-(x)=-8/x$. We take formal adjoints on compactly supported smooth pairs with the $L^2(\dd x\,\dd\ell)$ pairing. We may complexify the real equations.
\end{defn}

\begin{lem}\label{Doperator}
The equation $D\Phi(u_0)z=g$ becomes $PU=G$ under \eqref{eq:triangular} and \eqref{eq:Dconj}. One has $Q=-JP^*J^{-1}$. The coefficients satisfy \eqref{Kv0a0} and, for $j=\sgn\ell$ and $s=|\ell|-\tfrac23\log 2$,
\begin{equation}\label{eq:Dends}
  D\log b=j/2+O(\e^{-3s/2}),\quad
  h_{\rm b}=j+O(\e^{-3s/2}),\quad a_*=\sqrt3/2+O(\e^{-3s/2}),
\end{equation}
as $s\to\infty$, with the same order after $D^k$ for every integer $k\ge0$.
\end{lem}
\begin{proof}
The second row before multiplication is
\[
 \nu\delta K=S\dx u-b^{-1}D(cu)-2\mu u+b^{-1}N_x F.
\]
Multiplying both rows by $-b$ and conjugating by $\Omega$ gives \eqref{eq:Dmatrix} for $\epsilon=+1$ by \eqref{Plinear}.
Indeed, with $'=\partial_x$, $3m/2+\Omega'/\Omega=d+6/x$ and
$-d-6/x-m/2-r_x/r=-d-8/x$. Thus $e_+=6/x$, $e_-=-8/x$. The normal derivative is symmetric with the indicated density. Keeping $\partial_x r$ in the adjoint is essential.
Proposition~\ref{Ktaylor} gives \eqref{Kv0a0}, and Lemma~\ref{chartbounds} gives \eqref{eq:Dends} since \eqref{eq:Z} has no constant translation term.
\end{proof}

\begin{defn}[Weak norms]\label{Dweak}
For an initial reciprocal time $X$ in the interval of definition of the coefficients put $I_X=(X,\infty)$. In this section $X$ denotes this endpoint when used in $x>X$. Define the positive functions of $(x,\ell)$
\begin{equation}\label{eq:weakweights}
 \eta_0=\tfrac13,\qquad R=\frac r{1+r},\qquad p_r=R^{\eta_0},\qquad
 w=p_r\sqrt{1+r}.
\end{equation}
For $\epsilon=\pm1$ let $\chi_\epsilon$ select the end $-\epsilon\ell\ge4$. More precisely set
\[
 a_{\rm cut}(t)=\begin{cases}\exp(-1/t),&t>0,\\0,&t\le0,\end{cases}
 \qquad
 \chi_\epsilon(\ell)=\frac{a_{\rm cut}(t)}{a_{\rm cut}(t)+a_{\rm cut}(1-t)},\qquad t=-\epsilon\ell-3 .
\]
Let $i,k\in\R$ and let $q_1:I_X\times\R\to(0,\infty)$ be smooth. For pairs $Z$ of distributions define spaces by finiteness of the norms
\begin{equation}\label{eq:weakspaces}
\begin{aligned}
 \mathcal H_k&=H^{k+1/2}_\ell\times H^k_\ell,\qquad
 \|Z\|_{Z_i(q_1)}=\|q_1Z\|_{L^2_x H_\ell^i},\\
 \|Z\|_{\mathcal B_\epsilon(q_1)}^2&=\|q_1Z\|_{L^2_x\mathcal H_{-1}}^2+
                 \|q_1\chi_\epsilon Z\|_{L^2_x\mathcal H_0}^2,\\
 \mathcal V_\epsilon&=\mathcal B_\epsilon(w),\qquad \mathcal V=\mathcal V_+ .
\end{aligned}
\end{equation}
Here $L^2_x=L^2(I_X)$ unless another interval is specified, $H^k_\ell=H^k(\R)$, and $Z_i$ uses order $i$ in both entries. The order $k+1/2$ in $\mathcal H_k$ is for the first entry.
\end{defn}

\begin{thm}[Adjoint estimate]\label{adjointthm}
\resultnav{Theorem \thethm. Adjoint estimate}
Use $Q$ from \eqref{eq:Dmatrix} with a background as in \eqref{eq:Dinputs} on $I_X$. For all sufficiently large $d$ and then $X$ sufficiently large depending on $d$ and the fixed low bounds, every $Z\in C_c^\infty(I_X\times\R;\C^2)$ satisfies
\begin{equation}\label{Dadj}
 \|Z\|_{\mathcal V_-}\le C\|QZ\|_{\mathcal B_-(1/w)}.
\end{equation}
\end{thm}

The \hyperref[pf:adjointthm]{proof} of Theorem~\ref{adjointthm} combines Lemma~\ref{signedlemma}, the estimates in \S\ref{Rescape} and a limiting argument in \S\ref{ch:adjoint}.
\begin{lem}[Weak solution by transposition]\label{transposition}
\resultnav{Lemma \thethm. Weak solution by transposition}
Under \eqref{Dadj}, for each real $G\in Z_1(1/w)$ there is a real pair $U\in\mathcal V$, linear in $G$, solving $PU=G$ in distributions on $I_X\times\R$ with
\begin{equation}\label{eq:transposition}
 \|U\|_{\mathcal V}\le C\|G\|_{Z_1(1/w)}.
\end{equation}
\end{lem}
\begin{proof}
Embed $\mathcal B_-(1/w)$ isometrically in $L^2_x(\mathcal H_{-1}\oplus\mathcal H_0)$ by $F\mapsto (F/w,\chi_- F/w)$. On the image of $F=QZ$ for compact tests define the functional
\[
 F\longmapsto -\iint G^t JZ\,\dd x\,\dd\ell .
\]
Pairing $G/w$ with $J(wZ)$ and using \eqref{Dadj} bounds its norm by $C\|G\|_{Z_1(1/w)}$. Extend it by continuity to the closure and by zero on the orthogonal complement. The representing dual vector has entries
\[
 Y_1\in L^2_x(H^{1/2}\times H^1),\qquad
 Y_2\in L^2_x(H^{-1/2}\times L^2).
\]
Put $wU=J(Y_1+\chi_- Y_2)$. Both terms belong to $L^2_x\mathcal H_{-1}$ after interchange, and $\chi_+wU=\chi_+JY_1$ belongs to $L^2_x\mathcal H_0$ since $\chi_+\chi_-=0$. This proves \eqref{eq:transposition} with a choice linear in $G$. By Lemma~\ref{Doperator}, $P^*J=-JQ$, so for every compact test
\[
  \langle PU,JZ\rangle=-\langle U,JQZ\rangle=\langle G,JZ\rangle .
\]
This proves the distributional equation without any integration by parts across the initial time.
\end{proof}

\begin{lem}[Exponential weights and Bessel powers]\label{Dlocal}
Let $\Lambda$ have Fourier symbol $(100+\xi^2)^{1/2}$ in $\ell$. Take $\psi\in C_c^\infty(\R)$ such that $\psi_i(\ell)=\psi(\ell-i)$, $i\in\mathbb Z$, form a partition of unity. Let $q:I_X\times\R\to(0,\infty)$ be smooth and satisfy
\[
 \sup_{x,\ell}|\partial_\ell^j\log q(x,\ell)|<\infty\quad(j\ge1),\qquad
 \frac{q(x,\ell)}{q(x,\ell')}\lesssim \e^{2|\ell-\ell'|}.
\]
For $f\in C_c^\infty(\R)$ and $h_1\in\R$,
\begin{equation}\label{eq:Dlocal}
 \|q\Lambda^{h_1} f\|_2^2\asymp\|qf\|_{H^{h_1}}^2
       \asymp\sum_i q(x,i)^2\|\psi_i f\|_{H^{h_1}}^2 .
\end{equation}
The constants are uniform in $x$. At $|\ell-\ell'|\ge1$ the kernel of $\Lambda^{h_1}$ and each fixed derivative are $O(\e^{-5|\ell-\ell'|})$.
\end{lem}
\begin{proof}
On neighboring windows both $q/q(x,i)$ and its reciprocal have bounded derivatives. The unweighted localization follows at integer orders by Leibniz' rule and bounded overlap, then by duality and interpolation, using a second partition equal to one on the first supports for reconstruction. For the kernel estimate, differentiate the symbol of the chosen derivative sufficiently many times for absolute integrability, then move the integration line to $\im\xi=\pm5$ inside $|\im\xi|<10$. Summation gives the upper estimate, and applying it with the inverse power in the reverse mapping gives the lower estimate. All comparisons are uniform in $x$.
\end{proof}

\begin{lem}[Signed spatial estimate]\label{signedlemma}
For $\epsilon=\pm1$, $d$ sufficiently large and then $X$ sufficiently large under the low bounds of \eqref{eq:Dinputs}, every $Z\in C_c^\infty(I_X\times\R;\C^2)$ satisfies
\begin{equation}\label{Dsigned}
 \|Z\|_{\mathcal V_\epsilon}\lesssim
 \|L_\epsilon Z/(1+r)\|_{\mathcal V_\epsilon}+\|Z\|_{Z_{-6}(p_r)} .
\end{equation}
\end{lem}
\begin{proof}
The source norm is bounded by the $\mathcal B_\epsilon(1/w)$ norm since $w/(1+r)=p_r^2/w$ and $p_r^2$ has bounded fixed derivatives. The distinction is important on the core where their ratio tends to zero. Divide by $r$ before applying $\Lambda^{h_i}$, $\Lambda=(100-D^2)^{1/2}$, $h_i=k+1/2,k$ in the two entries. Use $k=-1$ globally and $k=0$ on $\chi_\epsilon Z$. Multiply the second transformed entry by $\sqrt{a_0}$. Pair with the transformed field times $\epsilon r p_r^2 M_0$, where $M_0:\R\to(0,\infty)$ is a smooth weight in $\ell$, bounded above and below by positive constants and constant on each end. This weight will depend on $\epsilon$.
We use Lemma~\ref{Dlocal} for $p_r,w$ and the products with powers of $r$ occurring in the calculation.
Here is the operator calculation. Put $\gamma=\sqrt{a_0}$, $L=\Lambda^{1/2}$, $T_k=\operatorname{diag}(\Lambda^{k+1/2},\gamma\Lambda^k)$, $z=T_k Z$ and $H=cD-r\partial_x$. Then
\begin{equation}\label{eq:Dsym}
\begin{aligned}
 r T_k(r^{-1}L_\epsilon Z)&=H z+\gamma JLz+
       \operatorname{diag}(\lambda_1,\lambda_2)z+\mathcal R_k Z,\\
 \lambda_i&=(\epsilon d+e_\epsilon)r+h_i(Dc-c\beta)
      +\mathbf1_{i=2}(Dc+mr/2-H\log\gamma),\\
 \|p_r\mathcal R_k Z\|_2&\le C\|p_r Z\|_{L^2_x\mathcal H_{k-1/2}},
 \qquad (h_1,h_2)=(k+1/2,k),\quad\beta=D\log b .
\end{aligned}
\end{equation}
For instance the two off-diagonal errors, with $Z=(f,u)$, are
\begin{align*}
 &r[\Lambda^{k+1/2},a_0/r]u-\gamma[L,\gamma]\Lambda^k u,\\
 &-\gamma\Lambda^k(N_x-\Lambda)f-r\gamma[\Lambda^k,r^{-1}]N_xf .
\end{align*}
Their orders on the respective inputs are at most $k-1/2$ and $k$. Locally $N_x-\Lambda$ has order at most zero, by subtraction of the identical order-one part. At distance at least one use the localized bounds of Corollary~\ref{Kops} and the exponential estimate of Lemma~\ref{Dlocal}. The full multiplier $|D|$ taken separately need not admit exponential weights. On pairing the skew part $\gamma JL$ only the commutator of $L$ with $p_r^2M_0\gamma$ remains, with a factor $1/2$ and $J$. It has order $-1/2$ and costs one $p_r$ on each field. We give the bounds for the remainders and the terms on $\chi_\epsilon Z$ below.

Thus the spatial multiplier commutator in entry $i$ contributes $h_i(Dc-c\beta)$. The transport contributes
\[
 -Dc/2-c(\eta_0\beta/(1+r)+D\log M_0/2)+r_x/2+r\dx\log p_r.
\]
The momentum term adds $Dc+mr/2-(cD-r\dx)\log\sqrt{a_0}$. After signing, the main scalar coefficient in units $p_r^2 M_0$ is therefore
\[
  dr-\epsilon\big((h_i+\eta_0)\beta+D\log M_0/2+
             \mathbf1_{\rm mom}D\log\sqrt{a_*}\big)+O_{M_0}(r).
\]
The limiting constants on the assigned ends, apart from the $r$ terms, are $(1/12,1/3)$ on $j=\epsilon$ and $(5/12,1/6)$ on $j=-\epsilon$. Both entries have the needed sign. Use $-\epsilon D\log M_0$ to dominate the compact interval and then choose $d$ large. Where $\chi_\epsilon=1$, any negative contribution of order $k=-1$ without a factor $r$ is controlled by interpolation between $\mathcal H_0$ and $H^{-6}$ on both entries.

Here are the integrations behind this comparison. With $A=r p_r^2M_0$, the real part of the paired transport of a transformed component $z$ is
\[
 \re\iint A\bar z\big((c/r)D-\partial_x\big)z
   =\tfrac12\iint\{\partial_x A-D(cA/r)\}|z|^2 .
\]
There are no endpoint terms by compact support in time and the decay of the spatial multipliers. Since $D\log p_r=\eta_0\beta/(1+r)$, expansion gives the displayed transport coefficient. The commutator with $\Lambda^{h_i}$ has leading symbol $h_i D(c/r)\xi^2/(100+\xi^2)$ after division by the same Bessel power. Replacing the fraction by one has an error of order $-2$. In the second component commuting $\sqrt{a_0}$ through the transport contributes $-(cD-r\partial_x)\log\sqrt{a_0}$ in the indicated units. We use
\[
 |c-1|+|Dc|=O(r),\qquad (Dc)/r+m/2=(Dv_{\rm b})/r-m(\beta h_{\rm b}+Dh_{\rm b}-1/2).
\]
Choose $-\epsilon D\log M_0$ nonnegative, large on the fixed interval containing the cutoffs, then taper to zero where the end inequalities already hold. On the end $\chi_\epsilon=1$ the interpolation below uses $s=1/2,0$ respectively and $\theta=1$. On the opposite end $\chi_\epsilon Z$ vanishes before application of the Bessel powers, so its contribution there is smoothing. All terms bounded by $C_{M_0}r$ are absorbed by first fixing $M_0$ and then taking $d>2C_{M_0}+1$.
Off the diagonal of the system, the transformed principal parts are $\pm r^{-1}\sqrt{a_0}\Lambda^{1/2}$. Commuting the scalar during pairing leaves relative order $-1/2$. For the diagonal, the remainder after subtracting the first symbol derivative gains one order. Indeed, for either exponent $h=h_i$ and a localized smooth coefficient of Fourier variable $\zeta$, Taylor's formula with the large-$\zeta$ region estimated directly costs at most $C_h\br{\zeta}^{|h|+4}\br{\xi}^{h-2}$ before the final derivative. Positive spatial derivatives of $c/r$ and of $Dc/r+m/2$ are $O(1/r)$. This uses the decay of $h_{\rm b}-j$. Thus these errors cost $p_r$, without the growing factor $\sqrt{1+r}$, and interpolate. Separated Bessel kernels decay at least as $\e^{-5|\ell-\ell'|}$. For the smooth part of $N_x$ the weight ratio costs radial exponent $\eta_0/2<1$.

For $\chi=\chi_\epsilon$ the additional source is exactly
\[
 L_\epsilon(\chi Z)-\chi L_\epsilon Z
       = c\chi' Z-(0,[N_x,\chi]f).
\]
In the properly truncated finite part kernel expand $\chi(\ell)-\chi(\ell')$ to first order at $\ell'$. The first term acts on $\chi'f$ by a truncated principal value kernel of order zero. Its multiplier is bounded by the uniform bound on the sine integral. The remainder is smooth across the diagonal by Taylor's integral formula. The other smooth blocks of \eqref{Kbounds} already map $H^{-6}$ into the required local order with weight $p_r$. Since the output from this commutator is in the second row, $k=0$ requires just $L^2$. For $0<a<1/10$ let $\psi$ be a smooth cutoff supported where $|-\epsilon\ell-3|<2a$, equal to one where $|-\epsilon\ell-3|\le a$, obtained by dilation of a fixed cutoff. Then
\[
 \|\psi\chi'f\|_2^2
  \le \|\chi f\|_{H^{1/2}}\|((\psi\chi')^2/\chi) f\|_{H^{-1/2}} .
\]
The quotient in the last norm is extended by zero on $\{\chi=0\}$. The estimate also holds with $p_r f$ in place of $f$. The multiplier tends to zero in $C^2$ by flatness, even with the derivatives of the cutoff at scale $a$. Elsewhere use compact interpolation.

For the transport cutoff the second entry contributes a nonpositive term since $\epsilon c\chi\chi'\le0$ at late starts. In the first entry write
\[
 A_1=S^{-1-2\eta_0} L A L,\quad b_1=\epsilon\chi,\quad
 b_2=S(c/r)\chi',\quad b_3=\sqrt{-b_1b_2}.
\]
The term to bound from above at a fixed time is $S^{2\eta_0}\re\langle b_1 f,A_1 b_2 f\rangle$. For real multipliers and self-adjoint $A_1$ use
\[
 b_1 A_1 b_2+b_2 A_1 b_1
 =b_1b_2 A_1+A_1 b_1b_2-[b_1,[b_2,A_1]] .
\]
Apply this twice. The symmetric part of $b_1A_1 b_2$ equals
\begin{equation}\label{eq:Ddouble}
 -b_3 A_1 b_3-\tfrac12[b_1,[b_2,A_1]]
              -\tfrac12[b_3,[b_3,A_1]] .
\end{equation}
The first term is nonpositive. Both double commutators map $H^{-1/2}$ to $H^{1/2}$ locally. Indeed $[b_j,L]$ and $[b_i,[b_j,L]]$ have orders $-1/2$ and $-3/2$ by one and two Fourier differences. Expanding through the two factors $L$ gives order $-1$ in every product. The middle coefficient
\[
 S^{-1-2\eta_0} A=b^{1+2\eta_0}(1+r)^{-2\eta_0}M_0
\]
is bounded with derivatives on fixed compact sets and grows at most like $C\e^{5|\ell|/6}$ elsewhere.

For precision split the kernel of this last calculation into pairs at distance less than $a$ and pairs separated by at least $a/2$, using smooth cutoffs. The separated kernel and the part of the middle coefficient outside an enlarged neighborhood in a local calculation are smoothing. Indeed at least one of the two arguments of a nonzero double commutator kernel lies in the transition of $\chi$, and the two separated Bessel tails absorb the growth of the middle coefficient. If one Bessel argument is close to the diagonal, let that factor act on the smooth other kernel there. The bound for these terms is $C_a\|p_r f\|_{H^{-6}}^2$ after restoring $S^{2\eta_0}$, since $p_r\gtrsim S^{\eta_0}$. For close pairs meeting the strip of width $2a$ about the zero edge, localize all three multipliers to a strip of width $5a$. Every fixed derivative tends to zero faster than any power of $a$ by the explicit exponential profile, including for $b_3$. Thus the local bound for the double commutators is $o(1)\|p_r f\|_{H^{-1/2}}^2$. One can equivalently insert spatial cutoffs on both sides, putting the omitted separated pairs into the preceding estimate. Every remaining close pair with a nonzero contribution lies where $\chi$ is bounded below by a positive constant depending on $a$. There one interpolates between $H^{1/2}$ and $H^{-6}$ for the first entry.

For any local order $s$ occurring here and $0<\theta<s+6$ we use
\[
 \|v\|_{H^{s-\theta}}\le
   \varepsilon\|v\|_{H^s}+C_\varepsilon\|v\|_{H^{-6}},
\]
by splitting at a large Fourier radius. Apply this to each localized $p_r$-weighted input, summing squares. The weights on neighboring windows are comparable with bounded relative derivatives, and the separated estimates sum by the geometric series. On the edge strip first make the double commutator bound and the $\chi'$ multiplier arbitrarily small. On the remaining transition $\chi$ is bounded below wherever we use the $\mathcal H_0$ term of \eqref{eq:weakspaces}. Consequently, writing $E=\|Z\|_{\mathcal V_\epsilon}$, $O=\|Z\|_{Z_{-6}(p_r)}$ and $F=L_\epsilon Z$, the summed inequality has the form
\[
 c_1 E^2\le C E\,\|F/(1+r)\|_{\mathcal V_\epsilon}
                    +\varepsilon E^2+C_\varepsilon O^2 .
\]
Indeed the source pairs with $p_r^2$ after division by $r$, and $w^2/(1+r)=p_r^2$. Multiplication by $r^{\pm1}$ through the localized powers is controlled by their bounded relative derivatives and the separated Bessel bounds. Take $\varepsilon<c_1/2$ and use the square inequality to obtain \eqref{Dsigned}.
\end{proof}

\begin{cor}[Increasing time cutoffs]\label{Dcut}
With $d,X$ as in Lemma~\ref{signedlemma}, suppose $Z,DZ,\partial_x Z\in\mathcal V$ and let $G=PZ$. For every bounded nondecreasing smooth $\rho:I_X\to[0,\infty)$ with bounded derivative and vanishing near $X$,
\begin{equation}\label{eq:Dcut}
 \|\rho Z\|_{\mathcal V}\lesssim
 \|\rho G/(1+r)\|_{\mathcal V}+\|\rho Z\|_{Z_{-6}(p_r)} .
\end{equation}
\end{cor}
\begin{proof}
For a compact smooth field apply the proof of Lemma~\ref{signedlemma} with $\epsilon=+1$ to $\rho Z$. In $P(\rho Z)=\rho G-r\rho'Z$ the last term contributes the integral of a nonpositive square with factor $\rho\rho'$, since $\rho$ commutes with the spatial transformations. Dropping this term gives \eqref{eq:Dcut}.

For the passage to the limit, $P/(1+r)$ maps the stated space with its three norms continuously into $\mathcal V$. In fact the transport coefficients after division are bounded multipliers. For $N_x$ use the local order-one estimate on $Z$ and $\chi_+ Z$ and the order-zero commutator with $\chi_+$. Here the one-derivative bounds on $Z$ give $wZ\in L^2_x\mathcal H_0$, so they also control the term $w\chi_+' Z$ in the differentiated product. The separated kernels sum by \eqref{Kbounds}.

After cutting off where $\rho=0$, truncate at infinity in both variables with uniformly bounded derivatives. The errors tend to zero in the three norms by the localized bounds of Lemma~\ref{Dlocal} and square summability. On compact sets one can then mollify in both variables. Indeed for a smooth compactly supported mollifier $M_\tau$ the commutator $[\chi_+,M_\tau]$ is uniformly bounded from $L^2_x H^s_\ell$ to $L^2_x H^{s+1}_\ell$ for $s=-1,-1/2$. The difference of the two cutoff values cancels the inverse length in one derivative of the kernel, giving the endpoint bounds by integration and duality, then interpolation. The commutator tends to zero there by density of smooth inputs. Apply this to each of $Z,DZ,\partial_xZ$. This proves \eqref{eq:Dcut} by approximation.
\end{proof}
\subsection{Estimates for the stationary operator at real frequencies}\label{Rescape}
\begin{defn}[Spatial norms]\label{Rnotation}
In this subsection $\eta=\eta_0=1/3$ and the fields $Z=(f,u)$ are pairs of complex distributions on the $\ell$ line. For $s\in\R$ and a smooth positive $q(\ell)$, $Z_s(q)$ has norm $\|qZ\|_{H^s_\ell}$ and $\mathcal B_\epsilon(q)$ is given by \eqref{eq:weakspaces} omitting the integration in $x$. We denote a second pair by $Z'$. For a real frequency $k$ and a small number $S_i>0$ set, with $L_0$ from \eqref{eq:Lzero},
\begin{equation}\label{eq:Lk}
 L(k)=L_0-\ii k b I,\qquad
 m_k=1+((|k|+S_i)b)^{-2\eta},\qquad
 m_k^0=1+(|k|b)^{-2\eta}\quad(k\ne0),
\end{equation}
where $b$ is the coefficient in \eqref{eq:ell}. In spatial formulas $s,j$ on either end are given by \eqref{eq:logend}.
\end{defn}

\begin{lem}\label{Rnegative}
For $m_1\in\{4,6\}$ and $Z\in Z_{1-m_1}(b^\eta)$,
\begin{equation}\label{Rnegativeeq}
 \|Z\|_{Z_{1-m_1}(b^\eta)}\lesssim
             \|L_0Z\|_{Z_{-m_1}(b^\eta)} .
\end{equation}
\end{lem}
\begin{proof}
The weights $b^\eta$ and $\e^{(\eta/2)\br{\ell}}$ have a ratio bounded above and below with bounded derivatives of every fixed order, by \eqref{eq:Dends}. Apply \eqref{eq:staticnegative} with $\lambda=\eta/2$.
\end{proof}

\begin{prop}[Uniform estimates in frequency]\label{Rfreq}
\resultnav{Proposition \thethm. Uniform estimates in frequency}
Fix a sufficiently small $c_*>0$. Let $Z,Z'$ as in Definition~\ref{Rnotation} be supported in $\{\ell:S_i b(\ell)<c_*\}$, with $Z\in\mathcal B_+(b^\eta)$ and $Z'\in Z_{-3}(b^\eta)$. For every $\delta>0$, uniformly in $k\in\R$ and $S_i$,
\begin{align}
 \|Z\|_{Z_{-6}(b^\eta)}
 &\le\delta\|Z\|_{\mathcal B_+(b^\eta)}
   +C_\delta\big(\|Z-Z'\|_{Z_{-3}(b^\eta)} \nonumber\\
 &\hspace{35mm}+\|L(k)Z'\|_{Z_{-6}(b^\eta m_k)}\big).\label{Rtwofields}
\end{align}
For either $\epsilon=\pm1$ and any $Z\in\mathcal B_\epsilon(b^\eta)$ with the same support restriction one also has
\begin{equation}\label{Ronefield}
 \|Z\|_{Z_{-4}(b^\eta)}
 \le\delta\|Z\|_{\mathcal B_\epsilon(b^\eta)}
         +C_\delta\|L(k)Z\|_{Z_{-4}(b^\eta m_k)} .
\end{equation}
In each estimate the displayed residual norm is assumed finite and is taken over the entire line, including the part outside the support of the fields.
\end{prop}

We first prove the estimates with $m_k^0$ in place of $m_k$, no support restriction and $k\ne0$. At a fixed nonzero limiting frequency we will use the outgoing uniqueness theorem of the spectral paper. For frequencies tending to zero we use two pairings against the kernel of $L_0$ and Corollary~\ref{sectorend}. The \hyperref[pf:Rfreq]{proof} of Proposition~\ref{Rfreq} returns to the weight $m_k$ in \eqref{eq:Lk}.

\begin{lem}[The exponents at the vertex]\label{Rtipshift}
On each ray set $z=\log R$. Let $(F_j,U_j)_{j=\pm1}$ solve \eqref{Zrays} in distributions with $H=0$ and
\[
 \e^{\eta z/2}(F_j,U_j)\in H^{-1/2}(\R_z)\times H^{-1}(\R_z).
\]
Then for some coefficients as in \eqref{Zfour}, with $\ell$ there replaced by $z$,
\[
 \e^{-\gamma z}\big((F_j,U_j)-(P_j,-j\partial_z P_j/a)\big)
       \in H^1((-\infty,0);\C^2),\qquad \gamma\in\{1/4,9/20\}.
\]
The assertion also holds with values in a complex Hilbert space $E$, with $\lambda$ in \eqref{Zrays} a bounded linear operator on $E$ and the coefficients in $E$.
\end{lem}
\begin{proof}
The starting weighted orders at $z<0$ are $H^{-1/2},H^{-1}$ after multiplication by $\e^{\eta z/2}$. The first row recovers $F$ in weighted $L^2$, the second then gives $U$ there. Repeat once to reach $H^1$ with the same weight. For the normal term use unit localization, order one near the diagonal, and exponential separation. The same proof works with values in a Hilbert space on which $\la$ acts boundedly.

Cut to the tip. Move the mass to the right. It gains $1/2$, so the right side is in $L^2$ after multiplication by $\e^{-\gamma z}$ for
\[
 0<\gamma<1/2-\eta/2=1/3 .
\]
The commutator is localized or exponentially decreasing. The constant tip matrix has inverse gaining one derivative on $\re\rho=-1/6,1/4$ by Lemma~\ref{staticstrip}, since elimination gives the scalar symbol. Shifting between the lines gives \eqref{Zfour} with remainder in $\e^{z/4}H^1$. For $\gamma=9/20$ reinsert the modes and shift the remainder once more. Their mass has power $1/2$ with at most a log. The second shift crosses no root.
\end{proof}

\begin{lem}[From spatial norms to travel intervals]\label{Rtravel}
Let $k>0$ and $Z=(f,u)$ be a solution either of $L(k)Z=0$ in $\mathcal B_\epsilon(b^\eta)$ or of \eqref{Zrays} with zero forcing at $\lambda=-\ii k$ in the weighted spaces of Lemma~\ref{Rtipshift}. Write $Y=|y|$. In the stationary case let $y(\ell)=\int_0^\ell b(t)\dd t$, let $p(y)=p(\ell(y))$ be given by \eqref{eq:ell} and put $c_0(y)=a_*(\ell(y))/b(\ell(y))$. On the sector take $y=2j\e^{z/2}$, $p(y)=y^3/12$ and $c_0(y)=2a/Y$. With $f,u$ expressed as functions of $y$, the equations on the two ends are
\begin{equation}\label{eq:Rtravel}
 Lf=-c_0u,\enspace Lu=G_0 f,\enspace L=\partial_y-\ii k,\enspace
 c_0=2a/Y+O(Y^{-2}),\quad G_0=p'(y)|D_p| .
\end{equation}
Here $G_0$ acts by the change of variable in \eqref{eq:travsystem}. The difference $K_0=G_0-|D_y|$ has an integral kernel bounded for large $Y$ by
\begin{equation}\label{eq:Rkernel}
 |K_0(y,v)|\lesssim (Y+|v|)^{-2}.
\end{equation}
On $B<Y<2B$ for sufficiently large $B$, with constants allowed to depend on the solution and $k$,
\begin{equation}\label{eq:Rtravest}
 \|f\|_{H^1}+\|G_0 f\|_2\lesssim B^{1-\eta},\qquad
 \|u\|_2\lesssim B^{3/2-\eta} .
\end{equation}
\end{lem}
\begin{proof}
On the stationary graph \eqref{eq:Dends} and \eqref{eq:ell} give $y=2j\e^{s/2}+O(1)$ and $(y\partial_y)^m(p(y)-y^3/12)=O_m(Y^2)$ for $m\ge0$. Together with $a_*=a+O(Y^{-3})$ this gives \eqref{eq:Rtravel}. In the sector the formulas are exact by \eqref{Ztravel}. The kernel of $K_0$ is $-1/\pi$ times the mixed derivative of $\log|(p(y)-p(v))/(y-v)|$. On comparable scales divide the smooth difference by $y-v$ before differentiating. Elsewhere bound the two kernels directly. Integrating the primitive shows there is no diagonal mass or extra term at the wedge tip.

On log windows for $B<Y<2B$, both starting orders $H^{-1/2},H^{-1}$ are $O(B^{-\eta})$. Use a finite sequence of nested cutoffs supported in $B/2<Y<4B$, with each equal to one on a neighborhood of the next support and the last one equal to one on $B<Y<2B$. Take them by translating fixed cutoffs in $\log Y$. Write $D_0$ for $\partial_\ell$ or $\partial_z$ in the respective coordinate. For a cutoff $\psi$ on such a window, the first row gives
\[
 \|\psi f\|_2\lesssim\|\psi f\|_{H^{-1}}+\|D_0(\psi f)\|_{H^{-1}}
       \lesssim (1+B)B^{-\eta}.
\]
Indeed the absolute Jacobian $J$ for the change from $\ell$ or $z$ to $y$ satisfies $J\asymp B$ and $|D_0^jJ|\lesssim_j B$ for each integer $j\ge0$. Also $c_0=O(B^{-1})$. The normal term in the log equation now lies in $H^{-1}$ at cost $O(B^{1-\eta})$. Use order one on the larger window, including the comparable opposite window, and exponential separation against the initial orders elsewhere. The same differentiation inequality for $u$ gives $\|\psi u\|_2\lesssim B^{1-\eta}$ on the next window. In the sector these arguments at infinity are applied after the initial tip shift of Lemma~\ref{Rtipshift}. The tip terms are locally integrable in $\dd y$.
For a smooth log cut of $f$ split at frequency $CB$. The low part costs $B^{1/2-\eta}$ by the negative half order. The high part is bounded by $(CB)^{-1}$ times its derivative. Use the first row to absorb the $O(B)$ mass on that same cut for large $C$. Both the cutoff derivative and $u$ cost $O(B^{1-\eta})$ before division. On switching to $\dd y$ this gives
\eqref{eq:Rtravest}.
In detail, if $A=\|\psi f\|_{L^2_{\rm log}}$, the frequency split just used gives
\[
 A\le C_1(CB)^{1/2}B^{-\eta}+(CB)^{-1}
                  (C_2 B A+C_3 B^{1-\eta}).
\]
Choose $C>2C_2$. Thus $A=O(B^{1/2-\eta})$ and the derivative on the same cutoff costs $O(B^{3/2-\eta})$. The factors for undifferentiated and differentiated norms in $y$ are respectively $B^{1/2}$ and $B^{-1/2}$. These bounds prove the assertions for $f,u$.

For $G_0$ use the local derivative estimate on an enlarged shell. A shell of size $D_1$ has $f$ mass $O(D_1^{3/2-\eta})$ in $L^1$. Summing against $(B+D_1)^{-2}$ and multiplying by $\sqrt B$ gives $O(B^{-\eta})$ for $K_0 f$ and for the distant part of $|D_y|f$.
\end{proof}

\begin{lem}[An integrable error in the second row]\label{Rcarrier}
Under the hypotheses of Lemma~\ref{Rtravel}, put $H=G_0 f+\ii\partial_y f$. Then $\|H\|_{L^2(B<Y<2B)}\lesssim B^{-\eta}$ and
\begin{equation}\label{eq:Rint}
 \int_{Y>B_0}Y^{-1/4}|H|\dd y\lesssim
             \sum_{B=2^nB_0,\,n\ge0} B^{1/4-\eta}<\infty .
\end{equation}
\end{lem}
\begin{proof}
Take a smooth $\rho=\rho(y)$ equal to one for $3B/4<Y<3B$ and supported in $B/2<Y<4B$, with $|\partial_y^j\rho|\lesssim_j B^{-j}$. Let $T_k$ be the Fourier multiplier in $y$ with symbol $-(|\xi|-\xi)/(\xi-k)^2$ for $\xi<0$ and zero otherwise. On $B<Y<2B$, with $'=\partial_y$,
\begin{align*}
 H &= K_0 f+(|D_y|+\ii\partial_y)((1-\rho)f)+T_k L^2(\rho f),\\
 L^2(\rho f)&=-\rho(c_0'u+c_0G_0f)-2\rho' c_0u+\rho''f .
\end{align*}
The multiplier is bounded at this fixed $k>0$. Thus $\|H\|_2\lesssim B^{-\eta}$. The summable estimate is
\eqref{eq:Rint} by Cauchy--Schwarz on the dyadic intervals.
The lower restriction $\eta>1/4$ comes from this last absolute integral.
\end{proof}

\begin{lem}[The radiation condition]\label{Rsilence}
Under the hypotheses of Lemma~\ref{Rtravel}, suppose that on one end $b^\eta(f,u)$ in $\ell$, or $\e^{\eta z/2}(f,u)$ in $z$ for the sector, belongs to $\mathcal H_0=H^{1/2}\times L^2$. Then $(Y^{1/4}f,Y^{-1/4}u)$ is bounded in $H^1$ on unit intervals in $y$ at both ends and tends to zero in that norm on the specified end.
\end{lem}
\begin{proof}
Set $X(y)=\e^{-\ii k y}(Y^{1/4}f,Y^{-1/4}u)^t$ and $j=\sgn y$. Substitution of $G_0 f=-\ii\partial_y f+H$ gives
{\normalsize
\[
 X'=\left[Y^{-1/2}\begin{pmatrix}0&-2a\\k&0\end{pmatrix}
 +Y^{-1}\operatorname{diag}(j/4,2\ii a-j/4)+O(Y^{-3/2})\right]X
 +\binom{0}{\e^{-\ii k y}Y^{-1/4}H}.
\]}
The first constant matrix $A$ has eigenvalues $\pm\ii\sqrt{2ak}$. Write the second as $\ii a I+B$ with $B$ diagonal of trace zero. Since $A^2=-2ak I$ and $AB=-BA$, we have
\[
  C=AB/(4ak),\qquad [A,C]=-B .
\]
Thus $X=(I+Y^{-1/2}C)\widetilde X$ leaves $\ii a I$ at order $Y^{-1}$ in the equation for $\widetilde X$. The change is invertible for sufficiently large $Y$ at this fixed $k$. Its derivative and the remaining matrix coefficients are $O_k(Y^{-3/2})$. Diagonalize $A$ by a constant matrix.

After removal of the phases
\[
 \exp\{\ii j(\pm 2\sqrt{2akY}+a\log Y)\}
\]
the transformed two-vector has an integrable coefficient matrix and, by \eqref{eq:Rint}, integrable forcing. The norm inequality bounds the two entries, so both derivatives are integrable. Each entry has a limit on each end.
If either limit on the end with weighted orders $\mathcal H_0$ were nonzero, $\int_{B<Y<2B}|u|^2\dd Y/Y$ there would be comparable to $B^{1/2}$. Both eigenvectors have nonzero momentum component. The cross integral in $\sqrt Y$ is bounded, and the errors in the two limiting entries give $o(B^{1/2})$. This contradicts square integrability of the weighted $u$ there.

The scaled pair is therefore bounded and tends to zero on that end. The equation and the unit-window $L^2$ bound on the scaled forcing give the same conclusions in unit $H^1$. Interchanging ends with $u$ reversed changes $k$ to $-k$. Conjugation can change it back. This gives exactly the vanishing required in \eqref{radtest} for the stationary fluid or in the sector problem of Theorem~\ref{Zwedgeverdict}, respectively.
\end{proof}

\begin{cor}[Exclusion at fixed nonzero frequency]\label{Rfixednonzero}
\resultnav{Corollary \thethm. Exclusion at fixed nonzero frequency}
For $k\in\R\setminus\{0\}$ and $\epsilon\in\{+,-\}$ let $Z\in\mathcal B_\epsilon(b^\eta)$ as in Definition~\ref{Rnotation}. If $L(k)Z=0$ in distributions, then $Z=0$.
\end{cor}
\begin{proof}
The first row gains one order for $f$ from $u$, and the second then gains one for $u$ from $Nf$. Localizing on decreasing intervals gives all local orders. By conjugation we may take $k>0$. Lemma~\ref{Rsilence} gives \eqref{radtest}, after reflection and reversal of momentum if required. By Lemma~\ref{nrtrans} the bounded extension is unique and satisfies \eqref{spectral}. Proposition~\ref{steadydata} identifies this problem at unit speed and frequency $\sqrt{K_c}\,k\ne0$. Thus \cite[Theorem~1.1]{NRpaper} gives $Z=0$.
\end{proof}

\begin{lem}[Concentration for a sequence of frequencies]\label{Rextract}
Suppose \eqref{Rtwofields} or \eqref{Ronefield} fails with $m_k^0$ in place of $m_k$, $k\ne0$ and no support restriction. Then there are frequencies $k_n\to0$ of fixed sign and pairs $Z_n,Z'_n$ as in Definition~\ref{Rnotation}, with $Z_n\in\mathcal B_+(b^\eta)$, $Z'_n\in Z_{-3}(b^\eta)$ in the first case and $Z_n=Z'_n\in\mathcal B_\epsilon(b^\eta)$ in the second, giving a nonzero limiting solution of \eqref{Zrays} with $H=0$ and $\lambda=-\ii\sgn k_n$. Suppress $n$ and take $Z'=Z$ for \eqref{Ronefield}. With $H_k=-2\log|k|$, $z=s-H_k$, $t_k=|k|b$, and $\wt Z=|k|^{-\eta}Z$ (likewise for $Z'$ and $E=L(k)Z'$), the rescaled fields obey
\begin{equation}\label{Rscale}
 t_k^\eta\wt Z=b^\eta Z,\qquad
 (t_k^\eta+t_k^{-\eta})\wt E=b^\eta m_k^0 E .
\end{equation}
On each end, as functions of $z$, both $\wt Z$ and $\wt Z'$ converge to that solution locally in $H^{-6}$ for \eqref{Rtwofields} and in $H^{-4}$ for \eqref{Ronefield}. The limit has the weighted orders of Lemma~\ref{Rtipshift} and the weighted $\mathcal H_0$ bound of Lemma~\ref{Rsilence} on $j=-\epsilon$, with $\epsilon=+1$ for \eqref{Rtwofields}.
\end{lem}
\begin{proof}
Suppose the estimate with $m_k^0$ fails for a fixed $\delta$. Normalize the $\mathcal B$ norm to one. The left side of \eqref{Rtwofields} or \eqref{Ronefield} stays above $\delta$, while the residual and the difference terms go to zero. Write $m_1=6$ or $4$ and put $Z'=Z$ in the second case. Both fields are bounded in $Z_{-3}(b^\eta)$.
For a cutoff level $A>1$ on $|k|b>A$ the identity $\ii k b Z'=L_0 Z'-E$, with $E=L(k)Z'$, bounds the localized one-field norm at order $-4$ by $C/A$. Indeed all derivatives of a smooth exterior cut divided by $k b$ cost $O(1/A)$. In the two-field case the residual is controlled at order $-6$ only. Apply this same argument at order $-6$ throughout that case. Transfer to $Z$ by the difference bound. This excludes escape to $|k|=\infty$ and gives tightness on compact nonzero frequency bands. To pass to a limit on such a band let $k_n\to k_\infty\ne0$. A weak limit $Z_\infty=(f,u)$ belongs to $\mathcal B_\epsilon(b^\eta)$, with strong convergence locally in $H^{-m_1}$ of $Z_n$ and $Z'_n$ by compact embedding and the difference estimate. Tightness gives $Z_\infty\ne0$. Transfer the normal term to compact tests, using exponential separation to sum the tails. This yields $L(k_\infty)Z_\infty=0$ in distributions, contradicting Corollary~\ref{Rfixednonzero}. This is the sole use of outgoing uniqueness at a nonzero limiting frequency. No uniformity of its estimates as $k_\infty\to0$ is needed.
For $k\to0$, pass to a subsequence of fixed sign. The identities in \eqref{Rscale} follow immediately from $t_k=|k|b$ and \eqref{eq:Lk}.
On compact translated intervals $t_k\to\e^{z/2}$ with derivatives. The two rescaled fields have a common limit strong at order $-m_1$. For the normal term, truncate the radial distance first. The mirror contributions joining opposite ends converge to the second strip kernel. Exponential tails dominate the weight cost $\eta/2$. This gives \eqref{Zrays} at $\la=-\ii\operatorname{sgn} k$.
Fix a sufficiently small $c_0>0$. If the translated limit is zero, apply \eqref{Rnegativeeq} to $Z'$ cut to $t_k<2c_0$, equal to $Z'$ for $t_k<c_0$. The contribution of $-\ii k b Z'$ is bounded by $O(c_0)$ times the left side of \eqref{Rnegativeeq} for the cut field and can be absorbed. The residual tends to zero by \eqref{Rscale}. The transition commutator is order zero on $H^{-m_1}$. On any fixed enlarged transition its norm tends to zero by translated compactness. Outside this enlargement, the same cutoff on both rays forces the transition to lie between the radii, giving exponentially small norm as the enlargement grows. Together with the large-$A$ bound this contradicts the lower bound $\delta$ for the left side. Thus a nonzero limit remains.
The orders pass to this limit by weak compactness in the weighted spaces, first on bounded $z$ intervals and then by exhaustion. Thus Lemmas~\ref{Rtipshift} and~\ref{Rsilence} apply, conjugating for the opposite frequency.
\end{proof}

\begin{lem}[Two boundary pairings]\label{Rneck}
For the sequence in Lemma~\ref{Rextract} take a subsequence with $\e^{\ii\om H_k}\to\zeta\in\C$, $|\zeta|=1$. Fix $M_1>1$. For either $\Phi=(1,0)$ or $\Phi=(f_D,u_D)$ and a smooth common cutoff $\rho$ equal to one for $z<-M_1-1$ and zero for $z>-M_1$, with fixed transition shape,
\begin{equation}\label{Rneckeq}
 \abs{\int(J\Phi)^t[L_0,\rho]\wt Z'\dd\ell}
    \le o(1)+C\e^{-(1-\eta)M_1/2}.
\end{equation}
Here $o(1)\to0$ as $k\to0$ at fixed $M_1$. Consequently the limiting pairings of the terms in \eqref{Zfour} against the constant and $j\re(D_*\zeta\e^{\ii\om z})$ vanish as $M_1\to\infty$.
\end{lem}
\begin{proof}
Let $J(f,u)=(u,-f)$ and take $\Phi=(1,0)$ or $(f_D,u_D)$ as in Theorem~\ref{th:C}. Symmetry of $N$ and the two static equations imply the bilinear, unconjugated identity
\[
 \int (J\Phi)^t L_0 W\dd\ell=0
\]
for compact $W$. Smoothness and exponential separation allow a negative-order input. Use $W=\rho\wt Z'$, with a common decreasing cutoff equal to one for $z<-M_1-1$, zero for $z>-M_1$.

The residual term costs $o(1)$ by \eqref{Rscale}. Indeed the dual test costs the square sum of $t_k^\eta$ through the crest, uniformly finite since $b\asymp\e^{|\ell|/2}$. The contribution of $-\ii k b\wt Z'$ in \eqref{eq:Lk} costs the square root of the sum of $t_k^{2-2\eta}$ over the same region. The conclusion is
\eqref{Rneckeq}.
Each bound also controls the fixed derivatives on the dual tests. The compact crest is included in both sums.

First keep $M_1$ fixed and take a subsequence $\e^{\ii\om H_k}\to\zeta$ on the unit circle. The limiting tests on the transition have potentials $1$ and $j\re(D_*\zeta\e^{\ii\om z})$, with momenta $-j\partial_z/a$ applied to these potentials. The cut commutator converges by local convergence and its exponential bound across different radii.

Only now send $M_1$ to infinity. The remainder of Lemma~\ref{Rtipshift} gives a vanishing error near the transition. The separated kernel gives the same conclusion after summation, since the remainder exponent $1/4$ is less than $3/2$. Log growth of a leading trace only introduces a polynomial factor.
\end{proof}

\begin{lem}[The boundary form]\label{Rbracket}
For the cutoff of Lemma~\ref{Rneck} and two leading potential traces $f,F$ of the form \eqref{Zfour} define on each ray the bilinear pairing, with $'=\partial_z$,
\begin{equation}\label{eq:Rform}
 \mathfrak b_\rho(f,F)=
 \int\left((F f'-F'f)\rho'/a+F[\Nm,\rho]f\right)\dd z .
\end{equation}
In each parity, suppressing the factor $j$ on both odd inputs, let $T=T_e$ or $T_o$ as in \eqref{eq:roots}. For $p,q\in\ii\R$, using the inputs $\e^{pz},\e^{qz}$ in the chosen parity,
\begin{equation}\label{Rdivdiff}
 \mathfrak b_\rho(\e^{pz},\e^{qz})=
 \frac{T(p)-T(-q)}{a(p+q)}\int \e^{(p+q)z}\rho'(z)\dd z
\end{equation}
with the removable value at $p+q=0$. If the limiting pairings of Lemma~\ref{Rneck} vanish, the coefficients in \eqref{Zfour} satisfy
\begin{equation}\label{eq:Rline}
 J_0=0,\qquad (B_+,B_-)\in
 \C(D_*\zeta,\ol{D_*}\ol\zeta).
\end{equation}
\end{lem}
\begin{proof}
For each ray use the leading momenta $-j\partial_z f/a$ and $-j\partial_z F/a$ in \eqref{Rneckeq} to obtain \eqref{eq:Rform}. Mixed parities cancel between the rays. Within one parity the two contributions are equal, since the two factors $j$ in odd parity cancel.
The local contribution of the exponentials is $(p-q)/a$ times the integral in \eqref{Rdivdiff}. In the commutator, integrating $\e^{(p+q)z}(\rho(z+y)-\rho(z))$ in $z$ supplies the factor $(1-\e^{-(p+q)y})/(p+q)$. Integrate against $\e^{py}$ times the normal kernel with symmetric linear subtraction. The remaining integrand is bounded at zero and exponentially decreasing at infinity. This also justifies the removable value at $p+q=0$.

At opposite simple roots the result is $-T'(p)/a$ since $\int\rho'=-1$. Pairing the constant test with the log mode differentiates at zero and gives $-(1-a\alpha)/a\ne0$. All same-sign wave terms vanish. Since $T_o'$ is odd, the second test is a nonzero multiple of the determinant with the dilation pair. Thus
\eqref{eq:Rline} follows since $D_*\ne0$ by \eqref{eq:Dstar}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{Rfreq}]
\leavevmode\MakeLinkTarget*{proof.Rfreq}\label{pf:Rfreq}%
\resultnav{Proof of Proposition \getrefnumber{Rfreq}}
If an unrestricted estimate with $m_k^0$ fails, Lemmas~\ref{Rextract}--\ref{Rbracket} give a nonzero solution with \eqref{eq:Rline}.
In particular $|B_+|=|B_-|$. The weighted $\mathcal H_0$ estimate holds on $j=-1$ in \eqref{Rtwofields}. If it holds on $j=1$ in \eqref{Ronefield}, exchange the two rays and reverse momentum. This changes $\lambda$ to $-\lambda$, preserves $J_0=0$ and changes the sign of both odd coefficients. After this operation the unit travel condition of Lemma~\ref{Rsilence} holds with vanishing at negative infinity. Corollary~\ref{sectorend} excludes the resulting nonzero outgoing field, including the case of two zero waves. This last case requires control of the constant mode.
It remains to restore $m_k$ and the support restriction. If $|k|\ge S_i$, then $\partial_\ell^j(m_k^0/m_k)$ is uniformly bounded for every fixed $j\ge0$ by \eqref{eq:Lk}. For $|k|<S_i$ apply \eqref{Rnegativeeq} to $Z'$. The term $|k|b Z'$ costs $O(c_*)$ on its support and can be absorbed. Transfer to $Z$ by the difference bound. This includes $k=0$ and proves \eqref{Rtwofields} and \eqref{Ronefield}.
\end{proof}
\subsection{Proof of the adjoint estimate}\label{ch:adjoint}
\begin{lem}[Observation on a fixed annulus]\label{Rannulus}
Restore the space-time norms of Definition~\ref{Dweak} and write $\eta=\eta_0$. For sufficiently large $d$ and then $X$ sufficiently large, there are $0<c_1<C_1<\infty$ and $\mathcal O\in C_c^\infty((c_1,C_1))$ such that, with $\mathcal O Z=\mathcal O(S(x)b(\ell))Z$,
\begin{equation}\label{Robs}
 \|Z\|_{\mathcal V_-}\lesssim\|QZ\|_{\mathcal B_-(1/w)}+\|\mathcal O Z\|_{Z_{-4}(1)}
\end{equation}
for all $Z\in C_c^\infty(I_X\times\R;\C^2)$. For families with bounded right side the fields are locally relatively compact in $L^2_xH^{-4}_z$ in the variables $z=s-T(x)$, also after translating time on bounded windows on which $S$ tends to zero.
\end{lem}
\begin{proof}
For $c_2>0$ small take a smooth $\theta:[0,\infty)\to[0,1]$, one below $c_2/2$ and zero above $c_2$. Choose $\rho_i(x)=\rho(x-i)$, $i\in\mathbb Z$, with $\rho\in C_c^\infty((-1,1);\R)$ and $\sum_i\rho_i^2=1$. For each interval meeting the test support set $S_i=S(i)$, so $S\asymp S_i$ there. Extend the cut tests by zero. The change $\dd\sigma=\dd x/S$ gives \emph{exactly}
\[
 L_0-r\dx=L_0-b\partial_\sigma .
\]
Apply \eqref{Ronefield} to the Fourier transform of $\rho_i\theta Z$ in $\sigma$, with $k$ dual to $\sigma$ and $c_2$ small enough to ensure its spatial support condition.

Multiply by $S_i^{1/2+\eta}$. Plancherel turns the solution weight into $r^\eta$ in $\dd x$, up to constants. For the residual split
\[
 S_i^\eta b^\eta m_k
  =(S_i b)^\eta+
       (S_i b)^{-\eta}\left(\frac{S_i}{|k|+S_i}\right)^{2\eta}.
\]
The last multiplier is scalar with norm at most one. Apply Plancherel separately to the two terms, before returning to $x$. This bounds the residual by its $Z_{-4}$ norm with weight
\begin{equation}\label{Rrst}
                     r^\eta+r^{-\eta}.
\end{equation}
The comparison $S\asymp S_i$ is used only on the untransformed localized source. The estimate holds on the entire spatial line, even for the output of $N$ outside the support of $\theta$.
Write $E=QZ$. Inside the cutoff the part $\rho_i\theta E$ costs $C\|E\|_{\mathcal B_-(1/w)}$ after summation, since \eqref{Rrst} times $w$ is bounded there. All local differences between $Q$ and $L_0-r\dx$ are $O_d(r)$ through the needed spatial derivatives. Each has at most one derivative on $Z$. Differentiating $\rho_i$ also leaves $r$. Their combined cost is at most
\[
 C_d c_2^{1-2\eta}\|Z\|_{\mathcal V_-},\qquad 1-2\eta=1/3 .
\]
The time cutoff $\rho_i$ is fixed on the $x$ scale. Its $\sigma$ derivative produces the same factor.

For the smooth normal difference use unit radial windows with indices $n,n'\ge0$ centered at $|\ell|=n$, $|\ell'|=n'$, including both signs. On the output core, with $r'=Sb(\ell')$,
\[
 \frac{(r^\eta+r^{-\eta})S}{w(r')}
 \lesssim r^{1-2\eta}(r/r')^\eta
 \lesssim c_2^{1-2\eta}\e^{\eta|n-n'|/2}.
\]
Here $S\lesssim r$ and $w(r')\ge (r')^\eta$. The exponent is smaller than the available one in Proposition~\ref{kernelprop}. The same comparison holds through finitely many derivatives on the windows. The summable convolution gives the claimed cost even for exterior inputs.
First make the coefficient of $\|Z\|_{\mathcal V_-}$ from the $\delta$ term in \eqref{Ronefield} small compared with the absorption in \eqref{Dsigned}. Only afterwards choose $c_2$ so that the terms just estimated remain small when multiplied by $C_\delta$. The derivatives of $\theta$ and the commutator $[N,\theta]$ still have to be paid for. Neither has a general small factor at the transition.
The differential cutoff terms, including $r\dx\theta$, have order zero and live at $r\asymp c_2$. The local part of $[N,\theta]$ has order zero there by the first difference of a smooth coefficient in the singular integral. Between separated radial windows it satisfies, with derivatives,
\[
 C\e^{-3(|n-n_*|+|n'-n_*|)/2}
\]
where $n_*$ is a nearest integer to $T(x)+2\log c_2+\tfrac23\log2$, the radius in $|\ell|$ of the transition up to bounded error. Indeed different cutoff values force the transition to lie between the radii up to bounded error. Use the same cutoff on both wings. The weight \eqref{Rrst} and $1/w(r')$ cost at most $\eta/2$ per distance with constants now depending on $c_2$. A fixed large buffer makes the outside norm arbitrarily small. Inside, use a $Z_{-4}$ observation.
At the large end use $p_r/w=1/\sqrt{1+r}$ and bounded relative derivatives. Combine the preceding bounds with \eqref{Dsigned} using the embedding of order $-4$ into $-6$. For a smooth annular observation $\mathcal O$ supported in some $c_1<r<C_1$ this gives
\eqref{Robs}.
On every fixed enlarged annulus division by $r$ in $Q$ bounds $\dx Z$ in local $L^2_x H^{-2}_\ell$. The distant part of $N_x$ is bounded by the same weight comparison. In the shifted coordinates $z=s-T(x)$ the extra derivative costs one spatial order. Localize smoothly on a slightly larger box. Each finite spatial Fourier projection is compact in time by the derivative bound on a bounded interval. Above frequency $N_1$ the $L^2_xH^{-4}_z$ norm costs $O(N_1^{-3})$ times the bounded $L^2_xH^{-1}_z$ norm. This proves local strong compactness in $L^2_xH^{-4}_z$.
\end{proof}

\begin{lem}[A nonzero limit]\label{Rselect}
Fix $d$ as in Lemma~\ref{Rannulus} and suppose \eqref{Dadj} fails uniformly as $X\to\infty$. There are integers $i\to+\infty$ and corresponding $Z\in C_c^\infty(I_X\times\R;\C^2)$, extended by zero, such that the translates 
$Z_{\rm new}(x,\ell)=Z(i+x,\ell)$ and $E_{\rm new}(x,\ell)=(QZ)(i+x,\ell)$ satisfy
\begin{equation}\label{Rpoly}
\begin{aligned}
 \|\mathcal O Z_{\rm new}\|_{Z_{-4}(1);0}&=1,\\
 \|Z_{\rm new}\|_{\mathcal V_-;j}&\le C(1+|j|)^2,\qquad
 \|E_{\rm new}\|_{\mathcal B_-(1/w);j}\le\varepsilon(1+|j|)^2 .
\end{aligned}
\end{equation}
Here the subscript after the semicolon restricts the norm in $x$ to $[j,j+1]$, $j\in\mathbb Z$, the weights and $\mathcal O$ in \eqref{Robs} are translated with the fields, and $\varepsilon\to0$ along the sequence. After setting $z=s-T(i+x)$ on each ray, a subsequence converges locally in $L^2_x H^{-4}_z$ to a nonzero pair of fields on the two rays, defined for all $x\in\R$. The bound on $Z_{\rm new}$ passes to the limit with $r_o=\e^{z/2}$ replacing $r$ and $\chi_-$ replaced by $1$ on the positive ray and $0$ on the negative ray.
\end{lem}
\begin{proof}
Suppose \eqref{Dadj} fails. Take increasingly late compact tests with $\mathcal V_-$ norm one and residual norm tending to zero. Extend them by zero to the left. The extension adds no boundary measure since each test is compactly supported in the open interval.

For each integer $i$ on $[i,i+1]$ let $o_i,v_i,f_i$ be the squares of $\|\mathcal O Z\|_{Z_{-4}(1)}$, $\|Z\|_{\mathcal V_-}$ and $\|QZ\|_{\mathcal B_-(1/w)}$, respectively. The observation may equivalently use the sum over the two shifted compact spatial windows. Thus $\sum o_i\ge c>0$, $\sum v_i=1$ and $F_*=\sum f_i\to0$. For a constant $A>0$ and $h_j=(1+|j|)^{-4}$ discard indices satisfying either
\[
 (h*v)_i>A o_i,\qquad (h*f)_i>\sqrt{F_*}\,o_i .
\]
The sum of $o_i$ over the discarded indices is at most $\|h\|_1(A^{-1}+\sqrt{F_*})$ by summing the offending inequality. For $F_*=0$ the second set is empty. Choose $A$ large, then a retained index $i$ with $o_i>0$. Translate this interval to $[0,1]$ and divide both $Z$ and $QZ$ by $\sqrt{o_i}$. On the interval $[j,j+1]$, the nonnegative terms $h_jv_{i+j}$ and $h_jf_{i+j}$ are bounded by $A o_i$ and $\sqrt{F_*}\,o_i$, respectively. This proves \eqref{Rpoly} with $\varepsilon=F_*^{1/4}$.

The indices tend to $+\infty$ since the tests escape to late times. On each bounded interval in the translated variable, the functions in \eqref{scales} are eventually defined. Unused coefficients to the left of the original test domain can be ignored wherever the fields are zero. Local compactness and diagonal extraction give a full-line limit with unit observation. The overlap of the two ends disappears on each fixed shifted spatial window. Weak lower semicontinuity on increasing windows gives \eqref{Rpoly} for the limiting solution with $w_o=w(\e^{z/2})$.
\end{proof}

\begin{lem}[Limit of the translated equations]\label{Rdrift}
Write $(f_j,u_j)$, $j=\pm1$, for the limit in Lemma~\ref{Rselect} on the two rays. It is tempered in $x$ when paired with compact smooth tests in $z$. With $r_o=\e^{z/2}$ and $\Nm$ acting in $z$ as in Lemma~\ref{sectorrows}, it satisfies in distributions on $\R_x\times\R_z$
\begin{equation}\label{Router}
 \begin{split}
 (j\partial_z-r_o\dx-dr_o)f_j+a u_j&=0,\\
 (j\partial_z-r_o\dx-dr_o)u_j-(\Nm f)_j&=0 .
 \end{split}
\end{equation}
\end{lem}
\begin{proof}
Use $x$ for translated time and evaluate the old coefficients at $i+x$. At fixed $z=s-T(i+x)$ we have $r\to r_o=\e^{z/2}$. The original derivatives become
\[
 D=j\partial_z,\qquad \dx^{\rm old}=\dx-T'\partial_z .
\]
The leading coefficient of $\partial_z$ and the difference of the two scalar terms in $Q$ have exact expressions
\begin{equation}\label{eq:Rdrift}
\begin{aligned}
 jc+rT' &=jv_{\rm b}-4r/(i+x)+mr(1-jh_{\rm b}),\\
 Dc+mr/2&=Dv_{\rm b}+mr(1/2-h_{\rm b}D\log b-Dh_{\rm b}).
\end{aligned}
\end{equation}
By \eqref{eq:Dends} and \eqref{Kv0a0} these tend to $j$ and zero. The remaining scalar term tends to $-dr_o$. This sign persists even when $T'$ has no limit along the original history.

For the normal term, truncate the radial distance from a fixed output interval at $L_1$. The inverse input weight costs at most $C\e^{\eta L/2}$ at distance $L$ toward the tip. Against the kernels in \eqref{Kbounds} this gives a tail bounded by $C\e^{-(1-\eta/2)L_1}$ on compact time intervals. On bounded radial differences the steady parity kernels tend to $\Nm$ and the varying kernel error tends to zero. This argument also treats the distant compact crest.
Thus the limit satisfies \eqref{Router}.
The weighted growth in \eqref{Rpoly} gives a tempered distribution in time. Integrating a moment over the full line at this point would require an additional argument.
\end{proof}

\begin{lem}[Boundary data in time distributions]\label{Rline}
Along a further subsequence in Lemma~\ref{Rselect} there is a smooth $\phi:\R\to\R$ with $\phi'\ge2\om$ and all derivatives of positive order bounded such that $\arg D_*+\om T(i+x)$ tends to $\phi(x)$ modulo $2\pi$ in $C^\infty_{\rm loc}$. The limit in \eqref{Router} has the expansion \eqref{Zfour} in $z$ with $C,J_0,B_\pm\in\spt(\R_x)$. After pairing with any Schwartz test in $x$, multiplication by $\e^{-z/4}$ puts the remainder of the pair in $H^1((-\infty,0);\C^2)$. The coefficients satisfy
\begin{equation}\label{Rrline}
 J_0=0,\qquad B_+=\e^{2\ii\phi}B_- .
\end{equation}
\end{lem}
\begin{proof}
Pair \eqref{Router} with a Schwartz function of $x$. Its time derivative can be moved to that function. Repeating the local recoveries of Lemma~\ref{Rtipshift} uses finitely many Schwartz seminorms by \eqref{Rpoly}, also when a derivative of the time test is needed. The terms containing $r_o=\e^{z/2}$ still gain a power $1/2$ at the tip. Thus \eqref{Zfour} holds in time distributions with remainder of power $1/4$. In particular $C,J_0,B_\pm\in\spt(\RR)$.

Take a subsequence so that $\arg D_*+\om T(i+x)$ converges modulo $2\pi$ locally smoothly to $\phi(x)$. Choose lifts at $x=0$ in a bounded interval. All positive derivatives are uniformly bounded, and $\phi'\ge2\om>0$.
Use the original normalized fields before passing to the limit. In Lemma~\ref{Rneck} replace the transition by $\rho(s-T(i+x))$ at $-M_1$ and multiply each static test by a compact time function. The residual tends to zero at fixed $M_1$ by the square sum of $w$ toward the crest. In the original coordinates integrate $r\dx$ by parts. Since $r_x/r=-T'/2$ and $\dx\rho=-T'\rho'$, every resulting term retains $r$. These and the local perturbations cost $O(\e^{-(1-\eta)M_1/2})$ by the square sum of $r^{1-\eta}$. For the normal difference sum first in the tested output index. Exponential separation leaves $S\|w^{-1}\|_{\ell^2(n)}\lesssim S^{1-\eta}$ over input windows.

At fixed $M_1$ the remaining commutator converges by Lemma~\ref{Rdrift}. Send $M_1$ to infinity and use \eqref{Rdivdiff}. The logarithm vanishes and the wave tests give
\eqref{Rrline}.
The identities hold first on compact time tests, hence on Schwartz functions by continuity. They leave $C$ unconstrained.
\end{proof}

\begin{lem}[Localization in time frequency]\label{Rband}
Let $\xi$ be dual to $x$, fix a compact interval $I\subset\R$ and take $\chi_I\in C_c^\infty(\R)$ supported in $I$. Define the Hilbert space $E=\{v\in H^{-3}_\xi(\R):\operatorname{supp}v\subset I\}$ with the inherited norm. In the next display hats denote Fourier transforms in $x$ alone and $\lambda$ acts on $E$ by multiplication. The fields
\begin{equation}\label{eq:Rfreqflip}
 F_j=\chi_I\wh f_{-j},\qquad U_j=-\chi_I\wh u_{-j},\qquad
 \lambda=d+\ii\xi
\end{equation}
satisfy \eqref{Zrays} with zero right side, take values in $E$ and have expansion \eqref{Zfour} with remainder in $\e^{z/4}H^1_z(E)$ near $-\infty$. Their odd coefficients are $-\chi_I\wh B_\pm$.
\end{lem}
\begin{proof}
Using $\wh{\dx f}=\ii\xi\wh f$ in \eqref{Router}, reverse the rays, multiply the first equation by $-1$ and retain the second. This gives \eqref{Zrays} at the parameter in \eqref{eq:Rfreqflip}.
By \eqref{Rpoly}, the solution times $\br{x}^{-3}$ belongs to $L^2_x$ with values in the weighted $\mathcal H_{-1}$ space of \eqref{eq:weakspaces}, since $\sum_j(1+|j|)^{-2}<\infty$. Plancherel gives an $H^{-3}_\xi$ distribution with those same spatial norms. Multiply by a smooth cutoff supported in any fixed compact frequency interval $I$. For the localized problem use
the coefficient space $E$ in the statement. Multiplication by $\la$ is bounded on $E$ by smooth extension. Hilbert tensor products allow interchanging this order with weighted spatial $L^2$ and Sobolev norms. The cutoff commutes with the transformed rows and with taking the four vertex coefficients. We do not commute it with the time multiplier in \eqref{Rrline}.
The tip argument in Lemma~\ref{Rtipshift} applies to $E$-valued fields because all scalar spatial multiplier bounds pass to an orthonormal expansion and multiplication by $\lambda$ is bounded on the chosen frequency interval. It identifies the same coefficients as the time pairings in Lemma~\ref{Rline}, by uniqueness of the expansion. Thus the remainder has power $1/4$ at order one in $z$ with values in $E$. The second shift gives $9/20$ if required. The sign change in each odd coefficient is due to the exchange of rays in the first row of \eqref{eq:Rfreqflip}.
\end{proof}

\begin{lem}[Estimates at infinity in the space \texorpdfstring{$E$}{E}]\label{Rtail}
Write $(F,U)(Y)=(F_j,U_j)(z)$ from Lemma~\ref{Rband} at $Y=2j\e^{z/2}$. For $u=|Y|$ and $G=p'(Y)|D_p|$, $p=Y^3/12$ as in \eqref{eq:Ztravelcoord}, the pair satisfies
\begin{equation}\label{eq:Rtail}
 \|(F,U)\|_{H^1([Y,Y+1];E)}+\|GF\|_{L^2([Y,Y+1];E)}
 \lesssim_I u^{-5/2}\qquad(u\gg1).
\end{equation}
\end{lem}
\begin{proof}
Set $Y=2j\e^{z/2}$, $u=|Y|$, $p(Y)=Y^3/12$ and $G=p'(Y)|D_p|$. On dividing by $r_o=u/2$, \eqref{Zrays} becomes
\begin{equation}\label{Rtravelrows}
 (\partial_Y+\la)F=-(2a/u)U,\qquad
 (\partial_Y+\la)U=GF .
\end{equation}
At $B<u<2B$, the $\mathcal H_{-1}$ norm in $z$ is $O(B^{-1/2})$ since $w_o\asymp\sqrt B$. The first row in $z$ gives $F\in L^2_z(E)$ at cost $O(B^{1/2})$ and the second gives the same for $U$. Here the localized normal maps order zero to $-1$. Exponentially separated windows use the initial weak bounds. Now both $z$ derivatives cost $O(B^{3/2})$ on the log shell.

Since $\dd Y$ has size $B\dd z$ there and $\partial_Y$ gains $B^{-1}$ relative to $\partial_z$, the shell $H^1_Y(E)$ bound is $O(B)$. This gives in particular a polynomial bound on all unit windows. Local regularity off the tip follows by iterating the first and then second rows.
For travel difference $t=Y-V>0$, multiplication by the forward kernel satisfies
\[
 \|\e^{-(d+\ii\xi)t}\|_{E\to E}\le C(1+t)^3\e^{-dt}.
\]
This follows by three product derivatives on the dual space. At a fixed negative $Y$, propagate from $V\to-\infty$. The starting trace grows at most polynomially by the unit $H^1$ bound and is killed by this estimate. On the positive side propagate from a fixed starting value, whose contribution is exponentially small. This justifies both integrations on the localized distributions.
Say a field has power $p_1$ if its $H^1_Y(E)$ norm on unit windows is $O(u^{-p_1})$. For right sides use $L^2$ instead. The exponential estimate just proved preserves every fixed power in the scalar forward integration, including a derivative by the equation. The argument for $G$ in Lemma~\ref{Zbootstrap} holds with values in $E$. The local order-one estimate passes by an orthonormal expansion, and the separated kernel is absolutely summable in those norms. For $-3<p_1<3$ we thus have
\begin{equation}\label{Rtailkernel}
 \|GF\|_{L^2_Y(E)\ \mathrm{on\ a\ unit\ window}}\lesssim u^{-p_1}
                 \qquad\text{if $F$ has power $p_1$.}
\end{equation}

Starting from $-1$ for both fields, first recover $F$ at power zero from $U$, then $U$ at zero from $F$. Repeat for powers one and two. Relax the last gain to reach $5/2$ for both. In particular both tails are square integrable in $H^1$ in the sense of the sum of squared unit norms.
\end{proof}

\begin{prop}[Reduction to a scalar equation]\label{Rreal}
\resultnav{Proposition \thethm. Reduction to a scalar equation}
Let $B_\#$ be the nonzero coefficient in \eqref{Zresponse}. Set $\tau_{\rm sec}=B_\#/\ol{B_\#}$ and define a Fourier symbol $\tau:\R\to\C$ by
\begin{equation}\label{Rtau}
 \tau(\xi)=\tau_{\rm sec}(d+\ii\xi)^{2\ii\beta},\qquad \beta=2\om,\quad |\tau_{\rm sec}|=1.
\end{equation}
The coefficients in Lemma~\ref{Rline} satisfy $\wh B_+=\tau\wh B_-$ in $\spt(\R_\xi)$. Thus with $M$ acting by multiplication in $x$ and $\tau(D_x)$ the Fourier multiplier with symbol \eqref{Rtau},
\begin{equation}\label{Rscalar}
 G=B_-,\qquad M=\e^{2\ii\phi},\qquad
 \mathcal L G=(M-\tau(D_x))G=0,\qquad D_x=-\ii\dx .
\end{equation}
If $G=0$ then the entire field in \eqref{Router} vanishes.
\end{prop}
\begin{proof}
Localize further so that $d+\ii I$ lies inside a single patch of Definition~\ref{Zindex}, with $\re\lambda>d/2$ on a slightly larger patch. Use the sign of the auxiliary equation appropriate there. We check that the localized field is a solution of the reduced problem of Proposition~\ref{Zsymbols} with coefficients in $E$.

The tip remainder has order one with weight $1/4$ by Lemma~\ref{Rband}. Take $\eta'=1/8$ in \eqref{Zdomain} so that even the unit-window bounds are square summable with this weight. Both cut values are continuous traces by the local bounds. The auxiliary variable $h=GF+\epsilon\ii\partial_Y F$ with $\epsilon$ from Definition~\ref{Zpatch} has $L^2_Y(E)$ norm $O(u^{-5/2})$ on unit intervals by \eqref{eq:Rtail}, so
\[
 \int_{u>A_0}u\|h(Y)\|_E^2\dd Y\lesssim
        \sum_{n\ge\lfloor A_0\rfloor} n^{1-5}<\infty .
\]
Thus the interior and $h$ belong to the spaces of \eqref{Zdomain} and \eqref{eq:Zspace}.

The reconstructed tails agree with the original field. On the positive side the Cauchy values coincide. On the negative side the contribution from the starting point $V$ tends to zero as $V\to-\infty$. Indeed \eqref{Zprop} on the larger patch gives exponential decay in $Y-V$. Cauchy's estimates give the same decay for derivatives through order three in $\xi$ on the smaller patch, as needed for multiplication on $E$. The equations also give \eqref{Zextra} by Lemma~\ref{Zdefect}. Here the first row even gives $\chi F\in H^2_Y(E)$, so the multiplier may be applied directly. There is no mismatch at either cut.
The reduced data, including $J_0$, now vanish except for the prescribed coefficient $B_+$. Apply the holomorphic inverse of Theorem~\ref{Zwedgeverdict}. For clarity, multiplication by a smooth operator family on $H^{-3}_\xi$ follows by the product rule through order three on the dual, with a cutoff one near the frequency support. The operator derivatives are bounded by Cauchy's estimates. Consequently the scalar identity between the two coefficients $B_\pm$ in \eqref{Zresponse} holds also on the localized distribution. The symbol in \eqref{Rtau} is the ratio in \eqref{Zresponse}.
Both coefficients acquired the same sign on exchanging rays. We obtain $\wh B_+=\tau\wh B_-$ on the original variables by covering each compact interval with such patches.
The symbol in \eqref{Rtau} and its inverse have bounded derivatives of every fixed order because $d>0$. Hence the identities glue in $\spt$. Returning to $B_\pm$, the remaining problem is
\eqref{Rscalar} by \eqref{Rrline}.
If $G=0$ the inverse in Theorem~\ref{Zwedgeverdict} forces the entire limit to vanish, including $C$.
\end{proof}

\begin{lem}[A coercive estimate]\label{Ridentity}
With $T_\tau=\tau(D_x)$ and $M$ from \eqref{Rscalar}, let $\pair{\cdot}{\cdot}$ be the duality extending $\int\bar u v\dd x$. Then each $g\in H^{1/2}(\R;\C)$ satisfies
\begin{align}
 &\pair{Mg}{D_x Mg}-\pair{T_\tau g}{D_x T_\tau g}\nonumber\\
 &\quad=2\int\phi'|g|^2\dd x+
  \int \xi\big(1-\e^{-4\beta\arctan(\xi/d)}\big)|\wh g(\xi)|^2\dd\xi .
 \label{Rmoment}
\end{align}
Consequently
\begin{equation}\label{Rlower}
 \|g\|_{H^{1/2}}\le C_0\|(M-T_\tau)g\|_{H^{1/2}}.
\end{equation}
\end{lem}
\begin{proof}
Start with arbitrary complex $g\in H^{1/2}(\RR)$, using the dual pairing with $H^{-1/2}$ and a unitary Fourier transform. Define $T_\tau=\tau(D_x)$. From \eqref{Rtau} and $M=\e^{2\ii\phi}$,
\[
 |\tau(\xi)|^2=\e^{-4\beta\arctan(\xi/d)},\qquad
 M^* D_x M=D_x+2\phi'.
\]
Subtract the two moments. The result is real and has the exact form
\eqref{Rmoment}.
One can prove the identity on Schwartz functions first and pass by density. The spatial term dominates $2\inf\phi'\|g\|_2^2$. The spectral density is nonnegative on both half-lines and for $|\xi|\ge1$ it dominates
\[
           (1-\e^{-4\beta\arctan(1/d)})|\xi|.
\]
Together they control the squared $H^{1/2}$ norm.

On the other side subtract the first arguments of the two pairings and then the second. Both $M$ and $T_\tau$ are bounded on $H^{1/2}$, by bounded first derivatives of $M$ and the supremum of the symbol. Thus the absolute value is at most $C\|\mathcal L g\|_{H^{1/2}}\|g\|_{H^{1/2}}$. We obtain
\eqref{Rlower}.
This estimate uses both passes through the sign convention, the ray interchange in Lemma~\ref{Rband} and the increasing angle in Lemma~\ref{Rline}.
\end{proof}

\begin{lem}[Regularization of the scalar equation]\label{Rconjugation}
For $0<\delta,\epsilon\le1$ and fixed positive integers $m_1,n$ put
\begin{equation}\label{eq:Rreg}
 A_\delta=1+\delta\dx,\qquad K=A_\delta^{-m_1},
 \qquad w_\epsilon=1+\ii\epsilon x,\qquad W=w_\epsilon^{-n}.
\end{equation}
Here $K$ has symbol $(1+\ii\delta\xi)^{-m_1}$ and $W$ acts by multiplication. For $\mathcal L$ from \eqref{Rscalar}, on $\spt(\R)$ one has
\begin{equation}\label{eq:Rregerror}
\begin{gathered}
 WK\mathcal L K^{-1}W^{-1}=\mathcal L+E_{\epsilon,\delta},\\
 \|E_{\epsilon,\delta}\|_{H^{1/2}\to H^{1/2}}
        \le C_{n,m_1}(\epsilon+\delta).
\end{gathered}
\end{equation}
\end{lem}
\begin{proof}
All four operators and their inverses preserve Schwartz functions and tempered distributions. For a smooth bounded symbol $p:\R\to\C$ with all derivatives bounded, commuting $p(D_x)$ past powers of $w_\epsilon$ gives
\begin{equation}\label{Rwc}
 Wp(D_x)W^{-1}=\sum_{j=0}^n\binom nj\epsilon^j
        w_\epsilon^{-j} p^{(j)}(D_x).
\end{equation}
In fact $[p(D_x),w_\epsilon]=\epsilon p'(D_x)$. Similarly
\begin{equation}\label{Rkc}
 KMK^{-1}=\sum_{j=0}^{m_1}(-\delta)^j\binom{m_1}j
                      A_\delta^{-j} M^{(j)} .
\end{equation}
Here $M^{(j)}$ denotes pointwise multiplication by a derivative. To check the order of factors, multiply on the left by $A_\delta^{m_1}$. The coefficient of $\delta^b M^{(b)}A_\delta^{m_1-b}$ on the right becomes
\[
 \sum_{j=0}^b(-1)^j\binom{m_1}j\binom{m_1-j}{b-j}
        =\binom{m_1}b(1-1)^b .
\]
This leaves exactly $MA_\delta^{m_1}$.

The symbols $(1+\ii\delta\xi)^{-j}$ have uniformly bounded derivatives of each fixed order. The functions $w_\epsilon^{-j}$ are uniformly bounded in $C^1$, hence are bounded multipliers on $H^{1/2}$ by interpolation. These observations apply also to $M^{(j)}$ because all positive derivatives of $\phi$ are bounded.

To see exactly what happens when the two conjugations are combined, put $p_j(\xi)=(1+\ii\delta\xi)^{-j}$. The error in conjugating $M$ by $WK$ is
\[
 \sum_{j=1}^{m_1}\sum_{l=0}^n
 (-\delta)^j\epsilon^l\binom{m_1}j\binom nl
 w_\epsilon^{-l}p_j^{(l)}(D_x)M^{(j)} .
\]
The rightmost multiplier is applied first. Each summand is bounded on $H^{1/2}$ by $C_{m_1,n}\delta^{j+l}\epsilon^l$. For $T_\tau$ there is just the sum in \eqref{Rwc} with $j\ge1$ since $K$ commutes with it. No derivative lands on the unregularized distribution in either estimate.
This proves \eqref{eq:Rregerror}, with constants independent of the norm of the regularized field.
\end{proof}

\begin{cor}\label{Rtemper}
The only tempered solution of \eqref{Rscalar} is zero.
\end{cor}
\begin{proof}
Take $G\in\spt$ solving \eqref{Rscalar}. Choose $m_1$ sufficiently large that $KG$ is $C^1$ with polynomial growth, including its derivative. For example, if the action of $G$ is bounded by the maximum of Schwartz seminorms through derivative order $b$ with polynomial weight $\br{x}^b$, take $m_1\ge b+3$. The kernel of $K$ is
\[
 \ind_{t>0}\frac{t^{m_1-1}\e^{-t/\delta}}{\delta^{m_1}(m_1-1)!}.
\]
Its first $b+1$ derivatives are continuous with rapid tails for fixed $\delta$. Smooth approximation in the weighted $C^{b+1}$ norm justifies the convolution and bounds its first derivative by $C_\delta\br{x}^b$. Take $n>b+2$ so $Y=WK G\in H^1$ for every $\epsilon,\delta>0$. These integers are now fixed.
Equation \eqref{eq:Rregerror} gives $(\mathcal L+E_{\epsilon,\delta})Y=0$. Choose $\epsilon,\delta$ so that $C_0\|E_{\epsilon,\delta}\|<1$ on $H^{1/2}$. By \eqref{Rlower}, $Y=0$. The factors in \eqref{eq:Rreg} are invertible on $\spt$, hence $G=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{adjointthm}]
\leavevmode\MakeLinkTarget*{proof.adjointthm}\label{pf:adjointthm}%
\resultnav{Proof of Theorem \getrefnumber{adjointthm}}
If \eqref{Dadj} failed for all sufficiently late starts, Lemmas~\ref{Rselect} and~\ref{Rdrift} would give a nonzero distribution solution of \eqref{Router} with the growth \eqref{Rpoly}. Its vertex coefficients satisfy \eqref{Rrline} by Lemma~\ref{Rline}. Proposition~\ref{Rreal} and Corollary~\ref{Rtemper} force this field to vanish, a contradiction.
\end{proof}
\section{Regularity of the inverse on a common time interval}\label{ch:interior}
In this section \emph{delay} means discarding a short interval at the left endpoint in $x$. A weak inverse already exists. The difficulty is to differentiate its output without prescribing new data at that endpoint. The proof estimates a smoothed derivative first and removes the smoothing only after all estimates have been closed. We use $\delta$ locally in \S\ref{Eregularize}--\S\ref{Eobserve} for the ratio of two smoothing lengths. We write $\e^{-T}$ for the quantity denoted by $\delta$ in \eqref{scales}.
\subsection{Energy estimates for regularized derivatives}\label{Eregularize}
\begin{defn}[Equation and coefficients]\label{Ecoeff}
Let $E>0$ be an initial value of the reciprocal time $x$. On $(E,\infty)\times\R$ in the coordinates $(x,\ell)$ take $U,G$ to be pairs of distributions satisfying $PU=G$, where $P=L_+$ in \eqref{eq:Dmatrix}. Fix $d>0$ large enough for Lemma~\ref{signedlemma} and take $E$ beyond the threshold there. With $T$ from \eqref{eq:Tx}, $'=\partial_x$ and $D=\partial_\ell$, put
\begin{equation}\label{eq:Eparam}
 S=\e^{-T/2},\qquad m=T'+4/x,\qquad
 r=S b(\ell),\qquad R=\frac r{1+r},\qquad a_r=1-R,\qquad \beta=D\log b .
\end{equation}
The prescribed function $T$ has bounded derivatives of positive order and $T'\ge c_*>0$. We use $h_{\rm b}=X(\ell)/X_\ell(\ell)$ from \eqref{eq:chart}. By \eqref{eq:Dends}, as $|\ell|\to\infty$, with $j=\sgn\ell$,
\begin{equation}\label{eq:Eends}
  \beta=j/2+O(b^{-3}),\qquad h_{\rm b}=j+O(b^{-3}).
\end{equation}
These remainders are $O_k(b^{-3})$ after each $D^k$, as is $D^k(a_*-\sqrt3/2)$. The functions $a_*,b,h_{\rm b}$ are fixed.

Let $v_{\rm b},a_0$ be the smooth real coefficients of \eqref{eq:Dconj}, with $a_0\ge c_*>0$. Use $N_x=N_{\rm loc}+\Kk_x$ from Definition~\ref{kerneldata} and $N=N_{\rm loc}+\Kk_*$ on the stationary graph. For each integer $i\ge0$ assume the following bounds with nondecreasing constants $M_i\ge1$,
\begin{equation}\label{eq:Ecoeffbounds}
\begin{aligned}
 |\partial_x^aD^b(v_{\rm b}-1,a_0-a_*)|&\le M_i S
                    &&(a+b\le i+32),\\
 |\DD\Kk_x|+S^{-1}|\DD(\Kk_x-\Kk_*)|&\le M_i\e^{-\Delta}
                    &&(a+b+c\le i+32).
\end{aligned}
\end{equation}
Here $\DD=\partial_x^a\partial_\ell^b\partial_{\ell'}^c$, and $\Delta=\big||p|-|q|\big|$ for unit windows at $p,q\in\mathbb Z$ as in \eqref{eq:Kwindows}. In derivative indices $b$ is an integer, distinct from the function $b(\ell)$. Measuring $\Delta$ by the two absolute values allows the nonzero limit \eqref{Kopposite} for arguments on opposite ends. Only $M_0$ is bounded in advance. In this section a low bound on the varying coefficients means the bound in \eqref{eq:Ecoeffbounds} with $i=0$. These hypotheses follow from \eqref{Kv0a0} and \eqref{Kbounds} for the backgrounds of the preceding section.
\end{defn}

\begin{defn}[Norms for the delayed estimate]\label{Etarget}
In this section set $\eta=1/3$, $\alpha=2\eta=2/3$, $p_r=R^\eta$ and
\begin{equation}\label{eq:Eweight}
 w=p_r\sqrt{1+r}=r^\eta(1+r)^{1/2-\eta}.
\end{equation}
Let $\chi=\chi_+$ in Definition~\ref{Dweak}. We use its $\mathcal H_s$ and $Z_s(q)$ norms. For a smooth positive weight $q(x,\ell)$ define $\mathcal B(q)$ at each $x$ by
\begin{equation}\label{eq:Ehilbert}
 \|F\|_{\mathcal B(q)}^2=\|qF\|_{\mathcal H_{-1}}^2+\|\chi qF\|_{\mathcal H_0}^2,\qquad
 \mathcal V=L^2_x\mathcal B(w).
\end{equation}
The $Z_s$ notation assigns the same order to both components. Omit the time integral in frozen estimates. Use the indicated time interval when restricting a norm.

For any integer $n\ge0$ put, with $x>E$ in both norms,
\begin{equation}\label{eq:Ederivs}
 \mathcal U_n(E)=\sum_{a+b\le n}\|\partial_x^a D^b U\|_{\mathcal V},\qquad
 \mathcal G_n(E)=\sum_{a+b\le n}\|\partial_x^a D^b G\|_{Z_1(1/w)} .
\end{equation}
For $n\ge1$ set
\begin{equation}\label{eq:Ed}
 \Del=\mathcal G_n(E)+\sum_{j=0}^{n-1} M_{n-j}\mathcal U_j(E).
\end{equation}
\end{defn}

\begin{prop}[Recovery after a delay]\label{delayed}
\resultnav{Proposition \thethm. Recovery after a delay}
Under Definitions~\ref{Ecoeff} and~\ref{Etarget}, for every integer $n\ge1$ and $0<h_0\le1$ there are $E_n(h_0)$ and $C_{n,h_0}$ such that, if $E\ge E_n(h_0)$ and $\Del<\infty$,
\begin{equation}\label{Egoal}
 \mathcal U_n(E+h_0)\le C_{n,h_0}\Del .
\end{equation}
The constants can use the prescribed functions, fixed low bounds and linear input constants. They are independent of $M_i$ for $i>0$ and of the particular solution.
\end{prop}

We complete the \hyperref[pf:delayed]{proof} of Proposition~\ref{delayed} at the end of \S\ref{Eobserve}. Both the delay and the threshold $E_n$ may depend on $n$. The finite interval argument in \S\ref{ch:propagation} will give a common interval without any terminal condition or initial trace.

The proof estimates the derivatives in a moving coordinate, then uses the two-field estimate \eqref{Rtwofields} to control the $Z_{-6}(p_r)$ term in \eqref{eq:Dcut}. We first record the forms of the two estimates required here.
\begin{lem}[Energy and observation]\label{Einputs}
Let $\mathcal L=P/(1+r)$ with division on the output. For $W,DW,\partial_x W\in\mathcal V$ and a cutoff $\rho$ as in Corollary~\ref{Dcut}, set $Z=\rho W$ and $F=\mathcal L Z+R\rho'W$. Then
\begin{equation}\label{Eseinput}
 \|Z\|_{\mathcal V}\le C\big(\|F\|_{\mathcal V}+\|Z\|_{Z_{-6}(p_r)}\big).
\end{equation}
Independently fix a small reference scale $S_i>0$ and let $r_i(\ell)=S_i b(\ell)$. For each $\epsilon>0$ there is a $C_\epsilon$ independent of $S_i,k$ such that in the spatial norms of Definition~\ref{Rnotation},
\begin{align}
 \|Z\|_{Z_{-6}(r_i^\eta)}
 &\le \epsilon\|Z\|_{\mathcal B(r_i^\eta)}
   + C_\epsilon\big(\|Z-Z'\|_{Z_{-3}(r_i^\eta)}
       +\|L(k)Z'\|_{Z_{-6}(r_i^\eta m_i)}\big),\label{Efrozen}\\
 m_i&=1+((|k|+S_i)b)^{-\alpha},\nonumber
\end{align}
for fields $Z,Z'$ of Proposition~\ref{Rfreq} supported in $r_i<c_F$ with $c_F$ fixed sufficiently small. The residual is measured on the entire line and $k\in\R$.
\end{lem}
\begin{proof}
Since $F=\rho\mathcal L W$, the first estimate is \eqref{eq:Dcut}. For the second multiply \eqref{Rtwofields} by $S_i^\eta$, using $2\eta=\alpha$.
\end{proof}

\begin{defn}[Cutoffs and parameters]\label{Ecuts}
In the proof of Proposition~\ref{delayed}, fix $n\ge1$, $0<h_0\le1$ and suppose $\Del<\infty$. Take smooth nondecreasing $\lambda,\rho:\R\to[0,1]$. Their transition intervals and the extension by zero are specified by
\begin{equation}\label{eq:Ecutoffs}
 \begin{gathered}
  \lambda=0\quad (x\le E+.1h_0),\qquad
  \lambda=1\quad (x\ge E+.25h_0),\qquad \widetilde U=\lambda U,\\
  \rho=0\quad (x\le E+.4h_0),\qquad \rho=1\quad (x\ge E+.8h_0).
 \end{gathered}
\end{equation}
Here $\widetilde U$ is zero to the left of $E$. All cutoff derivatives are bounded at the fixed widths. We use a smooth extension of $\log S$ to the left, constant sufficiently far left, with uniformly bounded derivatives of positive order, and extensions of the low coefficients preserving their relative bounds.
The energy constant and $d$ are fixed at low order. For given $n,h_0$, first fix $0<\delta\le1$ and $\kappa=\delta^2$, then the exterior and interior cutoff radii. After these choices the initial point $E$ may increase and the smoothing length $e>0$ may decrease. A subscript on a constant permits dependence on the indicated parameters.
\end{defn}

\begin{defn}[Vector fields]\label{Eframe}
Fix $\kappa=\delta^2$ as in Definition~\ref{Ecuts} and a smooth $\vartheta:\R\to[0,1]$ equal to zero on $(-\infty,1]$ and one on $[2,\infty)$. For $j=\sgn\ell$ define the vector fields $Y,B$ acting componentwise, the coefficients $\upsilon,\gamma$ and the matrix of spatial operators $H$ by
\begin{equation}\label{eq:Eframe}
\begin{aligned}
 \upsilon&=jT'\vartheta(r/\kappa),\qquad Y=\dx+\upsilon D,\\
 B&=\gamma D-RY,\qquad \gamma=a_r v_{\rm b}+R(\upsilon-mh_{\rm b}),\qquad H=\mathcal L-BI.
\end{aligned}
\end{equation}
Here $\mathcal L=P/(1+r)$ as in Lemma~\ref{Einputs}. Set $A_\delta=Y^2+\delta^2D^2$. For $e>0$ let
\begin{equation}\label{eq:EL}
 X_1=eY,\quad X_2=e\delta D,\quad
 L_e=1-X_1^2-X_2^2=1-e^2 A_\delta,\qquad J_e=L_e^{-1}.
\end{equation}
We use the inverse on the full $(x,\ell)$ plane with the extension of Definition~\ref{Ecuts}. Its existence for sufficiently small $e$ is proved next.
\end{defn}

\begin{lem}[An estimate for the inverse in \eqref{eq:EL}]\label{Escaled}
For fixed $\delta>0$ and sufficiently small $e$, $L_e:H^2(\RR^2)\to L^2(\RR^2)$ is invertible. On unweighted $L^2$ the operators formed from $J_e$ by placing at most two factors $X_j$ on either side in total are bounded by an absolute constant, uniformly for small $e$.
\end{lem}
\begin{proof}
The product defining $\upsilon$ vanishes near $\ell=0$ at late starts. Its derivatives are bounded independently of $\kappa$, since each derivative of $\vartheta(r/\kappa)$ is supported in $\kappa\le r\le2\kappa$ and differentiated ratios of $r$ are bounded. The extension of $T$ to the left can be made with $S=\e^{-T/2}$ small enough to preserve this fact.
The formal adjoints and commutator are
\[
 X_1^*=-X_1-e D\upsilon,\quad X_2^*=-X_2,\qquad
             [X_1,X_2]=-e(D\upsilon)X_2 .
\]
For $v\in H^2(\R^2)$ let $\|\cdot\|$ denote the unweighted $L^2(\R^2)$ norm and put, with $j,k\in\{1,2\}$,
\[
 N_2(v)^2=\|v\|^2+2\sum_j\|X_jv\|^2+\sum_{j,k}\|X_j X_kv\|^2 .
\]
On compact smooth functions,
\[
   \left|\|L_ev\|^2-N_2(v)^2\right|\le C e N_2(v)^2 .
\]
Indeed expansion gives the first two contributions after integration by parts. In $\langle X_j^2v,X_k^2v\rangle$ transfer one $X_j$ to the right, commute it past $X_k^2$ using $[X_j,X_k^2]=[X_j,X_k]X_k+X_k[X_j,X_k]$, and transfer one $X_k$ back. The main term is $\|X_kX_jv\|^2$. Every error pairs derivatives of order at most two with bounded coefficients and a factor $e$. The bracket above is essential for avoiding a power of $\delta^{-1}$.

The first-order form is coercive for small $e$ by the same adjoint formula. At fixed $e,\delta>0$ the two fields span the plane uniformly. The inverse $J_e$ exists on $L^2$ by the coercive form theorem. For a weak solution with $L^2$ source, use coordinate difference quotients in the form. Differences of coefficients times first derivatives are bounded, and the difference of the source acts on the test by one derivative. Coercivity bounds the first derivatives of each difference quotient at fixed $e,\delta$. The solution is in $H^2$, so density proves the displayed estimate for it.

Consequently any product of up to two $X_j$'s before $J_e$ has an absolute bound, uniformly for small $e$. The same calculation with adjoints gives that bound when both derivatives act first on the input. The mixed placement follows by testing the form with a source $X_j f$ in its dual norm.
\end{proof}

\begin{lem}[The derivative of the spatial cutoff]\label{Eedge}
For $s\in\{-1/2,-1\}$ and each fixed $x$ let $f$ be a distribution on $\R$ with $wf\in H^s$ and $w\chi f\in H^{s+1}$. Then with $\chi'=D\chi$,
\begin{equation}\label{Eedgegain}
 \|w\chi' f\|_{H^{s+1/2}}\lesssim
 \|wf\|_{H^s}+\|w\chi f\|_{H^{s+1}}.
\end{equation}
\end{lem}
\begin{proof}
Set $v=\Lambda^s wf$. Then $\chi v\in H^1$ with the displayed bound by commuting $\chi$ through $\Lambda^s$. The same commutator estimate for $\chi'$ reduces the claim to $\|\chi' v\|_{H^{1/2}}$. On smooth tests commute $\Lambda$ through $\chi'$ in its square,
\[
  \langle\chi'v,\Lambda\chi'v\rangle
   =\langle \chi'v,[\Lambda,\chi']v\rangle
      +\langle ((\chi')^2/\chi)v,\chi\Lambda v\rangle .
\]
Use the zero extension of $(\chi')^2/\chi$, which is bounded for the chosen profile. Also $\chi\Lambda v=\Lambda(\chi v)+[\chi,\Lambda]v$ is controlled in $L^2$. This proves \eqref{Eedgegain}. To pass to the indicated graph domain mollify $v$ spatially. The commutator of the mollifier with $\chi$ is bounded from $L^2$ to $H^1$ by the first moment of its differentiated kernel and converges strongly there on each input by density.
\end{proof}

\begin{defn}[Scaled norms]\label{Escalnorm}
For $k\in\mathbb Z$, $s\in\R$ and $e>0$, let $\xi,\zeta$ be dual to $x,\ell$ on $\R^2$. The scaled coordinate derivatives are $e\partial_x,eD$, distinct from $X_1,X_2$ of \eqref{eq:EL}. Set $\Lambda=(100-D^2)^{1/2}$ and define
\begin{equation}\label{eq:Esnorm}
 \|v\|_{s,k;e}=\|\Lambda^s(wv)\|_{H^k_e},\qquad
 \|u\|_{H^k_e}=\|(1+e^2(\xi^2+\zeta^2))^{k/2}\wh u(\xi,\zeta)\|_2 .
\end{equation}
The space denoted by $(s,k;e)$ is the completion of $C_c^\infty(\R^2)$ in the first norm. The second defines $H^k_e$ in the same way.
\end{defn}

\begin{lem}[Change of weights and orders]\label{Ehilbert}
For fixed $\delta>0$, $s\in\R$ and $k\in\mathbb Z$ the inverse in \eqref{eq:EL} is bounded uniformly as $e\downarrow0$ between the spaces of \eqref{eq:Esnorm},
\begin{equation}\label{eq:Eresolution}
                  J_e:\ (s,k;e)\longrightarrow(s,k+2;e).
\end{equation}
For $k=0$ the bounds for products with $X_j$ from Lemma~\ref{Escaled} have limiting constants independent of $\delta$.
\end{lem}
\begin{proof}
Conjugation of $X_j$ by $\Lambda^s w$ adds $e$ times a bounded operator on $L^2$. For the term with $\upsilon D$ the extra operator contains $[\Lambda^s,\upsilon]D\Lambda^{-s}$. Its bound follows from the first symbol difference localized to unit intervals, with the exponentially decaying separated part of $\Lambda^s$ handled by the weight ratios. The derivative of $\log w$ is bounded. Commuting the added operators with fixed unscaled derivatives preserves their order.

Thus the conjugated $L_e$ differs from $L_e$ by $O_\delta(e)$ as a map $H_e^2\to L^2$. The inverse estimate of Lemma~\ref{Escaled} persists by a Neumann series. Here is a justification of the realization used in this argument. Replace $\log w$ by smooth truncations equal to it between $-A$ and $A$, constant outside $[-A-1,A+1]$ in the value variable, and with uniformly bounded positive-order derivatives. For each fixed truncation both weights are bounded. For compact smooth data the unweighted inverse is smooth in Sobolev norms at fixed $e,\delta$, by repeating the difference quotient argument. Thus its conjugate is in the domain of the perturbed operator, so the Neumann estimate concerns the same inverse for every $A$. The estimates are uniform in $A$. Taking a weak limit of the weighted fields identifies the limit on each compact set by eventual equality of the weights there. This gives the estimate also for the actual weight, including for negative spatial orders. Complete on compact smooth inputs. For the intersection of two such spaces one approximates in both by first cutting off both variables and then smoothing. The first derivatives of the cutoffs may be kept bounded, as may all higher fixed derivatives. For the extra $\chi$ norm the commutator in Lemma~\ref{Eedge} gives the simultaneous approximation. Thus the realizations agree on the intersections used below.
For fixed $\delta$, differentiating by scaled ordinary derivatives and keeping the principal operator on the left gives
\eqref{eq:Eresolution}
with uniform bounds for small $e$ at each fixed nonnegative $k$. Each commutator differentiates a coefficient and costs at most the preceding norm. The adjoint estimate and duality give negative $k$, including the middle case $k=-1$ by the form bound. For $k=0$ the absolute limiting estimates in Lemma~\ref{Escaled} on products with $X_j$ survive as $e\downarrow0$ at fixed $\delta$, since the perturbation tends to zero. For ordinary scaled derivatives the constants may depend on $\delta$.
\end{proof}

\begin{lem}[Regularization in \eqref{eq:Ehilbert}]\label{Eregbound}
Let $T_e$ be a composition containing one $J_e$ and at most two factors from $\{X_1,X_2\}$, in any order. For a smooth bounded scalar $g$ on $\R^2$ with bounded derivatives,
\begin{align}
 \|T_e\|_{\mathcal V\to\mathcal V}&\le C+o_\delta(1),&
 \|[g,T_e]\|_{\mathcal V\to\mathcal V}&\lesssim_{\delta,g} e .\label{Eopreg}
\end{align}
Here $o_\delta(1)\to0$ at fixed $\delta$ and $C$ is independent of $\delta$. For $Z=D,Y$ and $F$ in $\mathcal V$ or one derivative of a member of $\mathcal V$,
\begin{equation}\label{eq:Eroughcom}
 \|[Z,J_e]F\|_{\mathcal V}+e^{-1}\|[g,J_e]F\|_{\mathcal V}
 \lesssim_{\delta,g}\|J_e F\|_{\mathcal V}.
\end{equation}
Between fixed separated time supports the bounds for $T_e$ gain any fixed power of $e$.
\end{lem}
\begin{proof}
For smooth $g$ we have
\[
 [g,J_e]=e^2 J_e[g,A_\delta]J_e,\qquad
 [g,X_j]=-X_j(g).
\]
In the fixed-$\delta$ scaled spaces one commutation contributes $O_\delta(e)$ and gains one scaled order. Two contribute $O_\delta(e^2)$ and gain two. This follows by the product rule and Lemma~\ref{Ehilbert} since one differential factor is replaced by a differentiated coefficient at every commutation. Bounded smooth factors can also be inserted.
Integrate \eqref{Eedgegain} in time. In $[\chi,T_e]$ the first differentiated multiplier is $e\chi'$ times a bounded smooth factor. This is true also for $[\,\chi,X_j^2\,]$ written as the sum of two products before expanding. Move $\chi'$ to the input. The additional commutation gains another $e$ and another scaled order. Thus on each component
\[
 [\chi,T_e]=e B_{-1}\chi'+e^2 B_{-2}
\]
where $B_{-i}$ gains $i$ scaled orders uniformly at fixed $\delta$, at either constant spatial order and intermediate orders. After this gain the change from $H^{s+1/2}$ in \eqref{Eedgegain} to $H^{s+1}$ costs at most $C_\delta e^{-1/2}$. The change from $H^s$ to $H^{s+1}$ costs $C_\delta/e$. These follow from the Fourier weights of Lemma~\ref{Ehilbert}. Hence
\[
 \|[\chi,T_e]f\|_{L^2_x H^{s+1}_\ell(w)}
       \lesssim_\delta (e^{1/2}+e)\|f\|_{\mathcal V,\,\mathrm{component}} .
\]
This proves an absolute limiting bound on $\mathcal V$ for $T_e$, with no edge-width limit. For $[g,T_e]$ apply the same-order estimate and commute $\chi$ as well. The double commutation pays the entire order and retains a factor $e$. In particular
\eqref{Eopreg} follows.
For $Z=D,Y$, the inverse identity
$[Z,J_e]F=e^2J_e[Z,A_\delta]J_e F$ gives
$\|[Z,J_e]F\|_{\mathcal V}\lesssim_\delta\|J_e F\|_{\mathcal V}$. Indeed the middle bracket has order at most two with bounded coefficients. Likewise
\[
        \|[g,J_e]F\|_{\mathcal V}\lesssim_{\delta,g}e\|J_e F\|_{\mathcal V} .
\]
These last two versions permit rough inputs.

In particular, for $F=Z_0 f$ with $Z_0=Y,D$ and $f\in\mathcal V$, approximate $f$ in the two norms of Lemma~\ref{Eedge}. At fixed $e,\delta$ the operators $J_e Z_0$, $ZJ_e Z_0$ and $J_e ZZ_0$ are bounded there by \eqref{Eopreg} after restoring the scale factors. In the inverse identity write each middle term $gZ_1 Z_2$ as $Z_1 Z_2 g$ plus terms of order at most one. This proves convergence of its right side on the same sequence, so the identities agree in distributions and in the required norms. The argument does not require $F\in\mathcal V$. On supports at a fixed positive distance in $x$ one can iterate commutations with nested time cutoffs to gain any fixed power of $e$. Each inserted commutator adds an inverse and at most one scaled derivative. Time cutoffs commute with $\chi$.

For example, write $c_j=e^{-1}X_j\chi$, so $c_1=\upsilon\chi'$ and $c_2=\delta\chi'$ in this calculation. Directly from $L_e J_e=1$,
\[
 [\chi,J_e]=-eJ_e\sum_j(c_j X_j+X_j c_j)J_e .
\]
Each summand gains three scaled derivatives before adding any outer $X_j$. Moving $\chi'$ to the right in it introduces either $[\chi',X_j]$ or $[\chi',J_e]$, hence one more power of $e$ and one more scaled derivative. With two outer derivatives the two gains are therefore one and two. The precise exchange between the orders, for $0\le\theta\le1$ and $0<e\le1$, is
\[
 \|v\|_{s+\theta,k-\theta;e}\le C e^{-\theta}\|v\|_{s,k;e} .
\]
It follows from $e^\theta(100+\zeta^2)^{\theta/2}\le
10^\theta(1+e^2(\xi^2+\zeta^2))^{\theta/2}$ after weighting. In the first term of $[\chi,T_e]$ the input $\chi'f$ permits $\theta=1/2$. Merely bounding $\chi'f$ in the original $H^s$ order would give $O_\delta(1)$ and would leave the limiting constant uncontrolled as $\delta\downarrow0$.
\end{proof}

\begin{lem}[Order of the spatial terms]\label{Ehalf}
For $H_1\in\{H,[H,D],[H,Y]\}$ and a pair $v$ with $v,Dv\in\mathcal V$,
\begin{equation}\label{Ehalfineq}
 \|H_1 v\|_{\mathcal V}\lesssim
 \|v\|_{\mathcal V}^{1/2}\big(\|v\|_{\mathcal V}+\|Dv\|_{\mathcal V}\big)^{1/2}.
\end{equation}
For each $s=-1,0$ let $\mathbf H_e^k=(s+1/2,k;e)\times(s,k;e)$ in the notation of \eqref{eq:Esnorm}. For $k=0,-1$ the map $H_1:\mathbf H_e^k\to\mathbf H_e^{k-1}$ has norm $O(e^{-1/2})$. This last bound also holds for $[\chi,H_1]$ with input orders $\mathcal H_{-1}$ and output orders $\mathcal H_0$ in \eqref{eq:Ehilbert}.
\end{lem}
\begin{proof}
By \eqref{eq:Eframe}, $B=cD/(1+r)-R\dx$. The matrix $H$ has diagonal entries of order zero, multiplication in the upper right and $-a_r N_x$ in the lower left.
In either $\mathcal H_{-1}$ or $\mathcal H_0$ its relative order is at most $1/2$. For the singular kernel the nontrivial term in the last bracket is $[|D|_{\rm loc},\upsilon]D$. The first factor has order zero. This follows by the mean value bound for the localized symbol and rapid decay of the localized coefficient transform. For the smooth part the time derivative on the field cancels and input spatial derivatives can be integrated onto the kernel. The fixed radial exponent dominates the weight ratios.

The commutator $[\chi,H_1]$ gains one derivative relative to $H_1$. In particular, writing $N_{\rm loc}=|D|_{\rm loc}$, we have
\[
 [\chi,[N_{\rm loc},\upsilon]D]=[\chi,[N_{\rm loc},\upsilon]]D-[N_{\rm loc},\upsilon]\chi'.
\]
The kernel in the double commutator contains both differences, of $\chi$ and of $\upsilon$. Dividing them by $\ell-\ell'$ removes the finite part singularity completely on the truncated support. Moving $D$ onto this smooth kernel preserves boundedness. The second product has order zero. Thus $[\chi,H_1]$ costs at most half a derivative with input measured in $\mathcal H_{-1}$ and output in $\mathcal H_0$. For example, the order-zero term in the lower left entry maps $H^0$ to $H^0$, requiring half a derivative beyond $H^{-1/2}$ on the input.
For \eqref{Ehalfineq} interpolate on $wv$ in $\mathcal H_{-1}$ and on $w\chi v$ in $\mathcal H_0$. The term $w\chi' v$ in $D(w\chi v)$ is controlled in $\mathcal H_0$ by the $\mathcal H_{-1}$ norms of $wv$ and $wDv$. For $[\chi,H_1]v$ only the first interpolation is needed.
For the estimate in scaled norms factor a spatial $\Lambda^{1/2}$ on the input side after conjugation. Its symbol is bounded by $C e^{-1/2}$ times one scaled order. The remaining order-zero operator preserves the scaled orders by commuting the required derivatives and using the adjoint for negative orders. For $[\chi,H_1]$ the same argument uses $\mathcal H_{-1}$ on the input and $\mathcal H_0$ on the output. At most two scaled derivatives and a fixed number of kernel derivatives enter this assertion.
\end{proof}

\begin{lem}[Commutators with \texorpdfstring{$A_\delta$}{the smoothing operator}]\label{Ehalfcomm}
For $T_H=e^2 J_e[H,A_\delta]$ and a smooth time cutoff $\rho$ with bounded derivatives,
\begin{equation}\label{Ecommhalf}
 \|T_H\|_{\mathcal V\to\mathcal V}\lesssim_\delta e^{1/2},\qquad
 \|[\rho,T_H]\|_{\mathcal V\to\mathcal V}\lesssim_{\delta,\rho} e^{3/2}.
\end{equation}
For $T_B=e^2J_e[B,A_\delta]$ the corresponding bounds are $C_\delta$ and $C_{\delta,\rho}e$. The estimates use only the fixed low coefficient bounds.
\end{lem}
\begin{proof}
Write $Z=Y,D$ and $H_Z=[H,Z]$. Each term in $T_H$ has the form $e J_e H_Z(eZ)$ or $e J_e(eZ) H_Z$ with a bounded numerical factor. By Lemmas~\ref{Ehilbert} and~\ref{Ehalf} the two scaled orders on $J_e$ cover the derivative and the relative half-order operator.
For the $\mathcal H_0$ component of \eqref{eq:Ehilbert} commute $\chi$ to the right. If it hits $H_Z$, apply Lemma~\ref{Ehalf} to $[\chi,H_Z]$ with input orders $\mathcal H_{-1}$. If it hits the scaled vector or $J_e$, this gains one scaled order and $e$. Spend that order with cost $1/e$ on the unscaled spatial shift. All three possibilities preserve $C_\delta e^{1/2}$. The shifted estimates use the same finite coefficient bounds. For a time-only cutoff $\rho$, $[\rho,H_Z]=0$ because the time derivative on the input has cancelled. Each of the other commutations gives another factor $e$, even after the spatial cutoff estimate. Hence
\eqref{Ecommhalf} follows.
For clarity, on a single constant-order pair the two compositions, read from right to left, use respectively the chains of scaled orders
\[
 \begin{array}{c|ccc}
 &\text{first factor applied}&\text{second}&\text{last}\\ \hline
 J_e H_Z(eZ)&0\to-1&-1\to-2&-2\to0\\
 J_e(eZ) H_Z&0\to-1&-1\to-2&-2\to0 .
 \end{array}
\]
Only the factor $H_Z$ costs $C e^{-1/2}$ in these chains. If $[\chi,J_e]$ replaces $J_e$, the last mapping is $-2\to1$ with an extra $O_\delta(e)$. If $[\chi,eZ]$ replaces $eZ$, that factor preserves the scaled order with an extra $O(e)$. In each instance the final scaled order one suffices to change the spatial pair by the preceding exchange inequality. In estimates that also involve a time cutoff one may discard the extra scaled derivative immediately while retaining its small factor.

For $T_B=e^2J_e[B,A_\delta]$ the same reasoning with differential order two and \eqref{Eopreg} gives bounds $C_\delta$ and $C_{\delta,\rho}e$ respectively. Terms with just one derivative in this operator carry an extra factor $e$.
These arguments use low derivatives of the changing coefficients only. For the smooth kernel, one commutator, at most two further scaled derivatives, input and output orders up to six each and one extra localized derivative on each side still use fewer than 20. The proper singular kernel is fixed. For localized scalar products the Fourier moment costs through spatial order six and the scaled derivatives likewise fit within 32. This proves the asserted estimates at fixed order.
\end{proof}

\begin{defn}[Regularized derivatives]\label{Eraw}
For integers $a,b'\ge0$ with $a+b'\le n$ define distribution pairs $F_{ab'}$, their regularizations $S_{ab'}$ and the localized pairs $E_{ab'}$ by
\begin{equation}\label{eq:Eraw}
\begin{aligned}
  F_{ab'}&=D^aY^{b'}\widetilde U,\qquad
  S_{ab'}=J_e F_{ab'},\qquad E_{ab'}=\rho S_{ab'},\\
  \Wj&=S_{0n},\qquad V=E_{0n},\qquad W=E_{n0},\qquad
  \nj=\sum_{a+b'=n}\|E_{ab'}\|_{\mathcal V}.
\end{aligned}
\end{equation}
The index $b'$ is a nonnegative integer independent of the function $b$.
In the proof of Proposition~\ref{delayed}, we write $F=\obs$ when the $\mathcal V$ norm of $F$ (or the indicated norm) is at most
\begin{equation}\label{eq:Eadjust}
                  \varepsilon\nj+C_\varepsilon\Del
\end{equation}
for every $\varepsilon>0$, for all sufficiently late starts and small smoothing lengths. Fixed $n,h_0,\delta,\kappa$ and any fixed outer cutoff may affect these constants and thresholds. Thus a multiple of $\nj$ with a fixed positive coefficient requires a separate estimate.
For a scalar use its absolute value. We use this convention entrywise for finite lists. For a coefficient $c=c(x,\ell)$ on a specified region $\mathcal R_E\subset\{x>E\}$, the notation $c=o_E(1)$ means
\[
 \lim_{E\to\infty}\ \max_{a+b\le 20}
   \sup_{(x,\ell)\in\mathcal R_E}|\partial_x^a D^b c(x,\ell)|=0
\]
at fixed parameters. Here $a,b$ are nonnegative integers. This number of derivatives suffices for all coefficient multiplications below.
\end{defn}
\begin{lem}[Finiteness before absorption]\label{Efinite}
For $a+b'=n$ one has
\begin{equation}\label{Erawest}
 e\|S_{ab'}\|_{\mathcal V}+
 e^2(\|D S_{ab'}\|_{\mathcal V}+\|Y S_{ab'}\|_{\mathcal V})
       \lesssim_\delta \Del .
\end{equation}
In particular $\nj<\infty$ for fixed $e$.
\end{lem}
\begin{proof}
Each $F_{ab'}$ is one derivative of a field of order $n-1$ of norm $O(\Del)$ in $\mathcal V$. The assertion follows from \eqref{Eopreg} at fixed $\delta$.
\end{proof}
\begin{lem}[Exchange of derivatives]\label{Etrade}
For $a+b'=n-1$ the equation $PU=G$ implies, in $\mathcal V$,
\begin{equation}\label{Erelation}
           \gamma E_{a+1,b'}-R E_{a,b'+1}=\obs.
\end{equation}
In the equations for $E_{n0}$ and $E_{0n}$, terms from commuting derivatives through $H$ and terms involving fewer than $n$ derivatives of $\widetilde U$ in the commutator with $B$ are also of type $\obs$.
\end{lem}
\begin{proof}
Apply $\rho J_e D^aY^{b'}$ to the equation for $\widetilde U$ divided by $1+r$.
Derivatives hitting coefficients or commutators used to put $D$ before $Y$ in the transport cost only lower fields. Passing a coefficient through $J_e$ on an order-$n$ field costs $C_\delta e\|S_{ab'}\|_{\mathcal V}\lesssim\Del$. Derivatives of $G/(1+r)$ have the required bound because $w^2\le1+r$. The preliminary cutoff contributes at most $\Del$ here.

For a lower field $F=D^aY^{b'}\widetilde U$ at order $n-1$,
\[
 \|\rho J_e F\|_{\mathcal V}\lesssim_\delta\Del,\qquad
 \|D\rho J_e F\|_{\mathcal V}\lesssim_\delta\nj+\!C_\delta\Del
\]
by Lemma~\ref{Eregbound} and $DF=F_{a+1,b'}$. Thus $\|H\rho J_e F\|_{\mathcal V}$ is of type $\obs$ by \eqref{Ehalfineq}. Moving $H$ to the left uses $[H,J_e]F=T_H J_e F$, bounded by \eqref{Ecommhalf}. Terms with a differentiated $H$ at this stage use at most $n-2$ field derivatives and are estimated below. This proves \eqref{Erelation}.
In the order-$n$ equation the same interpolation also handles a single commutation with $H$ on an order-$(n-1)$ field. Use the proof of \eqref{Ecommhalf} with $H_1=[H,D]$ or $[H,Y]$ in place of $H$. An additional bracket with $Y$ or $D$ preserves relative half order by the same symbol differences. The extra fixed coefficient derivative is within the low allowance. In all these uses the operator in question acts only in space and commutes with $\rho$.
For a differential word of length $n$ expand its commutator with $B$ by the product rule. A single derivative on a coefficient of the principal vector field leaves order $n$ on the field. Keep these terms explicitly. When a word must be reordered, $[D,Y]=(D\upsilon)D$ replaces two letters by one. The new coefficients from $Y$ are prescribed. If the remaining order is $j<n$, the number of derivatives on a varying principal coefficient is at most $n-j+1$. The fixed offset allows this one extra derivative.

For $H$, iterated commutators can be grouped by moving the coefficient operator to the left of the remaining word. In a bracket with $Y=\dx+\upsilon D$, the time derivative differentiates the operator while the commutator with $\upsilon D$ preserves physical order. On the fixed singular part, this follows by applying $\upsilon(\ell)D_\ell+D_{\ell'}(\upsilon(\ell')\,\cdot)$ to the kernel. The difference $\upsilon(\ell)-\upsilon(\ell')$ cancels the extra pole. Equivalently local symbol differences give the same order, including for a further commutator with $\chi$. Only prescribed $\upsilon$ is differentiated in this part.

For a smooth kernel \eqref{Ktransport} differentiates either spatial argument. The time derivative of the input cancels. Iterating $i$ times therefore costs at most $i$ derivatives in total on the varying kernel, plus the fixed allowance for the norm estimates. Derivatives in $x$ still on the field are counted on that field. Products with $a_r$ have fixed coefficients. The local scalar coefficients from $v_{\rm b}$ can already contain $Dv_{\rm b}$.

For a relative half-order term on a field of order $j\le n-2$, one may pay one full spatial derivative and use $\mathcal U_{j+1}$. The varying coefficient needs at most $n-j+1$ derivatives plus the spatial norm offsets. Two beyond $n-(j+1)$ fit in 32 by Lemma~\ref{Ehalfcomm}. The case $j=n-1$ was handled by interpolation above. Thus every lower term either costs $\Del$ or has type $\obs$. This argument uses linear dependence of $P$ on its varying coefficient entries. It never multiplies two independent high bounds.
\end{proof}
\begin{defn}[Transport commutators]\label{Ebrackets}
For the vector fields of \eqref{eq:Eframe} write $[A_1,A_2]=A_1A_2-A_2A_1$ and set
\begin{equation}\label{eq:Ebrackets}
\begin{aligned}
 \mathcal D=[B,D]&=(-D\gamma+R D\upsilon)D+(DR)Y,\\
 \mathcal Y=[B,Y]&=(\gamma D\upsilon-Y\gamma)D+(YR)Y .
\end{aligned}
\end{equation}
For either vector field $\mathcal C\in\{\mathcal D,\mathcal Y\}$ with coefficients $\mathcal C=C_D D+C_Y Y$, let
\begin{equation}\label{eq:Elist}
 \mathcal C[E_{a,b'}]=C_D E_{a+1,b'}+C_Y E_{a,b'+1}
             \qquad(a+b'=n-1).
\end{equation}
\end{defn}
\begin{lem}[Equations for the pure derivatives]\label{Etops}
In the notation of \eqref{eq:Eraw} and \eqref{eq:Elist},
\begin{align}
 \mathcal L V&=-R\rho'\Wj+n\mathcal Y[E_{0,n-1}]+T_B V+\obs ,
       \label{Etopv}\\
 \mathcal L W&=-R\rho' S_{n0}+n\mathcal D[E_{n-1,0}]+T_B W+\obs ,
       \label{Etopw}\\
 T_B&=e^2 J_e\{\mathcal Y Y+Y\mathcal Y+
                  \delta^2(\mathcal D D+D\mathcal D)\} .\nonumber
\end{align}
\end{lem}
\begin{proof}
Equation \eqref{eq:Ebrackets} follows from \eqref{eq:Eframe} and $[D,Y]=(D\upsilon)D$. By Lemma~\ref{Etrade} the lower commutator terms are of type $\obs$. The data term is bounded by $C_\delta\mathcal G_n(E)$ since $w^2\le1+r$.
The principal commutator with a pure power has $n$ possible positions. Moving its coefficients left costs only lower fields, as does reordering inner derivatives. The smoothing commutator is $\rho(T_B+T_H) S_{ab'}$. Moving $\rho$ through the operators costs $O(\Del)$ by \eqref{Erawest} and Lemma~\ref{Ehalfcomm}. The remaining $T_H$ term costs $C_\delta\sqrt e\,\nj$ and has type $\obs$.

The order-$n$ derivative of the preliminary error $-R\lambda'U$ can have one derivative on an order-$(n-1)$ field. To estimate it, place a smooth time cutoff equal to one on the support of $\lambda'$ and zero near the support of $\rho$. Write this error as one derivative of a localized lower field plus lower terms. The separated cutoff estimate of Lemma~\ref{Eregbound} pays the potential $1/e$ before multiplication by $\rho$. All constants use the fixed separation.
\end{proof}
\begin{lem}[Estimate along the transport]\label{Etangent}
For $V$ in \eqref{eq:Eraw},
\begin{equation}\label{Eeb}
                     e\|BV\|_{\mathcal V}\ \text{has type }\obs .
\end{equation}
For $Z=D,Y$ and smooth bounded $g$ with bounded derivatives, $e^2J_e g Z BV$ and $e^2 J_e g B ZV$ are of the same type.
\end{lem}
\begin{proof}
Use $\mathcal L=B I+H$ in \eqref{Etopv} before any absorption. By \eqref{Erawest},
\[
 e\|R\rho'\Wj\|_{\mathcal V}\lesssim_\delta\Del .
\]
The commutator with $Y^n$ costs at most a fixed multiple of $\nj$ before multiplication by $e$. The same crude estimate suffices on $T_BV$ by Lemma~\ref{Ehalfcomm}, allowing dependence on $\delta$. For the last term,
\begin{align*}
 e\|HV\|_{\mathcal V}
 &\lesssim e\|V\|_{\mathcal V}^{1/2}
      \big(\|DV\|_{\mathcal V}+\|V\|_{\mathcal V}\big)^{1/2}\\
 &\lesssim_\delta \sqrt{\nj\Del}+e\nj ,
\end{align*}
since $e^2\|DV\|_{\mathcal V}\lesssim_\delta\Del$. This proves \eqref{Eeb} by Young's inequality. No boundedness of the unscaled $BV$ independent of $e$ has been assumed.
Apply $eJ_e g Z$ at fixed $\delta$ to $e BV$ in \eqref{Eeb}. The cost $1/\delta$ for $Z=D$ is fixed in \eqref{eq:Eadjust}. Reversing $Z,B$ contributes at most a first derivative in the middle and thus costs $C_\delta e\nj$.
\end{proof}
\begin{lem}[Reduction to the observation of $V$]\label{Eabsorbv}
For $\kappa=\delta^2$ and $\delta$ sufficiently small depending only on $n,h_0$ and the low bounds,
\begin{equation}\label{eq:Ereduce}
 \|V\|_{\mathcal V}\le C\|V\|_{Z_{-6}(p_r)}+\obs .
\end{equation}
\end{lem}
\begin{proof}
The following identities hold without dividing by the possibly small transport coefficient $\gamma$,
\begin{align}
 \mathcal Y&=(D\upsilon)B+u_D D+u_Y Y,
      &u_D&=-Y\gamma,\quad u_Y=YR+R D\upsilon,\label{Eyd}\\
 \mathcal D&=R\beta B+R\beta Y+v_D D,
      &v_D&=-a_r Dv_{\rm b}+R\{mDh_{\rm b}+\beta(mh_{\rm b}-\upsilon)\} .\label{Edd}
\end{align}
For the second use $DR=R a_r\beta$ and differentiate $\gamma=a_r v_{\rm b}+R(\upsilon-mh_{\rm b})$. The $D\upsilon$ term cancels. The coefficient on $Y$ after expanding $R\beta(B+Y)$ is exactly $DR$.

At fixed small $\kappa$ the coefficients $u_D,u_Y,v_D$ are $O(\kappa)+o_E(1)$, with the $O(\kappa)$ estimate through order $20$ in $(x,\ell)$. For $r\le 3\kappa$ use $R=O(\kappa)$, $Yv_{\rm b}=O(S)$, and
\[
           YR=R a_r(-T'/2+\upsilon\beta).
\]
Above $2\kappa$ one has $\upsilon=jT'$, $D\upsilon=0$, $m=T'+4/x$ and $b\ge 2\kappa/S$. Thus $mh_{\rm b}-\upsilon$ and $Y(mh_{\rm b}-\upsilon)$ tend uniformly to zero there. This includes cancellation of the $T''$ term. Also $Y\log r=-T'/2+\upsilon\beta=o_E(1)$. The same estimates hold through order $20$ by \eqref{eq:Eends} and \eqref{eq:Ecoeffbounds} with $i=0$. Indeed the errors on $r\ge 2\kappa$ are $O_\kappa(S+1/x)$ at these orders. On $\kappa\le r\le 2\kappa$, each $\partial_x^aD^b\vartheta(r/\kappa)$ is bounded independently of $\kappa$ by the chain rule and the bounds on the positive-order derivatives of $\log r$.

In $\mathcal Y[E_{0,n-1}]$ the transport part of \eqref{Eyd} is of type $\obs$ by \eqref{Erelation}. On $r\le3\kappa$, $\gamma$ is bounded below for late starts. There $E_{1,n-1}=(R/\gamma)V+\obs$, in the sense of smooth cutoffs, and $R/\gamma=O(\kappa)$. Use a transition between $2\kappa$ and $3\kappa$. Elsewhere the small exterior coefficients multiply the full sum $\nj$. Therefore
\[
              \|\mathcal Y[E_{0,n-1}]\|_{\mathcal V}
                 \le C\kappa\|V\|_{\mathcal V}+\obs .
\]
Apply \eqref{Eyd}--\eqref{Edd} inside $T_BV$. Derivatives falling on the displayed coefficients and switching $D,Y$ give first-order terms, costing $C_\delta e\nj$. Terms involving $B$ have type $\obs$ by Lemma~\ref{Etangent}. What remains, modulo such terms, is
\[
 2e^2 J_e\left\{ u_D DY+u_Y Y^2+
             \delta^2 R\beta YD+\delta^2 v_D D^2\right\}V .
\]
Move the coefficients to the input of the derivative products, creating only first-order remainders. There their multiplication norm is bounded by the indicated sizes with fixed spatial derivatives. Apply \eqref{Eopreg} to the two scaled derivatives in each product.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Product & Coefficient size in late limit & Scaling cost & Result\\\midrule
$e^2 DY$ & $C\kappa$ & $\delta^{-1}$ & $C\kappa/\delta$\\
$e^2 Y^2$ & $C\kappa$ & $1$ & $C\kappa$\\
$e^2 YD$ & $C\delta^2$ & $\delta^{-1}$ & $C\delta$\\
$e^2 D^2$ & $C\delta^2\kappa$ & $\delta^{-2}$ & $C\kappa$\\\bottomrule
\end{tabular}
\end{center}
For example, the last entry uses $v_D$, after the piece $R\beta B$ has been removed. Leaving the original coefficient in that entry would have given only $O(1)$. The limiting constants in this table are independent of $\delta,\kappa$.

Use \eqref{Eseinput} in \eqref{Etopv} with $\rho'\ge0$. It gives
\begin{equation}\label{eq:Vpre}
 \|V\|_{\mathcal V}\le C_n(\kappa/\delta+\kappa+\delta)\|V\|_{\mathcal V}+
        C\|V\|_{Z_{-6}(p_r)}+\obs .
\end{equation}
With $\kappa=\delta^2$ the first coefficient on the right is $O_n(\delta)$, which proves \eqref{eq:Ereduce}.
\end{proof}

\subsection{Observation and recovery after a delay}\label{Eobserve}
\begin{lem}[One more time derivative with a factor $R$]\label{Elower}
For $j=0,\ldots,n$ set $A_j=\dx^j\widetilde U$ on $\R^2$. In full-line norms,
\begin{equation}\label{Elowerest}
 \|A_{n-1}\|_{\mathcal V}+\|R A_n\|_{Z_{-2}(w)}\lesssim\Del.
\end{equation}
\end{lem}
\begin{proof}
The operator $\mathcal L$ has the form $-R\dx+\mathcal P_s$, where $\mathcal P_s$ has at most one spatial derivative with bounded coefficients. On the preliminary field,
\[
 R\dx\widetilde U=\mathcal P_s\widetilde U
      -\lambda G/(1+r)+R\lambda' U .
\]
Differentiate $n-1$ times. The worst spatial term has one $D$ or $N_x$ on a lower derivative. Both map the relevant entries of $\mathcal H_{-1}$ into $H^{-2}$ after weighting. Derivatives on coefficients are charged to $M_{n-j}$ for a field of order $j<n$. The data term uses $w^2\le1+r$. This argument includes $n=1$. The preliminary cutoff contributes only derivatives of order at most $n-1$.

All such estimates use square summation of unit spatial patches. For integer orders this equivalence follows from the product rule and a smooth partition with bounded overlap, then duality. Fractional orders follow by the same retraction and extension maps and interpolation. Relative derivatives of the weights are bounded. In particular on two patches $p,q$ at the same time,
\[
 b_p/b_q\lesssim\e^{\Delta/2},\qquad
 w_p/w_q\lesssim\e^{\Delta/4}.
\]
Each radial index has at most two signs. The smooth tails are summable with these ratios. A comparison of weighted norms below always uses smooth quotients. In particular $0<q_1\lesssim q_2$ with bounded relative spatial derivatives through order $p$ implies
\[
             \|f\|_{Z_{-p}(q_1)}\lesssim\|f\|_{Z_{-p}(q_2)}
\]
by duality applied to $q_1/q_2$. Size alone would be insufficient at this order.
\end{proof}
\begin{defn}[Local time and frequency]\label{Eclock}
Let $(\varphi_i)_{i\ge0}$ be a family in $C_c^\infty((E+.3h_0,\infty);\R)$ with $\sum_i\varphi_i^2=1$ on $x\ge E+.4h_0$. Choose intervals of bounded overlap, with centers $x_i$ and lengths comparable to $h_0$, containing the supports, and require $\|\partial_x^k\varphi_i\|_\infty\le C_k h_0^{-k}$ for $k\ge0$. Set $S_i=S(x_i)$. On the $i$th interval use the local time $u=u_i(x)$,
\begin{equation}\label{eq:Eclock}
 u=S_i\big(\sigma(x)-\sigma(x_i)\big),\quad
 \sigma'=1/S,\quad a_i=\frac{\dd u}{\dd x}=\frac{S_i}{S},\quad
 r_i=S_i b,\qquad r\dx=r_i\partial_u .
\end{equation}
On each enlarged window $a_i,a_i^{-1}$ and their fixed derivatives are bounded independently of $i$. Use a positive smooth extension of $a_i$ bounded above and below with bounded derivatives on the line. It may be joined to one off a slightly larger window. Integrating gives a global diffeomorphism agreeing with $u$ on the window. Only supported products use $r\dx=r_i\partial_u$.
For the Fourier transform in $u$, $\partial_u\mapsto\ii\xi$, $\xi\in\R$, define the following functions and the operator $L_i$ on pairs,
\begin{equation}\label{eq:Efreq}
 k=S_i\xi,\qquad t_i=(1+|\xi|)r_i,\qquad m_i=1+t_i^{-\alpha},\qquad L_i=L_0-r_i\partial_u.
\end{equation}
For $p\ge0$ use the same notation in $u$ and in its Fourier variable,
\[
 \|F\|_{i,p}=\|r_i^\eta F\|_{L^2_u H^{-p}_\ell}
    =\|r_i^\eta\wh F\|_{L^2_\xi H^{-p}_\ell}
    =\|\wh F\|_{i,p},
\]
with $H^{-p}_\ell$ on each component.
\end{defn}
\begin{lem}[Fourier multiplier at negative spatial order]\label{Enegative}
In this lemma allow $0<\alpha\le1$ in \eqref{eq:Efreq}. Let $p\in\{0,\dots,6\}$ and let $B_0,E_0$ be pairs of distributions on $\R_u\times\R_\ell$. Put
\begin{equation}\label{eq:Esymbol}
 F=r_i\partial_u B_0+E_0,\qquad
 d_\alpha(\xi,\ell)=\frac{\ii\xi r_i\,t_i^{-\alpha}}{1+\ii\xi r_i}.
\end{equation}
If $\|F\|_{i,p}$, $\|B_0\|_{i,p}$ and $\|(1+r_i^{-\alpha})E_0\|_{i,p}$ are finite, then uniformly in $i$,
\begin{equation}\label{Egraph}
 \|m_i\widehat F\|_{i,p}\lesssim
 \|F\|_{i,p}+\|B_0\|_{i,p}+
             \|(1+r_i^{-\alpha})E_0\|_{i,p}.
\end{equation}
The estimate fails in general for $\alpha>1$.
\end{lem}
\begin{proof}
Substitution in \eqref{eq:Esymbol} gives
\begin{equation}\label{Efactor}
 m_i\widehat F=\widehat F+
 d_\alpha\big(\widehat B_0+\widehat F-\widehat E_0\big)
        +t_i^{-\alpha}\widehat E_0
\end{equation}
in local distributions, with the spatial factors in the displayed order.
Indeed, with $y=|\xi|r_i$,
\[
 |d_\alpha|=\left(\frac{|\xi|}{1+|\xi|}\right)^\alpha
 \frac{y^{1-\alpha}}{\sqrt{1+y^2}},\qquad
 \sup_{y>0}\frac{y^{1-\alpha}}{\sqrt{1+y^2}}
 =(1-\alpha)^{(1-\alpha)/2}\alpha^{\alpha/2}
\]
for $0<\alpha<1$. The maximum is at $y^2=(1-\alpha)/\alpha$. The quotient is assigned zero at $\xi=0$ in the actual symbol. For $\alpha=2/3$ the supremum is $2^{1/3}/\sqrt3$.
Pointwise modulus would be insufficient in $H^{-6}_\ell$. To include the spatial derivatives put $z=\ii\xi r_i/(1+\ii\xi r_i)$ and $L=r_i\partial_{r_i}$. For $\xi\ne0$, $|z|\le1$ and
\[
 Lz=z(1-z),\quad L^j d_\alpha=d_\alpha P_j(z),\quad
 P_{j+1}=(1-\alpha-z)P_j+z(1-z)P_j',\quad P_0=1 .
\]
The coefficient sums of these polynomials bound each fixed derivative. Since $D=\beta L$ on a function of $r_i$, repeated differentiation in $\ell$ gives bounded factors from the fixed chart. At zero frequency the whole symbol is zero. No derivative in $\xi$ is required. Multiplication is bounded on $H^p$ by Leibniz and hence on $H^{-p}$ by duality. The scalar spatial weight commutes with the multiplier.
Apply Plancherel to \eqref{Efactor}.
For the last term use $t_i^{-\alpha}=(1+|\xi|)^{-\alpha}r_i^{-\alpha}$ and Plancherel. The factor $r_i^{-\alpha}/(1+r_i^{-\alpha})$ and its spatial derivatives are bounded. This proof includes $\xi=0$ without a division by $\xi$.
For $\alpha=1$ the same argument applies, with the supremum of $1/\sqrt{1+y^2}$ equal to one. For $\alpha>1$ take $S_i\to0$, $E_0=0$ and $r_i^\eta B_0(u,\ell)=(\psi(u)\chi(\ell),0)$, where $\wh\psi\in C_c^\infty((1,2))$ and $\chi\in C_c^\infty((0,1))$ are nonzero. Then $\|F\|_{i,p}=O(S_i)$ for $E_0=0$ while the extra term grows as $S_i^{1-\alpha}$. Thus the endpoint is sharp for this test alone. Other parts of the inverse use strict inequalities.
\end{proof}
\begin{defn}[Two fields on a time window]\label{Ealign}
Return to $\alpha=2/3$. Take a smooth $\theta:[0,\infty)\to[0,1]$ equal to one up to $c_2/2$ and zero from $c_2$ onwards. Choose $c_2>0$ so small that on each time interval of Definition~\ref{Eclock} one has $r_i<c_F$ on the support of $\theta(r)$ and $\upsilon=0$ on an open enlargement. Write $\zeta_i(x,\ell)=\varphi_i(x)\theta(r(x,\ell))\rho(x)$ and $Z_i^0=\zeta_i\Wj$. In the global coordinate $u=u_i(x)$ let
\begin{equation}\label{eq:Ealign}
 K_i=(1-e^2\partial_u^2)^{-1},\qquad
 T_i=K_i(1-e^2\dx^2),\qquad
 Z_i=T_i Z_i^0,\qquad Z_i'=K_i(\zeta_i A_n).
\end{equation}
Here $K_i$ acts only in $u$ by the multiplier $(1+e^2\xi^2)^{-1}$, $\dx=a_i\partial_u$ after pullback, and $A_n$ is as in Lemma~\ref{Elower}. The symbols $Z_i,Z_i'$ denote pairs of fields on the $i$th interval after this change of coordinates and convolution on the line.
\end{defn}
\begin{lem}[Comparison of the two fields]\label{Edefect}
For a fixed Hilbert space $\mathcal H$ of spatial data and every $v\in L^2(\R_u;\mathcal H)$, uniformly in $i$ and small $e$,
\begin{equation}\label{eq:ETnorm}
 C^{-1}\|v\|_{L^2_u\mathcal H}\le\|T_i v\|_{L^2_u\mathcal H}
          \le C\|v\|_{L^2_u\mathcal H}.
\end{equation}
Moreover both $Z_i,Z_i'$ are supported in $r_i<c_F$ and
\begin{align}
 \Big(\sum_i\|Z_i-Z_i'\|_{i,3}^2\Big)^{1/2}
 &\lesssim_\delta e\|\Wj\|_{\mathcal V}\lesssim_\delta\Del,\label{Ealigned}\\
 \Big(\sum_i\|Z_i\|_{L^2_u\mathcal B(r_i^\eta)}^2\Big)^{1/2}
 &\lesssim\|V\|_{\mathcal V},\label{eq:Ewindow}\\
 \|\theta V\|_{Z_{-6}(p_r)}
 &\lesssim\Big(\sum_i\|Z_i\|_{i,6}^2\Big)^{1/2}.\label{eq:Ewindowinv}
\end{align}
\end{lem}
\begin{proof}
The change of time in \eqref{eq:Eclock} is independent of $\ell$. Convolution in $u$ therefore preserves the stated spatial support.
Indeed $\dx^2=a_i^2\partial_u^2+a_i(\partial_u a_i)\partial_u$. For $k_e(u)=\e^{-|u|/e}/(2e)$, the convolution kernel of $K_i$, one has
\[
 \|k_e\|_1=e\|k_e'\|_1=1,\qquad
 e^2 k_e''=k_e-\delta_0
\]
where $\delta_0$ is unit point mass. With $A=a_i^2$ and $C=a_i\partial_u a_i$,
\[
 A v''+C v'=(A v)''+((C-2A')v)' +(A''-C')v
\]
with primes denoting $u$ derivatives. These formulas and the integral triangle inequality prove the upper bound without differentiating the input. For the inverse use $J_x(1-e^2\partial_u^2)$ in $x$, where $J_x=(1-e^2\partial_x^2)^{-1}$, with the reciprocal derivative and the uniformly equivalent measures. The two compositions equal the identity on smooth rapidly decreasing functions, hence on the completion. This proves the claimed comparison even when $e|\xi|$ is of size one.
On an open set containing the support of $\zeta_i$ the adapted derivative equals $\dx$. There the equation defining $\Wj$ reads
\[
 (1-e^2\dx^2)\Wj=A_n+e^2\delta^2D^2\Wj .
\]
This is a distribution identity on the relevant patch, independent of the behavior of the inverse kernel outside it. Thus
\[
 Z_i-Z_i'=e^2 K_i\big(\delta^2\zeta_i D^2\Wj
        -2(\dx\zeta_i)\dx\Wj-(\dx^2\zeta_i)\Wj\big).
\]
Two spatial derivatives are available between $H^{-1}$ and $H^{-3}$. Integrate the one time derivative against $K_i$ in $u$, differentiating the coefficient and $a_i$ as well. This costs $C/e$ before the factor $e^2$. The supports of the inputs, prior to convolution, have bounded overlap. The weights $r_i^\eta$ and $w$ are equivalent on the core of each window. This proves \eqref{Ealigned} by \eqref{Erawest}. Apply \eqref{eq:ETnorm} before summing in $i$, first to $\mathcal B(r_i^\eta)$ and then to $Z_{-6}(r_i^\eta)$. Since $\sum_i\varphi_i^2=1$ on the support of $\rho$, these give \eqref{eq:Ewindow} and \eqref{eq:Ewindowinv}. Only the supports before convolution enter this argument.
\end{proof}

\begin{lem}[Estimate for the residual before regularization in $u$]\label{Eexpand}
For $\alpha=2/3$ in \eqref{eq:Efreq}, with $\zeta_i$ in Definition~\ref{Ealign},
\begin{equation}\label{eq:Eres}
 \left(\sum_i\|m_i\widehat{L_i(\zeta_i A_n)}\|_{i,6}^2\right)^{1/2}
       \lesssim_{n,h_0,c_2}\Del .
\end{equation}
\end{lem}
\begin{proof}
On the support of the time cut the original equation holds for $\widetilde U=U$. Put
\[
 C=P-(L_0-r\dx),\qquad C^{(a)}=\partial_x^a C
\]
where $C$ acts on spatial pairs, and $C^{(a)}$ differentiates only its coefficients and kernels. Its local spatial part has order at most one with coefficients $O(r)$, including any indicated time derivatives. The smooth kernel difference is $O(S\e^{-\Delta})$. Since $L_i=L_0-r\dx$ on the window,
\begin{align}
 L_i(\zeta_i A_n)
  ={}&\zeta_i\dx^n G -\sum_{a=0}^n\binom na\zeta_i C^{(a)}A_{n-a}
       +\sum_{a=1}^n\binom na\zeta_i(\dx^a r)A_{n-a+1}\notag\\
     &+[L_0,\zeta_i]A_n-r(\dx\zeta_i)A_n .\label{Eexpandall}
\end{align}
The term $a=1$ of the second sum has a plus sign. In $[L_0,\zeta_i]$ the off-diagonal multiplier $a_*$ commutes, and the normal contribution is $-[N,\zeta_i]$ in the second row.
For any lower field, $m_i\le1+r_i^{-\alpha}$ can be used after moving just the scalar $(1+|\xi|)^{-\alpha}$ outside the spatial norm. The source term then costs $\mathcal G_n$ since $r^\eta(1+r^{-\alpha})\lesssim1/w$ on the core. The local lower terms cost $M_{n-j}\mathcal U_j$ for field order $j<n$, since $r(1+r^{-\alpha})$ is bounded there. The kernel terms have the same bound by the kernel estimates below. Take squared sums throughout.

For the remaining terms, group each as $Q_i A_n$. The operator $Q_i$ may be a spatial derivative with coefficient, a multiplication, or a spatial kernel. These terms have at most fixed low derivatives on varying coefficients. We treat these terms by \eqref{Egraph}.
Use $F_i=Q_i A_n$ and differentiate a quantity with one fewer time derivative,
\[
 B_i=r^{-1}Q_i A_{n-1},\qquad
 E_i=\left(\frac{S'}{S}Q_i-\partial_x Q_i\right)A_{n-1}.
\]
The factor $r^{-1}$ acts on the output. The exact equality
\[
                   F_i=r_i\partial_u B_i+E_i
\]
uses $r_i\partial_u=r\dx$. The commutator of the time derivative with a kernel differentiates that kernel at fixed spatial arguments. The ordinary estimate on $F_i$ uses $Q_i R^{-1}$ applied to $R A_n$, with the inverse weight on the input. Interchanging these two sides in the normal term would require a justification.

For clarity, the following are sufficient spatial bounds on each enlarged window. The target after inserting the listed weights is $H^{-6}$ on both entries.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xll@{}}\toprule
Operator including weights & Input & Purpose\\\midrule
$r_i^\eta Q_i R^{-1} w^{-1}$ & $H^{-2}$ & Ordinary norm\\
$r_i^\eta r^{-1} Q_i w^{-1}$ & $H^{-1}$ & Lower field\\
$r_i^\eta(1+r_i^{-\alpha})(Q_i,\partial_x Q_i) w^{-1}$ & $H^{-1}$ & Differentiation error\\\bottomrule
\end{tabularx}
\end{center}
For local $Q_i$ of size $O(r)$ supported on the core, $r/R=1+r$ is bounded there and $r_i^\eta/w$ is bounded. A single spatial derivative causes no problem, also if it falls on $R^{-1}w^{-1}$ since relative derivatives are bounded. The local multiplier $D\theta$ in $[D,\zeta_i]$ lies where $r\asymp c_2$ and has the required bound with constants depending on $c_2$.
To check the three bounds also for the kernels, let $o$ and $a$ denote an output and an input patch, and write $r_o,r_a$ for their radii at a given time. The common weight cost is
\[
  \frac{(r_i)_o^\eta}{w_a}
       \lesssim (r_o/r_a)^\eta\lesssim\e^{\eta\Delta/2}.
\]
It suffices to check scalar sizes of smooth separated kernels after localization. A fixed number of derivatives on the relative factors preserves the inequalities.
For $\zeta_i(N_x-N)$ use the kernel bound $C S\e^{-\Delta}$. The first line of the table above uses $S/R_a=S+1/b_a\lesssim1$. The second uses $S/r_o=1/b_o\lesssim1$. The third uses $S(1+r_o^{-\alpha})\lesssim1$ since $b$ has a positive minimum and $\alpha\le1$. This last argument also handles the lower derivatives of the normal difference in \eqref{Eexpandall}. At $a$ time differentiations of the kernel use $M_a$ with the fixed allowance for spatial estimates.
For the local singularity of $[N,\theta]$, a first difference of $\theta$ lowers the order from one to zero. This also follows by the Fourier difference of the Lipschitz symbol on enlarged patches. Nonzero local terms lie where both radii are comparable to $c_2$ with constants depending on the proper truncation. For the smooth part the kernel has the cutoff difference on the two arguments. A nonzero difference requires
\[
       \max(r_o,r_a)\gtrsim c_2,\qquad
       \min(r_o,r_a)\lesssim c_2 .
\]
The same necessary inequalities, with harmless enlargements, hold after derivatives. In particular $R_a^{-1}$ and $r_o^{-1}$ individually cost at most $C_{c_2}\e^{\Delta/2}$. The additional weight costs at most $C_{c_2}\e^{\alpha\Delta/2}$. Thus the three lines in the table each spend at most $\eta/2+1/2=2/3$ of the exponent one. The remaining two-sided sum converges, including pairs on opposite wings.
By \eqref{Elowerest}, \eqref{Egraph} and bounded overlap in time we obtain
\[
 \left(\sum_i\|m_i\widehat{Q_i A_n}\|_{i,6}^2\right)^{1/2}
       \lesssim_{n,h_0,c_2}\Del.
\]
Together with the estimates for the lower derivatives and the source, this proves \eqref{eq:Eres}.
\end{proof}
\begin{lem}[Observation of the regularized time derivative]\label{Ecore}
At fixed $\delta,\kappa,c_2$ and for every $\varepsilon>0$, uniformly for small $e$,
\begin{equation}\label{Emainobs}
 \|V\|_{Z_{-6}(p_r)}
       \le \varepsilon\|V\|_{\mathcal V}+C_\varepsilon\Del .
\end{equation}
Consequently $\|V\|_{\mathcal V}$ is of type $\obs$ for the choice of parameters of Lemma~\ref{Eabsorbv}.
\end{lem}
\begin{proof}
By \eqref{eq:Eclock} and \eqref{eq:Efreq}, the Fourier transform takes $L_i$ to $L(k)$ at $k=S_i\xi$.
Plancherel here uses $\dd u=(S_i/S)\dd x$, uniformly comparable to $\dd x$ on the window. The constant $S_i^\eta$ is already in $r_i^\eta$. In the unscaled $\sigma$ transform these same factors give $S_i^{1/2+\eta}$. This verifies the normalization at the smallest frequencies.
For each window
\[
 \widehat{L_i Z_i'}=(1+e^2\xi^2)^{-1}
                  \widehat{L_i(\zeta_i A_n)} .
\]
This follows in distributions by translation invariance in $u$ of $L_i$. The multiplier has modulus at most one. Hence \eqref{eq:Eres} gives
\[
  \left(\sum_i\|m_i\widehat{L_i Z_i'}\|_{i,6}^2\right)^{1/2}
       \lesssim\Del.
\]
At fixed $e$, $Z_i$ lies in the frozen main space, $Z_i'$ at least in the indicated negative space by \eqref{Ealigned}. For each $i$ the spatial support is bounded since $b$ tends to infinity at both ends. The Fourier equation and required norms hold for almost every frequency. Equivalently one can first take bounded frequency intervals and then increase them.

Apply \eqref{Efrozen} to their transforms. Taking the $L^2_\xi$ and $\ell^2_i$ norms, then using \eqref{Ealigned}--\eqref{eq:Ewindowinv}, gives
\[
       \|\theta V\|_{Z_{-6}(p_r)}
       \le C\epsilon\|V\|_{\mathcal V}+C_\epsilon\Del .
\]
The first constant is independent of the chosen $\epsilon$. All fixed cutoff and smoothing parameters can enter the second. Away from the core use $R^{-1}$ bounded and $\|RV\|_{Z_{-3}(w)}\lesssim_\delta\Del$. To verify the latter assertion, expand $Y^n-\dx^n$. Every term of full order has at least one $D$ and thus is a bounded coefficient times a spatial derivative of a lower field. All other terms are lower fields. Consequently
\[
 \|RY^n\widetilde U\|_{Z_{-2}(w)}
 \lesssim\|RA_n\|_{Z_{-2}(w)}+C_n\Del\lesssim\Del.
\]
Use $R J_e F=J_e(RF)+[R,J_e]F$ with $F=Y^n\widetilde U$. The second term costs $C_\delta e\|J_e F\|_{\mathcal V}\lesssim_\delta\Del$ by \eqref{Erawest}. The first only requires boundedness of $J_e$ at constant order $-2$. Multiplication by $\rho$ gives the asserted bound, even at order $-2$. Combining the two regions gives \eqref{Emainobs} for every $\varepsilon>0$. Taking $\varepsilon$ small in \eqref{eq:Ereduce} proves the last assertion.
\end{proof}
\begin{lem}[Mixed derivatives]\label{Einner}
Let $a,b'\ge0$ be integers with $a+b'=n$. For each fixed $K>2$ and smooth cutoff $\psi$ supported in $0\le r\le K$, $\psi(r) E_{ab'}$ is of type $\obs$ in $\mathcal V$. Fix a smooth $\theta:[0,\infty)\to[0,1]$ vanishing up to $1$ and equal to one from $2$ onwards. For $R_0>0$ put $\theta_\infty(r)=\theta(r/R_0)$ and $W_0=\theta_\infty W$. For sufficiently large $R_0$,
\begin{align}
 \|\theta_\infty E_{ab'}\|_{\mathcal V}&\le C_n\|W_0\|_{\mathcal V}+\obs,\label{eq:Eoutrel}\\
 \|W\|_{Z_{-2}(w)}+\|W_0\|_{Z_{-6}(p_r)}&\lesssim_\delta\Del .\label{eq:Eoutobs}
\end{align}
The constant $C_n$ is independent of $R_0$.
\end{lem}
\begin{proof}
For any fixed $K>2$, on $r\le K$ one has $\gamma$ bounded below by a positive constant depending on $K$. Indeed for $r\le 2\kappa$ $\gamma=a_r+O(\kappa)+O(S)$, and above $2\kappa$ one has $\gamma=a_r+o_E(1)$. Multiplying \eqref{Erelation} by $\psi(r)/\gamma$ on this set expresses $\psi E_{a+1,b'}$ in terms of $\psi E_{a,b'+1}$ and an error of type $\obs$. Starting with the bound on $V$ in Lemma~\ref{Ecore}, iterate this identity to obtain the assertion for $\psi E_{ab'}$. A finite number of factors depending on $K$ only changes the final choice of the adjustable coefficients.
On $r\ge R_0$ we have
\[
       \gamma/R=O(R_0^{-1})+o_E(1).
\]
Starting with the pure spatial derivative $W$ and using \eqref{Erelation} in the opposite direction gives \eqref{eq:Eoutrel} since $R^{-1}$ is bounded on this support.
For $a\ge1$ the unsmoothed field $F_{ab'}$ already belongs to $Z_{-2}(w)$ with norm $O(\Del)$, since $F_{ab'}=D F_{a-1,b'}$ and the derivative on the right acts on a lower field. Thus $E_{ab'}$ has the same bound up to $C_\delta$ by Lemma~\ref{Ehilbert}.
This gives \eqref{eq:Eoutobs} since $p_r\le w$ and $p_r/w$ has bounded derivatives.
\end{proof}
\begin{lem}[Exterior energy]\label{Eouter}
With the parameters of Lemma~\ref{Ecore}, for $R_0$ sufficiently large one has $\|W_0\|_{\mathcal V}=\obs$ and hence $\nj=\obs$.
\end{lem}
\begin{proof}
Use \eqref{Etopw} in the equation of $W_0$. On $r>R_0$ the two coefficients of $\mathcal D$ in \eqref{eq:Ebrackets} are $O(R_0^{-1})+o_E(1)$ and those of $\mathcal Y$ are $o_E(1)$. Thus the first-order commutator term has size at most $C_n R_0^{-1}\|W_0\|_{\mathcal V}+\obs$ by Lemma~\ref{Einner}. For $T_B$ commute $\theta_\infty$ through the scaled second-order operator. The error costs $C_{\delta,R_0} e\nj$. Localize coefficients on the input side, extending to $r>R_0/2$ with the same small bounds. Fixed $\delta$ now suffices. The resulting size is at most $C_{n,\delta}R_0^{-1}\|W_0\|_{\mathcal V}+\obs$.

For $[\mathcal L,\theta_\infty]W$ the transport part costs a fixed transition norm. The local normal commutator is order zero from the first to the second entry, hence bounded in either balanced pair on the same wing. Its enlarged transition is within $r\le K$ for a fixed sufficiently large $K$ once $R_0$ is fixed. The smooth separated part maps $Z_{-2}(w)$ to $\mathcal V$ by the exponential kernel bound, including across opposite wings. Estimate \eqref{eq:Eoutobs} therefore handles even the distant input directly.

The remaining rising term is exactly $-R\rho'\theta_\infty S_{n0}$. Apply \eqref{Eseinput} with $W_0=\rho(\theta_\infty S_{n0})$. The presence of the time-dependent spatial cutoff in both factors leaves the sign unchanged. Hence
\[
 \|W_0\|_{\mathcal V} \le \frac{C_{n,\delta}}{R_0}\|W_0\|_{\mathcal V}+
                     C_\delta\Del+\obs .
\]
Take $R_0$ large enough and keep it fixed. It follows that $\|W_0\|_{\mathcal V}$ is of type $\obs$, and Lemma~\ref{Einner} gives the same for every regularized top derivative globally. The constant multiplying $\Del$ may now depend on the chosen finite $R_0$. Nothing here requires that constant to be small.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{delayed}]
\leavevmode\MakeLinkTarget*{proof.delayed}\label{pf:delayed}%
\resultnav{Proof of Proposition \getrefnumber{delayed}}
By Lemma~\ref{Eouter} and \eqref{eq:Eadjust}, at fixed order and delay,
\[
                 \nj\le \tfrac12\nj+C_{n,h_0}\Del
\]
for all sufficiently late starts and all sufficiently small $e$. To see why this is a genuine uniform estimate, first choose $\delta$ small and $\kappa=\delta^2$ as in Lemma~\ref{Eabsorbv} to obtain \eqref{eq:Ereduce}. Choose the core cutoff within the frozen support and $R_0$ from Lemma~\ref{Eouter}. Fix the small multiplier of $\|V\|_{\mathcal V}$ in \eqref{Emainobs}. All linear multipliers of the remaining adjustable errors are now fixed. Take their coefficients small enough for a total of $1/2$, and finally take the maximum of the finitely many starting thresholds and the minimum of the finitely many smoothing thresholds. High norms appear only in $\Del$.

In each constant-order weighted space used in the proof $J_e$ is bounded uniformly at fixed $\delta$ and converges strongly to the identity on lower fields. This follows on smooth compact data from $J_e-I=e^2J_e A_\delta$, then by density. For a field $f=D^aY^{b'}\widetilde U$ with $a+b'=n-1$ use
\[
       J_e Zf=ZJ_e f-[Z,J_e]f,\qquad Z=D,Y .
\]
The commutator tends strongly to zero on lower fields by the inverse identity, first on smooth compact data and then by the fixed-$\delta$ bound. This also follows by testing the adjoint resolvent. Thus $\rho J_e F_{ab'}$ converges in distributions to $\rho F_{ab'}$.

By weak compactness in the graph of the two defining norms of $\mathcal V$, the limit satisfies the same bound. On $x>E+h_0$ both cutoffs equal one. The frame change $Y=\dx+\upsilon D$ is triangular and invertible on the finite list of derivatives including lower ones, with bounded prescribed coefficients. It follows that \eqref{Egoal} holds for the given distribution solution.
\end{proof}
\subsection{Propagation to a common half-line}\label{ch:propagation}
\begin{defn}[Norms on an interval]\label{Tgoal}
Fix $d>0$ sufficiently large and choose $\Xstar$ so that Theorem~\ref{adjointthm} applies for $X\ge\Xstar$. For such $X$ let $I_X=(X,\infty)$. Take a smooth pair $u_0:[X,\infty)\times\R\to\R^2$ satisfying $|u_0|_{128}\le c_{\rm low}$ and $|u_0|_s<\infty$ for every integer $s\ge0$, in the notation of \eqref{eq:Dinputs} with $X_0=X$. Take $E=X$ in Definition~\ref{Ecoeff}, with $1\le M_i\le K_i$ in \eqref{eq:Ecoeffbounds} given by Corollary~\ref{Kcoefflevel} at $U=u_0$.

Given a real pair $G\in Z_1(1/w)$ on $I_X\times\R$, let $U\in\mathcal V$ solve $PU=G$ as in Lemma~\ref{transposition}. Use $w$ and $\mathcal G_n(X)$ from \eqref{eq:Eweight} and \eqref{eq:Ederivs}. For an interval $I\subset[X,\infty)$ and an integer $n\ge0$ set
\begin{equation}\label{eq:Tnorms}
 \mathcal W_n(I)=\sum_{i+j\le n}\|w\dx^i D^j U\|_{L^2(I;\mathcal H_{-1})},
 \qquad \mathfrak A_n=\mathcal G_n(X)+K_n\mathcal G_0(X).
\end{equation}
\end{defn}
\begin{prop}[One solution at every order]\label{commonprop}
\resultnav{Proposition \thethm. One solution at every order}
With $U$ as in Definition~\ref{Tgoal}, for every integer $n\ge0$ and each fixed $0<\tau\le1$ for which $\mathfrak A_n$ is finite,
\begin{equation}\label{Tfinalbound}
                 \mathcal W_n((X+\tau,\infty))\le C_{n,\tau} \mathfrak A_n ,
                 \qquad X\ge \Xstar .
\end{equation}
The constant may depend on $K_0$, the prescribed functions, $n$ and $\tau$. The threshold $\Xstar$ is independent of $n,\tau$ and $K_i$ for $i>0$.
\end{prop}

Proposition~\ref{delayed} bounds the derivatives of $U$ on a later interval depending on $n$. The next lemmas propagate these bounds back by an energy estimate in $\mathcal H_{-1}$. The \hyperref[pf:commonprop]{proof} of Proposition~\ref{commonprop} combines the two estimates. The argument uses no trace at $X$ and no boundary condition as $x\to\infty$.
\begin{defn}[Evolution on a bounded interval]\label{Tgen}
Let $I\subset\R$ be a compact interval of positive length in $x$. For $s,t\in\R$ write $\bH^s=H^s(\RR_\ell;\CC^2)$, $\bH=\bH^0$ and denote the operator norm from $\bH^s$ to $\bH^t$ by $\|\cdot\|_{s\to t}$. For $D=\partial_\ell$ define Fourier multipliers and a constant matrix by
\begin{equation}\label{eq:Tbessel}
 \Lambda=(100-D^2)^{1/2},\qquad L=\Lambda^{1/2},\qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
Given $f\in L^2(I;\bH)$, consider $Z\in L^2(I;\bH)$ solving in distributions
\begin{equation}\label{Tabseq}
       \dx Z=\A Z+f,\qquad
       \A(x)=a(x,\cdot)D+q(x,\cdot)JL+C(x).
\end{equation}
Let $a,q:I\times\R\to\R$ be measurable with $D^j(a,q)$ bounded for $0\le j\le3$. Let $C(x)$ be a measurable family of bounded operators on $\bH^0$ and $\bH^{-1}$ with $[D,C]$, $[D,[D,C]]$ bounded on $\bH^0$. For a family $T$ of spatial operators use $\ad_D^0T=T$ and $\ad_D^{p+1}T=[D,\ad_D^pT]$. Require
\[
 \A_p:=\ad_D^p\A:\bH^s\to\bH^{s-1}\quad(p=0,1,2,\ s=0,1),
 \qquad \A:\bH^{-1}\to\bH^{-2}.
\]
All these bounds are uniform for almost every $x\in I$. Unmarked spatial norms in the energy estimate use $\bH$.
\end{defn}
\begin{lem}[Commutators of Bessel powers]\label{Tbessel}
Let $\phi:\R\to\C$ have bounded derivatives through order $14$, including order zero. For real $|s|\le3$ and $|t|\le2$ the following maps are bounded,
\begin{equation}\label{eq:Tbcomm}
 [\Lambda^t,\phi]:H^s\to H^{s-t+1},
 \qquad \phi:H^s\to H^s .
\end{equation}
\end{lem}
\begin{proof}
For a compactly localized coefficient use $\lambda(\xi)=(100+\xi^2)^{1/2}$. The mean value formula and the ratio bound for $\lambda$ give
\begin{align*}
 |\lambda(\xi)^t-\lambda(\nu)^t|
 &\le C_t|\xi-\nu|\br{\xi-\nu}^{|t-1|}
                                      \lambda(\nu)^{t-1},\\
 \lambda(\xi)^u/\lambda(\nu)^u&\le C_u\br{\xi-\nu}^{|u|}.
\end{align*}
Multiply the first line by the output symbol with $u=s-t+1$ and the inverse input symbol. The remaining convolution has an integrable majorant by a Fourier moment of the coefficient. For $|s|\le3$, $|t|\le2$, at most 14 bounded derivatives on each coefficient localized to a unit-size interval suffice. The multiplication proof uses just the second line.

Use a smooth partition on integer windows. The sum of squared localized norms is equivalent to the full Sobolev norm, by the product rule at nonnegative integers, duality and interpolation. At distance at least one the Bessel kernels and each fixed number of derivatives decay faster than any power. Indeed frequency differentiation sufficiently many times gives an integrable symbol for each differentiated kernel off the origin. This makes the separated pieces summable. Only bounded scalar coefficients enter this argument.
\end{proof}
\begin{lem}[Energy in both time directions]\label{Tenergy}
Let $\A$ satisfy Definition~\ref{Tgen} and $B(x)$ be a measurable, uniformly bounded family of operators on $\bH$. Set
\begin{equation}\label{eq:TH}
 H=-Da+[q,L]J+C+C^*,\qquad c_B=\mathop{\rm ess\,sup}_{x\in I}(\|H(x)\|/2+\|B(x)\|)
\end{equation}
where $Da$ denotes multiplication by $\partial_\ell a$ and $C^*$ the adjoint in $\bH$. Then $H$ is bounded on $\bH$. If $v\in H^1(I;\bH)\cap L^2(I;\bH^1)$ and $\dx v=(\A+B)v+g$ with $g\in L^2(I;\bH)$, for all $s,x\in I$
\begin{equation}\label{Ttwo}
 \|v(x)\|\le \e^{c_B|x-s|}
       \left(\|v(s)\|+\int_{\min(s,x)}^{\max(s,x)}\|g(t)\|\dd t\right).
\end{equation}
\end{lem}
\begin{proof}
For $v\in\bH^1$, integrate first on compact smooth functions and then use density. Since $J^*=-J$ and $L^*=L$,
\begin{align}
 2\re\langle \A v,v\rangle
   &=\langle \big(-Da+[q,L]J+C+C^*\big)v,v\rangle .\label{Tenergyid}
\end{align}
In particular $H$ is Hermitian. For $[q,L]$, the proof of Lemma~\ref{Tbessel} at $t=1/2$ needs only the first Fourier moment to bound the output in $L^2$, since the derivative of the symbol of $L$ is bounded. Three bounded derivatives of $q$ suffice after localization. The fundamental theorem of calculus now gives
\[
 \left|\frac{\dd}{\dd x}\|v\|^2\right|
   \le 2c_B\|v\|^2+2\|g\|\|v\|\quad\text{for a.e. }x\in I.
\]
Use $(\|v\|^2+\epsilon^2)^{1/2}$ at a zero and decrease $\epsilon$ afterwards. For either order of the times $s,x\in I$ this proves \eqref{Ttwo}. Only the Hermitian part of the unbounded generator enters the growth rate.
\end{proof}

\begin{lem}[Propagation from an observation interval]\label{Tobserve}
Suppose $Y\in L^2(I;\bH^{-1})$ satisfies $\dx Y=\A Y+F$ with $F\in L^2(I;\bH)$ and $\A$ in the class of Definition~\ref{Tgen}. Let $\slab\subset I$ be a subinterval of positive length on which $Y\in L^2(\slab;\bH)$. Then
\begin{equation}\label{Tlift}
 \|Y\|_{L^2(I;\bH)}
 \le \e^{c|I|}\left[
  \left(\frac{|I|}{|\slab|}\right)^{1/2}\|Y\|_{L^2(\slab;\bH)}
        +|I|\|F\|_{L^2(I;\bH)}\right].
\end{equation}
The constant $c$ uses only low operator bounds.
\end{lem}
\begin{proof}
For $0<z\le1$ put $L_z=1-zD$ and $R_z=L_z^{-1}$, acting in $\ell$ on each component. With the Sobolev norm defined by the weight $(1+\xi^2)^{s/2}$, the symbol $(1-\ii z\xi)^{-1}$ gives
\[
 \|R_z\|_{s\to s}\le1,\qquad \|zR_z\|_{s-1\to s}\le1 .
\]
By the equation $Y\in H^1(I;\bH^{-2})$. For fixed $z$ in this range, $V_z=R_z^2Y$ therefore lies in $H^1(I;\bH)\cap L^2(I;\bH^1)$. The two factors supply the two spatial orders needed for \eqref{Ttwo}.

With $\A_p=\ad_D^p\A$ there is an exact operator identity
\begin{equation}\label{Tdoubleid}
 R_z^2 \A L_z^2
       =\A+2zR_z\A_1+z^2 R_z^2\A_2 =:\A+B_z.
\end{equation}
To check it, insert $R_z\A L_z=\A+zR_z\A_1$ between a further inverse on the left and $L_z$ on the right. Move the final $L_z$ through $\A_1$ using $\A_1 L_z=L_z\A_1+z\A_2$. In particular the second commutator has a plus sign. Both sides of \eqref{Tdoubleid} act from $\bH^1$ to $\bH$. The left goes via $\bH^{-1}$ and $\bH^{-2}$, so density proves the identity in precisely the required spaces.

For $0<z\le1$ the perturbations satisfy
\begin{align*}
 \|2zR_z\A_1\|_{0\to0}&\le2\|\A_1\|_{0\to-1},\\
 \|z^2R_z^2\A_2\|_{0\to0}&\le z\|\A_2\|_{0\to-1}.
\end{align*}
In the second bound we used one gain of a full order. In particular $\|B_z\|_{0\to0}$ is bounded independently of $z$ in this range. The spatial resolvent commutes with $\dx$, so
\[
 \dx V_z=(\A+B_z)V_z+R_z^2 F .
\]
Average \eqref{Ttwo} over $s\in\slab$ and take the $L^2$ norm in $x\in I$. Cauchy--Schwarz and contraction of $R_z$ on $\bH$ give the right side of \eqref{Tlift} as a uniform bound on $\|V_z\|_{L^2(I;\bH)}$. As $z\downarrow0$, $V_z\to Y$ in $L^2(I;\bH^{-1})$ by dominated convergence. Weak compactness in $L^2(I;\bH)$ and lower semicontinuity prove \eqref{Tlift}.
\end{proof}

\begin{defn}[Change of dependent variables]\label{Tsym}
Restrict $U,G$ in Definition~\ref{Tgoal} to a compact interval $I\subset[X,\infty)$ of positive length. Let $S_{\min}=\min_I S>0$. In terms of \eqref{eq:Dconj} and \eqref{eq:Eparam} define scalar functions, pairs and spatial operators on this interval by
\begin{equation}\label{eq:Tweights}
\begin{aligned}
 B&=\sqrt b,\quad \gamma=\sqrt{a_0},\quad p=1/r,\quad a=pc,\quad q=p\gamma,\quad d_0=d+6/x,\\
 F&=BU,\qquad g=-pBG,\qquad
 \N_x=BN_xB^{-1},\qquad E_x=\N_x-\Lambda .
\end{aligned}
\end{equation}
Thus $B$ here multiplies both components by $\sqrt b$. Set $Z=\Tx F$ and $f=\Tx g$, where
\begin{equation}\label{eq:Tchange}
 \Tx=\operatorname{diag}(\Lambda^{-1/2},\,\gamma\Lambda^{-1}),\qquad
 \Tx^{-1}=\operatorname{diag}(\Lambda^{1/2},\,\Lambda\gamma^{-1}).
\end{equation}
For spatial operators and integers $i,j\ge0$ define $T^{(i,j)}=\partial_x^i\ad_D^j T$ with $\partial_x$ acting only on the coefficients and kernels. Constants in the next three lemmas may depend on $S_{\min}^{-1}$ and the length of $I$.
\end{defn}
\begin{lem}[The conjugated normal derivative]\label{Tnormal}
For nonnegative integers $i,j$ with $i+j=k$ the operators $E_x^{(i,j)}$ are bounded on $H^s$ for $|s|\le2$ with norm at most $C_{I,k}M_k$. The smooth part of the conjugated kernel and its corresponding derivatives map $H^{-2}$ to $H^2$ with the same bound.
\end{lem}
\begin{proof}
Write $K_x^{\rm sm}=\Kk_x=N_x-N_{\rm loc}$ as in Definition~\ref{Ecoeff}. On integer patches $u,v$, with $\Delta_{uv}=||u|-|v||$, Definition~\ref{Ecoeff} gives
\begin{equation}\label{eq:Tkernel}
 |\dx^aD_\ell^bD_{\ell'}^c K_x^{\rm sm}|_{u,v}
     \le C_{a,b,c}M_i\e^{-\Delta_{uv}},\qquad a+b+c\le i+32 .
\end{equation}
Decompose
\[
 E_x=(N_{\rm loc}-\Lambda)
       +B[N_{\rm loc},B^{-1}]
       +B K_x^{\rm sm} B^{-1}.
\]
The difference between $N_{\rm loc}$ and the full $|D|$ is convolution with an integrable tail. Also $|\xi|-(100+\xi^2)^{1/2}$ is bounded. The local symbol is Lipschitz. For the last point, the derivative of the truncated tail symbol away from zero reduces to a bounded sine integral plus a smooth compact-interval term. Splitting at $1/|\xi|$ and integrating by parts beyond it gives a uniform bound. Equivalently differentiate the truncated finite-part kernel in frequency and use its odd principal value.

On neighboring spatial patches divide $B$ by its value at a common center. This leaves both this coefficient and its reciprocal bounded with fixed derivatives. The first symbol difference as in Lemma~\ref{Tbessel} proves the order-zero bound on the local commutator. $D$ commutes with the fixed convolution. Its repeated commutators with the product therefore act only on the two weight factors. These weights are prescribed.
The kernel multiplier $B(\ell)/B(\ell')$ costs at most $C\e^{\Delta_{uv}/4}$ on the two patches, with the same bound after fixed derivatives. The remaining matrix is dominated by $C\e^{-3\Delta_{uv}/4}$. It has bounded absolute row and column sums since each radial index has at most two signs. This includes interactions across opposite ends at the same radius. A commutator with $D$ differentiates the kernel by $D_\ell+D_{\ell'}$, by integration by parts on the input. After $p$ commutations the cost on the two arguments is $p$ in total, before fixed offsets.
At most two further derivatives on each argument suffice after localization for the $H^{-2}\to H^2$ bound. Including $i$ time derivatives leaves the order within $k+32$.
\end{proof}
\begin{lem}[Symmetrization]\label{Tentries}
The transformation \eqref{eq:Tchange} is a bounded isomorphism $\mathcal H_{-1}\to\bH$ uniformly on $I$. The pair $Z,f$ belongs to $L^2(I;\bH)$ and satisfies \eqref{Tabseq} with $d_1=d_0-a\beta/2$, $d_2=d_1+m/2+pDc$ and
\begin{equation}\label{eq:Tentries}
\begin{aligned}
 C_{11}={}&[\Lambda^{-1/2},a]D\Lambda^{1/2}
             +\Lambda^{-1/2}d_1\Lambda^{1/2},\\
 C_{12}={}&[\Lambda^{-1/2},p\gamma^2]\Lambda\gamma^{-1}
                  +p\gamma^2[L,\gamma^{-1}],\\
 C_{21}={}&-\gamma[\Lambda^{-1},p]\Lambda^{3/2}
           -\gamma\Lambda^{-1}pE_x\Lambda^{1/2},\\
 C_{22}={}&\gamma^{-1}(\dx\gamma-aD\gamma)
       +\gamma[\Lambda^{-1},a]D\Lambda\gamma^{-1}
       +\gamma\Lambda^{-1}d_2\Lambda\gamma^{-1}.
\end{aligned}
\end{equation}
Moreover the mixed derivatives of $g$ through order $j$ in $L^2(I;\bH^1)$ are bounded by $C_{I,j}\mathcal G_j(X)$.
\end{lem}
\begin{proof}
Since $a_0$ has a positive lower bound, the isomorphism follows directly from \eqref{eq:Tchange}. The second inverse first divides by $\gamma$ and then applies $\Lambda$. On $I$, $p$ and $a=pv_{\rm b}-mh_{\rm b}$ are bounded even as $|\ell|\to\infty$.
On solving $PU=G$ for $\dx U$, then multiplying by $B$, we obtain
\begin{align}
 \dx F&=\begin{pmatrix}
  aD+d_1 & p\gamma^2\\
   -p\N_x&aD+d_2
 \end{pmatrix}F+g,\qquad
 \N_x=BN_x B^{-1},\qquad g=-p B G,\label{Tweighted}\\
 d_1&=d_0-a\beta/2,\qquad d_2=d_1+m/2+pDc .\nonumber
\end{align}
The source sign follows from the negative time derivative in \eqref{eq:Dmatrix}. The differentiation in $D(c\,\cdot)$ acts \emph{before} division by $r$. In particular
\[
        pDc=pDv_{\rm b}-m(\beta h_{\rm b}+Dh_{\rm b}),
\]
which is bounded. Replacing it by $Da$ would change the momentum coefficient by $-a\beta$.
The two exact ratios needed for the norms are
\[
          \frac wB=\sqrt S\,R^{-1/6},\qquad
          p B w=S^{-1/2} R^{-1/6}.
\]
On $I$ the first is bounded above and below, the second is bounded above. Their required derivatives and those of $B/w$ are bounded too, since $\inf b>0$ and $\|D^k\log b\|_\infty<\infty$ for $k\ge1$. Thus \eqref{eq:transposition} implies $F\in L^2(I;\mathcal H_{-1})$. Derivatives of $g$ through order $j$ in $L^2(I;\bH^1)$ cost $C_{I,j}\mathcal G_j(X)$.

These calculations hold for distributions. The weight $B$ need not preserve tempered distributions. The known weighted norms define $F$ on the whole line, and Lemma~\ref{Tnormal} verifies the conjugated normal operator by localization. No Fourier transform of an exponentially growing multiplier is used.
Substitution of $F=\Tx^{-1}Z$ into \eqref{Tweighted} gives \eqref{eq:Tentries}.
For example, the upper right is $\Lambda^{-1/2}p\gamma^2\Lambda\gamma^{-1}$. Moving the first multiplier to the right of $p\gamma^2$ leaves $p\gamma^2 L\gamma^{-1}$ and a commutator. Its leading part is $qL$. In the lower left the leading part is $-\gamma p L$. The two diagonal transport coefficients are both $a$.

In the lower left entry the identity used before estimating either term is
\[
 -\gamma\Lambda^{-1}p\N_x\Lambda^{1/2}
   =-qL-\gamma[\Lambda^{-1},p]\Lambda^{3/2}
             -\gamma\Lambda^{-1}pE_x\Lambda^{1/2}.
\]
It requires the bound on $E_x$ after the spatial weight change. For example, on $\bH$ the last product goes through $H^{-1/2}$ and then $H^{1/2}$. The two terms containing $qL$ are paired before using the norm estimate in Lemma~\ref{Tenergy}.

The positive term $\gamma^{-1}\dx\gamma$ comes from $(\dx\Tx)\Tx^{-1}$. The negative $-a\gamma^{-1}D\gamma$ comes from differentiating the inverse spatial symmetrizer. These formulas can be read as identities $\bH\to\bH^{-1}$ after the spatial change. The time product rule follows in distributions since the coefficients and one time derivative act continuously in the spaces being paired.
\end{proof}
\begin{lem}[Bounds for the transformed coefficients]\label{Tremainder}
The operator $\A$ of Lemma~\ref{Tentries} satisfies the bounds of Definition~\ref{Tgen} with constants depending on $I$, $K_0$ and the prescribed functions. For integers $i,j\ge0$ with $i+j=k$ one has
\begin{align}
  \|C^{(i,j)}\|_{0\to0}&\le C_{I,k}K_k,\label{TCgrade}\\
  \|\partial_x^iD^j(a,q)\|_\infty
        &\le C_{I,k}K_{k-1}\qquad (k\ge1).\label{Tagrad}
\end{align}
\end{lem}
\begin{proof}
Time derivatives on operators in this notation act on their coefficients and kernels. For fixed $i+j=k$ the terms of $C^{(i,j)}$ from \eqref{eq:Tentries} have the same spatial orders as the original entries. For example
$\ad_D^j[\Lambda^{-1},a]=[\Lambda^{-1},D^j a]$. On the smooth kernel terms use Lemma~\ref{Tnormal}. The largest formal orders on composed pieces in the $\bH$ estimate are as follows.

\begin{center}\small
\renewcommand{\arraystretch}{1.27}
\begin{tabularx}{\linewidth}{@{}Xrl@{}}\toprule
Part & Total order & Reason\\\midrule
$[\Lambda^{-1/2},a]D\Lambda^{1/2}$ & $0$ & $-3/2+1+1/2$\\
$[\Lambda^{-1/2},p\gamma^2]\Lambda\gamma^{-1}$ & $-1/2$ & $-3/2+1$\\
$p\gamma^2[L,\gamma^{-1}]$ & $-1/2$ & first symbol difference\\
$\gamma[\Lambda^{-1},p]\Lambda^{3/2}$ & $-1/2$ & $-2+3/2$\\
$\gamma\Lambda^{-1}pE_x\Lambda^{1/2}$ & $-1/2$ & $-1+0+1/2$\\
$\gamma[\Lambda^{-1},a]D\Lambda\gamma^{-1}$ & $0$ & $-2+1+1$\\
Scalar terms and conjugated $d_i$ & $0$ & multiplication\\\bottomrule
\end{tabularx}
\end{center}
Each remaining multiplier is bounded on its input and output orders.

In particular $C$, $[D,C]$ and $[D,[D,C]]$ are bounded on $\bH$ with low constants. Moreover $C$ preserves $\bH^{-1}$. Indeed $[D,C]^*=[D,C^*]$ on tests, since $D^*=-D$. The $\bH$ bounds for $C^*$ and its commutator give its $\bH^1$ bound by the product rule in distributions. Duality gives the desired negative order. The same proof gives the positive order for $C$ itself.
In any differentiated product count only the derivatives above a fixed starting expression on each factor. A varying factor with $i$ additional derivatives can use $K_i$ including all fixed offsets in the norm estimates. If $\sum i_\alpha\le j$ with $j\ge1$, then
\[
            \prod_\alpha K_{i_\alpha}
             \le C_j K_j^{\sum i_\alpha/j}\le C_jK_j .
\]
The number of factors at a fixed level is bounded in terms of that level and the fixed formulas. This argument applies to the chain rule for $\gamma,\gamma^{-1}$ because $a_0$ is bounded below. For instance the term $\gamma^{-1}\dx\gamma$ has one initial derivative. Each extra derivative is distributed among these factors, with any undifferentiated reciprocal bounded at low order.
At fixed spatial order Lemma~\ref{Tbessel} uses at most 14 derivatives and Lemma~\ref{Tnormal} uses at most four beyond the differentiated kernel. Even allowing 20 per varying factor for these estimates and one initial derivative in the starting expression stays within 32. This gives \eqref{TCgrade} and \eqref{Tagrad}.
For the second inequality one derivative is assigned to the fixed allowance. Extra fixed derivatives used on the same multiplier are still within the allowance.
Whenever only a fixed few derivatives occur, take the bound directly from $M_0\le K_0$ using the derivative allowances in \eqref{TCgrade} and \eqref{Tagrad}. This applies throughout Definition~\ref{Tgen}, including $\A_1=[D,\A]$ and $\A_2=[D,[D,\A]]$. The high $K_k$ in \eqref{TCgrade} will multiply already controlled lower fields. No such factor multiplies the new derivative inside the exponential. On the finite interval the fixed scalar ratios in \eqref{eq:Tweights} can be large, independently of any high norm.
\end{proof}

\begin{lem}[Estimates on a later half-line]\label{Ttail}
For nonnegative integers $i,k,j,n$ with $i+k\le j\le n$,
\begin{equation}\label{Tprod}
                 K_k \mathfrak A_i\lesssim_j \mathfrak A_j .
\end{equation}
For $n\ge1$, $0<\tau\le1$ and $\mathfrak A_n<\infty$ there is an $X_n\ge\Xstar$ depending only on $n,\tau$ and the low bounds such that, with $X'=\max(X,X_n)$, for all $j\le n$
\begin{equation}\label{Ttails}
     \mathcal U_j(X'+\tau/2)\le C_{n,\tau} \mathfrak A_j .
\end{equation}
\end{lem}
\begin{proof}
First verify the interpolation of the data. The norms $\mathcal G_i(X)$ are equivalent to taking derivatives through $i$ of $G/w$ in $L^2_x\bH^1$ by the product rule and bounded relative derivatives of $w$. For a fixed $j\ge1$ extend each component $v$ of $G/w$ in time by setting, for $t>0$,
\[
  v(X-t)=\sum_{m=1}^j c_m v(X+mt),\qquad
                  c_m=(-1)^{m-1}m\binom{j+1}{m+1}.
\]
These are Lagrange values at one for the nodes $-1,\ldots,-j$. Derivatives match through $j-1$ since $\sum c_m(-m)^i=1$ there. The extension is bounded at levels zero and $j$ by change of variables, first on smooth fields and then by density or the one-variable Sobolev trace. A fixed spatial derivative is retained on every entry. Fourier interpolation of the two-variable order with this fixed factor gives
\[
           \mathcal G_i(X)\lesssim_j \mathcal G_0(X)^{1-i/j}\mathcal G_j(X)^{i/j}.
\]
In particular for $i+k\le j$,
$K_k \mathfrak A_i$ has the bound \eqref{Tprod}.
For $K_k\mathcal G_i$ bound it by $C_j\mathcal G_j^{i/j}(K_j\mathcal G_0)^{1-i/j}$, then use weighted arithmetic-geometric mean. For $K_k K_i\mathcal G_0$ use the sum of indices. At $j=0$ one uses the low bound for $K_0$ directly.
Let $h=\tau/(2n)$ and choose $X_n$ to dominate the finitely many $E_j(h)$ of Proposition~\ref{delayed} for $1\le j\le n$, as well as $\Xstar$.
Start at \eqref{eq:transposition} and apply \eqref{Egoal} at $X'+(j-1)h$ for order $j$. All previously controlled norms decrease upon restriction. Equation \eqref{Tprod} closes the induction at each successive level. Since $jh\le\tau/2$, this proves \eqref{Ttails}.
\end{proof}
\begin{lem}[Restriction to a bounded interval]\label{Tsegment}
For $X<X_n$ in Lemma~\ref{Ttail} set
\begin{equation}\label{eq:Tsegment}
 I=[X,X_n+\tau],\qquad \slab=[X_n+\tau/2,X_n+\tau].
\end{equation}
Then for all $j\le n$ the fields of Definition~\ref{Tsym} satisfy
\begin{equation}\label{Tingredients}
 \|D^j Z\|_{L^2(\slab;\bH)}+
 \sum_{i+k\le j}\|\dx^i D^k f\|_{L^2(I;\bH)}
       \lesssim_{n,\tau} \mathfrak A_j.
\end{equation}
The constant is independent of $X$.
\end{lem}
\begin{proof}
The entire first interval lies in $[\Xstar,X_n+\tau]$. Its length and the reciprocal of the minimum of $S$ there are bounded by constants depending only on the allowed data and $n,\tau$. The observation has length $\tau/2$ regardless of $X$.
By Lemma~\ref{Tentries}, $Z,f\in L^2(I;\bH)$.
For the first term of \eqref{Tingredients} commute the spatial derivatives through the weights and $\Tx$. Derivatives on $B$ have bounded ratios and commute past $D$ by a lower-order sum. Derivatives on $\gamma$ after $\Lambda^{-1}$ act on an $L^2$ field. Those of order $p$ cost at most $C_nK_p$ and leave level $j-p$ in \eqref{Ttails}. Use \eqref{Tprod}. The bound for $f$ follows in the same way from $g$ on the entire segment. The integrated estimates do not require any value of a highest derivative at a single time.
\end{proof}
\begin{lem}[Spatial derivatives on $I$]\label{Tinduction}
Under the hypotheses of Lemma~\ref{Tsegment}, for $0\le j\le n$,
\begin{equation}\label{Tspatial}
      D^jZ\in L^2(I;\bH),\qquad \|D^j Z\|_{L^2(I;\bH)}\le C_{n,\tau}\mathfrak A_j .
\end{equation}
\end{lem}
\begin{proof}
At $j=0$ use Lemma~\ref{Tobserve} and \eqref{Tingredients} for $Z$. Suppose \eqref{Tspatial} has been proved below $j$.
Write $Y_j=D^j Z$. Then by induction and \eqref{Tingredients}
\[
     Y_j\in L^2(I;\bH^{-1}),\qquad Y_j|_{\slab}\in L^2(\slab;\bH).
\]
We need an equation whose other terms already lie in $L^2(I;\bH)$. A single derivative on the coefficient of $L$ leaves $L Y_{j-1}$, which need not have this regularity yet. Split it exactly,
\begin{equation}\label{TsplitL}
     L Y_{j-1}=P_1Y_j+P_0Y_{j-1},\qquad
 P_1=-D\Lambda^{-3/2},\qquad P_0=100\Lambda^{-3/2}.
\end{equation}
Here $P_0,P_1$ are multipliers local to this argument. The equality follows from $\Lambda^2=100-D^2$. Both multipliers are bounded at every fixed order.

Let $C_p=\ad_D^p C$. Using $p$ as a derivative index, expansion in distributions gives
\begin{align}
  \dx Y_j&=\A^{[j]}Y_j+F_j,\label{Tdifferentiated}\\
  \A^{[j]}&=\A+j(Da)\Id+j(Dq)JP_1,\nonumber\\
  F_j&=D^j f+j(Dq)JP_0Y_{j-1}
       +\sum_{p=1}^j\binom jp C_p Y_{j-p}\notag\\
     &\hspace{4mm}+\sum_{p=2}^j\binom jp
       \big((D^p a)Y_{j-p+1}+(D^p q)JL Y_{j-p}\big).\nonumber
\end{align}
The first term involving $C$ without a commutator belongs to $\A Y_j$. The last sum is empty at $j=1$. The two additions to $\A$ and their first two spatial commutators are bounded with constants using $j$ and low norms only. They preserve $\bH^{-1}$. Thus the propagation lemma applies to $\A^{[j]}$.

The identity follows by testing the differentiated equation on smooth fields. All operators on the right extend to the stated spaces, using the commutator expansion and Lemma~\ref{Tremainder}. Spatial approximation at order $j-1$ therefore gives the identity without assuming $Y_j\in\bH$.
By the induction hypothesis and \eqref{TCgrade}--\eqref{Tagrad} the terms in $F_j$ satisfy the following $L^2(I;\bH)$ bounds, up to factors depending on $n,\tau$ and the fixed low bounds.
\begin{center}\small
\renewcommand{\arraystretch}{1.32}
\begin{tabularx}{\linewidth}{@{}Xll@{}}\toprule
Source & Bound up to constants & Largest field order\\\midrule
$D^j f$ & $\mathfrak A_j$ & data\\
$j(Dq)JP_0Y_{j-1}$ & $\mathfrak A_{j-1}$ & $j-1$\\
$C_pY_{j-p}$, $1\le p\le j$ & $K_p \mathfrak A_{j-p}$ & $j-p$\\
$(D^p a)Y_{j-p+1}$, $p\ge2$ & $K_{p-1} \mathfrak A_{j-p+1}$ & $j-p+1$\\
$(D^p q)JL Y_{j-p}$, $p\ge2$ & $K_{p-1}(\mathfrak A_{j-p}+\mathfrak A_{j-p+1})$ & $j-p+1$\\\bottomrule
\end{tabularx}
\end{center}
For the last row use $\|L v\|\le C(\|v\|+\|Dv\|)$, which follows from the symbol. All field orders on the last four rows are strictly below $j$. The sum of the coefficient index and field index never exceeds $j$. By \eqref{Tprod},
\[
         \|F_j\|_{L^2(I;\bH)}\le C_{n,\tau} \mathfrak A_j.
\]
Use \eqref{Tingredients} on $\slab$ and apply \eqref{Tlift} to \eqref{Tdifferentiated}. We obtain \eqref{Tspatial}. In the energy growth rate the only new multiplier at step $j$ is the bounded perturbation in $\A^{[j]}$. In particular no $K_j$ is in the exponential and no trace of $Y_j$ at an endpoint has been used.
\end{proof}
\begin{lem}[Mixed derivatives and inversion of \eqref{eq:Tchange}]\label{Tmixed}
Under the hypotheses of Lemma~\ref{Tsegment}, for nonnegative integers $a,b$ with $a+b=j\le n$,
\begin{equation}\label{eq:Tboth}
 \|\dx^aD^b Z\|_{L^2(I;\bH)}+\mathcal W_j(I)\lesssim_{n,\tau} \mathfrak A_j .
\end{equation}
\end{lem}
\begin{proof}
Now write $Z_{a,b}=\dx^aD^b Z$, using $a,b$ as indices in this paragraph only. Work in $L^2(I;\bH)$, first inducting on $j=a+b$, then on $a$. Equation \eqref{Tspatial} gives the case $a=0$. For $a\ge1$, the equation yields
\begin{align}
 Z_{a,b}&=\A Z_{a-1,b}+\dx^{a-1}D^b f\notag\\
   &\quad+\sum_{\substack{0\le i\le a-1,\ 0\le k\le b\\i+k\ge1}}
     \binom{a-1}{i}\binom bk
     \A^{(i,k)}Z_{a-1-i,b-k},\label{Tmixedid}
\end{align}
where $\A^{(i,k)}=\partial_x^i\ad_D^k\A$. The leading term needs $Z_{a-1,b}$ and $Z_{a-1,b+1}$. The latter has the same total order but one fewer time derivative, so it has been obtained.

For the other terms put $p=i+k$. The transport and relative half-order parts have coefficients bounded by $C_nK_{p-1}$ and require at most one extra spatial derivative on the field. Thus the highest field order is $j-p$. The differentiated remainder costs $C_n K_p$ and uses field order $j-1-p$. In each case \eqref{Tprod} is sufficient. The data term is controlled by \eqref{Tingredients}. This proves
\[
               \|Z_{a,b}\|_{L^2(I;\bH)}
                       \le C_{n,\tau} \mathfrak A_j,\qquad j\le n .
\]
These equalities have distributional meaning before the estimates. To see the product rule with a kernel, apply the rule to compact spatial and temporal regularizations on interior subintervals. Each differentiated coefficient or kernel is bounded in the spaces specified in Lemmas~\ref{Tnormal} and~\ref{Tremainder}. Pass to distributions and then use the estimates on the right of \eqref{Tmixedid}. The bounds extend over $I$ by integrability. This step never evaluates a differentiated source at a single time.
The exact inverse relations are
\[
        U_1=B^{-1}L Z_1,\qquad
        U_2=B^{-1}\Lambda(\gamma^{-1} Z_2),
\]
now using subscripts 1 and 2 for components. The diagonal operator $\operatorname{diag}(L,\Lambda)$ maps $\bH$ to $\mathcal H_{-1}$. The factors
\[
       B\,D^k(B^{-1})
\]
are bounded for all fixed $k$, including the relative derivatives needed for multiplication on $H^{-1/2}$ and $H^{-1}$. Time derivatives do not act on $B$.

For a total of $j$ derivatives, a term with $p$ on $\gamma^{-1}$ and $k$ on $B^{-1}$ uses the field after at most $j-p-k$ derivatives. In the second entry the multiplication by a derivative of $\gamma^{-1}$ stays \emph{inside} $\Lambda$. It therefore uses the $L^2$ norm of the differentiated component. With $w/B$ bounded with relative derivatives this proves
\[
 \sum_{a+b\le j}
  \|w\dx^aD^b U\|_{L^2(I;\mathcal H_{-1})}
   \lesssim_{n,\tau}
       \sum_{p+i\le j} K_p \mathfrak A_i
   \lesssim_{n,\tau} \mathfrak A_j .
\]
These estimates use only $\mathcal H_{-1}$ on the entire line. We need no backward estimate for $\chi_+U$ in $\mathcal H_0$.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{commonprop}]
\leavevmode\MakeLinkTarget*{proof.commonprop}\label{pf:commonprop}%
\resultnav{Proof of Proposition \getrefnumber{commonprop}}
For $n=0$ the assertion follows from \eqref{eq:transposition}. For $n\ge1$, if $X\ge X_n$, \eqref{Ttails} covers the desired interval.
For $X<X_n$ combine \eqref{eq:Tboth} on the initial segment with \eqref{Ttails} on the later interval. The two open sets overlap on the interior of $\slab$. The bounds are on derivatives of a single distribution. They agree on the overlap by restriction. In particular no measure at a joining time occurs when taking mixed time derivatives. One can simply integrate the globally defined derivatives in the two sets and add the upper bounds.
The threshold $\Xstar$ was fixed before choosing $n,\tau$. The inverse minimum of $S$ on $[\Xstar,X_n+\tau]$ enters $C_{n,\tau}$ only for $X<X_n$. This restriction in Lemma~\ref{Tsegment} avoids a factor $1/S(X+\tau)$ for arbitrarily large $X$. Thus \eqref{Tfinalbound} holds with constants independent of $X$, for the same $U$ at every order.
\end{proof}

\begin{cor}[Weighted extension]\label{Nextension}
Let $p\in\R$, $W_p(x,\ell)=\sigma(x)^p\sqrt{b(\ell)}$ and take $X_0$ so that $\sigma\ge1$ on $[X_0-1,\infty)$. If $z:[X_0,\infty)\times\R\to\R$ is smooth with $\mathfrak E_j^p(z)<\infty$ in \eqref{eq:Kgrades} for every $j\ge0$, then the extension $E(W_p z)$ of \eqref{eq:Nextension} is smooth on the whole plane. The sum through order $j$ of its mixed derivative norms in $L^\infty_x L^2_\ell$ is bounded by $C_{j,p}\mathfrak E^p_j(z)$, also at $j=0$. On the additional unit $X_0-1\le x<X_0$, $W_p^{-1}E(W_p z)$ has the corresponding bound in $\mathfrak E^p_j$.
\end{cor}
\begin{proof}
Apply Lemma~\ref{Zextension} to each spatial derivative of $W_p z$ with values in $L^2_\ell$. The time derivatives are continuous in $L^2_\ell$ by the next derivative bound. The product rule and the bounds $|\partial_x^aD^b\log W_p|\le C_{a,b,p}$ for $a+b\ge1$ on the enlarged half-line give the estimates. Sobolev embedding at all orders gives the smooth representative.
\end{proof}

\begin{lem}[Recovery of the physical norms]\label{Tphys}
Let $P_0=2d/A-7/2>4$ and $\zeta>0$. Given a smooth real pair $g^\natural$ on $I_X\times\R$, put $G=-\Omega b g^\natural$ as in \eqref{eq:Dconj}. Define $(F,u')=\Omega^{-1}U$ using the solution of Proposition~\ref{commonprop}. For every integer $k\ge0$ for which the right side is finite,
\begin{equation}\label{Kgood}
  \mathfrak E_k^{P_0}(F,u')\lesssim_{k,\zeta}
        \mathfrak E_{k+3}^{P_0+1+\zeta}(g^\natural)
                    +K_{k+2}\mathfrak E_1^{P_0+1+\zeta}(g^\natural).
\end{equation}
The left side is on $x>X+1$, the right side on $x>X$.
\end{lem}
\begin{proof}
By \eqref{scales} and \eqref{eq:clockunits}, $T=A x-v(x)-\log\varepsilon_0$ with $\sup_x|v^{(j)}(x)|<\infty$ for $j\ge0$. Since $\sigma'=1/S$ and $\sigma\asymp S^{-1}$, one has $\Omega=\e^{dx}S^3\asymp \sigma^{P_0+1/2}$. The two ratios
\[
  \frac{\sigma^{P_0}\sqrt b}{\Omega w},\qquad
  \frac{\Omega b/w}{\sigma^{P_0+1}\sqrt b}
\]
are bounded by $C\sqrt r/w=C R^{1/6}$ with their fixed derivatives. The second ratio includes the common factor $b$ in the equation.

Indeed $\sqrt r/w=R^{1/2-1/3}$ and the remaining factors in the two ratios respectively are $\sigma^{P_0}/(\Omega\sqrt S)$ and $\Omega/(\sigma^{P_0+1}\sqrt S)$. Both are bounded with fixed derivatives. Thus in either case the comparison remains uniform through $r=1$ and as $r$ tends to zero or infinity. For every $\zeta>0$, $\sigma^{-\zeta}$ is integrable in square uniformly for late starts. Thus $\mathcal G_j\lesssim_{j,\zeta}\mathfrak E_{j+1}^{P_0+1+\zeta}(g^\natural)$, with one spatial derivative for the $H^1$ requirement.

For a field $v$ and $s=-1/2,-1$, one has
\[
  \|wv\|_{L^2_\ell}
   \lesssim\|wv\|_{H^s_\ell}+\|wDv\|_{H^s_\ell}.
\]
Use $D(wv)=wDv+(D\log w)wv$ and $1+s\ge0$. This recovers $\bH$ from $\mathcal H_{-1}$ using one spatial derivative. Apply the same estimate with $\dx v$, then use
\[
 \sup_{x>E}\|wv(x)\|_2^2\le
  2\|wv\|_{L^2(x>E;\bH)}\|\dx(wv)\|_{L^2(x>E;\bH)}
\]
on the pair, integrating to a sequence of times where the first norm on a slice tends to zero. Since $\dx\log w$ is bounded, this costs just one more derivative. Relative derivatives of $\Omega$ are bounded at each fixed order as well.
Proposition~\ref{commonprop} at $n=k+2$ now gives \eqref{Kgood}. The assumption $\zeta>0$ was used for square integrability in time.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{inversetheorem}]
\leavevmode\MakeLinkTarget*{proof.inversetheorem}\label{pf:inversetheorem}%
\resultnav{Proof of Theorem \getrefnumber{inversetheorem}}
Impose the low bounds in Definition~\ref{Kgrades} on the enlarged interval with auxiliary exponent $5$. The coefficient and kernel estimates use only the stated decay and differentiated bounds. Choose $d$ sufficiently large in Lemma~\ref{signedlemma} and Theorem~\ref{adjointthm}, with $P_0=2d/A-7/2\ge5$, and then fix the threshold for \eqref{Dadj}. Since $\sigma\ge1$, $\mathfrak E^{P_0}_{140}$ dominates $\mathfrak E^5_{140}$ there. Set $X=X_0-1$ and extend $u_0,g$ by Corollary~\ref{Nextension} with $p=P_0,P_0+2$, respectively. The reference of Theorem~\ref{Pflat} is already defined on the enlarged interval. Reduce $c_{\rm low}$ by the extension bound at order $140$. These choices are independent of $s$.

By Proposition~\ref{affinediff} and Lemma~\ref{Doperator}, we can solve $D\Phi(u_0)z=g$ by applying Lemma~\ref{transposition} to $G=-\Omega b g^\natural$ and inverting \eqref{eq:Dconj} and \eqref{eq:triangular}. Explicitly,
\begin{equation}\label{eq:Krow}
       g^\natural=(g_1-c_a g_2,g_2),\qquad
       z=(F_a',u')=(F+c_a u',u') .
\end{equation}
Here $g_2=\nu\,\delta K$ is already the momentum datum. By Lemma~\ref{Ktame} and \eqref{eq:Ki}, derivatives of $c_a=(B-B_a)/\nu$ through mixed order $j$ are bounded by $C_jK_j$. Apply \eqref{Kgood} with $\zeta=1$.
Put $m=s+12$. Allocate $j$ derivatives to the output multiplier and use \eqref{Kgood} at $k=m-j$. With $G_r=\mathfrak E_r^{P_0+2}(g)$ the resulting products are bounded by sums of the following forms,
\begin{align*}
 &K_j K_b G_{m-j+3-b},\qquad 0\le b\le m-j+3,\\
 &K_j K_{m-j+2} K_b G_{1-b},\qquad 0\le b\le1 .
\end{align*}
Identity components are covered by $K_0\gtrsim1$ and lower levels by monotonicity. The sum of the coefficient indices and the remaining data order in each product is $m+3=s+15$.
Put $M=s+15$. For every term $G_r\prod_\alpha K_{d_\alpha}$ above we have $r+\sum_\alpha d_\alpha=M$, increasing an index if necessary. Interpolate the coefficients at target $M$ by \eqref{eq:Ki} and the data between physical orders zero and $M$ by \eqref{Kinter}. Thus
\[
 G_r\prod_\alpha K_{d_\alpha}
 \lesssim_s G_M^{r/M}(K_M G_0)^{1-r/M}
 \le G_M+K_M G_0 .
\]
For $G_0=0$ use linearity. The extension of Corollary~\ref{Nextension} is bounded at these same orders, including zero. Since $K_M$ uses $M+100$ derivatives and each grade includes twelve derivatives, we obtain \eqref{Ksharpinverse} for $z=(F_a',u')$ on the original interval. Thus the same linear choice satisfies \eqref{Dtarget}, since $103\le128$ and $\mathfrak E_0^{P_0+2}(g)\le [g]_{128}$.
\end{proof}
\section{The nonlinear equation}\label{ch:iteration}
We use a Newton scheme with smoothing of the base point, in the tradition of Nash and Moser. Compare Baldi and Haus \cite[preprint, (3.3)--(3.5)]{BH} for the choice of a smoothed point of linearization and the two errors. Here we smooth the current residual in its own weight. The estimates and the convergence argument are given below.
\begin{defn}[Solution and source spaces]\label{Nspaces}
Fix the reference $\bar a$ of Theorem~\ref{Pflat}. Take $P=P_0$, $r=r_*=128$ and $X_0\ge X_{\rm low}+1$ as in Theorem~\ref{inversetheorem}. For real pairs of distributions on $(X_0,\infty)\times\R$ in $(x,\ell)$ use the norms \eqref{eq:Dnorms} with weak derivatives and essential suprema in $x$. Define
\begin{equation}\label{eq:Nspaces}
 \Xsp=\{u:|u|_s<\infty\text{ for all }s\ge0\},\qquad
 \Ysp=\{g:[g]_s<\infty\text{ for all }s\ge0\}
\end{equation}
where $s$ ranges over the nonnegative integers. In \eqref{eq:Kgrades} the time supremum follows the spatial $L^2$ norm. Derivatives in $X$ use $\partial_X=X_\ell^{-1}\partial_\ell$. For the residual $\Phi=\Phi_{\bar a}$ of \eqref{Psource} the second component includes $\nu$, and neither component includes the common multiplier $-b$ of \eqref{Plinear}.
\end{defn}
\begin{lem}\label{Ncomplete}
The spaces \eqref{eq:Nspaces} are complete for their indicated families of norms. Their elements have smooth representatives up to the time edge.
\end{lem}
\begin{proof}
At each order, the derivatives of a Cauchy sequence converge in the weighted $L^\infty_xL^2_\ell$ spaces of \eqref{eq:Kgrades}. The limits are compatible in distributions and hence are derivatives of the same pair. Local Sobolev embedding to every order identifies the smooth representative, including the one-sided traces.
\end{proof}
\begin{defn}[Boundary variables and variations]\label{Nrows}
Fix $0<c\le c_{\rm low}$ sufficiently small. For $u=(F_a,u_2)\in\Xsp$ with $|u|_r\le c$, use $U=u$ in \eqref{eq:affine} with the fixed $\eta_a,\psi_a,B_a$ of $\bar a$. Write $\eta=\etaG$ for the resulting graph and $\psi$ for the trace. Let $f$ be the potential of Proposition~\ref{Kfirst} and $(V,B)$ its boundary gradient as in \eqref{eq:kinematic}. Set
\begin{equation}\label{eq:Nflux}
 a=\eta_X,\qquad d=\psi_X=V+aB,\qquad J=B-aV,\qquad \Dn=X_\ell^{-1}N_x .
\end{equation}
For a direction $v=(v_1,v_2)\in\Xsp$ define the height, trace and Eulerian trace variations and their indicated derivatives by
\begin{equation}\label{eq:Nvariations}
\begin{aligned}
 H_v&=v_2/\nu,\quad \Psi_v=v_1+B_a H_v,\qquad F_v=\Psi_v-BH_v,\\
 a_v&=\partial_XH_v,\qquad d_v=\partial_X\Psi_v .
\end{aligned}
\end{equation}
For $T=V,B,J$ we write $T_v=\partial_t T(u+tv)|_{t=0}$ and $T_{vw}=\partial_t\partial_s T(u+tv+sw)|_{t=s=0}$ for total variations at fixed $(x,\ell)$. We use $\DF$ and $\HF$ for the corresponding derivatives of $\Phi$, initially on compact subsets. The operator $\Dn$ acts on traces admitting a finite-energy harmonic extension, as in Definition~\ref{kerneldata}.
\end{defn}
\begin{lem}[First variation of the flux]\label{Nfirst}
In Definition~\ref{Nrows}, $K=\eta_\sigma+J+\mu(Xa-\eta)$ and
\begin{align}
 \Phi_1={}&\psi_\sigma-B_a\eta_\sigma-\eta+
    \mu\big(Xd-3\psi/2+B_a(\eta-Xa)\big)\notag\\
 &-\tfrac12 d^2+\tfrac12(1+a^2)B^2-B_aJ .\label{Npressure}
\end{align}
The first variation in direction $v\in\Xsp$ satisfies
\begin{equation}\label{Nflux1}
 J_v=\Dn F_v-\partial_X(VH_v).
\end{equation}
\begin{align}
 V_v+a B_v&=d_v-a_v B,\qquad B_v-a V_v=J_v+a_v V,\notag\\
 (1+a^2)B_v&=J_v+a d_v+a_v(V-a B).\label{Nsolve}
\end{align}
Let $F$ be a fixed smooth real trace whose finite-energy harmonic extension and its variations satisfy the estimates of Propositions~\ref{Kfirst} and~\ref{Ksecond}. Write $(V[F],B[F])$ for the boundary gradient of this extension. For a height direction $H=w_2/\nu$, $w\in\Xsp$, one has
\begin{equation}\label{eq:Nshape}
 \partial_\eta\Dn[H]F=-\Dn\big(H B[F]\big)
                              -\partial_X\big(H V[F]\big),
\end{equation}
where the left side means $\partial_t(G_{\eta+tH}F)|_{t=0}$. In particular one may freeze $F$ at the value $F_v$ in \eqref{eq:Nvariations}.
\end{lem}
\begin{proof}
Use \eqref{eq:kinematic}, \eqref{Pspaceonly} and $-|\nabla f|^2/2+BJ=-d^2/2+(1+a^2)B^2/2$. This gives \eqref{Npressure} with $B_a$ fixed in the variations. The energy differentiations of Propositions~\ref{Kfirst} and~\ref{Ksecond} and the local estimates of Lemma~\ref{Klocal} justify Taylor's formula on compact sets, including for the boundary velocities. In particular the Eulerian first variation is harmonic with trace $F_v$ and finite gradient energy.
Indeed moving the evaluation point adds $(f_{YY}-a f_{XY})H_v$, and varying $\eta_X$ gives $-V\partial_X H_v$. Harmonicity makes $f_{YY}-a f_{XY}$ equal to minus the total $X$ derivative of $V$ on the surface. This also fixes the sign of the divergence term.
This yields \eqref{Nflux1}. Differentiating $d=V+aB$ and $J=B-aV$ gives \eqref{Nsolve}. In particular the vertical and horizontal boundary velocities of the lift of $F_v$ are respectively $B_v-H_v f_{YY}$ and $V_v-H_v f_{XY}$.

Apply \eqref{Nflux1} to a lift whose trace is held fixed. Its Eulerian trace variation is $-HB[F]$, which proves \eqref{eq:Nshape}. This is the shape derivative of Lannes \cite[Theorem~3.20 and Remark~3.21]{Lan}, also used in \cite[(7.10)]{BF}. The energy argument here uses the condition at depth of Proposition~\ref{Kfirst}.
\end{proof}
\begin{lem}[Second variation in the affine variables]\label{Nsecond}
At the base $u$ of Definition~\ref{Nrows} let $v,w\in\Xsp$. Evaluate $f_{XY},f_{YY}$ on $Y=\eta(x,X)$ after differentiation and set
\begin{equation}\label{eq:Npq}
\begin{aligned}
 P_{vw}&=H_v B_w+H_w B_v-f_{YY}H_vH_w,\\
 Q_{vw}&=H_v V_w+H_w V_v-f_{XY}H_vH_w .
\end{aligned}
\end{equation}
Then
\begin{equation}\label{Nflux2}
 \dbox{J_{vw}=-\Dn P_{vw}-\partial_X Q_{vw}.}
\end{equation}
The Hessian of the two rows of \eqref{Psource} is
\begin{align}
 \HF_1(u)[v,w]&=B_v B_w-V_v V_w
       -a(V_v B_w+V_w B_v)+(B-B_a)J_{vw}, \label{Npair}\\
 \HF_2(u)[v,w]&=\nu J_{vw}.\notag
\end{align}
\end{lem}
\begin{proof}
Vary \eqref{Nflux1} in $w$. The trace $F_v$ changes by $-B_w H_v$. Formula \eqref{eq:Nshape}, with $B[F_v]=B_v-f_{YY}H_v$ and $V[F_v]=V_v-f_{XY}H_v$, gives \eqref{Nflux2}.
The background Hessian is taken at the boundary, before composing with its displacement. Each subtraction appears once. Alternatively, the mixed Eulerian field has boundary trace $-P_{vw}$ by twice differentiating the affine trace.
In \eqref{Npressure} the derivative of the last line is
$-V d_v+VB a_v+(B-B_a)J_v$ by \eqref{Nsolve}. Differentiate once more, using $d_v-Ba_v=V_v+aB_v$ and $J_v=B_v-aV_v-Va_v$. The terms with $V B_w a_v$ cancel. The result is \eqref{Npair}, since all terms with a time derivative or $\mu$ are affine by Lemma~\ref{affinerows}. The factor $B-B_a$ vanishes at the reference but must be retained when the base varies.
\end{proof}
\begin{lem}[Spatial decay in the two rows]\label{Npowers}
For $u,v,w$ as in Lemma~\ref{Nsecond} put $R=1+|X(\ell)|$ and $c_z(x)=\sigma(x)^{-P}\mathfrak E^P_{100}(z)$ for $z=v,w$. Then pointwise on $[X_0,\infty)\times\R$,
\begin{equation}\label{eq:Ndirect}
 \sqrt b\,|\HF(u)[v,w]|\lesssim c_v c_w R^{-7/4}.
\end{equation}
\end{lem}
\begin{proof}
For $j=0,1,\ldots$ take the two boundary windows with $j\le|\ell|\le j+1$. By \eqref{eq:chartend} one has $R\asymp\e^j$ there. By Proposition~\ref{kernelprop}, after removal of the local straight finite part the kernel of $N_x$ is bounded with fixed derivatives by $C\e^{-\lambda |j-k|}$ on a pair of shells, with $\lambda=\kk=3/2$ in \eqref{eq:Kwindows}.

The local finite part on a smooth datum is bounded by the supremum of two derivatives and the function on an enlarged window. This follows by subtracting the constant and linear Taylor terms and applying the fixed distribution to the polynomial separately. Derivatives commute with this fixed convolution. For a smooth datum $F$ with $|\partial_\ell^i F|\le C R^{-\beta}$ for $0\le i\le2$ and $\beta\ge0$, sum the distant estimates using
\begin{equation}\label{Nsum}
 \sum_{k\ge0}\e^{-\lambda|j-k|-\beta k}\lesssim
 \begin{cases}
  \e^{-\beta j},&0\le\beta<\lambda,\\
  (1+j)\e^{-\lambda j},&\beta=\lambda,\\
  \e^{-\lambda j},&\beta>\lambda.
 \end{cases}
\end{equation}
For $k\le j$ the sum is $\e^{-\lambda j}\sum_{k\le j}\e^{(\lambda-\beta)k}$. The other part is geometric at rate $\lambda+\beta$. Counting the two signs changes only the constant. The extra factor in the middle line matters at equality.

These formulas initially apply to compact data. The traces used in \eqref{Nflux1} and \eqref{Nflux2} admit finite-energy lifts by the collar estimates. At every fixed $x$, spatial cutoffs converge in those lift norms by square summability, also for the needed mixed jets. The resulting fluxes converge distributionally by the energy identity. The kernel expressions converge on compact windows by \eqref{Nsum} and the local formula. This proves their agreement. No density of compact functions in the time supremum norm is required.
To estimate $\partial_\ell^m N_xF$ we use the same argument with derivatives of $F$ through $m+2$ for the local term, and \eqref{Kbounds} differentiated $m$ times on the remaining kernel. At low order $V,B,B_a$ are $O(\sqrt R)$ and $f_{XY},f_{YY}$ are $O(R^{-1/2})$. Local embedding supplies $R^{-1/4}$ on a solution direction, and $\partial_X=X_\ell^{-1}\partial_\ell$. The successive estimates are
\begin{center}\small
\renewcommand{\arraystretch}{1.26}
\begin{tabularx}{\linewidth}{@{}Xll@{}}\toprule
Field & Bound & Reason\\\midrule
$H_v,\ a_v$ & $c_v R^{-3/4},\ c_v R^{-7/4}$ & divide by $\nu$, differentiate\\
$\Psi_v,\ F_v$ & $c_v R^{-1/4}$ & trace change\\
$J_v,\ d_v$ & $c_v R^{-5/4}$ & \eqref{Nsum}, \eqref{Nflux1}\\
$V_v,\ B_v$ & $c_v R^{-5/4}$ & \eqref{Nsolve}\\
$P_{vw},Q_{vw}$ & $c_v c_w R^{-2}$ & \eqref{eq:Npq}\\
$J_{vw}$ & $c_v c_w R^{-5/2}$ & \eqref{Nsum}, \eqref{Nflux2}\\
$\sqrt b\,\HF(u)[v,w]$ & $c_v c_w R^{-7/4}$ & \eqref{Npair}\\\bottomrule
\end{tabularx}
\end{center}
For example, $\beta=2>3/2$ in $N_x P_{vw}$. The normal derivative costs $R^{-1}$ in addition to the resulting power $3/2$, while the local derivative of $Q_{vw}$ gives $R^{-3}$. The two largest multipliers in the final rows cost at most $\sqrt R$. The time weight has not yet been applied.
\end{proof}
\begin{prop}[Estimate in the source norm]\label{Ntame}
\resultnav{Proposition \thethm. Estimate in the source norm}
For sufficiently small $c>0$ and all $u,v,w\in\Xsp$ with $|u|_r\le c$, Taylor's formula along segments in the ball holds locally in space and time. At each integer $s\ge0$,
\begin{align}
 [\HF(u)[v,w]]_s \le C_s\big(& |v|_{s+r}|w|_r+|w|_{s+r}|v|_r \notag\\
 &+(1+|u|_{s+r})|v|_r |w|_r\big).\label{NH}
\end{align}
\end{prop}
\begin{proof}
Propositions~\ref{Kfirst} and~\ref{Ksecond} give the local Taylor formula with the variations in Lemmas~\ref{Nfirst} and~\ref{Nsecond}. Lemma~\ref{Npowers} gives the pointwise decay \eqref{eq:Ndirect} before differentiation. For the differentiated estimate it suffices to use the square-summable power $R^{-5/4}$ in \eqref{eq:Kquadweighted}. Proposition~\ref{Kquadratic} counts $s+12$ derivatives and uses $\mathfrak E^P_{s+100}$ on only one of $v,w,u$ in each product. The remaining factors use $\mathfrak E^P_{100}$. Since $s+100\le s+r+12$ and $P>4$, summation in space and the time supremum give \eqref{NH}.
\end{proof}

\begin{defn}[Domain of the differential]\label{Ngraph}
Regard $\mathcal L=\DF(0)$ at the reference $\bar a$ as a linear map on $\Xsp$ with values in pairs of distributions on $(X_0,\infty)\times\R$. Define its domain for values in $\Ysp$ and the associated norms by
\begin{equation}\label{eq:Ngraph}
 \GG=\{h\in\Xsp:\ \mathcal L h\in\Ysp\},\qquad
 |h|_{s,\GG}=|h|_s+[\mathcal L h]_s .
\end{equation}
For $v\in\Xsp$ with $|v|_r\le c$ and $h\in\Xsp$, put
\begin{equation}\label{eq:NBC}
\begin{aligned}
 \mathcal C(v)h&=\int_0^1\HF(\theta v)[v,h]\dd\theta,\\
 \mathcal B(v)&=\int_0^1(1-\theta)\HF(\theta v)[v,v]\dd\theta .
\end{aligned}
\end{equation}
\end{defn}
\begin{prop}[The same domain at every base]\label{Ndomain}
\resultnav{Proposition \thethm. The same domain at every base}
The space $\GG$ is complete. For $v,h$ as in Definition~\ref{Ngraph}, $\mathcal C(v)h,\mathcal B(v)\in\Ysp$ and the following identities hold locally,
\begin{equation}\label{eq:NTaylor}
 \DF(v)h=\mathcal L h+\mathcal C(v)h,\qquad
 \Phi(v)=\Phi(0)+\mathcal L v+\mathcal B(v).
\end{equation}
Moreover,
\begin{equation}\label{eq:Ndomain}
 \dbox{\DF(v)h\in\Ysp\iff h\in\GG,\qquad
               \Phi(v)\in\Ysp\iff v\in\GG .}
\end{equation}
In particular the inverse of Theorem~\ref{inversetheorem} takes values in $\GG$.
\end{prop}
\begin{proof}
The graph is closed in $\Xsp\times\Ysp$. Indeed convergence in $\Xsp$ gives convergence of $\mathcal L h$ in local distributions by \eqref{Plinear}, using the fixed finite part and the summable separated kernels in \eqref{Kbounds}. Completeness follows from Lemma~\ref{Ncomplete}. Proposition~\ref{Ntame} bounds the two integrals in \eqref{eq:NBC} at every order, even for $v\notin\GG$. Taylor's formula along the segments $\theta v$, $0\le\theta\le1$, gives \eqref{eq:NTaylor} in local distributions. Since $\Phi(0)\in\Ysp$ by \eqref{Pflatall}, these identities imply \eqref{eq:Ndomain}, and the last assertion follows from \eqref{Dtarget}.
\end{proof}
\begin{cor}[A direction outside \texorpdfstring{$\GG$}{the graph domain}]\label{Nobstruction}
Let $0\ne\chi\in C_c^\infty(\R;\R)$ be supported in a fixed interval about $\ell=0$, and let $\gamma\in[P,P+2)$. Then
\begin{equation}\label{eq:Nobstruction}
 z=(0,\sigma^{-\gamma}\chi(\ell))\in\Xsp\setminus\GG .
\end{equation}
For every sufficiently small nonzero $\lambda\in\R$, $\Phi(\lambda z)\notin\Ysp$.
\end{cor}
\begin{proof}
The bounds for $\sigma$ give $z\in\Xsp$. Its vertical change is $H=\sigma^{-\gamma}\chi/\nu$ and its trace change is $B_aH$. At the reference its Eulerian variation thus has trace zero and vanishes by Proposition~\ref{Kfirst}. Using \eqref{Plinear} with $F=0$ gives
\[
 (\mathcal L z)_1=-(A_v-K f_{YY})H
       =-\frac{a_0}{b}\,\sigma^{-\gamma}\chi,\qquad
 a_0=\frac b\nu (A_v-K f_{YY})\ge c_*>0 .
\]
Here the lower bound is \eqref{Kv0a0}. Consequently
\[
 \|\sigma^{P+2}\sqrt b\,(\mathcal L z)_1\|_2
 \ge c_* \sigma^{P+2-\gamma}\|\chi/\sqrt b\|_2 .
\]
The last expression diverges with $x$ for $\gamma<P+2$. This proves \eqref{eq:Nobstruction}. Apply \eqref{eq:Ndomain} to $\lambda z$.
\end{proof}

By \eqref{eq:Ndomain} the iterates $u_n$ must belong to $\GG$ for $\Phi(u_n)$ to lie in $\Ysp$. Corollary~\ref{Nobstruction} shows why smallness in $\Xsp$ alone is insufficient. For the smoothed arguments of $D\Phi$ it suffices to work in $\Xsp$.
\begin{defn}[Smoothing of the weighted fields]\label{Nsmoothers}
For $p=P$ take $f\in\Xsp$ and for $p=P+2$ take $f\in\Ysp$. Let $W_p(x,\ell)=\sigma(x)^p\sqrt{b(\ell)}$. Fix a real even Schwartz function $k:\R^2\to\R$ such that $\int_{\R^2}\e^{-\ii z\cdot\xi}k(z)\dd z$ is smooth, compactly supported in $\xi$ and equal to one near $\xi=0$. For $N\ge1$ real put $k_N(z)=N^2 k(Nz)$ and define componentwise
\begin{equation}\label{eq:Nsmooth}
 \mathsf S_N^p f=W_p^{-1}\left.
        \big(k_N* E(W_p f)\big)\right|_{x\ge X_0}.
\end{equation}
Here $E$ extends in $x$ by \eqref{eq:Nextension}, and $*$ denotes convolution on $\R^2$ in $(x,\ell)$.
\end{defn}
\begin{lem}[Estimates in either weight]\label{Nsmooth}
With $p,f$ as in Definition~\ref{Nsmoothers}, let $p_s=|\cdot|_s$ for $p=P$ and $p_s=[\,\cdot\,]_s$ for $p=P+2$. For integers $t\ge s\ge0$,
\begin{align}
 p_t(\mathsf S_N^p f)&\le C_t N^{t-s}p_s(f),\notag\\
 p_s((1-\mathsf S_N^p) f)&\le C_t N^{s-t}p_t(f).\label{Nsmoothineq}
\end{align}
The constants are uniform for late $X_0$ and $N\ge1$.
\end{lem}
\begin{proof}
By Corollary~\ref{Nextension} and the bounds $|\partial_x^aD^b\log W_p|\le C_{a,b,p}$ for $a+b\ge1$, we may estimate the convolution on the entire weighted field and then restrict it to $x\ge X_0$.
For the first inequality move the excess derivatives to $k_N$ and take $L^1$ norms. For the second, when $t>s$ expand each derivative through degree $t-s-1$ in the translation variables. The integral of $k$ is one and all higher moments vanish. Bound the Taylor remainder by translation invariance in $\LX$ and integrate the absolute moment of degree $t-s$. At equality use boundedness. The common shift of twelve derivatives cancels.
\end{proof}
\begin{defn}[The iteration]\label{Nstart}
Choose a real number $N_0\ge2$ and set, for integers $n\ge0$,
\begin{equation}\label{eq:Nparameters}
 r=128,\qquad A_{\rm N}=16r,\quad s_*=84r,\qquad N_n=N_0^{(3/2)^n},\qquad u_0=0.
\end{equation}
For $u_n\in\GG$ with $|u_n|_r\le c$, let $e_n=\Phi(u_n)\in\Ysp$ by Proposition~\ref{Ndomain}. With $N=N_n$, define $v_n,d_n\in\Xsp$ and the increment $h_n$ and next iterate $u_{n+1}$ by
\begin{equation}\label{eq:Nstep}
 \begin{aligned}
 v_n&=\Sp u_n,\qquad d_n=u_n-v_n,\\
 \DF(v_n)h_n&=-\Sqn e_n,\qquad u_{n+1}=u_n+h_n ,
 \end{aligned}
\end{equation}
whenever Theorem~\ref{inversetheorem} applies at $v_n$. Use its linear choice of $h_n\in\GG$ for the indicated source, including the extension to $[X_0-1,X_0]$ of Corollary~\ref{Nextension}. The harmonic field and the two changes \eqref{eq:triangular} are evaluated at the extended base, with the actual reference on the larger interval.
\end{defn}
\begin{thm}[Convergence with two time weights]\label{newtontheorem}
\resultnav{Theorem \thethm. Convergence with two time weights}
There exist $N_0$ and a sufficiently late $X_0$ for which \eqref{eq:Nstep} is defined for all $n$. The iterates converge to $u\in\GG$ with $|u|_r<c$ and $\Phi(u)=0$. For all integers $s\ge0$ and all $L>0$,
\begin{equation}\label{eq:Nconvergence}
 |u_n-u|_{s,\GG}+[e_n]_s=O_{s,L}(N_n^{-L}) .
\end{equation}
The solution uses the harmonic field of Proposition~\ref{Kfirst} on the limiting graph.
\end{thm}

The rate in \eqref{eq:Nconvergence} concerns the iteration index. The time decay of the correction is governed by the fixed exponent $P$. In the \hyperref[pf:newtontheorem]{proof} of Theorem~\ref{newtontheorem} we pass to the limit in both boundary equations.
\begin{lem}[Residual identity]\label{Nidentity}
Let $u=u_n$, $e=e_n$, $v=v_n$, $h=h_n$, $d=u-v$, $N=N_n$ in \eqref{eq:Nstep}. If $\max(|u|_r,|v|_r,|u+h|_r)\le c$ then $u+h\in\GG$ and, in $\Ysp$,
\begin{align}
 \Phi(u+h)&=E+M+Q,\label{Ndefect}\\
 E&=(1-\Sqn)e,\notag\\
 M&=\int_0^1\HF(v+\theta d)[d,h]\dd\theta,\notag\\
 Q&=\int_0^1(1-\theta)\HF(u+\theta h)[h,h]\dd\theta .\notag
\end{align}
\end{lem}
\begin{proof}
Proposition~\ref{Ndomain} implies $h\in\GG$ by the equation for $h$ and Lemma~\ref{Nsmooth}. On compact sets subtract $\DF(v)h$ in the variation at $u$ and use Taylor's formula on both line segments. This gives \eqref{Ndefect} with a positive sign on $M$ because $d=u-v$. The affine reference is unchanged throughout.
For $e\in\Ysp$, $E\in\Ysp$ by bounded smoothing. For $u,v,h\in\Xsp$, \eqref{NH} bounds both integrands in every source norm uniformly on their segments. One can differentiate locally, integrate, use the integral triangle inequality in $L^2_\ell$ and take the supremum in $x$. This promotes \eqref{Ndefect} to the full half-line. No differentiation of a selection in \eqref{Dtarget} occurs.
At grade zero, \eqref{NH} bounds $[M]_0$ by $C|d|_r|h|_r$ and $[Q]_0$ by $C|h|_r^2$. This argument requires no source norm of $\Phi(v)$ or of $\DF(u)h$ separately.
\end{proof}

\begin{lem}[Induction at two orders]\label{Nlow}
For $N_0$ sufficiently large, suppose that $X_0$ is late enough for Theorem~\ref{inversetheorem} and that
\begin{equation}\label{Nmaintain}
 [e_n]_0\le N_n^{-A_{\rm N}},\qquad [e_n]_{s_*}\le N_n^{2s_*/3}
\end{equation}
holds at $n=0$. Then \eqref{eq:Nstep} is defined for all $n$, \eqref{Nmaintain} persists, and $|u_n|_r\le\varepsilon<c$ for a fixed $\varepsilon$. At every order $s\ge0$,
\begin{equation}\label{Ninc}
              |h_n|_s\le C_s N^{s+r}[e_n]_0 ,
\end{equation}
where $N=N_n$. For $s\ge s_*$ one also has
\begin{equation}\label{Ncarry}
 [e_{n+1}]_s\le C_s\big([e_n]_s+N_n^{s-28r}\big).
\end{equation}
\end{lem}
\begin{proof}
Choose $c$ small enough for Theorem~\ref{inversetheorem} and Proposition~\ref{Ntame}. With $C_S\ge1$ the bound for $\Sp$ at order $r$, take $2C_S\varepsilon<c$. The radius in Theorem~\ref{inversetheorem} already includes the cost of the extension. Assume \eqref{Nmaintain} through $n$ and that the iterates through $u_n$ lie in $\GG$ with $|u_n|_r\le\varepsilon$. This holds initially by \eqref{Pflatall}. Then $|v_n|_r<c$ and $e_n\in\Ysp$, so Theorem~\ref{inversetheorem} applies at $v_n$.
By \eqref{Nsmoothineq}, $|v_n|_{s+r}\lesssim_s N^s|u_n|_r$ and the source at grades $r,s+r$ costs $C_s N^r[e_n]_0$ and $C_s N^{s+r}[e_n]_0$, respectively. Equation \eqref{Dtarget} therefore gives \eqref{Ninc} for $h_n$.
For $[e_n]_0\le N^{-A_{\rm N}}$ the grade $r$ cost is $C_r N^{-14r}$. Its series is bounded by $C_r N_0^{-14r}/(1-N_0^{-7r})$. Fix $N_0$ large enough that this is less than $\varepsilon$. Thus all segments up to and including $u_n+h_n$ are permitted at each inductive step. Lemma~\ref{Nidentity} gives $u_{n+1}\in\GG$ and $e_{n+1}\in\Ysp$ in advance of its quantitative estimates.
At any fixed $s\ge s_*$ the preceding increments satisfy
\[
 |u_n|_s\le C_s\sum_{j<n}N_j^{s+r-A_{\rm N}}
        \lesssim_s N_n^{2(s+r-A_{\rm N})/3}\le C'_s N_n^{2s/3}.
\]
For $n=0$ the sum is zero. Otherwise the exponent is positive and the ratios of successive terms are at least $2^{(s+r-A_{\rm N})/2}$. The last preceding scale is $N_n^{2/3}$. Thus for $N=N_n$ and $d_n=u_n-v_n$ we have
\[
 |d_n|_r\lesssim N^{r-s_*}|u_n|_{s_*}\lesssim N^{r-s_*/3},
 \qquad |h_n|_r\lesssim N^{2r-A_{\rm N}}.
\]
At grade zero, \eqref{NH} uses only the low norms. Thus \eqref{Ndefect} gives
\[
 [E]_0\lesssim N^{-s_*/3}=N^{-28r},\qquad
 [M]_0\lesssim N^{r-s_*/3+2r-A_{\rm N}}=N^{-41r},\qquad
 [Q]_0\lesssim N^{4r-2A_{\rm N}}=N^{-28r}.
\]
The next target is $N^{-3A_{\rm N}/2}=N^{-24r}$. The margin of at least $4r$ absorbs the three constants for large $N_0$. This step uses only the high bound at the current iterate.
For fixed $s\ge s_*$, bounded smoothing at the same grade, the sum of the earlier increments and \eqref{Ninc} give
\[
\begin{aligned}
 1+|u_n|_{s+r}+|v_n|_{s+r}+|d_n|_{s+r}+|h_n|_{s+r}
 &\lesssim_s N^{2(s+r)/3}+N^{s+2r-A_{\rm N}}\\
 &\lesssim_s N^{s-14r},
\end{aligned}
\]
since $s\ge44r$. Also $|d_n|_r+|h_n|_r\lesssim N^{r-s_*/3}+N^{-14r}\lesssim N^{-14r}$. In each product of \eqref{NH} at most one factor is high, and there is at least one low factor from $d_n$ or $h_n$. If the base is high, both directions are low. Hence $[M]_s+[Q]_s\lesssim_s N^{s-28r}$. Boundedness of source smoothing then gives \eqref{Ncarry}.
At $s=s_*$, both $2s_*/3$ and $s_*-28r$ equal $56r$. The next bound is $N^{s_*}=N^{84r}$. Increasing $N_0$ at these two grades closes the induction. Membership of each residual in every source norm follows separately from Lemma~\ref{Nidentity}.
\end{proof}
\begin{cor}[One initial time for all orders]\label{Nchoices}
\resultnav{Corollary \thethm. One initial time for all orders}
There are choices of $N_0,X_0$ independent of $s$ for which the iteration satisfies Lemma~\ref{Nlow} and
\begin{equation}\label{Nhighall}
       [e_n]_s=O_s(N_n^{2s/3})\qquad(s\ge s_*).
\end{equation}
\end{cor}
\begin{proof}
Fix the reference on its larger interval, the exponent $P$, the constants at low order, the smoothing kernel and the ball. Choose $N_0$ by Lemma~\ref{Nlow} at orders $0,s_*$, including the finitely many estimates up to $s_*+r$ used there for \eqref{Ninc}. Now choose $X_0$ sufficiently late for Theorem~\ref{inversetheorem} and \eqref{Nmaintain} at $n=0$, which is possible by \eqref{Pflatall}.
For a larger fixed $s$, \eqref{Ncarry} has now been proved at every $n$ using this same construction. Define $Y_n=[e_n]_s/N_n^{2s/3}$. Division by $N_{n+1}^{2s/3}=N_n^s$ gives
\[
 Y_{n+1}\le C_s N_n^{-s/3}Y_n+C_sN_n^{-28r}.
\]
After some iteration index depending on $s$, the coefficient is at most $1/2$. The finite prefix is bounded since every residual belongs to $\Ysp$. In fact $Y_n\to0$, by iteration or by taking the upper limit of this bounded sequence. In particular \eqref{Nhighall} follows without changing the half-line.
\end{proof}
\begin{lem}[Decay in every norm]\label{Nbootstrap}
For the choices of Corollary~\ref{Nchoices} and every integer $m\ge0$, $L>0$,
\begin{equation}\label{eq:Nrapid}
 [e_n]_m+\sum_{j\ge n}|h_j|_m=O_{m,L}(N_n^{-L}).
\end{equation}
\end{lem}
\begin{proof}
Write $N=N_n$ and use $E,M,Q$ from \eqref{Ndefect}. For any $J>0$ take a fixed integer $s\ge s_*$ with $s/3>J+r$. By \eqref{Nhighall}, Lemma~\ref{Nlow} and \eqref{Nsmoothineq},
\[
 [E]_0\lesssim_s N^{-s/3},\qquad
 |d_n|_r\lesssim_s N^{r-s/3}.
\]
Thus $E$ and $M$ are $O_J(N^{-J})$ at grade zero, the latter by the bounded low step. Retain the actual size of the residual in \eqref{Ninc} for $Q$. This gives
\begin{equation}\label{Nboot}
 [e_{n+1}]_0\le C_J N_n^{-J}+C N_n^{4r}[e_n]_0^2 .
\end{equation}
If $[e_n]_0=O_a(N_n^{-a})$, $a\ge16r$, take $J\ge2a-4r$. Converting the last power from $N_n$ to $N_{n+1}$ improves the exponent to $(2a-4r)/(3/2)$. The fixed point is $8r$ and the multiplier about it is $4/3$. Thus successive bounds for the same sequence give
\[
               a_j=8r+8r(4/3)^j\longrightarrow\infty .
\]
Each improvement uses the bounds already proved for the same iterates.

For every fixed $m,L\ge0$, choose $a>m+r+L$. Then \eqref{Ninc} gives $|h_n|_m=O_{m,L}(N_n^{-L})$. The tails satisfy the same statement by increasing $L$ first and summing a geometric majorant. For $[e_n]_m$ interpolate between grade $0$ and any $s>\max(m,s_*)$, using \eqref{Nhighall}. The upper bound is
\[
         C_{m,s,a}N_n^{-a(1-m/s)+2m/3}.
\]
Since $a$ is arbitrary this too is $O_{m,L}(N_n^{-L})$. No uniformity of constants in $a$, $s$ or $L$ is needed. This proves convergence in $\Xsp$ and decay of the residual in $\Ysp$ before identifying the physical fields.
\end{proof}
\begin{lem}[Limit in the graph domain]\label{Ngraphlimit}
For the sequence in Corollary~\ref{Nchoices} there is $u\in\GG$ with $|u|_r<c$ satisfying \eqref{eq:Nconvergence}.
\end{lem}
\begin{proof}
The space $\Xsp$ is complete by Lemma~\ref{Ncomplete}, so \eqref{eq:Nrapid} gives $u_n\to u$ there and Lemma~\ref{Nlow} gives $|u|_r\le\varepsilon<c$. The partial sums $u_n$ and hence $v_n$ are bounded at each fixed order. With $N=N_n$, \eqref{eq:NTaylor} and \eqref{eq:Nstep} give
\[
 \mathcal L h_n=-\Sqn e_n-\mathcal C(v_n)h_n.
\]
At every fixed $s$ the first term in the source norm is bounded by $C_s[e_n]_s$. The second is bounded by $C'_s(|h_n|_{s+r}+|h_n|_r)$, using \eqref{NH} and the bounded partial sums. Both have summable tails of every order in $N_n$ by Lemma~\ref{Nbootstrap}. Completeness of the graph proves $u\in\GG$ and $[\mathcal L(u_n-u)]_s\to0$.
Summing \eqref{eq:Nrapid} for the terms on the right yields the rate \eqref{eq:Nconvergence} also for the graph norm.
\end{proof}
\begin{lem}[Limit of the harmonic fields]\label{Nharmonic}
Let $u_n,u$ be as in Lemma~\ref{Ngraphlimit} and $f_n,f$ their potentials from Proposition~\ref{Kfirst}. Use the maps $\mathcal F_{n,x},\mathcal F_x$ of Lemma~\ref{Kshear} for their respective graphs and set $\widehat f_n=f_n(x,\cdot)\circ\mathcal F_{n,x}$ and $\widehat f=f(x,\cdot)\circ\mathcal F_x$ on $\overline{\mathbb H}$. For each compact interval $I\subset[X_0,\infty)$ and integer $a\ge0$,
\[
 \sup_{x\in I}\|\nabla_w\partial_x^a(\widehat f_n-\widehat f)\|_{L^2(\mathbb H)}\longrightarrow0.
\]
Moreover $\widehat f_n\to\widehat f$ in $C^\infty_{\rm loc}$ up to the boundary. In particular $\Phi(u_n)\to\Phi(u)$ locally uniformly.
\end{lem}
\begin{proof}
Use \eqref{Kmetric} for the coefficient matrices $A_n,A$ of $\mathcal F_{n,x},\mathcal F_x$. Let $\ell_n$ be a collar lift of the trace of $\widehat f_n-\widehat f$ on $\partial\mathbb H$, as in Proposition~\ref{Kfirst}. Then $z_n=\widehat f_n-\widehat f-\ell_n$ has zero trace and finite gradient energy. At fixed $x$, for each finite-energy zero-trace test function $\varphi$ on $\mathbb H$,
\begin{equation}\label{eq:Nlimit}
 \int A_n\nabla z_n\cdot\nabla\varphi
    =-\int\big((A_n-A)\nabla\widehat f+A_n\nabla \ell_n\big)
                \cdot\nabla\varphi .
\end{equation}
For a fixed integer $l\ge0$ bounding the derivative orders needed on the boundary, use the enlarged windows of Definition~\ref{Kfixed} and put
\[
 d_{n,j}(x)=C_l\sum_{a+b\le l+1}
 \|\dx^aD^b(u_n-u)(x)\|_{L^2(\text{enlarged shell }j)} .
\]
The extra derivative gives a supremum in $\ell$. Bounded overlap yields
\[
 \sup_{x\ge X_0}\sigma^P\Big(\sum_j d_{n,j}(x)^2\Big)^{1/2}
 \le C_l\mathfrak E^P_{l+1}(u_n-u).
\]
Here the sum is taken at a fixed time, before the time supremum. On shell $j$ the $L^2$ norm of $(A_n-A)\nabla\widehat f$ is at most $C d_{n,j}$ since $R_j^{-3/2}$ from the shear cancels $R_j^{3/2}$ from the scaled gradient of the fixed field. The lift gradient has the same bound. The sources vanish outside the collar support. Thus
\[
 \|\nabla(\widehat f_n-\widehat f)\|_2
       \le C\big(\sum_j d_{n,j}^2\big)^{1/2}\to0 .
\]
All fields in the zero-trace argument are differences relative to a prescribed growing field. The energy of that field need not be finite.

For derivatives in $x$ keep the top coefficient $A_n$ on the left. Products of differentiated differences of coefficients with old gradients tend to zero by the same shell estimate, since every differentiated difference has the shear factor. Products of differentiated $A_n$ with lower gradient differences tend to zero by induction. Differentiated lifts tend to zero as well. This gives convergence in gradient energy through each fixed number of $x$ derivatives on every compact interval in $x$. Coercivity and the zero-trace choice rule out adding a separate field at depth.
On bounded connected patches touching a regular boundary arc the zero-trace Poincaré inequality controls $z_n$ in $L^2$ by its gradient on a fixed enlargement. The lift converges there as well. Interior patches can be connected to such an arc in a larger bounded patch. This fixes the potential value, essential in a pressure expression containing $f$ itself.

For each required order the pulled-back coefficients converge smoothly locally, by convergence of the two graph functions and the fixed chart construction. The localized elliptic estimates of Lemma~\ref{Klocal} applied to the difference equation \eqref{eq:Nlimit} therefore give convergence through that order up to the boundary. More explicitly, tangential difference quotients with a cutoff give one further gradient estimate using the preceding gradient and differentiated right side. The positive double-normal coefficient recovers the normal derivatives. Repeat at higher orders and then embed on a smaller patch. Differentiation in $x$ gives the same estimates for mixed derivatives.

For the derivative at fixed physical position the chain rule gives
\[
 (f_{n,\sigma})\circ\mathcal F_{n,x}=
       S\,\partial_x\widehat f_n-
       ((\nabla f_n)\circ\mathcal F_{n,x})\cdot S\,\partial_x\mathcal F_{n,x} .
\]
This distinction between a fixed-position derivative and a trace derivative survives passage to the limit. The trace identity in Lemma~\ref{affinerows} then gives the convergence in \eqref{Psource}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{newtontheorem}]
\leavevmode\MakeLinkTarget*{proof.newtontheorem}\label{pf:newtontheorem}%
\resultnav{Proof of Theorem \getrefnumber{newtontheorem}}
Corollary~\ref{Nchoices} and Lemma~\ref{Ngraphlimit} give the common half-line and \eqref{eq:Nconvergence}. Since $e_n\to0$ in every source norm, the convergence is locally uniform. By Lemma~\ref{Nharmonic}, $\Phi(u)=0$. In \eqref{Psource} the second row gives $K=0$ since $\nu>0$, and the first gives $P_{\rm fl}|_{\etaG}=0$. These identities hold at $X_0$ by the continuous one-sided traces.
\end{proof}
\section{Reconstruction in physical variables}\label{reconstruct}
We prove the assertions of Theorem~\ref{main} for the solution of Theorem~\ref{newtontheorem}. The change of variables comes first. Once Lemma~\ref{exactcorr} establishes \eqref{globalmain}, we use it to locate the extrema and count the intersections with the limiting rays.
\begin{defn}[Dimensional fields]\label{physicaldata}
Let $H=\etaG:[X_0,\infty)\times\R\to\R$ be the graph given by \eqref{eq:affine} at the limit $u$ of Theorem~\ref{newtontheorem} with reference $\bar a$. For $x\ge X_0$ put $\Omega_x=\{(X,Y):Y<H(x,X)\}$, take $f(x,\cdot):\overline{\Omega_x}\to\R$ from Proposition~\ref{Kfirst} and let $P_{\rm fl}$ be given by \eqref{Pbern}.

Restore $g,\tau_0>0$ in \eqref{scales}. Let $t_0=-\tau_0/X_0$, $t\in[t_0,0)$, $x=\tau_0/(-t)$ and $Z=(X,Y)=(\xi,y)/L(t)$. For $\xi\in\R$ define the dimensional height, and for $y\le\eta(t,\xi)$ the potential and pressure, by
\begin{equation}\label{eq:restore}
\begin{aligned}
 \eta(t,\xi)&=L H(x,\xi/L),\\
 \phi(t,\xi,y)&=-\sqrt g\,L^{3/2} f(x,Z),\qquad
 P(t,\xi,y)=gL P_{\rm fl}(x,Z).
\end{aligned}
\end{equation}
The two pairs $(F^{(1)},u^{(1)})=U_\infty$ of \eqref{eq:Psum} and $(F^{(2)},u^{(2)})=u$ are functions of $(x,\ell)$ with values in $\R^2$. For $i=1,2$ let $(\eta^{\rm old}_i,f^{\rm old}_i)$ denote, respectively, the pair of Proposition~\ref{Pbasebounds} and the reference $\bar a$ of Theorem~\ref{Pflat}. Put $B^{(i)}=(\partial_Y f^{\rm old}_i)|_{\eta^{\rm old}_i}$. The increments of height and trace from these two successive applications of \eqref{eq:affine} are
\begin{equation}\label{eq:twochanges}
 \Delta H_i=u^{(i)}/\nu,\qquad
 \Delta\psi_i=F^{(i)}+B^{(i)}\Delta H_i .
\end{equation}
Use $R=1+|X|$ on the boundary and $R=1+|Z|$ in the interior. With the coefficients of Definition~\ref{coefphys} set, on $[X_0,\infty)\times\overline{\Omega_*}$,
\begin{equation}\label{eq:Wone}
 W_1(x,Z)=m(x) f_1(Z)-T_h(x)\partial_X f_*(Z)+T_v(x)\partial_Y f_*(Z).
\end{equation}
\end{defn}
\begin{lem}[Height and boundary trace]\label{exactcorr}
For the pairs $(F^{(i)},u^{(i)})$ of Definition~\ref{physicaldata}, $D=\partial_\ell$ and all integers $j,k\ge0$,
\begin{equation}\label{eq:correst}
\begin{aligned}
 |\partial_x^j D^k(F^{(1)},u^{(1)})|&\le C_{jk}\delta^{11/20}(1+\delta R)^{-7/8},\\
 |\partial_x^j D^k(F^{(2)},u^{(2)})|&\le C_{jk}\sigma^{-P_0}R^{-1/4}.
\end{aligned}
\end{equation}
The fields \eqref{eq:restore} satisfy \eqref{heightmain}, \eqref{potentialmain} with the stated derivatives, and on the whole line
\begin{equation}\label{lastheights}
 R^k|\partial_x^j\partial_X^k(H-\eta_*)|
 \lesssim_{jk} S+\delta^{11/20}R^{-1/2}
                  +\sigma^{-P_0}R^{-3/4}.
\end{equation}
In particular \eqref{globalmain} holds.
\end{lem}
\begin{proof}
The first estimate in \eqref{eq:correst} follows from Proposition~\ref{Pborel}. For the second, apply $H^1\hookrightarrow C^0$ on $[\ell-1,\ell+1]$ to $\sqrt b\,\partial_x^jD^k(F^{(2)},u^{(2)})$ in \eqref{eq:Kgrades}, where $\sqrt b\asymp R^{1/4}$.
Since $\nu\asymp\sqrt R$ and $|B^{(i)}|\lesssim\sqrt R$ with differentiated bounds, the bounds for \eqref{eq:twochanges} gain $R^{-1/2}$ in height and remain unchanged in the trace. To pass to $R^k\partial_X^k$, iterate $\partial_X=X_\ell^{-1}D$ and use $|D^jX_\ell|\lesssim_j X_\ell\asymp R$.
The first approximation has an $O(S)$ height error with these derivatives by Proposition~\ref{Pbasebounds}. In the region where $\delta R\lesssim1$ this follows from the $O(S\sqrt R)$ bound for the second component divided by $\nu$, and for $\delta R\gtrsim1$ one uses $R^{-1/2}\lesssim S$. Together with \eqref{eq:twochanges} this proves \eqref{lastheights}, hence \eqref{globalmain} since $\sigma\asymp S^{-1}$ and $P_0>4$.

For any fixed $M>0$ and $|X|\le M$ the joining annulus lies outside the patch for large $x$. The graph change in \eqref{eq:coredata} is exactly $S H_1$.
The boundary value of \eqref{Plifted} is
$\gamma_*f_*+c_0+S(\gamma_* W_1+H_1\gamma_*\partial_Y f_*)$.
The correction in \eqref{Pshellrepair} has zero trace on this new graph.

The coefficient on the trace is consequently
\[
 \gamma_*W_1+H_1\gamma_*\partial_Y f_*
    =m\gamma_*f_1-T_h\gamma_*\partial_X f_*
      +(T_v+H_1)\gamma_*\partial_Y f_*=\Psi_1.
\]
At a fixed interior point no term $H_1\gamma_*\partial_Y f_*$ is added. In both formulas the prescribed spatial constant is retained. The bounds just proved and $\sigma^{-P_0}\lesssim S^{P_0}$ give \eqref{heightmain} and \eqref{potentialmain}. The sign in $-T_h\partial_X f_*$ results from translating the argument by $-S T_h$. The constant in space contributes
$S\partial_x c_0-\tfrac32\mu c_0=-ST_v$ to \eqref{Pbern}. Discarding it would change the pressure equation.
\end{proof}
\begin{lem}[Interior potential]\label{bulk}
For every compact set $E\Subset\Omega_*$ one has $E\subset\Omega_x$ for all sufficiently large $x$. Uniformly for $Z\in E$, as $x\to\infty$,
\begin{equation}\label{bulkexp}
 f(x,Z)=f_*(Z)+c_0(x)+S W_1(x,Z)
            +O_E(\delta^{11/20}),
\end{equation}
where applying any $\partial_x^i\partial_X^j\partial_Y^k$ to the error preserves its order. In particular \eqref{intpotential} holds.
\end{lem}
\begin{proof}
The inclusion follows from \eqref{lastheights} and the positive distance of $E$ from the steady boundary. In \eqref{Plifted} with $W$ from \eqref{eq:trialshear} the inverse change is $Z\mapsto Z-W(Z)+O_E(S^2)$, with the same differentiated bound. Taylor expansion cancels the two terms $\pm\nabla f_*\cdot W$. The cost of the harmonic repair on bounded sets is $O_E(\delta^{3/5})$ by \eqref{Pshellrepair}. For the two changes \eqref{eq:twochanges} a local estimate removes the logarithmic loss of the global bound in Proposition~\ref{Pborel}.
Fix $i\in\{1,2\}$. Pull the fields before and after change $i$ back to $\Omega_*$ by their maps $\mathcal T_x$ of \eqref{eq:Kshear}. Denote the resulting functions by $\widehat f_{\rm old},\widehat f_{\rm new}$ and put $v=\widehat f_{\rm new}-\widehat f_{\rm old}$. Let $\mathcal E$ be a collar lift of $\Delta\psi_i$ on $\Omega_*$. Write $A_0,A_1$ for the two matrices given by the formula in \eqref{Kmetric} with $\mathsf M=D_Z\mathcal T_x$ for the respective maps. Subtraction on $\Omega_*$ gives
\[
 \operatorname{div}(A_1\nabla(v-\mathcal E))
 =\operatorname{div} V,\qquad
 V=(A_0-A_1)\nabla\widehat f_{\rm old}-A_1\nabla\mathcal E .
\]
Index the shells $\e^m\le R<\e^{m+1}$ by integers $m\ge0$ locally in this proof. For $x\ge X_0$ define
\[
 d_m^{(1)}=\delta^{11/20}(1+\delta\e^m)^{-7/8},\qquad
 d_m^{(2)}=\sigma^{-P_0}\e^{-m/4}.
\]
On a normalized shell $m$ the coefficient difference is $O(\e^{-3m/2}d_m^{(i)})$, because the change in height costs $\e^{-m/2}d_m^{(i)}$ and the shear is divided by the radius. The old scaled gradient there is $O(\e^{3m/2})$ and the lift and its scaled derivatives cost $O(d_m^{(i)})$. Thus $\|V\|_{L^2(\text{shell }m)}\lesssim d_m^{(i)}$ in physical crest units. This bound holds also for $\partial_x^a(\e^m\nabla_Z)^\beta V$ for each nonnegative integer $a$ and spatial multi-index $\beta$. Using a smooth partition of unity subordinate to fixed enlargements of the shells, write $V=\sum_{m\ge0} V_m$ and let $v_m\in\dot H^1_0(\Omega_*)$ solve $\Div(A_1\nabla v_m)=\Div V_m$. The series of gradients converges in energy at fixed $x$, since $\sum_m d_m^{(i)}<\infty$ there. Apply \eqref{Kweighted} with $W_m$ from \eqref{eq:Wcenter} to obtain, for each integer $n\ge0$,
\[
 \|\nabla v_m\|_{L^2(\text{shell }n)}
 \le C\e^{-|n-m|}\|W_m V_m\|_2
 \le C'\e^{-|n-m|}d_m^{(i)} .
\]
The same estimate holds for each time derivative. In the differentiated equation the additional terms are divergences of $(\partial_x^a A_1)\nabla\partial_x^{j-a}v_m$ with $1\le a\le j$. Their weighted norms are bounded inductively with this very same $W_m$. The estimates sum with the same bounds $d_n^{(i)}$. With $\lambda_1=7/8$ and $\lambda_2=1/4$,
\[
 \frac{d_m^{(i)}}{d_n^{(i)}}\le \e^{\lambda_i|m-n|},
 \qquad
 \sum_{m\ge0}\e^{-|n-m|}d_m^{(i)}
     \le d_n^{(i)}\sum_{l\in\mathbb Z}\e^{-(1-\lambda_i)|l|}.
\]
Thus no factor growing with the number of shells before $\delta R=1$ enters the compact interior estimate. On an enlarged exterior shell the zero-trace Poincaré inequality of Lemma~\ref{Kangular} also controls the normalized $L^2$ norm of the value. In local estimates the original lift contributes $O(d_n^{(i)})$ directly.
The solution so obtained agrees with the unweighted difference by energy uniqueness. Local estimates as in Lemma~\ref{Klocal} give the corresponding bounds on all fixed derivatives of the gradients on bounded patches. To bound values connect a bounded patch to a regular boundary arc in a larger fixed patch of the reference fluid. Integrate the pulled-back gradient difference along paths of bounded length starting on the arc, where the trace differences have already been bounded. Undoing either of these last two changes of coordinates costs at most its height bound on the patch. For the value estimate after differentiation one can use the same path for all $x$ in the fixed chart and integrate the mixed derivative of the gradient. This proves the differentiated assertion by the product rule. In particular the error in \eqref{bulkexp} is $o_E(S)$.
\end{proof}
\begin{prop}[Euler equations and pressure]\label{eulerphysical}
\resultnav{Proposition \thethm. Euler equations and pressure}
The fields \eqref{eq:restore} solve \eqref{euler} smoothly on $[t_0,0)$. The derivative $\eta_\xi$ is uniformly bounded. On $y=\eta(t,\xi)$, for the outward unit normal $n=(-\eta_\xi,1)/\sqrt{1+\eta_\xi^2}$,
\begin{equation}\label{eq:physTaylor}
 -\partial_nP=-\sqrt{1+\eta_\xi^2}\,\partial_y P
      =g\sqrt{1+\eta_\xi^2}\, A_v\ge cg
\end{equation}
for a fixed $c>0$.
\end{prop}
\begin{proof}
At fixed physical position the chain rule in \eqref{scales} and \eqref{eq:restore} gives
\begin{align*}
 \partial_t x&=1/h,\qquad L_t/L=-m/h,\qquad
 \sqrt{L/g}=hS,\\
 (\partial_t\phi)_{\xi,y}
 &=-gL\{S f_x+\mu (Z\cdot\nabla f-3f/2)\},\\
 (\partial_t\eta)_\xi&=\sqrt{gL}\{S H_x+\mu(XH_X-H)\},\qquad
 \nabla_{\xi,y}\phi=-\sqrt{gL}\nabla_Z f .
\end{align*}
Thus \eqref{Pbern} gives precisely the pressure in \eqref{euler}. The material derivative of $y-\eta$ at the surface is $-\sqrt{gL}K$. The second component of \eqref{Psource} vanishes and $\nu>0$, so $K=0$. Now its first component gives $P=0$. For the physical velocity $\mathbf v=\nabla_{\xi,y}\phi$, the identities $\nabla\cdot\mathbf v=\Delta\phi=0$ and $(\mathbf v\cdot\nabla)\mathbf v=\nabla(|\mathbf v|^2/2)$ give the two interior Euler equations. The bound on $\eta_\xi$ follows from \eqref{lastheights} and boundedness of $\eta_*'$. Since $\partial_\xi P+\eta_\xi\partial_yP=0$ at the surface,
the first equality of \eqref{eq:physTaylor} follows, and the second follows from \eqref{eq:changefields}.
Indeed the solution belongs to the small neighborhood of the summed trial in Proposition~\ref{Ktaylor}, by \eqref{Ptrialbounds} and Proposition~\ref{Pborel}. There $a_0=b(A_v-K f_{YY})/\nu$ is bounded below by a positive constant and $\nu/b\asymp1$. Thus $K=0$ gives $A_v=(\nu/b)a_0\ge c$. In the vertical pressure derivative, the factor $L^{-1}$ cancels the length in $gL$.
\end{proof}

\begin{prop}[The two ends and the condition at depth]\label{endfields}
\resultnav{Proposition \thethm. The two ends and the condition at depth}
At each $t\in[t_0,0)$ the differences of height and trace obey \eqref{eq:mainends}. On the sector outside a sufficiently large disk the function $\phi(t,\cdot)\circ\mathcal I_{\eta(t,\cdot)}-\phi_{\rm w}$ has finite Dirichlet integral. Fix $0<c<C<\infty$ and an integer $j\ge0$. For any $d>0$ with $\lambda=L(t)/d$ sufficiently small, the rescalings in \eqref{eq:mainrescale} satisfy
\begin{equation}\label{eq:annuli}
 \|\eta^{[d]}-\eta_{\rm w}\|_{C^j(c\le|X|\le C)}
    +\|V^{[d]}\circ\mathcal I_{\eta^{[d]}}-\nabla\phi_{\rm w}/\sqrt g\|_{C^j(c\le|Z|\le C)}
       \le C_{c,C,j}(\lambda^{3/2}+S\lambda).
\end{equation}
The second norm is on the annulus in the closed sector, with the map of \eqref{eq:collarid}.
\end{prop}
\begin{proof}
For fixed $t$ put $r=|Z|$ in the sector and $r_m=\delta^{-2/5}$ as in Definition~\ref{Pjoin}. The part of the first approximation with $r\ge 2r_m$ has trace and height differences from the corresponding rays bounded by $C_t R^{-11/8}$ and $C_t R^{-11/8-1/2}$ by Definition~\ref{Pafftrial} and \eqref{eq:exteriordata}. The trace is taken on each field's own surface at the same abscissa. The next two changes have these bounds with $11/8$ replaced successively by $7/8$ and $1/4$. This proves the claimed fixed-time estimates on both ends, including $(\xi\partial_\xi)^k$ for every $k\ge0$.
For $H=\eta^{[L]}$, the map $\mathcal I_H$ of \eqref{eq:collarid} is a diffeomorphism on the exterior after enlarging the excluded disk. The gradient of the displacement is $O_t(R^{-7/4})$. Its product with the background gradient has size $O_t(R^{-5/4})$. On $\e^n<R<\e^{n+1}$ the square integral is therefore $O_t(\e^{-n/2})$. The initial exterior perturbation satisfies the stronger bound from its strip extension. A local lift of each trace increment has scaled gradient $R|\nabla\cdot|=O_t(R^{-1/4})$ or better. The zero-trace corrections have finite gradient energy by \eqref{Kweighted} and Lemma~\ref{Nharmonic}. These bounds are unchanged on composing the collar maps, since their Jacobians and inverses are bounded and the differences of their displacements have the same estimates. Thus the pulled-back difference has finite Dirichlet integral at depth. One can smoothly continue the reference on a bounded patch for this comparison.
To compare the composed identifications with \eqref{eq:collarid}, proceed as follows. On an exterior shell let $T_1$ map the wedge to the actual fluid by the successive identifications, and put $T_2=\mathcal I_H$. Their difference in value and in scaled first derivatives is $O_t(R^{-3/4})$, and both are uniformly bi-Lipschitz there. Write $T_1^{-1}T_2=I+D_0$ where both maps are defined. Then
\[
 |D_0|+R|\nabla D_0|\lesssim_t R^{-3/4},\qquad
 |\nabla(f_{\rm w}\circ(I+D_0)-f_{\rm w})|
 \lesssim R^{-1/2}|D_0|+R^{1/2}|\nabla D_0|
 \lesssim_t R^{-5/4}.
\]
The wedge is convex, and the segment for the mean value estimate stays at comparable radius. The gradient of an already finite-energy difference remains square integrable by change of variables. The same calculation works in dimensional variables at each fixed time.
Finally the steady expansion, Proposition~\ref{Pbasebounds}, \eqref{Pshellrepair} and the estimates for gradient differences in Lemma~\ref{bulk} give uniformly on shells of large radius
\[
 \frac{|H+|X|/\sqrt3|}{R}
  +\frac{|\nabla f-\nabla f_{\rm w}|}{\sqrt R}
 \lesssim R^{-3/2}+S/R .
\]
Here the first term is read on the boundary, the second in the common charts, and $f_{\rm w}=-\phi_{\rm w}/\sqrt g$ by \eqref{wedgephys}. Indeed the steady potential error is bounded on scaled shells, its gradient costs $R^{-1}$, the first velocity change costs $S/\sqrt R$, and the subsequent ones cost $O((\delta^{11/20}+\sigma^{-P_0})/R)$. The coordinate error times the leading velocity obeys the same estimate. These estimates persist with $R^j\partial_X^j$ on the height difference and $R^{|\beta|}\partial_Z^\beta$ on the velocity difference for every fixed $j,\beta$ before dividing by the indicated powers of $R$. On an annulus of physical size $d$ the corresponding $R$ is comparable to $d/L$. The only scale requirement is $d/L\to\infty$.
Since $\mathcal I_{\eta^{[d]}}(Z)=\lambda\mathcal I_H(Z/\lambda)$, the comparison on a fixed closed annulus of the sector uses \eqref{eq:collarid} at the corresponding radius $R\asymp\lambda^{-1}$. Its displacement divided by the annulus scale and all its fixed scaled derivatives are $O(\lambda^{3/2}+S\lambda)$ by the height estimate. This yields \eqref{eq:annuli}.
Indeed each differentiation in an annular variable introduces a factor $1/\lambda$, canceled by the scaled derivative bound $R^{-1}$ in crest coordinates. For the velocity one uses its values composed with the collar map. The chain rule and the relative bound on the derivative of the map give the same order. For $d=g\tau^2$ one has $\lambda=\delta/x^2$. At the vertex itself the uniform height error from the wedge is $O(L)$ since $\eta_*+|X|/\sqrt3$ is bounded. This identifies the terminal graph, including its angle.
\end{proof}
\begin{prop}[Curvature and the two maxima]\label{peaks}
\resultnav{Proposition \thethm. Curvature and the two maxima}
For the physical height $\eta$ in \eqref{eq:restore} let $\kappa=\eta_{\xi\xi}/(1+\eta_\xi^2)^{3/2}$ and $K_{\max}(t)=\sup_\xi|\kappa(t,\xi)|$. Use $H_1$ from \eqref{corrections}. Put $k(x,X)=-L\kappa(t,LX)$, $k_*(X)=-\kappa_*(X)$ and $p_{\rm sl}(X)=\eta_*'(X)$. Define the first variation $k_1(x,X)$ by
\begin{equation}\label{eq:pkfirst}
 k_1=-\frac{\partial_X^2 H_1}{(1+p_{\rm sl}^2)^{3/2}}
        +\frac{3p_{\rm sl}\eta_*''\,\partial_X H_1}{(1+p_{\rm sl}^2)^{5/2}} .
\end{equation}
Then \eqref{eq:tworays} holds and
\begin{equation}\label{eq:global}
 \sup_X R^2|L\kappa(t,LX)-\kappa_*(X)|\le C S
\end{equation}
The same estimate holds with $\partial_x^i\partial_X^j$ applied to the difference and $R^2$ replaced by $R^{2+j}$, for every $i,j\ge0$. At each sufficiently large $x$, the functions $H(x,\cdot)$ and $|k(x,\cdot)|$ have unique maxima on $\R$. Their respective maximizers $X_h(x),X_k(x)$ satisfy
\begin{equation}\label{eq:pkpositions}
 X_h=S\,\partial_X H_1(x,0)+O(\delta^{11/20}),\qquad
 X_k=-S\,\frac{\partial_X k_1(x,0)}{k_*''(0)}
                               +O(\delta^{11/20}),
\end{equation}
including all fixed $x$ derivatives. The curvature obeys
\begin{equation}\label{eq:physical}
\begin{aligned}
 K_{\max}(t)&=\frac{x^4}{g\tau_0^2\varepsilon_0}\e^{Ax-v(x)}
        (1+O(\delta^{11/20})),\\
 h\partial_t\log K_{\max}&=m+O(\delta^{11/20}) .
\end{aligned}
\end{equation}
In particular $K_{\max}$ is finite on each slice and increases strictly to infinity as $t\uparrow0$ after restriction to late times.
\end{prop}
\begin{proof}
The steady derivative $\eta_*'$ is bounded and $\eta_*''=O(R^{-2})$ by the end expansion. Apply the product rule to \eqref{lastheights} of Lemma~\ref{exactcorr} to obtain \eqref{eq:global}.
For a direct separation estimate choose $0<b_0<1/5$ with $\eta_*''\le-1/2$ on $[-b_0,b_0]$. For sufficiently late times $H_{XX}\le-1/4$ there. Of the intervals $[-b_0,0]$ and $[0,b_0]$, one contains no vertex of the rescaled graph $L^{-1}G(LX)$ in its interior. On this half the second difference at its endpoints and midpoint has magnitude at least $b_0^2/16$ by integrating $-H_{XX}$ twice. An affine function has zero second difference, and the sum of absolute coefficients is four. Thus $c_1=b_0^2/64$ works in \eqref{eq:tworays} for all the admissible $G$.
Near zero the steady graph is strictly concave. Off any fixed small neighborhood $\eta_*'$ is strictly negative on the right and strictly positive on the left, uniformly by positivity of the angle, compactness and its two end limits. Thus \eqref{lastheights} gives one height maximum at $X_h=O(S)$. Theorem~\ref{th:positive} and \eqref{eq:global} put every absolute curvature maximizer in a fixed small neighborhood of zero. On it $k=-L\kappa(t,LX)$ is positive and has $k_{XX}<-c<0$ by the four-derivative version of \eqref{lastheights}. Thus the maximum is unique, at $X_k=O(S)$. 
Differentiating $-H_{XX}(1+H_X^2)^{-3/2}$ at $\eta_*$ in direction $H_1$ gives \eqref{eq:pkfirst}. By \eqref{heightmain} as proved in Lemma~\ref{exactcorr} and by Lemma~\ref{motionid}, on each bounded interval
\begin{equation}\label{eq:parity}
 H=\eta_*+S H_1+O(\delta^{11/20}),\qquad H_1(x,X)+T_v(x)\ \text{is odd in }X .
\end{equation}
To obtain \eqref{eq:pkpositions}, first expand $H_X(x,X_h)=0$ at zero and use $\eta_*''(0)=-1$. For the second expand $k_X(x,X_k)=0$ and use $k_*''(0)<0$. Both Taylor errors of order $S^2$ fit in the stated remainder. Differentiating $k_X(x,X_k)=0$ yields $\partial_x^j X_k=O_j(S)$ for every fixed positive $j$ by induction, since the top derivative has coefficient $k_{XX}$ and $\partial_x^i k_X=O(S)$ at fixed $X$ for every $i\ge1$. In each remaining term there is either such an $x$ derivative or a lower positive derivative of the location. The same proof with $H_X$ gives $\partial_x^j X_h=O_j(S)$. Applying the chain rule to the two Taylor expansions now gives the location formulas also with all fixed $x$ derivatives.
The differential of graph curvature at an even graph preserves oddness and kills constants. Consequently \eqref{eq:parity} yields $k=k_*+S k_1+O(\delta^{11/20})$ with $k_*=-\kappa_*$ and $k_1(x,0)=0$. Both $k_*(X_k)-1$ and $S k_1(x,X_k)$ are $O(S^2)$ including all fixed $x$ derivatives. Hence \eqref{eq:physical} follows from \eqref{scales} and $\partial_t x=1/h$. The last assertion uses $m>2$ by Theorem~\ref{th:clock}.
\end{proof}
\begin{cor}[Dependence on the observation scale]\label{rounding}
\resultnav{Corollary \thethm. Dependence on the observation scale}
Let $d:[t_0,0)\to(0,\infty)$ be any function and take limits as $t\uparrow0$. The height rescaling of \eqref{eq:mainrescale} satisfies
\begin{equation}\label{eq:scaleseparate}
 \|\eta^{[d]}-\eta_{\rm w}\|_\infty
 \le (L/d)(\|\eta_*-\eta_{\rm w}\|_\infty+CS).
\end{equation}
If $d/L\to\infty$ then $dK_{\max}\to\infty$ whereas, for $\lambda=L/d$ and $0<c<C<\infty$,
\begin{equation}\label{eq:annulark}
 \sup_{c\le|X|\le C}d|\kappa(t,dX)|\lesssim_{c,C}
       \lambda^{3/2}+S\lambda .
\end{equation} For $d/L\to c\in(0,\infty)$ the height converges to $c^{-1}\eta_*(cX)$ in $C^2_{\rm loc}$, and for $d/L\to0$ its value at zero tends to $-\infty$. More generally, for any $\xi_c,y_c:[t_0,0)\to\R$, if $X\mapsto(\eta(t,\xi_c(t)+d(t)X)-y_c(t))/d(t)$ has a smooth nonaffine locally uniform limit on $\R$, then $d\asymp L$.
\end{cor}
\begin{proof}
Homogeneity of $\eta_{\rm w}$ and \eqref{lastheights} give \eqref{eq:scaleseparate}.
If $d/L\to\infty$ the uniform height limit is the wedge and $dK_{\max}\to\infty$ by \eqref{eq:physical}. Since $d|\kappa(t,dX)|\le|\partial_X^2\eta^{[d]}(X)|$ and $\eta_{\rm w}$ is affine on each side, \eqref{eq:annuli} gives \eqref{eq:annulark} with $j=2$. These conclusions apply to every $d=C_0|t|^p$ with fixed $C_0,p>0$. Also $L(-\lambda_0\tau)/L(-\tau)\to0$ for each fixed $0<\lambda_0<1$, by the exponential in \eqref{scales} and boundedness of $v$. If $d/L\to c\in(0,\infty)$ the limit is $c^{-1}\eta_*(cX)$ in $C^2_{\rm loc}$. If $d/L\to0$, the unshifted height at zero tends to $-\infty$ since $\eta_*(0)<0$.
The scale restriction also holds if the center is allowed to move. Recenter at $\xi_c(t)$ and subtract the height there. When $L/d\to0$, with $b_c=\xi_c/d$, the rescaled height is
\[
 \eta_{\rm w}(X+b_c)-\eta_{\rm w}(b_c)+O(L/d)
\]
uniformly in $X$ and $b_c$. Along subsequences on which $b_c$ has an extended real limit this gives a translated corner or an affine wing on compact sets. When $d/L\to0$ the bound $\|\eta_\xi\|_\infty=O(1)$ from Proposition~\ref{eulerphysical} gives $d\|\eta_{\xi\xi}\|_\infty\lesssim dK_{\max}\to0$, so any locally uniform limit is affine. Changing the vertical centering only adds a constant on each slice. A smooth nonaffine limit on the whole line therefore requires $d$ comparable to $L$.
\end{proof}

\begin{prop}[Extrema of the normalized curvature]\label{timesignal}
\resultnav{Proposition \thethm. Extrema of the normalized curvature}
Let $v_0,v_1$ be the first two coefficients in \eqref{eq:vlaw} for the choice of $v$ in Definition~\ref{coefphys}. The function $\mathcal P(x)=g h^2\varepsilon_0\e^{-Ax}K_{\max}(-\tau_0/x)$ on $[X_0,\infty)$ satisfies \eqref{timelaw} with every fixed $x$ derivative. For each $b\in\R$ with $v_0'(b)\ne0$ there is exactly one interior local maximum and one interior local minimum on $[n+b,n+1+b]$ for all sufficiently large integers $n$. The ratio of the maximum to the minimum tends to $\exp(\max v_0-\min v_0)$, where
\begin{equation}\label{eq:oscsize}
 1.13<\exp(\max v_0-\min v_0)<1.20 .
\end{equation}
Let $b_1,b_2\in[0,1)$ be the two zeros of $v_0'$ there. For $j=1,2$ the critical point $x_{n,j}$ of $\mathcal P$ near $n+b_j$ satisfies
\begin{equation}\label{eq:critshift}
 x_{n,j}=n+b_j-\frac{v_1'(b_j)}{(n+b_j)v_0''(b_j)}+O(n^{-2}).
\end{equation}
The displacement is positive for all sufficiently large $n$. The threshold for the assertion on $[n+b,n+1+b]$ cannot be uniform in $b$.
\end{prop}
\begin{proof}
Equations \eqref{eq:physical} and \eqref{eq:vseries} give
\[
 K_{\max}=\frac{x^4\e^{Ax-v_0(x)}}{g\tau_0^2\varepsilon_0}
          \left(1-\frac{v_1(x)}x+O(x^{-2})\right)
\]
and the series continues to every inverse power since $\delta^{11/20}$ is smaller than every such power. One period occupies time $\tau_0/[x(x+1)]$ in physical units. The monotonicity of the actual maximum follows from \eqref{eq:physical}.
By Theorem~\ref{th:clock} the derivative of $\e^{-v_0}$ is bounded away from zero outside small neighborhoods of its two critical phases, and the second derivative has strict sign in each neighborhood. Choose the neighborhoods to exclude the fixed endpoint phase $b$. The differentiated convergence gives the stated extrema, with limiting ratio $\exp(\max v_0-\min v_0)$.
To bound the ratio use $M_0^>\le M_1^>/2<.005$ in the notation of Lemma~\ref{phasecrit} and \eqref{eq:first}. The difference $\max v_0-\min v_0$ is between $4(.064-.005)/|p_c|$ and $4(.077+.005)/|p_c|$, with $1.83<|p_c|<1.85$. The exponential series gives the displayed bounds.
For the nearby critical point $x_{n,j}$, taking a logarithmic derivative gives
\[
 0=v_0'(x_{n,j})+x_{n,j}^{-1}v_1'(x_{n,j})+O(x_{n,j}^{-2}).
\]
Since $v_0''(b_j)\ne0$, the displacement is first $O(1/n)$ by the mean value theorem. Taylor expansion then gives \eqref{eq:critshift}.
The correction is positive by \eqref{eq:positivephase} for the function $v$ in Definition~\ref{coefphys}.

Put $N=n+b_j$ and $a_n=x_{n,j}-N$. Retaining the next order in the same Taylor expansion gives $a_n=c/N+c_2/N^2+O(N^{-3})$ with $c>0$. Indeed the equation at order $N^{-2}$ has coefficient $v_0''(b_j)$ on $c_2$ and all other terms are fixed by $v_0,v_1,v_2$ and $c$. Thus $a_n-a_{n+1}=c/N^2+O(N^{-3})>0$ eventually. A starting phase strictly between $b_j+a_{n+1}$ and $b_j+a_n$ then puts two extrema of the same type in the interval of length one. The threshold cannot be uniform in the phase.
\end{proof}
\begin{prop}[Oscillation about the limiting rays]\label{spatialsignal}
\resultnav{Proposition \thethm. Oscillation about the limiting rays}
Use $a,w_0$ of \eqref{eq:omega} and \eqref{eq:exponents}, and $B_*$ of \eqref{Bstarintro}. For either sign take $X=\pm ar$, $r\ge2$. Uniformly in $x\ge X_0$,
\begin{equation}\label{eq:spatial}
 \sqrt r\,\big(H(x,X)+|X|/\sqrt3\big)
    =\re\big(-w_0B_*r^{w_0}/a^2\big)
                       +O(r^{-3/2}+\sqrt{\delta r}) .
\end{equation}
The error has the same bound after applying $(r\partial_r)^j$ for each integer $j\ge0$. The coefficient $w_0B_*$ is nonzero. Moreover, as $t\uparrow0$,
\begin{equation}\label{eq:wingderivatives}
 \sup_{\xi>0}(-\eta_\xi(t,\xi)),\quad
 \sup_{\xi<0}\eta_\xi(t,\xi)
 \ \longrightarrow\ \max_{X>0}(-\eta_*'(X))>1/\sqrt3 .
\end{equation}
\end{prop}
\begin{proof}
On the right half of the steady boundary let $r_0=|(X,\eta_*(X))|$ and define $\Delta$ by $(X,\eta_*(X))=r_0(\sin(\alpha+\Delta),-\cos(\alpha+\Delta))$ with $\alpha=\pi/3$ and $\Delta\to0$. Bernoulli and \eqref{eq:q} imply
\[
 \Delta=-a^{-1}\re(w_0B_*r_0^{-3/2+w_0})+O(r_0^{-3}).
\]
Since $\sin(\alpha+\Delta)/\sqrt3-\cos(\alpha+\Delta)=\Delta/a+O(\Delta^2)$, one may replace $r_0$ by $r=|X|/a$ at relative cost $O(r^{-3/2})$. Reflection and \eqref{lastheights} give \eqref{eq:spatial} on both wings, with the differentiated bounds, by enlarging the constant on bounded intervals of $r$. The nonvanishing follows from \eqref{Bstarintro} and $w_0=\ii\omega$. In the stationary expansion the error after multiplication by $\sqrt r$ is $O(r^{-3/2})$. At consecutive extrema of the cosine, spaced by $\pi/\omega$ in $\log r$, this error is less than $|w_0B_*|/(2a^2)$ for sufficiently large $r$.

The stationary height error $\eta_*(X)+X/\sqrt3$ takes a positive and then a negative value at two fixed points $0<X_1<X_2$, by the nonzero leading wave just computed. The mean value theorem gives $-\eta_*'(X)>1/\sqrt3$ somewhere between them. Since $\eta_*'$ tends to $-1/\sqrt3$ on the right, this larger magnitude has a finite maximum. By reflection and the uniform first derivative bound in \eqref{lastheights}, \eqref{eq:wingderivatives} follows.
\end{proof}
\begin{cor}[Number of intersections on each side]\label{crossings}
\resultnav{Corollary \thethm. Number of intersections on each side}
Fix $s_0>0$ sufficiently large and $d_0>0$ sufficiently small. For $t\in[t_0,0)$ let $N_\pm(t)$ count the solutions of $\eta(t,\xi)=\eta_{\rm w}(\xi)$ with $\pm\xi>0$ and $\e^{s_0}\le |\xi|/(aL)\le d_0/\delta$. Then
\begin{equation}\label{eq:count}
 N_\pm(t)=\frac{\om}{\pi}(T+\log d_0-s_0)+O(1)=x+O(1).
\end{equation}
Each intersection in this interval is simple. Along $r=\e^{\lambda T}$ for fixed $0<\lambda<1$ the left side of \eqref{eq:spatial} is $B\cos(\lambda\om T+\alpha_0)+o(1)$, with $B,\alpha_0$ as in \eqref{spacelaw}.
\end{cor}
\begin{proof}
With $T=-\log\delta$ and $s=\log r$, the left side of \eqref{eq:spatial} for each choice of sign has the form
\[
 B\cos(\om s+\alpha_0)+E(x,s),\qquad
 |E|+|\partial_s E|\le C(\e^{-3s/2}+\e^{(s-T)/2}) .
\]
The derivative bound follows from the derivative bounds in \eqref{eq:spatial}. On $s_0\le s\le T+\log d_0$ make both errors less than $\min(B,B\om)/4$. Outside arcs of phase radius $\pi/6$ about the cosine zeros the sign is fixed. On each complete arc the derivative has fixed strict sign and the endpoint values have opposite signs. Thus each complete arc has one simple crossing and a partial arc has at most one.
The spacing in $s$ is $\pi/\omega$, and $(\omega/\pi)T=x+O(1)$ by \eqref{scales}. This proves \eqref{eq:count}. The counted interval in physical coordinates runs from $aL\e^{s_0}$ to $a g h^2d_0$ in $|\xi|$. Substituting $s=\lambda T$ gives the last assertion since both errors tend to zero.
\end{proof}
\filbreak
\begin{proof}[Proof of Theorem~\ref{main}]
\leavevmode\MakeLinkTarget*{proof.main}\label{pf:main}%
\resultnav{Proof of Theorem \getrefnumber{main}}
Choose $\varepsilon_0$ by \eqref{eq:epsrep} and $v$ by Theorem~\ref{th:clock}. Equations \eqref{eq:vseries} and \eqref{eq:rotation} give \textup{(i)}. In particular $T'>2$ eventually, $\partial_t\log L=-m/h<0$ and $L/(g\tau^2)=\delta/x^2\to0$.

For this choice of $L$, Theorem~\ref{Pflat} gives the reference pair. The right inverse of Theorem~\ref{inversetheorem} at the points $v_n$ in \eqref{eq:Nstep} yields the solution of Theorem~\ref{newtontheorem}. Proposition~\ref{eulerphysical} shows that \eqref{eq:restore} solves \eqref{euler} with bounded $\eta_\xi$ and with \eqref{eq:physTaylor}.

Lemmas~\ref{exactcorr} and~\ref{bulk} give the boundary and interior estimates of \textup{(ii)}. Proposition~\ref{peaks} proves \textup{(iii)} since the physical locations of the two maxima are $LX_h,LX_k$. In \textup{(iv)}, Proposition~\ref{timesignal} gives \eqref{timelaw} and the extrema for each fixed $b$. Dividing \eqref{eq:spatial} by $\sqrt r$ gives \eqref{spacelaw}. Corollary~\ref{crossings} applies with $r_1=\e^{s_0}$ and $d_1=d_0$.

For \textup{(v)}, Proposition~\ref{endfields} gives \eqref{eq:mainends}, the Dirichlet integral bound and convergence on each annulus. Corollary~\ref{rounding} gives the uniform height estimate and $dK_{\max}\to\infty$. In particular for $d=g\tau^2$ the parameter in \eqref{eq:annuli} and \eqref{eq:annulark} is $\lambda=\delta/x^2$.

Only finitely many derivative bounds enter \eqref{eq:physTaylor}, uniqueness of the maxima and \eqref{eq:tworays}. Increase $X_0$ once to impose them throughout $[t_0,0)$. The higher-order estimates have their own constants on this same interval.
\end{proof}
\clearpage
\fancyhead[R]{\small\scshape References}
\section*{Acknowledgements}
Dennis Kriventsov was supported by NSF DMS grant 2554417.
\section*{AI statement}
This result has a long history. After John Toland suggested 
to Eugen Varvaruca and one of the authors to construct a
self-similar solution, Varvaruca and Weiss worked 2014
on this project. From 2024 the two authors of this manuscript
continued the analysis, attempting unsuccessfully a construction
of a self-similar solution describing a singularity at the
point of the greatest height of the free surface.
First with ChatGPT-5.6 Sol and then with later models
we continued these fruitless attempts
and investigated the singularity at greatest height,
which led to more and more complicated scenarios
of what actually happens at that singularity.
The present result has been developed 
in collaboration with ChatGPT-6.3,
as well as Codex for the numerical assist part.
\phantomsection

\CSSSend

\CSSSbegin{B}
\fancyhead[L]{\small\itshape Outgoing uniqueness at a rounded Stokes crest}
\pdfbookmark[0]{Outgoing uniqueness for the linearized gravity water-wave equations at a rounded Stokes crest}{csss-spectral}
\title{Outgoing uniqueness for the linearized gravity\\water-wave equations at a rounded Stokes crest}
\author{Dennis Kriventsov}
\address[Dennis Kriventsov]{Rutgers University, Piscataway, NJ}
\email{dnk34@math.rutgers.edu}

\author{Georg S. Weiss}
\address[Georg S. Weiss]{Faculty of Mathematics,\\ University of Duisburg-Essen, Germany}
\email{georg.weiss@uni-due.de}
\date{}
\maketitle
\vspace{-3.5em}
\begin{abstract}
We study time-harmonic perturbations of a smooth steady gravity wave whose two ends approach the sides of a $120^\circ$ corner. At each nonzero real frequency we prove that a perturbation with bounded weighted energy on unit intervals of travel time and vanishing weighted energy at the upstream end is zero. At the downstream end two oscillatory modes contribute with opposite signs to the conserved current. To exclude a pair of equal strength we combine reflection at the crest with a mixed derivative identity. A separate numerical supplement verifies inequalities for the stationary coefficients and a real quadratic form by integer arithmetic. The hypotheses concern only the steady wave.
\end{abstract}
\begingroup\small
\tableofcontents
\endgroup
\clearpage
\section{The outgoing problem in physical variables}\label{nr:intro}
Consider a two-dimensional steady irrotational flow under gravity in a fluid of infinite depth, with no surface tension. Use unit gravity and a frame in which the crest is at rest. The free boundary is a smooth graph with a horizontal tangent at the crest. Its tangent angles at the two ends are $\pi/6$ and $-\pi/6$. The speed is positive even at the crest. This is the sense in which the Stokes corner is rounded. We ask whether a sinusoidal perturbation can persist in the absence of a signal entering from upstream.

Write $\Omega$ for the fluid, $Z(s)$ for the free surface parametrized by arclength in the direction of the flow, $Z(0)$ for the crest, and $n$ for the outward normal. The steady velocity potential $\Phi$ and pressure $\mathcal P$ satisfy
\[
 \Delta\Phi=0,\qquad \mathcal P=-Y-\tfrac12|\nabla\Phi|^2
       \quad\text{in }\Omega,\qquad
 \partial_n\Phi=\mathcal P=0\quad\text{on }\partial\Omega ,
\]
where $Y$ is the upward coordinate. Write $q=\partial_s(\Phi\circ Z)>0$ and $A_n=-\partial_n\mathcal P$. We give the precise assumptions on the steady wave in \S\ref{nr:data}.

\subsection{The two boundary equations}
Let the displacement along $n$ be $\rho(s)\e^{-\ii k\theta}$ and the perturbation of the velocity potential at fixed position be $\varphi\e^{-\ii k\theta}$, where $\theta$ denotes time. We take real parts to obtain physical perturbations. Put $f=\varphi\circ Z$, $u=q\rho$. The perturbation is harmonic in $\Omega$ and satisfies
\begin{equation}\label{nr:physical}
 (q\partial_s-\ii k)f=-(A_n/q)u,\qquad
 (q\partial_s-\ii k)u=q\partial_n\varphi .
\end{equation}
Indeed, suppressing the common time factor, the pressure variation on the moving boundary is $\ii k f-q f'-A_n\rho$. The variation of the unit normal is $-\rho' Z'$, and harmonicity gives $D^2\Phi[n,n]=-D^2\Phi[Z',Z']=-q'$. Thus the variation of normal velocity is $\partial_n\varphi-\rho q'-q\rho'$, which must equal $-\ii k\rho$. These two identities give \eqref{nr:physical}. For the linearization at periodic waves compare Li and Yang \cite[following (2.1a)]{SPLY}. For the variation of the normal derivative in graph coordinates see Lannes \cite[Theorem~3.20 and Remark~3.21]{SPLan}.

Measure signed travel time by $y(s)=\int_0^s q(\sigma)^{-1}\dd\sigma$. Write $I_R=\{s:R<y(s)<R+1\}$ and
\begin{equation}\label{nr:window}
 E_R=\int_{I_R}\left\{|R|^{1/2}(|f|^2+|q\partial_s f|^2)
     +|R|^{-1/2}(|u|^2+|q\partial_s u|^2)\right\}\frac{\dd s}q .
\end{equation}
We call a perturbation outgoing if its weighted energy is bounded on these intervals at both ends and tends to zero at the end from which the fluid comes. We impose no condition of finite total energy.

\begin{thm}[Outgoing uniqueness at nonzero frequency]\label{nr:allk}
Suppose the steady wave, normalized to unit speed at the crest, satisfies the stationary hypotheses of \S\ref{nr:data}. Let $k\in\R\setminus\{0\}$, let $f,u\in H^1_{\rm loc}(\R;\C)$ in arclength and let $\varphi$ be the bounded harmonic extension of $f$ into $\Omega$. If \eqref{nr:physical} holds in distributions and
\[
 \sup_{|R|\ge2}E_R<\infty,\qquad E_R\longrightarrow0\quad (R\to-\infty),
\]
then $\varphi=0$ in $\Omega$ and $\rho=0$ on $\partial\Omega$. The conclusion holds also after any fixed positive length dilation of the steady wave with the corresponding gravity scaling of the velocity.
\end{thm}
The normal derivative is understood through the Dirichlet integral against compactly supported extensions of test traces. We denote the assertion of Theorem~\ref{nr:allk} by \textup{(NR)}. It is a statement at each fixed frequency. It gives no uniform bound for an inverse as $k\to0$.

\subsection{Plan of the proof and related work}
The \hyperref[pf:nr:allk]{proof} of Theorem~\ref{nr:allk} applies to any steady profile with the data in \S\ref{nr:data}. This separates the spectral question from the construction of the profile. For an application to finite-time corner formation the order is as follows. One first constructs the steady wave and verifies \S\ref{nr:data}. One can then apply the present theorem to a limit of the linearized equations at a fixed nonzero frequency. The inverse for an evolving surface and the nonlinear existence theorem play no part in the proof here.

\paragraph{The two ends.}
An outgoing solution has vanishing amplitudes at the left end. At the right end there are two complex amplitudes $b_+,b_-$. The current in Lemma~\ref{nr:endlem} gives $|b_+|^2-|b_-|^2=0$. We distinguish two cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If both vanish, the integral of the potential trace contributes a constant to the Fourier calculation. We retain it and use the horizontal position of the steady interface to obtain the cancellation \eqref{nr:xzero}. Section~\ref{nr:logchannel} reduces this case to three estimates on real kernels and scalar bounds on the steady wave.
\item If both are nonzero, we use the solution and its reflected conjugate. We choose a linear combination with a prescribed derivative at the crest. The sign of \eqref{nr:signedcrest} and the identity \eqref{nr:fluxid} then give a real quadratic form in two functions and three real numbers.
\end{enumerate}
For $|k|\ge1/2$ we treat both cases directly by an integral over ordered pairs of points and an estimate for the change in angle. For $0<|k|<1/2$ and two nonzero amplitudes we use one lower bound for \eqref{nr:fluxfinal}. The four estimates verified in the numerical supplement \cite{NRsupp} are \eqref{nr:logdata}, \eqref{nr:logcaps}, \eqref{nr:tailcoeffactual} and \eqref{nr:auxbound}. The last estimate is in the norm of the auxiliary variables. It gives no bound for an outgoing inverse as $k\to0$.

\paragraph{What the computation uses.}
Sections~\ref{nr:derive}--\ref{nr:lip} derive estimates for the steady coefficients from \S\ref{nr:data}. Section~\ref{nr:inputs} defines the quantities tested in the supplement before any analysis of solutions of \eqref{nr:sys}. The two functions and three numbers in the last test vary independently. Only after the estimates have been proved do we insert the variables arising from a perturbation, in \S\ref{nr:certificate}.

\paragraph{Related identities and estimates.}
For a scalar equation with a projection to one Fourier half-line, compare Wu \cite[Lemma~3.4, (3.61)]{WuBO} and Frank and Read \cite[Lemma~4.2 and Corollary~4.3]{FRBO}. Here the quantity replacing the squared modulus is $2\re(\bar f v)-|f|^2$. The difference of the two squared amplitudes explains the need to treat the second case above. For a reduction to point spectrum in the continuum Calogero--Moser problem see \cite[Lemma~4.2 and Corollary~4.3]{FRCM}.

For dilation multipliers with boundary terms see Kamotski and Maz'ya \cite[Theorems~4.3--4.4 and (4.31)--(4.33)]{KM}. In the obstacle problem of Maity, Ocqueteau and Tucsnak \cite[(7.44)]{MOT} the two radiation terms add. Here the multiplier changes sign at the crest and contributes even when the solution is smooth. For a different use of a transformation in the presence of an indefinite radiation identity, see the separated Kerr problem in \cite[\S\S III--V]{AMPW}.

In the normalization of Li and Yang \cite[Proposition~3.6, (5.1)--(5.3) and the limit following (5.3)]{SPLY}, the same crest has coordinate $x=3p$ and cubic speed $P_{\rm LY}(3p)=q(p)^3$. Thus $M_*(x)=P_{\rm LY}(x)^{-2/3}/3$ gives $M_*(x)\dd x=m(p)\dd p$. Their Theorem~1.2 concerns unstable spectrum. The estimate in their Lemma~5.1 uses a strictly positive lower bound for the real part of the spectral parameter. In \eqref{nr:sys} the corresponding parameter is imaginary. For weighted estimates at the ends of solitary waves compare Pego and Sun \cite[Theorem~1]{PS} and Rousset and Sun \cite[Theorem~1.7, (1.25)]{RS}. For complex deformation in water-wave scattering see Bonnet-Ben Dhia, Faria and P\'erez-Arancibia \cite[\S3.1]{BFP}. We derive the contour identity in Section~\ref{nr:redreal} for the radiation condition in Theorem~\ref{nr:allk}.
\clearpage
\section{Stationary hypotheses and the equivalent system on the line}\label{nr:base}
\subsection{The profile data}\label{nr:data}
\begin{defn}[Stationary hypotheses]\label{nr:stationary}
\resultnav{Definition \thethm. Stationary hypotheses}
Let $\Omega\subset\R^2$ be the graph domain in \S\ref{nr:intro}. Take a steady potential $\Phi:\overline\Omega\to\R$ and pressure $\mathcal P:\overline\Omega\to\R$ satisfying the equations there. Let $Z:\R\to\partial\Omega$ parametrize the graph by arclength in the direction of flow, from the crest at $s=0$. Identify $(X,Y)$ with $X+\ii Y$. Normalize $\Phi(Z(0))=0$ and assume that $p(s)=\Phi(Z(s))$ is an increasing diffeomorphism of $\R$ onto $\R$. Denote its inverse by $s(p)$. Define $q:\R\to(0,\infty)$, $\Theta:\R\to(-\pi/2,\pi/2)$ and $A_n:\R\to\R$ by
\begin{equation}\label{nr:surface}
 q(p)=\frac{\dd p}{\dd s}(s(p)),\qquad
 \frac{\dd Z}{\dd s}(s(p))=\e^{-\ii\Theta(p)},\qquad
 A_n(p)=-\partial_n\mathcal P(Z(s(p))).
\end{equation}
Thus the angle is measured clockwise from the positive horizontal axis and the outward unit normal is $n=\ii\e^{-\ii\Theta}$. Let $\Psi_{\rm str}:\overline\Omega\to\R$ be the harmonic conjugate of $\Phi$ vanishing on the boundary, so that $\Phi+\ii\Psi_{\rm str}$ is the complex potential. Assume the complex potential maps $\Omega$ conformally onto $\{\im\zeta<0\}$, smoothly and bijectively up to the boundary. Its inverse $\mathscr Z:\{\im\zeta\le0\}\to\overline\Omega$ then satisfies $\mathscr Z(p)=Z(s(p))$ on the real line. We work at unit crest speed $q(0)=1$ and center the crest horizontally. Then $\mathscr Z(0)=-\ii/2$ by the pressure condition. For $h\in C^1(\R;\C)$ either even with at most logarithmic growth or satisfying $h(p)=O(|p|^{-\delta})$ at infinity for some $\delta>0$, use
\begin{equation}\label{nr:Hilbert}
 (\mathcal H_p h)(p)=\frac1\pi\lim_{M\to\infty}\lim_{\epsilon\downarrow0}
 \int_{\substack{|r|<M\\|p-r|>\epsilon}}\frac{h(r)}{p-r}\dd r .
\end{equation}
We impose the following hypotheses.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The functions $q,\Theta$ are smooth, $q$ is even, $\Theta$ is odd and $\Theta(p)>0$ for $p>0$. With prime denoting $\partial_p$,
\begin{equation}\label{nr:conj}
 q^2q'=\sin\Theta,\qquad
 \Theta=-\mathcal H_p\log q,\qquad
 A_n=\cos\Theta-q^3\Theta'>0 .
\end{equation}
\item Define $S(p)=q(p)^2$ and $Q:\{\re z>0\}\to\C$ by $Q(z)=1/\mathscr Z'(-\ii z)$. Its boundary values are $Q(\ii p)=q(p)\e^{\ii\Theta(p)}$. There exist a positive Borel measure $\nu$ and a Borel probability measure $F$, both on $(0,\infty)$, such that
\begin{equation}\label{nr:initsteady}
 \begin{aligned}
 Q(z)&=1+\int_0^\infty \frac z{b+z}\dd\nu(b),&
 \frac1{Q(z)}&=\int_0^\infty\frac r{r+z}\dd F(r),\\
 0&<\int_0^\infty b^{-1}\dd\nu(b)<\infty,&
 \log Q(t)&=\frac1\pi\int_0^\infty\frac{t\log S(p)}{t^2+p^2}\dd p .
 \end{aligned}
\end{equation}
Here $\re z>0$ and $t>0$ is real. The logarithm of $Q(t)>0$ is real.
\item At the right end, for every fixed integer $j\ge0$,
\begin{equation}\label{nr:limits}
 (p\partial_p)^j\big(q(p)^3/p-3/2,\ \Theta(p)-\pi/6\big)
           \longrightarrow(0,0)\qquad (p\to+\infty).
\end{equation}
\end{enumerate}
\end{defn}
\begin{lem}\label{nr:normalization}
Under Definition~\ref{nr:stationary}, the last identity in \eqref{nr:conj} agrees with $A_n=-\partial_n\mathcal P$. The first two representations in \eqref{nr:initsteady} extend to $\C\setminus(-\infty,0]$ and are determined by their values for real $z>0$.
\end{lem}
\begin{proof}
By \eqref{nr:surface} the signed curvature is $-q\Theta'$. Differentiating $\nabla\Phi=q\partial_s Z$ along the surface gives $D^2\Phi[\partial_s Z,n]=-q^2\Theta'$. The pressure identity follows from $\partial_n\mathcal P=-n_Y-qD^2\Phi[\partial_s Z,n]$ and $n_Y=\cos\Theta$. For the integrals, on each compact subset of the slit plane the first integrand is dominated by $C/b$ and the second by a constant. Apply local domination and the identity theorem.
\end{proof}

The assumptions above involve only stationary quantities. In particular no rate or nonzero coefficient of an oscillation at infinity is prescribed. We use the positive representations to obtain bounds for the exact coefficients before making any comparison with an approximate profile.
\begin{defn}[Stationary coefficients and travel time]\label{nr:stationarycoeff}
Keep the stationary data of Definition~\ref{nr:stationary}. On the potential line $p\in\R$ define positive even functions $m,V,c$, the constant $c_0$ and the signed travel time $y$ by
\begin{equation}\label{nr:coeff}
 m=1/S,\qquad y(p)=\int_0^p m(r)\dd r,\qquad
 V=A_n/q^3,\quad c=V/m,\quad c_0=c(0).
\end{equation}
Write $p(y)$ for the inverse of this strictly increasing function. It is defined on $\R$ since $m(p)\asymp |p|^{-2/3}$ at both ends by \eqref{nr:limits} and evenness.
\end{defn}
\subsection{The potential coordinate and the radiation condition}\label{nr:equiv}
Proposition~\ref{nr:reduction} below also gives the dilation law for other crest speeds.
\begin{defn}[Problem on the line]\label{nr:lineproblem}
Use \eqref{nr:coeff}. Write $D=-\ii\partial_p$ and let $N=|D|$ be the Fourier multiplier $|\xi|$ with the convention
\[
 \widehat h(\xi)=(2\pi)^{-1/2}\int_\R\e^{-\ii\xi p}h(p)\dd p
 \qquad(h\text{ a Schwartz function}).
\]
For bounded $f$ we use the distribution $\langle Nf,h\rangle=\int_\R f\,Nh\,\dd p$ for $h\in C_c^\infty(\R)$, with bilinear pairing. The function $Nh$ is integrable by its $O(|p|^{-2})$ decay.

Fix $k\in\R\setminus\{0\}$. Seek $f,v\in H^1_{\rm loc}(\R;\C)$ such that, in distributions on the potential line,
\begin{equation}\label{nr:sys}
 (D-km)f=V v,\qquad (D-km)v=Nf .
\end{equation}
In terms of \eqref{nr:physical}, $f(p)=\varphi(\mathscr Z(p))$ and $v(p)=\ii u(s(p))$. For $R\in\R$ with $|R|\ge2$ let $W_R=(R,R+1)$ in travel time. Taking the $H^1$ norms of $f,v$ as functions of $y$, we impose
\begin{equation}\label{nr:out}
\begin{gathered}
 b_R=|R|^{1/4}\|f\|_{H^1(W_R)}+|R|^{-1/4}\|v\|_{H^1(W_R)},\\
 \sup_{|R|\ge2} b_R<\infty,\qquad \lim_{R\to-\infty}b_R=0 .
\end{gathered}
\end{equation}
\end{defn}
\begin{prop}[Equivalence and scaling]\label{nr:reduction}
\resultnav{Proposition \thethm. Equivalence and scaling}
Under Definition~\ref{nr:stationary}, let $k\in\R\setminus\{0\}$. For locally $H^1$ traces with bounded harmonic extension of $f$, the change of variables in Definition~\ref{nr:lineproblem} gives a bijection between solutions of \eqref{nr:physical} and solutions of \eqref{nr:sys} under the corresponding radiation conditions. Boundedness of $E_R$ in \eqref{nr:window} for $|R|\ge2$ and its vanishing as $R\to-\infty$ together correspond to \eqref{nr:out}, with
\begin{equation}\label{nr:compenergy}
 b_R^2/2\le E_R\le b_R^2 .
\end{equation}
A length dilation by $\ell_0>0$ reduces to the unit problem at frequency $\sqrt{\ell_0}\,k$. A change of sign of $k$ corresponds to $(f,v)\mapsto(\bar f,-\bar v)$.
\end{prop}
\begin{proof}
Since $\dd p=q\dd s$ we have $\dd y=\dd s/q$, with $y(\R)=\R$ by \eqref{nr:limits}. Thus
$q\partial_s=S\partial_p=\partial_y$, so \eqref{nr:window} is the sum of the squares of the two terms in $b_R$ and
$b_R^2/2\le E_R\le b_R^2$. The first term and local Sobolev embedding give a bounded continuous trace $f$ tending to zero at both ends. The bounded harmonic extension in the lower half-plane is given by
\[
 \varphi(\mathscr Z(p-\ii d))=\frac1\pi\int_\R\frac{d\, f(r)}{(p-r)^2+d^2}\dd r,\qquad d>0.
\] A bounded harmonic function with zero trace is zero by odd reflection and Liouville's theorem. For compact smooth data the Fourier factor at imaginary coordinate $-d<0$ is $\e^{-d|\xi|}$, so the outward normal derivative at the boundary is $Nf$. For local $H^1$ data cut off on a larger interval and pass by density on the compact part. On the distant part the normal derivative kernel $-1/(\pi(p-p')^2)$ and its local derivatives are integrable against bounded functions. This defines $Nf$ even without global square integrability. Conformal invariance of the Dirichlet integral gives $\partial_n\varphi=q Nf$. Divide \eqref{nr:physical} by $S$, multiply the first row by $-\ii$ and substitute $u=-\ii v$ in both rows to obtain \eqref{nr:sys}. These operations are reversible.
For $\ell_0>0$ take $\Omega_{\ell_0}=\ell_0\Omega$, $\Phi_{\ell_0}(\ell_0 Z)=\ell_0^{3/2}\Phi(Z)$ and $\mathcal P_{\ell_0}(\ell_0 Z)=\ell_0\mathcal P(Z)$. This dilation preserves the steady equations and multiplies arclength by $\ell_0$, the speed and travel time by $\sqrt{\ell_0}$, and leaves $A_n$ unchanged. Pulling back $f,u$ by composition in \eqref{nr:physical} gives the common factor $\ell_0^{-1/2}$ with $k$ replaced by $\sqrt{\ell_0}\,k$. An interval of fixed positive length in one travel coordinate is covered by a fixed finite number of unit intervals in the other, on which the weights are comparable near each end. Applying this comparison in both directions proves invariance of the boundedness and vanishing conditions. In \eqref{nr:sys} the change $k\mapsto-k$ is realized by $(f,v)\mapsto(\bar f,-\bar v)$. 
\end{proof}

\begin{thm}[Uniqueness at higher frequencies]\label{nr:main}
\resultnav{Theorem \thethm. Uniqueness at higher frequencies}
Assume Definition~\ref{nr:stationary}. For a real frequency $k\ne0$ and $f,v\in H^1_{\rm loc}(\R;\C)$ as in Definition~\ref{nr:lineproblem},
\begin{align*}
 |k|\ge 1/2,\quad \eqref{nr:sys}\text{ and }\eqref{nr:out}
       &\ \Longrightarrow\quad f=v=0,\\
 |k|\ge 2/5,\quad\ \ \ \eqref{nr:sys},\ \eqref{nr:out}\text{ and }\lim_{R\to+\infty} b_R=0
       &\ \Longrightarrow\quad f=v=0 .
\end{align*}
\end{thm}
The \hyperref[pf:nr:main]{proof} of Theorem~\ref{nr:main} in \S\S\ref{nr:ends}--\ref{nr:redreal} uses the stationary estimates of \S\S\ref{nr:derive}--\ref{nr:lip}. It is independent of the four inequalities in \S\ref{nr:inputs}. Lemma~\ref{nr:endlem} identifies the extra condition in the second line with vanishing of both limiting coefficients at the right end.
\section{Positive representations and continuation of the steady coefficients}\label{nr:derive}
Throughout this section $p$ is the signed potential. We use only the assumptions in \S\ref{nr:data}.
\begin{lem}[Differentiation in the potential coordinate]\label{nr:realcoeff}
For $p\in\R$ define real functions $A_s,B_s$ by $A_s(p)+\ii B_s(p)=Q(\ii p)=q(p)\e^{\ii\Theta(p)}$. Here the subscript $s$ is a label. Let $R_Q(z)=1/Q(z)$ on $\C\setminus(-\infty,0]$, with $R_Q(0)=1$ by continuity from the right. Then
\begin{equation}\label{nr:realidentities}
 S'=2B_s/S,\qquad A_s'=V B_s,\qquad B_s'=m-V A_s,\qquad
 V=\cos\Theta/q^3-\Theta' .
\end{equation}
Moreover
\begin{equation}\label{nr:kappa}
 \kappa=\int b^{-1}\dd\nu(b)=Q'(0)=\Theta'(0)>0 .
\end{equation}
Here $Q'(0)$ denotes the right derivative. As $p\to+\infty$, $pV\to1/\sqrt3$ and $p\sim y^3/12$. At both ends, for every integer $j\ge0$,
\[
 \partial_y^j\!\left(c(p(y))-\frac{\sqrt3}{|y|}\right)=o(|y|^{-1-j})\qquad (|y|\to\infty).
\]
\end{lem}
\begin{proof}
Differentiate $S=q^2$ and $q\e^{\ii\Theta}$ using \eqref{nr:conj} and the pressure identity of Lemma~\ref{nr:normalization} to get \eqref{nr:realidentities}. Dominated convergence at zero in \eqref{nr:initsteady} gives \eqref{nr:kappa}.
Indeed $(Q(z)-1)/z\to\int b^{-1}\dd\nu(b)$ for $\re z\ge0$ since $|b+z|\ge b$. On $z=\ii p$ the same limit is $\Theta'(0)$ by evenness of $q$. Equation \eqref{nr:limits} gives $pV\to1/\sqrt3$. Integrating $y'=1/S$ gives $p\sim y^3/12$. Since $yS/p\to3$, \eqref{nr:limits} gives $(p\partial_p)^j(yS/p-3)\to0$ on the right for every $j\ge0$ by differentiation using $y'=1/S$. Thus $|y|c=|y|SV\to\sqrt3$ with the corresponding differentiated errors by $y\partial_y=(yS/p)p\partial_p$ and evenness of $c$.
\end{proof}
\begin{prop}[A common measure for $m$ and $V$]\label{nr:commonmeasure}
\resultnav{Proposition \thethm. A measure for the two coefficients}
Let $F$ be the probability measure of \eqref{nr:initsteady}. For $r>0$ set $d(r)=R_Q(r)\in(0,1)$ and $\dd\mu(r)=2d(r)\dd F(r)$. Then $\mu$ is a probability on $(0,\infty)$ and for $p\in\R$,
\begin{equation}\label{nr:splitst}
          m(p)=\int\frac{r^2}{r^2+p^2}\dd\mu(r),\qquad
          V(p)=\int\frac{r^2}{r^2+p^2}d(r)\dd\mu(r).
\end{equation}
There is a positive Borel measure $\rho_c$ on $(0,\infty)$ with $\int s^{-1}\dd\rho_c(s)=c_0$ such that $c=V/m$ is its Stieltjes transform at $p^2$,
\begin{equation}\label{nr:stieltjesc}
 c(p)=\int_0^\infty\frac{\dd\rho_c(s)}{s+p^2}.
\end{equation}
In particular $c$ is decreasing for $p>0$.
\end{prop}
\begin{proof}
For $z=\ii p$, $p\in\R$, multiply the two integrals for $R_Q(z)$ and $R_Q(-z)$, and use
\[
 \frac{rs}{(r+z)(s-z)}
  =\frac s{r+s}\frac r{r+z}+\frac r{r+s}\frac s{s-z}.
\]
This proves the first formula and $\mu$ has mass one. For the second let $L(z)=\int r d(r)^2/(r+z)\dd F(r)$ for $\re z\ge0$. As $Q'(-z)=m-VQ(-z)$ on the imaginary axis,
\[
 V(p)-L(z)-L(-z)
 =\int \frac r{r+z}\big(R_Q(-z)^2-R_Q(r)^2\big)\dd F(r)
         +R_Q'(-z)/R_Q(-z)-L(-z).
\]
The right hand side is bounded and analytic on $\re z<0$ with continuous extension to the boundary. Indeed for $\re w\ge0$,
\[
 \frac r{r-w}(R_Q(w)-R_Q(r))=\int\frac{s}{s+w}\frac r{s+r}\dd F(s).
\]
This handles the cancelled factor at $r=w$ and gives convergence to zero at infinity by domination. For the logarithmic derivative use $R_Q'/R_Q=-Q'/Q$, $|Q|\ge1$, $|Q'|\le\int b^{-1}\dd\nu$ and dominated convergence again. Reflect the expression by $z\mapsto-z$ to the right half-plane. Evenness gives identical traces on the axis, so the two expressions define an entire function by Morera's theorem. Its limit at infinity is zero. This proves \eqref{nr:splitst}.
Use \eqref{nr:splitst} with $p^2$ replaced by $w\in\C\setminus(-\infty,0]$ to continue the two functions of $w$. The denominator $m$ has strictly negative imaginary part on $\im w>0$. Moreover
\[
 \im(V\bar m)=\frac{\im w}{2}\iint
  \frac{r^2s^2(d(r)-d(s))(r^2-s^2)}{|r^2+w|^2|s^2+w|^2}
                   \dd\mu(r)\dd\mu(s)\le0
\]
since $d$ decreases. Hence $c=V/m$ has a Stieltjes representation. Indeed apply the scalar Herglotz representation to $-c$. The measure is supported on the nonpositive ray by real continuation, and the coefficient of $w$ in the affine part vanishes by boundedness on the positive ray. Subtract the value at a larger positive argument and let that argument tend to infinity. The integral of the difference increases to the integral with kernel $(s+w)^{-1}$ and $c$ tends to zero there. This gives the asserted representation, with no atom at zero by $c(0)<\infty$. This proves \eqref{nr:stieltjesc}.
\end{proof}
\begin{lem}[Moments at zero]\label{nr:moments}
Let $r$ be a positive random variable with law $F$ from \eqref{nr:initsteady}. Put $u=1/r$ and write $\mathbb E$ for expectation. Then
\begin{equation}\label{nr:mom}
       \mathbb E u=\kappa,\qquad \mathbb E u^2=(\kappa+\kappa^2)/2,\qquad
       .356<\kappa=1-c_0\le 1/2 .
\end{equation}
For every $t>0$,
\begin{equation}\label{nr:Rbound}
  1-R_Q(t)\ge\frac{t\kappa}{1+t(1+\kappa)/2}.
\end{equation}
\end{lem}
\begin{proof}
The first moment follows by monotone convergence in $(1-R_Q(t))/t$ at zero. For the second use $S(p)=1+\kappa p^2+O(p^4)$, $|R_Q(\ii p)|^2=1/S(p)$ and $\im R_Q(\ii p)/p\to-\kappa$. Thus $(1-\re R_Q(\ii p))/p^2\to(\kappa+\kappa^2)/2$ and one applies monotone convergence again.
Since $\mathbb E d(r)=1/2$, \eqref{nr:splitst} gives $1-\kappa=c_0=2\mathbb E d(r)^2\ge1/2$. For three independent random variables $u,v,w$ of this reciprocal law the same formula gives
\[
          1-\kappa=2\mathbb E\frac{u^2}{(u+v)(u+w)}
            =\frac23-\frac43\mathbb E\frac{uvw}{(u+v)(v+w)(w+u)} .
\]
The last step averages the three cyclic summands over a common denominator. Define a probability measure on $(0,\infty)$ by weighting the law of $u$ by $u/\kappa$. Its mean is $\mathbb E(u^2)/\kappa=(1+\kappa)/2$. Write $\mathbb E_{\rm new}$ for expectation with this law, using independent copies for $v,w$. The reciprocal product of the three sums is convex by log convexity. Jensen's inequality gives $\kappa\ge1/3+(4/3)(\kappa/(1+\kappa))^3$. Two substitutions starting at $1/3$ give $\kappa>.356$. With this same law, Jensen's inequality yields
\[
  1-R_Q(t)=t\kappa\,\mathbb E_{\rm new}(1+tu)^{-1}
                  \ge t\kappa/(1+t(1+\kappa)/2)
\]
for every $t>0$.
\end{proof}
\begin{lem}[Logarithms of $S$ and $Q$]\label{nr:logrepresentation}
Use principal logarithms, real on $(0,\infty)$. The function $\mathcal F:(0,\infty)\to(0,\infty)$ given by
\begin{equation}\label{nr:Fsq}
       \mathcal F(w)=S(\sqrt w)^2
            =1+2\int b\log(1+w/b^2)\dd\nu(b)
\end{equation}
extends analytically to $\C\setminus(-\infty,0]$ and satisfies $\mathcal F(w)\le1+2\kappa w$ for $w>0$. For almost every $s>0$ the limit
\[
 \psi(s)=\frac1\pi\lim_{\epsilon\downarrow0}\im\log\mathcal F(-s+\ii\epsilon)
\]
exists in $[0,1]$, and
\begin{align}
 \log\mathcal F(w)&=\int_0^\infty\frac{w}{s+w}\psi(s)\frac{\dd s}s,\label{nr:logF}\\
 \log Q(t)&=\frac12\int_0^\infty \frac t{t+r}\psi(r^2)\frac{\dd r}r,\qquad
 \int_0^\infty\psi(u^{-2})\dd u=2\kappa .\label{nr:logQ}
\end{align}
The second formula holds for $\re t\ge0$, $t\ne0$.
\end{lem}
\begin{proof}
The identity $(S^2)'=4B_s$ in Lemma~\ref{nr:realcoeff} and \eqref{nr:initsteady} give \eqref{nr:Fsq} by integration from zero.
In particular $\mathcal F(w)\le 1+2\kappa w$ for $w>0$. The integral is analytic off the negative ray by local domination by $C/b$ in the integrand with respect to $\nu$, and maps the upper half-plane into itself. The imaginary part of $\log\mathcal F$ lies between zero and $\pi$ there. Write its boundary value at $-s$ as $\pi\psi(s)$. The Poisson formula for this bounded harmonic function, differentiated normally at the positive ray, gives
\[
 (\log\mathcal F)'(w)=\int_0^\infty\frac{\psi(s)}{(s+w)^2}\dd s\quad (w>0).
\]
Integration from zero yields \eqref{nr:logF}. Substitute it in \eqref{nr:initsteady}, interchange the positive integrals and integrate in $p$ to obtain the formula for $\log Q$ for $t>0$.
This formula continues to the imaginary boundary away from zero by dominated convergence. For $t\downarrow0$ divide by $t$ and use monotone convergence with $(\log Q)'(0)=\kappa$. Substitution of $u=1/r$ gives $\int_0^\infty\psi(u^{-2})\dd u=2\kappa$.
\end{proof}
\begin{lem}[The logarithmic derivative of $S$]\label{nr:realangle}
Set $\eta(p)=pS'(p)/S(p)$ for $p>0$ and use a dot for $p\partial_p$. For each such $p$ define $\Psi:(-1,1)\to[0,1]$ almost everywhere by $\Psi(h)=\psi(p^2(1+h)/(1-h))$ with $\psi$ from Lemma~\ref{nr:logrepresentation}. Then
\begin{equation}\label{nr:etadensity}
\begin{gathered}
 \eta=\tfrac12\int_{-1}^1\Psi\dd h,\qquad \dot\eta=\int_{-1}^1 h\Psi\dd h,\\
 4(\Theta,\dot\Theta)=\int_{-1}^1(1,h)\Psi(h)\frac{\dd h}{\sqrt{1-h^2}} .
\end{gathered}
\end{equation}
In particular
\begin{equation}\label{nr:eta08}
 0<\eta(p)<.8,\qquad 0<tQ'(t)/Q(t)\le .4\quad(t>0).
\end{equation}
\end{lem}
\begin{proof}
Differentiate \eqref{nr:logF} and \eqref{nr:logQ} at $w=p^2$, $t=\ii p$ before the substitution $h=(r^2-p^2)/(r^2+p^2)$ to obtain \eqref{nr:etadensity}. Positivity follows from \eqref{nr:conj} and \eqref{nr:initsteady}.
Suppose $\eta$ reaches $.8$ or more. At its maximum, interior by the end limits, one has
\[
 \dot\eta=0,\qquad
 \dot\Theta=(3\eta/2-1)\tan\Theta,\qquad
 \Theta\ge\tfrac12\arcsin\eta .
\]
Use $\eta=2p\sin\Theta/q^3$ for the middle equality. The last bound follows by minimizing with density one on $[-\eta,\eta]$ and zero elsewhere. Hence $4\dot\Theta\ge .4$.

For $-1<h<1$ set $g(h)=h/\sqrt{1-h^2}-3h/2$ and write $b_+=\max(b,0)$ for a real number $b$. By oddness, $\int h\Psi\,\dd h=0$ and $\int(1-\Psi)\dd h=2(1-\eta)\le .4$,
\[
 4\dot\Theta=\int_{-1}^1g(h)(1-\Psi(-h))\dd h
            \le .2(.4)+\int_{-1}^1(g(h)-.2)_+\dd h .
\]
On $[0,1)$ the minimum of $g$ is $-((3/2)^{2/3}-1)^{3/2}>-.2$, so the positive part in the last integral vanishes on the negative half. On $[0,1)$ the integral of $g_+$ is $1/3$ by integration from $\sqrt5/3$, and $g>.2$ on $[.9,1)$. The bound is therefore at most $.08+1/3-.02<.4$, a contradiction. This proves $\eta<.8$ and differentiating the outer integral with $p=tu$ gives $tQ'(t)/Q(t)\le .4$.
\end{proof}
\begin{lem}[Real-axis bounds]\label{nr:qratio}
The stationary coefficients satisfy
\begin{equation}\label{nr:qratiobounds}
 \frac{q(p)^3}{p}>1.07\quad (p>0),\quad
 \frac{q(p)^3}{p}<1.66\quad(p\ge1.5),\quad
 \frac{Q(t)^3}{t}\ge1.07\quad(t>0).
\end{equation}
In fact
\begin{equation}\label{nr:outer}
 \log\frac{Q(t)^3}{t}=\frac2\pi\int_0^\infty
   \frac{t}{t^2+x^2}\log(q(x)^3/x)\dd x .
\end{equation}
\end{lem}
\begin{proof}
Let $p>1.5$ be an interior maximum of $q(p)^3/p$. There $\eta(p)=2/3$. With $h=\tanh u$ in \eqref{nr:etadensity} we have
\[
 1-\eta(p)=\tfrac12\int_\R(1-\psi(p^2\e^{2u}))\operatorname{sech}^2 u\,\dd u.
\] The average of two translates of this kernel by $\pm s$ is at least $\operatorname{sech}^2s$ times the original by convexity of $v\mapsto v^{-2}$ at $1\pm\tanh u\tanh s$. Thus
\[
 \frac{\eta(p\e^s)+\eta(p\e^{-s})}2
                   \le\min(.8,1-\tfrac13\operatorname{sech}^2s).
\]
The conjugacy relation in \eqref{nr:conj} becomes
$\Theta(p)=(2\pi)^{-1}\int_\R \log\coth(|s|/2)\eta(p\e^s)\dd s$
by the paired integration by parts. The kernel before division by $2\pi$ has integral $\pi^2/2$, by expanding in powers of $\e^{-|s|}$. On $0<s<.6$ use $\operatorname{sech}^2s\ge1-s^2$, $\log\coth(s/2)\ge\log(2/s)$. Consequently
\[
 \Theta(p)\le\pi/5-\pi^{-1}\int_0^{.6}\log(2/s)(2/15-s^2/3)\dd s<.585.
\]
At the maximum $q(p)^3/p=3\sin\Theta<1.66$. At $p=1.5$ use $(1+p^2)^{3/4}/p<1.66$ and at infinity use the limit.
At an interior minimum of $q(p)^3/p$ we have $\eta=2/3$, $q^3/p=3\sin\Theta$ and $\int_{-1}^1\Psi\dd h=4/3$. Among densities in $[0,1]$ of this mass the integral against $(1-h^2)^{-1/2}$ is smallest for the indicator of $[-2/3,2/3]$, by monotonicity in $|h|$. Thus $q^3/p\ge3\sin(\tfrac12\arcsin(2/3))>1.07$. The end limits are infinity and $3/2$, so the bound holds everywhere.
Formula \eqref{nr:outer} follows from \eqref{nr:initsteady}.
Indeed the Poisson average of $\log x$ is $\log t$ by inversion of $x/t$. The measure on the right has mass one, so $Q(t)^3/t\ge1.07$ for every $t>0$.
\end{proof}
\begin{defn}[Continuation in the potential variable]\label{nr:continuation}
For $\re p>0$ use \eqref{nr:splitst} and \eqref{nr:stieltjesc} to define $m(p),V(p),c(p)$ by analytic continuation. Use evenness for $\re p<0$. For $\im t<0$ put
\begin{equation}\label{nr:cutproduct}
 Z(t)=Q(-t)Q(t),\qquad p=\ii t .
\end{equation}
In this and subsequent sections $Z$ denotes this product. The arclength parametrization of \eqref{nr:surface} will no longer be needed. For real $t>0$, $Z(t)$ denotes $\lim_{\epsilon\downarrow0} Z(t-\ii\epsilon)$ whenever it exists. Accordingly $c(\ii t)$ and $V(\ii t)$ on this ray are limits from $\re p>0$.
\end{defn}
\begin{lem}[The first zero on the cut]\label{nr:firstzero}
For $Z$ in \eqref{nr:cutproduct} and $\im t<0$, with prime denoting differentiation in $t$,
\begin{equation}\label{nr:Zode}
             Z'=1/Q(t)-Q(t)/Z,\qquad
             c(\ii t)=(1-Q'(t)Z)/Q(t).
\end{equation}
There is a first zero $a\in(0,\infty)$ of the boundary value on the positive real axis. More precisely, $Z$ extends continuously to $[0,a]$, with $Z(0)=1$, $Z(t)>0$ for $0<t<a$ and $Z(a)=0$. The measures $F,\mu$ are supported in $[a,\infty)$, the measure $\rho_c$ in \eqref{nr:stieltjesc} is supported in $[a^2,\infty)$, and $\psi(s)=0$ almost everywhere for $0<s<a^2$.
\end{lem}
\begin{proof}
For $p>0$ and $t=-\ii p$ we have $Z(t)=S(p)=1/m(p)$. Thus $Z'(t)=\ii S'(p)=2\ii B_s(p)/S(p)$ by \eqref{nr:realidentities}, which is the first identity of \eqref{nr:Zode}.
For the second use the equation for $Q'(t)$ at $-p$ and evenness. These are analytic identities in the lower half-plane, where the factors do not vanish by \eqref{nr:initsteady} and the sign of the imaginary part of $Q$. For $Z$ on the negative imaginary ray the value tends to one at the origin.

The coefficient $Q(t)$ is continuous up to zero in $\re t\ge0$ since $|Q(t)-1|\le\kappa|t|$. On a sufficiently small closed right half-disk solve
\[
        Z(t)=1+t\int_0^1\left(\frac1{Q(st)}
                                   -\frac{Q(st)}{Z(st)}\right)\dd s .
\]
This is a contraction in the supremum ball $|Z-1|\le1/2$ of continuous functions holomorphic in the interior, since the integrand and its derivative in $Z$ are bounded there. The solution agrees on the lower imaginary radius by uniqueness along the radius. It agrees in the adjoining quadrant by reflection of the zero difference there, or by solving from any nonzero point on that radius. For positive real $t$ it is real. Continue the equation until the first zero $a$. Such a zero occurs at a finite point since $Z'\le1/Q-Q<0$ as long as $0<Z\le1$ and $Q$ is increasing and unbounded. The inequality $Z\le1$ follows by comparison with the constant one.

On $0<t<a$ this gives real analytic continuation of $m,V,c$ in $p^2$ across the negative segment and $Z$ is positive. Stieltjes inversion gives zero measure there for all three transforms. Equivalently, on each closed subinterval of the segment integrate the imaginary part at distance $\epsilon$ and pass to the limit in the Poisson kernels, which are nonnegative up to sign. Finiteness of the values at zero excludes atoms there. The support statement also follows for $\mu$ in the variable $r$ in \eqref{nr:splitst}, hence for $F$ as $d>0$. The density $\psi$ vanishes for $s<a^2$ by positivity of $Z^2$ before the first zero. No quantitative lower bound for $a$ is needed for this continuation.
\end{proof}
\begin{lem}[Continuation beyond $a$]\label{nr:cutbounds}
Near $Z=0$ the inverse branch $t=t(Z)$ with $t(0)=a$ in Lemma~\ref{nr:firstzero} is analytic and satisfies $t=a-Z^2/(2Q(a))+O(Z^3)$. For every real $t>a$ the limit in Definition~\ref{nr:continuation} exists. Write $A(t)=\re Z(t)$, $B_1(t)=\im Z(t)$. Then $A\ge0$, $B_1>0$ and
\begin{equation}\label{nr:Zboundary}
 A'=1/Q-QA/|Z|^2,\qquad B_1'=QB_1/|Z|^2 .
\end{equation}
Moreover
\begin{equation}\label{nr:Zrough}
 \pi\psi(t^2)=2\arg Z(t),\qquad |Z|^2\le (8/3)tQ,\qquad QA/t\le40/39 .
\end{equation}
Here $\arg Z\in(0,\pi/2]$, and we use the continuous representative of $\psi$ on $s>a^2$.
\end{lem}
\begin{proof}
At the zero solve the inverse equation
\[
                  \frac{\dd t}{\dd Z}=\frac{Z}{Z/Q(t)-Q(t)}.
\]
The equation is regular at $Z=0$ and Taylor expansion gives the stated inverse. The square root approached from $\im t<0$ has positive imaginary part. Taking real and imaginary parts in \eqref{nr:Zode} gives \eqref{nr:Zboundary}.
Thus $B_1$ stays positive and the solution continues on each finite interval to the right of $a$. Continuation is the boundary value of the original analytic function by uniqueness on successive disks. Also $A\ge0$, either from $(A B_1)'=B_1/Q$ or the argument of $\mathcal F$. Since $\mathcal F(-t^2+\ii0)=Z^2$, its limiting argument is $2\arg Z$.

To obtain the first bounds on the cut, let $Y_0=|Z|^2$. Then
\[
 Y_0'=2Q+2A/Q-4QA^2/Y_0
                       \le 2Q+Y_0/(4Q^3)\le2Q+Y_0/(4t).
\]
Multiply by $t^{-1/4}$, integrate from $a$ and use monotonicity of $Q$. This gives $Y_0\le(8/3)tQ$. For $H_1=QA/t$ use the equation for $A'$ to get
\[
 tH_1'=1-\left(1-\frac{tQ'}Q+\frac{tQ}{Y_0}\right)H_1
             \le 1-\tfrac{39}{40}H_1 .
\]
Here $tQ'/Q\le2/5$ by \eqref{nr:eta08} and $tQ/Y_0\ge3/8$. Since $H_1(a)=0$, it follows that $H_1\le40/39$.
\end{proof}
\begin{lem}[Limits on the closed quadrant]\label{nr:closedarc}
For real $T_0\to+\infty$, with principal powers,
\begin{equation}\label{nr:Qscale}
 \frac{Q(T_0 z)}{T_0^{1/3}}\longrightarrow (3z/2)^{1/3}
\end{equation}
locally uniformly with all derivatives off the nonpositive real ray. Moreover $Z(T_0 z)/T_0^{2/3}$ tends to $(3z/2)^{2/3}\e^{\ii\pi/3}$ uniformly on $|z|=1$, $-\pi/2\le\arg z\le0$, and $pV(p)\to1/\sqrt3$ uniformly as $|p|\to\infty$ on the closed first quadrant with the limits in Definition~\ref{nr:continuation} on the positive imaginary axis.
\end{lem}
\begin{proof}
The outer formula gives $Q(t)/(3t/2)^{1/3}\to1$ along the positive real axis. Indeed in \eqref{nr:outer} apply dominated convergence after $x=tu$ using $C+|\log u|\mathbf1_{u<1}$ as a majorant for the logarithm when $t\ge1$. For $T_0\to\infty$ the rescaled functions
\[
                       Q(T_0 z)/T_0^{1/3}
\]
converge to $(3z/2)^{1/3}$ locally uniformly off the negative real ray and zero. By \eqref{nr:initsteady} they are locally bounded, since on any such compact set $|T_0 z/(b+T_0 z)|\le C T_0/(b+T_0)$. Every convergent subsequence has the same limit by its real values, so the normal family theorem gives convergence and also convergence of derivatives. The product for $Z(T_0 z)/T_0^{2/3}$ thus gives $(3z/2)^{2/3}\exp(\ii\pi/3)$ in the lower half-plane.

Up to $z=1$ from below, use \eqref{nr:Zode} with scaled variables $Q_1=Q(T_0 z)/T_0^{1/3}$, $Z_1=Z(T_0 z)/T_0^{2/3}$. Its form is unchanged. Along the arc $\exp(-\ii\theta)$, $0\le\theta\le\pi/4$, the limiting solution stays separated from zero. On a tube of radius half that separation the right hand sides are uniformly Lipschitz in $Z_1$ and converge uniformly. Integrate the difference from $\theta=\pi/4$ until a first possible exit. The integral inequality for that difference bounds it by a fixed constant times the initial error plus the uniform error in the right hand side. This tends to zero, excluding exit. This proves convergence on the closed arc. The formulas $c(\ii t)=(1-Q'(t)Z)/Q(t)$ and $V(\ii t)=c(\ii t)/Z$ therefore give the required limits up to the cut. In particular $pV(p)\to1/\sqrt3$ uniformly on the closed first quadrant, using the right limit on the imaginary axis. The other quadrants follow from evenness and conjugation. 
\end{proof}
\section{Bounds on the cut and in the strip}\label{nr:lip}
\begin{cor}[Real arguments and boundary values]\label{nr:cutdata}
Let $a>0$ be the first zero of Lemma~\ref{nr:firstzero}. For $t>0$ set $\sigma(t)=tQ'(t)/Q(t)$. Write $\ii t+0$ for the limit from $\re p>0$, so that $Z(t)=S(\ii t+0)$ by \eqref{nr:cutproduct}. The coefficients satisfy
\begin{gather}
 \kappa=Q'(0)=1-c_0,\qquad .356<\kappa\le1/2,\qquad a>0,\notag\\
 S(p)^2\le 1+2\kappa p^2\quad(p\in\R),\qquad q(p)^3\le1.66p\quad(p\ge3/2),\label{nr:realbd}\\
 \sigma(t)\le 2/5,\quad Q(t)\le\sqrt{1+2\kappa t},\quad
 Q(t)^3/t\ge 1.07\quad(t>0).\notag
\end{gather}
For $w,t>0$ and $\psi$ from Lemma~\ref{nr:logrepresentation},
\begin{align}
 \log S(\sqrt w)^2&=\int_{a^2}^\infty \frac{w}{s+w}\psi(s)\frac{\dd s}{s},&
 \log Q(t)&=\frac12\int_{0}^{1/a}\frac{t}{1+ut}\psi(u^{-2})\dd u .\label{nr:logs}
\end{align}
For $0<t<a$ and $t>a$ one has
\begin{equation}\label{nr:Zeq}
 Z'=1/Q-Q/Z,\qquad c(\ii t+0)=(1-Q'Z)/Q,\quad V(\ii t+0)=c(\ii t+0)/Z.
\end{equation}
\end{cor}
\begin{proof}
For \eqref{nr:realbd} combine \eqref{nr:mom}, \eqref{nr:Fsq}, \eqref{nr:qratiobounds} and \eqref{nr:eta08}. The two logarithms follow from \eqref{nr:logF} and \eqref{nr:logQ} using $u=1/r$ in the latter and $\psi=0$ below $a^2$. Since $0\le\psi\le1$ and $\int_0^{1/a}\psi(u^{-2})\dd u=2\kappa$, the decreasing kernel in the second integral gives the upper bound $\tfrac12\log(1+2\kappa t)$ by filling $[0,2\kappa]$ first. This proves the remaining bound on $Q$. The identities \eqref{nr:Zeq} follow from \eqref{nr:Zode} and $V=cm$.
\end{proof}
\begin{lem}[Bernstein coefficients]\label{nr:berncoeff}
Let $n\ge0$ be an integer, $P_1\in\R[x]$ of degree at most $n$ and $b_0<b_1$ real. For $v=(x-b_0)/(b_1-b_0)$ write $P_1(x)=\sum_{j=0}^n[P_1]_j\binom nj v^j(1-v)^{n-j}$. Then the Bernstein coefficients are
\begin{equation}\label{nr:bernstein}
 [P_1]_j=\sum_{i=0}^j\frac{\binom ji}{\binom ni}
       [v^i]P_1(b_0+(b_1-b_0)v),\qquad 0\le j\le n ,
\end{equation}
where $[v^i]$ takes a power coefficient. In particular $\min_j[P_1]_j\le P_1(x)\le\max_j[P_1]_j$ there.
\end{lem}
\begin{proof}
The binomial theorem gives
\[
 \sum_{j=i}^n\frac{\binom ji}{\binom ni}\binom nj v^j(1-v)^{n-j}=v^i .
\]
Thus \eqref{nr:bernstein} recovers $P_1(x)$ as a weighted sum with nonnegative weights adding to one.
\end{proof}

\begin{lem}[Lower bound for the first zero]\label{nr:rad}
\resultnav{Lemma \thethm. Radius of continuation}
For the first zero $a$ in Lemma~\ref{nr:firstzero} and $\kappa$ in \eqref{nr:kappa},
\begin{equation}\label{nr:lbarrier}
 a\ge l,\qquad l=1.37-.88\kappa .
\end{equation}
In particular $a\ge.97$ if $\kappa\le.43$ and $a\ge.93$ throughout.
\end{lem}
\begin{proof}
For $0\le u<1$ let $s=\sqrt{1-u}$ and $t=1-s$. Introduce the polynomial $P$ in $t$ and the following real functions of $u$ to compare with $Z(lu)^2$,
\[
\begin{aligned}
 P&=1+2t-(.05+\kappa)t^2+.25t^3,\qquad F=s^2P,\\
 M&=P-\tfrac{s}{2}P_t,\qquad A=1+2l\kappa u .
\end{aligned}
\]
Thus $F(0)=1$, $F'(u)=-M$. We verify $P>0$, $M\ge0$ and
\[
                2ls\sqrt P+M\sqrt A\ge 2lA .
\]
Since $Q(lu)\le\sqrt A$, these imply
\[
 F'(u)\le 2l(\sqrt F/\sqrt A-\sqrt A)
       \le 2l(\sqrt F/Q(lu)-Q(lu)).
\]
By \eqref{nr:Zeq} the last expression is the right side of the equation for $Z(lu)^2$ at the comparison value $F$. Scalar comparison until the first zero gives \eqref{nr:lbarrier}, since $F>0$ for $0\le u<1$.

For the verification use the rational lower bound $\sqrt v\ge n(v)/d(v)$ for $v>0$, with $n(v)=4v(1+v)$ and $d(v)=1+6v+v^2$. Indeed $\sqrt v\,d(v)-n(v)=\sqrt v(\sqrt v-1)^4$.
Apply \eqref{nr:bernstein} in each variable on the unit square in $t$ and $(\kappa-.35)/.15$. The minimum coefficients for $P,M/t$ are $1,27/10$, respectively. For
\[
 \frac{2ls\,n(P)d(A)+M n(A)d(P)-2lA\,d(P)d(A)}{t}
\]
the degrees are $(12,9)$ and the least coefficient, at $(8,2)$, exceeds $.60$. Both divisions by $t$ are exact. Positivity of the Bernstein basis in the interior, with continuity at the endpoints, proves the required inequalities.
\end{proof}
\begin{defn}[Variables for $t>a$]\label{nr:cutvars}
On $(a,\infty)$ use the real functions $A,B_1$ of Lemma~\ref{nr:cutbounds} and $\sigma$ of Corollary~\ref{nr:cutdata}. With $Q=Q(t)$ and $Z=Z(t)=A(t)+\ii B_1(t)$ define
\begin{equation}\label{nr:cutvarsdef}
\begin{gathered}
 z=a/t,\quad P=Q^3/t,\quad Y=|Z|^2/(tQ),\quad H_1=Q A/t,\\
 R=A/B_1,\qquad X_1=H_1/Y,\qquad \dot{\ }=t\partial_t .
\end{gathered}
\end{equation}
\end{defn}
\begin{lem}[Equations on the cut]\label{nr:cutode}
For $t>a$,
\begin{align}
 \dot H_1&=1-(1-\sigma+1/Y)H_1,\qquad
 \dot Y=2-(1+\sigma)Y+\frac{2H_1}{P}(1-2H_1/Y),\label{nr:lipode}\\
 \dot R/R&=1/H_1-2/Y,\qquad
 \frac{R^2}{1+R^2}=\frac{H_1^2}{P Y},\notag\\
 Y\dot X_1&=1-3X_1+2\sigma H_1+2(2X_1-1)H_1^2/(P Y).\label{nr:Xbarrier}
\end{align}
The limits of $H_1,Y,R$ at $a$ are zero and $R\to1/\sqrt3$ as $t\to\infty$. Moreover $\psi(t^2)\ge1/2$ for $t>a$ and
\begin{equation}\label{nr:Pmin}
 q(p)^3/p>1.21\quad(p>0),\qquad P(t)\ge1.21\quad(t>a).
\end{equation}
\end{lem}
\begin{proof}
Since $(A B_1)'=B_1/Q>0$ and $A B_1$ vanishes at $a$, we have $A>0$ for $t>a$. Differentiate \eqref{nr:cutvarsdef} using \eqref{nr:Zboundary} to get \eqref{nr:lipode}. Taking $\dot H_1-X_1\dot Y$ gives \eqref{nr:Xbarrier}. The limits follow from Lemmas~\ref{nr:cutbounds} and~\ref{nr:closedarc}, using $(A B_1)'=B_1/Q$ at $a$. At any interior maximum of $R$ we have $Y=2H_1$. Thus by \eqref{nr:Zrough} and \eqref{nr:qratiobounds}
\[
 R^2/(1+R^2)=H_1/(2P)\le (40/39)/(2\cdot1.07)<1/2 .
\]
Both endpoint limits of $R$ are less than one, so $R<1$ throughout. Use $\psi(t^2)=2\arg Z(t)/\pi$ from \eqref{nr:Zrough} and $\Psi$ from Lemma~\ref{nr:realangle}.
Hence $\psi(t^2)\ge1/2$ for $t>a$. At any interior minimum of $q^3/p$ on the positive real axis, use again $\int_{-1}^1\Psi\dd h=4/3$. The condition $p^2(1+h)/(1-h)>a^2$ is $h>h_0=(a^2-p^2)/(a^2+p^2)$. Since $0\le\Psi\le1$ and $\Psi=0$ below $h_0$, its mass forces $h_0\le-1/3$. Thus $\Psi\ge1/2$ on $[5/9,1)$ almost everywhere. Subtracting half the indicator of that interval leaves mass $10/9$ with density at most one. Its integral against $(1-h^2)^{-1/2}$ is smallest on filling $[-5/9,5/9]$. Thus
\[
 4\Theta\ge \tfrac32\arcsin(5/9)+\pi/4,\qquad q^3/p>1.21.
\]
The end limits give the same strict bound, so \eqref{nr:outer} proves the assertion.
\end{proof}
\begin{lem}[Bounds on $Y,H_1$ and the density]\label{nr:cutquant}
\resultnav{Lemma \thethm. Bounds on the cut}
For $t>a$ we have $0<X_1\le .67$, $H_1\le1-z$ and
\begin{equation}\label{nr:tight}
 1-z^2\le Y\le 2(1-z)(1+.30z),\qquad H_1\le 10/11,\qquad
 \psi(t^2)\ge .575 .
\end{equation}
Also $a\le2/(1+\sqrt{.575})<1.15$.
\end{lem}
\begin{proof}
Differentiating \eqref{nr:logs} and using Lemma~\ref{nr:cutode} gives
\[
 \sigma(t)=\frac12\int_0^{1/a}\frac{t\,\psi(u^{-2})}{(1+ut)^2}\dd u
 \ge \frac1{4(1+z)} .
\] Completing the square in the last term of $\dot Y$ gives
\[
 \dot Y\le 2-(1+\sigma-1/(4P))Y
       \le 2-\big(1.043-.25z/(1+z)\big)Y .
\]
The upper comparison in \eqref{nr:tight} follows since
\[
 .30z^2+\big(.043-.25z/(1+z)\big)(1-z)(1+.30z)\ge0 .
\]
After multiplication by $1+z$ the coefficients in increasing order are $.043,-.2371,.432,.3621$. Equivalently, the constant and linear terms together with $.431z^2$ have negative discriminant and the remaining coefficients are positive. Now $Y\le2$ gives $\dot H_1\le1-1.10H_1$. Repeating the maximum argument for $R$ yields
\[
 \frac{H_1^2}{P Y}\le\frac{10/11}{2(1.21)}<.376,\qquad
 \frac{2}{\pi}\arctan R<.425 .
\]
Hence $\psi(t^2)=1-(2/\pi)\arctan R\ge.575$. The quotient $X_1$ tends to $1/3$ at $a$ by \eqref{nr:Zeq} or $(A B_1)'=B_1/Q$. At $X_1=.67$ equation \eqref{nr:Xbarrier} and the bounds just obtained give
\[
 Y\dot X_1\le1-2.01+.8(10/11)+.68(.376)<0 .
\]
This proves $X_1\le.67$.
Also $H_1\le1-z$ since $1-\sigma+1/Y\ge1$. Consequently
\[
 \dot Y\ge 2-1.4Y-.563(1-z),\qquad
 2-1.4(1-z^2)-.563(1-z)-2z^2\ge0.
\]
This proves \eqref{nr:tight}. All comparisons at the initial zero can be made from $t>a$ by integrating the scalar differential inequalities and then taking the limit.

From \eqref{nr:logs}, $\int_0^{1/a}\psi(u^{-2})\dd u=2\kappa$ and $\int_0^{1/a}u\psi(u^{-2})\dd u=\kappa$, the latter by differentiating the first logarithm at zero. Put $L=1/a$. A density between $.575$ and one on $[0,L]$ has mean at most $L/(1+\sqrt{.575})$. Indeed integrate $u-L/(1+\sqrt{.575})$ against the smallest density on its negative part and the largest on its positive part. Hence $a\le2/(1+\sqrt{.575})<1.15$.
\end{proof}
\begin{lem}[Argument of $c$ at the cut]\label{nr:cutphase}
For $t>a$, with $P$ from \eqref{nr:cutvarsdef} and the principal argument, one has
\begin{equation}\label{nr:Pcap}
 P(t)\le1.66\exp(.435/t).
\end{equation}
\begin{equation}\label{nr:liparg}
              0\le-\arg c(\ii t+0)\le\pi/4 .
\end{equation}
\end{lem}
\begin{proof}
First apply \eqref{nr:outer}.
For $0<x<1.5$ use $q(x)^3\le(1+x^2)^{3/4}$. Put $F_0(x)=\log((1+x^2)^{3/4}/(1.66x))$. Its minimum is at $\sqrt2$, and $F_0(1)>0>F_0(1.06),F_0(1.5)$. Thus it changes sign once from positive to negative on this interval. Direct integration gives
\[
 \frac2\pi\int_0^{1.5} F_0(x)\dd x<.435,\qquad
 \frac4\pi\int_0^{1.5} x^2 F_0(x)\dd x>.04 .
\]
For the former use the primitive $x\log(1+x^2)-2x+2\arctan x$ of $\log(1+x^2)$, and for the latter integrate by parts. Since $(t^2+x^2)^{-1}$ is decreasing, the second comparison implies $\int_0^{1.5} x^2F_0(x)/(t^2+x^2)\dd x\ge0$ by subtracting the weight at the sign change. Consequently the integral of $t^2 F_0(x)/(t^2+x^2)$ is at most that of $F_0(x)$, despite the negative part. Beyond $1.5$ use \eqref{nr:realbd}. This proves \eqref{nr:Pcap}. Using $a\ge.93$ and \eqref{nr:tight} we obtain
\[
 Q'^2 |Z|^2=\sigma^2 P Y
 \le .16(1.66)2\e^{.58z}(1-z)(1+.30z)\le .5312 .
\]
The last product of three factors decreases from one. With $d_1=Q'A=\sigma H_1\le4/11$,
\[
 (Q' B_1)^2\le .5312-d_1^2<(1-d_1)^2
\]
since $1-2d_1+2d_1^2\ge65/121$. By \eqref{nr:Zeq}, \eqref{nr:liparg} follows from $Q'>0$ and $1-Q'A>0$.
\end{proof}
\begin{defn}[Coefficients in the strip]\label{nr:stripcoeff}
Let $a$ be the first zero of Lemma~\ref{nr:firstzero}. For $w=u+\ii v_0$, $u,v_0\in\R$, $|v_0|<\pi/2$, take $p=a\sinh w$. Use the continuations in Definition~\ref{nr:continuation} and their common values on $p\in\ii(-a,a)$ given by Lemma~\ref{nr:firstzero}. Define the complex functions $M,T$ on this strip by
\begin{equation}\label{nr:stripcoeffdef}
 M(w)=a\cosh w\,m(a\sinh w),\qquad T(w)=a\cosh w\,V(a\sinh w).
\end{equation}
\end{defn}
\begin{prop}[Uniform bounds for $T$ and $M$]\label{nr:stripbounds}
\resultnav{Proposition \thethm. Uniform bounds in the strip}
The function $T$ is bounded and continuous on the closed strip, holomorphic in the interior. At $w=u+\ii\pi/2$ with $u>0$, put $t=a\cosh u$ and evaluate the functions of \eqref{nr:cutvarsdef} at $t$. Then
\begin{equation}\label{nr:Tlip}
 (\re T)^2=\frac{1-z^2}{P Y(1+R^2)},\qquad \re T>0,\quad z=a/t.
\end{equation}
In the entire closed strip $.42\le\re T\le.83$. In particular
\begin{equation}\label{nr:realT}
                 .42\le T(u)\le .83\qquad (u\in\R).
\end{equation}
For real $u$ one has $M(u)\ge a$ and, for every $.91\le l\le a$,
\begin{equation}\label{nr:realM}
 M(u)\ge\max(l,b_l\e^{|u|/3}),\qquad b_l=(l/(2\cdot1.66^2))^{1/3}.
\end{equation}
\end{prop}
\begin{proof}
For $u>0$, $p=a\sinh w\to\ii t+0$ as $v_0\uparrow\pi/2$. Thus $T(u+\ii\pi/2)=\ii\sqrt{t^2-a^2}(1/Z-Q')/Q$ by \eqref{nr:Zeq}. Taking the real part gives \eqref{nr:Tlip}. Replacing $u$ by $-u$ conjugates this value by evenness and reflection. In \eqref{nr:lipode}, $0\le H_1/Y\le.67$ by Lemma~\ref{nr:cutquant}. Thus
\[
 \dot Y\ge 2-1.78Y,\qquad
 Y\ge (1-z^2)(1+.10(1-z)) .
\]
For the latter substitute the proposed lower bound in the differential inequality and use $.20+.10z(1+z)\le.22(1+z)$. Also $P\ge1.21(1+.25 z)$. Indeed in \eqref{nr:outer} use $q(x)^3/x\ge\max(1.21,1/x)$ and, on $[0,b]$, $b=1/1.21$, use $1/(1+x^2/t^2)\ge1-x^2/t^2$ to get
\[
 \log(P/1.21)\ge\frac{2b}{\pi t}\left(1-\frac{b^2}{9t^2}\right)>.25 z .
\]
Here $.93\le a\le1.15$ by Lemmas~\ref{nr:rad} and~\ref{nr:cutquant}. We also have $X_1\ge1/3$. For $0<X_1\le1/3$ the right side of \eqref{nr:Xbarrier} is positive, since $\sigma\ge.575/(2(1+z))$ by \eqref{nr:logs}, \eqref{nr:tight}, and $(1-2X_1)X_1/P\le1/(8P)$. Since $X_1\to1/3$ at $a$, this gives the assertion. Consequently, writing $P_1=1.21(1+.25z)$,
\[
 (\re T)^2=\frac{1-z^2}{P}\left(\frac1Y-\frac{X_1^2}P\right)
 \le\frac1{P_1}\left(\frac1{1+.10(1-z)}-\frac{1-z^2}{9P_1}\right)<.83^2.
\]
The right majorant decreases in $P_1\ge1.21$ before substituting $P_1$. For the last inequality multiply by $P_1^2(1+.10(1-z))$ and use the Bernstein coefficients of degree three in \eqref{nr:bernstein} on $[0,1]$. Conversely,
\[
 (\re T)^2\ge
 \frac{.624(1+z)}{3.32(1+.30z)}\e^{-.479z}>.42^2
\]
by \eqref{nr:tight}, \eqref{nr:Pcap} and $a\ge.91$. The logarithm of the right side is concave, so it suffices to check the endpoints. The square-root singularity in $1/Z$ at $a$ is cancelled by $\cosh w$. The function $T$ extends continuously to both boundaries of $|\im w|<\pi/2$ and is bounded. At the ends, Lemma~\ref{nr:closedarc} gives the uniform limit $pV(p)\to1/\sqrt3$ throughout the closed first quadrant, with the other ends obtained by symmetry. The maximum principle on expanding rectangles proves the bounds for $\re T$ throughout the strip.

On the real line $M(u)\ge a$, since \eqref{nr:logs} gives $S(p)^2\le1+p^2/a^2$. To see \eqref{nr:realM} for $a|\sinh u|\ge1.5$ use \eqref{nr:realbd} directly in $a\cosh u/S(a\sinh u)$. Otherwise $|u|\le\operatorname{arsinh}(1.5/.91)<1.28$ and $b_l\e^{1.28/3}<l$ already at $l=.91$, with $b_l/l$ decreasing.
\end{proof}
\begin{lem}[Logarithmic derivative on the positive ray]\label{nr:lden}
For real $r>0$ write $\dot{\ }=r\partial_r$ and $\ell(r)=-r c'(r)/c(r)$ with $c$ from \eqref{nr:coeff}. Define $d_c:(a^2,\infty)\to\R$ by the principal argument
\begin{equation}\label{nr:argdensity}
 d_c(b)=-\arg c(\ii\sqrt b+0)/\pi,\qquad b>a^2 .
\end{equation}
Then
\begin{equation}\label{nr:ellder}
 \ell(r)=2\int_{a^2}^\infty\frac{r^2}{(b+r^2)^2}d_c(b)\dd b,\qquad
 0\le\ell\le\tfrac12,\qquad |\dot\ell|\le2\ell .
\end{equation}
\end{lem}
\begin{proof}
As a function of $w=r^2$ the logarithm of $1/c$ has bounded imaginary part in the upper half-plane by \eqref{nr:stieltjesc}. Its boundary imaginary part vanishes on $(-a^2,\infty)$ and equals $\pi d_c(b)$ at $w=-b$ for $b>a^2$. By \eqref{nr:liparg}, $0\le d_c\le1/4$. The Poisson formula and differentiation on the positive axis as in Lemma~\ref{nr:logrepresentation} give the integral in \eqref{nr:ellder}.
Indeed the kernel without the factor two integrates to at most one, and its logarithmic derivative in $r$ has modulus at most two. This also proves the differentiated bound by domination.
\end{proof}
\section{The four estimates from the numerical supplement}\label{nr:inputs}
We collect the estimates before using them. The only analytical inputs to the verification in \cite{NRsupp} are the stationary hypotheses and their consequences in \S\ref{nr:data} and \S\S\ref{nr:derive}--\ref{nr:lip}, together with the elementary identities below. In particular there is no need to find an eigenfunction or to solve a problem with a radiation condition. All terminating decimals in bounds stand for rational numbers.
\begin{lem}[Two Fourier transforms]\label{nr:fourier}
For $\xi\in\R$ and $0<\alpha<1$, with principal value at $t=0$ obtained by omitting $|t|\le\epsilon$ and taking $\epsilon\downarrow0$,
\begin{equation}\label{nr:hyperbolic}
 \begin{aligned}
 \operatorname{pv}\int_\R\frac{\e^{-\ii\xi t}}{\pi\sinh t}\dd t
       &=-\ii\tanh(\pi\xi/2),\\
 \int_\R\e^{-\ii\xi t}\frac{\sinh(\alpha t)}{\sinh t}\dd t
       &=\frac{\pi\sin(\pi\alpha)}{\cosh(\pi\xi)+\cos(\pi\alpha)}.
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
For $R>0$ integrate $\e^{-\ii\xi z}/\sinh z$ counterclockwise along the rectangle with vertical sides $\pm R$ and horizontal sides at heights $0,\pi$. Indent both horizontal sides into the rectangle at their poles. The vertical integrals tend to zero. If $I$ denotes the lower principal value before division by $\pi$, the upper principal value is $\e^{\pi\xi}I$ with this orientation. The clockwise semicircles contribute $-\ii\pi(1-\e^{\pi\xi})$ in the limit. The sum is zero, giving the first formula. Pairing at zero gives analytic dependence for $|\im\xi|<1$. Subtract the values at $\xi+\ii\alpha$ and $\xi-\ii\alpha$ and multiply by $\pi/2$ for the second formula.
\end{proof}
\begin{defn}[Coefficients and kernels in $x=\log(3r/2)$]\label{nr:loginputs}
For $r=|p|>0$ use the logarithmic coordinate $x=\log(3r/2)\in\R$. For the first two estimates write $M,T,\eta,b$ for the following real functions of $x$ and $X$ for the horizontal coordinate at potential $r$,
\begin{equation}\label{nr:logcoeff}
\begin{gathered}
 r=\tfrac23\e^x,\quad M(x)=r m(r),\quad T(x)=r V(r),\\
 \eta(x)=\partial_x\log S(r),\quad b(x)=3-\eta(x),\\
 X(r)=\re\mathscr Z(r)=\int_0^r m(s)\re Q(\ii s)\dd s .
\end{gathered}
\end{equation}
Thus $M,T$ differ from the functions in \eqref{nr:stripcoeffdef}, which use $r=a\sinh u$ and the factor $\sqrt{a^2+r^2}$. A prime on a function of $x$ means $\partial_x$. Set $a_0=3.24$. For $x,y\in\R$ define two real kernels by
\begin{equation}\label{nr:logkernels}
 Q_0(x,y)=\frac{S(r)/S(s)-1}{\pi\sinh(x-y)},\qquad
 K_0(x,y)=(\partial_x+2-\eta(x))Q_0(x,y),\qquad s=\tfrac23\e^y .
\end{equation}
Here $\partial_x$ fixes $y$. The diagonal values by continuity are $Q_0(x,x)=\eta(x)/\pi$ and $K_0(x,x)=(\eta'(x)+4\eta(x)-\eta(x)^2)/(2\pi)$. For a continuous kernel $L:\R^2\to\R$ put
\begin{equation}\label{nr:knorm}
 \mathcal P(L)=\int_\R\sup_x|L(x,x-t)|\dd t .
\end{equation}
\end{defn}
\begin{prop}[Estimates for \eqref{nr:logcoeff} and \eqref{nr:logkernels}]\label{nr:logbounds}
\resultnav{Proposition \thethm. Scalar and integral kernel estimates}
Under Definition~\ref{nr:stationary} the scalar bounds are
\begin{gather}
 2T+T'>a_0 T^2,\qquad
 \frac2\pi\int_\R\frac{(T-2m X/3)^2}{2T+T'-a_0 T^2}\dd x<1,
           \qquad |b''|\le.41 . \label{nr:logdata}
\end{gather}
With $m,X$ evaluated at $r=\tfrac23\e^x$ in \eqref{nr:logdata} and $b$ evaluated at $x$ in the next display, the kernel bounds are
\begin{equation}\label{nr:logcaps}
 \mathcal P(K_0)\le2.70,\quad
 \mathcal P((b-2a_0/\pi)K_0)\le1.27,\quad
 \mathcal P(\partial_x^2 K_0)\le.89 .
\end{equation}
\end{prop}
\begin{proof}
The proof of \eqref{nr:logdata} is in \cite[\S S1]{NRsupp}, and that of \eqref{nr:logcaps} in \cite[\S S2]{NRsupp}. The comparison uses $0\le\eta\le.8$ from \eqref{nr:eta08}.
\end{proof}
\begin{defn}[Coefficients in $x=\log r$]\label{nr:exinputs}
For the remaining two estimates let $r=|p|>0$ and use $x=\log r\in\R$. Set $T(x)=rV(r)$ and use a dot for $\partial_x=r\partial_r$. Define the constants $L,R_*,s_*$ and the real functions $s,\eta,\ell$ of $x$ by
\begin{equation}\label{nr:excoeff}
 L=7.8,\quad R_*=\e^L,\quad s=S/r^{2/3},\quad s_*=(3/2)^{2/3},\quad
 \eta=\dot S/S,\qquad \ell=-\dot c/c .
\end{equation}
\end{defn}
\begin{prop}[Exterior estimates]\label{nr:extbounds}
\resultnav{Proposition \thethm. Exterior estimates}
Under Definition~\ref{nr:stationary}, for $r\ge R_*$ in \eqref{nr:excoeff},
\begin{align}
 |s/s_*-1|&\le .40/r+10^{-12}r^{-2/3},\qquad
 |\eta-2/3|\le .48/r+4\cdot10^{-12}r^{-2/3},\label{nr:tailcoeffactual}\\
 .5768&\le T\le.5779,\qquad .332\le\ell\le.3345 .\notag
\end{align}
\end{prop}
\begin{proof}
These are the bounds proved in \cite[\S S3]{NRsupp} by the weighted comparison on the exterior.
\end{proof}
\begin{defn}[A quadratic form on $L^2(\R)^2\times\R^3$]\label{nr:forminputs}
\resultnav{Definition \thethm. The quadratic form}
Fix $k\in\R$. Use $r=\e^x>0$ and the constants and functions of \eqref{nr:excoeff}. Define $h,h_c,A,B$ for $r>0$, positive constants $\beta,C_*,a_1,a_2$ and kernels $D_i:\R\to\R$ by
\begin{equation}\label{nr:formcoeff}
\begin{gathered}
 h(r)=1+\frac{1.05^2}{(r+.35)^2},\qquad h_c=h/c,\qquad
 A=\frac{c(\ell h-\dot h)r^{1/3}}{T^2},\qquad B=\frac{\ell h}{T},\\
 \beta=1/\sqrt3,\qquad C_*=\beta/s_*,\qquad
 a_1=C_*/1.07,\quad a_2=C_*/2.22,\\
 D_1(t)=\frac{\beta}{2\pi\cosh(t/2)},\qquad D_2(t)=\e^{-t/3}D_1(t).
\end{gathered}
\end{equation}
Take five independent inputs $q_1,q_2\in L^2(\R;\R)$ and $\lambda,t_1,t_2\in\R$. Here $q_i$ are unrelated to the steady speed $q$. Define the positive weights $n_i$ for $i=1,2$ and the real functions $g,u$ of $x$ by
\begin{equation}\label{nr:normfactors}
 g=n_1 q_1,\qquad u=n_2 q_2,\qquad
 n_i(x)=
 \begin{cases}
  1/\sqrt A&x\le L,\\
  \e^{x/3}/\sqrt{\sigma_i}&x>L,
 \end{cases}
 \quad(\sigma_1,\sigma_2)=(.017,.005).
\end{equation}
We use $g,u$ locally in $L^2$, without imposing global square integrability on them. Let $w(r)=h(r)S(r)-s_*r^{2/3}$. For $x,y\in\R$ and $r=\e^x$, use $s=\e^y$ solely as a second argument in the symmetric kernels
\begin{equation}\label{nr:normalized}
 K_i(x,y)=\frac{(rs)^{1/6} n_i(x)n_i(y)}{\pi}
   \left(\frac{w(r)-w(s)}{r-s}+(-1)^i\frac{w(r)+w(s)}{r+s}\right),
   \quad i=1,2 .
\end{equation}
The first quotient at $r=s$ is $w'(r)=\dot w(r)/r$. Write $K_i$ also for the integral operator with this kernel in $\dd y$.
For $x\le L$ define real functions $P,H,l,j$ of $x$ and kernels $\check D_i(x,y)$, $y\in\R$, by
\begin{equation}\label{nr:primitives}
\begin{aligned}
 P(x)&=\lambda+k\int_{-\infty}^x \e^{y/6}g(y)\dd y,\qquad
 H(x)=k\int_{-\infty}^x \e^{y/6}u(y)\dd y ,\\
 \check D_i(x,y)&=D_i(x-y)
   -\mathbf1_{y>L}(\beta/\pi)\exp(\rho_i(x-y)),
                       \quad \rho_1=1/2,\quad \rho_2=1/6,\\
 l(x)&=\int_\R \check D_1(x,y)g(y)\dd y+t_1\exp(\rho_1(x-L)),\\
 j(x)&=\int_\R \check D_2(x,y)u(y)\dd y+t_2\exp(\rho_2(x-L)).
\end{aligned}
\end{equation}
Let $a_{\mathcal Q}=1/c(R_*)-.042\exp(-L/3)$ and use the real $L^2(\R)$ inner product. Define $\mathcal Q_k(q_1,q_2,\lambda,t_1,t_2)$ by
\begin{align}
 \mathcal Q_k={}&
 \|q_1\|_2^2+\|q_2\|_2^2+\sum_{i=1}^2\langle q_i,K_i q_i\rangle
                +a_{\mathcal Q}(P(L)^2+H(L)^2)\notag\\
 &+\int_{-\infty}^L \bigg[
           l^2/a_1+j^2/a_2+2s_*(u j-g l)\notag\\
 &\quad +2\e^{x/6}\big\{
       B(Hg-Pu)-k h_c(Pg+Hu)-H l-P j\big\}
                              \bigg]\dd x .\label{nr:fluxfinal}
\end{align}
\end{defn}
\begin{lem}[Continuity of the form]\label{nr:domain}
Under Definition~\ref{nr:stationary}, $A>0$ on $r>0$ and \eqref{nr:fluxfinal} is a continuous quadratic form on $L^2(\R)^2\times\R^3$ for each real $k$. In the coefficient of $k^2$ the kernel in $g,g$ before multiplication by $n_1(x)n_1(y)$ is
\begin{equation}\label{nr:cancelconstant}
       \e^{(x+y)/6}\big(a_{\mathcal Q}-h_c(\e^{\max(x,y)})\big),\qquad x,y\le L ,
\end{equation}
with $h_c$ evaluated in the variable $r$.
\end{lem}
\begin{proof}
The coefficient $c$ decreases on the positive ray by \eqref{nr:stieltjesc}, hence $\ell\ge0$. Since $\dot h<0$, $A>0$. At zero, $h(0)=10$ and the even smooth coefficient $c$ gives $\ell=O(r^2)$, $T\sim c_0r$ and
\[
 A(r)\sim\frac{-h'(0)}{c_0}r^{-2/3},\qquad B=O(r).
\]
It follows that $n_i(x)\le C\e^{x/3}$ on the whole line. Both $w$ and $\dot w$ are bounded by smoothness of $hS$ at zero and \eqref{nr:tailcoeffactual} at infinity. For the latter use
\[
 \dot w=r^{2/3}\big(s_0\dot h+h s_0(\eta-2/3)+\tfrac23(hs_0-s_*)\big),
 \qquad s_0=S/r^{2/3}.
\]
Using the mean value theorem in $\log r$ and $(r\pm s)/(2\sqrt{rs})$ gives
\[
 |K_i(x,y)|\le C\left(\frac{1}{\cosh((x-y)/2)}
              +\frac{|x-y|}{|\sinh((x-y)/2)|}\right).
\]
The majorant is integrable in $x-y$. Young's inequality applied to $|q_i|$ proves absolute convergence of the two double integrals.
On $(-\infty,L]$, $n_i,B,h_c$ are bounded and $\e^{x/6}$ is square integrable, so $P,H$ are bounded. The part of $l,j$ with $y\le L$ is bounded in $L^2$ by convolution. For $x\le L<y$ the subtracted kernels in \eqref{nr:primitives} satisfy
\[
 \check D_i(x,y)=-\frac{\beta}{\pi}\frac{\exp((1+\rho_i)(x-y))}{1+\exp(x-y)},
\]
so that
\[
 |\check D_i(x,y)n_i(y)|\le C_L\e^{(1+\rho_i)(x-L)}\e^{-(2/3+\rho_i)(y-L)}.
\]
Their squares are integrable on the product region. The scalar corrections belong to $L^2(-\infty,L]$. Cauchy--Schwarz bounds the remaining terms.
These estimates concern the normalized kernels. In general $n_iq_i$ need not belong to $L^2(\R)$. Finally, expanding $a_{\mathcal Q}P(L)^2$ and the product $-2k\e^{x/6} h_c Pg$ in \eqref{nr:fluxfinal} and adding the two regions $x<y$, $y<x$ gives \eqref{nr:cancelconstant}.
\end{proof}
\begin{thm}[Positivity on the full product space]\label{nr:positivity}
\resultnav{Theorem \thethm. Positivity on the full product space}
For every stationary profile of Definition~\ref{nr:stationary} and all five independent entries of Definition~\ref{nr:forminputs},
\begin{equation}\label{nr:auxbound}
 \mathcal Q_k\ge .003434
   \big(\|q_1\|_2^2+\|q_2\|_2^2+\lambda^2+t_1^2+t_2^2\big),
       \qquad 0\le k\le\tfrac12 .
\end{equation}
\end{thm}
\begin{proof}
The verification in \cite[\S\S S4--S7]{NRsupp} uses \eqref{nr:tailcoeffactual} and the definitions above. After controlling the tails and the orthogonal complement it reduces the estimate to an affine family of real symmetric matrices of order $3811$,
\[
                    B_0+u B_1+v B_2,\qquad (u,v)=(k,k^2).
\]
The polygon in \cite[\S S7]{NRsupp} contains this arc of the parabola. A lower bound at its $24$ vertices holds at every convex combination by linearity. Subtracting the explicit errors there gives \eqref{nr:auxbound} by homogeneity.
\end{proof}
\section{Asymptotic coefficients and the conserved current}\label{nr:ends}
The estimates below are for fixed $k>0$. We use the bound in \eqref{nr:out} at both ends before imposing the limit at the left end.

\begin{defn}[Operators in travel time]\label{nr:yoperators}
Let $p(y)$ be the inverse of $y(p)$ in \eqref{nr:coeff}. We identify a function $h$ of $p$ with $h(p(y))$ when using $y$, and write $Y=|y|$, $D_y=-\ii\partial_y$. For $u\in L^\infty(\R;\C)\cap H^1_{\rm loc}(\R;\C)$ on the $y$ line set
\begin{equation}\label{nr:G0}
 (G_0u)(y)=S(p(y))\,[N(u\circ y)](p(y)),
\end{equation}
where $u\circ y$ is the function $p\mapsto u(y(p))$ and $N$ is as in Definition~\ref{nr:lineproblem}. Thus $G_0$ acts on functions of $y$ and $D_y=SD$ in these coordinates.
\end{defn}
\begin{lem}[Equation in travel time]\label{nr:travel}
For $k>0$, every pair $f,v\in H^1_{\rm loc}(\R;\C)$ solving \eqref{nr:sys} with $\sup_{|R|\ge2} b_R<\infty$ is smooth. With $H=(G_0-D_y)f$ and $e_2=(0,1)^t$ it satisfies
\begin{equation}\label{nr:travelmatrix}
 D_y (f,v)^t = A(y)(f,v)^t+e_2 H,\qquad
                         A=\begin{pmatrix}k&c\\ k&k+c\end{pmatrix}.
\end{equation}
At either end,
\begin{equation}\label{nr:endcoeff}
  p(y)\sim y^3/12,\qquad S\sim(3|p|/2)^{2/3},\qquad
  V\sim 1/(\sqrt3|p|),\qquad c\sim\sqrt3/Y.
\end{equation}
For each ratio of the two sides in \eqref{nr:endcoeff}, the difference from one tends to zero also after $(y\partial_y)^j$ for every integer $j\ge1$.
\end{lem}
\begin{proof}
Localize $N$ to a larger interval, where it maps $H^{j+1}$ to $H^j$. The kernel outside that interval can be differentiated on the smaller one, with integrals converging by \eqref{nr:out}. The first row of \eqref{nr:sys} gains a derivative of $f$, and the second then gains one of $v$. Iteration gives smoothness. Use $D_y=SD$ to obtain \eqref{nr:travelmatrix}, and \eqref{nr:limits} and Lemma~\ref{nr:realcoeff} for \eqref{nr:endcoeff}.
\end{proof}
\begin{lem}[Fundamental matrices at the ends]\label{nr:fundamental}
For $k>0$ define real phases $\psi_\pm(y)=\int_0^y(k+c/2\pm\sqrt{kc})\,\dd y'$ with $c$ evaluated at $p(y')$. At each end the equation $D_yU=AU$ with $A$ from \eqref{nr:travelmatrix} admits a smooth invertible matrix $U(y)\in\C^{2\times2}$ such that
\begin{equation}\label{nr:endcolumns}
  \operatorname{diag}((k/c)^{1/4},(c/k)^{1/4})\, U
   =\left(2^{-1/2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}
          +O(Y^{-1/2})\right)
           \operatorname{diag}(\e^{\ii\psi_+},\e^{\ii\psi_-}).
\end{equation}
The first and second rows of $\partial_y^j(\e^{-\ii k y}U)$ are respectively $O(Y^{-1/4-j/2})$ and $O(Y^{1/4-j/2})$ for $j\ge0$.
\end{lem}
\begin{proof}
Let $B=\operatorname{diag}((k/c)^{1/4},(c/k)^{1/4})$ and let $O$ be the constant orthogonal matrix in \eqref{nr:endcolumns}. With primes denoting $\partial_y$ put $W=O^tBU$. Differentiating gives
\[
 W'=(\Lambda+E)W,\qquad \Lambda=\ii\operatorname{diag}(\psi_+',\psi_-'),\qquad
 E=\left(-\frac{c'}{4c}-\frac{\ii c}{2}\right)
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Define $C$ by $C_{ii}=0$ and $C_{ij}=-E_{ij}/(\Lambda_{ii}-\Lambda_{jj})$ for $i\ne j$. The gap has modulus $2\sqrt{kc}\asymp Y^{-1/2}$. By \eqref{nr:endcoeff} we have $E=O(Y^{-1})$, $C=O(Y^{-1/2})$ and $C'=O(Y^{-3/2})$. Put $\Pi=\operatorname{diag}(\e^{\ii\psi_+},\e^{\ii\psi_-})$ and $W=(I+C)\Pi W_0$. Since $[\Lambda,C]+E=0$,
\[
 W_0'=\Pi^{-1}(I+C)^{-1}(EC-C')\Pi W_0 .
\]
The coefficient is $O(Y^{-3/2})$. Integrating from the chosen end with limit $I$ gives $W_0=I+O(Y^{-1/2})$, by contraction on bounded matrices for $Y$ sufficiently large. Undoing the changes gives \eqref{nr:endcolumns}. For the derivative bounds apply $\partial_y^j$ to the equation for $\e^{-\ii ky}U$. Its coefficient is $\ii(A-kI)$, with first row $(0,\ii c)$ and second row $(\ii k,\ii c)$. The bounds follow by induction using $|\partial_y^j c|\lesssim_j Y^{-1-j}$.
\end{proof}
\begin{lem}[Localization of the negative frequencies]\label{nr:localnegative}
Fix $k>0$ and a real exponent $0<\alpha\le5$, $\alpha\ne3$. Let $u,w\in H^1_{\rm loc}(\R_y;\C)$. For some $Y_0>0$ let $e:\{|y|>Y_0\}\to\C$ be smooth. Suppose on both ends that
\begin{equation}\label{nr:remsys}
 (D_y-k)u=cw,\qquad (D_y-k)w=G_0 u+e ,
\end{equation}
and, for every integer $j\ge0$,
\[
 |u|+|D_y u|=O(Y^{-\alpha}),\quad
 |w|=O(Y^{1/2-\alpha}+Y^{-4}),\quad
 |\partial_y^j e|=O_j(Y^{-4-j}).
\]
For $L\gg1$ fix either shell $L\le\pm y\le2L$ and take $\xi(y)=\xi_0(\pm y/L)$ with $\xi_0\in C_c^\infty((1/2,4);\R)$ equal to one on a neighborhood of $[1,2]$. Put $e_s=G_0((1-\xi)u)$. On this shell $|\partial_y^j e_s|=O_j((L^{-1-\alpha}+L^{-4})L^{-j})$ and, in $L^2$ on each unit interval of the shell,
\begin{equation}\label{nr:shellnear}
           (G_0-D_y)u=e_s+O(L^{-1-\alpha}).
\end{equation}
\end{lem}
\begin{proof}
Write $z$ for the integration variable on the $y$ line. On a larger shell of the same sign the difference of $G_0$ and $|D_y|$ has ordinary integral kernel
\[
    -\frac1\pi\left(\frac{p_y(y)p_y(z)}{(p(y)-p(z))^2}-\frac1{(y-z)^2}\right)
                      =O(L^{-2}) .
\]
The bound follows by rescaling and Taylor expansion. There is no diagonal multiplier since the bracket is the $z$ derivative of $p_y(y)/(p(y)-p(z))-1/(y-z)$, regular through the diagonal with zero limits at both ends. Outside an enlargement the kernel for $G_0$ is bounded by
\[
                     C L^2\langle z\rangle^2/(L+|z|)^6 ,
                     \qquad \langle z\rangle=\sqrt{1+z^2}.
\]
Its $j$th $y$ derivative gains $L^{-j}$.
Integrating against $u(z)$ on $|z|\le L$ and $|z|>L$ gives the asserted bounds on $e_s$, also on a slightly enlarged shell. The restriction $\alpha\ne3$ excludes a logarithm in the first integral.

Measure the following bounds in $L^2$ on each unit interval, uniformly on this enlargement. To bound $G_0(\xi u)$, cut off first within distance two of the interval. There $|D_y|$ maps $H^1$ to $L^2$ and the difference kernel is bounded by $CL^{-2}$. For the rest the inverse square kernel is summable. Hence $G_0(\xi u)=O(L^{-\alpha})$. Now
\[
      (D_y-k)^2u=-\ii c_y w+c(G_0u+e).
\]
For $\alpha\le4$ this is $O(L^{-1-\alpha})$. For $4<\alpha\le5$ first subtract $c(e_s+e)/k^2$ from $u$ on the enlargement. Its image under the square cancels $c(e_s+e)$ up to $O(L^{-6})$. Apply a second shell cutoff supported in the enlargement and equal to one on the shell. Commuting through the square costs $O(L^{-1-\alpha})$, using derivatives of the cutoff bounded by $C_j L^{-j}$. In the Fourier variable $\xi_1$ dual to $y$, the multiplier $(|\xi_1|-\xi_1)/(\xi_1-k)^2$, extended by zero at $k$, has integrable kernel. Its derivative has bounded variation giving inverse square decay, and the order $-1$ gives at most a logarithm at zero by summing dyadic frequency pieces. Its convolution preserves the unit-window bound by the integral triangle inequality. This proves the claimed bound for the localized $|D_y|-D_y$. The smooth subtraction costs $O(L^{-6})$ there by scaling. The local difference kernel and the region between the two cutoffs cost $O(L^{-1-\alpha})$, proving \eqref{nr:shellnear}. 
\end{proof}
\begin{lem}[Fourier transforms of the columns]\label{nr:columntransform}
For $\sigma=\pm1$ let $U^\sigma$ be the matrix of Lemma~\ref{nr:fundamental} at $\sigma y\to+\infty$, and let $\chi_\sigma$ be smooth and real, supported in that end and equal to one for $\sigma y$ sufficiently large. For any constant column vectors $b^\sigma\in\C^2$ define
\begin{equation}\label{nr:cutcolumns}
 \binom{f^b}{v^b}(p)=\sum_{\sigma=\pm1}\chi_\sigma(y(p))\,U^\sigma(y(p))\,b^\sigma .
\end{equation}
The Fourier transform in $p$, restricted to negative frequencies, gives a function $t\mapsto\widehat f^b(-t)$ smooth up to $t=0$ from $t>0$ and rapidly decreasing with all derivatives at infinity. With $I_b=\sqrt{2\pi}\lim_{t\downarrow0}\widehat f^b(-t)$ one has, as $|p|\to\infty$,
\begin{equation}\label{nr:columnerror}
 (N-D)f^b=-I_b/(\pi p^2)+O(|p|^{-3})
\end{equation}
where $\partial_p^j$ of the error is $O_j(|p|^{-3-j})$ for each integer $j\ge0$. In particular $(G_0-D_y)f^b$ satisfies the hypothesis on $e$ in Lemma~\ref{nr:localnegative}.
\end{lem}
\begin{proof}
For the transform at $-t$, $t\ge0$, integrate the phase $ky+t p(y)$ by parts $n$ times on a smooth dyadic shell $Y\asymp L$. Its first derivative is bounded below by a positive constant times $1+tL^2$, with one power of $L^{-1}$ gained per further derivative relative to this size. By Lemma~\ref{nr:fundamental} the $j$th $t$ derivative of the integral is bounded by
\[
             C_{n,j} L^{11/4+3j-n/2}(1+tL^2)^{-n}.
\]
Consequently the negative transform is smooth up to zero and rapidly decreasing at infinity, with the same estimates on moving cutoffs. Inverting $2t\widehat f^b(-t)$ and integrating by parts at zero gives
\eqref{nr:columnerror}. Multiplying by $S$ and using \eqref{nr:endcoeff} gives the last assertion.
\end{proof}
\begin{lem}[Decomposition and limiting current]\label{nr:endlem}
\resultnav{Lemma \thethm. Decomposition and limiting current}
Fix $k>0$ and let $f,v\in H^1_{\rm loc}(\R;\C)$ solve \eqref{nr:sys} with $\sup_{|R|\ge2}b_R<\infty$. There are unique vectors $b^\sigma=(b^\sigma_+,b^\sigma_-)^t\in\C^2$ for $\sigma=\pm1$ such that, setting $r_f=f-f^b$ and $r_v=v-v^b$ by \eqref{nr:cutcolumns}, one has at the two ends
\begin{align}
 |r_f|+|D_y r_f|=O(Y^{-5}),\qquad |r_v|=O(Y^{-4}),\label{nr:remainder}\\
 \|(N-D)f\|_{L^2(R<|p|<2R,\dd p)}=O(R^{-3/2}).\label{nr:shellN}
\end{align}
For any $\chi\in C_c^\infty(\R;\R)$ equal to one near zero, as $R\to+\infty$,
\begin{equation}\label{nr:cutder}
       \|(N-D)((\chi(p/R)-1) f)\|_{L^2(\dd p)}=O(R^{-11/6}).
\end{equation}
For each sign $\sigma$, the limit $\lim_{\sigma R\to+\infty}b_R=0$ holds if and only if $b^\sigma=0$. At a specified end abbreviate $b_\pm=b^\sigma_\pm$. The following expression has equal limits at the two ends,
\begin{equation}\label{nr:current}
 2\re(\bar f v)-|f|^2=|b_+|^2-|b_-|^2+o(1).
\end{equation}
For a solution of \eqref{nr:out} these limits are zero.
\end{lem}
\begin{proof}
Take $Y\asymp L$ and measure the bounds for sources in $L^2$ on unit windows, uniformly on such shells. Apply Lemma~\ref{nr:localnegative} first with $(u,w)=(f,v)$, $e=0$.
Start with $\alpha=1/4$ by the bound in \eqref{nr:out}, Sobolev embedding and the first equation. Thus $H=(G_0-D_y)f$ is $O(L^{-5/4})$ in these norms. On the end of sign $\sigma$ put $U=U^\sigma$. Then $\partial_y(U^{-1}(f,v)^t)=\ii U^{-1}e_2 H$, and $|U^{-1}e_2|\lesssim L^{-1/4}$. The derivative is integrable, so $b^\sigma=\lim_{\sigma y\to+\infty}U^{-1}(f,v)^t$ exists. If $H=O(L^{-\gamma})$, $\gamma>3/4$, integration from the end gives
\[
          |r_f|\lesssim L^{1/2-\gamma},\qquad |r_v|\lesssim L^{1-\gamma}.
\]
In particular we can start the estimates on the remainders with $\alpha=3/4$. The balanced norm in \eqref{nr:endcolumns} also shows that $b_R\to0$ forces zero limiting coefficients.
This construction gives the unique coefficients at each end by invertibility of the limiting balanced matrix in \eqref{nr:endcolumns}. Use these limits in \eqref{nr:cutcolumns}. The remainders solve \eqref{nr:remsys} on each end with $e=(G_0-D_y)f^b$ by \eqref{nr:travelmatrix}. Lemma~\ref{nr:columntransform} gives the required bounds on this source.
By \eqref{nr:shellnear} we may increase $\alpha$ by $1/2$ successively from $3/4$ until $13/4$ and then reach $7/2$. The separated integral for $3<\alpha\le5$ is now
\[
  e_s=-S\int r_f(p')\dd p'/(\pi p^2)+O(L^{-1-\alpha}).
\]
Indeed on $|z|\le\epsilon L$ expanding the denominator costs at most
$C L^{-7}\int_{|z|\le\epsilon L}\langle z\rangle^{5-\alpha}\dd z$. The rest and the omitted mass satisfy the same bound directly. With $I_b$ from Lemma~\ref{nr:columntransform} and $p=p(y)$ put
\[
 H_0(y)=-\frac{S(p)}{\pi p^2}\bigg(I_b+\int_\R r_f(p')\dd p'\bigg),
 \qquad z_0=-A^{-1}e_2 H_0,\qquad z_1=A^{-1}D_y z_0 .
\]
Then $H=H_0+O(L^{-1-\alpha})$. Both $z_0,z_1$ are $\C^2$-valued functions on the two ends. Since $\det A=k^2$, for $j=0,1$ and each integer $i\ge0$ the entries of $\partial_y^i z_j$ are $O(L^{-5-j-i})$ and $O(L^{-4-j-i})$, respectively. Subtract the sum from the remainder in variation of constants. The source now has first entry $O(L^{-7})$, second entry $O(L^{-1-\alpha}+L^{-6})$. The first column of $U^{-1}$ costs $O(L^{1/4})$. Integration therefore permits $\alpha$ to increase by $1/2$ up to $5$, using the first equation for the derivative. This proves \eqref{nr:remainder} and, by changing variables on shells, \eqref{nr:shellN}. If the coefficients vanish then $D_y r_v=k r_f+(k+c)r_v+H$ on that end. These estimates give $b_R\to0$ there as well.

For \eqref{nr:cutder} use the estimates in Lemma~\ref{nr:columntransform} for the removed columns on $t\ge0$. For the removed remainder use $D r_f=O(|p|^{-7/3})$ and the $L^2$ bound of the sign multiplier.

For the current, let $F:\R\times(-\infty,0]\to\C$ be the bounded harmonic extension of $f$, with $F(p,0)=f(p)$ and $s$ denoting the imaginary coordinate. The locally conserved quantity is
\[
 2\re(\bar f v)-2\im\int_{-\infty}^0\bar F F_p\dd s .
\]
Indeed \eqref{nr:sys} gives $(2\re(\bar f v))'=-2\im(\bar f Nf)$. The second term before subtraction has this same derivative, by $F_{pp}=-F_{ss}$ and integration by parts, since $F_s(p,0)=Nf$. One may first integrate over a finite depth and then pass to distributions in $p$. The lower boundary term tends to zero by the differentiated Poisson kernel.

To check the integral at infinity write $P=2+|p|$. The radiation bound gives $|f|\lesssim P^{-1/12}$ and $f'$ is bounded by the first row. The Poisson formula gives
\[
 |F(p,s)|\lesssim(P+|s|)^{-1/12},\qquad
 |F_p(p,s)|\lesssim\min(1,|s|^{-1}).
\]
For $|s|\le P$ split the boundary integral into $|p'|<|p|/2$ and its complement. For larger depth scale by $|s|$. The derivative bound follows by extending $f'$ or differentiating the kernel. Thus the integral is $O(P^{-1/12}\log P)$ and tends to zero at either end. Subtracting $|f|^2$ from the surface expression also leaves its limits unchanged. On either end write $b_+,b_-$ for the coefficients in \eqref{nr:endcolumns}. The two diagonal weights there have product one. Thus with $d_\pm=b_\pm\e^{\ii\psi_\pm}$,
\[
  2\re(\bar f v)-|f|^2
  =\re\big(\overline{d_++d_-}\,(d_+-d_-)\big)+o(1)
  =|b_+|^2-|b_-|^2+o(1).
\]
Here $|f|^2=O(Y^{-1/2})$ and the remainders in \eqref{nr:remainder} contribute $o(1)$.
This proves \eqref{nr:current}. Under \eqref{nr:out} the upstream coefficients vanish, so both limits are zero.
\end{proof}
\section{Uniqueness at higher frequencies}\label{nr:redreal}
\subsection{An integral identity and its contour deformation}\label{nr:ordered}
The proof of Theorem~\ref{nr:main} first reduces a nonzero solution to the inequality \eqref{nr:test}. The next two subsections bound its two terms using only the stationary coefficients.
\begin{defn}[The local equation]\label{nr:localrow}
Fix $k>0$. Use $m,V$ of \eqref{nr:coeff} and $D=-\ii\partial_p$. In the coordinates $(f,v-f/2)$ let $U:\R\to\C^{2\times2}$ be the fundamental matrix normalized at $p=0$ for the following homogeneous system. Set $e_1=(1,0)^t$, $e_2=(0,1)^t$ and define the row $\varphi(p)$ and real scalar $\Phi(p)$ by
\begin{equation}\label{nr:fund}
\begin{gathered}
 \mathcal A=\begin{pmatrix}km+V/2&V\\km+V/4&km+V/2\end{pmatrix},\qquad
 DU=\mathcal A U,\quad U(0)=I,\\
 J_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \varphi=e_1^t U,\qquad \Phi=\varphi J_0\varphi^* .
\end{gathered}
\end{equation}
Here $^*$ denotes conjugate transpose. In this section $\varphi,\Phi$ refer only to \eqref{nr:fund}. For real $r>0$ put
\begin{equation}\label{nr:signature}
\begin{gathered}
 E_r=\operatorname{diag}(k+r/4,r),\quad \sigma_0=\sqrt{(k+c_0/4)c_0},\\
 O=2^{-1/2}\begin{pmatrix}1&1\\1&-1\end{pmatrix},\quad J_*=\operatorname{diag}(1,-1).
\end{gathered}
\end{equation}
Define $B:C_c^\infty(\R;\C)\to L^2(0,\infty;\C)$ by $(Bf)(t)=\sqrt{2t}\widehat f(-t)$ for $t>0$. For $g\in L^2(0,\infty;\C)$ its adjoint $B^*g$ is the distribution whose Fourier transform is $\sqrt{-2\xi}\,g(-\xi)$ for $\xi<0$ and zero for $\xi\ge0$.
\end{defn}
\begin{lem}[An ordered integral on the real line]\label{nr:orderedidentity}
Let $(f,v)$ solve \eqref{nr:sys} and \eqref{nr:out} at the fixed $k>0$. Set $h=(N-D)f$. Then $h\in L^1\cap L^2$ and
\begin{equation}\label{nr:variation}
  \binom{f}{v-f/2}=\ii U(p)\int_{-\infty}^p J_0\varphi(s)^* h(s)\dd s .
\end{equation}
There is $g\in L^2(0,\infty)$ such that $B^*g=h$ in distributions and
\begin{equation}\label{nr:orderedreal}
  \|g\|^2=\int_\R\bar h f\dd p
   =\ii\iint_{s<p}\overline{h(p)}\,\varphi(p)J_0\varphi(s)^*h(s)\dd p\dd s.
\end{equation}
If the solution is nonzero then $g\ne0$. If $b_R\to0$ as $R\to+\infty$ then $\int_\R\varphi^*h=0$.
\end{lem}
\begin{proof}
For real $p$, $\mathcal A J_0=J_0\mathcal A^*$, so $U J_0 U^*=J_0$. On tests $N-D=B^*B$. Here and below the complex $L^2$ inner product is conjugate linear in the first factor. The first row of \eqref{nr:sys}, \eqref{nr:endcoeff} and the unit-interval bounds in \eqref{nr:out} give $Df\in L^2(\R,\dd p)$, since $|m f|+|Vv|=O(|p|^{-3/4})$ at infinity. Thus $h=-2P_-Df$ with $P_-$ the negative frequency projection. Indeed the identity follows for compact cutoffs and passes to distributions and to the derivative norm by \eqref{nr:out} and \eqref{nr:cutder}. Summing \eqref{nr:shellN} over dyadic shells gives $h\in L^1\cap L^2$.

Under the change $(f,v)\mapsto(f,v-f/2)$ the system \eqref{nr:sys} has matrix \eqref{nr:fund} and source $e_2h$ in the $D$ equation. Use $U^{-1}e_2=J_0\varphi^*$ and variation of constants from the left. The initial coefficients vanish by \eqref{nr:out} and Lemma~\ref{nr:endlem}, since the matrices in \eqref{nr:endcolumns} give a basis after the same constant change of coordinates. The row $\varphi$ is bounded by these asymptotics. This proves \eqref{nr:variation} and gives the assertion about $\int\varphi^*h$ at an end with zero right coefficients. In particular $h=0$ forces $f=v=0$.

For $R>0$ and $\chi$ as in \eqref{nr:cutder} set $f_R=\chi(p/R)f$. Then $\langle (N-D)f_R,f_R\rangle=\|B f_R\|^2$. Along a dyadic sequence $R\to\infty$ the vectors $B f_R$ converge in $L^2(0,\infty)$ to a vector $g$. The squared distance between consecutive vectors is bounded by $C R^{-11/6}R^{5/12}$ by \eqref{nr:cutder} applied to each cutoff and by \eqref{nr:out}, so even the distances are summable.
Testing against compactly supported functions gives $B^*g=h$. By \eqref{nr:cutder} the pairing with $f_R$ of the difference $(N-D)f_R-h$ tends to zero. Since $h\in L^1$ and $f$ is bounded, passage to the limit yields the first equality in \eqref{nr:orderedreal}. Substitution of \eqref{nr:variation} gives the second, with an absolutely convergent integral.
\end{proof}
\begin{lem}[Approximation of both Fourier data]\label{nr:densityapprox}
For $g,h$ in Lemma~\ref{nr:orderedidentity} there exist $g_n\in C^\infty_c(0,\infty)$ with $g_n\to g$ in $L^2$ and $B^*g_n\to h$ in $L^1$.
\end{lem}
\begin{proof}
Choose $\chi\in C_c^\infty(\R;\R)$ equal to one near zero. First multiply $\widehat h(\xi)$ by $\chi(\epsilon\xi)$, then by $1-\chi(\xi/\epsilon)$ for $0<\epsilon<1$. The first operation converges to the identity on $L^1$ in the original variable by the approximate identity property. For the second use $\int h=0$, since $\widehat h$ is continuous and vanishes on the positive half-line. Let $K(p)=(2\pi)^{-1}\int_\R \e^{\ii p\xi}\chi(\xi)\dd\xi$. The $L^1$ norm of convolution with $\epsilon K(\epsilon p)$ tends to zero for a zero-integral input by subtracting the untranslated kernel, using translation continuity in $L^1$ and dominated convergence. Both frequency cutoffs converge on $g$ by dominated convergence. Finally smooth the compact Fourier data by convolution within the open half-line, which multiplies the physical function by bounded factors tending to one. The multiplier relating the two transforms is smooth and invertible on each compact support. The right side of \eqref{nr:orderedreal} and the integral of $\varphi^*h$ are continuous under this approximation since $\varphi$ is bounded.
\end{proof}
\begin{defn}[The strip and its upper trace]\label{nr:tracefield}
Let $a$ be as in Lemma~\ref{nr:firstzero}. Write $w=u+\ii v_0$ with $u,v_0\in\R$ and set $z(w)=a\sinh w$. Let $\Omega_{\rm s}$ be the image of $0<v_0<\pi/4$. For $g\in L^2(0,\infty;\C)$ define $H$ on $\im z>0$, $H_\sharp$ on $0<v_0<\pi$ and $j$ on $\R$ by
\begin{equation}\label{nr:traceH}
\begin{aligned}
 H(z)&=\pi^{-1/2}\int_0^\infty \sqrt t\,g(t)\e^{-\ii t\bar z}\dd t,\\
 H_\sharp(w)&=H(z(w))\overline{z'(w)},\qquad j(u)=H_\sharp(u+\ii\pi/4).
\end{aligned}
\end{equation}
Use \eqref{nr:fund} also for $U(z),\varphi(z)$ at $z=z(w)$ with $|\im w|<\pi/2$, by analytic continuation. In $w$ the matrix equation is $-\ii\partial_w U(z(w))=z'(w)\mathcal A(z(w))U(z(w))$, where the coefficient is obtained from \eqref{nr:fund} by replacing $m,V$ by $M,T$ of \eqref{nr:stripcoeffdef}. Set $\Phi(z)=\varphi(z)J_0\varphi(z)^*$ using conjugation at the same point. Define the complex row $A:\R\to\C^{1\times2}$ by
\begin{equation}\label{nr:traceA}
 A_\pm(u)=\left(\sqrt{\sigma_0}\,\varphi(z(u+\ii\pi/4)) E_{c_0}^{-1/2}O\right)_\pm,
 \qquad A=(A_+,A_-) .
\end{equation}
For $X\ge0$ and $0\le v_0\le\pi/2$ define
\begin{equation}\label{nr:heightkernel}
 P_X(v_0)=\frac{4X}{\pi}\frac{\cosh(2X(1-2v_0/\pi))}{\sinh(2X)}
\end{equation}
with $P_0(v_0)=2/\pi$ by continuity.
\end{defn}
\begin{lem}[Distribution of the squared norm in the strip]\label{nr:striptrace}
For \eqref{nr:traceH} one has $\int_{\im z>0}|H|^2\dd A=\|g\|_2^2$, where $\dd A$ is plane area. There exists a positive Borel measure $\omega$ on $(0,\infty)$ of mass $\|g\|_2^2$ such that, with $X=\pi\xi/2$ in the integrals against $\dd\omega(\xi)$,
\begin{align}
 \int_\R |H_\sharp(u+\ii v_0)|^2\dd u&=\int P_X(v_0)\dd\omega\qquad(0<v_0<\pi/2),\label{nr:stripmass}\\
 \|j\|_2^2&=\frac2\pi\int\frac X{\sinh X}\dd\omega,\qquad
 \int_0^{\pi/4}P_X(v_0)\dd v_0=1-\frac1{2\cosh X}.\label{nr:tracebound}
\end{align}
\end{lem}
\begin{proof}
The first assertion follows by Plancherel in $\re z$ and integration of $2t\e^{-2t\im z}$ in $\im z$. Take first smooth $g$ compactly supported away from zero.
The map $z$ takes $0<\im w<\pi/2$ bijectively to the upper half-plane cut along $\ii[a,\infty)$, by the quadratic for $\exp w$. Also $H_\sharp(\ii\pi-w)=-H_\sharp(w)$. The Fourier transform in $u$ on the line $\im w=\pi/2$ is odd. Calling it $d(\xi)$, the transform at height $v_0$ is $\exp(\xi(v_0-\pi/2))d(\xi)$ by anti-holomorphy. Pair $\xi$ and $-\xi$, $\xi>0$. The measure
\[
    \dd\omega=|d(\xi)|^2\,\sinh(\pi\xi)\dd\xi/\xi
\]
has total mass $\|g\|^2$ by integrating over $0<v_0<\pi/2$ and changing variables to $z$. The squared norm at height $v_0$ is $\int P_X(v_0)\dd\omega$, $X=\pi\xi/2$. At $\pi/4$ this is $\int (2/\pi)(X/\sinh X)\dd\omega$.
Direct integration gives the last identity in \eqref{nr:tracebound}. For general $g$, approximation in $L^2$ gives convergence of $d$ in the indicated weighted $L^2$ norm by the mass formula. At any fixed interior height $P_X(v_0)$ is bounded in $X$, so the trace formulas pass to the limit. The integral in \eqref{nr:traceH} converges locally uniformly by Cauchy--Schwarz, identifying the limiting trace.
\end{proof}
\begin{defn}[The ordered form on the upper line]\label{nr:orderedform}
For a complex row $A=(A_+,A_-)$ with entries in $L^2(\R;\C)$ and $j\in L^2(\R;\C)$ define a column $Cj\in\C^2$ and a scalar $\mathcal I(j)\in\C$ by
\begin{equation}\label{nr:formorder}
 Cj=\int_\R A(u)^*j(u)\dd u,\qquad
 \mathcal I(j)=\ii\iint_{v<u}\overline{j(u)}A(u)J_*A(v)^*j(v)\dd u\dd v .
\end{equation}
\end{defn}
\begin{prop}[Necessary inequality for a nonzero solution]\label{nr:criterion}
\resultnav{Proposition \thethm. Necessary inequality for a nonzero solution}
Fix $k>0$ and assume the following bounds with the notation of Definitions~\ref{nr:localrow} and~\ref{nr:tracefield}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The row $\varphi(z(w))$ grows at most polynomially in $|z(w)|$ for $0\le\im w\le\pi/4$. The scalar $\Phi$ is bounded there, with $-2\Phi(z(u+\ii v_0))\le G(v_0)$ for some bounded measurable $G:[0,\pi/4]\to\R$.
\item The row \eqref{nr:traceA} belongs to $L^2$ and, for a constant $B_{\partial}\ge0$,
\begin{equation}\label{nr:orderedest}
 \re\mathcal I(j)\le \frac{\pi B_\partial}2\|j\|_2^2
\end{equation}
for all $j\in L^2$ with $(Cj)^*J_*(Cj)=0$.
\end{enumerate}
If \eqref{nr:sys}, \eqref{nr:out} admit a nonzero solution, then
\begin{equation}\label{nr:test}
 1\le\sup_{X\ge0}\left\{\int_0^{\pi/4}G(v_0)P_X(v_0)\dd v_0+B_\partial\frac X{\sinh X}\right\}.
\end{equation}
If the solution also has $b_R\to0$ as $R\to+\infty$, it suffices in \textup{(ii)} to assume \eqref{nr:orderedest} for $Cj=0$.
\end{prop}
\begin{proof}
For a nonzero solution, Lemma~\ref{nr:orderedidentity} gives $g\ne0$. Rescale the solution and $g$ so that $\|g\|_2=1$. We deform the ordered integral on the right of \eqref{nr:orderedreal}, first with smooth data as in Lemma~\ref{nr:densityapprox}. The boundary value of $H$ in \eqref{nr:traceH} is then $B^*g$.
For $0\le\sigma\le1$ let $\Gamma_\sigma(p)=p+\ii\sigma\sqrt{p^2+a^2/2}$, $p\in\R$. In the ordered integral deform the $p$ differential to $\Gamma_\sigma$ and the $s$ differential to its conjugate. Thus the two factors on either side of $J_0$ become
\[
 \overline{H(\Gamma_\sigma(p))}\,\varphi(\Gamma_\sigma(p))\Gamma_\sigma'(p),
 \qquad
 \varphi(\Gamma_\sigma(s))^* H(\Gamma_\sigma(s))\overline{\Gamma_\sigma'(s)}
\]
with $s<p$ still real. The coefficients in \eqref{nr:fund} are holomorphic throughout the deformed region by Lemma~\ref{nr:firstzero}, since its only points on the imaginary axis have imaginary part at most $a/\sqrt2$ in modulus. Hence so is $\varphi$. Differentiating a holomorphic differential along a curve gives the derivative in its space parameter of its coefficient times the variation of the curve. Integrate first in $p$ for the variation of the upper factor, first in $s$ for the lower. The two diagonal contributions give the factor
\[
 \ii(-\partial_\sigma\Gamma_\sigma\,\overline{\Gamma_\sigma'}
       +\Gamma_\sigma'\,\overline{\partial_\sigma\Gamma_\sigma})
                 =2\sqrt{p^2+a^2/2}
\]
times $\Phi(\Gamma_\sigma)|H(\Gamma_\sigma)|^2$. There are no contributions at the ends, by \textup{(i)} and repeated integration by parts in $t$ for the smooth test. Indeed $\exp(-t\im z)$ has modulus at most one there and the support stays away from $t=0$.
At $\sigma=1$ the contour is parametrized by $z(u+\ii\pi/4)$. The change of basis in \eqref{nr:traceA} preserves the pairing because $\sigma_0 E_{c_0}^{-1/2}O J_* O^t E_{c_0}^{-1/2}=J_0$. Moving the area contribution to the other side, and passing back to the solution, gives
\begin{equation}\label{nr:deformed}
 \|g\|^2=-2\int_{\Omega_{\rm s}}\Phi |H|^2\dd A+\mathcal I(j).
\end{equation}
For this passage use \textup{(i)} and the norm identity of Lemma~\ref{nr:striptrace} for the area term. The ordered kernel on the line is square integrable by \textup{(ii)} and the trace is bounded by \eqref{nr:tracebound}. The original ordered integral converges by Lemma~\ref{nr:densityapprox}. The same deformation of a single integral gives $Cj=\sqrt{\sigma_0}\,O^t E_{c_0}^{-1/2}\int\varphi^*h$. Twice the imaginary part of $\mathcal I(j)$ equals $(Cj)^*J_*(Cj)$ by interchanging the variables in the conjugate. It vanishes by \eqref{nr:deformed}. If both ends have vanishing coefficients then $Cj=0$ by Lemma~\ref{nr:orderedidentity}.

Apply \textup{(i)} and \eqref{nr:orderedest} to \eqref{nr:deformed}, then substitute \eqref{nr:stripmass} and \eqref{nr:tracebound}. The measure $\dd\omega$ has mass one, proving \eqref{nr:test}.
\end{proof}
\begin{lem}[Two closed-curve bounds]\label{nr:paths}
For $A$ as in Definition~\ref{nr:orderedform} put
\begin{equation}\label{nr:Bpaths}
 \mathcal B_2=\frac1{\pi^2}\int_\R(|A_+|+|A_-|)^2\dd u,\qquad
 \mathcal B_1=\frac1{\pi^2}\int_\R (|A_+|^2+|A_-|^2)\dd u .
\end{equation}
In \eqref{nr:orderedest} one may take $B_\partial=\mathcal B_2$ under the condition $(Cj)^*J_*(Cj)=0$, and $B_\partial=\mathcal B_1$ if $Cj=0$.
\end{lem}
\begin{proof}
Fix $j\in L^2(\R;\C)$ with $(Cj)^*J_*(Cj)=0$. Define two integrable functions and their complex primitives on $\R$ by
\[
 b_\pm(u)=\overline{A_\pm(u)}\,j(u),\qquad
 z_\pm(u)=\int_{-\infty}^u b_\pm(v)\dd v .
\]
The functions $z_\pm$ are rectifiable paths starting at zero, with endpoints the entries of $Cj$. The null condition says that the endpoints have the same modulus. Rotate the second path by a constant phase so that they coincide, using any phase if both vanish. Follow the first path and return along the rotated second path to form a closed curve $\Gamma$. The ordered term is
\[
 \ii\int_\Gamma z\,\dd\bar z,\qquad
 D=\operatorname{length}(\Gamma)
   =\int_\R (|A_+|+|A_-|)|j|\dd u .
\]
Indeed the phase cancels in the differential and reversal accounts for the minus sign in $J_*$. If $D>0$, parametrize by arclength and subtract the mean of $z$, which leaves the integral unchanged. The periodic Wirtinger inequality (by Fourier series) and Cauchy--Schwarz give
\[
 \left|\int_\Gamma z\,\dd\bar z\right|
 \le\frac{D}{2\pi}\int_0^D|z'|^2\dd s
 =\frac{D^2}{2\pi}
 \le\frac\pi2\mathcal B_2\|j\|_2^2 .
\]
For $D=0$ the integral vanishes. If $Cj=0$, each path is already closed. Apply the same estimate separately and use
\[
 \left(\int |b_+|\right)^2+\left(\int |b_-|\right)^2
    \le\pi^2\mathcal B_1\|j\|_2^2 .
\]
\end{proof}
\subsection{Bounds for the ordered integral}\label{nr:strip}
\begin{defn}[Ratios on a vertical segment]\label{nr:ratios}
Fix $u\ge0$. For $v_0\in[0,\pi/4]$ set $w=u+\ii v_0$. Use the strip coefficients $M,T$ from \eqref{nr:stripcoeffdef} to define the complex functions $M_1,T_1,\gamma$ and the real function $d$ of $v_0$ by
\begin{equation}\label{nr:MT}
 M_1=M(w)/M(u),\qquad T_1=T(w)/T(u),\qquad
 \gamma=\cos v_0+\ii\tanh u\sin v_0,\quad d=\cos v_0 .
\end{equation}
\end{defn}
\begin{lem}[Two logarithmic representations]\label{nr:densitylemma}
For each fixed $u\ge0$, the continuous logarithms $\log M_1$ and $\log(M_1/T_1)$ vanishing at $v_0=0$ each admit the following representation with a measurable density $g:(0,1)\to\R$ independent of $v_0$,
\begin{equation}\label{nr:density}
 \int_0^1 g(s)\frac{\gamma^2-1}{2(1+s(\gamma^2-1))}\dd s,
 \qquad 0\le g\le g_*,\quad
 g_*=\begin{cases}.425&\text{for }\log M_1,\\ .50&\text{for }\log(M_1/T_1).\end{cases}
\end{equation}
\end{lem}
\begin{proof}
For $M_1$ subtract \eqref{nr:logs} from the formula with density one. Indeed $a^2+(a\sinh w)^2=\gamma^2(a^2+(a\sinh u)^2)$. In the difference between $w$ and $u$ change the integration variable $s_0$ in \eqref{nr:logs} to $s=(a^2+(a\sinh u)^2)/(s_0+(a\sinh u)^2)$. The density is $1-\psi(s_0)$. Since $M_1/T_1=c(a\sinh u)/c(a\sinh w)$, for the other logarithm use the same calculation with $\log(1/c)$ as a function of $p^2$. The density is $g=2d_c(s_0)$ with $d_c$ as in \eqref{nr:argdensity}. Indeed the corresponding logarithmic integral has the same imaginary part by the Poisson formula, so the two holomorphic functions differ only by a real constant, cancelled in the quotient.
\end{proof}
\begin{lem}[Pointwise bounds]\label{nr:chartpoint}
The ratios in \eqref{nr:MT} satisfy
\begin{equation}\label{nr:realchart}
 \re M_1\ge d^{.425},\qquad
 d^{.4625}\cos(v_0/2)\le\re T_1\le |T_1|\le d^{-.50}.
\end{equation}
\begin{equation}\label{nr:diffchart}
 |M_1-T_1|\le d^{-.2125}\big((r_0-1)^2+r_0 v_0^2/4\big)^{1/2},
 \qquad r_0=d^{-1/4}.
\end{equation}
\end{lem}
\begin{proof}
Write $\beta=\arg\gamma\in[0,v_0]$, $D=-\log d$, and $B=-\log\cos\beta\in[0,D]$. The imaginary part of the kernel in \eqref{nr:density} is nonnegative with integral $\beta$. The primitive of the real part from zero is $\tfrac12\log|1+s(\gamma^2-1)|$. Its derivative changes sign at most once, from negative to positive. Projecting on the line of angle $\beta$ gives
\[
 |1+s(\gamma^2-1)|\ge\cos\beta(1-s+s|\gamma|^2)
             \ge d|\gamma|=d^2/\cos\beta .
\]
The primitive is therefore at least $-D+B/2$ and ends at $-D+B$. The negative and positive masses of the real kernel are at most $D-B/2$ and $B/2$, respectively.

For $\log M_1$ we obtain
\[
 -.425(D-B/2)\le\log|M_1|\le .425B/2,\qquad
 0\le\arg M_1\le .425\beta .
\]
Since $-\log\cos(r\beta)\le r^2B$ for $0\le r\le1$ by convexity of the tangent and integration, the loss in passing to the real part is absorbed by the $B$ term in the lower bound. For $\log T_1$ the difference of the densities lies in $[-.50,.425]$. Thus
\[
 -.425D-.0375B\le\log|T_1|\le .50D-.0375B,\qquad
 |\arg T_1|\le\beta/2 .
\]
These inequalities give \eqref{nr:realchart}.
For the difference, keep the dependence on the change in angle. We have
\[
 \e^{-B/4}\le|T_1/M_1|\le r=\exp((D-B/2)/2),\qquad
 |\arg(T_1/M_1)|\le\beta/2 .
\]
Since $r\ge\e^{B/4}$, the radial deviation from one is at most $r-1$. Using $1-\cos t\le t^2/2$ yields
\[
 |M_1-T_1|^2\le d^{-.425}\big((r-1)^2+r\beta^2/4\big).
\]
For fixed $D$ the derivative of the bracket with respect to $B$ is
$r(2\beta\cot\beta-2(r-1)-\beta^2/4)/4>0$, since $2\beta\cot\beta\ge\pi/2$ and $r\le2^{1/4}$. Thus we can use $B=D$, giving \eqref{nr:diffchart}.
\end{proof}
\begin{cor}[Integrals on the vertical segment]\label{nr:integrated}
For each $u\ge0$ define $m_1=m_1(u)$ and $n=n(u)$ by the first two integrals below. With all integrals over $0<v_0<\pi/4$ in $\dd v_0$,
\begin{equation}\label{nr:intchart}
 m_1=\int\re M_1\ge .750,\qquad
 .728\le n=\int\re T_1\le.832,\qquad
 \int |M_1-T_1|\le .166 .
\end{equation}
\end{cor}
\begin{proof}
The trapezoidal sums on twelve equal subintervals for the bounds in \eqref{nr:realchart} and \eqref{nr:diffchart} lie in
\[
 (.75007,.75008),\quad(.72878,.72879),\quad(.83110,.83111),\quad(.16515,.16516).
\]
The lower bounding functions are concave. The second derivative of $\cos^b t\cos(ct)$ divided by the function is
$-b-c^2-b(1-b)\tan^2t+2bc\tan t\tan(ct)$, which is negative for $(b,c)=(.425,0),(.4625,1/2)$. The upper bounds are convex. For the last, $r_0-1$ and $v_0\sqrt{r_0}/2$ are nonnegative, convex and increasing, so their Euclidean norm has all three properties, as does its product with $d^{-.2125}$. Thus the sums suffice. These scalar checks can use $3.1415926<\pi<3.1415927$, alternating cosine sums through degrees $10,12$, and bisection of positive rational powers by raising to the denominator power.
\end{proof}
\begin{defn}[Transport of the first row]\label{nr:vertical}
Fix $k>0$ and $u\ge0$. In terms of $M,T$ from \eqref{nr:stripcoeffdef} and $c_0$ from \eqref{nr:coeff} define four positive numbers by
\begin{equation}\label{nr:parameters}
 x=kM(u),\quad y_1=T(u),\quad
 \rho=\sqrt{y_1/(x+y_1/4)},\quad w_0=\sqrt{c_0/(k+c_0/4)} .
\end{equation}
For $s=\pi/4-v_0\in[0,\pi/4]$ set $w=u+\ii(\pi/4-s)$. With \eqref{nr:fund} and $z(w)=a\sinh w$, define $j_1,j_2,b:[0,\pi/4]\to\C$ by
\begin{equation}\label{nr:transport}
 (j_1,j_2)=\varphi(z(u+\ii\pi/4))U(z(w))^{-1},\qquad b=-j_2/\rho.
\end{equation}
\end{defn}
\begin{lem}[Estimate on the vertical segment]\label{nr:propagator}
In Definition~\ref{nr:vertical}, evaluate $M_1,T_1$ at $v_0=\pi/4-s$. Define complex functions $h_1,h_2,r_\pm$ on $[0,\pi/4]$ by
\[
 (h_1,h_2)(s)=(j_1(s),b(s))
 \exp\!\left(\int_0^s (x M_1+y_1 T_1/2)(s')\dd s'\right),\qquad
 r_\pm=h_1\pm h_2 .
\]
With $m_1,n$ from \eqref{nr:intchart} put
\begin{equation}\label{nr:vparam}
 v=\rho x(m_1-n)+n\sqrt{y_1(4x+y_1)},\qquad
 e_0=\rho x(M_1-T_1)/2 .
\end{equation}
At $s=\pi/4$,
\begin{equation}\label{nr:series}
 |r_+|+|r_-|\le 2\cosh(v/2)\exp\left(\int|e_0|\right),\qquad
 \sqrt{|r_+|^2+|r_-|^2}\le\sqrt{2\cosh v}\exp\left(\int|e_0|\right),
\end{equation}
where the integrals are over $0\le s\le\pi/4$ and $2\int|e_0|\dd s\le .166\rho x$.
\end{lem}
\begin{proof}
Use primes for $\partial_s$ and differentiate \eqref{nr:transport} by \eqref{nr:fund}.
The initial row is $(1,0)$. The common diagonal coefficient in the system for $(j_1,b)$ is $-xM_1-y_1T_1/2$. The upper and lower off-diagonal entries in the column equation are
\[
 \rho(xM_1+y_1T_1/4),\qquad y_1T_1/\rho.
\]
The real part of their sum is $C=\rho(x\re M_1+(x+y_1/2)\re T_1)$, and their difference is $\rho x(M_1-T_1)$.
Removing the common diagonal gives $(h_1,h_2)$ with initial vector $(1,0)$. Thus
\[
 r_+'=d_0 r_+ - e_0 r_-,\qquad r_-'=-d_0 r_- + e_0 r_+ ,
\]
where $d_0$ is half the sum of the off-diagonal entries and $e_0$ half their difference. In particular $2\re d_0=C\ge0$. At the real end set
\[
 v=\int C=\rho x(m_1-n)+n\sqrt{y_1(4x+y_1)},\qquad
 2\int |e_0|=\rho x\int |M_1-T_1|\le .166\rho x .
\]
Expand by variation of constants with the diagonal terms $\pm d_0$ left in the propagator. For each integer $j\ge0$ and $0<s_1<\dots<s_j<\pi/4$ the diagonal factors in the two components have exponents that are negatives of each other. Each time interchanges the signs. The absolute value of either real exponent is at most $\int\re d_0=v/2$. Both initial entries are one. Thus the sum norm and Euclidean norm of that vector integrand are bounded by $2\cosh(v/2)$ and $\sqrt{2\cosh v}$ times the product of the $j$ factors $|e_0|$. Its scalar integral is $(\int|e_0|)^j/j!$, which justifies absolute convergence and summation.
\end{proof}
\begin{prop}[Estimate of $\mathcal B_1$ and $\mathcal B_2$]\label{nr:boundaryest}
\resultnav{Proposition \thethm. Bounds on the real axis and the boundary}
For $k>0$ and $Y_0\in\C^2$ put $Y(p)=U(p)Y_0$ using \eqref{nr:fund}. For real $p\ge0$ and $'=\partial_p$,
\begin{equation}\label{nr:realenergy}
 (Y^*E_{c(p)}Y)'=c'(p)(|Y_1|^2/4+|Y_2|^2)
    \le\frac{c'(p)}{4k+c(p)}Y^* E_{c(p)}Y .
\end{equation}
For $u\ge0$ use $x,y_1,\rho,w_0$ of \eqref{nr:parameters}, $v$ of \eqref{nr:vparam} and $m_1,n$ of \eqref{nr:intchart}. The row $A$ of \eqref{nr:traceA} satisfies
\begin{align}
 \mathcal B_j&\le\frac{2j w_0}{\pi^2}\int_0^\infty \exp(L_j(x,y_1))\dd u,\qquad j=1,2,\label{nr:F}\\
 L_j(x,y_1)&=-2m_1x-ny_1+.166\rho x+j\log\cosh(v/j).\notag
\end{align}
The bounds apply also to the nonnegative integrals before their finiteness has been established.
\end{prop}
\begin{proof}
By \eqref{nr:fund}, $E_c\mathcal A$ is real symmetric. Thus the terms with $Y'$ cancel in the derivative of $Y^*E_cY$. This gives \eqref{nr:realenergy}, since $c'\le0$ and $(4k+c)(|Y_1|^2/4+|Y_2|^2)\ge Y^*E_cY$. Let $p=a\sinh u$, take $z_0\in\C^2$ with both entries of modulus one and put $Y_0=\sqrt{\sigma_0}E_{c_0}^{-1/2}O z_0$. Integrating \eqref{nr:realenergy} gives
\[
 |Y_1|^2+\rho^2|Y_2|^2\le2w_0 .
\]
The coordinates of $(Y_1,\rho Y_2)$ in the orthonormal eigenbasis of $J_0$ have equal moduli because $Y^*J_0 Y=0$ initially and is conserved on the real line. Testing $(j_1,-b)$ on these coordinates at $s=\pi/4$ and maximizing $|A z_0|$ over the two phases gives
\[
 (|A_+|+|A_-|)^2\le
 \frac{w_0}2 \e^{-2m_1x-ny_1}(|r_+|+|r_-|)^2 .
\]
For $z_0$ of Euclidean norm one the squared norm of $(Y_1,\rho Y_2)$ is at most $w_0$ by the same energy estimate, so
\[
 |A_+|^2+|A_-|^2\le \frac{w_0}2\e^{-2m_1x-ny_1}(|r_+|^2+|r_-|^2).
\]
By reflection the two squared quantities are even in $u$. Insert \eqref{nr:series} and the bound on $\int|e_0|$ of Lemma~\ref{nr:propagator}, and integrate in \eqref{nr:Bpaths}. This gives \eqref{nr:F}.
\end{proof}
\begin{lem}[Piecewise affine majorants]\label{nr:envelope}
For each $u\ge0$ take $x=kM(u)$ and $y_1=T(u)$ as in \eqref{nr:parameters}. For the pairs
\begin{equation}\label{nr:kjs}
 (j,k_j)=(2,.50),\ (1,.40),\qquad k\ge k_j,
\end{equation}
the exponent in \eqref{nr:F} satisfies $L_j\le\ell_j(x)$, where
\begin{equation}\label{nr:majorant}
 \ell_2(x)=\max(-.24-1.21x,-.43-1.02x),\qquad
 \ell_1(x)=-.27-.80x .
\end{equation}
\end{lem}
\begin{proof}
By \eqref{nr:lbarrier}, \eqref{nr:realT} and \eqref{nr:realM}, we have $.42\le y_1\le.83$ and $x\ge.46$ for $j=2$, $x\ge.36$ for $j=1$.
First $L_j$ decreases with $m_1$ since $\rho<2$, and is convex in $n$. By \eqref{nr:intchart} it suffices to use $m_1=.750$ and $n=.728,.832$. For $r>0$ set
\[
 g(r)=\sqrt{r/(1+r/4)},\quad h(r)=\sqrt{r(4+r)},\qquad \text{evaluated at } r=y_1/x .
\]
Both functions are concave by differentiation. At $z>0$ denote the two tangent bounds multiplied by $x$ by
\[
 U_z=(g(z)-zg'(z))x+g'(z)y_1,\qquad
 W_z=(h(z)-zh'(z))x+h'(z)y_1 .
\]
The right side below is jointly convex in $(x,y_1)$.
\begin{equation}\label{nr:line}
 L_j\le -1.50x-ny_1+.166 U_z+j\log\cosh\!\left(
          \frac{n W_z+(.750-n)U_z}{j}\right).
\end{equation}
Indeed first replace $x h(r)$ by $W_z$ while the argument of $\cosh$ is nonnegative. Then replace $x g(r)$ by $U_z$. The derivative with respect to the latter variable is at least $.166-|.750-n|>0$.

Here are upper bounds for the right side of \eqref{nr:line} at the listed values of $x$, for both choices of $n$ and both endpoints $y_1=.42,.83$.
\[
\begin{array}{cc|ccc|rrr}
 j&z&x_1&x_2&x_3&\text{at }x_1&\text{at }x_2&\text{at }x_3\\\hline
 2&.61&.46&1&2&-.7983&-1.4520&-2.4725\\
 2&.32&2&&&-2.4875&&\\
 1&1.32&.36&1&&-.5899&-1.0795&\\
 1&.61&1&&&-1.0938&&
\end{array}
\]
The derivative of the right side of \eqref{nr:line} in $x$ is at most
\[
 -1.50+.166(g-zg')+\big|n(h-zh')+(.750-n)(g-zg')\big|,
\]
which is less than $-1.022$ at $z=.32$ and less than $-.860$ at $z=.61$. For $j=2$ use the first row on $[.46,1]$ and $[1,2]$, and the second row and derivative bound thereafter. For $j=1$ use the third row on $[.36,1]$, then the last row and derivative bound. Joint convexity on each rectangle proves the claim.
For the scalar checks one may bound square roots by squaring, use the exponential series for $0\le t\le6$ through degree $32$ with geometric tail ratio $t/34$, and reduce logarithms to $[1,2]$ by powers of two. On that interval use
\[
 0\le\log u-2\sum_{i=0}^{11}\frac{r^{2i+1}}{2i+1}
 \le\frac{2r^{25}}{25(1-r^2)},\qquad r=(u-1)/(u+1),\quad 1\le u\le2 .
\]
\end{proof}
\begin{prop}[Bounds for the two paths]\label{nr:budgetsec}
\resultnav{Proposition \thethm. Bounds for the two paths}
The row $A$ in \eqref{nr:traceA} is in $L^2(\R)$ for $k\ge.40$, and
\begin{equation}\label{nr:budget}
 \mathcal B_2<C_2=.717\quad(k\ge .50),\qquad
 \mathcal B_1<C_1=.630\quad(k\ge .40).
\end{equation}
\end{prop}
\begin{proof}
For $j=1,2$ take $l$ from \eqref{nr:lbarrier}, $b_l$ from \eqref{nr:realM} and $k_j$ from \eqref{nr:kjs}. Put
\[
 H_j=\exp\ell_j,\quad t_j=k_j l,\quad u_0=3\log(l/b_l)=\log(2(1.66l)^2),
 \qquad W_j=\frac{2j}{\pi^2}\sqrt{\frac{1-\kappa}{k_j+(1-\kappa)/4}} .
\]
In \eqref{nr:realM} the two lower bounds agree at $u_0$. Each $H_j$ is decreasing, and $w_0$ decreases in $k$. In \eqref{nr:F}, use $x\ge t_j$ up to $u_0$, then $x\ge k_j b_l\e^{u/3}$. Changing variables in the latter integral gives
\[
 \mathcal B_j\le W_j I_j,\qquad
 I_j=u_0 H_j(t_j)+3\int_{t_j}^\infty H_j(x)\frac{\dd x}x .
\]
At $\kappa=.356$ we obtain
\[
 \begin{array}{c|cc}
 j&I_j&W_j I_j\ \text{less than}\\\hline
 2& (1.79192,1.79200)&.717\\
 1& (2.86342,2.86402)&.630
 \end{array}
\]
For the arithmetic, use $[t_j,1]$ and $[1,8]$. On each interval $[d,e]$ with $\ell_j(x)=-a-bx$, lower and upper bounds for the integral including its factor three are
\[
 3\e^{-a}\left(\log(e/d)+\sum_{i=1}^{N}
   \frac{(-b)^i(e^i-d^i)}{i!\,i}\right),\qquad N=39,\ 40,
\]
respectively, by Taylor's formula. Bound the tail between zero and $3H_j(8)/(8b)$ with $b$ from the final affine piece of \eqref{nr:majorant}.

The product $W_j I_j$ decreases over $.356\le\kappa\le.50$. Indeed $t_j<1$. With $(b_2,b_1)=(1.21,.80)$ and prime denoting $\partial_\kappa$, differentiation gives
\[
 0<I_j'=.88H_j(t_j)(1/l+b_jk_j u_0)<.92,\qquad
 -\frac{W_j'}{W_j}=\frac{k_j}{2(1-\kappa)(k_j+(1-\kappa)/4)}>.55 .
\]
For the upper bound use $l\ge.93$ and $u_0<1.82$. The table gives $I_j>1.78$ at the left endpoint and hence everywhere, so $I_j'/I_j<.55$. We conclude \eqref{nr:budget}, which in particular gives $A\in L^2$ via $\mathcal B_1$.
\end{proof}
\subsection{The area term and the frequency thresholds}\label{nr:area}
\begin{defn}[Integrals up to a varying height]\label{nr:areadata}
Fix $j\in\{1,2\}$ and $k\ge k_j$ as in \eqref{nr:kjs}. For $u\in\R$ and $v_0\in[0,\pi/4]$ use $M,T$ of \eqref{nr:stripcoeffdef} and define three real functions of $(u,v_0)$ by
\begin{equation}\label{nr:areapar}
\begin{gathered}
 X_1=k\int_0^{v_0}|M(u+\ii s)|\dd s,\qquad
 L=\int_0^{v_0}|T(u+\ii s)|\dd s,\qquad
\\
 D_0=\int_0^{v_0}\re(2kM+T)(u+\ii s)\dd s .
\end{gathered}
\end{equation}
Fix the following constants for this subsection. In particular $\rho$ now depends only on $j$,
\begin{equation}\label{nr:areaconst}
\begin{gathered}
 \lambda=.69/k_j,\quad \rho=\sqrt{\lambda/(1+\lambda/4)},\\
 (A_2,A_1)=(.716,.830),\qquad (d_2,d_1)=(.077,.104).
\end{gathered}
\end{equation}
\end{defn}
\begin{lem}[Two comparisons on subsegments]\label{nr:areacomparison}
With $M,T$ as in \eqref{nr:stripcoeffdef}, uniformly on every segment of Definition~\ref{nr:areadata},
\begin{equation}\label{nr:compare}
             |T|\le\lambda k|M|,\qquad D_0\ge1.96X_1+.97L .
\end{equation}
\end{lem}
\begin{proof}
By reflection it suffices to take $u\ge0$. Let $0\le s\le v_0$. For $p=a\sinh(u+\ii s)$ we have $\re(p^2)\ge-a^2/2$. Apply the Stieltjes representation of $c$ to get $|c(p)|\le c(\ii a/\sqrt2)$. In the common representation \eqref{nr:splitst}, the measures of $m,V$ in the kernels $t^2/(t^2+p^2)$ are $\dd\mu(t)$ and $Q(t)^{-1}\dd\mu(t)$ for $t\ge a$. Apply \eqref{nr:Rbound} with $t=a$, using $a\ge.93$ and $\kappa>.356$. This gives
\[
 Q(a)^{-1}\le1-\frac{a\kappa}{1+a(1+\kappa)/2}<.80.
\]
At $h=a/\sqrt2$, \eqref{nr:logs} gives $Z(h)\ge1/\sqrt2$. Subtract the kernels at zero and use monotonicity of $Q$ to obtain
\[
 V(\ii h)-c_0\le.80(m(\ii h)-1),\qquad
 c(\ii h)\le c_0+(.80-c_0)(1-Z(h))<.69 .
\]
This proves the first assertion. For the second, the upper bounds for $|M_1|-\re M_1$ and $|T_1|-\re T_1$ from \eqref{nr:density} are
\[
 (\cos s)^{-b}(1-\cos(rs)),\qquad
 (b,r)=(.2125,.425),\quad(.50,.50),
\]
respectively. These are increasing convex functions. Their integrals over $[0,\pi/4]$ are below $.0152,.0223$ by twelve equal trapezoids. Over any initial interval the means are no larger. Conversely the decreasing lower bounds in \eqref{nr:realchart} have means at least $.750/(\pi/4)$ and $.728/(\pi/4)$ by \eqref{nr:intchart}. The fractions of the two absolute integrals retained in the real parts are therefore at least $.750/(.750+.0152)$ and $.728/(.728+.0223)$, respectively. This proves \eqref{nr:compare}.
\end{proof}
\begin{lem}[Growth of the first row]\label{nr:areagrowth}
For $j,k,\lambda,\rho$ as in Definition~\ref{nr:areadata}, set $c_*=1.96/\lambda+.97$ and define $F_j:[0,\infty)\to\R$ by
\begin{equation}\label{nr:areafun}
 F_j(t)=2\rho\e^{-c_*t}\sinh(2t/\rho).
\end{equation}
For $w=u+\ii v_0$, $0\le v_0\le\pi/4$, the row $\varphi(z(w))$ of Definition~\ref{nr:tracefield} has at most polynomial growth in $|z(w)|$, and
\begin{equation}\label{nr:Phi}
 0\le-2\Phi(z(w))\le F_j(L),\qquad L\le.88 v_0 .
\end{equation}
\end{lem}
\begin{proof}
In \eqref{nr:transport} replace $\pi/4$ by the starting height $v_0$ and take $\rho$ from \eqref{nr:areaconst}. Write $w(s)=u+\ii(v_0-s)$, $0\le s\le v_0$. Evaluate $M,T$ at $w(s)$ and use primes for $\partial_s$. Put $q_1(s)=2\re(\overline{j_1(s)}b(s))$. The initial value is zero, and the equations of Lemma~\ref{nr:propagator} give
\[
 q_1'+\re(2kM+T)q_1
    =2\rho\re(kM+T/4)|b|^2+2\re(T/\rho)|j_1|^2\ge0.
\]
At $s=v_0$ the identity $U J_0 U^*=J_0$ on the real line gives $-\Phi(z(w(0)))=\rho q_1(v_0)$. After multiplying $(j_1,b)$ by $\exp(\int_0^s(kM+T/2)\dd s')$, bound their absolute values by real functions $R,S_1$ on $[0,v_0]$ solving
\[
 R'=a_1 S_1,\qquad S_1'=b_1 R,\qquad
 a_1=\rho(k|M|+|T|/4),\quad b_1=|T|/\rho,\quad (R,S_1)(0)=(1,0).
\]
This comparison follows term by term in the iterated integral. Set $e=a_1-b_1=\rho(k|M|-|T|/\lambda)\ge0$ by \eqref{nr:compare}, and set $B(s)=\int_0^s b_1(s')\dd s'$. Since $R\ge1$, we may form $z=S_1/R$. Then
\[
 z'=b_1-a_1 z^2\le b_1(1-z^2),\qquad z\le\tanh B .
\]
Integrating $(\log R)'=(b_1+e)z$ yields the componentwise comparison
\[
 (R,S_1)\le\exp\left(\int e\tanh B\right)(\cosh B,\sinh B).
\]
At the real end $B=L/\rho$. By \eqref{nr:realT} and the twelve-trapezoid upper bound for $|T_1|$ in Corollary~\ref{nr:integrated},
\[
 L\le.83\,\frac{.832}{\pi/4}v_0\le.88v_0 .
\]
Indeed the mean of the increasing majorant $(\cos s)^{-1/2}$ over an initial interval is largest on the whole interval. Thus $2\rho\tanh B\le2L<1.96$ throughout. Restoring the diagonal factor and using \eqref{nr:compare} gives
\[
 -D_0+2\int e\tanh B
 \le -1.96X_1-.97L+1.96(X_1-L/\lambda)=-c_*L,\qquad
 c_*=1.96/\lambda+.97 .
\]
In particular, since $c_*>2/\rho$ for both values of $\lambda$,
\begin{align*}
 \e^{-D_0}(R^2+S_1^2)&\le\e^{-c_*L}\cosh(2L/\rho)\le1,\notag\\
  0\le-2\Phi&\le4\rho\e^{-D_0}RS_1\le F_j(L).
\end{align*}
The first inequality, the real energy comparison \eqref{nr:realenergy}, and $c(p)\asymp\langle p\rangle^{-1/3}$ on the real axis give polynomial growth of the row throughout the deformed region.
\end{proof}
\begin{lem}[An area bound vanishing at the real axis]\label{nr:close}
For each $j,k$ in \eqref{nr:kjs}, hypothesis \textup{(i)} of Proposition~\ref{nr:criterion} holds with $G:[0,\pi/4]\to\R$ given by
\begin{equation}\label{nr:decrement}
 G(v_0)=A_j-\Delta_j(v_0),\qquad
 \Delta_j(v_0)={\bf1}_{[0,.60]}(v_0)\big(A_j-F_j(.88v_0)\big).
\end{equation}
For every $X\ge0$ and $P_X$ as in \eqref{nr:heightkernel},
\begin{equation}\label{nr:gain}
 \int_0^{\pi/4}\Delta_j(v_0)P_X(v_0)\dd v_0
 \ge d_j\frac{X\cosh(1.75 X)}{\sinh X\cosh X}.
\end{equation}
The right side at $X=0$ is understood by continuity.
\end{lem}
\begin{proof}
The function $F_j$ is increasing up to its maximum at
\[
 t_*=\tfrac{\rho}{2}\operatorname{arctanh}(2/(\rho c_*)).
\]
For $j=2,1$ respectively we have $t_*\in(.595,.596),(.720,.721)$ and $F_j(t_*)<A_j$. Since $.88(.60)=.528<t_*$, \eqref{nr:Phi} gives the assertion about $G$.
For $h=.60$, $a_\pm=.88(c_*\pm 2/\rho)$ put, for $x>0$,
\[
 p(x)=\frac{1-\e^{-hx}}x,\qquad q(x)=\frac{1-(1+hx)\e^{-hx}}{x^2}.
\]
The mass and first moment of $\Delta_j$ are
\[
 M_0=A_j h-\rho(p(a_-)-p(a_+)),\qquad
 M_1=A_jh^2/2-\rho(q(a_-)-q(a_+)).
\]
Substitution gives $2M_0/\pi>d_j$ and $M_1/M_0<.19$ in each case. Since $2(1-2(.19)/\pi)>1.75$, Jensen's inequality for the hyperbolic cosine gives \eqref{nr:gain}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{nr:main}]
\leavevmode\MakeLinkTarget*{proof.nr:main}\label{pf:nr:main}%
\resultnav{Proof of Theorem \getrefnumber{nr:main}}
By Proposition~\ref{nr:reduction} take $k>0$. Suppose there is a nonzero solution as in either assertion of Theorem~\ref{nr:main}. For $k\ge.50$ take $j=2$. If $k\ge.40$ and $b_R\to0$ at both ends take $j=1$. Lemma~\ref{nr:close} gives \textup{(i)} of Proposition~\ref{nr:criterion}. Proposition~\ref{nr:budgetsec} and Lemma~\ref{nr:paths} give \textup{(ii)} with $B_\partial=C_j$, using the zero endpoint condition of \eqref{nr:formorder} in the second case as in the proof of Proposition~\ref{nr:criterion}.
Take $A_j,d_j$ from \eqref{nr:areaconst} and $C_j$ from \eqref{nr:budget}. For a fixed $X\ge0$ subtract the expression inside the supremum in \eqref{nr:test} from one, use \eqref{nr:tracebound} and \eqref{nr:gain} and multiply by $\sinh X\cosh X$. For $X>0$ the lower bound is
\[
 (1-A_j)\sinh X\cosh X+(A_j/2)\sinh X-C_j X\cosh X+d_j X\cosh(1.75X).
\]
In powers $X^{2n+1}/(2n+1)!$ for integers $n\ge0$ the coefficients are
\[
 D_{j,n}=(1-A_j)4^n+A_j/2-C_j(2n+1)+d_j(2n+1)1.75^{2n}.
\]
The first two coefficients and the bound needed for the remaining ones are
\[
 \begin{array}{c|ccc}
 j&D_{j,0}&D_{j,1}&d_j(1.75)^4\ \text{greater than}\\\hline
 2&.002&.0504375&.722\\
 1&.059&.1605&.975
 \end{array}
\]
Thus $d_j(1.75)^{2n}>C_j$ for $n\ge2$. All coefficients are at least $.002\cdot4^n$. Comparing with the series for $\sinh X\cosh X$ gives a gap of at least $.002$ before multiplication, also at $X=0$ by continuity. This contradicts \eqref{nr:test} in both cases.
\end{proof}
\section{Vanishing at both ends and the integral of the trace}\label{nr:logchannel}
\begin{thm}[Uniqueness with decay at both ends]\label{nr:nosilent}
\resultnav{Theorem \thethm. Uniqueness with decay at both ends}
Assume Definition~\ref{nr:stationary}. Let $k\in\R\setminus\{0\}$ and let $f,v\in H^1_{\rm loc}(\R;\C)$ solve \eqref{nr:sys}. If $b_R$ in \eqref{nr:out} tends to zero as $R\to\pm\infty$, then $f=v=0$.
\end{thm}

The \hyperref[pf:nr:nosilent]{proof} of Theorem~\ref{nr:nosilent} retains the contribution of $\int_\R f(p)\dd p$. The identity \eqref{nr:xzero} for the horizontal position cancels part of its coefficient before any absolute values are taken.
\begin{defn}[The two rays]\label{nr:logvars}
Fix $k>0$ and let $(f,v)$ satisfy the hypotheses of Theorem~\ref{nr:nosilent}. For $r>0$ use $x=\log(3r/2)$ and the coefficients $M,T,\eta,b,X,a_0$ of Definition~\ref{nr:loginputs}. For any function $h:\R\to\C$ write
\[
 h_e(r)=\frac{h(r)+h(-r)}{\sqrt2},\qquad h_o(r)=\frac{h(r)-h(-r)}{\sqrt2}.
\]
Write $D=-\ii\partial_x$, $D_p=-\ii\partial_p$. Define $F=(F_e,F_o)^t$, $U=(U_e,U_o)^t$ and $G=(G_e,G_o)^t$ as functions $\R\to\C^2$ of $x$ by
\begin{equation}\label{nr:logfields}
 F=r(f_e,f_o)^t,\qquad U=r(v_e,v_o)^t,\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad G=(D+\ii)F .
\end{equation}
Use the $L^2$ norm and the pairing $\langle h,g\rangle=\int_\R h^*g\,\dd x$ whenever the product is integrable. Let $\mathcal T:L^2(\R;\C)\to L^2(\R;\C)$ be the Fourier multiplier with symbol $\tanh(\pi\xi/2)$ in $x$. For smooth integrable $g:\R\to\C$ define $\mathcal C_{\rm R}$ by the principal value below, omitting $|x-y|\le\epsilon$ and taking $\epsilon\downarrow0$. Put
\begin{equation}\label{nr:logtransforms}
\begin{aligned}
 \mathcal T&=\tanh(\pi D/2),\qquad
 \mathcal C_{\rm R} g(x)=\frac{\ii}{\pi}\operatorname{pv}\int_\R
                  (\coth(x-y)-1)g(y)\dd y ,\\
 \mathcal N_* F&=(\mathcal C_{\rm R}G_e,\mathcal T G_o)^t,\qquad
 c_*=-\frac2\pi\int_\R F_e\dd x,\qquad e=(1,0)^t .
\end{aligned}
\end{equation}
\end{defn}
\begin{lem}[The constant term in the Fourier projection]\label{nr:rayidentity}
In \eqref{nr:logfields}, $F,U,G=O(r)$ at zero, and $F=O(r^{-2/3})$, $U,G=O(r^{-1/3})$ at infinity. Thus $F,U,MF,G$ belong to $L^2$ and $G,F$ to $L^1$. In particular $c_*=-(\sqrt2/\pi)\int_\R f(p)\dd p$. Moreover $\mathcal C_{\rm R}G_e\in L^2(0,\infty)$ in the $x$ coordinate. The system \eqref{nr:sys} becomes
\begin{align}
  J G&=k M F+T U,\label{nr:logsys}\\
  J(D+\ii)U&=k M U+\mathcal N_* F+c_* e .\notag
\end{align}
\end{lem}
\begin{proof}
By \eqref{nr:remainder} and the vanishing of both coefficient pairs in Lemma~\ref{nr:endlem}, $F=O(r^{-2/3})$ and $G,U=O(r^{-1/3})$ at infinity, with all three $O(r)$ at zero. This gives the asserted integrability. The change of derivatives on the two rays gives the first row. By \eqref{nr:hyperbolic}, $\mathcal T$ has principal value kernel $\ii/(\pi\sinh(x-y))$.
For the second row use $Nf=\ii\mathcal H_p D_p f$ by the sign of the Fourier multiplier. Multiply the integral in \eqref{nr:Hilbert} by $\ii r^2$ and pair the two integration points $\pm s$ with $s=\tfrac23\e^y>0$. The even output has kernel, without $\ii/\pi$,
\[
      \frac{2r^2}{r^2-s^2}=\coth(x-y)+1
\]
against $G_e(y)\dd y$. Replacing $+1$ by $-1$ contributes precisely $c_*$ since $\int G_e=\ii\int F_e$. In the odd output the kernel is $2r^3/(s(r^2-s^2))=1/\sinh(x-y)+2r/s$. The last term integrates to zero because $G_o/s=-\ii\partial_y f_o$ and $f_o$ vanishes at both ends of this log coordinate. These computations justify the end convention for $\mathcal C_{\rm R}$. For $\mathcal C_{\rm R}G_e$ separate a local principal value operator bounded on $L^2$, a convolution with an exponentially decreasing kernel and a multiple of $\int_x^\infty G_e(y)\dd y$. The last term is $O(\e^{-x/3})$ for $x>0$.
\end{proof}
\begin{lem}[Cancellation using the horizontal position]\label{nr:positionzero}
For $U_o$ from \eqref{nr:logfields}, with $X$ from \eqref{nr:logcoeff} and $m,X$ evaluated at $r=\tfrac23\e^x$,
\begin{equation}\label{nr:xzero}
                  \int_\R m X U_o\dd x=0 .
\end{equation}
\end{lem}
\begin{proof}
Extend $X$ oddly to $\R$. In the potential coordinate the identity is $\int_\R m X v\dd p=0$. Recall $A_s+\ii B_s=Q(\ii p)$ from Lemma~\ref{nr:realcoeff}. For a smooth function $h$ with $h'=O(|p|^{-\epsilon})$ at infinity for some $\epsilon>0$ use $Nh=\mathcal H_p h'$ with the integral of \eqref{nr:Hilbert}. From \eqref{nr:realidentities} and the boundary values of $Q$ we obtain
\begin{equation}\label{nr:steadysigns}
   A_s'=V B_s,\quad B_s'=m-VA_s,\quad
          N A_s=-B_s',\quad N X=m B_s ,
\end{equation}
where the primes in this display mean $\partial_p$. The last two follow by the Fourier sign of the holomorphic velocity in the lower half-plane and of $1/Q(\ii p)=m(A_s-\ii B_s)$. Indeed $D_p X=-\ii\re(1/Q(\ii p))$. On derivatives the sign formulas also follow by integrating the Cauchy kernel on lower semicircles, with no endpoint term since the velocity and the position have sublinear growth and their derivatives decay. Here is a direct check at infinity using only the profile data. For $z$ with $\re z\ge0$ and $t=|z|\ge1$, the inequality $|b+z|\ge(b+t)/\sqrt2$ in \eqref{nr:initsteady} gives
\[
 |Q(z)|\le\sqrt2 Q(t),\qquad |1/Q(z)|\le\sqrt2 / Q(t).
\]
Since $Q(t)\sim(3t/2)^{1/3}$ by \eqref{nr:Qscale}, differentiating the first representation gives
$|Q'(z)|\le2\int b(b+t)^{-2}\dd\nu(b)\le2Q(t)/t=O(t^{-2/3})$.
The position derivative is $1/Q(\ii\zeta)=O(|\zeta|^{-1/3})$ on the same semicircles. On the real line the bounds for higher derivatives follow from \eqref{nr:limits}.

For test functions $P_1,P_2\in C_c^\infty(\R;\C)$ pair the first row of \eqref{nr:sys} with $P_2$, the second with $P_1$, and integrate by parts. This gives
\[
 k\int m(\bar P_1 v+\bar P_2 f)\dd p
  =\int\big(\overline{D_p P_2-NP_1}f+\overline{D_p P_1-V P_2}v\big)\dd p.
\]
The cutoff argument below allows the growing tests $(P_1,P_2)=(A_s,-\ii B_s)$ and $(X,0)$. For the first pair the right side vanishes by \eqref{nr:steadysigns}. For $(X,0)$ it is then $\ii\int m(A_s v+\ii B_s f)\dd p=0$, proving \eqref{nr:xzero}. To justify the growing tests, use smooth compact cutoffs in $p$ and pass to the limit by \eqref{nr:remainder}. More precisely, let $0\le d\le 2/3$ and $|\partial_p^j h|\le C_j\langle p\rangle^{d-j}$ for $0\le j\le2$. Take $\chi$ as in \eqref{nr:cutder}. Then $N(\chi(p/R)h)=O(\langle p\rangle^{d-1})$ uniformly for $R\ge1$. On an enlarged annulus this follows by scaling and subtracting the first Taylor term. Away from the annulus use the bound $C(\langle p\rangle+|s|)^{-2}$ for the kernel. These bounds are integrable against the indicated remainders, and the cutoffs converge locally also after applying $N$. In particular \eqref{nr:xzero} uses the equation through the crest.
\end{proof}
\begin{lem}[An inequality for $F$]\label{nr:loginequality}
For $F$ in \eqref{nr:logfields} set $Z_0=(JD-k M)F\in L^2(\R;\C^2)$. Then
\begin{equation}\label{nr:loglower}
 0\ge a_0(\|Z_0\|^2+\|F\|^2)+2k\im\langle J M F,\mathcal N_* F\rangle .
\end{equation}
\end{lem}
\begin{proof}
Multiply the second equation of \eqref{nr:logsys} by the conjugate of $J T U$ and take twice the imaginary part. Use the first equation. The multiplier $\mathcal T$ is self-adjoint and the convolution kernel $\ii\coth(x-y)$ is Hermitian. Thus
\begin{align}
 0={}&\int(2T+T')|U|^2\dd x
           +\frac2\pi\left|\int F_e\dd x\right|^2\notag\\
   &+2k\im\langle J M F,\mathcal N_* F\rangle
           -2\im\int T\overline{U_o} c_* \dd x .\label{nr:logvir}
\end{align}
Here the square comes from $-2\im\langle G_e,\mathcal C_{\rm R}G_e\rangle$, including the constant $-1$ in the kernel. Truncation on both ends justifies these pairings even though the separate terms in the second row of \eqref{nr:logsys} need not all be in $L^2$. The discarded derivative boundary terms tend to zero by the bounds on $U$. Products with $M U$ or $c_*$ are absolutely integrable since $M=O(r^{1/3})$ on the right, and $U=O(r^{-1/3})$ there for the constant term. For the term with $M|U|^2$ use $M|U|^2=O(r^{-1/3})$.

In the last integral replace $T$ by $T-2mX/3$ using \eqref{nr:xzero}. By Cauchy--Schwarz and \eqref{nr:logdata}, its absolute contribution is at most
\[
     \frac2\pi\left|\int F_e\dd x\right|^2
                       +\int (2T+T'-a_0T^2)|U|^2\dd x .
\]
Thus we have allowed an arbitrary value of $\int_\R f(p)\dd p$. Put $Z_0=(J D-k M) F$. From \eqref{nr:logsys},
\[
          \|T U\|^2=\|Z_0+\ii J F\|^2=\|Z_0\|^2+\|F\|^2
\]
since $\langle DF,F\rangle$ and $\langle M F,J F\rangle$ are real. This proves \eqref{nr:loglower}.
\end{proof}
\begin{lem}[The odd entry of $F$]\label{nr:interchange}
Let $g=F_o$ be the second entry of $F$ in \eqref{nr:logfields}. On smooth integrable functions of $x$ define $\mathcal C_{\rm L}$ by replacing $\coth-1$ in \eqref{nr:logtransforms} by $\coth+1$. Then
\begin{align}
 2k\im\langle J M F,\mathcal N_*F\rangle
   &=2\re\langle k M F_e,\mathcal L g\rangle,\label{nr:logcross}\\
 \mathcal L
   &=-\ii\big[(D+\ii)\mathcal T-M^{-1}(D-\ii)\mathcal C_{\rm L}M\big]
       =b\mathcal T+\ii K_0 .\notag
\end{align}
Here $Q_0,K_0$ act by integration of the kernels in \eqref{nr:logkernels} against $\dd y$. The operator identity holds on $C_c^\infty(\R;\C)$, and $b\mathcal T+\ii K_0$ defines the bounded extension of $\mathcal L$ to $L^2(\R;\C)$.
\end{lem}
\begin{proof}
The adjoint of $\mathcal C_{\rm R}$ in pairings of test functions is $\mathcal C_{\rm L}$. Directly,
\[
 M^{-1}\mathcal C_{\rm L} M=\mathcal T+\ii Q_0,\qquad
 M^{-1}(D-\ii)M=D-\ii(2-\eta).
\]
Indeed $\e^{x-y}M(y)/M(x)=S(r)/S(s)$. Interchanging the arguments in the term with $\mathcal C_{\rm R}$ changes the sign of its imaginary part. Substitution gives \eqref{nr:logcross}.
These computations first hold with compact smooth entries. They pass to the indicated $F$ by cutoff and smoothing. In the $\mathcal C_{\rm R}$ term the convolution away from the pole is bounded by the $L^1$ norm of the differentiated entry, and the factor $M g$ is integrable. The local singular term is bounded on $L^2$. On the right each kernel norm is at most its $\mathcal P$ by the integral triangle inequality in $L^2$.
\end{proof}
\begin{lem}[Positivity on the odd entry]\label{nr:positiveodd}
With $\mathcal L=b\mathcal T+\ii K_0$ from Lemma~\ref{nr:interchange}, for every nonzero $g\in H^1(\R;\C)$,
\begin{equation}\label{nr:logquad}
 a_0^2\|g\|^2+2a_0\re\langle Dg,\mathcal L g\rangle-\|\mathcal L g\|^2>0 .
\end{equation}
\end{lem}
\begin{proof}
Let $h=\mathcal T g\in H^1(\R;\C)$. Define $\mathcal O:H^1\to L^2$ by the Fourier multiplier $\xi\coth(\pi\xi/2)$, with value $2/\pi$ at $\xi=0$. Thus $Dg=\mathcal O h$. We use the following kernel formula, first on Schwartz functions, and the inequalities between the symbols,
\begin{align*}
 \mathcal O h(x)&=\tfrac2\pi h(x)+\tfrac1\pi\operatorname{pv}
       \int\frac{h(x)-h(y)}{\sinh^2(x-y)}\dd y,\\
 0&\le \mathcal O-2/\pi\le (\pi/6)D^2 .
\end{align*}
For the identity use $1/\sinh^2 t=4\sum_{n\ge1}n\e^{-2n|t|}$ against $1-\cos(\xi t)$ and the partial fractions for $\coth$. The inequality follows from $1-\cos(\xi t)\le\xi^2t^2/2$ and $\int_\R t^2/\sinh^2 t\dd t=\pi^2/3$. In particular for $u\in H^2(\R;\C)$ one has $\|(\mathcal O-2/\pi)u\|_2\le(\pi/6)\|u''\|_2$.

For the product with the positive real function $b$, symmetrize the integral off the diagonal. Twice the real part of $(\bar h(x)-\bar h(y))(b(x)h(x)-b(y)h(y))$ is
\[
 (b(x)+b(y))|h(x)-h(y)|^2
       +(b(x)-b(y))(|h(x)|^2-|h(y)|^2).
\]
The centered second difference of $b$ is bounded by $\|b''\|_\infty t^2$. It follows that
\[
 2\re\langle\mathcal O h,bh\rangle\ge
             \int\left(\tfrac4\pi b-\tfrac\pi6\|b''\|_\infty\right)|h|^2\dd x.
\]
Use first smooth entries and truncate symmetrically at the pole. The bound passes to $H^1$ by density. The mixed terms of \eqref{nr:logquad} equal $2\re\langle h,\ii(a_0\mathcal O-b)K_0 g\rangle$. By \eqref{nr:logcaps} of Proposition~\ref{nr:logbounds},
\[
 \|(a_0\mathcal O-b)K_0 g\|
      \le(1.27+.89 a_0\pi/6)\|g\|<2.781\|g\|.
\]
Finally \eqref{nr:eta08} gives $2.2\le b\le3$, and
\[
 \min_{z\in\{2.2,3\}}(4a_0 z/\pi-z^2)-.41 a_0\pi/6>2.66.
\]
The left side of \eqref{nr:logquad} is at least
\[
 (a_0^2-2.70^2)\|g\|^2+2.66\|h\|^2-2(2.781)\|g\|\|h\|.
\]
Since $3.2076\cdot2.66>2.781^2$, this proves \eqref{nr:logquad}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{nr:nosilent}]
\leavevmode\MakeLinkTarget*{proof.nr:nosilent}\label{pf:nr:nosilent}%
\resultnav{Proof of Theorem \getrefnumber{nr:nosilent}}
By Proposition~\ref{nr:reduction} take $k>0$. Use $g=F_o\in H^1$ by Lemma~\ref{nr:rayidentity} and write $Z_0=(Z_{0,e},Z_{0,o})^t$ as in Lemma~\ref{nr:loginequality}. Since $k M F_e=Dg-Z_{0,e}$, substitute \eqref{nr:logcross} into \eqref{nr:loglower}, multiply by $a_0$ and complete the square to obtain
\[
\begin{aligned}
 0\ge{}&\|a_0Z_{0,e}-\mathcal Lg\|^2
       +a_0^2(\|Z_{0,o}\|^2+\|F_e\|^2)\\
       &+a_0^2\|g\|^2+2a_0\re\langle Dg,\mathcal L g\rangle-\|\mathcal L g\|^2 .
\end{aligned}
\]
Lemma~\ref{nr:positiveodd} forces $g=0$, and then $F_e=0$. The first row of \eqref{nr:logsys} gives $U=0$ since $T=rV>0$. Hence $f=v=0$.
\end{proof}
\section{Reflection at the crest and outgoing uniqueness}\label{nr:certificate}
For the remaining case $b_+b_-\ne0$ at the right end, we use the real quadratic form \eqref{nr:fluxfinal}. We first obtain a boundary identity for a linear combination of two solutions.
\begin{lem}[Choice of a reflected solution]\label{nr:both}
Fix $k>0$, with $D=-\ii\partial_p$. Let $w:\R\to\C^2$ be a locally $H^1$ solution of \eqref{nr:sys} and \eqref{nr:out} with $b_+b_-\ne0$ at the right end in Lemma~\ref{nr:endlem}. For every $z\in\C\setminus\{0\}$ define
\begin{equation}\label{nr:combination}
 w^\natural(p)=\overline{w(-p)},\qquad
 (f(p),v(p))^t=z w(p)+\bar z w^\natural(p).
\end{equation}
This pair is a nonzero solution of \eqref{nr:sys}, invariant under reflection followed by complex conjugation. Its current $\mathcal J(p)=2\re(\overline{f(p)}v(p))-|f(p)|^2$ tends to zero at both ends. For at least one choice of $z$,
\begin{equation}\label{nr:select}
                   D f(0)=0,\qquad v(0)=-k f(0)/c_0 .
\end{equation}
\end{lem}
\begin{proof}
The operators $D,N$ commute with reflection followed by conjugation, and $m,V$ are real and even. Hence $w^\natural$ solves \eqref{nr:sys} with the ends interchanged. The two fields are independent since their nonzero coefficient pairs occur at different ends. For every complex combination the current tends to zero at each end by \eqref{nr:current} and reflection. At each end one field has vanishing coefficients, so the cross terms tend to zero by \eqref{nr:remainder}.
For $w=(w_1,w_2)^t$ put $d_0=Dw_1(0)$. Then $Df(0)$ in \eqref{nr:combination} is $2\re(z d_0)$. Take $z=\ii\overline{d_0}$ if $d_0\ne0$, and $z=1$ otherwise. The first equation of \eqref{nr:sys} then gives the second equality in \eqref{nr:select} since $S(0)=1$.
The required regularity follows from Lemma~\ref{nr:travel}.
\end{proof}
\begin{defn}[Quadratic functional with a boundary term]\label{nr:fluxfunctional}
Let $r=|p|>0$, $x=\log r$ as in \eqref{nr:excoeff} and $D=-\ii\partial_p$. Use dots for $\partial_x$ and primes for $\partial_r$. For a smooth function $f:\R\to\C$ satisfying $f(-p)=\overline{f(p)}$, let $F,G:[0,\infty)\to\R$ be its real and imaginary parts on the positive half-line. Thus
\begin{equation}\label{nr:reflected}
 f(r)=F(r)+\ii G(r),\qquad f(-r)=F(r)-\ii G(r),\qquad r>0 ,
\end{equation}
and $G(0)=0$. Let $h:[0,\infty)\to(0,\infty)$ be smooth with $\partial_r^j(h-1)=O_j(r^{-2-j})$ as $r\to\infty$ for each integer $j\ge0$. Define an odd weight $W:\R\to\R$ by $W(0)=0$ and the following formulas for $r>0$. Retain $\ell,T$ from Definition~\ref{nr:exinputs},
\begin{equation}\label{nr:oddweight}
 W(r)=h(r) S(r),\quad W(-r)=-W(r),\qquad
 \ell=-\dot c/c,\qquad T=rV(r).
\end{equation}
For a compactly supported $f$ as above and $k>0$ put $v=(D-km)f/V$ on $\R$. Define the real quadratic functional $Q[f]$ at fixed $k,h$ by
\begin{align}
 Q[f]={}& k^2\frac{h(0)}{c_0} F(0)^2
    +\int_0^\infty\!\big[-(hc)'|v|^2-2k h'\re(\bar f v)\big]\dd r
    +\tfrac12\mathfrak W(W),\label{nr:realQ}\\
 \mathfrak W(W)={}&2\im\int_\R W\,\overline{Df}\,Nf\dd p .\notag
\end{align}
For $f$ in \eqref{nr:combination} and $R>0$, take $\chi\in C_c^\infty(\R;\R)$ even, equal to one on $[-1,1]$ and zero outside $[-2,2]$. Form the compact test and its second entry by
\begin{equation}\label{nr:compacttest}
 f_R(p)=\chi(p/R)f(p),\qquad v_R=(D-km)f_R/V .
\end{equation}
\end{defn}
\begin{lem}[The contribution at the crest]\label{nr:jump}
\resultnav{Lemma \thethm. The contribution at the crest}
For $(f,v)$ in \eqref{nr:combination} and $h$ in Definition~\ref{nr:fluxfunctional} put $\mathcal B(r)=h(r)(c(r)|v(r)|^2+2k\re(\overline{f(r)}v(r)))$ for $r>0$. Then
\begin{equation}\label{nr:signedcrest}
 -\mathcal B(0+)=\frac{h(0)}{c_0}
                    \big(k^2F(0)^2-|Df(0)|^2\big).
\end{equation}
For $f_R$ and $Q$ of Definition~\ref{nr:fluxfunctional},
\begin{equation}\label{nr:jumpvalue}
 \lim_{R\to\infty}Q[f_R]=\frac{h(0)}{c_0}|Df(0)|^2 .
\end{equation}
In particular the choice \eqref{nr:select} gives
\begin{equation}\label{nr:realQlimit}
                           \lim_{R\to\infty}Q[f_R]=0 .
\end{equation}
\end{lem}
\begin{proof}
On each open half-line, differentiating in $p$ and using \eqref{nr:sys} gives
\[
 \partial_p\big(W(V|v|^2+2km\re(\bar f v))\big)
       =\partial_p(WV)|v|^2+2k\partial_p(Wm)\re(\bar f v)
                          -2W\im(\overline{Df} Nf).
\]
The boundary term at either infinity vanishes by $\mathcal J\to0$, $|f|=O(r^{-1/12})$, $|v|=O(r^{1/12})$ and $c=O(r^{-1/3})$. The differentiated quantity equals $\mathcal B(r)$ for $p=r>0$ and $-\mathcal B(r)$ for $p=-r$. By the first equation of \eqref{nr:sys},
\[
 \mathcal B(r)=\frac{h(r)}{c(r)}\big(S^2|Df|^2-k^2|f|^2\big).
\]
Integrating on the two open half-lines gives $-2\mathcal B(0+)$ from the inner endpoints. Since $S(0)=1$ this proves \eqref{nr:signedcrest} after division by two. The ordinary derivative terms are integrable. Replacing $(f,v)$ by \eqref{nr:compacttest} gives the same limits in these terms, since $v_R-\chi(p/R)v=-\ii\chi'(p/R)f/(R V)$ is $O(|f|)$ on $R\le |p|\le2R$ by $V^{-1}=O(r)$.
For the last term replace $N$ by $N-D$ inside the imaginary part. The combination satisfies the two-ended bound in Lemma~\ref{nr:endlem}, hence
\[
 \|(N-D)(f_R-f)\|_2=O(R^{-11/6}),\qquad
 \|W D f_R\|_2=O(R^{5/12}).
\]
The first bound is also in \eqref{nr:cutder}. For the second use $Df=O(r^{-3/4})$. On each dyadic shell $r\asymp R$ one has $\|(N-D)f\|_{L^2(\dd p)}=O(R^{-3/2})$ by \eqref{nr:shellN}. The cutoff derivative against $(N-D)f$ tends to zero by the same estimates and the original integral with $N-D$ is absolutely convergent.
Since \eqref{nr:realQ} uses $k^2h(0)F(0)^2/c_0$ in place of \eqref{nr:signedcrest}, we get \eqref{nr:jumpvalue}. Equation \eqref{nr:select} proves \eqref{nr:realQlimit}.
\end{proof}
\begin{defn}[Two real derivative entries]\label{nr:fluxentries}
For a compact test in Definition~\ref{nr:fluxfunctional} use $F,G$ from \eqref{nr:reflected} and put $r=\e^x$. Define four real functions on $\R$ by
\begin{equation}\label{nr:derivativevars}
 g=r^{5/6}F',\quad u=r^{5/6}G',\quad z=k r^{1/6} F,\quad w_1=k r^{1/6} G .
\end{equation}
For $y\in\R$ put $s=\e^y$. Define the real kernels
\begin{align}
 E_W(x,y)&=\frac{(rs)^{1/6}}{\pi}
       \left(\frac{W(r)-W(s)}{r-s}+\frac{W(r)+W(s)}{r+s}\right),\notag\\
 O_W(x,y)&=\frac{(rs)^{1/6}}{\pi}
       \left(\frac{W(r)+W(s)}{r+s}-\frac{W(r)-W(s)}{r-s}\right).\label{nr:eoforms}
\end{align}
Use $W'(r)$ for the difference quotient at $s=r$. In pairings these kernels act by integration in $\dd y$ and the outer integral uses $\dd x$. For any smooth $b:[0,\infty)\to\R$ with $\lim_{r\to\infty}b(r)=0$, put $\lambda=kF(0)$ and define real functions of $x$ by
\begin{align}
 A&=c(\ell h-\dot h)r^{1/3}/T^2,\quad B=\ell h/T,\quad
 C=r^{-1/3}\partial_x(1/c-b),\qquad d=(h-1)/c+b.\label{nr:ABC}
\end{align}
\end{defn}
\begin{lem}[Expression in the two real entries]\label{nr:fluxreal}
The kernels \eqref{nr:eoforms} are symmetric, and for compact tests satisfying \eqref{nr:select} one has
\begin{align}
 Q[f]={}&(1/c_0-b(0))\lambda^2+\langle u,E_W u\rangle-\langle g,O_W g\rangle\notag\\
 &+\int_\R\big[A(g^2+u^2)+C(z^2+w_1^2)+2B(w_1 g-z u)
                    -2 k d(z g+w_1 u)\big]\dd x .\label{nr:before}
\end{align}
\end{lem}
\begin{proof}
Symmetrizing the principal value for $\sgn D$ applied to $Df$ gives
\[
 \tfrac12\mathfrak W(W)=\langle u,E_W u\rangle-\langle g,O_W g\rangle .
\]
Indeed the even derivative entry of $Df$ is $G'$ and the odd one is $-\ii F'$. The sum kernel between opposite rays is locally integrable at their common origin. Symmetric truncation before interchange and then dominated convergence give the formula also with the jump in $W$.
Expand $v$ in \eqref{nr:realQ} using $D f=G'-\ii F'$ on the right. The coefficient of $k^2 |f|^2$ in $\dd r$ is $(h/c)'$. Split $h/c=1/c-b+d$, integrate the derivative of $d$ by parts and include $-d(0)\lambda^2$ at zero. This is precisely \eqref{nr:before}. The separate terms after this rearrangement are used only on the compact fields. Their limits individually are not needed.
\end{proof}
\begin{defn}[The homogeneous kernels]\label{nr:wedgeflux}
Use $\beta,s_*,C_*,D_1,D_2,a_1,a_2$ of \eqref{nr:excoeff} and \eqref{nr:formcoeff}. Use $D_i$ also for the operators $(D_i g)(x)=\int_\R D_i(x-y)g(y)\dd y$ on $L^2(\R)$, $i=1,2$. Put
\begin{equation}\label{nr:homogeneous}
 A_{\rm w}=\beta s_*,\qquad W_*(r)=s_* r^{2/3},\qquad
 O_*=O_{W_*},\quad E_*=E_{W_*}
\end{equation}
in \eqref{nr:eoforms}.
\end{defn}

\begin{lem}[Mixed derivative identity]\label{nr:nullflux}
For $g,u,z,w_1$ of \eqref{nr:derivativevars} associated with any compact test in Definition~\ref{nr:fluxfunctional},
\begin{equation}\label{nr:fluxid}
            \langle w_1,D_1 g\rangle+\langle z,D_2 u\rangle=0 .
\end{equation}
\end{lem}
\begin{proof}
For the endpoint calculation allow arbitrary compactly supported real $C^1$ functions $F,G$ on $[0,\infty)$. Define $\Phi,\Psi:\R\to\R$ by $\Phi(x)=F(\e^x)$, $\Psi(x)=G(\e^x)$. Denote their $x$ derivatives by primes. Then
\[
 (g,u)=\e^{-x/6}(\Phi',\Psi'),\qquad (z,w_1)=k\e^{x/6}(\Phi,\Psi).
\]
Both derivatives are integrable, for instance $\|\Phi'\|_1=\int_0^\infty|F'(r)|\dd r$. Interchange the two arguments in the second pairing. The two resulting kernels coincide because
\[
 \e^{-t/6}D_2(-t)=\e^{t/6}D_1(t)
    =K(t):=\frac{\beta}{\pi}\frac{\e^{2t/3}}{1+\e^t}.
\]
The sum of the two absolute integrals is at most
$|k|\|K\|_1(\|\Psi\|_\infty\|\Phi'\|_1+\|\Phi\|_\infty\|\Psi'\|_1)$.
Also $\int K(t)\dd t=(\beta/\pi)\int_0^\infty v^{-1/3}(1+v)^{-1}\dd v=2/3$ by the beta integral. Thus Fubini's theorem with $x=y+t$ gives
\begin{align*}
 \langle w_1,D_1 g\rangle+\langle z,D_2 u\rangle
   &= k\int_\R K(t)\int_\R \partial_y\big(\Phi(y)\Psi(y+t)\big)\dd y\dd t\\
   &=-\tfrac23 k F(0)G(0).
\end{align*}
At fixed $t$ the product tends to zero at $+\infty$ and to $F(0)G(0)$ at $-\infty$. The reflected field has $G(0)=0$, which proves \eqref{nr:fluxid} without requiring $F(0)=0$.
\end{proof}
\begin{lem}[Fourier multipliers and lower bounds]\label{nr:wedgemult}
With the Fourier convention of \eqref{nr:hyperbolic} and, in this calculation only, $a=\sqrt3/2$, $c=\cosh(\pi\xi)$, the four multipliers are
\begin{equation}\label{nr:wedgesigns}
 O_*:\ \frac{s_*}{c+a},\qquad E_*:\ \frac{s_*}{c-a},\qquad
 D_1:\ \frac{\beta}{c},\qquad D_2:\ \frac{\beta}{\cosh(\pi(\xi-\ii/3))}.
\end{equation}
For real $g,u\in L^2(\R)$ put $l=D_1 g$, $j=D_2 u$. Then
\begin{align}
 -\langle g,O_*g\rangle&\ge -2s_*\langle g,l\rangle+\|l\|^2/a_1,\label{nr:gem}\\
 \langle u,E_*u\rangle&\ge 2s_*\langle u,j\rangle+\|j\|^2/a_2 .\label{nr:uem}
\end{align}
\end{lem}
\begin{proof}
In the variable $t=x-y$ the first two kernels in the order of \eqref{nr:wedgesigns} become
\[
  \frac{2s_*}{\pi}\frac{\sinh(t/6)}{\sinh t},\qquad
  \frac{2s_*}{\pi}\frac{\sinh(5t/6)}{\sinh t}
\]
respectively. Use \eqref{nr:hyperbolic} with exponents $1/6$ and $5/6$. For $1/(2\cosh(t/2))$ use $v=\exp(t)$ and the beta integral with exponent $1/2-\ii\xi$.
The shift by $-\ii/3$ accounts for $\e^{-t/3}$ in $D_2$. By Plancherel, after division by the squared moduli of the multipliers of $D_1,D_2$ and multiplication by $C_*$ the required inequalities reduce to
\[
  2c-\frac{\sqrt3\,c^2}{c+a}\ge1.07,\qquad
  \frac{\sqrt3(c^2-3/4)}{c-a}-c\ge2.22 .
\]
Both left sides are increasing on $[1,\infty)$ and at one exceed the stated bounds. These inequalities are independent of frequency $k$.
\end{proof}
\begin{prop}[Lower bound on the full profile]\label{nr:complete}
\resultnav{Proposition \thethm. Lower bound on the full profile}
For $k>0$ and the compact tests in Lemma~\ref{nr:fluxreal} use \eqref{nr:ABC} and put $l=D_1g$, $j=D_2u$, $E^\circ=E_W-E_*$ and $O^\circ=O_W-O_*$. Then
\begin{align}
 Q[f]\ \ge\ &(1/c_0-b(0))\lambda^2+\langle u,E^\circ u\rangle
                                  -\langle g,O^\circ g\rangle \notag\\
 &+\int_\R\big[\mathcal L_k+
       a_1^{-1}|l-a_1(s_*g+w_1)|^2
       +a_2^{-1}|j+a_2(s_*u-z)|^2\big]\dd x ,\label{nr:completeflux}\\
 \mathcal L_k={}&
  A(g^2+u^2)+C(z^2+w_1^2)+2B(w_1 g-zu)-2 k d(zg+w_1u)\notag\\
 &\hspace{20mm}-a_1(s_*g+w_1)^2-a_2(s_*u-z)^2 .\notag
\end{align}
In the homogeneous case $A=A_{\rm w}$, $B=\beta$, $C=C_*$, $d=0$ and $W=W_*$, the bound is strictly positive on nonzero compact tests supported away from the vertex.
\end{prop}
\begin{proof}
Subtract twice \eqref{nr:fluxid} from \eqref{nr:before}, apply \eqref{nr:gem} and \eqref{nr:uem} to the homogeneous parts and complete the two squares. This gives \eqref{nr:completeflux}. For the homogeneous wedge the boundary term vanishes on the specified tests, as do the two difference kernels. Direct substitution gives
\[
        \mathcal L_k=(C_*-a_1)(w_1+s_* g)^2
                            +(C_*-a_2)(z-s_* u)^2 .
\]
Since $C_*>a_i$ for $i=1,2$, equality forces $D_1g=D_2u=0$. By \eqref{nr:wedgesigns}, $g=u=0$ and compact support gives $f=0$.
\end{proof}
\begin{defn}[Exterior coefficients]\label{nr:fluxouter}
Use $L,R_*,s,s_*,\ell,\eta$ as in \eqref{nr:excoeff} and take $h$ in \eqref{nr:formcoeff}, so that $h(0)=10$. In \eqref{nr:ABC} let $b:[0,\infty)\to\R$ be any smooth function satisfying
\begin{equation}\label{nr:bexterior}
 b(r)=.042 r^{-1/3}\qquad(r\ge R_*).
\end{equation}
\end{defn}

\begin{lem}[Elimination of the undifferentiated entries]\label{nr:exterior}
Use $h,b$ of Definition~\ref{nr:fluxouter}. For $x\ge L$, $r=\e^x$, $0\le k\le1/2$ and arbitrary real values $g,u,z,w_1$, the expression $\mathcal L_k$ in \eqref{nr:completeflux} satisfies
\begin{equation}\label{nr:outside}
            \mathcal L_k\ge r^{-2/3}(.017g^2+.005u^2).
\end{equation}
\end{lem}
\begin{proof}
Put $p_1=w_1+s_*g$, $p_2=z-s_*u$, $D_*=B-s_* C$, $J_{\rm e}=A-2s_*B+s_*^2 C$. Completion in $p_1,p_2$ gives the lower bound
\[
 J_{\rm e}(g^2+u^2)-\frac{(D_* g-k d u)^2}{C-a_1}
                     -\frac{(D_*u+k d g)^2}{C-a_2}.
\]
Here $C>a_i$ for $i=1,2$ by the bound below. In fact $A=s(\ell h-\dot h)/T$, $C=\ell/(s T)+.014r^{-2/3}$, and
\[
 J_{\rm e}=\frac{\ell h(s-s_*)^2}{s T}
   +\frac{-s\dot h-s_*^2(h-1)\ell/s}{T}+.014s_*^2 r^{-2/3}
                \ge .024 r^{-2/3}.
\]
The middle numerator is nonnegative since $-\dot h/(h-1)=2r/(r+.35)$. By \eqref{nr:tailcoeffactual} of Proposition~\ref{nr:extbounds}, $C\ge.438$,
\[
 r^{1/3}|D_*|\le r^{1/3}(\ell/T)|h-s_*/s|
                    +.014s_* r^{-1/3}<.003,\qquad r^{1/3}|k d|<.0212 .
\]
Replace $C$ by $.438$ in the two denominators before expanding the squares. Both denominators stay positive, so this gives a lower bound. Write
\[
 U_i=(.438-a_i)^{-1},\qquad D=.003,\qquad K=.0212 .
\]
After factoring out $r^{-2/3}$, the two diagonal entries are bounded below by
\[
 .024-U_1D^2-U_2K^2>.0217,\qquad
 .024-U_1K^2-U_2D^2>.0068 .
\]
The mixed terms have opposite signs. The off-diagonal entry is
$r^{2/3}D_* k d(U_1-U_2)$ and hence has modulus at most $DK|U_1-U_2|<.0022$. Subtracting the target diagonal leaves positive diagonal entries and determinant at least $.0047\cdot.0018-.0022^2>0$.
\end{proof}
\begin{prop}[Reduction to \eqref{nr:fluxfinal}]\label{nr:reduced}
\resultnav{Proposition \thethm. Reduction to the real quadratic form}
Let $0<k<1/2$. Suppose a solution of \eqref{nr:sys}, \eqref{nr:out} has $b_+b_-\ne0$ at the right end. Choose $(f,v)$ in \eqref{nr:combination} satisfying \eqref{nr:select}, and take $h,b$ of Definition~\ref{nr:fluxouter}. For each $R>0$ and $f_R$ of \eqref{nr:compacttest} there exist $q_{1,R},q_{2,R}\in L^2(\R;\R)$ and $\lambda_R,t_{1,R},t_{2,R}\in\R$ such that
\begin{equation}\label{nr:reducedbound}
 \mathcal Q_k(q_{1,R},q_{2,R},\lambda_R,t_{1,R},t_{2,R})
                    \le Q[f_R]\longrightarrow0 .
\end{equation}
On each fixed compact interval of $x$ one has, for all sufficiently large $R$,
\begin{equation}\label{nr:reducedentries}
 q_{1,R}(x)=r^{5/6}F'(r)/n_1(x),\qquad q_{2,R}(x)=r^{5/6}G'(r)/n_2(x),
 \qquad r=\e^x ,
\end{equation}
where $F,G$ are the real and imaginary parts on the right of the selected combination before cutoff.
\end{prop}
\begin{proof}
Apply \eqref{nr:reflected} and \eqref{nr:derivativevars} to $f_R$, which satisfies \eqref{nr:select} since $\chi=1$ near zero. In this proof suppress the subscript $R$ on the resulting entries. With $n_i$ from \eqref{nr:normfactors}, set $q_1=g/n_1$, $q_2=u/n_2$ and $\lambda=kF(0)$. The field is compactly supported in $p$ but may extend to $x=-\infty$. There $g,u=O(r^{5/6})$ and $n_i\asymp r^{1/3}$, so $q_i=O(r^{1/2})$ and $q_i\in L^2(\dd x)$.
With $h$ as in \eqref{nr:formcoeff}, the coefficients $A,B$ there agree with \eqref{nr:ABC}. For entries compactly supported in $x$, \eqref{nr:normalized} and \eqref{nr:eoforms} give
\begin{equation}\label{nr:rescaledkernels}
 \sum_i\langle q_i,K_i q_i\rangle
          =\langle u,E^\circ u\rangle-\langle g,O^\circ g\rangle .
\end{equation}
The minus sign in front of $O^\circ$ changes the sign of the sum quotient for $i=1$. The difference quotient has the same sign for both $i$.
To apply \eqref{nr:rescaledkernels}, first restrict its entries to $x\ge-M$. As $M\to\infty$, the normalized pairings converge by Lemma~\ref{nr:domain}, the homogeneous pairings by \eqref{nr:wedgesigns}, and the $W$ pairings by the absolute integrability at the origin in \eqref{nr:eoforms}. This restriction is used only for the kernel identity. In particular the crest value in \eqref{nr:completeflux} stays unchanged.

Apply \eqref{nr:completeflux} to $f_R$ and use \eqref{nr:outside} beyond $L$, dropping the last two squares there. Inside, expand the squares again. For $i=1,2$ use $\rho_i$ from \eqref{nr:primitives} and take the moments
\begin{equation}\label{nr:testmoments}
 t_i=\frac{\beta}{\pi}\int_L^\infty
            \e^{\rho_i(L-y)} n_i(y)q_i(y)\dd y.
\end{equation}
The cutoff makes each integral finite. Substitution restores the original convolutions in $l,j$. For general inputs $t_1,t_2$ are independent real numbers and these integrals are never required. We have $P=kF$, $H=kG$ on the interior, $z=\e^{x/6}P$, $w_1=\e^{x/6}H$. In the term with $C$ integrate $\partial_x(1/c-b)(P^2+H^2)$ by parts. The lower boundary cancels the multiple of $\lambda^2$ in \eqref{nr:completeflux}. The upper one gives $a_{\mathcal Q}(P(L)^2+H(L)^2)$ by \eqref{nr:bexterior}, and $(1/c-b)+d=h_c$. On $x\le L$ we have $A(g^2+u^2)=q_1^2+q_2^2$, while the right side of \eqref{nr:outside} gives that same sum for $x>L$ by \eqref{nr:normfactors}. These are exactly the terms in \eqref{nr:fluxfinal}, so $Q[f_R]\ge\mathcal Q_k$. Now use \eqref{nr:realQlimit}. The derivative formulas hold wherever the cutoff is identically one.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{nr:allk}]
\leavevmode\MakeLinkTarget*{proof.nr:allk}\label{pf:nr:allk}%
\resultnav{Proof of Theorem \getrefnumber{nr:allk}}
By Proposition~\ref{nr:reduction} it suffices to consider $k>0$ at unit crest speed. If $k\ge1/2$, Theorem~\ref{nr:main} gives $f=v=0$. Suppose $0<k<1/2$. By \eqref{nr:out} and Lemma~\ref{nr:endlem} the left coefficient pair vanishes, and $|b_+|^2=|b_-|^2$ at the right end by \eqref{nr:current}. If $b_+=b_-=0$ there, the same lemma gives $b_R\to0$ at both ends and Theorem~\ref{nr:nosilent} applies.

Otherwise $b_+b_-\ne0$. For the reflected combination \eqref{nr:combination} chosen to satisfy \eqref{nr:select}, Theorem~\ref{nr:positivity} and Proposition~\ref{nr:reduced} give
\[
 0\le .003434\sum_{i=1}^2\|q_{i,R}\|_2^2
 \le\mathcal Q_k(q_{1,R},q_{2,R},\lambda_R,t_{1,R},t_{2,R})
 \le Q[f_R]\longrightarrow0 .
\]
On each compact interval of the $x$ line disjoint from $\{L\}$, the $q_{i,R}$ eventually equal $F',G'$ times fixed positive weights by \eqref{nr:reducedentries}. Both derivatives therefore vanish there. By continuity, reflection and decay, $f=0$ on the whole line. Then \eqref{nr:sys} gives $v=0$, contradicting the choice of the combination.
This proves $f=v=0$ for the outgoing solution in all cases. Since $q>0$ and $v=\ii q\rho$, the displacement $\rho$ vanishes. The bounded harmonic extension $\varphi$ is zero by Proposition~\ref{nr:reduction}, which also gives the assertion after dilation.
\end{proof}
\begin{rem}\label{nr:zero}
The bound \eqref{nr:auxbound} includes $k=0$. The decomposition in Lemma~\ref{nr:endlem} uses $k>0$, so this proof gives no static uniqueness assertion.
\end{rem}
\clearpage
\fancyhead[R]{\small\scshape References}
\section*{Acknowledgements}
Dennis Kriventsov was supported by NSF DMS grant 2554417.
\phantomsection

\CSSSend

\CSSSbegin{C}
\fancyhead[L]{\small\itshape Stationary bounds and a quadratic form}
\renewcommand{\thesection}{S\arabic{section}}
\let\thm\csssmain\let\endthm\endcsssmain
\let\lem\cssslem\let\endlem\endcssslem
\let\prop\csssprop\let\endprop\endcsssprop
\let\cor\cssscor\let\endcor\endcssscor
\let\defn\csssdefn\let\enddefn\endcsssdefn
\let\rem\csssrem\let\endrem\endcsssrem
\pdfbookmark[0]{Numerical supplement. Stationary coefficient bounds and positivity of a real quadratic form}{csss-numerics}
\author{Dennis Kriventsov}
\address[Dennis Kriventsov]{Rutgers University, Piscataway, NJ}
\email{dnk34@math.rutgers.edu}

\author{Georg S. Weiss}
\address[Georg S. Weiss]{Faculty of Mathematics, University of Duisburg-Essen, Germany}
\email{georg.weiss@uni-due.de}
\thispagestyle{plain}
\begin{center}
{\large\itshape Numerical supplement to\par}
\smallskip
{\Large Outgoing uniqueness for the linearized gravity\\water-wave equations at a rounded Stokes crest\par}
\bigskip
{\large\bfseries Stationary coefficient bounds and positivity of a real quadratic form\par}
\bigskip
\CSSSbyline\par
\end{center}
\noindent All unprefixed section and equation numbers refer to the spectral paper named above. Numbers beginning with S refer to this supplement. The frequency is measured at unit gravity and unit crest speed.

\begin{thm}\leavevmode\MakeLinkTarget*{thm.front}\label{front}%
For every stationary profile satisfying the hypotheses in \S\ref{nr:data}, the bounds \eqref{nr:logdata}, \eqref{nr:logcaps} and \eqref{nr:tailcoeffactual} hold. For every $0\le k\le1/2$, every real $q_1,q_2\in L^2(\R)$ and every $\lambda,t_1,t_2\in\R$ the form \eqref{nr:fluxfinal} satisfies
\[
 \mathcal Q_k\ge .003434
       \big(\|q_1\|_2^2+\|q_2\|_2^2+\lambda^2+t_1^2+t_2^2\big).
\]
\end{thm}
\noindent The \hyperref[pf:front]{proof} uses the stationary estimates in \S\S\ref{nr:derive}--\ref{nr:lip} and the formulas and definitions in \S\ref{nr:inputs}. The two functions and three real numbers may be chosen independently. The estimates for the coefficients in \S\S\ref{nr:comparison}--\ref{nr:weightedtrial} precede the proof for the form in \S\S\ref{nr:tailcert}--\ref{nr:finitearithmetic}. In particular \S\ref{nr:tailcert} uses the exterior bounds proved in \S\ref{nr:weightedtrial}. No solution of the linearized equations or assertion of outgoing uniqueness enters the computation.

For the quadratic form we use $24$ positive definiteness checks of order $3811$, with estimates of the discarded tails, the interpolation errors and the orthogonal complement. We cover a continuum of parameters by enclosing $(k,k^2)$ in a polygon. The assertion at $k=0$ concerns only the form.

\tableofcontents
\medskip
\noindent\textbf{Arithmetic and reproduction.}
The proofs use exact rational numbers and integer intervals with outward rounding. All terminating decimals in inequalities stand for rational numbers. The final section and the verification record give the bounds for the arithmetic operations and the command for reproducing the computation. The only separate table of input data is the list of $486$ rational pairs in \texttt{profile.txt}. No computed solution of the spectral equation is used as input.
\clearpage
\section{A comparison for real steady coefficients}\label{nr:comparison}
We compare every exact profile from \S\ref{nr:data} with the same explicit trial. The unweighted error estimate below suffices for \eqref{nr:logdata} and \eqref{nr:logcaps}. In \S\ref{nr:weightedtrial} we use a weight to control the absolute error of the unbounded coefficient $S$ at infinity.
\begin{defn}[Rational data and residual]\label{nr:trial}
Fix a stationary profile as in \S\ref{nr:data}. Through \S\ref{nr:weightedtrial} let $r>0$ be the positive potential coordinate and use
\[
 x=\log(3r/2)\in\R,\qquad t=\e^x,\qquad
 \partial_x=r\partial_r=t\partial_t .
\]
Primes on functions of $x$ denote $\partial_x$. Unmarked norms are on the real $x$ line. For $1\le j\le486$ let $\rho_j>0$ and $d_j$ be the rationals in the two columns of row $j$ of \texttt{companion/code/profile.txt}, reading the decimals exactly and replacing $d_1$ by $-\sum_{j=2}^{486}d_j$. With $q,Q$ as in \eqref{nr:initsteady} define the real functions $J,\Theta$ of $x$, the rational function $B$ off the points $-\rho_j$ and the complex trial velocity $\widetilde U$ on $\R$ by
\begin{equation}\label{nr:trialdef}
\begin{gathered}
 J(x)=q(r)^3/r,\qquad \Theta(x)=\arg Q(\ii r),\\
 B(z)=1+\sum_{j=1}^{486}d_j\frac{\rho_j}{\rho_j+z},\qquad
 \widetilde U(x)=(1+\ii t)^{1/3}B(\ii t).
\end{gathered}
\end{equation}
Use the principal cube root and arguments continuous from zero as $t\downarrow0$. The bound $\sum_j|d_j|<.32$ verified below gives $\re B(\ii t)>0$. Define real functions $\widetilde J,\widetilde\Theta,\delta$ on $\R$ by
\begin{equation}\label{nr:trialres}
 \widetilde J=|\widetilde U|^3/r,\quad
 \widetilde\Theta=\arg\widetilde U,\qquad
 \delta=\widetilde J'+\widetilde J-3\sin\widetilde\Theta .
\end{equation}
Indices in tuples of bounds start at zero. Use the grid indexed by the integers $i$ below,
\begin{equation}\label{nr:resgrid}
 h_*=3\log(101/100),\qquad x_i=i h_*,\qquad -1900\le i\le5600 .
\end{equation}
\end{defn}
\begin{lem}[Equations for the exact coefficients]\label{nr:exactsteady}
The functions $J,\Theta,\eta,T$ in \eqref{nr:trialdef} and \eqref{nr:logcoeff} satisfy
\begin{equation}\label{nr:Js}
 J'+J=3\sin\Theta,\qquad
 \eta=\tfrac23(1+J'/J)=2\sin\Theta/J,\qquad
 T=\cos\Theta/J-\Theta'.
\end{equation}
\end{lem}
\begin{proof}
Using $\partial_x=r\partial_r$, the identities $q^2\partial_r q=\sin\Theta$ and $V=\cos\Theta/q^3-\partial_r\Theta$ in \eqref{nr:conj}, \eqref{nr:realidentities} give the three equations.
\end{proof}
\begin{lem}[Residual at the grid points]\label{nr:sampled}
The data in Definition~\ref{nr:trial} satisfy
\begin{equation}\label{nr:polebounds}
 \rho_j>.27,\qquad \sum|d_j|<.32,\qquad
 \sum\rho_j|d_j|<19,\qquad \sum|d_j|/\rho_j<.23 .
\end{equation}
For each $\rho>0$ define $w(x)=\rho/(\rho+\ii\e^x)$ and $v(x)=w(x)(w(x)-1)$. Then
\begin{equation}\label{nr:polederivatives}
 (w',w'',w''',w^{(4)})=
 \big(v,v(2w-1),v(6v+1),v(2w-1)(12v+1)\big).
\end{equation}
On the whole line $\widetilde J\ge1.21$, and on \eqref{nr:resgrid} one has $\widetilde J(x_i)>1.29$ and, for $0\le j\le3$,
\begin{equation}\label{nr:gridbound}
 10^{15}\left(.029852\sum_i|\e^{\sigma x_i}\delta^{(j)}(x_i)|^2\right)^{1/2}
 <\begin{cases}
 (1.1,16.5,318,6370)_j&\sigma=0,\\
 (13,235,4450,83700)_j&\sigma=2/3 .
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Direct summation gives \eqref{nr:polebounds}. Here $.02985<h_*<.029852$ and the factors $t_i=\e^{x_i}=(101/100)^{3i}$ and $\e^{2x_i/3}=(101/100)^{2i}$ are rational. The function \texttt{verify} in \texttt{steady\_check.py} checks $\widetilde J(x_i)>1.29$ and \eqref{nr:gridbound}.
Since $t' = t$, differentiation gives $w'=w(w-1)$ and iteration gives \eqref{nr:polederivatives}. In differentiating $B$ below we mean $x\mapsto B(\ii\e^x)$. For the logarithm differentiate $B'=B(\log B)'$ recursively and include $(1-w)/3$ with $\rho=1$ in the first derivative of $\log\widetilde U$. Evaluate $u=\cos(\arctan(t)/3)$ by bisection on $[.86,1]$ in $4u^3-3u=(1+t^2)^{-1/2}$. The sine is $t/(\sqrt{1+t^2}(4u^2-1))$.

In the sums over the poles the scale is $M=10^{108}$. Approximating $\rho_j$ and $t$ within $1/M$ changes $w$ by at most $10/M$ by its two partial derivatives. Including division floors costs at most $14/M$ in total. At a complex product, with errors bounded by $\epsilon_1,\epsilon_2$ for inputs $a,b$, use $|a|\epsilon_2+|b|\epsilon_1+\epsilon_1\epsilon_2+2/M$. Successive application to \eqref{nr:polederivatives} bounds the error in each derivative by $10^5/M$. Each $d_j$ has rounding error at most $1/M$. Thus the interval allowance $10^9/M$ in each component of each sum covers all these errors. Subsequent operations use integer intervals rounded outwards at the same scale, including integer square roots.

For real $t$, $|w-1/2|=1/2$ and $|v|\le1/2$. Since $\sum d_j=0$,
$|B-1|,|B'|,|B''|\le.16$. Thus $|(\log\widetilde J)'|\le1+3(.16)/.84<1.6$. Using the nearest node proves $\widetilde J\ge1.21$ between the endpoints. Outside use $\widetilde J=1.5\sqrt{1+t^{-2}}|B|^3$, with $|B-1|\le19/t$ on the right and $|B|\ge.84$ on the left.
\end{proof}
\begin{prop}[Residual on the whole line]\label{nr:residual}
\resultnav{Proposition \theresult. Residual on the whole line}
For the trial \eqref{nr:trialdef} one has
\begin{align}
 &\widetilde J\ge1.21,\qquad
 10^{15}\|\delta^{(j)}\|_2\le(1.2,17,320,6400)_j,\label{nr:deltabound}\\
 &10^{15}\|\e^{2x/3}\delta^{(j)}\|_2
      \le(14,240,4500,84000)_j,\qquad 0\le j\le3 .\label{nr:longres}
\end{align}
\end{prop}
\begin{proof}
For the first assertion use Lemma~\ref{nr:sampled}. For the two norm bounds we estimate the quadrature error in passing from \eqref{nr:gridbound} to integrals.
Continue the trial functions to complex $x$ with $|\im x|\le.82$, using $t=\e^x$ and both signs of $\ii t$ to continue the real and imaginary parts separately. Set $u=|t|$. For $\rho>0$,
\[
 |1\pm\ii t/\rho|\ge .68\max(1,u/\rho),\qquad
 |B(\pm\ii t)-1|\le .32/.68 .
\]
The extensions of $\widetilde J$ and $\sin\widetilde\Theta$ are respectively $1.5 G/t$ and $(L-1/L)/(2\ii)$, where
\[
 G=\sqrt{1+t^2}\left(B(\ii t)B(-\ii t)\right)^{3/2},\qquad
 L=\left(\frac{1+\ii t}{1-\ii t}\right)^{1/6}
                 \left(\frac{B(\ii t)}{B(-\ii t)}\right)^{1/2}.
\]
All branches are continued from positive real $t$. We record a loose bound
\[
             |\delta(x)|\le 10^6\min(u,u^{-1}).
\]
Here are details for the three ranges of $u$.
\begin{itemize}
\item If $u\le.025$, work on $|t|\le.10$, where
$|B-1|\le .23|t|/(1-.10/.27)$ by $\sum d_j=0$. Thus $|G|,|L|,|1/L|\le2$. Since $G$ is even and the sine vanishes at zero, summing the Cauchy coefficient bounds gives $|\partial_t G|\le500u$, $|\sin\widetilde\Theta|\le30u$. Use $\delta=1.5\partial_tG-3\sin\widetilde\Theta$.
\item If $.025\le u\le100$, the denominator estimates give $|\widetilde J|\le200$, $|L|,|1/L|\le3$ and, for either sign of $\ii t$,
\[
 |\partial_x\log\widetilde U|
 \le 1/(3\cdot .68)+.32/(\,.68^2(1-.32/.68))<2 .
\]
Use the two logarithmic derivatives for $\widetilde J'+\widetilde J$.
\item If $u\ge100$, use $|B-1|\le19/(.68u)$ and $|\partial_x B|\le19/(.68^2u)$. From $|\log(1+z)|\le |z|/(1-|z|)$ we get
\[
 |\log(G/t)|\le120/u,\quad
 |\log L-\ii\pi/6|\le40/u,\quad
 |\partial_x\log(G/t)|\le175/u .
\]
Subtract the limiting constants in $\delta=1.5(G/t)(1+\partial_x\log(G/t))-3\sin\widetilde\Theta$.
\end{itemize}
Cauchy's estimate with radius $.21$ now gives $|\delta^{(j)}(x)|\le10^9\e^{-|\re x|}$ for $|\im x|\le.60$, $0\le j\le3$. For $\sigma\in\{0,2/3\}$ and the square of $\e^{\sigma x}\delta^{(j)}$, shifting the line of integration by $\pm .60$ bounds its Fourier integral at $\xi$ by $2\cdot10^{18}\e^{-.60|\xi|}$ for both weights. Periodize the square with period $h_*$ and sum its absolutely convergent Fourier series. The error of the infinite trapezoid rule for either squared norm is at most
\[
             4\cdot10^{18}/(\exp(1.2\pi/h_*)-1).
\]
For the discarded tails, comparison with exponential integrals gives the bound
\[
 \frac{10^{18}}2\left(\e^{-3800h_*}+
         \frac{\e^{-11200(1-\sigma)h_*}}{1-\sigma}\right).
\]
Including the quadrature error, the costs in units of $10^{-30}$ are below $.028$ for $\sigma=0$ and $.63$ for $\sigma=2/3$. This proves \eqref{nr:deltabound}--\eqref{nr:longres}.
\end{proof}
\begin{defn}[Errors and the averaged cosine]\label{nr:comparevariables}
For the exact and approximate functions of Definition~\ref{nr:trial} define $u,\Lambda,\Delta,H:\R\to\R$ by
\begin{equation}\label{nr:comparisons}
\begin{gathered}
 u=J-\widetilde J,\quad \Lambda=\log J-\log\widetilde J,\quad
 \Delta=\Theta-\widetilde\Theta,\\
 H=\int_0^1\cos(\widetilde\Theta+s\Delta)\dd s .
\end{gathered}
\end{equation}
For a smooth bounded function $g:\R\to\C$ use the convolution
\begin{equation}\label{nr:Hlog}
 (\mathcal H g)(x)=-\lim_{\epsilon\downarrow0}
 \int_{|x-y|>\epsilon}\frac{g(y)}{\pi\sinh(x-y)}\dd y .
\end{equation}
On $L^2(\R)$ the same symbol denotes the multiplier $\ii\tanh(\pi\xi/2)$ by \eqref{nr:hyperbolic}.
\end{defn}
\begin{lem}[Bounds for differentiated coefficients]\label{nr:accconstants}
For $\psi$ in \eqref{nr:logs} put $\psi_0(x)=\psi((2\e^x/3)^2)$ for almost every $x\in\R$. With $*$ denoting convolution in $x$,
\begin{equation}\label{nr:kernelangles}
 \eta=\tfrac12(\operatorname{sech}^2 *\psi_0),\qquad
 \Theta=\tfrac14(\operatorname{sech} *\psi_0).
\end{equation}
For $0\le j\le3$, the coefficients in \eqref{nr:comparisons} satisfy
\begin{equation}\label{nr:accbounds}
\begin{aligned}
 \|\partial_x^j J^{-1}\|_\infty &\le B_j=(.83,.83,1.5,4.5)_j,\\
 \|\partial_x^{j+1}\log\widetilde J\|_\infty
       &\le E_j=(1.6,1.3,2.4,8)_j,\\
 \|\partial_x^j H\|_\infty&\le C_j=(1,.5,1.2,4)_j .
\end{aligned}
\end{equation}
Moreover $|\eta'|\le.5$, $|\eta''|<.77$, $|\eta^{(4)}|\le16$ and $|\partial_x^j\Theta|\le(.5,.5,.8,2)_{j-1}$ for $1\le j\le4$.
The logarithmic error satisfies
\begin{equation}\label{nr:dLambda}
            \Lambda'=J^{-1}\big(u'-(\log\widetilde J)'u\big).
\end{equation}
\end{lem}
\begin{proof}
The last identity follows by differentiation of \eqref{nr:comparisons}.
Differentiate the first formula of \eqref{nr:logs} at $w=r^2$ with respect to $x$ and take the imaginary part of the second at $t=\ii r$. Substituting $s=(2\e^y/3)^2$ and $u=3\e^{-y}/2$, respectively, gives \eqref{nr:kernelangles}. For the derivatives one can subtract $1/2$ from the density. Thus $|\eta'|\le.5$, $|\eta''|\le4/(3\sqrt3)<.77$ by total variation of the kernels and $|\eta^{(4)}|\le 16$ since $|(\operatorname{sech}^2)^{(4)}|\le16\operatorname{sech}^2$. The bound for $B_j$ follows from $(\log J)'=1.5\eta-1$. Also
$|\Theta'|,|\Theta''|,|\Theta'''|,|\Theta^{(4)}|$ are bounded by $.5,.5,.8,2$ since the first four derivatives of $\operatorname{sech}$ divided by $\operatorname{sech}$ have absolute values at most $1,1,2,5$. These constants follow by writing the derivatives as polynomials in $\tanh$.

For the trial, use \eqref{nr:polederivatives} at $\rho=\rho_j$, with $|2w-1|=1$, $|6v+1|\le2$, $|12v+1|\le5$. Thus the derivatives of $B(\ii t)$ of orders one through four are bounded by $.16,.16,.32,.80$. For example, with $a_j=|\partial_x^j B|/.84$ the fourth derivative of $\log B$ is bounded in modulus by
$a_4+4a_1a_3+3a_2^2+12a_1^2 a_2+6a_1^4$. Add the derivatives of $(1-w)/3$ at $\rho=1$. This gives the stated $E_j$ and bounds $.5,.5,.8$ for the first three derivatives of $\widetilde\Theta$. The bounds $C_j$ follow by the chain rule.
\end{proof}
\begin{lem}[Comparison with the stationary solution]\label{nr:acc}
The errors in \eqref{nr:comparisons} satisfy $u,\Lambda,\Delta\in H^4(\R)$ and $3\Delta=\mathcal H\Lambda$ with $\mathcal H$ of \eqref{nr:Hlog}. For $0\le j\le4$,
\begin{equation}\label{nr:error}
 u'+u=3H\Delta-\delta,\qquad
       3\|\partial_x^j\Delta\|_2\le\|\partial_x^j\Lambda\|_2.
\end{equation}
In particular
\begin{equation}\label{nr:uHone}
 \|u\|_{H^1}\le\|\delta\|_2/(1-1/1.21)<8\cdot10^{-15}.
\end{equation}
\end{lem}
\begin{proof}
The differential equation follows by subtracting \eqref{nr:trialres} from \eqref{nr:Js}.
For the conjugacy identity consider
\[
 \log\!\left(\frac{Q(\ii r)}{(1+3\ii r/2)^{1/3}B(3\ii r/2)}\right)
   =\Lambda(x)/3+\ii\Delta(x),\qquad r=\tfrac23\e^x .
\]
Use the continuous logarithm tending to zero as $r\downarrow0$. The trial has a zero-free continuation in the lower potential half-plane since $|B-1|\le.32$ in the right half-plane. The real part is even and the imaginary part odd. For the exact velocity use \eqref{nr:conj}. For the trial the logarithm of $B$ tends to zero at infinity and has the same conjugacy by the Cauchy formula. The $t$ derivative of $\log(1+\ii t)$ is $\ii/(1+\ii t)$ and obeys the same relation. Integration fixes the constant by oddness of the argument. Subtraction gives the imaginary part by minus the Hilbert transform of the real part. Pairing $r$ and $-r$ leaves the kernel $-1/(\pi\sinh(x-y))$ in logarithmic variables. This is \eqref{nr:Hlog}, whose multiplier has modulus at most one. It gives the derivative bounds in \eqref{nr:error} once square integrability is known.

For completeness one can obtain square integrability in this argument without the rate of approach to the wedge. The functions $u,\Lambda,\Delta$ are bounded, by the limits at infinity and the expansions at zero (both velocities have value one and real modulus $1+O(r^2)$). For $L\ge1$ multiply the equation by $\chi(x/L)$ with $\chi\in C_c^\infty(\R;\R)$ equal to one on $[-1,1]$. The differentiated cutoff error has norm $O(L^{-1/2})$. The commutator of the conjugacy kernel with this cutoff applied to $\Lambda$ has norm bounded by
\[
  \|\Lambda\|_\infty L^{-1/2}\|\chi'\|_2
                 \int_\R |t/(\pi\sinh t)|\dd t .
\]
This follows by integrating the $L^2$ norm of the difference of the two translates of the cutoff. By \eqref{nr:Pmin} and \eqref{nr:deltabound}, $|\Lambda|\le |u|/1.21$. Use $\|(\partial_x+1)w\|_2^2=\|w'\|_2^2+\|w\|_2^2$ for the truncated $u$, then let $L$ tend to infinity. This proves \eqref{nr:uHone}. At every stage the convolution identity $3\Delta=\mathcal H\Lambda$ commutes with $\partial_x$.
For the higher orders use \eqref{nr:dLambda} and Lemma~\ref{nr:accconstants}. For $0\le j\le2$, $u\in H^{j+1}$ first gives $\Lambda,\Delta\in H^{j+1}$ and then \eqref{nr:error} gives $u\in H^{j+2}$. A final application of \eqref{nr:dLambda} and $3\Delta=\mathcal H\Lambda$ gives $\Lambda,\Delta\in H^4$.
\end{proof}
\begin{lem}[A recurrence for both weights]\label{nr:propagate}
Choose $(\sigma,q_\sigma)=(0,1)$ or $(2/3,1.74)$ and let $U_0\ge0$ satisfy $10^{15}\|\e^{\sigma x}u\|_2\le U_0$. Let $B_j,C_j,E_j$ be as in \eqref{nr:accbounds} and $d_j^*$ the $j$th bound for $\delta$ in \eqref{nr:deltabound} if $\sigma=0$ or \eqref{nr:longres} if $\sigma=2/3$. For real sequences write $(A*B)_j=\sum_{i=0}^j\binom ji A_iB_{j-i}$. Define nonnegative numbers $U_1,\ldots,U_4$, $L_0,\ldots,L_4$ and $W_0,\ldots,W_3$ recursively by
\begin{equation}\label{nr:recur}
\begin{aligned}
 &L_0=.83U_0,\qquad U_{j+1}=U_j+d_j^*+q_\sigma(L*C)_j,\\
 &W_j=U_{j+1}+(U*E)_j,\qquad L_{j+1}=(W*B)_j,\qquad 0\le j\le3 .
\end{aligned}
\end{equation}
Then $U_j,L_j$ bound $10^{15}$ times $\|\e^{\sigma x}\partial_x^j u\|_2$ and $\|\e^{\sigma x}\partial_x^j\Lambda\|_2$, respectively, for $0\le j\le4$. For $0\le j\le3$,
\begin{equation}\label{nr:accpoint}
 10^{15}\e^{\sigma x}\max(|\partial_x^j\Lambda|,3|\partial_x^j\Delta|/q_\sigma)
 \le\sqrt{L_j(L_{j+1}+\sigma L_j)} .
\end{equation}
\end{lem}
\begin{proof}
On $L^2(\R)$ the operator $g\mapsto\e^{\sigma x}\mathcal H(\e^{-\sigma x}g)$, initially on compactly supported smooth functions, has norm at most $q_\sigma$. Its multiplier is $\ii\tanh(\pi(\xi+\ii\sigma)/2)$ by \eqref{nr:hyperbolic}, of maximum modulus $\sqrt3$ when $\sigma=2/3$. The identity for weighted inputs follows by compact approximation in the intersection of the two norms and passage to distributions locally.
Since $J,\widetilde J\ge1.21$, $L_0=.83U_0$ suffices. From $3\Delta=\mathcal H\Lambda$ use \eqref{nr:error} to bound $\partial_x^{j+1}u$ and \eqref{nr:dLambda} to bound $\partial_x^{j+1}\Lambda$, with the product rule giving exactly \eqref{nr:recur}. Applying $\|w\|_\infty^2\le\|w\|_2\|w'\|_2$ to the weighted derivatives gives \eqref{nr:accpoint}. The scalar inequality follows by integration from both ends.
\end{proof}
\begin{cor}[Unweighted error]\label{nr:unweighted}
With $\widetilde\eta=2\re\partial_x\log\widetilde U$, the errors in $\eta,\Theta$ and their first two derivatives are below $2\cdot10^{-12}$. More precisely,
\begin{equation}\label{nr:precise1}
 10^{15}\max(|\partial_x^j\Lambda|,3|\partial_x^j\Delta|)
 \le(13,50,280,2740)_j,\qquad 0\le j\le3 .
\end{equation}
\end{cor}
\begin{proof}
Use $\sigma=0$ and $U_0=8$ by \eqref{nr:uHone}. Substitution in \eqref{nr:recur} gives $L_j<10^5$ for $j\le3$, and \eqref{nr:accpoint} gives \eqref{nr:precise1}. Use $\eta-\widetilde\eta=2\Lambda'/3$.
\end{proof}
\begin{lem}[Estimates for the trial at large radius]\label{nr:poledecay}
For $r\ge2100$ let $N(x)=\log(\widetilde U(x)/(\ii t)^{1/3})$, using the principal cube root and the branch of the logarithm tending to zero as $x\to+\infty$. Then
\begin{equation}\label{nr:Nbound}
 r|\partial_x^j N|\le(15,15,15,29,75)_j,\qquad 0\le j\le4 .
\end{equation}
\end{lem}
\begin{proof}
Indeed $|B-1|\le19/t$, and $|w|,|v|\le\rho/t$ give
$r|B^{(j)}|\le(19/1.5)(1,1,2,5)_{j-1}$ for $1\le j\le4$. Use the same logarithmic derivative formulas with $|B|\ge1-19/t$, and add the derivatives of $\tfrac13\log(1+1/(\ii t))$. For $j=0$ use $|\log(1+z)|\le|z|/(1-|z|)$.
\end{proof}
\begin{lem}[Comparison of the horizontal position]\label{nr:position}
With $m,X$ evaluated at $r=\tfrac23\e^x$ use \eqref{nr:logcoeff} and \eqref{nr:Js} to define real functions of $x$ by $A=\cos\Theta/J$, $Z=T-2mX/3$ and $H_0=2T+T'-a_0T^2$. Then
\begin{align}
 (mX)'&=-\eta mX+A,\qquad
 T'=(1-3\eta/2)A-\tfrac12\eta\Theta'-\Theta'',\notag\\
 Z'+\eta Z&=R,\qquad
 R=(1/3-\eta/2)A-\tfrac32\eta\Theta'-\Theta'' .\label{nr:Zreal}
\end{align}
Using the trial functions of \eqref{nr:trialres} and $\widetilde\eta$ of Corollary~\ref{nr:unweighted}, define
\begin{equation}\label{nr:trialposition}
\begin{aligned}
 \widetilde A&=\cos\widetilde\Theta/\widetilde J,\qquad
 \widetilde T=\widetilde A-\widetilde\Theta',\\
 T_{\rm alg}&=(1-3\widetilde\eta/2)\widetilde A
     -\tfrac12\widetilde\eta\widetilde\Theta'-\widetilde\Theta'',\\
 \widetilde R&=(1/3-\widetilde\eta/2)\widetilde A
     -\tfrac32\widetilde\eta\widetilde\Theta'-\widetilde\Theta'',\qquad
 \widetilde H_0=2\widetilde T+T_{\rm alg}-a_0\widetilde T^2 .
\end{aligned}
\end{equation}
Each of $\widetilde A,\widetilde T,T_{\rm alg},\widetilde R,\widetilde H_0$ differs from $A,T,T',R,H_0$, respectively, by less than $10^{-9}$ uniformly in $x$.
\end{lem}
\begin{proof}
Differentiating $X$ in \eqref{nr:logcoeff} gives $(mX)'=-\eta mX+A$. Differentiation of $T$ in \eqref{nr:Js} with $\sin\Theta/J=\eta/2$ gives the other two identities.
In the computation $T_{\rm alg}$ is obtained by substitution into the exact identity for $T'$. In fact $\partial_x\widetilde T-T_{\rm alg}=\delta\,\widetilde\Theta'/(3\widetilde J)$ by \eqref{nr:trialres}. To compare the listed expressions put $\epsilon=2\cdot10^{-12}$, the error bound from Corollary~\ref{nr:unweighted}. Then $|A-\widetilde A|\le (|\Lambda|+|\Delta|)/1.21\le 2\epsilon/1.21$. For the product $\eta\Theta'$ subtract the two factors in turn to get an error at most $(.5+.8)\epsilon$. Substitute these bounds in \eqref{nr:Zreal}, using $T=rV(r)\le\sqrt{a^2+r^2}\,V(r)\le.83$ by \eqref{nr:realT}, where $a$ is the first zero in Lemma~\ref{nr:firstzero}.
\end{proof}
\begin{lem}[Bounds needed for \eqref{nr:logdata}]\label{nr:posgrid}
For $H_0,R$ in Lemma~\ref{nr:position},
\begin{equation}\label{nr:posbound}
  |\eta''|\le.41 \quad (x\in\R),\qquad
  H_0\ge.027,\quad\eta\ge.24 \qquad(x\ge0),
\end{equation}
and $\|R\|_{L^2(0,\infty)}<.024$.
\end{lem}
\begin{proof}
At the nodes $x_n$ of \eqref{nr:resgrid} the checks in \texttt{steady\_check.py} for \eqref{nr:trialposition} give
\begin{align*}
 |\widetilde\eta''(x_n)|&<.373\qquad(-1900\le n\le5600),\\
 \widetilde\eta(x_n)&>.243,\quad\widetilde H_0(x_n)>.029
                                      \qquad(0\le n\le5600),\\
 \widetilde J(0)&\in(1.861,1.863),\quad \widetilde T(0)\in(.343,.344),\\
 \left(.029852\sum_{n=0}^{540}|\widetilde R(x_n)|^2\right)^{1/2}
      &<.0203 .
\end{align*}
For linear interpolation the uniform error is at most $h_*^2/8$ times the supremum of the second derivative. We have
\[
 |H_0''|\le 4(.83)+4a_0(.83)^2<13,\qquad |R''|\le7 .
\]
Indeed $T$ is a positive superposition of translates of $\operatorname{sech}x$, by the Stieltjes representation of $V$ in $r^2$, so $|T'|,|T''|,|T'''|$ are bounded by $T,T,2T$. For $R''$ use $|A'|\le1.25$, $|A''|\le3$ from the bounds for $J^{-1}$ and $\Theta$. Explicitly a bound is
\[
 .77(.83)/2+.5(1.25)+3/3+
             1.5\big(.77(.5)+2(.5)^2+.8^2\big)+2<7.
\]
Together with $|\eta^{(4)}|\le16$ this proves \eqref{nr:posbound} within the grid.
At the left of the grid use $|\eta''|\le4r^2/a^2$ from \eqref{nr:logs}. To the right, $r>10^7$, so \eqref{nr:Nbound} and \eqref{nr:precise1} put $J,\Theta,\eta$ and the first two derivatives of $\Theta,\eta$ within $10^{-4}$ of their limits $1.5,\pi/6,2/3,0,0,0,0$. Substitution in \eqref{nr:Zreal} gives \eqref{nr:posbound} there as well.

By convexity of the square, the $L^2$ norm of the linear interpolant of $\widetilde R$ from node zero through node $540$ is below $.0203$. Since $540h_*<17$,
\[
 \|R\|_{L^2(0,x_{540})}\le .0203+\sqrt{17}(10^{-9}+7h_*^2/8).
\]
At $r\ge r_{540}=\tfrac23\e^{540h_*}>6\cdot10^6$, \eqref{nr:Nbound} gives
$r|\widetilde\eta-2/3|\le30$ and $r|\widetilde\Theta'|,r|\widetilde\Theta''|\le15$. Thus $r|\widetilde R|\le15(.83)+1.5(.81)15+15<46$. The unweighted recurrence gives $\|\partial_x^j\Lambda\|_2,3\|\partial_x^j\Delta\|_2\le10^{-10}$ for $j\le3$. The same product estimates as above then give $\|R-\widetilde R\|_2<10^{-9}$. Consequently
\[
 \|R\|_{L^2(0,\infty)}
 \le .0203+\sqrt{17}(10^{-9}+7h_*^2/8)+10^{-9}
       +46/(\sqrt2\,r_{540})<.024 .
\]
\end{proof}
\begin{prop}[The scalar estimates]\label{nr:scalarverified}
\resultnav{Proposition \theresult. The scalar estimates}
Every profile satisfying the hypotheses of \S\ref{nr:data} satisfies \eqref{nr:logdata}. In fact the integral there including its factor $2/\pi$ is less than $.81$.
\end{prop}
\begin{proof}
Use \eqref{nr:posbound} for $|b''|=|\eta''|$ and for the lower bound on $H_0$ on $x\ge0$.
At $x=0$, where $r=2/3$, the bounds on $\widetilde J(0)$ and $\Lambda(0)$ give $.865<m<.867$. From \eqref{nr:logs}, $0\le\Theta\le\kappa r\le r/2$, and $q\le(1+r^2)^{1/4}$. It follows that
\[
 r(1-r^2/8)=\int_0^r(1-3s^2/8)\dd s\le X(r)\le r
                         \qquad(0\le r\le 2/3).
\] This proves $|Z(0)|<.043$. By \eqref{nr:Zreal}, \eqref{nr:posbound} and convolution with $\mathbf1_{x>0}\e^{-.24x}$,
\[
 \|Z\|_{L^2(0,\infty)}\le .043/\sqrt{.48}+.024/.24 .
\]

On $r\le2/3$, $T\ge .5 r a^2/(a^2+r^2)\ge.325r$, $T\le.644r$ and $T'/T\ge1-2r^2/(a^2+r^2)$, by the Stieltjes representation and \eqref{nr:lbarrier}. Hence $H_0\ge.9T$. Using the bounds for $X$ and $m\ge(1+r^2)^{-1/2}$ gives $|Z|\le.35 r$. Combining both halves,
\[
 \frac2\pi\int_\R Z^2/H_0\dd x
 \le\frac2\pi\left(\frac{.35^2(2/3)}{.9(.325)}
       +\frac{(.043/\sqrt{.48}+.024/.24)^2}{.027}\right)<.81 .
\]
\end{proof}
\section{Bounds for the three kernels on the line}\label{nr:enclose}
\begin{lem}[Representation and derivative bounds]\label{nr:Qpositive}
For $x,y\in\R$ put $r=\tfrac23\e^x$, $s=\tfrac23\e^y$. Let $Q_0,K_0$ be the real kernels in \eqref{nr:logkernels} and put $L_1=K_0$, $L_2=(b(x)-2a_0/\pi)K_0$, $L_3=\partial_x^2K_0$ with $y$ fixed. There exists a positive Borel measure $\mu_S$ on $(0,\infty)$ such that
\begin{equation}\label{nr:Q0rep}
 Q_0(x,y)=\frac{2m(s)}{\pi}\int_0^\infty
                \frac{r\sqrt\zeta}{\zeta+r^2}\frac{s\sqrt\zeta}{\zeta+s^2}\dd\mu_S(\zeta).
\end{equation}
In particular $Q_0>0$. With
\begin{equation}\label{nr:derivconst}
 p_i=(1,1,1,2,5,16)_i,\qquad d^{\,y}_j=(1,1.8,3.74)_j,
\end{equation}
one has $|\partial_x^i\partial_y^j Q_0|\le p_i d^{\,y}_j Q_0$ for $0\le i\le5$, $0\le j\le2$. For $0\le j\le2$ the entries below bound $|\partial_x^i\partial_y^j L_l|/(d^{\,y}_j Q_0)$.
\begin{equation}\label{nr:derivtable}
 \begin{array}{c|rrr}
     &i=0&i=1&i=2\\\hline
   L_1&3&3.5&5.77\\
   L_2&3&5&11.58\\
   L_3&5.77&16.81&66.62
 \end{array}
\end{equation}
\end{lem}
\begin{proof}
Since $m$ is a Stieltjes function of $r^2$, its reciprocal admits a positive representation
\[
 S(r)=1+\int_0^\infty\frac{r^2}{\zeta+r^2}\dd\mu_S(\zeta).
\]
Indeed $1/m$ maps the upper half-plane of $r^2$ into itself by \eqref{nr:splitst}, is regular on the positive ray and sublinear there. Apply the scalar Herglotz representation as for \eqref{nr:stieltjesc}, subtracting the value at zero. Substitution in \eqref{nr:logkernels} proves \eqref{nr:Q0rep}. Both factors inside are translates of $\tfrac12\operatorname{sech}$ in their respective arguments.
For the fifth derivative of $\operatorname{sech}$ use $|-61z+180z^3-120z^5|\le16$ on $[-1,1]$ (differentiate the polynomial). The factors from $m$ in $y$ are bounded by $1,.8,.8^2+.5$ times $m$. These majorants also justify differentiating the integral.
For $K_0$ in \eqref{nr:logkernels} the bound at order $i$ is $p_{i+1}+2p_i+\sum_{j=1}^i\binom ij e_j p_{i-j}$ with $(e_1,e_2,e_3,e_4)=(.5,.77,4,16)$ from the convolution for $\eta$. At order three use $|(\operatorname{sech}^2)'''|\le8\operatorname{sech}^2$ with the centered density. For $L_2$ use $|b-2a_0/\pi|\le1$ and $b^{(j)}=-\eta^{(j)}$ for $j>0$. For $L_3$ take the bounds for $K_0$ at orders $2,3,4$.
\end{proof}
\begin{lem}[Bounds in the difference variable]\label{nr:lag}
For $\tau=x-y\in\R$ define $q_*:\R\to(0,\infty)$ by the quotient below with $q_*(0)=.8/\pi$. Then for all $x\in\R$,
\begin{equation}\label{nr:lagcap}
 Q_0(x,x-\tau)\le q_*(\tau)=\frac{\e^{.8\tau}-1}{\pi\sinh\tau},\qquad
 \int_\R q_*=\tan(.4\pi)<3.08,\qquad |(\log q_*)'|\le1 .
\end{equation}
The integral of $\sup_x Q_0(x,x-\tau)$ over $\tau<-360h_*$ and $\tau>1110h_*$ is less than $.00008$.
\end{lem}
\begin{proof}
For the pointwise inequality use $0\le\eta\le.8$ in $\eta=\partial_x\log S$ and \eqref{nr:logkernels}. For the integral use \eqref{nr:hyperbolic} at frequency $.8\ii$.
For the derivative use $0\le\coth t-.4\coth(.4t)\le.6$ for $t>0$, by monotonicity and the limits. A faster tail bound for $\tau>0$ follows from the trial and \eqref{nr:precise1},
\[
 S(r)/S(s)\le \e^{4\cdot10^{-12}}(1.16/.84)^2\e^{2\tau/3}<2\e^{2\tau/3}.
\]
It follows that the integral of the supremum of $Q_0$ on $\tau<-360 h_*$ or $\tau>1110 h_*$ is at most
\[
 \frac{2.001}\pi (\e^{-360h_*}+6\e^{-370h_*})<.00008,
\]
since $1/|\sinh\tau|\le2.001\e^{-|\tau|}$ there.
\end{proof}
\begin{defn}[Finite trapezoid sums]\label{nr:lagsum}
Let $\mathcal D=\{-360,\ldots,-5\}\cup\{5,\ldots,1110\}$. For $d\in\mathcal D$ and $l\in\{1,2,3\}$ choose a real upper bound $A_{ld}$ on
\begin{equation}\label{nr:laggrid}
      \sup_{i\in\mathbb Z}|L_l(x_i,x_{i-d})|,
\end{equation}
with $x_i=i h_*$ now for every integer $i$ and $h_*$ as in \eqref{nr:resgrid}. Define the trapezoid sum over these lags by
\[
 \mathfrak t_l=\frac{h_*}{2}\sum_{d\in\mathcal D}\omega_d A_{ld},\qquad
 \omega_d=\begin{cases}
  1& d=-360,1110,\\
  11& d=-5,5,\\
  2&\text{otherwise}.
 \end{cases}
\]
The weights at $\pm5$ include the central interval of width $10h_*$.
\end{defn}
\begin{lem}[Interpolation across the central gap]\label{nr:interplate}
For the quantities in Definition~\ref{nr:lagsum},
\begin{equation}\label{nr:lagerrors}
 \mathcal P(L_l)-\mathfrak t_l < (.02540,.02946,.08214)_l,\qquad l=1,2,3 ,
\end{equation}
where in this list the entries are numbered from one.
\end{lem}
\begin{proof}
Write $(a,b,c)$ for row $l$ of \eqref{nr:derivtable}. For the function $(x,\tau)\mapsto L_l(x,x-\tau)$ the second derivative in $x$ at fixed $\tau$ is bounded by $(c+3.6 b+3.74 a)q_*(\tau)$, and the second in $\tau$ at fixed $x$ by $3.74 a q_*(\tau)$. Interpolate first along $x$ with $\tau=d h_*$ fixed, then along $\tau$ at each $x$. Interpolate the kernels themselves before taking absolute values. By \eqref{nr:lagcap}, when integrating the first error outside the central gap the endpoint values of $q_*$ are at most $\e^{h_*}$ times each value on the interval. On the central gap $q_*\le(\e^{4h_*}-1)/(5\pi h_*)<.28$, by bounding $|\sinh\tau|$ below by $|\tau|$ and using the increasing exponential divided difference. Including the tails from Lemma~\ref{nr:lag} gives
\begin{align*}
 \mathcal P(L_l)-\mathfrak t_l
 &\le .00008 a
    +\frac{h_*^2}{8}(c+3.6 b+7.48a)(3.08\e^{h_*})\\
 &\quad +.28\frac{(10h_*)^3}{8}
       \left(3.74 a+\frac{c+3.6b+3.74a}{100}\right).
\end{align*}
Evaluating this bound with $h_*<.029852$ for each row of \eqref{nr:derivtable} proves \eqref{nr:lagerrors}.
\end{proof}
\begin{lem}[Integer verification of \eqref{nr:laggrid}]\label{nr:kernelnodes}
There are upper bounds $A_{ld}$ as in Definition~\ref{nr:lagsum} with
\begin{equation}\label{nr:tsum}
      \mathfrak t_1\le2.55166,\qquad
      \mathfrak t_2\le.97469,\qquad
      \mathfrak t_3\le.66373 .
\end{equation}
\end{lem}
\begin{proof}
Let $x,y\in\R$, $r=\tfrac23\e^x$, $s=\tfrac23\e^y$ and $\tau=x-y\ne0$. Put $c=\coth\tau$, $B=1/\sinh^2\tau$, $l_0=2-c$, and let $R=S(r)/S(s)$, $e=\eta(x)$, $f_1=\eta'(x)$, $g_1=\eta''(x)$. Differentiate at fixed $y$. Since $R'=eR$ and $l_0'=B$, the numerator $N=\pi\sinh(\tau)K_0$ satisfies
\begin{align}
 N&=l_0(R-1)+e,\qquad
 N'=B(R-1)+l_0 eR+f_1,\notag\\
 N''&=-2cB(R-1)+2BeR+l_0(f_1+e^2)R+g_1,\label{nr:integers}\\
 \pi\sinh(\tau)\partial_x^2 K_0&=N''-2cN'+(1+2B)N .\notag
\end{align}
In the first line $eR$ from the derivative of $R$ cancels the term $-eR$ in $(2-e)(R-1)$.
At $x=x_i$, $y=x_{i-d}$ for $i\in\mathbb Z$ and $d\in\mathcal D$, use $t_i=(101/100)^{3i}$ and $r_i=\tfrac23 t_i$. Define nominal values of $S(r_i),\eta(x_i),\eta'(x_i),\eta''(x_i)$ by
\[
 \begin{array}{c|cc}
     &S_i&(e_i,f_i,g_i)\\ \hline
 i\le-500&1&(0,0,0)\\
 -500<i<650&(2t_i\widetilde J(x_i)/3)^{2/3}
            &(\widetilde\eta,\widetilde\eta',\widetilde\eta'')(x_i)\\
 i\ge650&t_i^{2/3}&(2/3,0,0)
 \end{array}
\]
It suffices to run the integer $i$ from $-500+\min(d,0)$ to $650+\max(d,0)$ inclusive. Outside, the two nominal arguments are on the same constant or power law, and the ratio and derivatives equal those at the corresponding endpoint. The uniform error bounds below apply there too.

Enlarge the three derivative entries by $10^{-6}$ on each side and multiply the nominal ratio by $[1-10^{-6},1+10^{-6}]$. These intervals enclose the exact quantities. In the interior this follows from \eqref{nr:precise1}. On the left, \eqref{nr:logs} and the support restriction give
\[
 0\le\log S\le r^2/(2a^2),\qquad
 |\partial_x^j\eta|\le 2^j r^2/a^2\qquad (0\le j\le2).
\]
On the right $r\ge r_{650}>1.77\cdot10^8$. By \eqref{nr:Nbound} the logarithmic error in $S_i$ there is at most $30/r+2\cdot10^{-12}$, while the three derivative errors are at most $58/r+2\cdot10^{-12}$. In particular the ratio error is bounded by
\[
 \exp\big(2(30/r_{650}+2\cdot10^{-12})\big)-1<10^{-6}.
\]

The program \texttt{kernel\_check.py} uses the intervals from \texttt{steady\_check.py} at the interior nodes. It encloses the cube root by integer cube roots after rescaling and performs the remaining interval operations with integer endpoints in units of $10^{-34}$. It evaluates \eqref{nr:integers} directly, using $|3-2a_0/\pi-e|\,|N|$ for the middle numerator. For each $l,d$ take $A_{ld}$ to be the largest upper bound for the absolute numerator over $i$, multiplied by $1/(\pi|\sinh(dh_*)|)$ with outward rounding. Inserting these bounds into the sums of Definition~\ref{nr:lagsum} gives \eqref{nr:tsum}.
\end{proof}
\begin{prop}[Integrated kernel bounds]\label{nr:kernelverified}
\resultnav{Proposition \theresult. Integrated kernel bounds}
For all profiles satisfying \S\ref{nr:data} the estimates \eqref{nr:logcaps} hold. More precisely,
\begin{equation}\label{nr:kerfinal}
 \mathcal P(L_1)\le2.578,\qquad \mathcal P(L_2)\le1.005,\qquad \mathcal P(L_3)\le.746 .
\end{equation}
\end{prop}
\begin{proof}
Add the errors in \eqref{nr:lagerrors} to the corresponding bounds in \eqref{nr:tsum}. This gives \eqref{nr:kerfinal}, which implies \eqref{nr:logcaps}.
\end{proof}
\section{A weighted comparison on the exterior}\label{nr:weightedtrial}
To prove \eqref{nr:tailcoeffactual} we need decay of the error at infinity. We retain $x=\log(3r/2)$ and \eqref{nr:trialdef}. We use only the unweighted comparison, the residual bounds there and the stationary estimates.
\begin{lem}[The sign in the weighted equation]\label{nr:signweight}
Let $\mathcal H$ be as in \eqref{nr:Hlog}. For each $\epsilon>0$ put $w_\epsilon(x)=\e^{4x/3}/(1+\epsilon\e^{4x/3})$, $x\in\R$. For every $v\in L^2(\R;\C)$, with $\langle f,g\rangle=\int_\R\overline f g\,\dd x$,
\begin{equation}\label{nr:signedH}
                    \re\langle w_\epsilon v,\mathcal H v\rangle\le0 .
\end{equation}
\end{lem}
\begin{proof}
Indeed the difference of the weights at $x,y$ is
$2\e^{2(x+y)/3}\sinh(2(x-y)/3)$ divided by the product of their two denominators. Symmetrize and use positivity of the Fourier transform of $\sinh(2t/3)/\sinh t$ by \eqref{nr:hyperbolic} with $\alpha=2/3$. This also follows by approximation for $L^2$ data, since the weight is bounded for fixed $\epsilon$.
\end{proof}
\begin{lem}[Coefficients of the weighted inequality]\label{nr:weightfactor}
The function $H$ of \eqref{nr:comparisons} is strictly positive. Define $\gamma,a_{\rm w}:\R\to(0,\infty)$ by
\begin{equation}\label{nr:gammaH}
 \gamma=\int_0^1(\widetilde J+s u)^{-1}\dd s,\qquad a_{\rm w}=\gamma/H .
\end{equation}
Then $\Lambda=\gamma u$, $0<a_{\rm w}\le1.2$ and $|(\log a_{\rm w})'|\le2.5$. On $x\ge3$ one also has $a_{\rm w}\ge.5$ and $(\log a_{\rm w})'\le.35$.
\end{lem}
\begin{proof}
The identity for $\Lambda$ follows by integrating the derivative of the logarithm. The true angle is at most $\pi/4$ by \eqref{nr:logs}, and the trial angle is at most $\pi/6+\arcsin(.16)$ in modulus, using $|B-1|\le.16$ on the real axis. Thus $H\ge.70$. The logarithmic derivative of $\gamma$ is a weighted average of negatives of logarithmic derivatives of the interpolants of $J,\widetilde J$, bounded in modulus by $1.6$. Also $|H'|\le.5$.
For $x\ge3$ we have $a_{\rm w}\ge.5$ and $(\log a_{\rm w})'\le.35$. Indeed $r\ge2\e^3/3$ and $a\le1.15$ for the first zero by Lemma~\ref{nr:cutquant}. The identities \eqref{nr:kernelangles} and the bound \eqref{nr:tight} imply
\[
 \eta\ge\frac{.575r^2}{a^2+r^2}>.5707,\qquad
 |\Theta'|\le\tfrac14\big(.425+.575\operatorname{sech}\log(r/a)\big)<.131 .
\]
For the second inequality subtract $.575$ times the indicator of the support ray. The remaining density lies in $[0,.425]$, and each half of the derivative of $\operatorname{sech}$ has absolute integral one. The step contributes the displayed hyperbolic secant. By \eqref{nr:precise1} both profiles have $\eta\ge.570$ and $|\Theta'|\le.132$. Thus
\[
 (\log a_{\rm w})'\le 1-1.5(.570)+.132/.70<.35 .
\]
Also $J\le1.66$ by \eqref{nr:realbd} and $|\widetilde J-J|\le8\cdot10^{-15}$ by the unweighted $H^1$ bound. Hence $\gamma\ge .5$, which gives the lower bound on $a_{\rm w}$.
\end{proof}
\begin{prop}[The weighted error]\label{nr:weightedL2}
\resultnav{Proposition \theresult. The weighted error}
For every profile in \S\ref{nr:data}, the error $u=J-\widetilde J$ in \eqref{nr:comparisons} satisfies
\begin{equation}\label{nr:weightederror}
                         \|\e^{2x/3}u\|_2\le500\cdot10^{-15}.
\end{equation}
\end{prop}
\begin{proof}
By \eqref{nr:uHone}, $u\in H^1$, and $3\Delta=\mathcal H\Lambda$ by Lemma~\ref{nr:acc}.
Fix $\epsilon>0$ and use $w_\epsilon$ and $a_{\rm w}$ from Lemmas~\ref{nr:signweight} and~\ref{nr:weightfactor}. Multiply the first identity of \eqref{nr:error} by $w_\epsilon a_{\rm w} u$ and integrate. The nonlocal term is nonpositive by \eqref{nr:signedH} with $v=\Lambda$. The left side after integration by parts is
\[
 \int w_\epsilon a_{\rm w}\left(1-\tfrac12(\log(w_\epsilon a_{\rm w}))'\right)|u|^2\dd x .
\]
By Lemma~\ref{nr:weightfactor} and $(\log w_\epsilon)'\le4/3$, the coefficient after $w_\epsilon$ is at least $.078$ on $x\ge3$ and at least $-1.2$ elsewhere. Since $\|\sqrt{w_\epsilon}\,u\|_{L^2(x<3)}\le8\e^2\cdot10^{-15}$, in units $10^{-15}$ the norm $N=\|\sqrt{w_\epsilon}\,u\|_2\,10^{15}$ satisfies
\[
                .078N^2\le1.278(8\e^2)^2+1.2(14)N.
\]
This implies $N<500$ and proves \eqref{nr:weightederror} by monotone convergence.
\end{proof}
\begin{cor}[Weighted derivatives]\label{nr:weightrec}
For the errors $\Lambda,\Delta$ in \eqref{nr:comparisons} and $r=\tfrac23\e^x$,
\begin{equation}\label{nr:precise2}
 10^{15}r^{2/3}\max(|\partial_x^j\Lambda|,1.7|\partial_x^j\Delta|)
   \le(910,3900,20400,142000)_j,\qquad 0\le j\le3 .
\end{equation}
\end{cor}
\begin{proof}
Use \eqref{nr:recur} with $\sigma=2/3$, $U_0=500$ from \eqref{nr:weightederror} and the residual bounds in \eqref{nr:longres}. Since $r\le t$ and $1.7 q_\sigma<3$, \eqref{nr:accpoint} yields \eqref{nr:precise2}.
\end{proof}
\begin{lem}[The trial beyond $R_*$]\label{nr:trialexterior}
For $r\ge R_*=\e^{7.8}$ take $x=\log(3r/2)$ and $'=\partial_x$. The trial functions of \eqref{nr:trialres} and Corollary~\ref{nr:unweighted} satisfy
\begin{gather}
 r|\widetilde J/1.5-1|\le.57,\quad
 r|\sin\widetilde\Theta-1/2|\le.58,\quad
 r|\widetilde\eta-2/3|\le.48,\qquad
 r|\widetilde\Theta'|\le.31,\quad r|\widetilde\Theta''|\le.37 .\label{nr:leftover}
\end{gather}
\end{lem}
\begin{proof}
The five bounds are checked with $.53,.55,.44,.28,.34$ respectively by \texttt{steady\_check.py} at the radii $r_i=\tfrac23\e^{i h_*}$, $270\le i\le3900$. These nodes cover $R_*$ through $10^{49}$ and have $r_i>2100$.

The factor $r$ must be differentiated in the interpolation error. For instance $\widetilde J/1.5=\exp(3\re N)$ with $N$ from \eqref{nr:Nbound}. Set $v=3\re N$. Differentiating the first expression before taking absolute values gives
\[
 \partial_x^2\big(r(\e^v-1)\big)
   =r\big(\e^v-1+\e^v(2v'+v''+(v')^2)\big).
\]
Its modulus is at most $\exp(45/2100)(180+9\cdot15^2/2100)<185$. For the sine use $|\sin\widetilde\Theta-1/2|\le|\im N|$ and bound its second derivative by $|\im N''|+|\im N'|^2$. This costs at most $60+15^2/2100<61$ after the product rule. The last three expressions are $2r\re N'$, $r\im N'$ and $r\im N''$ before absolute values. Their second derivatives cost at most $148,74,148$, respectively. Thus the interpolation errors are at most $185h_*^2/8<.024$.

For $r>10^{49}$ expand each $w=\rho_j/(\rho_j+\ii t)$ in \eqref{nr:trialdef} in powers of $1/(\ii t)$. The input gives
\[
 \left|\tfrac13+\sum d_j\rho_j\right|<.20,\qquad
 \max\rho_j<3\cdot10^{43},\qquad \sum |d_j|\rho_j^2<57\cdot10^{43}.
\]
The error in $N$ after the first term $(1/3+\sum d_j\rho_j)/(\ii t)$ is at most $10^{46}/t^2$, also after $\partial_x^j=(t\partial_t)^j$ for $j=1,2,3$. Indeed put $\epsilon=3\cdot10^{43}/t$. In $B-1$ each term of order $m$ costs a factor at most $m^3$ on differentiation. From $m=2$ on, successive majorants have ratio at most $(3/2)^3\epsilon$. The absolute sum including $m=1$ is at most $20/t$. For the higher terms $(B-1)^l/l$ of the logarithm use $(\sum m_i)^3\le l^2\sum m_i^3$, giving at most $l^2(20/t)^l$. Including the elementary logarithm, the remainder multiplied by $t^2$ is at most
\[
 \frac{8(57\cdot10^{43}+1)}{1-(3/2)^3\epsilon}
 +\frac{4\cdot20^2}{1-(3/2)^2\,20/t}<10^{46}.
\]
This proves \eqref{nr:leftover} there as well.
\end{proof}
\begin{prop}[Exterior coefficients]\label{nr:tailsverified}
\resultnav{Proposition \theresult. Exterior coefficients}
Let the profile satisfy \S\ref{nr:data}. In the coordinate $x=\log r$ take $s,s_*,\eta,\ell,T$ from \eqref{nr:excoeff}. For $r\ge R_*$,
\begin{align}
 |s/s_*-1|&\le .40/r+10^{-12}r^{-2/3},\qquad
 |\eta-2/3|\le .48/r+4\cdot10^{-12}r^{-2/3},\label{nr:tailcoeffproof}\\
 .5768&\le T\le.5779,\qquad .332\le\ell\le.3345 .\notag
\end{align}
\end{prop}
\begin{proof}
The derivative $\partial_{\log r}$ agrees with $\partial_{\log(3r/2)}$. Apply \eqref{nr:precise1}, \eqref{nr:precise2} and \eqref{nr:leftover} using $s/s_*=(J/1.5)^{2/3}$ and $\eta-\widetilde\eta=2\Lambda'/3$.
For the latter two comparisons use \eqref{nr:Js}, $\dot T$ from \eqref{nr:Zreal} and $\ell=1-\eta-\dot T/T$. In particular $|\sin\Theta-.5|\le.59/R_*$, $|J/1.5-1|\le.58/R_*$, $|\dot\Theta|\le.32/R_*$, $|\ddot\Theta|\le.38/R_*$. These inequalities give $|\dot T|\le1/R_*$ directly.
This proves \eqref{nr:tailcoeffactual}.
\end{proof}
\section{Truncation of the quadratic form}\label{nr:tailcert}
We first bound the error of restricting \eqref{nr:fluxfinal} to a finite interval. The subtraction on the first twenty cells below accounts for a kernel that need not decay along the diagonal at $-\infty$.
\begin{defn}[Restriction to two intervals]\label{nr:truncation}
Throughout \S\S\ref{nr:tailcert}--\ref{nr:finitearithmetic} fix $k\in[0,1/2]$ and use $x=\log r$ for $r>0$, dots for $\partial_x$ and $L=7.8$. Use $s=S/r^{2/3}$ and $T=rV$ as in \eqref{nr:excoeff}, and write $a_{\rm tip}$ for the first zero in Lemma~\ref{nr:firstzero}. The inputs to \eqref{nr:fluxfinal} are $q=(q_1,q_2)\in L^2(\R;\R^2)$ and $\lambda,t_1,t_2\in\R$. The input is normalized if
\begin{equation}\label{nr:unitflux}
              \|q_1\|_2^2+\|q_2\|_2^2+\lambda^2+t_1^2+t_2^2=1 .
\end{equation}
For a measurable set $E\subset\R$ write $\|q\|_E^2=\sum_{i=1}^2\int_E q_i^2\dd x$. Define two adjacent intervals, their union and three restricted norms by
\begin{equation}\label{nr:retained}
 \begin{gathered}
 I=[-28.2,7.8],\quad I_+=(7.8,49.2],\qquad \Omega=I\cup I_+,\\
 b_-=\|q\|_{(-\infty,-28.2)},\quad
 b_{20}=\|q\|_{[-28.2,-12.2)},\quad b_+=\|q\|_{(49.2,\infty)}.
 \end{gathered}
\end{equation}
Using $A,B,h_c$ of \eqref{nr:formcoeff}, define the following real functions on all of $\R$ by the formulas for the interior coefficients,
\begin{equation}\label{nr:coeffret}
 n_0=A^{-1/2},\qquad \alpha=\e^{x/6},\quad \sigma=\alpha n_0,\quad
 \tau=B\sigma,\qquad \upsilon=h_c\sigma .
\end{equation}
Thus $n_0=n_1=n_2$ on $x\le L$. For $x>L$ the functions $n_1,n_2$ retain the exterior values of \eqref{nr:normfactors}. For $i=1,2$ define $\widetilde K_i$ from $K_i$ of \eqref{nr:normalized} by replacing only $w$ by $\widetilde W^\circ$, where
\begin{equation}\label{nr:Wtrial}
 W^\circ=w=hS-s_*r^{2/3},\quad
 \widetilde W^\circ=h\widetilde S-s_*r^{2/3},\qquad
 \widetilde S(r)=|\widetilde U(\log(3r/2))|^2
\end{equation}
with $\widetilde U$ from \eqref{nr:trialdef}. In \eqref{nr:primitives} restrict the $y$ integrals to $\Omega$, keeping $\lambda,t_1,t_2$ unchanged. Let $Y=(P,H)$ and $(l_1,l_2)=(l,j)$ be the resulting $\R^2$-valued functions on $I$. For the restricted input in $L^2(\Omega;\R^2)\times\R^3$ define
\begin{align}
 \mathcal Q_k^{\rm tr}={}&\|q\|_\Omega^2-.35 b_{20}^2
       +\sum_i\langle q_i,\widetilde K_i q_i\rangle_{\Omega}
       +a_{\mathcal Q}|Y(L)|^2+\int_I \mathcal I_k\dd x,\label{nr:Qtr}\\
 \mathcal I_k={}&\sum_{d=1}^2 l_d^2/a_d+2s_* n_0(q_2 j-q_1 l)\notag\\
   &+2\{\tau(H q_1-P q_2)-k\upsilon(P q_1+H q_2)-\alpha(H l+P j)\}.
      \label{nr:crossinterior}
\end{align}
Here $\langle q_i,\widetilde K_i q_i\rangle_\Omega=\iint_{\Omega^2}q_i(x)\widetilde K_i(x,y)q_i(y)\dd x\dd y$.
\end{defn}

\begin{defn}[Cells and quadrature]\label{nr:cells}
Partition $I,I_+$ of \eqref{nr:retained} from left to right into $45$ cells of length $.8$ and $23$ cells of length $1.8$, respectively. At shared endpoints use the formula of the cell under consideration. Set $n=28$. For each integer $d\ge0$ let $P_d$ be the degree $d$ Legendre polynomial normalized by $P_d(1)=1$. For $d=n$ or $98$ let $-1<x_1<\dots<x_d<1$ be its roots. On a cell with center $b$ and width $D$ define nodes and corresponding weights by
\begin{equation}\label{nr:gauss}
      b+Dx_j/2,\qquad \frac{D}{(1-x_j^2)P_d'(x_j)^2}
           \qquad (1\le j\le d).
\end{equation}
\end{defn}
\begin{lem}[Quadrature and bounds at the nodes]\label{nr:nodes}
\resultnav{Lemma \theresult. Quadrature and bounds at the nodes}
The rule \eqref{nr:gauss} is exact through degree $2d-1$. For $d=28$ each point of $I$ is within $.023$ of a node on its own cell. At the order $28$ nodes in $I$ the functions in \eqref{nr:coeffret} satisfy
\begin{equation}\label{nr:nodecaps}
 n_0<1.2,\quad \sigma<4.25,\quad \tau<2.5,\quad
 \upsilon<76,\quad h_c<24 .
\end{equation}
The endpoint coefficient in \eqref{nr:fluxfinal} satisfies $17<a_{\mathcal Q}<18$.
\end{lem}
\begin{proof}
Divide a polynomial of degree at most $2d-1$ by $P_d$ to reduce integration to its interpolant, by orthogonality. At a root $x_i$ the reproducing kernel $\sum_{j<d}(2j+1)P_j(x_i)P_j(x)/2$ is a multiple of the corresponding cardinal polynomial by the three-term recurrence. Its value at $x_i$ is $(1-x_i^2)P_d'(x_i)^2/2$ by telescoping the same recurrence. Taking the integral gives the formula for the weight. Rescaling to the cell gives \eqref{nr:gauss}.
For each $d\in\{28,98\}$ the program \texttt{arith\_int.py} obtains $d$ disjoint rational intervals of radius $10^{-60}$ in $(-1,1)$, testing for opposite signs of $P_d$ at the endpoints. The Newton iterations used to locate the roots therefore require no accuracy hypothesis. The two end distances and half the adjacent spacings after rescaling to width $.8$ are below $.023$ by these intervals.
For the calculations at $x\in I$ set $r=\e^x$ and $t=3r/2$. Evaluate all the trial functions of \eqref{nr:trialdef}--\eqref{nr:trialres} with argument $\log t$. Root, exponential and power calculations use integer intervals with the same scale as \S\ref{nr:comparison}. For the exponential divide the argument by $256$, use degree 90 with error $10^{-104}$ on $[-.5,.5]$, and square eight times. The monotone cube root is bracketed by the integer cube root after rescaling. In evaluating the trial, the relative change from using the left endpoint of the computed interval for $t$ is below $10^{-46}$, checked explicitly. The errors in $\widetilde J$ (relative) and the cosine, sine, $\widetilde\eta$, $\widetilde\Theta',\widetilde\Theta''$ (absolute) are covered by $10^{-42}$ by the derivative bounds in \S\ref{nr:comparison}. These allowances supplement the integer intervals for the sums.
Equation \eqref{nr:precise1} gives the following allowances in units of $10^{-15}$ when replacing trial values by exact data.
\[
 \begin{array}{c|ccccc}
 \text{quantity}&J/\widetilde J&\cos\Theta&\eta&\Theta'&\Theta''\\\hline
 \text{error bound}&14&5&34&17&94
 \end{array}
\]
The values of the exact functions $T,\dot T$ follow from \eqref{nr:Js} and \eqref{nr:Zreal}. The change from $x=\log(3r/2)$ to $x=\log r$ leaves the derivatives unchanged.
There are two refinements near zero.
\begin{itemize}
\item At $r=10^{-5}$ use $\widetilde T$ of \eqref{nr:trialposition} with error $30\cdot10^{-15}$ (here $\widetilde J>10^4$). Since $V$ is Stieltjes with support starting above $.91^2$, $c_0=V(0)$ lies between $T/r$ and $(1+2r^2)T/r$. This gives $.61183<c_0<.61185$. On $r<2\cdot10^{-5}$ use $T/(r c_0)\in[1-2r^2,1+2r^2]$.
\item In $\ell=1-\eta-\dot T/T$ use $r_0=\exp(-5.521)\in(.004,.00401)$ to obtain $.142<\ell(r_0)/r_0^2<.143$. For $r<.004$ multiply the computed interval for this quotient by $[1,1.00004]$ to enclose $\ell(r)/r^2$. Indeed it is a positive superposition of $(s+r^2)^{-2}$ with $s>.91^2$ by \eqref{nr:ellder} and $(1+.00401^2/.91^2)^2<1.00004$.
\end{itemize}
Substituting the resulting intervals into \eqref{nr:formcoeff}, \eqref{nr:normfactors} and \eqref{nr:coeffret} gives \eqref{nr:nodecaps}. The same program evaluates $1/c(R_*)-.042\e^{-L/3}$ separately, giving the stated bounds on $a_{\mathcal Q}$.
For the divided differences we evaluate $\widetilde W^\circ$ from \eqref{nr:Wtrial} and use
\[
 \dot{\widetilde W}^\circ
     =\tfrac23\widetilde W^\circ+\widetilde S(\dot h+h(\widetilde\eta-2/3)).
\]
This avoids subtracting two separately rounded derivatives.
\end{proof}
\begin{lem}[Bounds for the real coefficients]\label{nr:caplemma}
On $I$ the coefficients in \eqref{nr:coeffret} satisfy
\begin{equation}\label{nr:realcaps}
 n_0\le1.3,\quad \sigma\le4.6,\quad \tau\le3.1,\quad
          \upsilon\le90,\quad h_c\le26 .
\end{equation}
For each function $f$ in the table below, $|\dot f(x)|\le C_f f(x)$ for all $x\in\R$, where
\[
 \begin{array}{c|ccccc}
 f&n_0&\sigma&\tau&\upsilon&h_c\\\hline
 C_f&2.84&3.01&8.01&5.01&2
 \end{array}
\]
For $r\le1$,
\[
 n_0\le1.1 r^{1/3},\qquad \sigma\le1.1 r^{1/2}.
\]
On $x<-28.2$ we have $n_0\le.12r^{1/3}$, $h_c\le21$ and $B\le1$. Moreover
\begin{equation}\label{nr:cnorms}
 n_i\le15 r^{1/3}\quad\text{everywhere},\quad
 \|\sigma\|_{L^2(-\infty,L)}<9,\quad
 \|\alpha\|_{L^2(-\infty,L)}<6.4 .
\end{equation}
\end{lem}
\begin{proof}
By \eqref{nr:eta08} and the Stieltjes representation of $V$, $|(\log s)^{\displaystyle\cdot}|\le2/3$, $|(\log T)^{\displaystyle\cdot}|\le1$, $|\dot\ell|\le2\ell$ and $0\le\ell\le.5$. The last two inequalities follow from the logarithmic density for $1/c$ in \eqref{nr:ellder}, because $\ell$ is a positive superposition of $r^2/(b+r^2)^2$. Also $-2h\le\dot h<0$, $|\ddot h|\le2|\dot h|$. In particular $|\partial_x(\ell h-\dot h)|\le4(\ell h-\dot h)$. As $A=s(\ell h-\dot h)/T$ we obtain $|\dot n_0|/n_0\le(2/3+4+1)/2$. The remaining bounds follow from \eqref{nr:coeffret}, $|\dot B|\le 5B$ and $-2\le\dot h_c/h_c=\dot h/h+\ell\le.5$. Multiplying each bound in \eqref{nr:nodecaps} by $\exp(.023 C_f)$ gives \eqref{nr:realcaps}.
For $r\le1$, $A\ge-\dot h\,r^{-5/3}/(SV)$, $SV\le .644\sqrt2$ and $-\dot h=2(1.05)^2 r/(r+.35)^3$. On $x<-28.2$, use $n_0\le .12 r^{1/3}$ by the same calculation with $S\le\sqrt{1+r^2}$. There $h_c\le21$, $B\le1$ by the support restriction ($\ell\le 2 r^2$) and the lower bound on $T$ near zero.
The pointwise estimate in \eqref{nr:cnorms} now follows from \eqref{nr:normfactors} and \eqref{nr:realcaps}. The two norm bounds follow by integrating $\alpha^2$, using $n_0\le1.3$.
\end{proof}
\begin{lem}[Difference kernels on the discarded intervals]\label{nr:Kdiscard}
Let $K_i$ be the kernels of \eqref{nr:normalized}. For $r=\e^x\ge s_1=\e^y\ge R_*$ and $z=s_1/r$ one has
\begin{equation}\label{nr:expK}
 |K_i(x,y)|\le 750 r^{-1/3}z^{1/6}+10^{-8}z^{1/6},\qquad i=1,2 .
\end{equation}
For every input satisfying \eqref{nr:unitflux},
\begin{align}
 \left|\sum_i\big(\langle q_i,K_i q_i\rangle_\R
       -\langle q_i,\widetilde K_i q_i\rangle_\Omega\big)\right|
       &\le .35\sum_i\int_{x<-12.2}q_i^2\dd x+.00075 .\label{nr:leftloss}
\end{align}
\end{lem}
\begin{proof}
By \eqref{nr:tailcoeffactual} and \eqref{nr:Wtrial},
\[
 |W^\circ|\le .6 r^{-1/3}+2\cdot10^{-12},\quad
 |\dot W^\circ|\le1.2 r^{-1/3}+10^{-11}
                         \qquad(r\ge R_*).
\]
Globally $|W^\circ|,|\dot W^\circ|\le600$. Indeed, for $r\le1$ the value is below $17$ and the derivative is below $41$ by $S\le\sqrt2$, $\eta\le.8$ and $|\dot h|\le2h$. For $1\le r\le R_*$ use $S\le(1.66r)^{2/3}$ when $r\ge1.5$, $S\le\sqrt{1+r^2}$ otherwise, and
\[
 |W^\circ|\le hS+s_*r^{2/3},\qquad
 |\dot W^\circ|\le(.8h+|\dot h|)S+\tfrac23s_*r^{2/3}.
\]
On $[1,10]$ use $h\le1.61$ and $|\dot h|\le2(h-1)$. On $[10,R_*]$ use $h\le1.012$ and the same derivative bound. For $r\ge R_*$ use the preceding decay estimates.
For \eqref{nr:expK} combine the two fractions in \eqref{nr:normalized} and use $n_i(x)n_i(y)\le(rs_1)^{1/3}/.005$. The resulting bound is $2\sqrt{r s_1}/(\pi\cdot.005)$ times one of
\[
  \frac{|rW^\circ(r)-s_1 W^\circ(s_1)|}{r^2-s_1^2},\qquad
  \frac{|s_1 W^\circ(r)-rW^\circ(s_1)|}{r^2-s_1^2}.
\]
For the first numerator integrate the derivative of $rW^\circ$. For the second, split off $(r-s_1)W^\circ(r)$ and use
$|W^\circ(r)-W^\circ(s_1)|\le3.6 s_1^{-1/3}(1-z^{1/3})+10^{-11}|\log z|$.
Use $z^{1/3}|\log z|/(1-z^2)\le2$. Thus the discarded part with $\max(x,y)>49.2$ and both $x,y>L$ has norm at most
\[
              12(750\e^{-49.2/3}+10^{-8})<.00068
\]
by integration of $\exp(-|x-y|/6)$.
For the mixed part, $x>49.2$ and $y\le L$, the two individual quotients inside the parentheses in \eqref{nr:normalized} are bounded by $602/r$ each. Also $n_i(y)\le1.3$. Thus the mixed norm, including the reflected piece as a symmetric block, is bounded by the Hilbert--Schmidt norm of the single off-diagonal block,
\[
   \frac{1204\cdot 15\cdot1.3}{\pi}
          \left(\int_{49.2}^\infty \e^{-x}\dd x
                       \int_{-\infty}^L \e^{y/3}\dd y\right)^{1/2}<.000002 .
\]
At the left endpoint the normalized kernels need not be small along the diagonal. We explicitly keep a loss on the first twenty cells. For $x,y\le-12.2$ we have $n_i\le.12 r^{1/3}$ at $x$ and the corresponding bound at $y$, $|W^\circ|\le10.01$, $|\dot W^\circ|\le.002$. These follow from the formula for $h$, $S\le\sqrt{1+r^2}$ and $\eta\le r^2/a_{\rm tip}^2$ with $a_{\rm tip}\ge.91$ the continuation radius. Thus the absolute kernel is bounded by the positive convolution kernel
\[
  \frac{.12^2}{\pi}
    \left(\frac{20.02}{2\cosh(t/2)}
           +.002\frac{|t|}{2\sinh(|t|/2)}\right),\qquad t=x-y .
\]
Its integral is less than $.29$ by elementary integration or expansion of the second denominator. Restricting to the removed pairs preserves this majorant. For $y<-28.2$, $x>-12.2$, both quotients are bounded by $28/r$ on $x\le0$ and by $620/r$ for $x>0$. Use $n_i(y)\le.12\e^{y/3}$ and $n_i(x)\le 1.1\e^{x/3}$ or $15\e^{x/3}$ respectively. The square of the norm of the cross block is bounded by
\[
  \left(\frac{56\cdot.12\cdot1.1}{\pi}\right)^2\e^{-16}
      +\left(\frac{1240\cdot.12\cdot15}{\pi}\right)^2\e^{-28.2}<.0014^2.
\]
Apply $2ab\le.05 a^2+20 b^2$ with $a=b_-$ and $b=.0014\|q\|_{(-12.2,\infty)}$.
Inside the retained intervals replace $W^\circ$ in the two kernels by $\widetilde W^\circ$ with the same $h$. The errors of $W^\circ,\dot W^\circ$ are each below $10^{-9}$ by \eqref{nr:precise1}--\eqref{nr:precise2} and \eqref{nr:realbd}. Thus the absolute change of the normalized kernel is bounded by the preceding convolution majorant with $.12$ replaced by $15$, $20.02$ by $2\cdot10^{-9}$ and $.002$ by $10^{-9}$. This costs less than $.000002$. 
The two kernels act on separate entries. The cost on $x<-12.2$ is at most $.29+.05$, and the remaining cost on \eqref{nr:unitflux} is at most
\[
 .00068+.000002+20(.0014)^2+.000002 < .00075 .
\]
This proves \eqref{nr:leftloss}.
\end{proof}

\begin{lem}[Change in \eqref{nr:primitives}]\label{nr:integralchange}
Take an input satisfying \eqref{nr:unitflux}. For both versions of $Y=(P,H)$ and $(l,j)$ on $I$, computed first by \eqref{nr:primitives} and then with the restriction of Definition~\ref{nr:truncation},
\begin{equation}\label{nr:localnorms}
      \|Y\|_{L^\infty(I)}\le5.5,\qquad \|(l,j)\|_{L^2(I)}\le32 .
\end{equation}
Writing $\Delta$ for the full value minus the restricted one and taking norms over $I$, we have
\begin{equation}\label{nr:localdiff}
 \|\Delta Y\|_\infty\le .06\e^{-14.1} b_-,\qquad
 \|(\Delta l,\Delta j)\|_2\le1.5\cdot10^{-6} b_-+10^{-12}.
\end{equation}
\end{lem}
\begin{proof}
Use Euclidean norms for pairs. Cauchy--Schwarz in \eqref{nr:primitives} and \eqref{nr:cnorms} give $|Y|\le 1+9/2$. By Lemma~\ref{nr:caplemma}, $\|\sigma\|_{L^2(x<-28.2)}\le .12\e^{-14.1}$, giving the bound for $\Delta Y$.
The convolution on input $y\le L$ costs at most $1.3\cdot 2\beta$ by the integrals of $D_i$. For $x\le L<y$ \eqref{nr:primitives} gives
\[
 |\check D_i(x,y)n_i(y)|\le
 \frac{\beta\e^{L/3}}{\pi\sqrt{\sigma_i}}\,
 \exp\big(-(1+\rho_i)(L-x)-(\rho_i+2/3)(y-L)\big).
\]
Retaining the exact constant in the weight gives
\[
 \frac{\beta\e^{L/3}}{\pi\sqrt{\sigma_i}}
 \le\frac{\sqrt{200}\,\e^{2.6}}{\pi\sqrt3}<36 .
\]
The Hilbert--Schmidt norm is at most
$36/(2\sqrt{(1+\rho_i)(\rho_i+2/3)})\le 36/(2\sqrt{(7/6)(5/6)})$.
The two extra powers act on $(t_1,t_2)$ with norm at most $\max_i(2\rho_i)^{-1/2}=\sqrt3$. The sum of these bounds and $1.3\cdot 2\beta$ is less than $32$.
For $y>49.2$ the same Hilbert--Schmidt bound gains the factor $\e^{-(\rho_i+2/3)(49.2-L)}$, reducing it below $10^{-12}$. On $y<-28.2$ use $D_i(t)\le(\beta/\pi)\exp(-t/2)$ for $t\ge0$, with $n_i(y)\le.12\e^{y/3}$. The Hilbert--Schmidt norm is at most $(\beta/\pi).12\e^{-9.4}\sqrt{3/5}<1.5\cdot10^{-6}$. In fact the contribution at $x$ from a unit input on this interval is at most
\[
         1.5\cdot10^{-6}\e^{-(x+28.2)/2}.
\]
\end{proof}
\begin{prop}[Truncation estimate]\label{nr:truncbound}
\resultnav{Proposition \theresult. Truncation estimate}
For all normalized inputs \eqref{nr:unitflux} and $0\le k\le1/2$,
\begin{equation}\label{nr:truncineq}
 \mathcal Q_k\ge\mathcal Q_k^{\rm tr}+.6(b_-^2+b_+^2)-.00085 .
\end{equation}
\end{prop}
\begin{proof}
Use the full functions of \eqref{nr:primitives} first. On $x<-28.2$, the change in $(P,H)$ from $(\lambda,0)$ is bounded by $.06\e^{x/2}$ by \eqref{nr:cnorms} and the sharper small-$r$ estimate. The integrals there of the terms in $\tau,\upsilon$ have absolute total less than $.000004$, since
$\|\sigma\|_{L^2(x<-28.2)}\le.12\e^{-14.1}$. The terms with $l,j$, including their squares, are bounded below by
\[
       -a_1\|s_*g+\alpha H\|_2^2-a_2\|s_*u-\alpha P\|_2^2
       >-.00006
\]
on this region, using $\int_{-\infty}^{-28.2}\alpha^2=3\e^{-9.4}$.
On $I$, Lemmas~\ref{nr:nodes}, \ref{nr:caplemma} and \ref{nr:integralchange} bound the cost of changing $Y$, including the endpoint with $a_{\mathcal Q}<18$, by
\[
 .06\e^{-14.1} b_- \left[18\cdot11+
       2(3.1+45)\sqrt{36}+2(6.4)32\right]\le.00006 b_- .
\]
The cost of changing $l,j$ is at most
\[
 (1.5\cdot10^{-6} b_-+10^{-12})
    \left(64/a_2+2s_*\,1.3+2\cdot6.4\cdot5.5\right)
                    < .00061 b_-+10^{-8}.
\]
The first factor in the last display comes from \eqref{nr:localdiff}. Using $.00067 b_-\le.01 b_-^2+.000012$ leaves a further loss of $.01 b_-^2$ in the identity terms. By \eqref{nr:retained} the integral in \eqref{nr:leftloss} contributes
\[
 .35\sum_i\int_{x<-12.2}q_i^2\dd x=.35 b_-^2+.35 b_{20}^2 .
\]
The kernel errors act on separate diagonal entries. The remaining identity terms on these three regions are bounded below by
\[
 .64 b_-^2+.65 b_{20}^2+b_+^2
  \ge .6(b_-^2+b_+^2)+.65 b_{20}^2 .
\]
The coefficient $.65$ on the first twenty cells is already present in \eqref{nr:Qtr}. The total remaining error is at most
\[
 .00075+.000004+.00006+.000012+10^{-8}<.00085 .
\]
\end{proof}
\section{Polynomial approximation with an exact primitive}\label{nr:poly}
\begin{defn}[Interpolation of \eqref{nr:Qtr}]\label{nr:interpolated}
For a cell $E$ in Definition~\ref{nr:cells} and an integer $j\ge0$, write $\mathbb P_j(E)$ for the real polynomials of degree at most $j$ on $E$. For a real function $f$ on $E$ let $(\mathcal P f)|_E\in\mathbb P_{n-1}(E)$ agree with $f$ at the $n=28$ nodes of \eqref{nr:gauss}. Use the same rule on each cell independently, and extend it by complex linearity for complex $f$. For kernels write $\mathcal P_x,\mathcal P_y$ for interpolation in the indicated variable. Define $\mathcal V:L^2(I;\R)\to C(I;\R)$ by
\begin{equation}\label{nr:primexact}
             (\mathcal V v)(x)=\int_{\inf I}^x v(t)\dd t .
\end{equation}
For $(q,\lambda,t_1,t_2)\in L^2(\Omega;\R^2)\times\R^3$ define $\mathcal Q_k^{\rm pol}$ by \eqref{nr:Qtr} with the following coefficients replaced by their interpolants, using $\mathcal P_x\mathcal P_y$ on each kernel,
\begin{equation}\label{nr:interplist}
\begin{aligned}
 &\widetilde K_i(x,y) && (x,y\in\Omega),\\
 &\check D_i(x,y)n_i(y)&& (x\in I,\ y\in\Omega),\\
 &\exp(\rho_i(x-L)),\quad n_0,\ \alpha,\ \sigma,\ \tau,\ \upsilon && (x\in I).
\end{aligned}
\end{equation}
Here $i=1,2$ and $\rho_i$ is given by \eqref{nr:primitives}. Interpolate each listed product as a whole. The input $q$ and the integration operator $\mathcal V$ are unchanged. In particular the new functions $Y^{\rm pol}=(P^{\rm pol},H^{\rm pol})$ and $l_1^{\rm pol},l_2^{\rm pol}$ on $I$ are
\begin{equation}\label{nr:Ypol}
\begin{aligned}
 P^{\rm pol}&=\lambda+k\mathcal V((\mathcal P\sigma)q_1),\qquad
 H^{\rm pol}=k\mathcal V((\mathcal P\sigma)q_2),\\
 l_i^{\rm pol}(x)&=\int_\Omega[\mathcal P_x\mathcal P_y(\check D_i n_i)](x,y) q_i(y)\dd y
                  +t_i\big[\mathcal P\exp(\rho_i(\cdot-L))\big](x).
\end{aligned}
\end{equation}
Write $\Delta Y=Y^{\rm pol}-Y$ and $(\Delta l,\Delta j)=(l_1^{\rm pol}-l,l_2^{\rm pol}-j)$, using the restricted functions in Definition~\ref{nr:truncation}.
\end{defn}

The kernel $\mathbf1_{\inf I\le t\le x}$ of \eqref{nr:primexact} jumps at $t=x$. This is why we integrate exactly in \eqref{nr:Ypol}.
\begin{lem}[Interpolation on a cell]\label{nr:interpineq}
For a cell $E$ with center $b$ and width $D$, let $\mathscr E(E)\subset\C$ be the closed region bounded by the ellipse
\[
 x=b+\frac D4(\zeta+\zeta^{-1}),\qquad |\zeta|=\rho,\qquad
 \rho=1.5+\sqrt{3.25}.
\]
Let $M>0$ and $f:\mathscr E(E)\to\C$ be continuous, holomorphic in the interior and bounded in modulus by $M$. Then
\begin{equation}\label{nr:interperr}
 \|f-\mathcal P f\|_{L^\infty(E)}\le 2.5\cdot10^{-13} M .
\end{equation}
Let $E'$ be a second cell. If $K:E\times E'\to\C$ admits such an extension in each variable with the other fixed and real, with the same bound $M$, then
\begin{equation}\label{nr:kerinterperr}
 \|K-\mathcal P_x\mathcal P_y K\|_{L^2(E\times E')}
 \le 3.5\cdot10^{-14} M\sqrt{|E|\,|E'|}.
\end{equation}
\end{lem}
\begin{proof}
After rescaling to $[-1,1]$, truncating the Laurent series on the circle gives a polynomial of degree at most $27$ with error
\[
           2M\rho^{-27}/(\rho-1)<8.6\cdot10^{-15}M .
\]
Indeed the opposite coefficients agree and their paired powers give Chebyshev polynomials on the real interval. Interpolation of data bounded by one has $L^2$ norm at most one with normalized interval measure, by Gaussian exactness on the square. Its supremum norm is at most $n$, by expanding in the orthonormal Legendre polynomials, whose squared values sum to at most $\sum_{j=0}^{n-1}(2j+1)=n^2$. The bound $|P_j|\le1$ for ordinary Legendre polynomials follows, for example, by expanding the generating function in the integral $\pi^{-1}\int_0^\pi (x+\ii\sqrt{1-x^2}\cos t)^j\dd t$. Thus the uniform interpolation error is at most $2.5\cdot10^{-13}M$. 
The $L^2$ interpolation error for normalized measure is at most twice the polynomial approximation error by the same exactness. Apply this first to $(1-\mathcal P_x)K$ at each real $y$, then to $(1-\mathcal P_y)K$ at the $x$ nodes. The isometry in Lemma~\ref{nr:nodes} for polynomials gives the latter bound also for $\mathcal P_x(1-\mathcal P_y)K$. Adding these two errors gives \eqref{nr:kerinterperr}.
\end{proof}
\begin{lem}[Continuation of the five multipliers]\label{nr:ellipses}
For each cell $E\subset I$ the five functions in \eqref{nr:coeffret} extend holomorphically to a neighborhood of $\mathscr E(E)$. Their moduli on $\mathscr E(E)$ have the bounds
\begin{equation}\label{nr:ellipsecaps}
\begin{array}{c|rrrrr}
 & n_0 &\alpha &\sigma&\tau&\upsilon\\\hline
 M&15&4&55&400&3000 .
\end{array}
\end{equation}
For $i=1,2$ on each cell in $\Omega$, continue $n_i$ from the formula in \eqref{nr:normfactors} on the interior of that cell. This continuation is holomorphic on a neighborhood of its ellipse and $|n_i(x)|\le15\e^{\re x/3}$ throughout the ellipse.
\end{lem}
\begin{proof}
For an interior cell we have $|\im x|\le.6$ and a real overhang of at most $.322$ on either side. Put $r=\e^x$, $r_0=\exp(\re x)$ and $\theta=|\im x|$. Use $r^\gamma=\e^{\gamma x}$ and continue the square root in $n_0$ from positive values. The ratios of the moduli of $s,T,c$ to their values at $r_0$ are between $\cos\theta$ and $1/\cos\theta$. Indeed $s=S/r^{2/3}$, $T=rV$, and $m,V,c$ are Stieltjes in $r^2$. For $1/(a+r^2)$ compare absolute values and project on the middle ray in its sector. Similarly the logarithmic representation of $1/c$ gives
\[
   \cos(2\theta)\ell(r_0)\le|\ell(r)|\le\sec^2\theta\,\ell(r_0),
                   \qquad |\arg\ell(r)|\le2\theta .
\]
We have $\cos\theta\le|h(r)|/h(r_0)\le\sec^2(\theta/2)$. The angle between $h\ell$ and $-\dot h$ is at most $4\theta$. To see this take $\im x\ge0$, $\alpha_0=\arg(r+.35)\in[0,\theta]$, so that $\arg h\in[-2\alpha_0,0]$ and $\arg(-\dot h)=\theta-3\alpha_0$. Conjugate for the other sign. As $|\dot h(r)|\ge |\dot h(r_0)|$, projection onto the bisector gives
\[
  |\ell h-\dot h|\ge.105(\ell h-\dot h)(r_0).
\]
It follows from $A=s(\ell h-\dot h)/T$ that the chosen branch of $n_0$ is holomorphic and $|n_0(x)|\le4 n_0(\re x)$. Apply the real logarithmic derivative bounds of Lemma~\ref{nr:caplemma} over distance at most $.35$ from an actual node. 
For example bound $\tau$ by $4(2.5)\exp(8.01\cdot.35)\sec^3(.6)\sec^2(.3)$, and $\upsilon$ by $4(76)\exp(5.01\cdot.35)\sec(.6)\sec^2(.3)$. For the exterior ellipses $|\im x|\le1.35$ and the real overhang is less than $.73$. The explicit powers give $|n_i(x)|\le15\e^{\re x/3}$ there. This same estimate holds in the interior ellipses by the preceding estimates for $r_0\ge1$ and the bound near zero in Lemma~\ref{nr:caplemma}.
\end{proof}
\begin{lem}[Interpolation of the integral kernels]\label{nr:kerrell}
On the cell ellipses the one-variable bounds $M$ of Lemma~\ref{nr:interpineq} may be taken to be $500$ for $\check D_i(x,y)n_i(y)$, $2$ for $\exp(\rho_i(x-L))$, and $10^7$ for $\widetilde K_i$. For every input satisfying \eqref{nr:unitflux}, the differences of Definition~\ref{nr:interpolated} satisfy the following estimates, with operator norm on $L^2(\Omega)$,
\begin{equation}\label{nr:kerrelldiff}
 \|(\Delta l,\Delta j)\|_{L^2(I)}\le 2\cdot10^{-9},\qquad
 \max_i\|\widetilde K_i-\mathcal P_x\mathcal P_y\widetilde K_i\|_{2\to2}\le .000028 .
\end{equation}
\end{lem}
\begin{proof}
On $y\le L$ use the ratio $\e^{\rho_i(x-y)}/(1+\e^{x-y})$ times $\beta/\pi$, and on $y>L$ use the difference in \eqref{nr:primitives}. When only one argument is nonreal the denominator in modulus is at least $\cos(.675)(1+\exp(\re(x-y)))$. For the exterior input, factor out $15\e^{L/3}$ and use the real overhang bounds. The two powers involving $t_i$ are bounded by two. Summing the squared errors in \eqref{nr:kerinterperr} over the rectangles gives
\[
         \|(\Delta l,\Delta j)\|_2<2\cdot10^{-9}
\]
for the change by interpolation on normalized input. Indeed the kernel bound costs $3.5\cdot10^{-14}(500)\sqrt{36\cdot77.4}$ and one adds the power error.
For $\widetilde K_i$ write $r=\e^x$, $s_1=\e^y$, allowing one of $x,y$ to vary on its cell ellipse and holding the other fixed in its real cell. The holomorphic continuation of $\widetilde S$ in \eqref{nr:Wtrial} is
\[
              (1+t^2)^{1/3}B(\ii t)B(-\ii t),\qquad t=3r/2 .
\]
Here $B$ denotes the rational function in \eqref{nr:trialdef} and the cube root is positive for $t>0$.
The function $\widetilde W^\circ$ is bounded by $1000$ in $|\im x|\le .7$ and also when $\exp(\re x)\ge500$, $|\im x|\le1.45$. For $|r|\le1$ use $|B-1|\le .32/\cos(.7)$, $|h|\le 11$, and for $|r|\ge1$ factor out $t^{2/3}$ and use
\[
  |B-1|\le\frac{\min(.32,19/|t|)}{\cos(\im x)},\qquad
  |(1+t^{-2})^{1/3}-1|\le |t|^{-2}.
\]
In the second region use $|t|\ge750$. The branch of $t^{2/3}$ is continued from positive $t$. If $|r-s_1|\ge\max(|r|,|s_1|)/4$, the difference quotient has modulus at most $8000/\max(|r|,|s_1|)$. Otherwise join the two points by the segment, on which the modulus is at least three quarters of the larger one. Cauchy's estimate with radius $.09$ in the logarithm bounds the derivative in $r$ by $1000/(.09|r|)$ on the segment. This disk is in the indicated regions since the exterior real overhang is at most $.73$. The quotient with the sum denominator costs at most $2000/\max(|r|,|s_1|)$ since the angular difference is below $\pi/2$. Multiplication by $225\sqrt{|r s_1|}/\pi$ proves the assertion. By \eqref{nr:kerinterperr} the operator norm of each error is at most $3.5\cdot10^{-14}\cdot10^7\cdot77.4<.000028$.
\end{proof}
\begin{prop}[Error in the quadratic form]\label{nr:polbound}
\resultnav{Proposition \theresult. Error in the quadratic form}
With $E(f)=\|f-\mathcal P f\|_{L^\infty(I)}$ for the interpolant in Definition~\ref{nr:interpolated}, one has entrywise
\begin{equation}\label{nr:interpcomponents}
 \big(E(n_0),E(\alpha),E(\sigma),E(\tau),E(\upsilon)\big)
 \le 10^{-12}(4,1,14,100,750).
\end{equation}
For every input satisfying \eqref{nr:unitflux} and every $0\le k\le1/2$,
\begin{equation}\label{nr:polineq}
       |\mathcal Q_k^{\rm tr}-\mathcal Q_k^{\rm pol}|\le .0001 .
\end{equation}
\end{prop}
\begin{proof}
Substitute the bounds \eqref{nr:ellipsecaps} in \eqref{nr:interperr} to obtain \eqref{nr:interpcomponents}.
Thus $\|\Delta Y\|_\infty\le .5\sqrt{36}\cdot1.4\cdot10^{-11}<5\cdot10^{-11}$. Use $6,33$ for the supremum of $|Y|$ and the $L^2$ norm of $(l,j)$, respectively, in either version. For example, the bounds on the changes in the terms involving $l_d^2$ and $s_*$ in \eqref{nr:crossinterior}, after integration, and in the terms with $\tau,\upsilon$ are
\begin{align*}
 &66(2\cdot10^{-9})/a_2
   +2s_*(33\cdot4\cdot10^{-12}+1.31\cdot 2\cdot10^{-9}),\\
 &2\sqrt{36}\big(6(10^{-10}+ .5\cdot7.5\cdot10^{-10})
                                      +50\cdot5\cdot10^{-11}\big).
\end{align*}
For the terms with $\alpha$ use $2\sqrt{36}(6\cdot33\cdot10^{-12}
+4\cdot33\cdot5\cdot10^{-11}+4\cdot6\cdot2\cdot10^{-9})$. The endpoint costs at most $18\cdot12\cdot5\cdot10^{-11}$. Including \eqref{nr:kerrelldiff}, the total is less than $.0001$.
\end{proof}

\section{Control of the orthogonal complement}\label{nr:high}
\begin{defn}[Orthogonal decomposition]\label{nr:splitpoly}
Give $L^2(\Omega;\R^2)\times\R^3$ the real product inner product. Let $U\subset L^2(\Omega;\R^2)$ consist of pairs whose restrictions to each cell $E$ belong to $\mathbb P_{n-1}(E)^2$. Let $P_U$ be the orthogonal projection onto $U$. For each input to $\mathcal Q_k^{\rm pol}$ put
\[
 \mathcal Y=U\times\R^3,\quad \mathcal Z=U^\perp\subset L^2(\Omega;\R^2),\qquad
 y=(P_Uq,\lambda,t_1,t_2)\in\mathcal Y,\quad
 z=(1-P_U)q\in\mathcal Z .
\]
Identify $z=(z_1,z_2)$ with $(z,0,0,0)$ in the product. Define self-adjoint operators $Q_k^{\rm low}$ on $\mathcal Y$ and $Q_k^{\rm high}$ on $\mathcal Z$ and a linear map $R_k:\mathcal Y\to\mathcal Z$ by
\begin{equation}\label{nr:blockform}
 \mathcal Q_k^{\rm pol}(y+z)=
         \langle y,Q^{\rm low}_k y\rangle
                +2\langle z,R_k y\rangle+\langle z,Q^{\rm high}_k z\rangle.
\end{equation}
The norms of these maps are the induced operator norms. Let $\Pi:\mathcal Y\to\mathcal Y$ project orthogonally onto Legendre degrees $12$ through $27$ in both components on each cell of $I$, with zero on $I_+$ and on the scalars.

Through \S\ref{nr:finitearithmetic}, in formulas for these blocks we suppress $\mathcal P$ on the coefficients of \eqref{nr:interplist} and the superscript $\rm pol$ on \eqref{nr:Ypol}. The coefficient $h_c$ in $\upsilon-h_c\sigma$ is the exact function of \eqref{nr:formcoeff}.
\end{defn}
\begin{lem}[Integration on a cell]\label{nr:legint}
Fix a cell $E=[a,b]\subset I$ of width $d=b-a$. Let $J:L^2(E)\to L^2(E)$ be the local primitive and $(e_j)_{j\ge0}$ the orthonormal Legendre basis given by
\[
 (Jv)(x)=\int_a^x v(t)\dd t,\qquad
 e_j(x)=\sqrt{\frac{2j+1}{d}}\,P_j\!\left(\frac{2x-a-b}{d}\right).
\]
The only nonzero matrix entries $J_{i j}=\langle e_i,J e_j\rangle_{L^2(E)}$ are
\begin{equation}\label{nr:Jmatrix}
 J_{00}=d/2,\qquad J_{i+1,i}=-J_{i,i+1}
                   =\frac{d}{2\sqrt{(2i+1)(2i+3)}}\quad(i\ge0),
\end{equation}
and for $z\in\mathcal Z$, $i=1,2$, the primitive $\mathcal V(\sigma z_i)$ vanishes at both endpoints of $E$. In the $L^2(E)$ norm one has
\begin{equation}\label{nr:shortprim}
 \|\mathcal V(\sigma z_i)\|_2\le
 \left(\frac{.8(4.61)}{\sqrt{35\cdot37}}+.8\cdot.0004\right)\|z_i\|_2
                      <.106\|z_i\|_2
\end{equation}
when the restriction of $z_i$ to the cell is nonzero.
\end{lem}
\begin{proof}
The entries in \eqref{nr:Jmatrix} follow from the derivative formula for Legendre polynomials. On entries supported in degrees at least $j\ge1$ the norm of $J$ is therefore at most $d/\sqrt{(2j-1)(2j+1)}$ by the two shift norms. On general entries use the bound $d$ by integration.
Since $\sigma$ has degree less than $n$ on each cell, orthogonality gives $\int_a^b\sigma z_i=0$, proving the endpoint assertion. Thus $\mathcal V(\sigma z_i)$ equals $J(\sigma z_i)$ there.
Let $\rho$ be as in Lemma~\ref{nr:interpineq}. Truncating the Laurent series there for the exact $\sigma$ and using \eqref{nr:ellipsecaps} and \eqref{nr:interpcomponents}, we obtain $p\in\mathbb P_{10}(E)$ with
\[
 \|\sigma-p\|_{L^\infty(E)}
     \le 2\cdot55\rho^{-10}/(\rho-1)+1.4\cdot10^{-11}<.0004 .
\]
By \eqref{nr:realcaps}, $\|p\|_\infty\le4.61$. Since $z_i$ is orthogonal to polynomials through degree $27$, $p z_i$ is orthogonal through degree $17$. Apply the bound for $j=18$ to $p z_i$ and the general bound to $(\sigma-p)z_i$ to prove \eqref{nr:shortprim}.
\end{proof}
\begin{prop}[Positivity on the orthogonal complement]\label{nr:highlower}
\resultnav{Proposition \theresult. Positivity on the orthogonal complement}
For every $0\le k\le1/2$ and every $z\in\mathcal Z$ in \eqref{nr:blockform},
\begin{equation}\label{nr:highpos}
                         \langle z,Q^{\rm high}_k z\rangle\ge .6\|z\|^2 .
\end{equation}
\end{prop}
\begin{proof}
All interpolated integral kernels have degree less than $n$ in the input variable and annihilate $z$. With $y=0$, the components of $Y$ are $kV_i$, where $V_i=\mathcal V(\sigma z_i)$. By Lemma~\ref{nr:legint} they vanish at every endpoint and the remaining contributions in \eqref{nr:crossinterior} are local to the cells of $I$.
The mixed term with $\tau$ costs at most $2k(3.11)(.106)\|z\|^2$. For the term with $\upsilon$ we use
\[
 \|\upsilon-h_c\sigma\|_\infty<2\cdot10^{-9},\qquad
 -\dot h_c\le-\dot h/c\le
 \frac{2(1.05)^2}{.41}\left(1.15\frac{4}{27(.35)^2}+\frac4{27(.35)}\right)<10 .
\]
The first inequality uses the errors for $\sigma,\upsilon$ in \eqref{nr:interpcomponents} and $h_c\le26$. For the second, $c=SV\ge V\ge .41/\sqrt{a_{\rm tip}^2+r^2}$ by \eqref{nr:realT}, $a_{\rm tip}\le1.15$. Use separately the maxima of $r/(r+.35)^3$ and $r^2/(r+.35)^3$. Integration by parts with $V_i=\mathcal V(\sigma z_i)$ gives
\[
             -2 k^2\int h_c V_i\sigma z_i\dd x
                       = k^2\int \dot h_c V_i^2\dd x
\]
on each cell. The cost including the replacement error is at most $.029\|z\|^2$. On the first twenty cells one may use $.8(1.1\e^{-6.1}+1.4\cdot10^{-11})<.002$ in place of $.106$ directly in \eqref{nr:shortprim}. The cost there is then below $.01\|z\|^2$, even before using any smallness of $\tau$. 
Consequently the coefficients left after these estimates are at least $.65-.01$ on these twenty cells, $1-3.11(.106)-.029$ on the rest of $I$ and $1$ on $I_+$. All exceed $.6$.
\end{proof}
\begin{lem}[Reduction of the mixed term]\label{nr:crossreduction}
\resultnav{Lemma \theresult. Reduction of the mixed term}
For $k\in[0,1/2]$ the range of $R_k:\mathcal Y\to\mathcal Z$ in \eqref{nr:blockform} is supported on $I$ in Legendre degrees $n$ through $3n-2$ on each cell. If
\begin{equation}\label{nr:crossest}
       \|R_k\|\le .35,\qquad \|R_k(1-\Pi)\|\le.002
                            \qquad(0\le k\le1/2),
\end{equation}
then for each $y\in\mathcal Y$, $z\in\mathcal Z$ and $0\le k\le1/2$,
\begin{align}
  2\langle z,R_k y\rangle+\langle z,Q^{\rm high}_k z\rangle
  &\ge .1\|z\|^2-2\|R_k y\|^2\notag\\
  &\ge .1\|z\|^2-.5\|\Pi y\|^2-.000016\|y\|^2 .\label{nr:crosscost}
\end{align}
\end{lem}
\begin{proof}
For a polynomial input $y$, $Y$ has degree at most $2n-1$, $l,j$ have degree at most $n-1$. The product of $Y$ with a multiplier has degree at most $3n-2$. In the pairing against a primitive of a remainder, take the adjoint primitive on a product of two polynomials of degree at most $n-1$, then multiply by $\sigma$. This also has degree at most $3n-2$. All other pairings vanish or have lower degree. 
On $I_+$ only the interpolated kernels and identity can contribute, and both preserve the polynomial space in the output there. The high projection thus vanishes on $I_+$. Degrees $n$ through $3n-1$ on $I$ suffice for the calculation, including one unused degree.
By \eqref{nr:highpos} and $2|\langle z,R_k y\rangle|\le .5\|z\|^2+2\|R_k y\|^2$ we obtain the first inequality of \eqref{nr:crosscost}. Under \eqref{nr:crossest} one has
\[
  2\|R_k y\|^2\le 4(.35)^2\|\Pi y\|^2+4(.002)^2\|y\|^2 ,
\]
which gives the second.
\end{proof}
\section{Verification of the finite inequalities}\label{nr:finitearithmetic}
For \eqref{nr:blockform} we need the bounds in \eqref{nr:crossest} and a lower bound for $Q_k^{\rm low}-.5\Pi$. The second assertion reduces to tests at the vertices of a polygon.
\begin{defn}[Coordinates for the finite matrices]\label{nr:matrixcoords}
Let $E$ be a cell in $\Omega$ and $(x_j,w_j)_{j=1}^n$ its nodes and weights in \eqref{nr:gauss}. Use the orthonormal Legendre basis $(e_j)$ of Lemma~\ref{nr:legint}, rescaled to $E$. For a polynomial $v\in\mathbb P_{3n-1}(E)$ let $v_{<n}$ be its orthogonal projection onto $\mathbb P_{n-1}(E)$. Represent $v$ by the vector in $\R^{3n}$ with successive groups of coordinates
\[
 \big(\sqrt{w_j}\,v_{<n}(x_j)\big)_{j=1}^n,\qquad
 \big(\langle e_j,v\rangle_{L^2(E)}\big)_{j=n}^{3n-1}.
\]
Write $P_{\ge n}:\R^{3n}\to\R^{2n}$ for extraction of the second group. For $y\in\mathcal Y$ concatenate the first groups from the $68$ cells for the first component, then those for the second component, then $\lambda,t_1,t_2$. Order the cells from left to right.

Now take $E=[a,b]\subset I$. For a multiplier $v$ from \eqref{nr:interplist}, let $M_v\in\R^{3n\times3n}$ be the matrix of multiplication by its interpolant followed by orthogonal projection onto $\mathbb P_{3n-1}(E)$. Put $Z=J M_\sigma$, where $J$ is \eqref{nr:Jmatrix} restricted to these degrees and expressed in the coordinates above. Superscript $t$ denotes transpose.
For $d\in\{1,2\}$ put $\bar d=3-d$ and $\epsilon_d=(-1)^d$. On this cell let $y_d,l_d,\mathbf1\in\R^{3n}$ represent $(P_Uq)_d$, the function $l_d$ of \eqref{nr:Ypol} evaluated on $y$, and the constant one, respectively. Each of these vectors is zero in the second group. Define $Y_d^{\,0}\in\R$ and $Y_d,F_d\in\R^{3n}$ by
\begin{align}
 Y_d^{\,0}&=\mathbf1_{d=1}\lambda+k\int_{\inf I}^a\sigma(x)(P_Uq)_d(x)\dd x,
     \qquad Y_d=Y_d^{\,0}\mathbf1+kZ y_d,\notag\\
 F_d&=-M_\alpha l_{\bar d}+\epsilon_d M_\tau y_{\bar d}-k M_\upsilon y_d .
 \label{nr:assemblY}
\end{align}
Thus $Y_1,Y_2$ represent $P,H$ of \eqref{nr:Ypol} on this cell for input $y$.
\end{defn}
\begin{lem}[Representation of the two blocks]\label{nr:assembly}
The coordinates of Definition~\ref{nr:matrixcoords} are isometric and identify $\mathcal Y$ with $\R^{3811}$. At nodes $x,x'$ in $\Omega$ with $r=\e^x$ and $s=\e^{x'}$, the values of $\widetilde K_i(x,x')$ in \eqref{nr:Qtr} are
\begin{equation}\label{nr:assemblyK}
 \frac{(rs)^{1/6}}{\pi}\,n_i(x)n_i(x')
       \left[\frac{\widetilde W^\circ(r)-\widetilde W^\circ(s)}{r-s}
                   +(-1)^i\frac{\widetilde W^\circ(r)+\widetilde W^\circ(s)}{r+s}\right],
                        \qquad i=1,2 .
\end{equation}
The first quotient on the diagonal is $\dot{\widetilde W}^\circ/r$. On a cell of $I$ the integral of \eqref{nr:crossinterior} on $y$ apart from the terms $\sum_d l_d^2/a_d$ is
\begin{equation}\label{nr:assemblylow}
  2\sum_{d=1}^2\big(\epsilon_d s_* \langle y_d,M_{n_0}l_d\rangle+\langle Y_d,F_d\rangle\big).
\end{equation}
On the same cell the $d$th component of $R_k y$ is
\begin{equation}\label{nr:assemblycross}
 P_{\ge n}\big(\epsilon_d s_* M_{n_0} l_d + k Z^t F_d
                           -\epsilon_d M_\tau Y_{\bar d}-kM_\upsilon Y_d\big).
\end{equation}
The order $98$ rule in \eqref{nr:gauss} evaluates all multiplication matrices here exactly. No entry used in either block is changed by truncation to degrees below $3n$.
\end{lem}
\begin{proof}
The isometry follows by exactness on squares in Lemma~\ref{nr:nodes}. There are $2(68)n+3=3811$ coordinates in $y$. For a kernel interpolated in both variables the matrix entries are the values at the node pairs times the two square roots of weights. Substitution of \eqref{nr:Qtr} gives \eqref{nr:assemblyK}, including the limit of the first quotient as $s\to r$. The two matrices from $y$ to the coordinates of $l,j$ on $I$ each have $45n$ rows and $3811$ columns and include the column of $t_1$ or $t_2$. The squared terms from \eqref{nr:crossinterior} are obtained by their transpose products. For the endpoint, the row of integrals of $\sigma q_i$ is given by the square root weights times the nodal values of $\sigma$. Its restriction to preceding cells gives their contribution to the primitive.
Substitution of \eqref{nr:assemblY} in \eqref{nr:crossinterior} gives \eqref{nr:assemblylow}. Replacing the two factors in turn by their variations in $z$ gives \eqref{nr:assemblycross}. The integrals over preceding cells have zero variation by Lemma~\ref{nr:legint}, as do $l,j$ and $Y(L)$. Terms involving $Y_d^{\,0}$ paired against a remainder times one multiplier vanish.
To check the degree count for the transpose term, let the cell be $[a,b]$ and $Jv(x)=\int_a^x v(t)\dd t$. With $n=28$ each low input and each interpolated multiplier has degree at most $27$. Thus $\sigma y_d$ and $F_d$ have degree at most $54$, and
\[
 \deg J(\sigma y_d)\le55,\qquad
 J^*F_d(x)=\int_x^b F_d(t)\dd t,\qquad
 \deg(\sigma J^*F_d)\le27+55=82 .
\]
If $v\in\mathbb P_{83}(E)$ is orthogonal to $\mathbb P_{27}(E)$ then $\langle J(\sigma v),F_d\rangle=\langle v,\sigma J^*F_d\rangle$. This is a polynomial integral of degree at most $165$. Thus the tested action is exact even though the entire primitive $J(\sigma v)$ can have degree $111$. The order $98$ quadrature also covers all uncontracted multiplication entries of degree at most $2(3n-1)+(n-1)=193<195$.
In the program the component index starts at zero. The transpose terms in the low matrix enter by final symmetrization. The subtraction $.35b_{20}^2$ belongs to \eqref{nr:Qtr}, while $.5\Pi$ will be subtracted to account for \eqref{nr:crosscost}.
\end{proof}
\begin{lem}[Formulas used for integer evaluation]\label{nr:rescaled}
Fix $d\in\{1,2\}$. Put $R_x=\exp(x/6)$ and $\gamma_d(x)=n_d(x)/R_x^2$ for real $x$. Let $x,y$ be two nodes in $\Omega$ and set $r=\e^x$, $s=\e^y$. If $x>y$, put $t=(R_y/R_x)^3\in(0,1)$. Then \eqref{nr:assemblyK} with $x'=y$ and $i=d$ equals
\begin{equation}\label{nr:scaledK}
  \frac{\gamma_d(x)\gamma_d(y)}{\pi}
  \left(t\,\frac{\widetilde W^\circ(r)-\widetilde W^\circ(s)}{1-t^2}
       +\epsilon_d t\,\frac{\widetilde W^\circ(r)+\widetilde W^\circ(s)}{1+t^2}\right).
\end{equation}
On the diagonal the parentheses are replaced by $\dot{\widetilde W}^\circ+\epsilon_d \widetilde W^\circ$. For either order of the nodes, set $p=6\rho_d\in\{3,1\}$ and $w=\exp(-|x-y|/6)$. If $x\le L$, then
\begin{equation}\label{nr:scaledD}
 \check D_d(x,y)n_d(y)=\frac{\beta}{\pi(1+w^6)}
  \begin{cases}
     w^{6-p}n_0(y)& y<x,\\
     w^p n_0(y)&x\le y\le L,\\
     -w^{4+p}R_x^2\gamma_d(y)&L<y .
  \end{cases}
\end{equation}
At the nodes in $I$ one has $\exp(\rho_d(x-L))=(R_x/R_L)^p$.
\end{lem}
\begin{proof}
Substituting $t=\sqrt{s/r}$ in \eqref{nr:assemblyK} gives \eqref{nr:scaledK}, with the limit on the diagonal obtained by differentiation. For \eqref{nr:scaledD}, $D_d(x-y)$ equals $(\beta/\pi)\e^{\rho_d(x-y)}/(1+\e^{x-y})$. For $y>L$ the subtracted term in \eqref{nr:primitives} leaves $-w^{6+p}n_d(y)$ in the numerator after extracting $\beta/\pi$. Using $R_y=R_x/w$ gives the last case. The remaining equality follows from $p=6\rho_d$. These are the expressions evaluated in \texttt{assembly.hpp}.
\end{proof}
\begin{defn}[Integer intervals]\label{nr:integerdata}
In \texttt{exact.hpp} a pair $(a,e)\in\mathbb Z\times\mathbb Z_{\ge0}$ represents the closed real interval
\begin{equation}\label{nr:fixed}
             (a+[-e,e])/F,\qquad F=2^{48}.
\end{equation}
For an input interval $[m/F,M/F]$ with integers $m\le M$ use $a=\operatorname{trunc}((m+M)/2)$, where $\operatorname{trunc}$ rounds toward zero, and $e=\max(a-m,M-a)$. For a real matrix $C=(C_{ij})$ write $\|C\|_{\rm F}=(\sum_{i,j}C_{ij}^2)^{1/2}$ for its Frobenius norm. In \texttt{arith\_int.py} the intervals of Lemma~\ref{nr:nodes} are rounded outwards to multiples of $1/F$ by integer division. The resulting list of $28270$ intervals begins with the two sets of weighted basis values. It includes the entries of \eqref{nr:Jmatrix} at width one, square roots of the weights and scalar data at the nodes.
\end{defn}
\begin{lem}[Bounds for integer arithmetic]\label{nr:integerbounds}
The interval rules in \texttt{exact.hpp} enclose the entries obtained from Definition~\ref{nr:integerdata} by the assembly of Lemmas~\ref{nr:assembly} and \ref{nr:rescaled}. The checked size bounds suffice for signed $128$-bit intermediate arithmetic and the Frobenius norm estimates are upper bounds.
\end{lem}
\begin{proof}
For addition and subtraction add the radii. To multiply $(a,e),(b,f)$ form
\[
          c=ab,\qquad d=|a|f+e(|b|+f).
\]
The product is enclosed by $(c+[-d,d])/F^2$. For a dot product sum these two integers over all terms before reducing. In either case use center $m=\operatorname{trunc}(c/F)$ with truncation toward zero, and radius
\[
               \left\lceil(d+|c-Fm|)/F\right\rceil .
\]
For division the denominator has $b>f$ by explicit checks. Use $m=\operatorname{trunc}(a F/b)$ with radius
\[
               \left\lceil\frac{|aF-bm|+eF+|m|f}{b-f}\right\rceil ,
\]
which follows by multiplying back by the exact denominator. These are all the scalar operations needed for assembly.
Here are bounds for the integer ranges. Every stored magnitude $|a|+e$ is checked to be at most $12000 F<2^{62}$. Products of two magnitudes are below $2^{124}$, and the sums in the scalar rules fit in signed 128-bit integers. For matrix products both input magnitudes are checked to be at most $128 F$, with at most $4096$ terms. Hence even sums of absolute products are bounded by $2^{122}$. For a matrix of pairs $(a_{ij},e_{ij})$ set
\[
 s=\sum_{i,j}\left\lceil (|a_{ij}|+e_{ij})/2^{12}\right\rceil^2 .
\]
Then $2^{-36}\sqrt{s}$ bounds the Frobenius norm of every enclosed matrix. For the error relative to the centers $a_{ij}/F$ drop $|a_{ij}|$ from this sum. There are at most $2^{25}$ terms, each below $2^{100}$ after squaring. Thus $s$ is in range. For the small norms at issue the program checks $s<2^{72}$ and uses the upper bound
\[
    10^{-9}\left\lceil \frac{10^9(1+\lfloor\sqrt{s}\rfloor)}{2^{36}}\right\rceil
\]
by integer bisection. No floating point arithmetic enters these comparisons.
\end{proof}
\begin{prop}[Bounds for the coefficients]\label{nr:matrixerror}
\resultnav{Proposition \theresult. Bounds for the coefficients}
Represent $\mathcal Y$ by $\R^{3811}$ as in Definition~\ref{nr:matrixcoords}. Represent $R_k y$ by the $2n$ coordinates of $P_{\ge n}$ for each component on each of the $45$ cells in $I$, including the unused last degree. Then there are real matrices $R^{[i]}\in\R^{5040\times3811}$ and real symmetric matrices $B_i\in\R^{3811\times3811}$, $i=0,1,2$, independent of $k$, such that
\begin{equation}\label{nr:blockcoeffs}
 R_k=\sum_{i=0}^2 k^i R^{[i]},\qquad
 Q_k^{\rm low}-.5\Pi=\sum_{i=0}^2 k^i B_i .
\end{equation}
Let $\widehat B_i\in\mathbb Q^{3811\times3811}$ be the matrix of centers $a/F$ from the symmetric interval matrix for $B_i$ computed by \texttt{flux\_exact.cpp}. Each entry in the table bounds $10^9$ times the indicated norm from above.
\begin{equation}\label{nr:froberrors}
 \begin{array}{c|rrr}
  i&\|R^{[i]}\|_{\rm F}&\|R^{[i]}(1-\Pi)\|_{\rm F}&
                                  \|B_i-\widehat B_i\|_{\rm F}\\ \hline
  0&46&46&48\\
  1&282406775&46&40\\
  2&10385555&75&41
 \end{array}
\end{equation}
In particular \eqref{nr:crossest} holds and $\|B_i-\widehat B_i\|_{\rm F}\le10^{-7}$.
\end{prop}
\begin{proof}
The dependence on $k$ in \eqref{nr:assemblY} is affine. Equations \eqref{nr:assemblylow} and \eqref{nr:assemblycross}, with the endpoint in \eqref{nr:Qtr}, give \eqref{nr:blockcoeffs}. The calculation uses only the list in Definition~\ref{nr:integerdata} and the enclosures of Lemma~\ref{nr:integerbounds}.
For each output cell and component the code sums the squares for the corresponding rows. For the restricted estimate it multiplies the columns on the same cell by $1-\Pi$ before computing this bound. The columns on all other cells may be left unchanged since right multiplication there by an orthogonal projection is contractive in Frobenius norm. 
For $B_i$ the code subtracts $.5\Pi$ from the constant coefficient, symmetrizes and sums squared radii. The three calculations give \eqref{nr:froberrors}. Since $k^i\le 2^{-i}$,
$\sum_{i=0}^2 2^{-i}\|R^{[i]}\|_{\rm F}<.35$ and $\sum_{i=0}^2 2^{-i}\|R^{[i]}(1-\Pi)\|_{\rm F}<.002$.
The operator norms are bounded by the Frobenius norms, proving \eqref{nr:crossest}. The last column is bounded by $100$.
\end{proof}
\begin{lem}[A polygon containing the parameter curve]\label{nr:polycover}
\resultnav{Lemma \theresult. A polygon containing the parameter curve}
Let $\mathscr T$ be the increasing list of rational numbers in $[0,1/2]$ obtained by concatenating
\begin{equation}\label{nr:knots}
 \left(\frac i{80}\right)_{i=0}^8,\qquad
 \left(\frac i{40}\right)_{i=5}^{10},\qquad
 \left(\frac i{32}\right)_{i=9}^{16}.
\end{equation}
Let $\mathscr A\subset\mathbb Q^2$ consist of $((s+t)/2,st)$ for consecutive $s,t\in\mathscr T$ and the two points $(0,0),(1/2,1/4)$. Then $\mathscr A$ has $24$ elements and
\begin{equation}\label{nr:convexhull}
           (k,k^2)\in\operatorname{conv}\mathscr A
                   \qquad(0\le k\le1/2).
\end{equation}
\end{lem}
\begin{proof}
There are $23$ distinct entries in \eqref{nr:knots}. The tangent $v=2s u-s^2$ meets the next tangent at $((s+t)/2,st)$. Thus $(s,s^2)$ lies between the two adjacent intersections for each interior $s$, and the two extremes are in $\mathscr A$. For $s\le k\le t$ the graph lies above both tangents and below the chord through $(s,s^2),(t,t^2)$. These three lines bound the triangle with third vertex $((s+t)/2,st)$, proving \eqref{nr:convexhull}.
\end{proof}
\begin{lem}[Integer factors at the vertices]\label{nr:gramvertices}
\resultnav{Lemma \theresult. Integer factors at the vertices}
Let $I_{3811}$ denote the identity on $\R^{3811}$. For $(u,v)\in\mathscr A$ define a rational symmetric matrix $B$ and an integer matrix $M$ by
\[
 B=\widehat B_0+u\widehat B_1+v\widehat B_2-.0045 I_{3811},\qquad
 M_{ij}=\operatorname{trunc}(F B_{ij}) .
\]
For each such pair there is a lower triangular matrix $L_{\rm v}\in\mathbb Z^{3811\times3811}$ satisfying
\begin{equation}\label{nr:gramresidual}
 \left\|B-\frac{L_{\rm v}L_{\rm v}^t}{F^2}\right\|_{\rm F}
       \le\frac{3811(1+32)}{F}<5\cdot10^{-10}.
\end{equation}
Writing $L_{ij}$ for the entries of $L_{\rm v}$, one also has
\begin{equation}\label{nr:chol}
 0<L_{ii}<16 F,\qquad |L_{ij}|<16F,\qquad
 |(F M-L_{\rm v}L_{\rm v}^t)_{ij}|\le32 F
\end{equation}
for all $1\le i,j\le3811$.
\end{lem}
\begin{proof}
The code in \texttt{flux\_exact.cpp} uses the rational vertex coordinates with a common denominator at most $12800$ and the shift $9/2000$. The truncation follows a single integer division applied to the combined numerator. Proceeding by rows and within each row by increasing column, it computes for $j\le i$
\begin{align*}
        s_{ij}&=F M_{ij}-\sum_{d<j} L_{id}L_{jd},\\
        L_{ij}&=
        \begin{cases}
           \operatorname{trunc}(s_{ij}/L_{jj}),&j<i,\\
           \lfloor\sqrt{s_{ii}}\rfloor,&j=i .
        \end{cases}
\end{align*}
For $j>i$ the entry $L_{ij}$ is zero. For $j\le i$ the residual in \eqref{nr:chol} is $s_{ij}-L_{ij}L_{jj}$, so the program verifies all three inequalities directly on the lower triangle at each vertex.
The diagonal square root is computed by bisection with both bounding squares checked. The residual is checked on every entry. The combined numerator in forming $M$ has magnitude at most $2000(12800) (2)(12000 F)+9(12800) F<2^{89}$. The products and sums for $s_{ij}$ have magnitude bounded by $24001 F^2+3811(16F)^2<2^{117}$. Thus signed 128-bit arithmetic suffices here too.
Symmetry of $M$ gives the residual bound on the upper triangle as well. The rounding of $F B$ contributes at most $1/F$ per entry after rescaling. Summing squares proves \eqref{nr:gramresidual}.
\end{proof}
\begin{prop}[The polynomial block]\label{nr:matrixlower}
\resultnav{Proposition \theresult. The polynomial block}
As quadratic forms on $\mathcal Y\simeq\R^{3811}$, for every $0\le k\le1/2$,
\begin{equation}\label{nr:positivematrix}
               Q_k^{\rm low}-.5\Pi\ \ge\ .0044 I_{3811} .
\end{equation}
\end{prop}
\begin{proof}
By Lemma~\ref{nr:gramvertices} and $L_{\rm v}L_{\rm v}^t\ge0$, at every vertex of Lemma~\ref{nr:polycover} we have
\[
 B_0+uB_1+vB_2\ge
 \big(.0045-5\cdot10^{-10}-(1+.5+.25)10^{-7}\big)I_{3811}
 \ge .0044 I_{3811} ,
\]
where Proposition~\ref{nr:matrixerror} bounds the coefficient errors. The matrix on the left is affine in $(u,v)$. Apply \eqref{nr:convexhull} and \eqref{nr:blockcoeffs}.
\end{proof}
\begin{result}[Positivity on the unit sphere]\label{nr:normalizedpositive}
\resultnav{Theorem \theresult. Positivity on the unit sphere}
For $0\le k\le1/2$, the form \eqref{nr:fluxfinal} satisfies $\mathcal Q_k\ge .003434$ for every input in \eqref{nr:unitflux}.
\end{result}
\begin{proof}
Let $b_{\rm out}=(b_-^2+b_+^2)^{1/2}$ with $b_-,b_+$ as in \eqref{nr:retained}. Orthogonality in Definition~\ref{nr:splitpoly} gives $b_{\rm out}^2+\|y\|^2+\|z\|^2=1$. Proposition~\ref{nr:matrixerror} verifies the hypothesis of Lemma~\ref{nr:crossreduction}. Combining \eqref{nr:crosscost} with \eqref{nr:positivematrix} in \eqref{nr:blockform} and then using \eqref{nr:polineq} and \eqref{nr:truncineq} gives
\begin{align}
  \mathcal Q_k&\ge .6 b_{\rm out}^2+.1\|z\|^2
       +(.0044-.000016)\|y\|^2-.0001-.00085 \notag\\
       &\ge .003434 > .003 .\label{nr:transferend}
\end{align}
\end{proof}
\begin{rem}\label{nr:uniformform}
In particular the bound is uniform for $0\le k\le1/2$ in these auxiliary variables. The question of a uniform resolvent estimate at zero is separate. Here $\lambda,t_1,t_2$ were arbitrary. No relation between these scalars and the two functions was used.
\end{rem}
\begin{proof}[Proof of the {\hyperref[front]{main theorem}}]
\leavevmode\MakeLinkTarget*{proof.front}\label{pf:front}%
\resultnav{Proof of the main theorem}
Propositions~\ref{nr:scalarverified}, \ref{nr:kernelverified} and \ref{nr:tailsverified} prove \eqref{nr:logdata}, \eqref{nr:logcaps} and \eqref{nr:tailcoeffactual}, respectively. For $q_1,q_2\in L^2(\R;\R)$ and $\lambda,t_1,t_2\in\R$, put
\[
 N=(\|q_1\|_2^2+\|q_2\|_2^2+\lambda^2+t_1^2+t_2^2)^{1/2}.
\]
If $N>0$, division of all five inputs by $N$ gives \eqref{nr:unitflux}. By Theorem~\ref{nr:normalizedpositive} and homogeneity, $\mathcal Q_k\ge .003434 N^2$ for $0\le k\le1/2$. For $N=0$ the form vanishes.
\end{proof}

\goodbreak
\markboth{Verification}{}
\MakeLinkTarget*{verification}
\addcontentsline{toc}{section}{Verification record}
\section*{Verification record}
\begingroup\small
From the directory containing \texttt{supplement.tex} run
\texttt{python3 -B companion/code/run.py}. Use Python 3.10 or later with assertions enabled. The driver needs a writable temporary directory and a C++17 compiler supporting signed 128-bit integers. It invokes \texttt{c++} unless \texttt{CXX} names another compiler. No third-party Python package is needed.

\smallskip\noindent\textbf{Steady estimates.}
The programs \texttt{check.py} and \texttt{analytic\_strip.py} verify the polynomial comparison, the two paths and the gap after the area estimate in the spectral paper, without trial data. The module \texttt{intervals.py} uses integer endpoints in units of $10^{-34}$ and elementary series with remainders, including $\pi=16\arctan(1/5)-4\arctan(1/239)$.
The program \texttt{transfers.py} checks the derivative recurrences, discarded tails and interpolation costs here.

For the $7501$ nodes of \eqref{nr:resgrid}, \texttt{kernel\_check.py} calls \texttt{steady\_check.py} once. It checks both residual bounds, the data for \eqref{nr:posbound} and Lemma~\ref{nr:trialexterior}, and uses the same interior nodes in \S\ref{nr:enclose}. After interpolation and both tails the three bounds are $2.578,1.005,.746$. The only fitted input is \texttt{profile.txt}, with $d_1$ recomputed as in Definition~\ref{nr:trial}.

\smallskip\noindent\textbf{Matrix calculation.}
The driver compiles \texttt{flux\_exact.cpp} with \texttt{assembly.hpp} and \texttt{exact.hpp}. The program \texttt{arith\_int.py} generates $28270$ intervals anew. The executable checks \eqref{nr:froberrors} and \eqref{nr:chol} at all vertices. A successful run ends with
\par\smallskip\noindent\texttt{All 24 integer Gram checks passed.}\\
\texttt{All integer checks passed.}

\smallskip\noindent\textbf{Version record.}
See \texttt{companion/replay.log} for the run and \texttt{companion/SHA256SUMS} for the hashes of the programs, input and logs. The SHA-256 of \texttt{profile.txt} is
\par\noindent\texttt{4af791db5b9fadddc6a6a2ae64bc1297e832b0a10b68678499c47264dc9f6845}

\noindent The checks assume correct integer operations by the interpreter, compiler and machine. The derivation of the form and the estimates on the infinite-dimensional spaces are analytic.
\par\smallskip
\noindent The complete source code, input data and execution logs
required to reproduce the numerical verification are included in
the ancillary files of the arXiv version of this paper.
\endgroup
\section*{Acknowledgements}
Dennis Kriventsov was supported by NSF DMS grant 2554417.

\CSSSend
\end{document}